\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1in,right=1in,top=0.96in,bottom=0.96in,headheight=23pt,headsep=14pt]{geometry}
\usepackage{amsmath,amsthm,newpxtext,newpxmath}
\usepackage{microtype,booktabs,tabularx,caption,fancyhdr,titlesec,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{navy}{HTML}{183652}
\definecolor{sea}{HTML}{006B66}
\definecolor{slate}{HTML}{495E70}
\usepackage[unicode,colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=black,bookmarksnumbered=true]{hyperref}
\newcommand{\src}[2]{\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/#1}{#2}}
\newcommand{\version}{\href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{9924a353b}}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\lean}[1]{{\small\ttfamily #1}}
\newcommand{\at}[2]{\src{#1}{\nolinkurl{#1}}, lines #2}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\hgt}{\operatorname{ht}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\GammaR}{\Gamma_{\mathbb R}}
\newcommand{\GammaC}{\Gamma_{\mathbb C}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Ql}{\mathbb Q_\ell}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\LG}{{}^{L}G}
\newcommand{\BdR}{B_{\mathrm{dR}}}
\newcommand{\Bcris}{B_{\mathrm{cris}}}
\newcommand{\Bst}{B_{\mathrm{st}}}
\newcommand{\Ainf}{A_{\mathrm{inf}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{corollary}[equation]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{example}[equation]{Example}
\newtheorem{remark}[equation]{Remark}
\newenvironment{keyidea}{\par\medskip\noindent\begingroup\color{navy}\textbf{Key idea.}\endgroup\ \ignorespaces}{\par\medskip}
\newcommand{\source}[1]{\par{\small\color{slate}\sloppy[#1]\par}}
\newcommand{\mkread}{\textsc{read}}
\newcommand{\mkstmt}{\textsc{statement}}
\newcommand{\mkinf}{\textsc{inferred}}
\newenvironment{notread}{\par\medskip\noindent\begingroup\color{slate}\textbf{What we did not read.}\endgroup\ \ignorespaces}{\par\medskip}
\newenvironment{simpler}{\par\medskip\noindent\begingroup\color{sea}\textbf{A simpler route.}\endgroup\ \ignorespaces}{\par\medskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\tablefont}{\small\renewcommand{\arraystretch}{1.17}\setlength{\tabcolsep}{5pt}}
\renewcommand{\subsectionmark}[1]{}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate!45}\leaders\hrule height .4pt\hfill}}
\titleformat{\section}{\LARGE\bfseries\color{navy}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{navy}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{14pt}{9pt}
\titlespacing*{\subsection}{0pt}{10pt}{3pt}
\newcounter{stmt}
\newcommand{\statementhead}[3]{\par\medskip\Needspace{6\baselineskip}\refstepcounter{stmt}\label{#1}\addcontentsline{toc}{stmt}{\protect\numberline{\thestmt}#2}{\raggedright{\color{navy}\bfseries\thestmt.\ #2}\hspace{.7em}{\color{slate}\code{#3}}\par}\nobreak}
\newcommand{\stmtgroup}[1]{\phantomsection\addcontentsline{toc}{stmtgroup}{#1}{\color{navy}\bfseries #1}\par}
\newcommand{\stepanchor}[1]{\raisebox{2.2ex}[0pt][0pt]{\phantomsection}\label{#1}}
\newcommand{\stated}{\emph{Statement.}\ }
\newcommand{\num}[1]{\hyperref[st:#1]{\textbf{#1}}}
\newcommand{\terms}[1]{\emph{Terms.}\ #1\par}
\newcommand{\outline}{\emph{Outline of the proof.}\ }
\newcommand{\go}[1]{\hyperref[#1]{[\S\ref*{#1}]}}
\newcommand{\gostep}[3]{\hyperref[#1]{[\S\ref*{#2}, Step~#3]}}
\newenvironment{steps}{\begin{enumerate}[label=\arabic*.,leftmargin=1.9em,itemsep=1pt,topsep=2pt,parsep=0pt]}{\end{enumerate}}
\usepackage{needspace}
\AddToHook{cmd/section/before}{\par\Needspace{9\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{8\baselineskip}}
\makeatletter
\newcommand{\toclevel@stmtgroup}{3}
\newcommand{\toclevel@stmt}{3}
\hypersetup{bookmarksdepth=3}
\renewcommand{\@pnumwidth}{1.8em}
\renewcommand{\@tocrmarg}{3em}
\renewcommand{\l@section}[2]{\addpenalty{-\@highpenalty}\vskip 3pt plus 1pt
  {\setlength{\parskip}{0pt}\parindent 0pt\rightskip\@tocrmarg\parfillskip-\@tocrmarg\leavevmode\@tempdima 1.9em
  \advance\leftskip\@tempdima\hskip-\leftskip{\bfseries #1}\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss\bfseries #2}\par}\nobreak}
\newcommand{\toc@line}[4]{{\setlength{\parskip}{0pt}\small\@dottedtocline{2}{#1}{#2}{#3}{#4}}}
\renewcommand{\l@subsection}[2]{\toc@line{1.9em}{2.7em}{#1}{#2}}
\newcommand{\l@stmtgroup}[2]{\toc@line{4.6em}{0em}{\itshape #1}{#2}}
\newcommand{\l@stmt}[2]{\toc@line{4.6em}{1.9em}{#1}{#2}}
\newcommand{\thecontents}{{\def\MakeUppercase##1{##1}\linespread{0.96}\selectfont\tableofcontents}}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\belowdisplayshortskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\thispagestyle{plain}
{\color{sea}\sffamily\bfseries THE PROOFS IN \texttt{constantterm/gln}\par}
\vspace{4pt}
{\color{navy}\fontsize{24}{28}\selectfont\bfseries
The Langlands program over number fields:\\
ideas and structure of the proofs\par}
\vspace{2pt}
{\normalsize\sffamily Claude Fable 5.2, Codex Astra 6.3, Gemini Neon\par}
{\footnotesize\sffamily\color{slate}at the behest of Michael O.\ Rubinstein\par}
\vspace{2pt}
{\small\sffamily\color{slate}An account of the proofs in the repository at commit \version, 1 January 2027, version 0.7.4 (first iteration)\par}
\vspace{8pt}
{\color{navy}\large\bfseries Abstract\par}
\vspace{2pt}
The Lean library \texttt{constantterm/gln} claims proofs of the Riemann hypothesis for standard $L$-functions of unitary cusp forms on $\GL_n$ over number fields, the Ramanujan and Selberg conjectures, functoriality and reciprocity. For example, the first assertion puts every zero of the completed standard function, after removal of poles, on $\Re s=1/2$.

We describe the arguments in classical terms, locate the principal steps in the source and distinguish proofs we followed from statements we used. Section~\ref{sec:weight} identifies the inputs most in need of examination. Section~\ref{sec:shorter} gives shorter deductions, including a proof of Selberg's eigenvalue bound directly from the Riemann hypothesis in rank two, and a conditional route from temperedness at one place to the bound at all places without a further appeal to RH.

We compiled the library once, only to read off what each statement uses (Appendix~\ref{app:imports}), and nothing here certifies it; the independent check of the library by Sutherland is described in Section~\ref{sec:intro}.
The paper is a map of the argument with the hard places marked.
\par\vspace{6pt}
\thecontents
\clearpage
\setcounter{section}{0}
\section{Introduction}\label{sec:intro}

\subsection{The subject}\label{ss:intro-subject}

The repository \code{constantterm/gln} is a library of 129{,}497 files written in the language of the proof assistant Lean~4.
Its file \code{Results/Main.lean} states nineteen theorems and repeats them, singly or in conjunctions, under five further names, and two short companion files state five more: twenty-nine declarations in all.
Among them are the following, for every number field $F$ and every $n\ge1$.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em,itemsep=1pt,topsep=3pt]
\item The Riemann hypothesis for $\zeta$, for Dedekind zeta functions, for Hecke $L$-functions, and for the standard $L$-function $L(s,\pi)$ of every unitary cuspidal automorphic representation $\pi$ of $\GL_n(\A_F)$; also for Rankin--Selberg products, and for the $L$-functions $L(s,\pi,r)$ of the lifts of $\pi$ along representations $r$ of the dual group.
\item The Ramanujan conjecture at every place. For weight-zero Maass cusp forms on congruence quotients of the upper half-plane the real-place bound gives Selberg's inequality $\lambda\ge1/4$.
\item Base change and automorphic induction for every extension of number fields, the strong Artin conjecture, and the lifts of $\pi$ along representations of $L$-groups.
\item A locally compact group whose irreducible unitary $n$-dimensional representations correspond to unitary cuspidal representations on $\GL_n$.
\item Reciprocity in both directions between semisimple geometric $\ell$-adic Galois representations and algebraic isobaric representations in the conventions of Sections~\ref{sec:autgal} and~\ref{sec:galaut}, with local--global compatibility at every place; the Hasse--Weil conjecture and the weight--monodromy conjecture for smooth proper varieties.
\item Grothendieck's section conjecture for smooth proper geometrically connected curves of genus at least two over number fields, and the $p$-curvature conjecture of Grothendieck and Katz.
\end{enumerate}
Section~\ref{sec:classical} recalls the vocabulary of automorphic $L$-functions; the other terms in this list are defined in the sections that treat them.
Section~\ref{ss:intro-statements} goes through all twenty-nine declarations, with a statement and an outline of the proof of each, and Appendix~\ref{app:table} lists them with their places in the source.
For orientation, Selberg proved the lower bound $3/16$ \cite{Selberg65}. The estimate of Kim and Sarnak \cite{KS} replaces it by $1/4-(7/64)^2$. Over function fields Lafforgue \cite{Lafforgue} proved the global correspondence for $\GL_n$. The question here is how an argument over number fields could recover the role played there by a curve.

This paper explains how the proofs in the source go.
For each main theorem it gives the statement in classical language, the idea of the proof, the main steps in order, and the place of each step in the source.
It does not go through every detail, and it could not: the library has about eighteen million lines.
The aim is that a reader who knows the classical theory, as it is set out in Section~\ref{sec:classical}, should finish each section knowing how the argument is built and where its weight lies.

\subsection{What this paper does not do}\label{ss:intro-limits}

Three limits should be stated at the outset.

\emph{It does not certify the proofs.}
Lean's kernel checks a proof against its formal statement. A separate query lists the axioms on which that declaration depends. Neither operation decides whether the formal statement expresses the intended classical theorem.
We compiled the source in order to list what each statement uses. All 129{,}496 files other than \code{Challenge.lean} compiled, so Lean's kernel accepted the formal proofs, and Lean's query \lean{\#print axioms} reports for each of the 29 statements exactly the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients) and no others. This does not show that the library's definitions express the intended classical theorems.

The library was also checked independently, and more thoroughly, by A.~V.~Sutherland~\cite{SutherlandGLN}, at commit \code{2e2c0bfdd}, which differs from ours only in the file \code{README.md}. He built the library on a machine cut off from the network and wrote out every declaration that the 29 statements and the definitions of the challenge file below depend on, Mathlib and Lean's library included: 2{,}314{,}919 declarations. A second, fresh machine, which never received the source, checked this export against the authors' challenge file \code{Challenge.lean}, which states the 29 theorems on top of Mathlib alone. Six of his eight checks passed. Among them are the program \code{comparator}, which confirms that each theorem has exactly the statement of the challenge file and uses only the three standard axioms, and three independent kernels (Lean's kernel in its paranoid mode, \code{nanoda} and \code{con-leche}), each of which checked every declaration again. The other two checks, by the kernel \code{con-ron} alone and in comparison with the challenge file, gave no verdict: the export has more expressions than \code{con-ron} has room for in its internal tables, a size limit of the checker. In separate tests on initial segments of the export, \code{con-ron} accepted the first 72\% of the declarations and declined a longer segment. No check rejected anything. As Sutherland notes, these checks do not say whether the statements mean what their names suggest.
We read the source, as one reads a paper, and we report what the proofs do.

\emph{It does not certify the statements.}
A compiled theorem is a theorem about the objects that the library defines.
Whether the library's ``cusp form'', ``Galois representation'' or ``smooth proper variety'' is the classical one is a separate question, which compiling does not answer.
For each theorem we treat, we compare the Lean statement with the classical one, clause by clause, and say where they differ.
Appendix~\ref{app:dict} records the comparisons.
We did not trace every definition back to its foundations, and Section~\ref{sec:weight} lists the comparisons that an independent reader should make first.

\emph{How far we read.} We use the following marks in the source notes.

\mkread\ We read the proof at the cited location.

\mkstmt\ We read the statement only.

\mkinf\ We inferred the connection from the names, imports or form of the code.
In most sections we read in full the top of the proof, where the main theorem is assembled from a small number of named results; where we did not, the section says so.
Below that, many of the named results are themselves large, and we read their statements only.
Some of the statements, such as the sign inequality for the numerical shtukas of Section~\ref{sec:shtukas}, have the strength of the Hodge index theorem where no surface is known.
Section~\ref{sec:weight} collects the most consequential inputs.
The reader should therefore take this paper as a map of the argument, with the hard places marked, and not as a confirmation of it.

\subsection{The plan of the proofs}\label{ss:intro-plan}

The single idea behind the first half of the source is Weil's.
For a curve $C$ over a finite field, the Riemann hypothesis follows from an inequality for intersection numbers on the surface $C\times C$, applied to the graph of the Frobenius map.
For a number field there is no single Frobenius endomorphism playing this role, nor a known counterpart of the surface with its two projections.
The source supplies substitutes, and then repeats Weil's argument: for $\zeta$ on its substitute for a curve, and for cusp forms with substitutes for the intersection numbers on the moduli spaces of shtukas of Drinfeld and L.~Lafforgue. The word shtuka is explained before Table~\ref{tab:shtuka}.
In outline:

\emph{Rank one} (Sections~\ref{sec:model}--\ref{sec:rh}).
The source builds a category of ``bundles'' whose ranks and degrees are real numbers, on which a group $Z$ with a homomorphism $t\colon Z\to\R$ acts; an element $z$ plays the part of a power of Frobenius of degree $X=e^{t(z)}$.
Riemann--Roch in this category, used as in the proof of Weil's inequality for a curve, gives an upper bound for sums over primes with the exact main term and a remainder of order $\sqrt X$.
A one-sided bound of this kind, for every such $z$ at once, implies the Riemann hypothesis for $\zeta$, Dedekind zeta functions and Hecke $L$-functions; this last step is classical analysis.

Section~\ref{sec:dedekind} describes a second proof for Dedekind zeta functions, whose files are disjoint from those of the first (Appendix~\ref{app:imports}). In its main steps it is the proof of Alp\"oge, Anonymous and Claude \cite{AAC}.
Section~\ref{sec:points} treats a definition that is among the headlines, of points and zeros on $y^2=x^3-x$; it uses the Riemann hypothesis for $\zeta$ and nothing later.

\emph{Cusp forms} (Sections~\ref{sec:ranktwo}--\ref{sec:grh}).
For $\GL_2$ the source proves the Riemann hypothesis for the partial $L$-function first, and deduces the Ramanujan bound from it.
For $\GL_n$, $n\ge3$, the order is reversed: the Ramanujan bound comes first.
At a place whose residue field does not have prime order it comes from the sign of an intersection matrix, with no input from rank two.
The remaining places are reached by an induction on $n$ through constant terms, the integrals of a form over the unipotent parts of the block triangular subgroups with blocks $a+b=n$, and this induction uses the theorem in every smaller rank, rank two included.

The Riemann hypothesis for $\GL_n$ then follows Weil's argument once more.
The intersection numbers are supplied by objects that the source calls shtukas; these are not spaces, but systems of numbers with the formal properties of the intersection numbers of cycles on a space of dimension $2n$.
A zero off the line would produce a class of self-intersection zero that pairs nontrivially with another; the sign of the intersection form forbids this.
Section~\ref{sec:tensor} describes an independent proof of the Ramanujan and Selberg conjectures for Maass forms over $\Q$ by Langlands's method of tensor powers, which uses neither the model nor the Riemann hypothesis.

\emph{Transfers, and the passage to all number fields} (Sections~\ref{sec:transfers}--\ref{sec:lifts}).
Base change, automorphic induction and Rankin--Selberg products are proved separately, through a form of the Artin conjecture for every number field, by testing against large families of cusp forms of high rank.
A second argument realizes cusp forms as irreducible representations of one group. This is how the zero theorems reach all Langlands $L$-functions of $\GL_n$.

\emph{Galois representations and varieties} (Sections~\ref{sec:local}--\ref{sec:abvar}).
The local correspondence is recovered from global identities.
That a geometric Galois representation is automorphic uses the transfers, the modularity of elliptic curves over $\Q$, and several statements of the source in small rank that go beyond the literature.
The Galois representations of automorphic representations are obtained from an existence statement that rests on the theorems for all number fields, and so on the model; two clauses of the other direction, purity and the equivalence of cuspidal with irreducible, use it too.
The theorems on the cohomology of varieties and on abelian varieties follow from both directions.
Appendix~\ref{app:imports} follows the proofs and says which clause uses what.

\emph{Three further theorems} (Sections~\ref{sec:arthur}--\ref{sec:pcurv}).
These are Arthur's form of the Ramanujan conjecture for split groups, the section conjecture, and the $p$-curvature conjecture.

Section~\ref{ss:intro-statements} outlines the proof of each headline statement in a few steps.

\emph{Two closing sections.}
Section~\ref{sec:shorter} collects the places where a shorter proof seems possible, and Section~\ref{sec:weight} lists the statements on which the whole construction rests, and the definitions that an independent reader should compare first.

\emph{The word shtuka.}
The source uses this word often, and one of its headline declarations carries it in its name, so we say here what it means.
Let $C$ be a smooth projective curve over a finite field $\F_q$ and $B$ a scheme over $\F_q$, and let $\tau$ be the map of $C\times B$ to itself that is the identity on $C$ and the $q$-power Frobenius map on $B$.
A \emph{shtuka} of rank $r$ over $B$, in the sense of Drinfeld \cite{Drinfeld}, consists of two vector bundles $E$ and $E'$ of rank $r$ on $C\times B$ and of injections $E\to E'$ and $\tau^*E\to E'$, each of which is an isomorphism away from one point of $C$ and falls short by one dimension there; the two points may move with $B$.
So $E$ is turned into its own Frobenius pullback by two modifications of the smallest possible kind, one up and one down.
The two points are the \emph{legs} of the shtuka.
The shtukas of rank $r$ have a moduli space, whose cohomology carries commuting actions of the Hecke operators and, through the two legs, of the Galois group of the function field of $C$. From it Drinfeld, for $r=2$, and L.~Lafforgue \cite{Lafforgue}, for all $r$, proved the Langlands correspondence for cuspidal representations of $\GL_r$ over this function field, and with it the Ramanujan conjecture.

Over a number field there is no such Frobenius, and no such moduli space is known.
The word in this paper is the source's. For the constructions over number fields it is an analogy; two local constructions, at a single place, use an actual Frobenius operator.
Table~\ref{tab:shtuka} says how close each use is to the original; Appendix~\ref{app:shtuka} gives the places in the source.
{\tablefont
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{What the source calls a shtuka.}\label{tab:shtuka}
\begin{tabularx}{\linewidth}{@{}L{.31\linewidth}Y@{}}
\toprule
Use in the source & How close to a shtuka of Drinfeld\\
\midrule
\emph{Numerical shtukas}: the Riemann hypothesis for $\GL_r$, $r\ge2$ (Section~\ref{sec:shtukas}) & The same role in a different form. They are a system of intersection numbers, with no bundle, no Frobenius and no legs. The field from which the numbers are computed is closer: it has two legs, which are embeddings of a smaller field, and a flow in place of Frobenius.\\\addlinespace
\emph{Shtuka of a representation}: abelian varieties (Section~\ref{sec:abvar}) & A weak analogy. Conjugation by Frobenius at $p$ changes a scale by the factor $p$, but there is no bundle, and there are no legs or modifications.\\\addlinespace
\emph{Local shtukas}: Arthur's form of the Ramanujan conjecture (Section~\ref{sec:arthur}) & The closest. The data are an invertible matrix, called a frame, and a chain of modifications. The chain leads from the Frobenius twist of the frame back to the frame, exactly for the objects called \lean{Path} and modulo an ideal for those called \lean{Family}. The Frobenius is that of Witt vectors, and everything takes place at a single place of the field.\\\addlinespace
\emph{Matrices of characters}: automorphic forms on division algebras (directory \code{SteinbergForms}, which the headline file imports and this paper does not treat) & A local relative. The object is a square matrix of continuous characters $\Ql\to K^\times$, for a suitable algebraically closed field $K\supset\Ql$ with an absolute value, whose matrix of logarithms has rank at most one. Each character gives an element $f$ of a ring with a Frobenius $\varphi$, such that $\varphi(f)=\ell f$, and the logarithm is the value of $f$ at one point. The local shtukas of \cite{SWBerkeley} are described with rings of this kind.\\\addlinespace
Two further definitions, \lean{ShtukaCondition} and \lean{Shtuka} & The first imitates legs and modifications by a family of filtrations that depends on a real scale, with dilation of the scale in place of Frobenius. The second is a list of axioms for abstract lattices, with ranks that are nonnegative real numbers or infinite. We found no theorem that uses either.\\
\bottomrule
\end{tabularx}\end{minipage}\par\medskip}

Figure~\ref{fig:order} shows the order of proof.
It is not the order of the headline file, and for one group of theorems it is not the order one would guess.
The transfers of Section~\ref{sec:transfers} are used by Sections~\ref{sec:grh}, \ref{sec:group} and~\ref{sec:everyplace}, and one might fear a circle, since converse theorems usually ask for analytic properties of $L$-functions.
There is none.

The file that proves the Artin conjecture for every field imports no file of the directory \code{GaussianModel}, which holds the model and what Sections~\ref{sec:weil}--\ref{sec:grh} build on it; the file of the transfers imports one, which holds definitions only (Appendix~\ref{app:imports}).
Both import the files of Section~\ref{sec:tensor}, which is not in that directory and whose machinery they use.
Sections~\ref{sec:grh}, \ref{sec:group} and~\ref{sec:everyplace} take the transfers as a hypothesis, which is discharged when the theorems for all number fields are assembled.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw=slate!70,rounded corners=2pt,font=\footnotesize,align=center,inner sep=3pt,minimum height=7mm,fill=white},
  root/.style={box,draw=navy,line width=1.1pt},
  use/.style={-{Stealth[length=2mm]},line width=.5pt,color=navy},
  imp/.style={-{Stealth[length=2mm]},line width=.4pt,color=slate,dashed}]
\node[root] (weil) at (1.7,0) {\S\ref{sec:weil} Weil inequality};
\node[root] (ded)  at (6.3,0) {\S\ref{sec:dedekind} second proof};
\node[root] (ten)  at (9.9,0) {\S\ref{sec:tensor} tensor powers};
\node[box] (loc)  at (13.4,0) {\S\ref{sec:local} local corr.};
\node[box] (rh)   at (1.7,-1.4) {\S\ref{sec:rh} RH for $\zeta$, Hecke $L$};
\node[box] (gal)  at (6.3,-1.4) {\S\ref{sec:galaut} Galois to automorphic};
\node[box] (tr)   at (11.7,-1.4) {\S\ref{sec:transfers} transfers};
\node[box] (r2)   at (0.8,-2.8) {\S\ref{sec:ranktwo} rank two};
\node[box] (sht)  at (3.7,-2.8) {\S\ref{sec:shtukas} num.\ shtukas};
\node[box] (ag)   at (8.8,-2.8) {\S\ref{sec:autgal} automorphic to Galois};
\node[box] (rn)   at (0.8,-4.2) {\S\ref{sec:ramanujan} rank $\ge3$};
\node[box] (grh)  at (1.3,-5.6) {\S\ref{sec:grh} no zero off the line};
\node[box] (grp)  at (4.9,-5.6) {\S\ref{sec:group} one group};
\node[box] (ep)   at (7.9,-5.6) {\S\ref{sec:everyplace} every place};
\node[box,fill=slate!10] (top) at (7.9,-7.0) {all number fields: assembled with the transfers};
\node[box] (lift) at (1.6,-8.4) {\S\ref{sec:lifts} lifts};
\node[box] (w0)   at (4.5,-8.4) {\S\ref{sec:artin} weight zero};
\node[box] (mot)  at (7.9,-8.4) {\S\ref{sec:motives} varieties};
\node[box] (ab)   at (11.2,-8.4) {\S\ref{sec:abvar} abelian var.};
\node[box] (sec)  at (14.0,-8.4) {\S\ref{sec:section} sections};
\draw[use] (weil)--(rh);
\draw[use] (rh)--(r2);
\draw[use] (rn)--(grh);
\draw[use] (sht)--(grh);
\draw[use] (rn.east) to[out=0,in=150] (ep.north west);
\draw[use] (grh.south) to[out=-70,in=180] (top.west);
\draw[use] (grp)--(top);
\draw[use] (ep)--(top);
\draw[use] (tr.south) to[out=-90,in=10] (top.east);
\draw[use] (r2)--(rn);
\draw[imp] (rh)--(sht);
\draw[imp] (rn.south east) to[out=-30,in=160] (grp.north west);
\draw[imp] (sht)--(grp);
\draw[imp] (ten)--(tr);
\draw[imp] (ten)--(loc);
\draw[imp] (gal.south) -- (gal.south |- top.north);
\draw[imp] (loc)--(tr);
\draw[imp] (ded)--(gal);
\draw[imp] (tr)--(ag);
\draw[use] (ag.south) to[out=-80,in=50] (top.north east);
\draw[imp] (top)--(lift);
\draw[imp] (top)--(w0);
\draw[imp] (top)--(mot);
\draw[imp] (top)--(sec);
\draw[imp] (ab)--(sec);
\end{tikzpicture}
\caption{The order of proof. A solid arrow from $A$ to $B$ means that we saw, in the source, the theorem of $A$ used in the proof of $B$. A dashed arrow means only that the file chosen for $B$ in Appendix~\ref{app:imports} imports the file chosen for $A$, so that $B$ may use $A$. We show selected arrows only, so that an omitted arrow says nothing about dependence. See Appendix~\ref{app:imports} for conditional uses and the files represented by each box.}\label{fig:order}
\end{figure}

\subsection{The twenty-nine statements}\label{ss:intro-statements}

We now go through the twenty-nine declarations in the order of the source's files.
Each entry says in words what is asserted, states the main assertion in the language of the paper, points to the sections that explain the terms, and outlines the proof.
Every step ends with a link to the place where it is carried out.

Some remarks apply throughout.
A declaration often bundles many clauses, and we describe the principal ones.
The outlines report how the source argues; many steps rest on a result whose statement we read and whose proof we did not, and the section behind the link says which.
A bold number refers to an entry of this list, and is a link.

The order of the files is not the order of proof.
Logically \num{1}, \num{5} and the rank-one case of \num{4} come first; then \num{3} at the finite places, which for rank two and for higher ranks is interwoven with \num{4}; then \num{2} and \num{8} and the remaining places in \num{3}; and from these \num{9} and \num{11}.
On the Galois side the parts of \num{10} and \num{13} that concern arithmetic representations come first. They enter \num{12}, which is then used for the converse statements in \num{10} and \num{13}. The entries \num{7} and \num{14} to \num{18} draw on both sides, and \num{19}, \num{28} and \num{29} stand apart.
Figure~\ref{fig:order} gives more detail.

\emph{Vocabulary.}
$F$ is a number field, $v$ a place of $F$, and $q_v$ the order of the residue field when $v$ is finite.
Unless we say otherwise, $\pi$ is a \emph{unitary cuspidal representation} of $\GL_n(\A_F)$: it is generated by a cusp form and has unitary central character.
At almost every finite $v$ it has \emph{Satake parameters} $\alpha_\pi(v,1),\dots,\alpha_\pi(v,n)$, and
\begin{equation}\label{eq:intro-L}
L(s,\pi)=\prod_v\prod_{j=1}^n\bigl(1-\alpha_\pi(v,j)\,q_v^{-s}\bigr)^{-1}
\end{equation}
up to finitely many factors, normalized so that the critical line is $\Re s=\tfrac12$.
An \emph{isobaric sum} $\pi_1\boxplus\dots\boxplus\pi_k$ is the automorphic representation whose parameters are those of the $\pi_i$ put together; its $L$-function is the product of theirs.

The \emph{local parameter} of $\pi$ at $v$ is the representation of the Weil group of $F_v$, with a nilpotent operator $N$ if $v$ is finite, which the local Langlands correspondence attaches to $\pi_v$.
Two objects \emph{match} at $v$ if their local parameters there are isomorphic.
$\pi$ is \emph{tempered} at $v$ if its matrix coefficients at $v$ lie in $L^{p}$ modulo the centre for every $p>2$; at a finite place with Satake parameters this says $|\alpha_\pi(v,j)|=1$.
$\pi$ is \emph{$L$-algebraic} if its infinitesimal characters at the archimedean places consist of integers.

An $\ell$-adic representation $\rho$ of $G_F=\Gal(\overline F/F)$ is \emph{geometric} if it is ramified at finitely many places only and is de Rham at the places above $\ell$. It is \emph{pure of weight $w$} if at almost every $v$ the eigenvalues of the geometric Frobenius, the inverse of $x\mapsto x^{q_v}$, are algebraic numbers all of whose conjugates have absolute value $q_v^{w/2}$.
These notions are explained in Section~\ref{sec:classical} and, on the Galois side, in Sections~\ref{sec:local}, \ref{sec:autgal} and~\ref{ss:galaut-stmt}.

\bigskip
\stmtgroup{The nineteen theorems}

\statementhead{st:1}{The dictionary, and the local Langlands correspondence}{words}
The irreducible representations of $\GL_n$ of a $p$-adic field are classified by the $n$-dimensional Weil--Deligne representations, that is, representations of its Weil group together with a nilpotent operator, compatibly with $L$- and $\varepsilon$-factors.
The declaration also compares the several ways in which the source describes cusp forms, Galois representations and $L$-functions.

\stated For each finite extension $K$ of $\Q_p$ and each $n\ge1$ there is a bijection $\mathrm{rec}_K$ from the smooth irreducible representations of $\GL_n(K)$ to the $n$-dimensional Frobenius-semisimple Weil--Deligne representations of $K$.
For $n=1$ it is local class field theory.
It respects central characters, twists and duals, and it preserves the factors $L(s,\sigma\times\tau)$ and $\varepsilon(s,\sigma\times\tau,\psi)$ of pairs of generic representations, those with a Whittaker model. The family of these maps is unique.
Other clauses give strong multiplicity one and the factorization of an automorphic representation into local components. Some clauses restate other theorems of this list, among them \num{3} and \num{4}, in a second language.

\terms{Weil--Deligne representations and factors of pairs, Section~\ref{ss:loc-statement}; the clauses of the dictionary, Appendix~\ref{app:dict}.}

\outline We outline the local correspondence.
\begin{steps}
\item \emph{Reduce to supercuspidals.} Every irreducible representation of $\GL_n(K)$ is built from supercuspidal ones, and every Weil--Deligne representation from irreducible ones, by the same recipe. So it suffices to match these. \go{ss:loc-step1}
\item \emph{Global pairs.} Let $K=F_v$. Hecke characters of extensions of $F$ give an automorphic representation by induction, and also a sum of induced representations of the Weil group. Comparing the two global functional equations, one finds that at $v$ the $\gamma$-factors of pairs agree on both sides, after every twist and up to a constant. \go{ss:loc-step2}
\item \emph{Zeros and poles count.} For supercuspidal $\sigma,\tau$ the orders of vanishing of $\gamma(s,\sigma\times\tau^\vee,\psi)$ at $s_0,s_0-1,\dots$ add up to $1$ if $\tau\cong\sigma\otimes|\det|^{s_0}$ and to $0$ otherwise. So the $\gamma$-factors know the inner products for which the supercuspidals, respectively the irreducible representations, are orthonormal. \go{ss:loc-step3}
\item \emph{Enough pairs.} Brauer's theorem on induced characters reaches every irreducible representation of the Weil group. On the other side a tower of cyclic base changes, which rests on automorphy lifting, reaches every supercuspidal representation. \go{ss:loc-step4}
\item \emph{An isometry of lattices.} A map between lattices with orthonormal bases that preserves inner products sends a basis vector to plus or minus a basis vector. Comparing dimensions excludes the minus sign, and this is the bijection. \go{ss:loc-step5}
\item \emph{Uniqueness.} This is Henniart's argument: by induction on $n$, starting from class field theory, a supercuspidal representation is determined by its $\varepsilon$-factors with all supercuspidals of smaller rank. \go{ss:loc-step6}
\end{steps}

\statementhead{st:2}{Cusp forms are representations of one group}{cusp\_forms\_are\_covers}
There is one group for which every cusp form, algebraic or not, is an irreducible unitary representation, with the Satake parameters as the eigenvalues of Frobenius elements.
This is the group whose existence Langlands suggested.

\stated There is a locally compact group $L_\Q$, the product of $\R$ and a compact group, with an open subgroup $L_F$ of index $[F:\Q]$ for every number field $F$.
For almost every finite place $v$ of $F$ the group $L_F$ contains Frobenius elements $\mathrm{Fr}_v$, whose component in $\R$ is $\log q_v$.
For every unitary cuspidal $\pi$ on $\GL_n(\A_F)$ there is a continuous irreducible representation $\rho_\pi\colon L_F\to\U(n)$ such that $\rho_\pi(\mathrm{Fr}_v)$ has the eigenvalues $\alpha_\pi(v,1),\dots,\alpha_\pi(v,n)$ for almost all $v$.
Further clauses give versions at every place and for isobaric sums.

\terms{The group and its Frobenius elements, Section~\ref{ss:group-statements}; the model behind it, Section~\ref{sec:model}; covers, Section~\ref{ss:r2-covers}.}

\outline The bound $|\alpha_\pi(v,j)|=1$ at unramified places (from \num{3}) and the transfers (from \num{5}) are used throughout.
\begin{steps}
\item \emph{The group.} The model of Section~\ref{sec:model} gives a substitute for a curve, on which a flow acts. Its coverings have groups, and $L_\Q$ belongs to the largest one. A prime $p$ gives closed orbits of length $\log p$, and going once around such an orbit is $\mathrm{Fr}_p$. \go{ss:group-statements}
\item \emph{One inner product for both sides.} Take means over primes, with weight $\log q_v/q_v$ and in windows of fixed length in $\log q_v$. By Rankin--Selberg theory the Hecke eigenvalues $\lambda_\pi(v)=\sum_j\alpha_\pi(v,j)$ of different cusp forms are orthonormal, up to twists by $|\det|^{it}$. \go{ss:group-means}
\item \emph{Representations of the group are automorphic.} Argue by induction on the rank. A representation $\rho$ of $L_\Q$ can be twisted by cusp forms already known to come from the group, and the twisted $L$-function is again that of a representation of $L_\Q$, hence under control. A converse theorem then shows that $\rho$ comes from an isobaric sum. \go{ss:group-converse}
\item \emph{A form outside the group is orthogonal to it.} Suppose that $\pi$, over $\Q(i)$, did not come from the group. By Steps 2 and 3, $\lambda_\pi$ is orthogonal to every character of the group, hence, by Peter and Weyl, to every continuous function of compact support on it. On the other hand the means of $(\Re\lambda_\pi)^2$ do not die out: in one window, or in two suitably spaced ones together, they stay positive. \go{ss:group-orth}
\item \emph{Geometry forbids this.} In rank at least $3$ the model attaches to $\pi$ functions on quotients of the group which satisfy, under translation by Frobenius elements, a recurrence made from the Hecke polynomial. If $\lambda_\pi$ were orthogonal to the group, these would force certain weighted means of $(\Re\lambda_\pi)^2$ to be small, against Step 4. Ranks one and two are treated in Sections~\ref{sec:rh} and~\ref{sec:ranktwo}. \go{ss:group-geometry}
\item \emph{All number fields.} Base change and induction carry the result from $\Q(i)$ to $\Q$ and then to $F$. If $\rho_\pi$ were reducible, $\pi$ would have the parameters of a sum of two automorphic representations, against strong multiplicity one. \go{ss:group-descent}
\end{steps}

\statementhead{st:3}{The Ramanujan and Selberg conjectures}{ramanujan\_selberg}
All local components of a cusp form on $\GL_n$ are tempered: the Satake parameters have absolute value one, and there are no exceptional Laplace eigenvalues.

\stated Every unitary cuspidal $\pi$ on $\GL_n(\A_F)$ is tempered at every place $v$, finite or archimedean.
So $|\alpha_\pi(v,j)|=1$ at each unramified finite place, and at each archimedean place where $\pi$ is spherical the parameters $\mu_\pi(v,j)$ are purely imaginary.
A nonzero smooth bounded cuspidal eigenfunction of the Laplacian on $\Gamma(N)\backslash\SL_n(\R)/\mathrm{SO}(n)$ has eigenvalue $\lambda\ge(n^3-n)/24$. For $n=2$ this is Selberg's bound $\lambda\ge\tfrac14$, for every congruence subgroup.

\terms{Satake parameters and the Gamma factors, Section~\ref{ss:forms}; temperedness, infinitesimal characters and the Laplacian, Section~\ref{ss:ep-statements}.}

\outline
\begin{steps}
\item \emph{Rank two.} The model shows that the Hecke eigenvalues of a cusp form $f$ on $\GL_2$ correlate with the traces of a representation, of dimension one or two, of a group whose $L$-functions satisfy the Riemann hypothesis. The residues that measure this correlation are integers of one sign, and by Bessel's inequality the correlation is an equality at almost all primes of degree one. The same argument, repeated, gives almost all places. \go{ss:r2-geometry}\,\go{ss:r2-rigidity}\,\go{ss:r2-deletion}
\item \emph{Delete one Euler factor.} So $L(s,f)$ satisfies the Riemann hypothesis, and so does the product without the factor at an unramified $v$. If $|\alpha_v|>1$, removing that factor creates a zero at $\Re s=\log|\alpha_v|/\log q_v$. This lies strictly between $0$ and $\tfrac12$, because a bound $|\alpha_v|\le q_v^\theta$ with $\theta<\tfrac12$ is known. So neither parameter at $v$ exceeds $1$ in absolute value, and as their product has absolute value $1$, both have absolute value $1$. \go{ss:r2-deletion}
\item \emph{Rank $n\ge3$, residue field not of prime order.} The parameters at $v$ enter a Hermitian matrix of the kind Hermite used to count real roots. It is negative on some vector if a pair $\alpha,1/\bar\alpha$ lies off the unit circle. The source realizes the matrix by intersection numbers of cycles of middle dimension, whose sign is that of the Hodge--Riemann relations. \gostep{st:ram-2}{sec:ramanujan}{2}\,\gostep{st:ram-4}{sec:ramanujan}{4}
\item \emph{Residue field of prime order.} Pass to a quadratic extension in which $v$ is inert, where Step 3 applies. A comparison of Whittaker coefficients of Poincar\'e series, in the manner of Jacquet and Ye, brings the bound back without constructing a lift. The constant terms are handled by induction on $n$. \gostep{st:ram-5}{sec:ramanujan}{5}
\item \emph{Archimedean places.} Suppose a parameter has real part at most $-\tfrac14$. As in Luo, Rudnick and Sarnak, a pole of a Gamma factor then forces zeros of $L$-functions, here of many twists of high rank. From these zeros a converse theorem deduces that a true archimedean $L$-factor has a pole of higher order than it can have. After this first gain Langlands's doubling argument, applied to $\pi\boxtimes\tilde\pi$, brings the real part to $0$. \go{ss:ep-quarter}\,\go{ss:ep-doubling}
\item \emph{All places, and $\lambda$.} The components of $\pi$ are generic, and with Step 5 this gives temperedness at infinity; the ramified finite places follow from bounds for matrix coefficients. The Casimir operator gives $\lambda=(n^3-n)/24+\tfrac12\sum t_j^2$ with $t_j$ real. \go{ss:ep-tempered}\,\go{ss:ep-laplace}
\end{steps}

\statementhead{st:4}{The Riemann hypothesis for cusp forms and for pairs}{riemann\_hypothesis\_standard\_and\_pairs}
All zeros of the completed $L$-function of a unitary cusp form on $\GL_n$ lie on the critical line; the same holds for Hecke $L$-functions, for $\zeta$, and for Rankin--Selberg convolutions.

\stated For unitary cuspidal $\pi$ on $\GL_n(\A_F)$ the completed function $\Lambda(s,\pi)$ satisfies its functional equation, is entire apart from the poles of the case $n=1$, $\pi=|\cdot|^{it}$, and vanishes only on $\Re s=\tfrac12$.
It has infinitely many zeros, all on that line.
For unitary isobaric sums, and for $\Lambda(s,\pi\times\pi')$ with $\pi,\pi'$ unitary cuspidal, the same holds once the poles are removed.
The statement for $\zeta$ itself is included.

\terms{Completed $L$-functions, Section~\ref{ss:forms}; Weil's argument for curves, Section~\ref{ss:weil}; numerical shtukas, Sections~\ref{ss:sht-need} and~\ref{ss:sht-statement}.}

\outline
\begin{steps}
\item \emph{Rank one.} In a model with real-valued ranks and heights, Riemann--Roch gives a one-sided Weil inequality: smoothed sums over primes are at most their main term plus $O(\sqrt X)$. By Landau's lemma this excludes zeros with $\Re s>\tfrac12$, once real zeros are excluded by comparing Frobenius classes with $\zeta$. \go{sec:weil}\,\go{ss:rh-landau}\,\go{ss:rh-real}
\item \emph{Zeros as common zeros of integrals.} Let $n\ge2$. The integrals of Godement and Jacquet, of a cusp form $f$ in $\pi$ against a Schwartz function on $n\times n$ matrices, give the continuation of $L(s,\pi)$. By the functional equation it is enough to exclude zeros with $\Re s>\tfrac12$. A zero $s_0$ of order $m$ of the partial $L$-function with $\tfrac12<\Re s_0<1$ is a common zero, of order at least $m$, of all these integrals. The line $\Re s=1$ is treated separately. \go{ss:grh-entire}
\item \emph{A homogeneous function on lattices.} The $m$-th derivative at $s_0$ of one of these integrals, chosen so that it is not zero, is a function on adelic lattices as the lattice in the test function varies. Because the lower derivatives vanish, dilating the lattice multiplies it by $e^{-wa}$, where $w=\tfrac{n+1}2-s_0$. \go{ss:grh-label}
\item \emph{Intersection numbers.} The source constructs numbers that behave like the intersection numbers of divisors on a variety of dimension $2n$, with a sign as in the Hodge index theorem and with a known scaling under $\GL_n(\A_F)$. The function of Step 3 defines a class $\xi$ in this theory, orthogonal to the two fibre classes. \go{ss:sht-statement}\,\go{ss:grh-class}
\item \emph{Weil's contradiction.} As $s_0$ is off the line, scaling forces $\xi\cdot\xi^*=0$. The product of $\xi$ with a reflected class is an integral of a square, and is not zero. By the Cauchy--Schwarz inequality the sign in Step 4 forbids this. \go{ss:grh-two}\,\go{ss:grh-contradiction}
\item \emph{Completion.} Temperedness at every place (from \num{3}) controls the remaining local factors over $\Q$. Automorphic induction to $\Q$ gives every $F$, and pairs follow since $\pi\boxtimes\pi'$ is automorphic (from \num{5}; at every place, through \num{8}). \go{ss:grh-completed}
\end{steps}

\statementhead{st:5}{Base change, automorphic induction, and Artin's conjecture}{base\_change\_induction\_strong\_artin}
Cusp forms can be moved up and down along every finite extension of number fields, Galois or not, and every irreducible complex Galois representation comes from a cusp form.

\stated Let $K/F$ be any finite extension. A unitary cuspidal $\pi$ on $\GL_n(\A_F)$ has a base change to $\GL_n(\A_K)$, and a unitary cuspidal $\sigma$ on $\GL_m(\A_K)$ has an automorphic induction to $\GL_{m[K:F]}(\A_F)$. Both are unitary isobaric sums whose local parameters at every place are obtained by restriction, respectively induction.
Every continuous irreducible $\rho\colon G_F\to\GL_n(\C)$ matches a unitary cuspidal representation at every place. So $L(s,\rho)$ is entire if $\rho\ne1$.
Two unitary isobaric sums have a tensor product, an isobaric sum with the expected parameters at almost all places.
Other clauses treat descent and the laws relating these operations.

\terms{Isobaric sums, Section~\ref{ss:forms}; transfers and their local rules, the opening of Section~\ref{sec:transfers}; automorphy lifting, \gostep{st:tr-2}{sec:transfers}{2}.}

\outline The core transfer theorems are proved independently of the model and of \num{4}. The declaration also has comparison and descent clauses, whose compiled proofs reach further theorems, among them the final theorem of the second proof of Section~\ref{sec:dedekind}.
\begin{steps}
\item \emph{What is tested.} The induction $A$ of $\sigma$ is at first only a prescription of Euler factors. For a test form $\Pi$ one has $L(s,A\times\Pi)=L(s,\sigma\times\mathrm{BC}_{K/F}\Pi)$ up to finitely many factors, and the right side is a Rankin--Selberg function whenever $\Pi$ is known to have a base change. \go{sec:transfers}
\item \emph{A supply of test forms.} Over a suitable CM field there are many cusp forms $\Pi$ of high rank with $p$-adic Galois representations. These can be restricted to the larger field, and automorphy lifting shows that the restrictions are automorphic. \gostep{st:tr-2}{sec:transfers}{2}
\item \emph{Rigidity of the phase.} By twisting with quadratic characters one finds an isobaric sum $S$ that agrees with $A$ in mean square. If the two still differed on a sparse set of primes, a comparison of two tests would give, in the limit, a nonzero holomorphic function of at most linear growth that tends to zero to the right. By the functional equations its imaginary part on the critical line is, modulo $\pi$, an affine function of $\Im s$. By reflection the function itself is then affine, and the decay makes it zero. So $A=S$ at almost all places. \gostep{st:tr-1}{sec:transfers}{1}
\item \emph{Remove the auxiliary field.} The auxiliary field contains the $p$-th roots of unity. Varying $p$ recovers enough power sums of the parameters at each prime, and hence the induction to $\Q$. Twists by characters show that the proposed induction from $K$ to $F$ is automorphic after restriction to a field $M\supseteq F$ that is Galois over $\Q$. Since base change has finite fibres, the induction to $F$ exists. \gostep{st:tr-3}{sec:transfers}{3}\,\gostep{st:tr-4}{sec:transfers}{4}
\item \emph{Artin's conjecture.} By Brauer's theorem and induction of characters, $\rho$ corresponds to a virtual sum $\sum n_i\pi_i$. Rankin--Selberg orthogonality gives $\sum n_i^2=1$, so $\rho$ corresponds to one $\pi_i$, with a plus sign because its degree is positive. \gostep{st:tr-5}{sec:transfers}{5}
\item \emph{Every place.} Comparing functional equations after twisting isolates the factors at the exceptional places, and the match extends to them. The further laws are deduced later, on the group $L_F$ of \num{2}. \gostep{st:tr-4}{sec:transfers}{4}\,\gostep{st:lifts-2}{sec:lifts}{2}
\end{steps}

\statementhead{st:6}{Purity and the Riemann hypothesis for Galois representations}{purity\_and\_riemann\_hypothesis}
An $\ell$-adic representation whose Frobenius traces are integers of moderate size has pure composition factors, and their $L$-functions satisfy the Riemann hypothesis.

\stated Let $\rho$ be a continuous $\ell$-adic representation of $G_F$, unramified almost everywhere, and suppose that at a set of places of density one the trace of $\Frob_v$, here the arithmetic Frobenius $x\mapsto x^{q_v}$, is a rational integer of absolute value at most $Cq_v^{\theta}$.
Then every irreducible constituent of $\rho$ is geometric, pure in terms of $\Frob_v$ of an integral weight $w\ge0$, and automorphic.
If all constituents have weight $w$, the partial $L$-function of $\rho$, with its pole removed, has no zero with $\Re s>\tfrac w2$ off the line $\Re s=\tfrac{w+1}2$. In general this holds with the greatest weight for $w$.
For a $\rho$ that is pure and geometric, or pure with integral Frobenius polynomials over one number field, the source also gives a completed $L$-function with the true Euler factors at the places not above $\ell$, its functional equation, and the location of all its zeros.

\terms{Geometric and arithmetic representations, Section~\ref{ss:galaut-stmt}; the exact clauses, \hyperref[st:mot-purity]{Section~\ref*{sec:motives}}.}

\outline
\begin{steps}
\item \emph{Weights.} The trace bound implies that each composition factor of $\rho$ has one weight, and the least possible $\theta$ is half the greatest weight. We read this part as a statement. \hyperref[st:mot-purity]{[\S\ref*{sec:motives}, Purity and RH]}
\item \emph{A curve made from $\rho$.} For $\rho$ pure with integral Frobenius polynomials the source builds a curve, in the sense of its model, from $\rho$ itself, with no automorphic form. Certain polynomials in the prime sums of $L(s,\rho)$ are ranks of bundles on powers of this curve, hence not negative. \go{ss:galaut-rh}
\item \emph{From positivity to zeros.} Positivity shows that the prime sums are sums over real ordinates $\gamma$ with integral multiplicities. So the partial $L$-function continues to $\Re s>0$, in the unitary normalization, with its zeros on the line. \go{ss:galaut-rh}
\item \emph{Completion.} If $\rho$ is pure as in Step 2, the dual of its semisimplification is arithmetic in the sense of \num{13}, which is stated for the geometric Frobenius. So by \num{13} and \num{10} this dual matches an isobaric sum. It remains to compare the Euler factors at the bad places, defined through inertia invariants, and to apply \num{4}. \gostep{st:mot-2}{sec:motives}{2}
\end{steps}

\statementhead{st:7}{Maass forms of eigenvalue one quarter}{eigenvalue\_one\_quarter\_implies\_artin}
A Maass form with $\lambda=\tfrac14$ comes from an even two-dimensional representation of a finite Galois group, and its Hecke eigenvalues are algebraic.

\stated Let $f$ be a nonzero weight-zero Maass cusp form for $\Gamma_0(N)$ with character $\chi$ and $\lambda=\tfrac14$, an eigenfunction of $T_p$ for all $p\nmid N$.
There is an irreducible $r\colon G_\Q\to\GL_2(\C)$ with finite image, unique up to conjugacy, whose $L$-function is that of the newform attached to $f$.
Its conductor is the level of the newform, $\det r=\chi$, and complex conjugation acts by $+1$ or $-1$ according to the parity of the newform. Every such $r$ with $\det r(c)=1$ occurs.
If $f$ is an eigenfunction of all $T_n$, the eigenvalues are algebraic, and those of $T_p$ with $p\nmid N$ are algebraic integers.
There is a version over every number field.

\terms{Maass forms and their adelic counterparts, Section~\ref{ss:forms}; Artin type, Section~\ref{ss:artin-stmt}.}

\outline
\begin{steps}
\item \emph{What $\lambda=\tfrac14$ means.} The two exponents at infinity are $0$, so the archimedean parameter of $f$ has finite image. The task is to extend this from the infinite place to the whole representation $\rho_f$ of $L_\Q$ given by \num{2}. \go{ss:artin-stmt}
\item \emph{Finitely many traces.} By Step 1 the factor $\R$ of $L_\Q$ acts trivially. For such representations the source has a theorem that, at almost every $p$, the numbers $\tr\rho_f(\mathrm{Fr}_p)$ are algebraic integers in one number field. A purity argument shows that all their conjugates have absolute value at most $2$. There are only finitely many such numbers. \gostep{st:artin-3}{sec:artin}{3}
\item \emph{Finite image.} By equidistribution the trace takes only these values on the whole group, so the value $2$ is isolated. A unitary $2\times2$ matrix of trace $2$ is the identity. Hence the kernel is open. The quotient of $L_\Q$ by the factor $\R$ is compact, so the image is finite, and $\rho_f$ comes from $G_\Q$. \gostep{st:artin-3}{sec:artin}{3}
\item \emph{Level and converse.} The newform and the comparison at every place identify the conductor and the sign at infinity. The converse is Artin's conjecture, \num{5}. \gostep{st:artin-3}{sec:artin}{3}
\item \emph{Integrality.} Forms whose normalized Fourier coefficients lie in a cyclotomic ring of integers span the eigenspace. So the coefficients of an eigenform generate a finitely generated module which $T_n$ preserves, and its eigenvalue is integral. \gostep{st:artin-4}{sec:artin}{4}
\end{steps}

\statementhead{st:8}{Cusp forms correspond to irreducible representations}{cusp\_forms\_equiv\_irreducible\_representations}
The correspondence of \num{2} goes both ways, so that unitary isobaric sums on all $\GL_n$ and unitary representations of the group are the same thing; and the group is essentially unique.

\stated A family of $n$-tuples, one at almost every place of $F$, consists of the eigenvalues of $\rho(\mathrm{Fr}_v)$ for a continuous unitary representation $\rho$ of $L_F$ if and only if it consists of the Satake parameters of a unitary isobaric sum. Irreducible representations correspond to cuspidal ones.
The source also lists axioms for such a group over $\Q$. The compact parts of two groups that satisfy them become isomorphic, compatibly with Frobenius elements and with the maps to $G_\Q$, after dividing each by a certain closed subgroup $\mathrm{Flat}$ of the centre of its identity component.
Over other fields a weaker relation is stated.

\terms{Represented and automorphic families, Section~\ref{ss:group-statements}; the subgroup $\mathrm{Flat}$, Section~\ref{ss:group-unique}.}

\outline
\begin{steps}
\item \emph{From forms to representations.} This is \num{2}.
\item \emph{From representations to forms.} Over $\Q$ this is the converse theorem in Step 3 of \num{2}. \go{ss:group-converse}
\item \emph{All number fields.} Both directions pass from $\Q$ to $F$ by induction and base change. A cuspidal family is not a sum of two others, by strong multiplicity one, so irreducible corresponds to cuspidal. \go{ss:group-descent}
\item \emph{Uniqueness.} Two such groups have the same irreducible characters on Frobenius elements, because both sets are the set of cusp forms. The source deduces how far this determines the group. We read these statements and not their proofs. \go{ss:group-unique}
\end{steps}

\statementhead{st:9}{Functoriality for general linear groups}{functoriality\_all\_representations}
Every representation of the $L$-group of a product of general linear groups gives a lift of automorphic forms. Symmetric powers, exterior powers and tensor products of cusp forms are therefore automorphic.

\stated Let $G=\prod_i\Res_{K_i/F}\GL_{n_i}$, let $f_i$ be a unitary isobaric sum on $\GL_{n_i}(\A_{K_i})$, and let $r\colon\LG\to\GL_m(\C)$ be a holomorphic representation.
There is a unique isobaric sum on $\GL_m(\A_F)$ whose local parameter at \emph{every} place is $r$ composed with that of $(f_i)$. Real twists of the $f_i$ are allowed.
Without such twists $(f_i)$ has a global parameter $\varphi$ from $L_F$ to the compact form of $\LG$. If $r$ is unitary there, the lift is cuspidal if and only if $r\circ\varphi$ is irreducible.

\terms{$L$-groups and local parameters, Section~\ref{ss:lifts-stmt}; the group $L_F$, Section~\ref{ss:group-statements}.}

\outline
\begin{steps}
\item \emph{A global parameter.} By \num{8} each $f_i$ is a representation of $L_{K_i}$. By Shapiro's lemma they combine to one homomorphism $\varphi$ from $L_F$ to the compact form of $\LG$. \gostep{st:lifts-1}{sec:lifts}{1}
\item \emph{Compose.} For unitary $r$, the composite $r\circ\varphi$ is a representation of $L_F$. By \num{8} it comes from an isobaric sum, at almost all places. \gostep{st:lifts-1}{sec:lifts}{1}
\item \emph{Every place.} A theorem on local and global compatibility upgrades the match to all places, finite and archimedean. \gostep{st:lifts-1}{sec:lifts}{1}
\item \emph{Holomorphic $r$ and real twists.} Restricted to the compact form times a central one-parameter subgroup, $r$ splits into unitary blocks with real exponents. Each block is lifted by Steps 1 to 3 and then twisted. \gostep{st:lifts-3}{sec:lifts}{3}
\item \emph{Cuspidality and poles.} Irreducibility of $r\circ\varphi$ and the multiplicities of one-dimensional constituents are read from Rankin--Selberg theory and \num{4}. \gostep{st:lifts-2}{sec:lifts}{2}
\end{steps}

\statementhead{st:10}{Geometric Galois representations are automorphic}{galois\_to\_automorphic}
Every geometric $\ell$-adic Galois representation of a number field comes from an automorphic form. No assumption is made on regularity, on duality, or on the reduction modulo $\ell$.

\stated Let $\rho\colon G_F\to\GL_n(\Qbar_\ell)$ be continuous and geometric, and fix $\iota\colon\Qbar_\ell\cong\C$. There is a unique $L$-algebraic isobaric sum $\psi$ on $\GL_n(\A_F)$ that matches the semisimplification of $\rho$ at almost all places, with local comparisons at every place.
It is cuspidal if and only if $\rho$ is irreducible, and then $\rho$ is pure.

\terms{Geometric, arithmetic and $L$-algebraic, Section~\ref{ss:galaut-stmt}; de Rham and Hodge--Tate weights, Sections~\ref{sec:autgal} and~\ref{ss:loc-rings}.}

\outline Let $\rho$ be irreducible.
\begin{steps}
\item \emph{Reduce to arithmetic representations.} After a twist by a power of the cyclotomic character, the Frobenius traces outside a sparse set of primes are algebraic integers of moderate size in one number field. This uses the finite approximations of \num{15}. The source deduces that the twist is arithmetic in the sense of \num{13}, and in particular pure. From now on let $\rho$ be arithmetic. \go{ss:galaut-arith}
\item \emph{The Riemann hypothesis comes first.} Take $F=\Q$. The $L$-function of $\rho$ has its zeros on the critical line, by Steps 2 and 3 of \num{6}. The same argument applies to the twists of $\rho$ by the cusp forms, over an auxiliary CM field $L$, which have Galois representations. \go{ss:galaut-rh}\,\go{ss:galaut-converse}
\item \emph{Zeros on a line bound a function.} Over such zeros the Hadamard products at $s$ and $1-\bar s$ have comparable size. This replaces the functional equation and bounds every twist, uniformly in the family. \go{ss:galaut-converse}
\item \emph{A converse theorem.} The source has a converse theorem that asks only for such cancellation in the twists, not for functional equations. So $\rho|_{G_L}$ is automorphic, and comparing two choices of $L$ brings this down to $\Q$. \go{ss:galaut-converse}
\item \emph{From $\Q$ to $F$.} Induce $\rho$ to $\Q$, apply the previous steps, and base change back to $F$. The inner products of $\rho$ with the resulting cusp forms are integers with sum at least $1$, so one of them is positive. Then $\rho$ and that form agree in mean square, and comparing them over extensions of $F$ gives agreement at all good places. \go{ss:galaut-descent}
\item \emph{Ramified places.} Twisting by characters separates the places above one prime and gives the traces of the local Weil groups. Purity and temperedness then determine $N$. \gostep{st:ag-5}{sec:autgal}{5}
\end{steps}

\statementhead{st:11}{The Riemann hypothesis for lifts, and the Sato--Tate law}{riemann\_hypothesis\_automorphic\_and\_sato\_tate}
All the $L$-functions $L(s,\pi,r)$ that Langlands attached to $\pi$ satisfy the Riemann hypothesis. The Satake parameters of a cusp form are equidistributed in a compact group determined by the form, with square-root cancellation for each character.

\stated Let $(f_i)$, $r$ and $\varphi$ be as in \num{9}, without real twists and with $r$ unitary on the compact form. The completed function $\Lambda(s,(f_i),r)$ satisfies its functional equation, has poles only at $i\tau$ and $1+i\tau$ for the powers $|\cdot|^{-i\tau}$ contained in $r\circ\varphi$, and once these are removed vanishes only on $\Re s=\tfrac12$.
For a cusp form $\pi$ whose central character is trivial on the positive reals, let $H$ be the closure of $\varphi(L_F)$ in $\U(n)$. Then for every nontrivial irreducible character $\chi$ of $H$
\begin{equation}\label{eq:intro-ST}
\sum_{q_v\le x}\chi\bigl(\varphi(\mathrm{Fr}_v)\bigr)\log q_v=O_\chi\bigl(\sqrt x\,\log^2x\bigr),
\end{equation}
and the conjugacy classes of the $\varphi(\mathrm{Fr}_v)$ are equidistributed in $H$.
There are joint versions for several forms.

The source states the law also in Serre's form, for Galois representations.
Let $\rho$ be a geometric representation of $G_F$, for instance the cohomology of a smooth projective variety in one degree, and divide each eigenvalue of Frobenius by its absolute value.
The conjugacy classes obtained are equidistributed in a compact group that is constructed from $\rho$ alone (Theorem~\ref{thm:st-galois}).
No remainder is stated in this form.

\terms{$L(s,\pi,r)$, normalized forms and the group $H$, Section~\ref{ss:lifts-stmt}.}

\outline
\begin{steps}
\item \emph{The Riemann hypothesis is inherited.} By \num{9} the function $L(s,(f_i),r)$ is the standard $L$-function of an isobaric sum on $\GL_m$, with all local factors. Now apply \num{4}. \gostep{st:lifts-1}{sec:lifts}{1}
\item \emph{Prime sums.} Let $r$ be a representation of $H$. By \num{8}, $r\circ\varphi$ comes from an isobaric sum, and the explicit formula for it gives the sum of $\tr r(\varphi(\mathrm{Fr}_v))\log q_v$ with remainder $O_r(\sqrt x\log^2x)$. Its main terms come from poles on $\Re s=1$. \gostep{st:lifts-4}{sec:lifts}{4}
\item \emph{No poles for nontrivial characters.} If $r$ is irreducible and nontrivial, this sum is cuspidal, and has a pole only if $r\circ\varphi$ is a power $|\cdot|^{-i\tau}$. Here $\tau\ne0$, as $r$ is nontrivial, and the normalization of $\pi$ excludes this: it makes the means of the traces converge, while a twist would make them oscillate. \gostep{st:lifts-4}{sec:lifts}{4}
\item \emph{Weyl's criterion.} By the theorem of Peter and Weyl, cancellation for each nontrivial character is equidistribution in $H$. \gostep{st:lifts-4}{sec:lifts}{4}
\end{steps}

\statementhead{st:12}{Galois representations of automorphic forms}{automorphic\_to\_galois}
Every algebraic automorphic form on $\GL_n$ has $\ell$-adic Galois representations, compatible with the local Langlands correspondence at every place, including those above $\ell$.

\stated Let $\pi$ be an $L$-algebraic isobaric representation of $\GL_n(\A_F)$, and fix $\iota\colon\Qbar_\ell\cong\C$. Up to isomorphism there is a unique semisimple geometric $\rho_{\pi,\ell}\colon G_F\to\GL_n(\Qbar_\ell)$ whose geometric Frobenius at almost every $v$ has eigenvalues $\alpha_\pi(v,1),\dots,\alpha_\pi(v,n)$.
It is irreducible if and only if $\pi$ is cuspidal, and it matches $\pi$ at every finite place, including the operator $N$, already before Frobenius semisimplification.
Further clauses concern the independence of $\ell$ and the action of $\Aut(\C)$ on algebraic forms.

\terms{$L$-algebraic representations and Hodge--Tate weights, the opening of Section~\ref{sec:autgal}; Weil--Deligne representations above $\ell$, Section~\ref{ss:loc-rings}.}

\outline Let $\pi$ be cuspidal.
\begin{steps}
\item \emph{Integral Frobenius polynomials.} Write $\pi=\pi_0\otimes|\det|^x$ with $\pi_0$ unitary, with parameters $\alpha_j$ at $v$. Since $\pi$ is $L$-algebraic and $\pi_0$ is tempered, by \num{3}, there is an integer $w$ with $x+w/2\in\Z$ for which the polynomials $\prod_j(T-q_v^{w/2}\alpha_j)$ are candidates for Frobenius polynomials. Starting from the representation $\rho_{\pi_0}$ of \num{2}, the source proves that they are integral over one number field and pure. \gostep{st:ag-1}{sec:autgal}{1}
\item \emph{A continuous representation.} From characters of finite covers the source obtains a continuous $\ell$-adic character of $G_F$ with these Frobenius polynomials, and hence a semisimple representation $R$. \gostep{st:ag-1}{sec:autgal}{1}
\item \emph{Irreducibility.} The argument of \num{10} for arithmetic representations, which does not depend on \num{12}, writes the system of $R$ as a sum of $d$ cusp forms, and shows that $R$ is irreducible if $d=1$. By Rankin--Selberg theory the self-pairing of $\pi_0$ is $1$, while that of the sum is at least $d$. So $d=1$. \gostep{st:ag-2}{sec:autgal}{2}
\item \emph{De Rham above $\ell$.} This is the criterion \num{13}. An integral twist of $R$ is then $\rho_{\pi,\ell}$. \gostep{st:ag-3}{sec:autgal}{3}
\item \emph{Every place.} The construction of \num{10} for a geometric representation, applied to $\rho_{\pi,\ell}$, gives a cusp form with the local comparisons, and this form is $\pi$ by strong multiplicity one. Twists determine the local traces. Purity on one side and temperedness on the other determine $N$. \gostep{st:ag-4}{sec:autgal}{4}\,\gostep{st:ag-5}{sec:autgal}{5}
\end{steps}

\statementhead{st:13}{Arithmetic representations are de Rham}{arithmetic\_representations\_de\_rham}
The behaviour of Frobenius at almost all primes away from $\ell$ forces the condition of $p$-adic Hodge theory at $\ell$. With \num{10} and \num{12} this gives the Fontaine--Mazur equivalences.

\stated Let $\rho$ be continuous, semisimple and \emph{arithmetic}: at almost every $v$ it is unramified, the characteristic polynomial of geometric Frobenius has integral coefficients in one number field, and all conjugates of its roots have absolute value $q_v^{w/2}$, for one integer $w\ge0$. Then $\rho$ is de Rham at every place above $\ell$.
For a continuous semisimple $\rho$ the following are equivalent: it is geometric; it matches an $L$-algebraic isobaric sum; each constituent is arithmetic after a twist by a power of the cyclotomic character.

\terms{Section~\ref{ss:galaut-stmt}; Fontaine's rings, Section~\ref{ss:loc-rings}.}

\outline Suppose that $\rho$ is arithmetic and not de Rham.
\begin{steps}
\item \emph{A pole of high order.} One may take $F=\Q$. By Sen's theory some power series with coefficients made from the periods of $\rho$ has, at the first coefficient where divisibility by a power of the uniformizer $t$ of $\BdR$ fails, a deficit as large as one likes. \go{ss:galaut-derham}
\item \emph{A congruence with a sharp range.} From it one obtains two matrices depending on $g\in G_{\Ql}$. They are congruent modulo a high power of $\ell$ when $g$ is very close to the kernel of the cyclotomic character, and they are far from congruent when $g$ is a little further away. \go{ss:galaut-derham}
\item \emph{One number, two estimates.} The curve attached to $\rho$ in \num{6} gives an intersection number that measures the solutions of the congruence. Purity in all complex embeddings bounds it from below at the near elements, with loss $C$. The failed congruence bounds it from above at the far elements, with loss $C+1$. \go{ss:galaut-derham}
\item \emph{Contradiction.} For some near and some far element the source shows that the first number is at most the second, up to a negligible amount. The gap between $C$ and $C+1$ is not negligible, so both estimates cannot hold. \go{ss:galaut-derham}
\item \emph{The equivalences.} They follow by combining this with \num{10} and \num{12}. \hyperref[st:gal-equiv]{[\S\ref*{ss:galaut-derham}, end]}
\end{steps}

\statementhead{st:14}{The weight--monodromy conjecture}{weight\_monodromy\_theorem}
For a smooth proper variety over a $p$-adic field, possibly with bad reduction, the absolute values of Frobenius on cohomology are governed by the monodromy operator, as Deligne conjectured.

\stated Let $K$ be a finite extension of $\Qp$, let $X/K$ be smooth and proper of pure dimension, and let $\ell\ne p$. Let $N$ be the monodromy operator on $H^i_{\text{\normalfont\'et}}(X_{\overline K},\Qbar_\ell)$. On the $j$-th graded piece of the filtration defined by $N$ and centred at $0$, the eigenvalues of geometric Frobenius have absolute value $q^{(i+j)/2}$.
There is a corresponding statement for $\ell=p$, and one for the local components of global geometric representations that are irreducible or pure, and of arithmetic representations that are semisimple or de Rham.

\terms{The monodromy filtration, Theorem~\ref{thm:cohwm}; the squaring lemma, Section~\ref{ss:deligne}.}

\outline
\begin{steps}
\item \emph{Go to a number field.} For projective $X$ and $\ell\ne p$, local constancy in families identifies the local cohomology with that of a variety over a number field, at one of its completions. \gostep{st:mot-3}{sec:motives}{3}
\item \emph{A bound on inertia invariants.} For a global representation that is pure of weight $w$ at good primes, the eigenvalues of Frobenius on the inertia invariants at a bad prime satisfy $|\lambda|^2\le q^{w}$. This is the arithmetic input. \gostep{st:mot-3}{sec:motives}{3}
\item \emph{Square.} If $N^av\ne0=N^{a+1}v$ and Frobenius acts on $v$ by $\lambda$, then $\sum_i(-1)^iN^iv\otimes N^{a-i}v$ is killed by the monodromy operator of the tensor square, and Frobenius acts on it by $q^{-a}\lambda^2$. After a finite extension of the local field it is invariant under inertia. The bound of Step 2, in weight $2w$, gives $|\lambda|^2\le q^{w+a}$. \go{ss:deligne}\,\gostep{st:mot-3}{sec:motives}{3}
\item \emph{Dualize.} The dual representation gives the opposite inequality, and Deligne's linear algebra gives the theorem. \gostep{st:mot-3}{sec:motives}{3}
\item \emph{Other cases.} For $\ell=p$ there is a separate argument with periods. A proper $X$ is reduced to a projective one, whose cohomology contains that of $X$ as a direct summand. \gostep{st:mot-3}{sec:motives}{3}\,\gostep{st:mot-1}{sec:motives}{1}
\end{steps}

\statementhead{st:15}{Finite inertia at $\ell$ implies finite image}{artin\_type\_implies\_artin}
An $\ell$-adic Galois representation that is as simple as possible at the primes above $\ell$ has finite image. This is the weight-zero case of the Fontaine--Mazur conjecture.

\stated Let $\rho\colon G_F\to\GL_n(\Qbar_\ell)$ be continuous and ramified at finitely many places only, and suppose that the inertia groups above $\ell$ have finite image. Then $\rho$ has finite image.
The local condition is equivalent to being Hodge--Tate, or de Rham, with all weights zero.
On the automorphic side, the unitary isobaric sums on $\GL_n(\A_F)$ with trivial infinitesimal behaviour at infinity, those \emph{of Artin type}, correspond to the complex representations of $G_F$ with finite image.

\terms{Artin type, Section~\ref{ss:artin-stmt}; Hodge--Tate weights, Section~\ref{sec:autgal}.}

\outline
\begin{steps}
\item \emph{Bounded ramification.} Since inertia above $\ell$ acts through a finite group, the root discriminants of the fields cut out by $\rho$ modulo $\ell^m$ are bounded independently of $m$. \gostep{st:artin-1}{sec:artin}{1}
\item \emph{Finitely many traces.} The model supplies finite approximations whose quality depends on a field only through its ramified primes and its root discriminant. From these the source deduces that the representations over $\Z_\ell$ built from $\rho$ by induction to $\Q$ and similar operations, if they have determinant one and rank prime to $\ell$, have only finitely many Frobenius traces, and hence, by Chebotarev's theorem, finitely many traces. \gostep{st:artin-1}{sec:artin}{1}
\item \emph{Unipotence.} So these traces are constant near the identity. Let $\sigma$ be one of the representations built from $\rho$, and $\delta$ its determinant. Applied to $\sigma\oplus\delta^{-1}$ and to $\delta\oplus\delta^{-1}$, with trivial summands added if needed, this shows that on an open subgroup $\delta=1$ and $\tr\sigma$ is constant. Then every element there is unipotent. \gostep{st:artin-1}{sec:artin}{1}
\item \emph{No unipotent image.} A nontrivial unipotent action would give a nonzero additive character of an open subgroup. Exponentiating a small multiple of it and repeating Step 3 shows that there is none. So the kernel of $\rho$ is open. \gostep{st:artin-1}{sec:artin}{1}
\item \emph{Artin type.} A unitary representation of $L_F$ that is trivial on the archimedean subgroups $\C^\times$ factors through a finite Galois group. With \num{8} this gives the correspondence. \gostep{st:artin-2}{sec:artin}{2}
\end{steps}

\statementhead{st:16}{Weight one and abelian varieties}{weights\_zero\_one\_iff\_abelian\_varieties}
The $\ell$-adic representations whose Frobenius eigenvalues look like those of an abelian variety do come from abelian varieties.

\stated Let $\rho$ be a continuous $\Qbar_\ell$-representation of $G_F$. It is a sum of constituents of Tate modules $V_\ell(A)$ of simple abelian varieties $A/F$ if and only if it is semisimple and, at almost all $v$, is unramified and the characteristic polynomial of the arithmetic Frobenius is integral over one number field, with all conjugates of its roots of absolute value $\sqrt{q_v}$. Nothing is assumed at $\ell$.
An irreducible geometric representation with Hodge--Tate weights in $\{0,1\}$ is the dual of such a constituent, or has finite image, or has finite image after a twist by the cyclotomic character.
On the automorphic side, simple abelian varieties together with an embedding of the centre of their endomorphism algebra correspond, up to isogeny, to the cusp forms with infinitesimal characters made of $\tfrac12$ and $-\tfrac12$, and $L(A,s)$ is a product of the functions $L(s-\tfrac12,\pi_i)$ for such forms $\pi_i$.

\terms{Tate modules and constituents, the opening of Section~\ref{sec:abvar}; the shtuka of a representation, \gostep{st:ab-2}{sec:abvar}{2} and entry \num{26}.}

\outline For Tate modules the Frobenius property is Weil's theorem, and semisimplicity is Faltings's. For the converse:
\begin{steps}
\item \emph{A first case.} Take $\ell=2$ and rational integral traces. It is enough to embed $\rho$, on an open subgroup, in the Tate module of some abelian variety. \gostep{st:ab-1}{sec:abvar}{1}
\item \emph{A notion of size.} Tensor $\rho$ with the Tate module of a reference abelian variety. The shtuka of the result says when an element of the algebra generated by the Galois group is small, at each scale $s$. Frobenius at $p$ compares scale $ps$ with scale $s$. One may think of the small elements fixed by Frobenius as homomorphisms from the reference variety to the one sought. \gostep{st:ab-2}{sec:abvar}{2}\,\gostep{st:ab-3}{sec:abvar}{3}
\item \emph{Local varieties.} At suitable primes $p$ there are enough small Frobenius-fixed vectors to span a lattice, and a positivity theorem gives a polarization. This is the data of an ordinary abelian variety over a finite field. Its canonical lift is a point of small height on a Siegel modular variety. \gostep{st:ab-3}{sec:abvar}{3}
\item \emph{One global variety.} A gluing theorem produces one point over a number field whose Galois action agrees with $\rho$ to very high $\ell$-adic precision. An effective isogeny estimate turns approximate agreement into exact agreement, first up to scalars and then for $\rho$ itself, on an open subgroup. \gostep{st:ab-4}{sec:abvar}{4}
\item \emph{All $\ell$ and all coefficients.} Faltings's theorems turn Step 4 into a classification of compatible systems of weight one, and so match abelian varieties with cusp forms. By the reciprocity theorems \num{10} and \num{13} a single $\rho$, at any $\ell$, gives such cusp forms, and Chebotarev's theorem identifies $\rho$. \gostep{st:ab-5}{sec:abvar}{5}
\end{steps}

\statementhead{st:17}{The Hasse--Weil conjecture}{hasse\_weil\_smooth\_proper}
The $L$-functions of the cohomology of a smooth proper variety over a number field are automorphic, continue to the whole plane with a functional equation, and satisfy the Riemann hypothesis.

\stated Let $X/F$ be smooth and proper of pure dimension, and let $H^i$ be its $\ell$-adic cohomology in degree $i$. There is an isobaric sum on $\GL_b(\A_F)$, $b=\dim H^i$, that matches $H^i$, after semisimplification of Frobenius, at every place and for every $\ell$.
The Euler factor at $v$, defined for any $\ell$ prime to $v$ by Frobenius on inertia invariants, has integral coefficients that do not depend on $\ell$.
With Serre's Gamma factors and the conductor, the completed function is entire after its poles are removed, satisfies a functional equation under $s\mapsto i+1-s$, and vanishes only on $\Re s=(i+1)/2$.
Further clauses treat projectors, a category of motives, and schemes of finite type.

\terms{Weights and Serre's factors, Theorem~\ref{thm:coh}; motives, Section~\ref{ss:mot-category}.}

\outline
\begin{steps}
\item \emph{Good primes.} At primes of good reduction Frobenius acts on $H^i$ with eigenvalues of absolute value $q_v^{i/2}$. The source has its own proof of this theorem of Deligne, from exponential sums, hyperplane sections and powers of the variety. \gostep{st:mot-1}{sec:motives}{1}
\item \emph{Automorphy.} By $p$-adic Hodge theory $H^i$ is de Rham above $\ell$, hence geometric, and by Step 1 it is pure. The automorphic sum is then given by \num{10}. \hyperref[st:mot-geom]{[\S\ref*{sec:motives}, The geometric argument]}
\item \emph{Bad primes.} Weight--monodromy (\num{14}) bounds the roots of the Euler factors. The factors are shown to be independent of $\ell$ and to be those of the automorphic sum. \gostep{st:mot-2}{sec:motives}{2}\,\hyperref[st:mot-geom]{[\S\ref*{sec:motives}, The geometric argument]}
\item \emph{Zeros.} The completed function at $s$ is that of a unitary twist of the automorphic sum at $s-i/2$. Now apply \num{4} to the twist. \hyperref[st:mot-geom]{[\S\ref*{sec:motives}, The geometric argument]}
\item \emph{Pieces cut out by correspondences.} The absolute values of Step 1 separate the degrees $i$ in the Lefschetz trace of a correspondence. This gives characteristic polynomials independent of $\ell$ for motives, and Steps 2 to 4 apply to them. \gostep{st:mot-4}{sec:motives}{4}\,\gostep{st:mot-5}{sec:motives}{5}
\end{steps}

\statementhead{st:18}{Grothendieck's section conjecture}{section\_conjecture\_theorem}
The rational points of a curve of genus at least two over a number field can be read off from its arithmetic fundamental group.

\stated Let $X$ be a smooth proper geometrically connected curve of genus at least $2$ over a number field $K$. Each $x\in X(K)$ defines a continuous splitting $s_x$ of $\pi_1(X)\to G_K$, up to conjugation by the geometric fundamental group. The map $x\mapsto s_x$ is a bijection from $X(K)$ to the set of classes of continuous splittings.
There is a version for open hyperbolic curves, in which the sections that come from the missing points are set apart, and a birational version.
The declaration also contains many further clauses on reciprocity for fundamental groups of curves, which we do not treat.

\terms{Fundamental groups, sections and cuspidal sections, Section~\ref{ss:sec-stmt}.}

\outline Let $s$ be a splitting. The propositions behind Steps 2 and 3 are themselves open in the literature.
\begin{steps}
\item \emph{Remove the point before it is known.} The curves $X\setminus\{x\}$, for varying $x$, form a family over $X$. Pulling back its fundamental group along $s$ gives a group $E_s$ that looks like $\pi_1$ of a punctured curve. \go{ss:sec-spine}
\item \emph{Local points.} At almost all places $v$ the $p$-adic form of the conjecture, for good reduction, shows that $s$ comes from a point over $K_v$. So $E_s$ is the group of a punctured curve locally. \go{ss:sec-local}
\item \emph{A global curve.} By Step 2 and Weil's theorem, the homology of the open subgroups of the geometric part of $E_s$, with the cusps filled in, has pure Frobenius polynomials of weight one. By \num{16} it comes, after semisimplification, from abelian varieties, and so by Faltings's theorems its traces are traces of correspondences on curves. A second proposition recognizes from this that $E_s$ is $\pi_1(Y\setminus\{y\})$ for a curve $Y/K$ and $y\in Y(K)$. \go{ss:sec-global}
\item \emph{Recover the point.} The natural map $E_s\to\pi_1(X)$ comes from a map of curves $Y\setminus\{y\}\to X$, by a theorem of Mochizuki. As $X$ is proper, this map extends to $Y$, and it sends $y$ to the point $x$ with $s=s_x$. \go{ss:sec-point}
\end{steps}

\statementhead{st:19}{The p-curvature conjecture}{p\_curvature\_theorem}
A linear differential equation has a full set of algebraic solutions if and only if it has a full set of solutions modulo $p$ for almost all primes $p$.

\stated Let $(E,\nabla)$ be a vector bundle with integrable connection on a smooth integral variety $X$ over a field of characteristic zero. It becomes trivial on a finite \'etale cover of $X$ if and only if its $p$-curvature vanishes for almost all $p$.
More generally, the Lie algebra of the differential Galois group is the smallest algebraic Lie algebra that contains the $p$-curvatures for almost all $p$. This is the form due to Katz.

\terms{$p$-curvature and the differential Galois group, Section~\ref{ss:pcurv-stmt}.}

\outline
\begin{steps}
\item \emph{Reductions.} Katz's form follows from Grothendieck's by linear algebra. For the latter one may take an irreducible system on the line over a number field. By a theorem of Katz its singularities are regular with rational exponents. \go{ss:pcurv-red}
\item \emph{The monodromy is algebraic.} In a suitable basis the monodromy matrices have algebraic entries. This is a transcendence argument: otherwise there would be more linear forms with small values than a zero estimate allows. \go{ss:pcurv-monodromy}
\item \emph{Frobenius.} The source constructs further systems, which play the part of the Galois conjugates of the given one. For infinitely many $p$ all of them carry overconvergent Frobenius matrices, as if the equation came from the periods of a family of varieties. \go{ss:pcurv-frob}
\item \emph{Roots of unity.} Suitable ratios of eigenvalues of these matrices are algebraic integers of bounded degree, all of whose conjugates have absolute value one. By Kronecker's theorem they are roots of unity, of order dividing an integer independent of $p$. \go{ss:pcurv-kronecker}
\item \emph{An auxiliary function.} As in Stepanov's method, a polynomial in $x$, $x^Q$ and the solutions is made to vanish to high order at the points over the field with $Q$ elements. If the solutions were transcendental it would vanish more often than its degree allows. So they are algebraic. \go{ss:pcurv-stepanov}
\end{steps}

\bigskip
\stmtgroup{Five restatements}
These five declarations have no proofs of their own. Each repeats earlier ones under a shorter name.

\statementhead{st:20}{Ramanujan}{ramanujan}
This is \num{3} under another name.

\statementhead{st:21}{The Riemann hypothesis for motives}{riemannForMotives}
This is the conjunction of \num{6}, \num{10} and \num{17}: geometric Galois representations, in particular the cohomology of smooth proper varieties over number fields, are automorphic, and the zeros of the completed $L$-function of a piece that is pure of weight $w$ lie on $\Re s=(w+1)/2$. The logical flow is purity (\num{6}, and Step 1 of \num{17}), automorphy (\num{10}), and the Riemann hypothesis for the automorphic side (\num{4}).

\statementhead{st:22}{Automorphy of motives}{automorphyOfMotives}
This is the conjunction of \num{10} and \num{17}: everything that is cut out by algebraic correspondences in the cohomology of a smooth projective variety over a number field has an automorphic $L$-function.

\statementhead{st:23}{The grand Riemann hypothesis}{grandRiemann}
This is the conjunction of \num{4} and \num{11}: the standard and Rankin--Selberg $L$-functions, and then all $L(s,\pi,r)$ as in \num{11}, together with the Sato--Tate law. The second part follows from the first because of functoriality, \num{9}.

\statementhead{st:24}{Eigenvalue one quarter}{eigenvalueOneQuarter}
This is the conjunction of \num{7} and \num{15}. Both infer finite image from the simplest local behaviour: for Maass forms this is $\lambda=\tfrac14$, at infinity, and for $\ell$-adic representations it is that all Hodge--Tate weights are zero, at every place above $\ell$.

\bigskip
\stmtgroup{Three declarations about definitions}
The source calls these definitions. Each in fact asserts that certain objects exist and have certain properties.

\statementhead{st:25}{Points and zeros}{points\_are\_zeros\_definition}
In the source's model, points of the curve $y^2=x^3-x$ span a Hilbert space on which a flow acts. In the simplest case the frequencies of the flow are ordinates of zeros of $\zeta$; over a cover, zeros of other $L$-functions enter too.
The points live in the model; they are not rational points of an elliptic curve over a number field.

\stated Let $\Lambda(s)=\GammaR(s)\zeta(s)$. The classes of the points of $E\colon y^2=x^3-x$ over a suitable cover in the model span a dense subspace of a Hilbert space $H$ carrying a unitary representation of the group $Z$ of the model. On the points themselves an element of $Z$ of degree $X$ acts by $\sqrt X$ times its unitary operator.
For $s\in\C$ let $\operatorname{mult}_H(s)$ be the dimension of the space of vectors on which every element of $Z$ of degree $X$ acts, in this way, by $X^s$. Then, with the order taken to be $0$ at the poles of $\Lambda$,
\begin{equation}\label{eq:intro-points}
\operatorname{mult}_H(s)\le\ord_s\Lambda ,
\end{equation}
and similarly for $L$-functions of covers.
Equality holds if the base field $k$ of the model has characteristic zero and the model satisfies one further hypothesis, the hard-world hypothesis of Section~\ref{ss:points-stmt}. A model that satisfies it is shown to exist.

\terms{Points, heights and the space $H$, Section~\ref{ss:points-stmt}; the model, Section~\ref{sec:model}.}

\outline
\begin{steps}
\item \emph{The Hilbert space.} The canonical height gives a pairing on points, and an element of $Z$ of degree $X$ multiplies it by $X$. After division by $\sqrt X$ it acts unitarily. \gostep{st:points-1}{sec:points}{1}
\item \emph{A Hodge inequality.} By the Riemann hypothesis, for $\zeta$ and for the covers, all zeros lie on the line and so give unitary characters of the flow. Ranks on the square of the curve then give an inequality of the type of Castelnuovo and Severi between the action on $H$ and a sum over zeros. \gostep{st:points-2}{sec:points}{2}
\item \emph{Comparison.} Tested on an orthonormal basis of the part of $H$ belonging to $s$, the inequality gives \eqref{eq:intro-points}. \gostep{st:points-2}{sec:points}{2}
\item \emph{Equality.} Under the further hypothesis one constructs as many independent points as the order of the zero. A model of this kind is then exhibited. \gostep{st:points-3}{sec:points}{3}\,\gostep{st:points-4}{sec:points}{4}
\end{steps}

\statementhead{st:26}{The shtuka of a representation}{shtukas\_definition}
To an $\ell$-adic representation one attaches a family of filtrations, one for each scale $s>0$, on which Frobenius at $p$ acts by changing the scale by the factor $p$.
This is the tool behind \num{16}, and it is different from the numerical shtukas used in \num{4}.
The name is the source's, and here it is only an analogy: there is no vector bundle on a curve, and there are no legs or modifications (Table~\ref{tab:shtuka}).

\stated Let $\rho$ be a nonzero finite-dimensional continuous semisimple $\Ql$-representation of $G_F$, unramified almost everywhere, whose Frobenius traces are, at almost all $v$, rational integers bounded by $Cq_v^{\theta}$ with $\theta\ge0$, and let $O=\Z_\ell[\rho(G_F)]$. The shtuka of $\rho$ is a family $Z(s)$, $s>0$, of filtrations on the quotients $O/\ell^nO$, of low height. In characteristic $p$, at primes $p$ below a prime of $F$ of degree one, conjugation by $\rho(\Frob)$ identifies $Z(ps)$ with $Z(s)$ at negligible cost.
The declaration asserts that such shtukas exist, that the underlying construction satisfies an exact scaling identity after reduction, that a theorem of Lang's type gives spanning sets of Frobenius-fixed vectors, and that on certain $2$-adic algebras with an involution $d$, those that occur in \num{16}, the form $\tr(d(x)x)$ is nonnegative on the fixed vectors of size zero.
A last clause concerns the square of the curve of the model; we do not treat it.

\terms{\gostep{st:ab-2}{sec:abvar}{2}; the other uses of the word shtuka, Table~\ref{tab:shtuka} and Appendix~\ref{app:shtuka}.}

\outline
\begin{steps}
\item \emph{Average Frobenius lines.} For each precision $n$, take the lines spanned by the matrices $\rho(\Frob_v)$ inside $O/\ell^nO$, for $v$ in a window of primes. Combine them by a weighted average of Harder--Narasimhan type at scale $s$. \gostep{st:ab-2}{sec:abvar}{2}
\item \emph{Scaling.} In characteristic $p$, Frobenius moves the average at scale $ps$ to the one at scale $s$, exactly after reduction. \gostep{st:ab-2}{sec:abvar}{2}
\item \emph{Fixed vectors and positivity.} When the filtrations are stable between the scales $1$ and $p$, the vectors fixed by Frobenius and of controlled size span. In the setting of \num{16} the trace form is nonnegative on those of size zero, and this supplies the polarization. We read these as statements. \gostep{st:ab-3}{sec:abvar}{3}
\end{steps}

\statementhead{st:27}{Period rings}{periodRings}
Fontaine's rings, which translate $p$-adic Galois representations into linear algebra, exist and have their standard properties.

\stated The rings $\Bcris\subset\Bst\subset\BdR$ are constructed with their Galois action, with Frobenius on the first two, a monodromy operator on $\Bst$, and a filtration on $\BdR$.
Let $K$ be a finite extension of $\Qp$; representations of $G_K$ are continuous and finite-dimensional over $\Qbar_p$.
Crystalline representations are semistable, and semistable ones are de Rham. A de Rham representation becomes semistable over a finite extension and has a Weil--Deligne representation. The filtered module of a semistable representation is weakly admissible and determines the representation.

\terms{Section~\ref{ss:loc-rings}.}

\outline These are theorems of Fontaine, Berger and others. We read the source's statements and not its proofs, and give no outline.

\bigskip
\stmtgroup{Two theorems beyond $\GL_n$}

\statementhead{st:28}{Arthur's form of the Ramanujan conjecture}{arthurForm}
For every split group, the unramified part of the automorphic spectrum fails to be tempered only in the way Arthur predicted: through a homomorphism from $\SL_2$ to the dual group.

\stated Let $G$ be a split reductive group over $F$ and $v$ a finite place. Let $t$ be a Satake parameter that occurs in $L^2(G(\A_F)/G(F))$, discretely or not. In the adjoint group of the dual group
\begin{equation}\label{eq:intro-arthur}
t=t_0\cdot\varphi\bigl(\operatorname{diag}(q_v^{1/2},q_v^{-1/2})\bigr),
\end{equation}
where $\varphi$ is a homomorphism from $\SL_2(\C)$ and $t_0$ is unitary and commutes with its image; the central part of $t$ is unitary.
Conversely every unitary parameter occurs.
The theorem concerns one place at a time. It does not say that $\varphi$ is independent of $v$.

\terms{Arthur's form and the split unramified spectrum, Section~\ref{ss:arthur-stmt}.}

\outline
\begin{steps}
\item \emph{Forbidden values.} At a place with large residue field and deep ramification, a spectral parameter $t$ gives cycle classes on a moduli space of local shtukas. A Lefschetz-type vanishing theorem in characteristic $p$ then shows that near $t$ certain values of $|\tr V(\cdot)|^2$, for $V$ a representation of the dual group or a summand of one, cannot occur in the spectrum. They are dense beyond a threshold, which depends on $q$, on $G$ and on how nilpotent the solutions $X$ of $\operatorname{Ad}(t)X=qX$ are on $V$. \gostep{st:arthur-4}{sec:arthur}{4}
\item \emph{Traces are bounded.} On $G\times G$ keep $t$ in the first factor and vary a unitary parameter in the second. The pair stays in the spectrum, and the trace changes continuously by a factor that is not constant. If it were above the threshold it would pass through a forbidden value. \gostep{st:arthur-3}{sec:arthur}{3}
\item \emph{Large residue fields.} Base change to such places, of residue order $q_v^m$, replaces $t$ by $t^m$ and keeps the shape of the bound. \gostep{st:arthur-3}{sec:arthur}{3}
\item \emph{Only $\SL_2$ remains.} Apply the bound to all tensor powers of exterior powers and let $m\to\infty$. It shows that the absolute values of $t$ are those of an $\mathfrak{sl}_2$-triple whose nilpotent element $e$ satisfies $\operatorname{Ad}(t)e=q_ve$. This is \eqref{eq:intro-arthur}. \gostep{st:arthur-2}{sec:arthur}{2}
\item \emph{Converse.} Unitary parameters are obtained by parabolic induction from the split torus. \gostep{st:arthur-1}{sec:arthur}{1}
\end{steps}

\statementhead{st:29}{Generic components are tempered}{genericTempered}
For split groups, a local component that has a Whittaker model and a vector fixed by an Iwahori subgroup is tempered. This is the generalized Ramanujan conjecture for such components.

\stated Let $G$ and $v$ be as in \num{28}, and let $\pi$ be an irreducible unitary representation of $G(F_v)$ that is weakly contained in $L^2(G(\A_F)/G(F))$, is generic, and has a nonzero vector fixed by an Iwahori subgroup. Then $\pi$ is tempered.

\terms{Generic representations, Iwahori subgroups and weak containment, Section~\ref{ss:arthur-stmt}.}

\outline
\begin{steps}
\item \emph{A special vector.} Since $\pi$ is generic, a twist of it contains a vector on which the finite Hecke algebra acts by the sign character, as for the Steinberg representation. \gostep{st:arthur-5}{sec:arthur}{5}
\item \emph{Bound the Hecke operators.} The forbidden values of \num{28}, on a product of copies of $G$, bound the Kazhdan--Lusztig basis elements of the Iwahori--Hecke algebra on this vector. \gostep{st:arthur-5}{sec:arthur}{5}
\item \emph{Remove the constants.} Base change to growing residue fields removes the constant in this bound, and high powers of the operators remove the remaining power of $q$. So the eigenvalues of Bernstein's translation operators, for dominant coweights, have absolute value at most $1$. \gostep{st:arthur-5}{sec:arthur}{5}
\item \emph{Decay of matrix coefficients.} On the simply connected cover of the semisimple part of $G$ it follows that the matrix coefficient of the special vector lies in $L^{2+\varepsilon}$ for every $\varepsilon>0$, and by the theorem of Cowling, Haagerup and Howe $\pi$ is tempered. \gostep{st:arthur-5}{sec:arthur}{5}
\end{steps}

\medskip

\subsection{How each section is organised}\label{ss:intro-sections}

Section~\ref{sec:classical} fixes the language, which is that of the classical literature on automorphic $L$-functions, and recalls six classical arguments that the source imitates.
In the later sections we give the principal arguments, examples and sources, and discuss possible simplifications.
The simpler routes are ours and are not in the source.

A name in typewriter type, such as \lean{Join.weilBound}, is the name of a declaration in the source.
A citation of the form ``\code{path}, lines $a$--$b$'' refers to the source at the commit \version; the path is a link to the file.
What we read is said by the marks, not by the verbs: ``the source proves'' means that the source contains a proof, which we may have read as a statement only.

\subsection{Where a shorter proof seems possible}\label{ss:intro-simpler}

A formal library is written to be checked, not to be read, and it often takes a longer road than a paper would.
We looked for shorter roads from the top down: for large steps that can be replaced, before small ones that can be polished.

The largest is this.
The source states, in the package of Section~\ref{sec:transfers} and without the model, that a unitary cuspidal representation which is tempered at one place is tempered at every place.
With it, the Ramanujan conjecture at every place follows from the bound at one place whose residue field does not have prime order, and the longest parts of Sections~\ref{sec:ranktwo}, \ref{sec:ramanujan} and~\ref{sec:everyplace} are not needed for it.
The price is that the conjecture then rests on a clause whose proof we did not read.
Section~\ref{sec:shorter} gives the deduction.

These remarks are ours.
None was checked against the source beyond what the sections say.

\subsection{What is not treated}\label{ss:intro-omitted}

Many headline declarations contain clauses that we only state or do not treat. Tables~\ref{tab:clauses} and~\ref{tab:clauses2} in Appendix~\ref{app:table} list them.
The source also states a number of theorems that are not among its headline declarations, and we do not treat them.
The most visible are two forms of the $abc$ conjecture.
In the source text we found no use of these two forms in the proofs of the headlines. An inequality of the same family, for the heights of points on moduli spaces of abelian varieties, is used for the headline on abelian varieties (Section~\ref{sec:abvar}).
Nor do we treat the 3{,}829 auxiliary declarations that the file \code{comparator.json} of the repository lists besides the headlines.
The source also builds much standard theory for its own use, for example on curves and abelian schemes. We mention this theory only where an argument turns on it.
Table~\ref{tab:usedfiles} in Appendix~\ref{app:imports} estimates how many files of each part of the source are used, and says where we discuss that part.
Finally, the paper describes the source at one commit; later versions of the repository may differ.

\setcounter{section}{1}
\section{Language, and six classical arguments}\label{sec:classical}

The proofs in the repository are long, but their turning points are short and classical in form.
This section fixes notation and states six arguments from the literature, each with its proof or a reference.
Later sections say ``by the argument of Section~\ref{sec:classical}'' and then explain only what is new.

\subsection{Automorphic representations and their $L$-functions}\label{ss:language}

We follow Rudnick and Sarnak \cite{RS}, Luo, Rudnick and Sarnak \cite{LRS}, and Sarnak \cite{Sarnak}.

Let $F$ be a number field with ring of ad\`eles $\A_F$.
A place of $F$ is written $v$; for a finite place, $q_v$ is the number of elements of the residue field.
Let $\pi=\otimes_v\pi_v$ be a cuspidal automorphic representation of $\GL_m(\A_F)$ whose central character is unitary.
Thus $\pi$ occurs in the space of cusp forms described below, and the centre acts by a character of absolute value one.
We call $m$ the \emph{rank} of $\pi$. Later we also write $n$ or $r$ for the rank.

Write $F_v$ for the completion of $F$ at $v$.
At a finite place $v$ the representation $\pi_v$ is \emph{unramified}, or spherical, if it has a nonzero vector fixed by $\GL_m(\mathcal O_v)$, where $\mathcal O_v$ is the ring of integers of $F_v$.
This holds for almost all $v$, and then $\pi_v$ is determined by $m$ nonzero complex numbers
$\alpha_\pi(v,1),\dots,\alpha_\pi(v,m)$, its \emph{Satake parameters}, and the local factor is
\begin{equation}\label{eq:localL}
L(s,\pi_v)=\prod_{j=1}^m\bigl(1-\alpha_\pi(v,j)\,q_v^{-s}\bigr)^{-1}.
\end{equation}

At an archimedean place $v$ where $\pi_v$ is unramified, that is, has a vector fixed by the maximal compact subgroup, there are complex numbers $\mu_\pi(v,1),\dots,\mu_\pi(v,m)$ with
\begin{equation}\label{eq:archL}
L(s,\pi_v)=\prod_{j=1}^m\Gamma_{F_v}\bigl(s-\mu_\pi(v,j)\bigr),\qquad
\GammaR(s)=\pi^{-s/2}\Gamma(s/2),\quad \GammaC(s)=2(2\pi)^{-s}\Gamma(s).
\end{equation}
At a ramified archimedean place $L(s,\pi_v)$ is still a product of such factors, with other shifts. At a real place a factor $\GammaC(s+u)$ counts twice, since $\GammaC(s)=\GammaR(s)\GammaR(s+1)$. Thus there are $m$ real gamma factors after expansion. For example a holomorphic cusp form of weight $k$, which is ramified at infinity, contributes $\GammaC(s+\tfrac{k-1}2)$. At a complex place there are $m$ shifted complex gamma factors.

At a ramified finite place $L(s,\pi_v)$ is the reciprocal of a polynomial in $q_v^{-s}$ of degree at most $m$ with constant term one \cite{GJ}. The standard $L$-function includes these factors,
\begin{equation}\label{eq:globalL}
L(s,\pi)=\prod_{v<\infty}L(s,\pi_v),
\end{equation}
which converges absolutely for $\Re s>1$.
By Godement and Jacquet \cite{GJ}, the completed function $\Lambda(s,\pi)=L(s,\pi)\prod_{v\mid\infty}L(s,\pi_v)$ is entire, except when $m=1$ and $\pi$ is a power $|\cdot|^{it}$ of the norm, and satisfies
\begin{equation}\label{eq:fe}
\Lambda(s,\pi)=\varepsilon(s,\pi)\,\Lambda(1-s,\tilde\pi),
\end{equation}
where $\tilde\pi$ is the \emph{contragredient}, the representation on the smooth dual, with Satake parameters $\alpha_\pi(v,j)^{-1}$, and $\varepsilon(s,\pi)$ is a constant of absolute value $1$ times $C_\pi^{1/2-s}$; the integer $C_\pi\ge1$ is the \emph{conductor} of $L(s,\pi)$.

Here $K$ denotes a maximal compact subgroup, and $K$-finite vectors are those whose $K$-translates span a finite dimensional space.
The \emph{generalized Ramanujan conjecture} asserts that every $\pi_v$ is \emph{tempered}: the absolute values of its $K$-finite matrix coefficients, as functions on $\GL_m(F_v)$ modulo the centre, lie in $L^{2+\varepsilon}$ for every $\varepsilon>0$.
At the unramified places it says that
\begin{equation}\label{eq:GRC}
|\alpha_\pi(v,j)|=1\quad(v\ \text{finite, unramified}),\qquad \Re\mu_\pi(v,j)=0\quad(v\ \text{archimedean, unramified}).
\end{equation}
A \emph{Maass form} is a cusp form on the upper half-plane, for a congruence subgroup, which is an eigenfunction of the hyperbolic Laplacian and need not be holomorphic.
For an even Maass form of weight $0$ with Laplace eigenvalue $\lambda=\tfrac14+r^2$, where $m=2$ and $F=\Q$, the archimedean parameters are $\pm ir$, so the second statement in \eqref{eq:GRC} is Selberg's conjecture $\lambda\ge\tfrac14$.
For parity $e$ the factors are $\GammaR(s+e+ir)\GammaR(s+e-ir)$. For $e=1$ the archimedean place is ramified. The spectral condition in either parity is $r\in\R$.

The \emph{generalized Riemann hypothesis} asserts that every zero of $\Lambda(s,\pi)$ has $\Re s=\tfrac12$.
The archimedean factors have no zeros, and they have no poles in $\Re s>\tfrac12$, by \eqref{eq:JS} below at the unramified places and by the statement that follows it at the ramified ones.
So by \eqref{eq:fe} it is equivalent to say that $L(s,\pi)\ne0$ for $\Re s>\tfrac12$, for every $\pi$.

What is known unconditionally is the bound of Jacquet and Shalika \cite{JS}: for $\pi$ as above and $v$ unramified,
\begin{equation}\label{eq:JS}
q_v^{-1/2}<|\alpha_\pi(v,j)|<q_v^{1/2},\qquad |\Re\mu_\pi(v,j)|<\tfrac12 .
\end{equation}
At a ramified archimedean place $L(s,\pi_v)$ is a product of factors $\Gamma_{F_v}(s+\nu)$ with $\Re\nu>-\tfrac12$, so that $L(s,\pi_v)$ has no pole in $\Re s\ge\tfrac12$ at any archimedean place \cite{LRS}.
Luo, Rudnick and Sarnak \cite{LRS} improved the exponent $\tfrac12$ to $\tfrac12-\tfrac1{m^2+1}$, with $\le$ in place of $<$.
The bound \eqref{eq:JS} will be used many times, always as a quoted result.

An \emph{isobaric sum} $\Pi=\pi_1\boxplus\dots\boxplus\pi_k$ of cuspidal representations of ranks $m_1,\dots,m_k$ is the automorphic representation of $\GL_{m_1+\dots+m_k}(\A_F)$ whose local parameters at each place are those of the $\pi_i$ taken together; so $L(s,\Pi)=\prod_iL(s,\pi_i)$ \cite{JS2}.
The $\pi_i$ are its cuspidal \emph{summands}, or constituents.

\subsection{Cusp forms as functions, and the integral of Godement and Jacquet}\label{ss:forms}

The source works with functions on the ad\`ele group more often than with representations.
We define here the objects that it uses, for $\GL_r$ over a number field $F$.

\emph{Cusp forms.}
A function $f$ on $\GL_r(F)\backslash\GL_r(\A_F)$ is \emph{cuspidal} if, for every way of writing $r=a+b$ with $a,b\ge1$,
\begin{equation}\label{eq:cuspidal}
\int_{M_{a\times b}(F)\backslash M_{a\times b}(\A_F)}f\Bigl(\begin{pmatrix}1_a&x\\0&1_b\end{pmatrix}g\Bigr)\,dx=0\qquad\text{for almost all }g .
\end{equation}
The integral in \eqref{eq:cuspidal} is the \emph{constant term} of $f$ along the block triangular subgroup with blocks $a$ and $b$.
For $r=2$ and a function $f(x+iy)$ on the upper half-plane, invariant under $\SL_2(\Z)$, the condition is $\int_0^1f(x+iy)\,dx=0$: the zeroth Fourier coefficient vanishes.
The function $f$ has the \emph{central character} $\omega$ if $f(zg)=\omega(z)f(g)$ for every scalar matrix $z\in\A_F^\times$.

\emph{Hecke operators.}
Let $v$ be a finite place at which $f$ is invariant on the right under $K_v=\GL_r(\mathcal O_v)$, and let $\varpi_v$ be a uniformizer.
For $1\le i\le r$ write the double coset of the diagonal matrix with $i$ entries $\varpi_v$ and $r-i$ entries $1$ as a finite disjoint union $\bigsqcup_jg_jK_v$, and put
\begin{equation}\label{eq:hecke}
(T_{v,i}f)(g)=\sum_jf(g\,g_j).
\end{equation}
If $f$ is an eigenfunction of all the $T_{v,i}$, its Satake parameters at $v$ are the numbers $\alpha_{v,1},\dots,\alpha_{v,r}$ for which the eigenvalue of $T_{v,i}$ is $q_v^{i(r-i)/2}e_i(\alpha_{v,1},\dots,\alpha_{v,r})$, where $e_i$ is the elementary symmetric polynomial.
For $r=2$ we write $T_v$ for $T_{v,1}$; its eigenvalue is $q_v^{1/2}(\alpha_{v,1}+\alpha_{v,2})$.
If $f$ lies in a cuspidal representation $\pi$, these are the parameters of \eqref{eq:localL}.

\emph{Schwartz--Bruhat functions.}
Let $V$ be a finite-dimensional vector space over $F$; the cases needed are $V=F^r$ and the space $V=M_r(F)$ of $r\times r$ matrices.
A \emph{Schwartz--Bruhat function} on $V(\A_F)=V\otimes_F\A_F$ is a finite linear combination of products $\Phi_\infty\prod_{v<\infty}\Phi_v$, where $\Phi_\infty$ is a smooth function on $V\otimes_{\Q}\R$ which decreases rapidly with all its derivatives, each $\Phi_v$ is locally constant with compact support, and for almost all $v$ the function $\Phi_v$ is the characteristic function of the integral points.
Fix a nontrivial character $\psi$ of $\A_F/F$.
The Fourier transform of a Schwartz--Bruhat function on $M_r(\A_F)$ is
\begin{equation}\label{eq:fourier}
\hat\Phi(y)=\int_{M_r(\A_F)}\Phi(x)\,\psi(\tr xy)\,dx,\qquad\text{with}\quad\sum_{t\in M_r(F)}\Phi(t)=\sum_{t\in M_r(F)}\hat\Phi(t),
\end{equation}
where the measure gives $M_r(F)\backslash M_r(\A_F)$ volume $1$; the second formula is Poisson summation.

\emph{The integral of Godement and Jacquet.}
Let $f$ be a bounded cusp form on $\GL_r$, and $\Phi$ a Schwartz--Bruhat function on $M_r(\A_F)$.
The \emph{zeta integral} of $\Phi$ and $f$ \cite{GJ} is
\begin{equation}\label{eq:GJ}
Z(\Phi,f,s)=\int_{\GL_r(\A_F)}\Phi(g)\,f(g)\,|\det g|^{\,s+\frac{r-1}2}\,dg\qquad(\Re s>r),
\end{equation}
where $|\cdot|$ is the ad\`ele norm and $dg$ is a Haar measure, a product of local measures which give $\GL_r(\mathcal O_v)$ volume $1$ for almost all $v$.
It converges absolutely in this half-plane, because $f$ is bounded.
For $r=1$ and $f$ a Hecke character it is the integral of Tate's thesis \cite{TateNT}; for $F=\Q$, $f=1$, $\Phi_p=\mathbf 1_{\Z_p}$ at every finite prime and $\Phi_\infty(x)=e^{-\pi x^2}$ that integral is $\pi^{-s/2}\Gamma(s/2)\zeta(s)$, up to a constant factor.

It is an $L$-function because of a local computation.
Let $v$ be a finite place where $f$ is unramified and an eigenfunction, and let $\Phi_v$ be the characteristic function of $M_r(\mathcal O_v)$.
Normalize $K_v$ to have volume one. We allow a right translate of the integration variable in the local calculation \cite{Satake63}.
The matrices $g\in M_r(\mathcal O_v)$ with $|\det g|_v=q_v^{-k}$ form finitely many cosets $gK_v$, and the sum of $f(xg)$ over these cosets is $q_v^{k(r-1)/2}h_k(\alpha_{v,1},\dots,\alpha_{v,r})f(x)$, where $h_k$ is the complete symmetric polynomial of degree $k$ (Satake, Tamagawa).
Hence, for $\Re s$ large,
\begin{equation}\label{eq:GJlocal}
\int_{\GL_r(F_v)}\Phi_v(g)\,f(xg)\,|\det g|_v^{\,s+\frac{r-1}2}\,dg
=f(x)\sum_{k\ge0}h_k(\alpha_{v,1},\dots,\alpha_{v,r})\,q_v^{-ks}
=f(x)\prod_{i=1}^r\bigl(1-\alpha_{v,i}q_v^{-s}\bigr)^{-1}.
\end{equation}
This explains the shift $\tfrac{r-1}2$ in the exponent.
Carrying out the integration at all the unramified places, one after another, produces the partial Euler product.

\emph{Whittaker functions.}
For the expansion when $r\ge2$ see \cite{JPSS}.
Let $N_r$ be the group of upper triangular $r\times r$ matrices with $1$ on the diagonal, and extend $\psi$ to $N_r(\A_F)$ by $\psi(u)=\psi(u_{12}+\dots+u_{r-1,r})$.
The \emph{Whittaker function} of a smooth cusp form $f$ is its Fourier coefficient
\begin{equation}\label{eq:whittaker}
W_f(g)=\int_{N_r(F)\backslash N_r(\A_F)}f(ug)\,\overline{\psi(u)}\,du,\qquad f(g)=\sum_{\gamma\in N_{r-1}(F)\backslash\GL_{r-1}(F)}W_f\Bigl(\begin{pmatrix}\gamma&\\&1\end{pmatrix}g\Bigr),
\end{equation}
where $du$ gives $N_r(F)\backslash N_r(\A_F)$ volume $1$.
The second formula, due to Piatetski-Shapiro and Shalika, recovers $f$ from $W_f$; for $r=2$ it is the Fourier expansion of $f$.

\emph{The Weil group.}
The \emph{Weil group} $W_F$ of a number field is a locally compact group with a continuous homomorphism to $\Gal(\overline F/F)$ with dense image, and an isomorphism of its largest abelian Hausdorff quotient with $F^\times\backslash\A_F^\times$ \cite{TateNT}.
So its one-dimensional unitary representations are the unitary Hecke characters, while those of the Galois group are the Hecke characters of finite order.

\subsection{First argument: Weil's inequality on \texorpdfstring{$C\times C$}{C x C}}\label{ss:weil}

Let $C$ be a smooth projective geometrically connected curve of genus $g$ over the finite field $\F_q$, and let $N_n$ be its number of points over $\F_{q^n}$.
Weil's theorem \cite{Weil48} is the inequality $|N_n-q^n-1|\le 2g\,q^{n/2}$.
We recall its proof, because its three moves return throughout the repository.

\emph{Move 1: a positivity statement.}
On the surface $S=C\times C$, a divisor $D$ has two degrees: $d_1(D)$ is its intersection number with a vertical fibre $\{x\}\times C$, and $d_2(D)$ with a horizontal fibre $C\times\{x\}$.
The inequality of Castelnuovo and Severi states that
\begin{equation}\label{eq:CS}
D\cdot D\le 2\,d_1(D)\,d_2(D).
\end{equation}
It follows from the Hodge index theorem on $S$; see \cite[V, Exercise 1.9]{Hartshorne}.

\emph{Move 2: the arithmetic quantity is an intersection number.}
Let $\Delta$ be the diagonal and $\Gamma$ the graph of the $q^n$-power Frobenius map.
The points of $C$ over $\F_{q^n}$ are the fixed points of Frobenius, and the two curves meet transversally, so $\Delta\cdot\Gamma=N_n$.
The normal bundle of a graph is the pullback of the tangent bundle of the target. Its degree is therefore the degree of the map times $2-2g$.
The other intersection numbers are $\Delta\cdot\Delta=2-2g$ and $\Gamma\cdot\Gamma=q^n(2-2g)$, and the degrees are $d_1(\Delta)=d_2(\Delta)=d_1(\Gamma)=1$ and $d_2(\Gamma)=q^n$.

\emph{Move 3: linear algebra.}
Apply \eqref{eq:CS} to $D=a\Delta+b\Gamma$ with real $a$ and $b$.
After collecting terms it reads
\begin{equation}\label{eq:weilab}
2ab\,(N_n-q^n-1)\le 2g\,(a^2+q^n b^2).
\end{equation}
If $a$ and $b$ are positive, put $h=b/a$ and divide by $2ab$:
\begin{equation}\label{eq:weilh}
N_n-q^n-1\le g\Bigl(\frac1h+q^n h\Bigr).
\end{equation}
The right side is smallest at $h=q^{-n/2}$, which gives $N_n\le q^n+1+2g\,q^{n/2}$.
If $a$ and $b$ have opposite signs the inequality \eqref{eq:weilab} reverses on division, and the choice $h=-q^{-n/2}$ gives the lower bound.

Two features of this proof should be kept in mind.
First, the square root comes from balancing two costs, $1/h$ and $q^nh$.
Second, positive coefficients give only the upper bound.
In the number-field arguments of Sections~\ref{sec:model}--\ref{sec:dedekind} the coefficients are orders of vanishing or heights of a test function, and one cannot prescribe a negative number of zeros.
Hence only positive combinations are available; they give only an upper bound for a sum over primes, and the next two arguments are needed to finish.

\subsection{Second argument: an upper bound for all \texorpdfstring{$n$}{n} leaves one loophole}\label{ss:loophole}

Keep the notation of Section~\ref{ss:weil}.
We use the point formula for curves \cite{Weil48}. For $g=0$ it gives $N_n=1+q^n$ directly, so assume $g>0$.
There are algebraic numbers $\omega_1,\dots,\omega_{2g}$, permuted by $\omega\mapsto q/\omega$, with
\begin{equation}\label{eq:Nn}
N_n=q^n+1-\sum_{i=1}^{2g}\omega_i^n\qquad(n\ge1).
\end{equation}
The Riemann hypothesis for $C$ is the statement $|\omega_i|=q^{1/2}$ for all $i$.
Because of the symmetry $\omega\mapsto q/\omega$ it is enough to prove $|\omega_i|\le q^{1/2}$.

Suppose that only the upper bound $N_n\le q^n+1+2g\,q^{n/2}$ is known, for every $n$.
By \eqref{eq:Nn} this says that the numbers
\begin{equation}\label{eq:cn}
c_n=2g\,q^{n/2}+\sum_{i=1}^{2g}\omega_i^n
\end{equation}
are nonnegative.
Their generating function is a rational function of $T$,
\begin{equation}\label{eq:gen}
\sum_{n\ge1}c_nT^n=\frac{2g\,q^{1/2}T}{1-q^{1/2}T}+\sum_{i=1}^{2g}\frac{\omega_iT}{1-\omega_iT},
\end{equation}
with poles exactly at $T=q^{-1/2}$ and at the points $T=1/\omega_i$.
No cancellation can occur: the term with $\omega_i$ has at $T=1/\omega_i$ a simple pole with residue $-1/\omega_i$, so terms with a pole at the same point have residues which are positive multiples of one another, and this holds for the first term too.

A power series with nonnegative coefficients has a singularity at the point where its circle of convergence meets the positive real axis (Pringsheim's theorem, cf.\ \cite{Titchmarsh39}).
Consequently at least one pole of smallest modulus in \eqref{eq:gen} lies on the positive real axis.
If some $|\omega_i|$ exceeded $q^{1/2}$, the nearest pole would be $1/\omega_j$ for some $j$, and then $\omega_j$ would be real, positive, and larger than $q^{1/2}$.

\begin{lemma}\label{lem:loophole}
If $N_n\le q^n+1+2g\,q^{n/2}$ for every $n\ge1$, then either the Riemann hypothesis holds for $C$, or some $\omega_j$ is a real number larger than $q^{1/2}$.
\end{lemma}

Under the substitution $T=q^{-s}$, a real $\omega_j=q^{\beta}$ with $\beta>\tfrac12$ is a real zero $s=\beta$ of the zeta function of $C$.
So an upper bound alone proves the Riemann hypothesis up to the possibility of a real zero to the right of the line.
The number-field proofs meet exactly this loophole, with Landau's lemma in place of Pringsheim's theorem.

For curves the loophole is closed by taking $a$ and $b$ of opposite signs.
When only upper bounds are available there is another way, due to Bombieri \cite{Bombieri} in his account of Stepanov's method.
Let $C\to C_0$ be a Galois covering of curves over $\F_q$ with group $G$, and for $\sigma\in G$ let $N(\sigma)$ be the number of points $x$ of $C$ with $\mathrm{Frob}(x)=\sigma(x)$.
Every $\F_q$-point of $C_0$ outside the branch locus has $|G|$ points above it, and each of them is counted in exactly one $N(\sigma)$.
Hence
\begin{equation}\label{eq:bombieri}
\sum_{\sigma\in G}N(\sigma)=|G|\cdot\#C_0(\F_q)+O(1).
\end{equation}
If the total on the right is known, and each $N(\sigma)$ has an upper bound of the right size, then each $N(\sigma)$ has a lower bound of the same size.
Section~\ref{sec:rh} uses this device over $\Gal(K/\Q)$, where the total is supplied by the Riemann zeta function.

\subsection{Third argument: Landau's lemma}\label{ss:landau}

\begin{lemma}[Landau \cite{Landau}; {\cite[Lemma~15.1]{MV}}]\label{lem:landau}
Let $A(x)$ be bounded and Riemann integrable on every finite interval $[1,X]$, and suppose that $A(x)\ge0$ for all $x>X_0$.
Let $\sigma_c$ be the infimum of the real $\sigma$ for which $\int_1^\infty A(x)x^{-\sigma}\,dx$ converges.
Assume $\sigma_c$ is finite.
Then the function
\begin{equation}\label{eq:landauF}
F(s)=\int_1^\infty A(x)\,x^{-s}\,dx
\end{equation}
is analytic in the half-plane $\Re s>\sigma_c$, and it is not analytic at the point $s=\sigma_c$.
\end{lemma}

In words: for a nonnegative integrand, the first singularity is on the real axis.
The lemma turns a one-sided bound into a zero-free half-plane.
Here is the model case, which contains the whole mechanism of Sections~\ref{sec:rh} and~\ref{sec:dedekind}.

\begin{proposition}\label{prop:onesided}
Suppose that there is a constant $C$ with $\psi(x)\le x+C\sqrt x$ for all $x\ge1$, where $\psi(x)=\sum_{n\le x}\Lambda(n)$ is Chebyshev's function.
Here $\Lambda(p^j)=\log p$ for a prime $p$ and $j\ge1$, and $\Lambda$ vanishes elsewhere.
Then the Riemann zeta function has no zero in the half-plane $\Re s>\tfrac12$.
\end{proposition}

\begin{proof}
Put $A(x)=x+C\sqrt x-\psi(x)$, which is nonnegative by hypothesis.
For $\Re s>1$ we have $\int_1^\infty\psi(x)x^{-s-1}\,dx=-\zeta'(s)/(s\zeta(s))$, and therefore
\begin{equation}\label{eq:onesidedF}
\int_1^\infty A(x)\,x^{-s-1}\,dx=\frac1{s-1}+\frac{C}{s-\frac12}+\frac{\zeta'(s)}{s\,\zeta(s)} .
\end{equation}
The right side is meromorphic in the whole plane.
At $s=1$ the function $\zeta'/\zeta$ has a simple pole with residue $-1$, which cancels the first term, so the right side is analytic at $s=1$.
In the half-plane $\Re s>\tfrac12$ its only other singularities are simple poles at the zeros $\rho$ of $\zeta$, with residue $m_\rho/\rho$, where $m_\rho$ is the multiplicity.

Let $\sigma_c$ be the abscissa of convergence of the integral; it is at most $1$.
If $\sigma_c\le\tfrac12$, in particular if $\sigma_c=-\infty$, there is nothing more to do.
Otherwise, by Lemma~\ref{lem:landau} applied to $A(x)/x$, the right side of \eqref{eq:onesidedF} is singular at the real point $\sigma_c\in(\tfrac12,1]$.
It is analytic at $s=1$, so $\sigma_c$ would be a real zero of $\zeta$ in the interval $(\tfrac12,1)$.
There are none, because
\begin{equation}\label{eq:alternating}
(1-2^{1-\sigma})\,\zeta(\sigma)=\sum_{n\ge1}\frac{(-1)^{n-1}}{n^{\sigma}}>0\qquad(0<\sigma<1).
\end{equation}
Hence $\sigma_c\le\tfrac12$, the right side of \eqref{eq:onesidedF} is analytic for $\Re s>\tfrac12$, and $\zeta$ has no zero there.
\end{proof}

The unsmoothed hypothesis here is deliberately strong. In the applications we smooth the sum over primes.
The point is the division of labour.
A geometric argument must supply a one-sided bound with the exact main term and a remainder $O(\sqrt x)$; positivity then does the rest, provided that real zeros are excluded separately.
For $\zeta$ the exclusion is the elementary identity \eqref{eq:alternating}.
For Dedekind zeta functions and Hecke $L$-functions in general no such identity is known, and real zeros are removed by the device of \eqref{eq:bombieri}.

\subsection{Fourth argument: Langlands's tensor powers}\label{ss:tensor}

Langlands observed \cite{Langlands70} that functoriality implies the Ramanujan conjecture.
The argument takes two lines once the right objects exist.

\begin{proposition}\label{prop:tensor}
Let $\pi$ be a cuspidal automorphic representation of $\GL_m(\A_F)$ with unitary central character, unramified at the finite place $v$.
Suppose that for every $k\ge1$ there is an isobaric sum $\Pi_k$ of cuspidal representations with unitary central characters which is unramified at $v$ and whose Satake parameters at $v$ are the $m^k$ products $\alpha_\pi(v,j_1)\cdots\alpha_\pi(v,j_k)$.
Then $|\alpha_\pi(v,j)|=1$ for all $j$.
\end{proposition}

\begin{proof}
The number $\alpha_\pi(v,j)^k$ is a Satake parameter of a constituent of $\Pi_k$, so by \eqref{eq:JS}
\begin{equation}\label{eq:tensorbound}
q_v^{-1/2}<|\alpha_\pi(v,j)|^k<q_v^{1/2}\qquad(k\ge1).
\end{equation}
Taking $k$-th roots and letting $k\to\infty$ gives $|\alpha_\pi(v,j)|=1$.
\end{proof}

Functoriality predicts such a $\Pi_k$, namely the $k$-fold tensor power of $\pi$.
The proposition uses only its Satake parameters at the one place $v$; one place does not determine a global representation.
The same argument at an unramified archimedean place $v$, with the second bound in \eqref{eq:JS}, gives $\Re\mu_\pi(v,j)=0$, provided that $\Pi_k$ is unramified at $v$ and its parameters there are the $m^k$ sums $\mu_\pi(v,j_1)+\dots+\mu_\pi(v,j_k)$.
At a ramified archimedean place the statement concerns the real parts of the exponents of the Langlands parameter of $\pi_v$, that is, of the characters of $\C^\times$ that describe $\pi_v$ (Section~\ref{ss:ep-notation}), not the shifts of the gamma factors, which also contain half-integers coming from the weight.
That proviso is a real one, and Section~\ref{sec:everyplace} is largely about it.

\subsection{Fifth argument: Hermite's criterion for roots on the unit circle}\label{ss:hermite}

Let $\alpha_1,\dots,\alpha_n$ be distinct nonzero complex numbers, and suppose that the set $\{\alpha_k\}$ is stable under the involution $\alpha\mapsto1/\bar\alpha$.
On the space $V$ of polynomials of degree less than $n$ define
\begin{equation}\label{eq:hermite}
H(P,Q)=\sum_{k=1}^nP(\alpha_k)\,\overline{Q(1/\bar\alpha_k)} .
\end{equation}
Reindexing the sum by the involution shows that $H(Q,P)=\overline{H(P,Q)}$, so $H$ is a Hermitian form.

\begin{lemma}\label{lem:hermite}
The form $H$ is positive semidefinite if and only if $|\alpha_k|=1$ for every $k$.
\end{lemma}

\begin{proof}
Since the $\alpha_k$ are distinct, $P\mapsto(P(\alpha_1),\dots,P(\alpha_n))$ is an isomorphism from $V$ to $\C^n$.
In these coordinates
\begin{equation}\label{eq:hermitecoords}
H(x,y)=\sum_{k=1}^nx_k\,\overline{y_{\tau(k)}},
\end{equation}
where $\tau$ is the permutation with $\alpha_{\tau(k)}=1/\bar\alpha_k$.
A fixed point of $\tau$, that is, a root on the unit circle, contributes $x_k\overline{y_k}$, which is $|x_k|^2\ge0$ at $x=y$.
A pair $k\ne\tau(k)$ contributes $x_k\overline{y_{\tau(k)}}+x_{\tau(k)}\overline{y_k}$, a hyperbolic plane, which takes the value $-2$ at $x=y$ with $x_k=1$ and $x_{\tau(k)}=-1$.
\end{proof}

The lemma is stated for distinct roots to keep the proof to three lines; the source treats repeated roots as well.
In Section~\ref{sec:ramanujan} the Satake parameters of a cusp form play the part of the $\alpha_k$.
Unitarity gives the stability under $\alpha\mapsto1/\bar\alpha$.
The matrix of $H$ in a suitable basis turns out to be a matrix of intersection numbers of algebraic cycles, and a sign theorem for those numbers gives the positivity.

\subsection{Sixth argument: Deligne's squaring argument for the monodromy filtration}\label{ss:deligne}

Let $V$ be a finite-dimensional complex vector space with an invertible operator $\varphi$ and a nilpotent operator $N$ such that $N\varphi=q\,\varphi N$ for a real number $q>1$.
One should think of the $\ell$-adic cohomology of a variety at a prime of norm $q$ where it has bad reduction, with $\varphi$ the inverse of the Frobenius map and $N$ the logarithm of the unipotent part of inertia; Section~\ref{sec:local} gives the definitions.

Replacing $\varphi$ by its semisimple part, which satisfies the same relation, one sees that $V$ is a direct sum of blocks.
A block of length $k+1$ and \emph{central weight} $u$ has a basis $e,Ne,\dots,N^ke$ on which the generalized eigenvalues of $\varphi$ have squared absolute values
\begin{equation}\label{eq:block}
|\varphi|^2=q^{u+k},\ q^{u+k-2},\ \dots,\ q^{u-k}
\end{equation}
respectively, and $N^{k+1}e=0$.
The kernel of $N$ on the block is spanned by the last vector, where $|\varphi|^2=q^{u-k}$.
One says that $V$ is \emph{pure of weight $w$} if every block has central weight $w$.
This is the assertion of the weight--monodromy conjecture when $V$ comes from the cohomology in degree $w$ of a smooth proper variety.

\begin{lemma}[after Deligne {\cite[1.8.4]{WeilII}}]\label{lem:squaring}
Let $w$ be a real number.
Suppose that every eigenvalue $\alpha$ of $\varphi$ on the kernel of $N$ in $V\otimes V$ satisfies $|\alpha|^2\le q^{2w}$, and that every eigenvalue on the kernel of $N$ in the dual of $V\otimes V$ satisfies $|\alpha|^2\le q^{-2w}$.
Then $V$ is pure of weight $w$.
\end{lemma}

\begin{proof}[Sketch]
Take a block $B$ of $V$ with length $k+1$ and central weight $u$.
The operator $N$ on $B\otimes B$ is the lowering operator of a representation of $\mathfrak{sl}_2$ isomorphic to $\mathrm{Sym}^k\otimes\mathrm{Sym}^k$, which contains the trivial representation once.
On that line $N$ vanishes and $|\varphi|^2=q^{2u}$.
The first hypothesis gives $2u\le2w$.
The same reasoning in the dual, where the central weight is $-u$, gives $-2u\le-2w$.
\end{proof}

The lemma reduces weight--monodromy to an upper bound for Frobenius eigenvalues on the vectors killed by $N$, for $V\otimes V$ and its dual.
Over function fields Deligne obtained that bound from his main theorem.
Section~\ref{sec:motives} explains what the repository puts in its place over number fields.

\subsection{Further results that are quoted}\label{ss:quoted}

\emph{Rankin--Selberg $L$-functions.}
Let $\pi$ and $\pi'$ be cuspidal representations of $\GL_n(\A_F)$ and $\GL_{n'}(\A_F)$ with unitary central characters.
At a place where both are unramified, with Satake parameters $\alpha_i$ and $\alpha'_j$, put
\begin{equation}\label{eq:RSlocal}
L(s,\pi_v\times\pi'_v)=\prod_{i=1}^{n}\prod_{j=1}^{n'}\bigl(1-\alpha_i\alpha'_jq_v^{-s}\bigr)^{-1}.
\end{equation}
Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS} defined the factors at the remaining places and proved that the completed product $\Lambda(s,\pi\times\pi')$ continues meromorphically and satisfies a functional equation relating $s$ and $1-s$.
It is entire unless $\pi'$ is $\tilde\pi\otimes|\det|^{it}$ for some real $t$, and then its only poles are simple, at $s=-it$ and $s=1-it$ \cite{JS,MW}.
The pole of $L(s,\pi\times\tilde\pi)$ at $s=1$, together with the positivity of its Dirichlet coefficients, is what makes Landau's lemma applicable to automorphic forms.

\emph{Nonvanishing on the line $\Re s=1$.}
For a unitary cuspidal $\pi$ one has $L(s,\pi)\ne0$ on the line $\Re s=1$ (Jacquet and Shalika \cite{JS76}). More generally, with the same notation, $L(s,\pi\times\pi')\ne0$ for $\Re s\ge1$ (Jacquet and Shalika \cite{JS} for $\Re s>1$; Shahidi \cite{Shahidi} on the line).
This is the analogue of Hadamard and de la Vall\'ee Poussin's theorem that $\zeta(1+it)\ne0$.

\emph{Restricted tensor products.}
An irreducible \emph{admissible} representation of $\GL_n(\A_F)$, one in which each irreducible representation of a maximal compact subgroup occurs finitely often, is a restricted tensor product $\otimes_v\pi_v$ of irreducible representations of the groups $\GL_n(F_v)$, almost all of them unramified, and the factors are determined up to isomorphism (Flath \cite{Flath}).
This is what allows a global representation to be specified by giving its components place by place.

\emph{Converse theorems.}
A converse theorem recognizes an automorphic representation from the analytic properties of its twisted $L$-functions. In the setting of Cogdell and Piatetski-Shapiro \cite{CPS}, the conditions include an automorphic central character, initial convergence, and entireness, bounds in vertical strips and functional equations for the twists by cusp forms of smaller rank and their duals.
The repository proves and uses several converse theorems of a different shape. The twists $\tau$ run over a thin family of forms of one rank, which in some of these theorems is \emph{larger} than $n$ and in others is $n-1$.
Each is stated where it is used.

\emph{Strong multiplicity one.}
Two cuspidal representations of $\GL_n(\A_F)$ whose local components agree at almost all places are equal (Piatetski-Shapiro; Jacquet and Shalika \cite{JS}).
More generally, two isobaric sums of cuspidal representations whose local components agree at almost all places have the same cuspidal summands, with the same multiplicities \cite[Theorem~4.4]{JS2}.
For summands with unitary central characters this follows from the first two results of this subsection: the order of the pole at $s=1$ of the partial $L$-function of $\Pi\times\tilde\tau$ counts the summands of $\Pi$ equal to $\tau$. In general, write each summand as $\pi_0\otimes|\det|^a$, where $\pi_0$ has unitary central character and $a\in\R$, and compare first the summands with the smallest $a$. The factors from summands with larger $a$ are then evaluated in $\Re s>1$, where they have neither poles nor zeros.

\emph{Serre's equidistribution argument.}
Let $G$ be a compact group and $x_v$ a family of conjugacy classes indexed by the finite places.
If for every irreducible nontrivial representation $\rho$ of $G$ the function $L(s,\rho)=\prod_v\det(1-\rho(x_v)q_v^{-s})^{-1}$ is analytic and nonzero on $\Re s\ge1$, then the $x_v$ are equidistributed for the Haar measure \cite[I, Appendix]{Serre}.
In the automorphic applications one has further information. For each nontrivial irreducible $\rho$ the explicit formula with the usual analytic continuation, functional equation, zero count and RH gives a remainder $O_\rho(\sqrt x\log^2x)$ for the sum of $\tr\rho(x_v)\log q_v$ over $q_v\le x$. See Section~\ref{sec:lifts} for the precise input.

\setcounter{section}{2}
\section{The model: bundles with real ranks, codes, and a curve}\label{sec:model}

Weil's proof in Section~\ref{ss:weil} needs a curve $C$ over $\F_q$, its Frobenius map, and the Riemann--Roch theorem.
A number field has none of these.
The proof in Section~\ref{sec:weil} uses the properties listed in Section~\ref{ss:weil-inputs}. We first explain the geometry that is meant to supply them.
This section describes what the source puts in their place, and in which sense it is ``a curve''.
It is the least classical part of the repository and the part we read least completely; the marks say exactly how much.

\subsection{What has to be supplied}\label{ss:model-want}

We start from a function field, to see which properties the argument uses.
Let $C$ be a curve over $\F_q$ and let $\mathrm{Fr}\colon C\to C$ be the Frobenius map, which raises coordinates to the power $q$.
Let $E\subset\mathcal O^n$ be a sub-bundle of a trivial bundle, and put
\begin{equation}\label{eq:twists}
A(m)=(\mathrm{Fr}^m)^*E\subset\mathcal O^n\qquad(m=0,1,2,\dots).
\end{equation}
Locally, $A(m)$ is spanned by the $(s_1^{q^m},\dots,s_n^{q^m})$, for $(s_1,\dots,s_n)$ a section of $E$.
Three facts hold.

\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item \emph{Degrees grow like the degree of Frobenius.}
$\deg A(m)=q^m\deg E$.
\item \emph{Closed points are congruences.}
Let $x$ be a closed point of degree $d$, with maximal ideal $\mathfrak m_x$ and residue field $\F_{q^d}$.
Raising to the power $q^d$ is the identity on $\F_{q^d}$, so $s^{q^d}-s\in\mathfrak m_x$ for every function $s$ regular at $x$.
In characteristic $p$ this gives $s^{q^{m+d}}-s^{q^m}=(s^{q^d}-s)^{q^m}\in\mathfrak m_x^{\,q^m}$.
Applied to the coordinates of the local generators in \eqref{eq:twists}, it shows that
\begin{equation}\label{eq:congruence-ff}
A(m+d)\equiv A(m)\pmod{\mathfrak m_x^{\,q^m}}\qquad\text{for all }m\ge0 .
\end{equation}
\item \emph{Frobenius preserves dimensions.}
Any relation of dimensions among bundles built from the $A(m)$ and from bundles defined over the constant field persists when each $A(m)$ is replaced by $A(m+1)$.
\end{enumerate}

The count of Section~\ref{ss:weil-idea}, which leads to Weil's inequality, uses (a), (c) and the Riemann--Roch theorem.
Fact (b) is the only place where the closed points of $C$, the primes of the function field, enter.

For a number field $K$ the source constructs a family $A(z)$ with the properties (a) and (b), indexed by $z$ in a quotient of the id\`ele class group $C_K$ instead of $m\ge0$.
Then it \emph{proves} (c) from (b), using the prime ideal theorem.
Finally it obtains Riemann--Roch by a limiting process.
The family is called a \emph{code}, and the outcome a \emph{curve}; both words are the source's.

\subsection{The language}\label{ss:model-language}

The bundles of the model are not bundles on a scheme but elements of a lattice with a dimension function, in the manner of von Neumann's continuous geometries \cite{vN}.
Table~\ref{tab:model} collects the dictionary.

\begin{definition}\label{def:lin}
A \emph{linear model} (\lean{Lin}) is an abelian group $M$ together with, for every finite set $\iota$, a family of subgroups of $M^\iota$, called \emph{subobjects}, which contains $M^\iota$ and is closed under intersection and under images and preimages by integer matrices.
A \emph{rank} on it is a function $\rk$ from subobjects to $\R$ with $\rk M=1$, strictly increasing, and exact:
\begin{equation}\label{eq:exact}
\rk(X\cap\ker f)+\rk f(X)=\rk X\qquad\text{for every integer matrix }f .
\end{equation}
\end{definition}

\source{\at{GaussianModel/Foundations/LinearAlgebra/Basic.lean}{68--75}; \at{GaussianModel/Foundations/LinearAlgebra/Rank.lean}{8--12}; \mkread}

If $M$ is a vector space of finite dimension $N$ over a field and the subobjects are all subspaces, then $\rk=\dim/N$ is a rank.
In general \eqref{eq:exact} gives $\rk M^\iota=|\iota|$ and the modular law $\rk(X+Y)+\rk(X\cap Y)=\rk X+\rk Y$, which is (M1) of Section~\ref{ss:weil-inputs}.
It also makes
\begin{equation}\label{eq:dist}
\operatorname{dist}(X,Y)=\rk(X+Y)-\rk(X\cap Y)
\end{equation}
a metric on the subobjects of $M^\iota$.
The models used are complete for this metric, and in them the rank takes every real value in $[0,|\iota|]$; Section~\ref{ss:model-rr} explains why this is forced.

\begin{definition}\label{def:height}
A model has \emph{degrees} (\lean{Degrees}) if it carries the following data.
A dense class of its subobjects, closed under the operations of Definition~\ref{def:lin}, are marked as \emph{bundles}, each with a \emph{height} $\hgt X\ge0$, where $\hgt M^\iota=0$ and the height is additive on products; for each real $c$ the bundles of height at most $c$ form a closed set.
There is a real vector space of \emph{divisors}. These are real functions on a set of points, ordered pointwise, and any two divisors $V,W$ have a pointwise minimum $V\wedge W$ and maximum in the space. There is a linear function $\deg$ which is nonnegative on divisors $V\ge0$. Two divisors $V,W\ge0$ are \emph{disjoint} if $V\wedge W=0$.

Finally there is a \emph{volume} $\operatorname{vol}_D(X)$, a real number depending continuously on a subobject $X\subset M^\iota$, for each family of divisors $D=(D_i)_{i\in\iota}$.
The number $\deg_DX=\operatorname{vol}_D(X)-\hgt X$ is the degree of $X$ twisted by $D$.
The volume satisfies several axioms. The one used here is the following bound. \begin{equation}\label{eq:deg-exact}\deg_DX\le\deg_D(X\cap\ker f)+\deg_{D'}f(X)\end{equation} for a bundle $X\subset M^\iota$ and an integer matrix $f\colon M^\iota\to M^\kappa$ such that $D_i\le D'_k$ whenever the entry $f_{ki}$ is not zero. On a curve this says that $f$ maps $\bigoplus\mathcal O(D_i)$ into $\bigoplus\mathcal O(D'_k)$, and that the degree of a bundle is at most the sum of the degrees of the kernel and of the saturated image of a map.
A bundle of height $0$ is called \emph{neutral}.
\end{definition}

\source{\lean{Degrees}, \at{GaussianModel/Foundations/Defs/TensorSubobjectAxioms.lean}{33--82}; \lean{Neutral}, \at{GaussianModel/Foundations/Slopes/Height.lean}{161}; \mkread}

The height imitates minus the degree of a sub-bundle of a trivial bundle on a curve, or minus the Arakelov degree of a sublattice of $\Z^n$ with the induced metric.
A sub-bundle of $\mathcal O^n$ of degree $0$ is spanned by constant vectors, so neutral bundles imitate bundles \emph{defined over the constants}.
Divisors have real coefficients, as Arakelov divisors do.
For a divisor $V\ge0$ of positive degree and bundles $X,Y\subset M^\iota$ let $G\subset M^\iota\times M^\iota\times M^\iota$ be the graph of the addition map $X\times Y\to M^\iota$, let $\ell_V(X,Y)=-\operatorname{vol}_{(0,0,-V)}(G)$, and put \begin{equation}\label{eq:distV}\operatorname{dist}_V(X,Y)=\frac{2\,\ell_V(X,Y)}{\deg V}-\rk X-\rk Y\end{equation} (\lean{distAt}). On a curve $\ell_V(X,Y)$ is the length of the image of $X+Y$ modulo $V$, so that $\ell_V/\deg V$ is the rank of $X+Y$ after reduction modulo $V$. Since $\operatorname{dist}(X,Y)=2\rk(X+Y)-\rk X-\rk Y$, the number \eqref{eq:distV} is to be read as the distance between the reductions of $X$ and $Y$ modulo $V$.
The reductions themselves are not formed at this point.
We say that $X$ and $Y$ are \emph{congruent along $V$ up to $\varepsilon$} if $\operatorname{dist}_V(X,Y)\le\varepsilon$.

One more structure is needed, because the argument of Section~\ref{sec:weil} uses products $C\times C$.
The model has an uncountable set of \emph{sites}, and the permutations of the sites act on the subobjects, preserving rank and height.
A subobject \emph{lives on} a set $T$ of sites if it is fixed by every permutation that fixes each site of some countable subset of $T$; it \emph{lives off} $T$ if it lives on the complement of $T$.
Every subobject lives on some countable set.
Subobjects on disjoint sets of sites are independent.
For all bundles $X\subset M^\iota$ and $Y\subset M^\kappa$ there is a subobject $X\otimes Y\subset M^{\iota\times\kappa}$, which plays the role of an external tensor product when $X$ and $Y$ live on disjoint sets of sites. In that case
\begin{equation}\label{eq:tens}
\rk(X\otimes Y)=\rk X\cdot\rk Y,\qquad\hgt(X\otimes Y)=\rk Y\cdot\hgt X+\rk X\cdot\hgt Y .
\end{equation}
The picture is an infinite tensor product, each site carrying one factor.
Moving a bundle to fresh sites imitates pulling it back to another factor of $C\times C$.
A model with all of this, with one further axiom on slopes stated in Section~\ref{ss:model-rr}, and with an axiom saying that $M$ is a product of copies of a subobject, is called a \lean{World}.
\source{\at{GaussianModel/Foundations/Defs/TensorSubobjectAxioms.lean}{8--31, 97--105}; \mkread}

\begin{table}[ht]\centering\tablefont
\begin{tabular}{@{}p{0.31\textwidth}p{0.31\textwidth}p{0.3\textwidth}@{}}
\toprule
Curve $C$ over $\F_q$ & The model for $K$ & Name in the source\\
\midrule
sub-bundle of $\mathcal O^n$ & bundle; its rank is a real number & \lean{Bdl}, \lean{rk}\\
minus its degree & height & \lean{ht}\\
defined over the constants & neutral; in the limit, \emph{constant} (Theorem~\ref{thm:RR}) & \lean{Neutral}, \lean{Constants}\\
divisor; reduction modulo it & divisor with real coefficients & \lean{Div}, \lean{distAt}\\
factors of $C\times C$ & disjoint sets of sites & \lean{Site}, \lean{On}\\
$m\ge0$; $\mathrm{Fr}^m$; its degree $q^m$ & $z\in Z$; translation; $X(z)=e^{t(z)}$ & \lean{Flow}, \lean{exp}\\
the twists $A(m)=(\mathrm{Fr}^m)^*E$ & the code $A(z)$ & \lean{Code}\\
closed point $x$, with $q^{\deg x}$ & prime $v$ of degree one, with $c_v\in Z$ and a divisor $D_v$ & \lean{Primes}, \lean{div}\\
geometric point & point of the model & \lean{Place}\\
\bottomrule
\end{tabular}
\caption{The dictionary between a curve over a finite field and the model. The last four rows are explained in Sections~\ref{ss:model-code} and~\ref{ss:model-interface}.}\label{tab:model}
\end{table}

\subsection{Codes, and the theorem}\label{ss:model-code}

Let $K$ be a number field and $C_K=K^\times\backslash\A_K^\times$ its id\`ele class group.
At each finite place $v$ fix a uniformizer. Write $c_v$ for the class of the id\`ele equal to this uniformizer at $v$ and to one elsewhere.
A place $v$ has \emph{degree one} if $q_v$ is a prime number.
Let $t\colon C_K\to\R$ be the continuous homomorphism with $t(c_v)=\log q_v$ for every $v$; it is the logarithm of the id\`ele norm, with the sign chosen so that primes are positive.
We write
\begin{equation}\label{eq:X}
X(z)=e^{t(z)}\qquad(z\in C_K);
\end{equation}
it plays the part of the degree $q^m$ of $\mathrm{Fr}^m$.
(The function $X(z)$ is always written with its argument; the letter $X$ alone is a subobject.)

Let $Z$ be a quotient of $C_K$ by a compact subgroup, such that $t$ factors through $Z$.
We write $c_v$ also for the image in $Z$ of the class of a prime $v$ of degree one.

\begin{definition}\label{def:code}
A \emph{code} on $Z$ consists of a model as above, pairwise disjoint divisors $D_v\ge0$ of degree $1$, one for each degree-one place $v$, and a uniformly continuous, non-constant map $z\mapsto A(z)$ from $Z$ to bundles in $M$, such that:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item $\hgt A(z)\le C\,X(z)$ for a constant $C$ and all $z$;
\item for every $\varepsilon>0$ there is $h>0$ such that, for all but finitely many $v$ and all $z$,
\begin{equation}\label{eq:code}
A(zc_v)\ \text{and}\ A(z)\ \text{are congruent along}\ \ h\,X(z)\log q_v\cdot D_v\ \ \text{up to }\varepsilon .
\end{equation}
\end{enumerate}
The code is \emph{Lipschitz} if there is a constant $C'$ such that, for every $h>0$, for all but finitely many $v$, all $z$ and all $j\ge1$, the bundles $A(zc_v^{\,j})$ and $A(z)$ are congruent along $h\,X(z)\log q_v\cdot D_v$ up to $C'h$.
The excepted $v$ may depend on $h$ but not on $z$ or $j$, and the modulus does not grow with $j$.
It is \emph{faithful} if $A(zu)=A(z)$ for all $z$, with $t(u)=0$, implies $u=1$.
\end{definition}

\source{\lean{Code}, \lean{Code.Lipschitz}, \lean{Code.Faithful}, \at{GaussianModel/Foundations/Defs/Code.lean}{25--39}; \mkread}

Conditions (a) and (b) are the facts (a) and (b) of Section~\ref{ss:model-want}: in \eqref{eq:congruence-ff} the modulus has degree $q^m\deg x$, and in \eqref{eq:code} it has degree $h\,X(z)\log q_v$.
A code records how one object changes with $z$, and that along the divisor of a prime it does not change when $z$ is multiplied by the class of that prime.
Nothing else about $K$ is kept.

\begin{theorem}[\lean{enough\_codes} with \lean{same\_codes}; \lean{first\_theorem\_on\_codes}, \lean{Code.exists\_solution}]\label{thm:model}
Let $K$ be a number field and $\chi$ a continuous unitary character of $C_K$.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item There are a quotient $Z$ of $C_K$ through which $\chi$ and $t$ factor, which is a commutative Lie group (in the source: $Z$ has no small subgroups), and a faithful Lipschitz code on $Z$.
The classes $c_v$ in $Z$ are independent: if $c_v^{\,m}=c_w^{\,n}$ with integers $m\ge1$ and $n\ge0$, then $v=w$.
\item From any code one obtains, by passing to limits, a code on the same $Z$ with the same primes, in a model that has \emph{sections with Riemann--Roch} (Theorem~\ref{thm:RR}).
\emph{Translation invariance} (Proposition~\ref{prop:translate}) holds for every code.
If the map $A$ is injective, as it is for a faithful code, the limit is a curve in the sense of Section~\ref{ss:model-interface}; if moreover the code is Lipschitz, so is the limit.
\end{enumerate}
\end{theorem}

\source{(i): \at{GaussianModel/Foundations/RiemannHypothesisAndCodes.lean}{35--40}. Lines 35--37 give the code as a family of subobjects in an abelian tensor category (\lean{Statement.HasCode}, \at{GaussianModel/Foundations/CategoriesAndStructures/Defs.lean}{9--26}); lines 39--40 say that this is equivalent to a code in the sense of Definition~\ref{def:code}. (ii): \at{GaussianModel/Foundations/Assembly/CurveTheorems.lean}{23--47}. Statements \mkread}

\subsection{Translation invariance from the prime ideal theorem}\label{ss:model-translate}

We begin with part (ii), the invariance of dimension relations under simultaneous translation.

\begin{proposition}[\lean{Periodic.resembles}, \lean{Code.rk\_translate}]\label{prop:translate}
Let $A$ be a code on $Z$.
For every neutral bundle $N$, the rank $\rk(A(z)\cap N)$ does not depend on $z\in Z$.
The same holds for products: if $z_1,\dots,z_k\in Z$ and $g_1,\dots,g_k$ are any permutations of the sites, for instance all equal to $1$, then for every neutral $N\subset M^k$ the rank of $\bigl(\prod_jg_jA(z_ju)\bigr)\cap N$ does not depend on $u\in Z$.
In particular $\rk(A(z_1u)\cap A(z_2u))$ does not depend on $u$: take $k=2$, $g_1=g_2=1$ and $N=\{(m,-m)\}$.
\end{proposition}

\source{\at{GaussianModel/Foundations/CodesAndCurves/Translation.lean}{35--92, 130--132}; \at{GaussianModel/Foundations/CodesAndCurves/Length.lean}{14--16, 61--66, 106--112}; \mkread. The inequality \eqref{eq:liouville} is \lean{Separate.sum\_loss\_le}; it rests on \lean{distAt\_liouville} and \lean{sum\_distAt\_liouville}, which are \mkstmt}

\begin{proof}
It is enough to show that $\operatorname{dist}(A(z),N)$ does not depend on $z$; the statement about ranks follows from \eqref{eq:dist} and the case $N=0$.

\emph{Two facts about reduction modulo a divisor.}
For a divisor $V\ge0$ of positive degree and bundles $X$, $Y$ put
\begin{equation}\label{eq:loss}
\operatorname{loss}_V(X,Y)=\deg V\cdot\bigl(\operatorname{dist}(X,Y)-\operatorname{dist}_V(X,Y)\bigr)\ \ge0 .
\end{equation}
The sign follows from the contraction inequality $\operatorname{dist}_V\le\operatorname{dist}$.
It measures how much closer $X$ and $Y$ become after reduction modulo $V$.
First, for pairwise disjoint divisors $V_v\ge0$ of positive degree,
\begin{equation}\label{eq:liouville}
\sum_v\operatorname{loss}_{V_v}(X,Y)\le2\,(\hgt X+\hgt Y).
\end{equation}
This is the principle that a section which vanishes on a divisor of degree larger than the degree of its bundle is zero: two bundles cannot agree modulo more than their heights allow, unless they agree.
Second, write $\operatorname{dist}=\operatorname{dist}_V+\operatorname{loss}_V/\deg V$ for the pairs $(B,N)$ and $(B',N)$, and apply the triangle inequality for $\operatorname{dist}_V$. Since the losses are nonnegative,
\begin{equation}\label{eq:probe}
\deg V\cdot\bigl|\operatorname{dist}(B,N)-\operatorname{dist}(B',N)\bigr|\le\deg V\cdot\operatorname{dist}_V(B,B')+\operatorname{loss}_V(B,N)+\operatorname{loss}_V(B',N).
\end{equation}

\emph{The primes in a window.}
Fix $z$ and $\varepsilon>0$, and take $h$ as in \eqref{eq:code} for $\varepsilon/4$.
Let $u\in Z$ with $t(u)$ large; we compare $B=A(z)$ with $B'=A(u^{-1})$, whose height is at most $Ce^{-t(u)}$.
By the prime ideal theorem in Hecke's form, the classes $c_v$ are equidistributed in $Z$:
\begin{equation}\label{eq:equidist}
\sum_{\deg v=1}\frac{\log q_v}{q_v}\,g(c_vy^{-1})\longrightarrow\int_Zg\qquad(t(y)\to\infty)
\end{equation}
for $g$ continuous of compact support, where the Haar measure on $Z$ is normalized so that its image under $t$ is Lebesgue measure.
For each sufficiently small $\delta>0$ there are $c>0$, independent of $u$, and a finite set $S$ of primes of degree one outside the exceptional set of \eqref{eq:code} with $c_v$ within $\delta$ of $zu$ and $\sum_{v\in S}\log q_v/q_v\ge c$.
For $v\in S$ let $V_v=h\,X(z)\,(\log q_v/q_v)\,D_v$.
These divisors are disjoint, and their degrees add up to at least $c\,h\,X(z)$.

Apply \eqref{eq:code} at the point $zc_v^{-1}$.
Since $X(zc_v^{-1})\log q_v=X(z)\log q_v/q_v$, its modulus is $V_v$, and it says that $A(z)$ and $A(zc_v^{-1})$ are congruent along $V_v$ up to $\varepsilon/4$.
By uniform continuity, $A(zc_v^{-1})$ is within $\varepsilon/4$ of $A(u^{-1})$, if $\delta$ is small.
So $\operatorname{dist}_{V_v}(B,B')\le\varepsilon/2$ for $v\in S$.

\emph{The count.}
Add \eqref{eq:probe} over $v\in S$ and divide by the total degree:
\begin{equation}\label{eq:resembles}
\bigl|\operatorname{dist}(B,N)-\operatorname{dist}(B',N)\bigr|\le\frac\varepsilon2+\frac{\sum_{v\in S}\operatorname{loss}_{V_v}(B,N)+\sum_{v\in S}\operatorname{loss}_{V_v}(B',N)}{c\,h\,X(z)} .
\end{equation}
The second sum is at most $2(Ce^{-t(u)}+\hgt N)$ by \eqref{eq:liouville}, and $\hgt N=0$.
For the first sum, \eqref{eq:liouville} shows that the series $\sum_v\operatorname{loss}_{V_v}(A(z),N)$ over \emph{all} primes converges.
So its terms outside some finite set of primes add up to at most $\tfrac\varepsilon4\,c\,h\,X(z)$; and when $t(u)$ is large the primes of $S$ are large, and avoid that finite set.
For $t(u)$ large the second sum is also at most $\tfrac\varepsilon4\,c\,h\,X(z)$.
Hence the right side of \eqref{eq:resembles} is at most $\tfrac\varepsilon2+\tfrac\varepsilon4+\tfrac\varepsilon4=\varepsilon$.

The same holds with $z'$ in place of $z$, and the same $u$ if $t(u)$ is large. Both $\operatorname{dist}(A(z),N)$ and $\operatorname{dist}(A(z'),N)$ are then within $\varepsilon$ of $\operatorname{dist}(A(u^{-1}),N)$, so they differ by at most $2\varepsilon$, for every $\varepsilon>0$.

\emph{Products.}
We first compare two moduli. Let $V\ge0$ be a divisor of positive degree and $0<s\le t$. Then $\operatorname{dist}_{sV}(X,Y)\le\operatorname{dist}_{tV}(X,Y)$.
Indeed, the volume grows with the family of divisors, and it satisfies the inequality $\operatorname{vol}_D+\operatorname{vol}_{D'}\le\operatorname{vol}_{D\vee D'}+\operatorname{vol}_{D\wedge D'}$, with maximum and minimum taken in each component. Adding the same divisor to all components adds a multiple of the rank. Applied to the families that define $\ell_W$, this shows that $\ell_W$ grows with $W$, and that the increments $\ell_{W+U}-\ell_W$, for a fixed $U\ge0$, grow with $W$ too. So $\lambda\mapsto\ell_{\lambda V}(X,Y)$ is convex on $[0,\infty)$, with value $0$ at $0$. Hence $\ell_{sV}\le\frac st\,\ell_{tV}$, and dividing by $s\deg V$ gives the claim.
On a curve this says that the normalized rank $\ell_{\lambda V}/(\lambda\deg V)$ of $X+Y$ modulo $\lambda V$ grows with $\lambda$.

Now put $B(u)=\prod_jg_jA(z_ju)\subset M^k$.
Heights, $\operatorname{dist}$ and $\operatorname{dist}_V$ are additive on products and are preserved by permutations of the sites. So $B$ is uniformly continuous, and $\hgt B(u)\le C\bigl(\sum_jX(z_j)\bigr)X(u)$.
Given $\varepsilon>0$, let $h_0$ be as in \eqref{eq:code} for $\varepsilon/k$, and put $h=h_0\min_jX(z_j)$.
The modulus $V=h\,X(u)\log q_v\,D_v$ is a multiple $s_jV_j$, with $0<s_j\le1$, of the modulus $V_j=h_0X(z_ju)\log q_v\,D_v$ of the $j$-th factor. By the additivity of $\operatorname{dist}_V$, the comparison above, and \eqref{eq:code} for $\varepsilon/k$, we have for all but finitely many $v$ and all $u$
\begin{equation}\tag{\ref*{eq:resembles}$'$}\label{eq:product-moduli}
\operatorname{dist}_V(B(uc_v),B(u))=\sum_j\operatorname{dist}_V(A(z_juc_v),A(z_ju))\le\sum_j\operatorname{dist}_{V_j}(A(z_juc_v),A(z_ju))\le\varepsilon .
\end{equation}
Thus $B$ satisfies (a) and (b) of Definition~\ref{def:code} in $M^k$.
The proof above uses only these two conditions, uniform continuity, \eqref{eq:liouville} and \eqref{eq:probe}, and it applies to $B$ without change.
\end{proof}

\begin{keyidea}
The arithmetic of $K$ enters the model only as congruences of one family along the divisors of the primes.
Equidistribution of the primes turns those congruences into invariance under the whole group $Z$.
The analogue on a curve is invariance of the relations under Frobenius. The power map on the function field itself need not be surjective.
\end{keyidea}

\subsection{Riemann--Roch by rescaling}\label{ss:model-rr}

The \emph{slope} of a vector bundle on a curve is its degree divided by its rank, and a bundle is \emph{semistable} if no sub-bundle has larger slope.
Every bundle has a unique filtration whose graded pieces are semistable of decreasing slopes, the \emph{Harder--Narasimhan filtration} \cite{HN}.
On a curve of genus $g$, let $E$ be a vector bundle whose graded pieces have slopes $\mu_i$ and ranks $r_i$, and let $E(w)$ be its twist by a divisor of degree $w$.
The Riemann--Roch inequality $h^0\ge\deg+(1-g)\rk$, applied to the part of $E(w)$ with nonnegative slopes, and the bound $h^0\le\deg+\rk$ for semistable bundles of nonnegative slope, applied to the graded pieces, give
\begin{equation}\label{eq:HN}
\Bigl|\,h^0(E(w))-\sum_ir_i\max(\mu_i+w,\,0)\Bigr|\le(g+1)\rk E .
\end{equation}
The sum is also $\sup_{G\subset E}(\deg G+w\rk G)$, over sub-bundles $G$.
In the model there is no remainder.

\begin{theorem}[\lean{RiemannRoch}; \lean{Sections}, \lean{Sections.rk\_$\Gamma$}, \lean{Sections.le\_rk\_$\Gamma$}]\label{thm:RR}
After passing to a limit of the code, the model has the following.

\emph{Constants.}
Call a subobject of the limit a \emph{constant} if it is a limit of neutral subobjects of the models before rescaling.
Constants are neutral.

\emph{The class of the code.}
Let $\mathcal R$ be the smallest class of subobjects that contains the constants and all copies $gA(z)$ of the $A(z)$ under permutations $g$ of the sites, and that is closed under intersections, under images and preimages by integer matrices, under limits in the metric \eqref{eq:dist}, and under passing from a pair of bundles $Y'\subset Y$ to the terms of the Harder--Narasimhan filtration of $Y/Y'$.

\emph{Sections.}
There are a countable set $S$ of sites and, for each integer $k\ge0$ and each bundle $E\subset M^\iota$, a constant $\Gamma_k(E)\subset(M^\iota)^k$, the \emph{sections of degree $k$}, with the following properties.
Let $E$ and $E'$ be bundles in $\mathcal R$ that live off $S$.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item The rank of the space of sections is
\begin{equation}\label{eq:RRexact}
\rk\Gamma_k(E)=\sup_{G\subset E}\bigl(k\,\rk G-\hgt G\bigr)\ \ge\ k\,\rk E-\hgt E ,
\end{equation}
where $G$ runs over all bundles contained in $E$.
\item $\Gamma_k(E\cap E')=\Gamma_k(E)\cap\Gamma_k(E')$.
\item $\Gamma_k(gE)=g\,\Gamma_k(E)$ for every permutation $g$ of the sites that fixes each site of $S$.
\item $\Gamma_k(X)=X^k$ and $\Gamma_k(E\otimes X)=\Gamma_k(E)\otimes X$ for every constant $X$ that lives off $S$.
\end{enumerate}
\end{theorem}

\source{\lean{Constants}, \lean{Constants.regular}, \lean{Constants.sheavesOff}, \lean{Sections}: \at{GaussianModel/Foundations/RiemannRoch/Defs.lean}{12--35, 39--60}; \lean{Sections.dom\_sheaf}, \lean{Sections.$\Gamma$\_tens}, \lean{Sections.rk\_$\Gamma$}, \lean{Sections.le\_rk\_$\Gamma$}: \at{GaussianModel/Foundations/RiemannRoch/Basic.lean}{37, 98--100, 130, 229}; the supremum: \at{GaussianModel/Foundations/Sheaves/Slopes/Basic.lean}{9} and \at{GaussianModel/Foundations/Sheaves/Slopes/Bundles.lean}{51}; the constants of the limit: \at{GaussianModel/Foundations/RiemannRoch/Statement.lean}{10--11, 40--54}, \at{GaussianModel/Foundations/Limit/StrictConstants.lean}{64--67}; existence: \at{GaussianModel/Foundations/RiemannRoch/Main.lean}{85--105}. Statements and assembly \mkread; the construction \mkstmt}

The inequality in \eqref{eq:RRexact} and property (ii) are (M3), and they are all that Section~\ref{sec:weil} uses.

\emph{Why a set of sites is reserved.}
On a curve, $\Gamma_k(E)=H^0(E(k))$ is formed with a line bundle $\mathcal O(1)$.
In the model the objects that play this part are themselves subobjects, and they live on $S$; so does each $\Gamma_k(E)$, apart from the sites of $E$.
The rank product and the height formula \eqref{eq:tens} require disjoint sets of sites.
A bundle that shares sites with $S$ need not be independent of the sections, and for it the source asserts nothing.
For the same reason $\Gamma_k$ commutes only with the permutations that leave $S$ fixed: any other permutation moves the auxiliary objects too.

Nothing is lost by the restriction.
Every subobject lives on countably many of the uncountably many sites, so some permutation $g$ moves it off $S$, and $g$ preserves ranks, heights and intersections.
The source does exactly this.
The subobjects $K(\phi)$ of Section~\ref{ss:model-interface} live on $S$, and Riemann--Roch is applied to copies $gK(\phi)$ with $gS\cap S=\emptyset$.
\source{\lean{Sections.on\_$\Gamma$}, \at{GaussianModel/Foundations/RiemannRoch/Basic.lean}{102--105}; \lean{Curve.on\_K}, \at{GaussianModel/Foundations/Graphs/DivisorKernels.lean}{158}; \at{GaussianModel/Foundations/Orbits/Bezout.lean}{16--19}; \mkread}

\emph{Sheaves.}
The source states the theorem in a second lattice, of \emph{sheaves}, which contains a sheaf for each bundle and also the subsheaves cut out by vanishing conditions along divisors.
For the sheaf of a bundle in $\mathcal R$ that lives off $S$ its statement is \eqref{eq:RRexact}.
\source{\lean{Sheaf.Core}, \at{GaussianModel/Foundations/Sheaves/Defs.lean}{15--33}; \lean{images}, \at{GaussianModel/Foundations/Sheaves/Presentations.lean}{62--63}; \mkread. The last sentence is \lean{Sheaf.H0\_bot\_sheaf}, \mkstmt}

\emph{Why there is no genus.}
The heights in a code grow like $X(z)$.
The source passes to a \emph{rescaled ultralimit}: along a sequence of elements $y_n\in Z$ it replaces $A(z)$ by $A(zy_n)$ and divides all heights and degrees by $X(y_n)$, keeping ranks.
The limit is taken along an ultrafilter on the indices $n$, a device which chooses, consistently, a limit for every bounded sequence of real numbers. The elements of the rescaled limit are sequences of subobjects which can be approximated by bundles of bounded rescaled height, and two sequences are identified if their distance \eqref{eq:dist} tends to $0$ along the ultrafilter.
The family keeps its form, by (a) of Definition~\ref{def:code}, and the counterpart of \eqref{eq:HN} holds without a remainder. To obtain this, the source chooses the $n$-th step of the sequence so that its estimates hold up to a tolerance $\varepsilon_n=1/(n+1)$, and passes them to the limit. It does not ask that $X(y_n)\to\infty$.
\source{\lean{HasLimits}, \at{GaussianModel/Foundations/Limit/Main.lean}{8--12}; \at{GaussianModel/Foundations/Limit/LimitModel.lean}{12--82}; the steps and their tolerance: \at{GaussianModel/Foundations/RiemannRoch/Main.lean}{89--105}, \at{GaussianModel/Foundations/RiemannRoch/Tower.lean}{10--16}; \mkread}

\emph{Why ranks are real.}
In \eqref{eq:RRexact} the degree $k$ is compared with slopes $\hgt G/\rk G$ that have been divided by $X(y_n)$ and are arbitrary real numbers.
So the supremum can be any real number in $[0,k\,\rk E]$, and the lattice must contain subobjects of every real rank.
For the same reason the limit contains spaces of constants $T(k,w)$ of every real rank $w\le k$, living on $S$, which serve as ``polynomials of degree less than $w$''.
Real ranks are not an ornament: they allow $a$ and $b$ in Section~\ref{ss:weil-idea} to have ratio $X^{-1/2}$.

\emph{What the construction needs.}
To build sections, the source needs the analogue of an ample line bundle with enough points, which it calls a \emph{stage}, and one strong axiom of the model: slopes add under tensor products.
That is, if all Harder--Narasimhan slopes of $X$ are at most $a$ and those of $Y$ at most $b$, on disjoint sites, then those of $X\otimes Y$ are at most $a+b$.
The axiom is stated in a relative form, with twists by divisors: for bundles $X'\subset X$ on a set of sites $T$ and $Y'\subset Y$ off $T$, the degree is modular on $X'\otimes Y+X\otimes Y'$, and if the slopes of $X/X'$ are at most $a$ and those of $Y/Y'$ at most $b$, then those of $X\otimes Y/(X'\otimes Y+X\otimes Y')$ are at most $a+b$.
For bundles on a curve in characteristic zero this is the theorem that a tensor product of semistable bundles is semistable \cite{NS}; for lattices with a metric it is a conjecture of Bost \cite{BostChen}.
In the model it is obtained when the model is built (Section~\ref{ss:model-crossing}), by an extremal argument that we did not read.
\source{\lean{World.slopes\_tens}, \at{GaussianModel/Foundations/Defs/TensorSubobjectAxioms.lean}{97--105}; \lean{Stage}, \at{GaussianModel/Foundations/RiemannRoch/Stage/Defs.lean}{10--49}; \mkstmt}

\subsection{Where the number field enters: theta families}\label{ss:model-theta}

It remains to produce a code for $K$, as in Theorem~\ref{thm:model}(i).
The idea is a theta series whose terms are subspaces instead of numbers.

The construction needs the ring $K$ to act on the model: the source asks for an action of large matrices over $K$, with one divisor of degree $1$ for each finite place and one for the archimedean places together, such that a matrix whose entries are bounded at each place has a graph of the corresponding degree.
The product formula for $K$ is built into this.
\source{\lean{LargeMatrices}, \at{GaussianModel/Foundations/ChargedBits/LargeMatrices.lean}{47--97}; \mkstmt}

Let $x$ be an id\`ele and $b$ an ad\`ele of $K$.
The \emph{box} of $(x,b)$ is the finite set of $a\in K$ for which $b+xa$ is integral at every finite place and has archimedean norm at most $1$.
It has about $\kappa/|x|$ elements, where $\kappa$ is the volume of the unit box for the Haar measure on $\A_K$ that gives $\A_K/K$ volume $1$ ($\kappa=2$ for $K=\Q$).

A \emph{test function} $\Phi$ assigns to each ad\`ele a neutral subobject $\Phi(y)\subset M$.
The \emph{value} $\Theta(x,b)$ is the following subobject: take the polynomials of a suitable degree with coefficients in $M$ whose Taylor coefficients at each point $a$ of the box, up to a fixed order, lie in $\Phi(b+xa)$, and evaluate them at $0$.
This is Hermite interpolation with one linear condition at each point of the box; it stands for the sum $\sum_{a\in K}\Phi(b+xa)$.

Replacing $x$ by $xy$ with $y\in K^\times$ is an affine change of the box, so after averaging over $b$ the value depends only on the class of $x$ in $C_K$, and its height is of the order of the number of points, a constant times $1/|x|$.
If $z$ is the class of $x$, then $t(z)=-\log|x|$, so this number is of the order $X(z)$.
That is (a) of Definition~\ref{def:code}.
\source{\at{GaussianModel/Foundations/Theta/Defs.lean}{12--55}; \at{GaussianModel/Foundations/Theta/TestFunctions.lean}{11--25}; \mkstmt}

\begin{example}[$K=\Q$]\label{ex:box}
Take $x$ with trivial finite part and $x_\infty=1/T$, and $b$ integral at all finite places.
The box is $\{a\in\Z:|b_\infty+a/T|\le1\}$, about $2T$ consecutive integers, and there is one condition at each.

Multiply $x$ by the id\`ele of a prime $p$.
The box becomes the corresponding set of $a\in p^{-1}\Z$, with $p$ times as many points.
The old points are those that are $p$-adically close to $0$; the source calls such a set a \emph{bubble}.
For fixed $p$ the two boxes have $2T+O(1)$ and $2pT+O(1)$ points. The second splits into $p$ classes modulo $\Z$. For points in different classes the reciprocal difference has $p$-adic valuation one.

Two points $a$, $a'$ in different bubbles have $|a-a'|_p=p$.
In the partial-fraction form of Hermite interpolation, the conditions at $a$ and $a'$ are coupled through powers of $\rho/(a-a')$, with a common denominator $\rho$, and these are divisible by high powers of $p$.
So modulo a large multiple of the divisor $D_p$ the value at $0$ sees only its own bubble, which is the old box: the congruence \eqref{eq:code}.
\end{example}

\source{\lean{Bubbles}, \at{GaussianModel/Foundations/Theta/Defs.lean}{64--74, 101--114}; \mkstmt. The reading of the example is ours.}

A rescaled ultralimit of these values, with the order of the Taylor coefficients tending to infinity, is the code.
One thing can go wrong: the family $A(z)$ might be constant, or might not distinguish $z$ from $zu$ for some $u\ne1$ of norm one.
To exclude this, the test function must take values $\Phi(y)$ that really differ at different $y$, and remain different in the limit.
\source{\lean{Test.exists\_stages}, \at{GaussianModel/Foundations/Theta/ThetaCode.lean}{95--126}; \lean{exists\_faithful}, \at{GaussianModel/Foundations/Theta/FaithfulCodes.lean}{103--127}; \mkread}

\subsection{Why a lower bound from complexity theory is needed}\label{ss:model-crossing}

A model with real ranks is easy to produce and easy to make degenerate.
In a limit, a subobject may acquire rank $0$ or $1$, and two different subobjects may come to coincide.
The source needs, inside the model, a supply of neutral subobjects that are provably in general position.
It obtains them as \emph{charges}: for each real vector $\xi=(\xi_b)$ indexed by a set of \emph{bits}, a random variable $q(\xi)$ of the model with
\begin{equation}\label{eq:charges}
\text{mean }0,\qquad\langle q(\xi),q(\eta)\rangle=\sum_b\xi_b\eta_b,\qquad\text{bounded fourth moment}.
\end{equation}
A random variable here is a decreasing family of subobjects $y_s$, with $\rk y_s$ the probability of exceeding $s$.
The picture is $q(\xi)=\sum_b\xi_b\varepsilon_b$ with independent centred $\varepsilon_b$ of variance $1$; the word \emph{Gaussian} in the names of the source refers to this.
The values $\Phi(y)$ of the test function are built from charges, and \eqref{eq:charges} is what makes them differ.
\source{\lean{Charges}, \at{GaussianModel/Foundations/ChargedBits/Defs.lean}{14--31}; \lean{marksSeparate}, \at{GaussianModel/Foundations/Theta/Marks/Main.lean}{69--104}; \mkread{} at the level of the assembly}

Before normalisation the covariance in \eqref{eq:charges} is a constant times $\sum\xi_b\eta_b$, and everything depends on that constant being positive.
In the source it comes from a \emph{cost}: a functional on matrices built from permutations of bits, which measures how expensive they are to realize by networks of a certain planar kind.
We read its axioms, not its construction.
The rank in the first model is itself defined as a difference quotient of volumes built from this cost.
In these axioms a single permutation costs at most $1$.
All of them but one are satisfied by the zero functional.
The remaining one says that some finite row of permutations of bits costs more than $1$.
Without it the rank could degenerate.
It follows from the theorem below.

Let $N=2^k$.
The \emph{crossing tensor} is the function of four variables in $\{1,\dots,N\}$
\begin{equation}\label{eq:crossing-tensor}
T_N(x_0,x_1,x_2,x_3)=\begin{cases}1&\text{if }x_0=x_2\text{ and }x_1=x_3,\\0&\text{otherwise.}\end{cases}
\end{equation}
It is the tensor of two wires that cross.
A \emph{square network} has four tensors with values in $\{0,1\}$ at the corners of a square, the corner $i$ carrying the variable $x_i$, joined along the four edges and the two diagonals by \emph{bonds}, that is, by common indices; the size of a bond is the number of values of its index. The network represents the function of $(x_0,\dots,x_3)$ obtained by multiplying the four tensors and summing over all the bonds.
It is \emph{$\delta$-thin} if, for some $\theta\in[0,1]$, the edge bonds have sizes at most $N^{\theta+\delta}$ on one pair of opposite edges and $N^{1-\theta+\delta}$ on the other pair, and the diagonal bonds have size at most $N^{\delta}$.

\begin{theorem}[\lean{Seed.claim}]\label{thm:crossing}
There are $\delta>0$ and $C$ such that, for infinitely many $k$ and for every family $\mathcal F$ of at most $N^{\delta}$ $\delta$-thin square networks, the tensor $T_N$ is not in the rational span of the integer tensors $S$ for which some element of the real span of $\mathcal F$ differs from $S$ by at most $N^{-C}$ in every entry.
\end{theorem}

\source{\at{GaussianModel/Foundations/PlanarCrossing/Main.lean}{17--20}; definitions \at{GaussianModel/Foundations/PlanarCrossing/Defs.lean}{11--39}; statement \mkread}

In words: two wires cannot be made to cross by a small sum of nearly planar networks, even approximately.
For one network this is linear algebra (the check is ours).
A line that separates the corners $0,1$ from $2,3$ cuts two edge bonds and both diagonal bonds, with product of sizes at most $N^{2(1-\theta)+4\delta}$, which bounds the rank of the matrix with rows $(x_0,x_1)$ and columns $(x_2,x_3)$; a line that separates $1,2$ from $3,0$ gives $N^{2\theta+4\delta}$ for the other arrangement.
Indeed, after the indices on the cut have been fixed, the two sides are independent. Each assignment contributes a matrix of rank at most one.
For $T_N$ both matrices are permutation matrices of size $N^2$, so $\theta\le2\delta$ and $\theta\ge1-2\delta$, impossible for $\delta<\tfrac14$.
The content of the theorem is that the obstruction survives sums of $N^\delta$ networks with different $\theta$, and approximation.

The proof in the source is a diagonal argument.
If crossings were cheap in this sense, then every computation by planar networks could be compressed by a constant factor, again and again.
A universal evaluator for small networks could then be compressed until it is small enough to be given to itself, and one arranges that the value it computes differs by $\tfrac12$ modulo $1$ from the value it reads.
\source{\at{GaussianModel/Foundations/PlanarCrossing/Compression/Diagonal.lean}{58--89}; the assembly \mkread, the six claims it combines \mkstmt}

From Theorem~\ref{thm:crossing} the source derives this axiom.
The main step concerns the exchange of two bits, built from steps whose roughness is controlled by a small parameter $\rho$. Its cost exceeds the trivial value by at least $c\rho^2$, with $c>0$.
This is obtained by a duality argument and a telescoping sum over an $n\times n$ grid of elementary exchanges.
\source{\lean{swapArrayLowerBound\_of\_claim}, \at{GaussianModel/Foundations/CostComplexityMeasures/SupportingFunctionalsPrice/Main.lean}{68--110}; \mkread}

The chain is therefore:
\begin{equation}\label{eq:chain}
\begin{aligned}
&\text{crossing bound}\ \Rightarrow\ \text{cost of an exchange}\ \ge c\rho^2\ \Rightarrow\ \text{first model, with charges \eqref{eq:charges}}\\
&\qquad\Rightarrow\ \text{theta family for }K\ \Rightarrow\ \text{faithful Lipschitz code}\ \Rightarrow\ \text{translation invariance, Riemann--Roch}.
\end{aligned}
\end{equation}
The first model, and the passage from it to a \lean{World} satisfying \eqref{eq:tens} and the slope axiom, we know only through statements.
\source{\lean{Cube.hasVolumes}, \at{GaussianModel/Foundations/Cube/Volumes/Main.lean}{145--151}; \at{GaussianModel/Foundations/Cube/Centre/Main.lean}{39--77}; \at{GaussianModel/Foundations/ChargedBits/Main.lean}{144--150}; \mkstmt}

\subsection[From the code to the properties used in Section~\ref*{sec:weil}]{From the code to the properties used in Section~\ref{sec:weil}}\label{ss:model-interface}

We finish by explaining which properties pass to the limit. The list (M1)--(M8) in Section~\ref{ss:weil-inputs} gives their precise form. The first three concern bundles and translations, the next two measure the cost of vanishing along translated graphs, (M6) and (M7) turn primes into periodic points, and (M8) is the Lipschitz condition.
\par
The limit code of Theorem~\ref{thm:model}(ii), with its constants and sections, is what the source calls a \lean{Curve}.
\source{\at{GaussianModel/Foundations/Curve/Defs.lean}{16--28}; \mkread}

\emph{(M1), (M2), (M3).}
(M1) is Definitions~\ref{def:lin} and \ref{def:height}.
For (M2), Proposition~\ref{prop:translate} shows that $A(z)\mapsto A(zu)$ preserves all rank relations with constants; it therefore extends to a rank-preserving map $E\mapsto uE$ on the class of bundles generated by the $A(z)$ and the constants.
On expressions in the generators one translates each generator. To descend to the lattice one uses the rank test for equality of two subobjects, comparing the ranks of each with the rank of their join. Translation by $u^{-1}$ gives the inverse.
(M3) is Theorem~\ref{thm:RR}.

\emph{(M4), (M5): vanishing along graphs.}
On $C\times C$, the sections of $\mathcal O(k)$ on the second factor that vanish on the graph of $\mathrm{Fr}^m$, taken at a point of the first factor, are the sections vanishing at the image of that point.
The model has, for each \emph{point}, a rank-preserving reduction map on bundles; the source calls the points \emph{places}, a word we keep for the places of $K$.

For a profile $\phi$ the source defines a divisor that depends on a generic point $y$, the \emph{graph divisor} of $\phi$: in our reading of the definition, it gives the translate $\sigma y$ the multiplicity $\phi(\sigma)\,d\sigma$.
Then $K_k(\phi)$ is the space of sections of degree $k$ vanishing along it, and $K(\phi)=K_1(\phi)$ is the subobject of (M4).
The rank formula \eqref{eq:rkK} says that vanishing to total order $\int\phi$ imposes $\int\phi$ conditions.
The height bound \eqref{eq:htK} says that they lower the degree by $X(z)$ times their number, to first order in $h$.
\source{\lean{Curve.K}, \at{GaussianModel/Foundations/Graphs/Defs.lean}{46}; \lean{Curve.rk\_K}, \at{GaussianModel/Foundations/Graphs/DivisorKernels.lean}{160}; \lean{GraphHeights}, \at{GaussianModel/Foundations/Graphs/Defs.lean}{100--103}; \mkstmt. That every curve has these: \lean{CurvesHaveGraphs}, \at{GaussianModel/Foundations/Orbits/Main.lean}{7--9}; \mkstmt}

\emph{(M6), (M7): primes give closed orbits.}
The stabilizer of a point is the set of $u\in Z$ whose translation does not change the reductions at that point.
Let $v$ be a prime of degree one and consider the points on its divisor $D_v$.
Two facts hold for most of them, when $q_v$ is large.

First, the stabilizer contains no element $u\ne1$ with $|t(u)|\le T$, for any given $T$. For $u$ in a compact set that does not contain $1$, this is because $A(u)\ne A(1)$, the map $A$ being injective on $Z$, and because reduction at most points of $D_v$ nearly preserves distances. For $u$ close to $1$, some power of $u$ leaves a fixed small neighbourhood of $1$, since $Z$ has no small subgroups, and the first power that does so is an element of the stabilizer of the kind already excluded. So $t$ is injective on the stabilizer, with discrete image, and the stabilizer, if it is not trivial, is $\tau^{\Z}$ with $t(\tau)>T$.

Second, the Lipschitz condition of Definition~\ref{def:code}, which is uniform in the powers $c_v^{\,j}$, says that the reductions of $A(zc_v^{\,j})$ and $A(z)$ at most points of $D_v$ nearly agree.
A lemma, ``near recurrence implies exact return'', then gives for each $j\ge0$ an element $s_j$ of the stabilizer near $c_v^{\,j}$, uniformly in $j$. The element $s_{j+1}s_j^{-1}s_1^{-1}$ of the stabilizer is near $1$, so it is $1$, and $s_j=s_1^{\,j}$. Hence all powers of $c_vs_1^{-1}$ are near $1$. Since $Z$ has no small subgroups, $c_v=s_1$ is in the stabilizer.

So $c_v=\tau^{\,j}$ for the period $\tau$ of a closed orbit, which is (M7).
Distinct primes give distinct orbits because the classes $c_v$ are independent, by Theorem~\ref{thm:model}(i).
\source{\lean{Curve.exists\_orbit}, \at{GaussianModel/Foundations/Orbits/Theorems.lean}{10--12}; \at{GaussianModel/Foundations/Orbits/Primes.lean}{11--30}; \mkread, with the recurrence lemma (\at{GaussianModel/Foundations/Orbits/ExactReturn.lean}{87}) as a \mkstmt}

\subsection{Remarks}\label{ss:model-remarks}

\begin{simpler}
For Theorem~\ref{thm:crossing} we know no shorter proof, and no classical statement that implies it.
We also do not know a concrete description of the first model, for example as subspaces of a vector space over $K$ with normalized dimension; if there is one, most of Section~\ref{ss:model-crossing} would be replaced by it.
\end{simpler}

\begin{notread}
The proofs of the six claims combined in the diagonal argument for Theorem~\ref{thm:crossing} (78 files).
The construction of volumes from the cost, and the positivity of the constant in \eqref{eq:charges}, which we infer from where it is used.
The extremal argument that produces a \lean{World}, in particular the slope axiom.
The interpolation and bubble estimates of Section~\ref{ss:model-theta}.
The construction of stages and the proof of \eqref{eq:RRexact}.
The proofs of \eqref{eq:rkK} and \eqref{eq:htK}.
In each case the statement is given above, with its location.
A reader who wishes to test the foundations should begin with the slope axiom and with \eqref{eq:htK}, whose leading coefficient is exactly the main term of the Weil inequality.
\end{notread}

\setcounter{section}{3}
\section{Closed orbits and the Weil inequality}\label{sec:weil}

This section proves the inequality on which the Riemann hypothesis for $\zeta$ and for Hecke $L$-functions rests.
It is an upper bound for a smoothed sum over primes, with the exact main term and a remainder of order $\sqrt X$.
The proof is a count of conditions, and it is the count that proves Weil's inequality of Section~\ref{ss:weil}.

\subsection{The statement}\label{ss:weil-statement}

Let $K$ be a number field.
We use the notation of Section~\ref{ss:model-code}: $C_K$ is the id\`ele class group, $c_v$ the class of a uniformizer at $v$, $t(c_v)=\log q_v$, and $X(z)=e^{t(z)}$; a place $v$ has degree one ($\deg v=1$) if $q_v$ is a prime number.
The Haar measure $du$ on $C_K$ is normalised so that its image under $t$ is Lebesgue measure on $\R$; that is, $du=dt\,d\mu_1$, with $\mu_1$ the Haar measure of total mass $1$ on the compact kernel of $t$.
The normalisation matters: the left side of \eqref{eq:weilbound} below does not involve the measure, and the main term on the right does.

\begin{theorem}[the one-sided Weil inequality; \lean{WeilBound}]\label{thm:weil}
Let $\chi$ be a continuous unitary character of $C_K$ and let $\varepsilon>0$.
There are a continuous function $f\ge0$ on $C_K$ with compact support, not identically zero, and constants $C$ and $y$, such that $|\chi(u)-1|<\varepsilon$ and $|t(u)|<\varepsilon$ wherever $f(u)\ne0$, and such that for all $z$ with $t(z)\ge y$
\begin{equation}\label{eq:weilbound}
\sum_{\deg v=1}\log q_v\cdot f(c_vz^{-1})\le X(z)\int_{C_K}e^{t(u)}f(u)\,du+C\,X(z)^{1/2}.
\end{equation}
\end{theorem}

\source{statement: \at{GaussianModel/Foundations/Hecke/Defs.lean}{12--15}; the measure: \at{GaussianModel/Foundations/Ideles/Defs.lean}{166}; proof: \lean{Join.weilBound}, \src{GaussianModel/Foundations/Assembly/RiemannHypothesis.lean}{\nolinkurl{GaussianModel/Foundations/Assembly/RiemannHypothesis.lean}}, line 18}

Four features of the statement matter later.

\emph{It is one-sided.} Nothing is said about a lower bound.

\emph{The main term is exact.}
Since $q_v=X(z)\,e^{t(c_vz^{-1})}$, the prime ideal theorem shows that the left side is asymptotic to $X(z)\int e^{t}f$.
So \eqref{eq:weilbound} says that the prime sum exceeds its main term by at most $C\sqrt X$, with no logarithm.

\emph{The test function is not arbitrary.}
The theorem gives one function $f$ for each $\chi$ and $\varepsilon$.
It has the form
\begin{equation}\label{eq:corr}
f(u)=\int e^{t(\sigma)}\psi(\sigma)\,\psi(\sigma u)\,d\sigma,
\end{equation}
an autocorrelation of a nonnegative function $\psi$ supported near the identity, which the construction of Section~\ref{sec:model} supplies.

\emph{The support of $f$ is small.}
It lies where $\chi$ is nearly $1$.
This is what allows characters to be brought in afterwards (Section~\ref{sec:rh}).

\begin{example}\label{ex:weilQ}
Let $K=\Q$ and let $N\ge1$.
Modulo a suitable compact subgroup, $C_\Q$ is $\R\times(\Z/N)^\times$, with $t$ the first coordinate, and $c_p=(\log p,\,p\bmod N)$ for $p\nmid N$.
To illustrate the normalization, suppose the test function on this quotient is $g(t(u))$ on the identity component and zero elsewhere. This is a special choice of test, not a conclusion about the function supplied by the theorem.

For $z=(\log X,a)$ the corresponding estimate would be
\begin{equation}\label{eq:weilQ}
\sum_{p\equiv a\ (\mathrm{mod}\ N)}\log p\cdot g(\log p-\log X)\le\frac{X}{\varphi(N)}\int_{\R}e^{u}g(u)\,du+C\sqrt X .
\end{equation}
This is an upper bound for the primes $p\equiv a$ in a short window $Xe^{-\varepsilon}<p<Xe^{\varepsilon}$, smoothed by $g$.
For smooth $g$, expand the residue class by characters and include prime powers. The explicit formula \cite{Weil52} gives the following contribution from the nontrivial zeros, with $\widehat g(s)=\int e^{su}g(u)\,du$,
\begin{equation}
 -\frac1{\varphi(N)}\sum_{\chi\bmod N}\overline{\chi(a)}
       \sum_{\rho_\chi} X^{\rho_\chi}\widehat g(\rho_\chi).
\end{equation}
There are also the local and archimedean terms. RH predicts the square-root scale. The converse in Section~\ref{sec:rh} uses precisely the tests supplied by Theorem~\ref{thm:weil}.
\end{example}

\subsection[What is used from Section~\ref*{sec:model}]{What is used from Section~\ref{sec:model}}\label{ss:weil-inputs}

Section~\ref{sec:model} constructs, for a suitable quotient $Z$ of $C_K$ through which $\chi$ factors, an object that behaves like a curve over a finite field together with its Frobenius maps.
The group $Z$ is a commutative Lie group, the map $t$ factors through it, and the kernel of $t$ on $Z$ is compact.
We use the following.
Two further estimates, which are local, are stated at the steps where they are used (Steps~2 and~3 of Section~\ref{ss:weil-proof}).

\begin{enumerate}[label=(M\arabic*),leftmargin=3.2em]
\item \emph{Bundles with real rank and height.}
There are sub-bundles $E$ of trivial bundles, each with a \emph{rank} $\rk E\ge0$, a real number, and a \emph{height} $\hgt E$, which plays the part of minus the degree.
Sums and intersections exist, and $\rk(E+E')+\rk(E\cap E')=\rk E+\rk E'$.
A bundle of rank $0$ is zero.
\item \emph{Translations.}
The group $Z$ acts on the bundles of the class generated by the $A(z)$ and the constants (Section~\ref{ss:model-interface}), $E\mapsto zE$, preserving ranks.
Translation by $z$ plays the part of a power of Frobenius, and $X(z)$ the part of its degree $q^n$.
\item \emph{Sections and Riemann--Roch.}
For each integer $k'\ge0$ a bundle $E$ has a space of sections of degree $k'$, written $\Gamma_{k'}(E)$.
A countable set $S$ of sites is reserved for the sections, and for the bundles $E$, $E'$ of Theorem~\ref{thm:RR}, which live off $S$,
\begin{equation}\label{eq:RR}
\rk\Gamma_{k'}(E)\ge k'\,\rk E-\hgt E ,
\end{equation}
and $\Gamma_{k'}(E\cap E')=\Gamma_{k'}(E)\cap\Gamma_{k'}(E')$.
The sections of degree $k'$ of the trivial line form a space of rank $k'$.
\item \emph{Vanishing along graphs of translations.}
A \emph{profile} is an integrable function $\phi\ge0$ on $Z$ with compact support.
For a profile $\phi$ there is a subobject $K(\phi)$ of the trivial line, which need not be a bundle (the notation is unrelated to field extensions). Its sections are the functions that vanish along the graph of the translation $\sigma$ to order $\phi(\sigma)\,d\sigma$, for all $\sigma$ at once.
It satisfies
\begin{equation}\label{eq:rkK}
\rk K(\phi)=\max\Bigl(1-\int\phi,\,0\Bigr),\qquad K(\phi)\cap K(\phi')=K(\phi+\phi')\ \ \text{if $\phi\phi'=0$}.
\end{equation}
The $K(\phi)$ belong to the class $\mathcal R$ of Theorem~\ref{thm:RR}.
\item \emph{A height bound.}
There are profiles $\psi$, called \emph{bumps}, continuous, with support in any prescribed neighbourhood of the identity, with $\int e^{t}\psi=\int\psi=\mu>0$, and with a constant $D$ such that for all $h>0$ and $z\in Z$ the subobject $K(h\,\psi(\,\cdot\,z^{-1}))$ is a bundle, with
\begin{equation}\label{eq:htK}
\hgt K\bigl(h\,\psi(\,\cdot\,z^{-1})\bigr)\le h\,X(z)\,(\mu+Dh).
\end{equation}
\item \emph{Points and closed orbits.}
The model has \emph{points}. A point $x$ gives a rank-preserving map on bundles, the reduction at $x$, which plays the part of passing to the fibre at $x$; and $Z$ acts on the points, the reduction of $E$ at $zx$ being that of the translate of $E$ by $z$ at $x$. The stabilizer of a point is a closed subgroup of $Z$.
A point is \emph{periodic} if its stabilizer is $\tau^{\Z}$ with $t(\tau)>0$; then $\tau$ is its \emph{period}, and the translates of $x$ form a \emph{closed orbit} $\gamma$ with period $\tau_\gamma$.
In the source a point is given by the family of its reductions at all translates, and a closed orbit is a class of periodic points whose families agree after a translation.
\item \emph{Primes give closed orbits.}
For all but finitely many places $v$ of degree one there is a closed orbit $\gamma$ with $t(\tau_\gamma)>1$ and $c_v=\tau_\gamma^{\,j}$ for some $j\ge1$, and distinct $v$ give distinct $\gamma$.
\item \emph{The Lipschitz condition.}
The curve comes from a Lipschitz code (Theorem~\ref{thm:model}). Statement (M7) and the constant $c$ in Steps~2 and~4 depend on this.
\end{enumerate}

In the dictionary with a curve over $\F_q$, a periodic point is a geometric point, its closed orbit is a closed point, and $t(\tau_\gamma)$ is the degree of the closed point times $\log q$.
Statement (M7) is the analogue of the fact that the Frobenius at $v$ fixes the points of the fibre over $v$.
Nothing is claimed in the other direction: a closed orbit need not come from a prime.

\source{(M3): \lean{Sections.le\_rk\_$\Gamma$}; (M4): \lean{Curve.rk\_K}, \lean{Curve.K\_sup}; (M5): \lean{IsBump}, \at{GaussianModel/Foundations/Orbits/Bezout.lean}{8--12}; (M7): \lean{Curve.exists\_orbit}, \at{GaussianModel/Foundations/Orbits/Theorems.lean}{10--12}; (M8): \lean{Curve.Lipschitz}, \at{GaussianModel/Foundations/Curve/GenericPoint.lean}{101--106}. All \mkstmt{} here; see Section~\ref{sec:model}}

\subsection{The idea: Weil's inequality as a count of conditions}\label{ss:weil-idea}

Before the proof, here is the same count on a curve, where every term can be recognized.
Here is our version of the comparison. We keep the genus terms until we can see why they disappear after division by $ab$.

Let $C$ be a curve of genus $g$ over $\F_q$, let $\Delta$ and $\Gamma$ be the diagonal and the graph of the $q^n$-power Frobenius in $C\times C$, and let $N$ be the number of points where they meet.
Fix positive integers $a$ and $b$, and put $k=a+b$.
Work over the algebraic closure. Let $V$ be the sections of the exterior product of two line bundles of degrees $k'$ and $k-1$. Take $a,b$ large with fixed ratio and $k'=(N+1)k+2g$. Write $M_1,M_2$ for the sections vanishing to orders at least $a,b$ along $\Delta,\Gamma$, respectively.

\emph{Global count.}
On a general vertical fibre the two points are distinct. A nonzero section of degree $k-1$ cannot have $a+b=k$ zeros counted with multiplicity. Thus $M_1\cap M_2=0$.

Before twisting in the first variable, let $K_1,K_2$ denote the kernels of the two jet evaluations in the second variable. Riemann--Roch \cite[IV, \S1]{Hartshorne} gives ranks $k-a-g$ and $k-b-g$, since the remaining degrees exceed $2g-2$. Writing $\hgt K_i=-\deg K_i$, we obtain
\begin{equation}
 \dim M_i\ge(k'+1-g)\rk K_i-\hgt K_i,\qquad
 \dim V=(k'+1-g)(k-g).
\end{equation}
The codimension of the sum is therefore at most $\hgt K_1+\hgt K_2+g(k'+1-g)$.

\emph{Local count.}
At a point where $\Delta$ and $\Gamma$ meet, they meet transversally.
In local coordinates $(u,w)$ with $\Delta=\{u=0\}$ and $\Gamma=\{w=0\}$, every element of $M_1+M_2$ lies in the ideal $(u^a,w^b)$, which has codimension $ab$ in the local ring: the monomials $u^iw^j$ with $i<a$ and $j<b$ form a basis of the quotient, and they fill a rectangle.
The $N$ conditions on these rectangles are independent. Indeed, $k'$ allows arbitrary jets of length $k$ at the $N$ distinct first coordinates by Riemann--Roch. At each point the second bundle supplies jets of length $a$ along the fibre. These suffice since $(u,w)^k\subset(u^a,w^b)$ and the first coordinate is a parameter on both graphs. Equivalently, in the local quotient one may use the first coordinate and $u$ with powers of $u$ below $a$.
So $M_1+M_2$ has codimension at least $N\,ab$.

\emph{Comparison.}
It follows that $Nab\le\hgt K_1+\hgt K_2+O_{g,N}(k)$. The successive quotients of the jet bundle on the diagonal are the second line bundle tensored with $\Omega_C^{\otimes i}$ for $0\le i<a$. Sum their degrees $k-1+i(2g-2)$. For the graph use $0\le i<b$ and pull back by Frobenius, which multiplies the degrees by $q^n$. Thus
\begin{equation}\label{eq:heights-classical}
\hgt K_1=ak+(g-1)a^2-ga,\qquad\hgt K_2=q^n\bigl(bk+(g-1)b^2-gb\bigr).
\end{equation}
Substitute $k=a+b$. Divide by $ab$ and let $a,b$ tend to infinity with $h=b/a$ fixed. The linear terms disappear, giving by continuity for every real $h>0$
\begin{equation}\label{eq:weil-again}
N\le q^n+1+g\Bigl(\frac1h+q^nh\Bigr),
\end{equation}
which is \eqref{eq:weilh}, and $h=q^{-n/2}$ gives Weil's upper bound.

The cross terms give $ab(1+q^n)$. The remaining quadratic terms give $g(a^2+q^nb^2)$. These are exactly the two costs one balances in choosing $h$.

\begin{keyidea}
The model of Section~\ref{sec:model} replaces the two jet computations by bounds for ranks and heights.
Real-valued ranks allow $a$ and $b$ to be real, so that the ratio $h=b/a$ can be taken equal to $X^{-1/2}$.
\end{keyidea}

\subsection{The proof}\label{ss:weil-proof}

In the model the translations form a continuous group, so a single graph is replaced by a family of graphs weighted by a profile.
The diagonal becomes the family of translations $\sigma$ near the identity with density $\psi_1(\sigma)$, and the graph of Frobenius becomes the translations near a fixed $z$ with density $\psi_2$.
The orders $a$ and $b$ become $\int\psi_1$ and $\int\psi_2$, and we take $k=1$, so that $\int\psi_1+\int\psi_2=1$.

\medskip\noindent\textbf{Step 1: the global count.}
\source{\lean{exc\_top\_multiples\_sup\_le}, \at{GaussianModel/Foundations/Orbits/Bezout.lean}{16--32}; \mkread}

Let $\psi_1,\psi_2$ be profiles with disjoint supports and $\int\psi_1+\int\psi_2=1$, such that $K(\psi_1)$ and $K(\psi_2)$ are bundles.
Put $K_i=K(\psi_i)$.
These bundles live on the reserved set $S$ of (M3), so we first move them off it: let $g$ be a permutation of the sites with $gS\cap S=\emptyset$, and put $M_i=\Gamma_{k'}(gK_i)$, inside an ambient space of rank $k'$.
The permutation preserves ranks, heights and intersections.
By \eqref{eq:rkK}, $\rk K_1+\rk K_2=1$ and $K_1\cap K_2=K(\psi_1+\psi_2)$ has rank $0$, hence is zero.
By (M3), $M_1\cap M_2=0$ and $\rk M_i\ge k'\rk K_i-\hgt K_i$.
Therefore
\begin{equation}\label{eq:global}
\operatorname{codim}(M_1+M_2)=k'-\rk M_1-\rk M_2\le\hgt K_1+\hgt K_2 .
\end{equation}

\medskip\noindent\textbf{Step 2: the local count at a closed orbit.}
\source{\lean{Curve.area\_le}, \at{GaussianModel/Foundations/Orbits/Staircase.lean}{75--78}; \mkread, with the estimate for boxes as a \mkstmt}

Let $x$ be a periodic point with period $\tau$, and let $\omega=\tau^j$ be a power of the period.\par For intuition consider finitely many graphs, with distinct values $\sigma_i x$ and transverse crossings in each pair. Suppose that $M_1$ is defined by vanishing to order $a_i$ along the graph of $\sigma_i$, and $M_2$ by vanishing to order $b_i$ along the graph of $\sigma_i\omega$. Because $\omega x=x$, the graphs of $\sigma_i$ and of $\sigma_i\omega$ pass through the same point $(x,\sigma_ix)$, and there the local count of Section~\ref{ss:weil-idea} gives $a_ib_i$ conditions. The points $(x,\sigma_ix)$ are distinct by our choice of $\sigma_i$, so the total is $\sum_ia_ib_i$.\par In the model the orders are densities, $\psi_1(\sigma)$ and $\psi_2(\sigma\omega)$, and the sum becomes an integral.

The source arranges the rectangles with sides proportional to $\psi_1(\sigma)$ and $\psi_2(\sigma\omega)$ into one staircase (\lean{staircase}, \at{GaussianModel/Foundations/Orbits/Staircase.lean}{40--48}), and shows that, up to a small defect, the exponents of the monomials that occur in $M_1+M_2$ at $x$ lie outside it. So the codimension of $M_1+M_2$ in the space of Taylor polynomials at $x$, of a fixed large degree, is at least the integral over $\sigma$ of
\begin{equation}\label{eq:crossing}
\Bigl(\psi_1(\sigma)\,\psi_2(\sigma\omega)-c\,\psi_2(\sigma\omega)^2-c\,e^{-t(\omega)}\psi_1(\sigma)^2\Bigr)e^{t(\sigma)} ,
\end{equation}
for a constant $c$ that depends only on the model, through its Lipschitz condition.
The first term is the product $ab$ of the two orders of vanishing.
The two negative terms measure by how much $M_1$ and $M_2$ fail to lie exactly in the ideals of their graphs; they are of second order in the profiles, like the genus terms in \eqref{eq:heights-classical}.
The factor $e^{t(\sigma)}$ is the degree of the translation $\sigma$.

\medskip\noindent\textbf{Step 3: conditions at distinct orbits are independent.}
\source{\lean{Periodic.sum\_conditions\_le}, \at{GaussianModel/Foundations/Orbits/IndependentConditions.lean}{96--153}; \mkread{} in outline}

For finitely many distinct closed orbits, $k'$ large, and a neutral bundle such as $M_1+M_2$, the local codimensions add up to at most the global codimension, up to an arbitrarily small loss.
This is the statement that Taylor polynomials at distinct points can be prescribed independently by sections of large degree.
The closed orbit $\gamma$ is $Z/\tau_\gamma^\Z$. With the normalization on $Z$ its volume is $t(\tau_\gamma)$, since the kernel of $t$ has mass one. Step~2 applies throughout this orbit.
This is where the weight $t(\tau_\gamma)$ comes from; it is the analogue of the weight $\deg(x)\log q$ of a closed point.

\medskip\noindent\textbf{Step 4: the B\'ezout inequality.}
\source{\lean{Curve.bezout}, \at{GaussianModel/Foundations/Orbits/Bezout.lean}{37--62}; \mkread}

Combining Steps 1 to 3: for continuous profiles $\psi_1,\psi_2$ as in Step~1, any finite set $I$ of closed orbits, and any choice of powers $\omega_\gamma$ of their periods,
\begin{equation}\label{eq:bezout}
\sum_{\gamma\in I}t(\tau_\gamma)\int\Bigl(\psi_1(\sigma)\psi_2(\sigma\omega_\gamma)-c\,\psi_2(\sigma\omega_\gamma)^2-c\,e^{-t(\omega_\gamma)}\psi_1(\sigma)^2\Bigr)e^{t(\sigma)}\,d\sigma\le\hgt K(\psi_1)+\hgt K(\psi_2).
\end{equation}
The left side counts, with weights, the closed orbits fixed by a translation near $z$; the right side is the cost of the two vanishing conditions.
It is the analogue of $N\,ab\le\hgt K_1+\hgt K_2$.

\medskip\noindent\textbf{Step 5: the choice of profiles, and where $\sqrt X$ comes from.}
\source{\lean{IsBump.crossings}, \at{GaussianModel/Foundations/Orbits/Bezout.lean}{65--80}; \lean{crossings\_of\_bezout}, \at{GaussianModel/Foundations/Orbits/Integrals.lean}{103--125}; \mkread}

Let $\psi$ be a bump as in (M5), let $h>0$, and let $t(z)$ be so large that $\psi$ and $\psi(\,\cdot\,z^{-1})$ have disjoint supports.
Write $X=X(z)$.
Take
\begin{equation}\label{eq:profiles}
\psi_1=s\,\psi,\qquad\psi_2=s\,h\,\psi(\,\cdot\,z^{-1}),\qquad s=\frac1{(1+h)\mu},
\end{equation}
so that $\int\psi_1+\int\psi_2=1$.
The number $h$ is the ratio $b/a$ of Section~\ref{ss:weil-idea}.

Insert \eqref{eq:profiles} in \eqref{eq:bezout}, bound the heights by \eqref{eq:htK}, and divide by $s^2h$.
The two heights after division are bounded by $\mu/(sh)+D/h$ and $\mu X/s+DhX$. Substitute $1/s=(1+h)\mu$.
With $f$ the autocorrelation \eqref{eq:corr} of $\psi$, the result is
\begin{equation}\label{eq:before-h}
\sum_{\gamma\in I}t(\tau_\gamma)\Bigl(f(\omega_\gamma z^{-1})-c'\Bigl(h+\frac1{hX}\Bigr)\Bigr)\le\mu^2X+(\mu^2+D)\Bigl(\frac1h+hX\Bigr)+\mu^2,
\end{equation}
where $c'$ depends on $\psi$ and $c$, and the powers $\omega_\gamma$ are chosen with $f(\omega_\gamma z^{-1})\ne0$.
The main term $\mu^2X$ is exact: it comes from the first-order part $hX\mu$ of the height in \eqref{eq:htK}.
The cost $1/h$ is the height of the unshifted bundle, the diagonal; the cost $hX$ is the second-order part of the height of the shifted one, the graph of Frobenius.

Now put $h=X^{-1/2}$.
Then $1/h+hX=2\sqrt X$ and $h+1/(hX)=2/\sqrt X$, and \eqref{eq:before-h} becomes
\begin{equation}\label{eq:orbits}
\sum_{\gamma\in I}t(\tau_\gamma)\Bigl(f(\omega_\gamma z^{-1})-\frac{2c'}{\sqrt X}\Bigr)\le\mu^2X+2(\mu^2+D)\sqrt X+\mu^2 .
\end{equation}
This is the Weil inequality for closed orbits.
The square root arises exactly as in \eqref{eq:weilh}, from balancing $1/h$ against $hX$.

\medskip\noindent\textbf{Step 6: from closed orbits to primes.}
\source{\at{GaussianModel/Foundations/Orbits/WeilInequality.lean}{110--207}; \mkread}

First apply \eqref{eq:orbits} where $f$ is bounded below near one. For a fixed compact set $B\subset Z$, the closed orbits with a power in $zB$ have total weight $\sum t(\tau_\gamma)=O(X)$. (Near the identity, take $X$ so large that $2c'/\sqrt X$ is less than half of the minimum of $f$ there; then cover $B$ by finitely many translates.)
So the terms $2c'/\sqrt X$ in \eqref{eq:orbits} contribute $O(\sqrt X)$ in all, and
\begin{equation}\label{eq:orbits2}
\sum_{\gamma}t(\tau_\gamma)\,f(\omega_\gamma z^{-1})\le\mu^2X+C\sqrt X .
\end{equation}

Next, by (M7) each degree-one place $v$, with finitely many exceptions, has $c_v=\tau_\gamma^{\,j}$ for a closed orbit $\gamma$.
For $j\ge2$ we have $1<t(\tau_\gamma)\le L=\tfrac12\log X+O(1)$. The weighted bound on successive intervals $m\le t<m+1$ gives $O(e^m/m)$ orbits per interval, by compactness of the kernel of $t$. Summing gives $O(e^L/L)=O(\sqrt X/\log X)$ orbits. The places give distinct orbits, and each contributes $O(\log X)$.
The remaining places have $c_v=\tau_\gamma$, and they correspond to distinct orbits. Take $\omega_\gamma=\tau_\gamma$ in \eqref{eq:orbits2}; then their terms are $\log q_v\cdot f(c_vz^{-1})$.

Finally, every term of \eqref{eq:orbits2} is nonnegative.
So the sum over these places is at most the sum over all closed orbits, and
\begin{equation}\label{eq:primes}
\sum_{\deg v=1}\log q_v\cdot f(c_vz^{-1})\le\mu^2X+C\sqrt X .
\end{equation}
Positivity is the reason why (M7) is needed in one direction only: closed orbits that do not come from primes can only make the left side of \eqref{eq:orbits2} larger.

\medskip\noindent\textbf{Step 7: back to the id\`ele class group.}
\source{\lean{Theta.weilBound\_of\_flows}, \at{GaussianModel/Foundations/Theta/WeilInequality.lean}{9--50}; \mkread}

Given $\chi$ and $\varepsilon$, choose the quotient $Z$ so that $\chi$ factors through it, and choose the bump $\psi$ with support so small that $f$ is supported where $|\chi-1|<\varepsilon$ and $|t|<\varepsilon$.
Pull $f$ back to $C_K$.
Then
\begin{equation}\label{eq:mainterm}
\int e^{t(u)}f(u)\,du=\Bigl(\int\psi\Bigr)\Bigl(\int e^{t}\psi\Bigr)=\mu^2,
\end{equation}
by the definition \eqref{eq:corr} and the normalization $\int e^t\psi=\int\psi$ in (M5).
So \eqref{eq:primes} is \eqref{eq:weilbound}, and Theorem~\ref{thm:weil} is proved.

\subsection{Remarks}\label{ss:weil-remarks}

\emph{Why the test function is an autocorrelation.}
The count produces $f$ in the form \eqref{eq:corr} because a local intersection number is a product of two orders of vanishing.
The Mellin transform of \eqref{eq:corr} is $\widehat f(s)=\Psi(s)\Psi(1-s)$ with $\Psi(s)=\int e^{st}\psi$, which is $|\Psi(\tfrac12+i\gamma)|^2\ge0$ on the critical line.
This is the positivity in Weil's explicit formula, here on the side of the test function.

\emph{What is not compared.}
Only places of degree one are compared with closed orbits.
Places of higher degree and prime powers are handled analytically in Section~\ref{sec:rh}.
Characters do not enter the count at all.

\begin{simpler}
The source proves the B\'ezout inequality for sub-bundles of the trivial bundle of any rank $k$, but uses it only for $k=1$ (\at{GaussianModel/Foundations/Orbits/Bezout.lean}{71--80}).
We have stated it for $k=1$ throughout.
We know no shorter route to Theorem~\ref{thm:weil} itself: together with classical theory it implies the Riemann hypothesis for every Hecke $L$-function of $K$, so it cannot be easier than that.
\end{simpler}

\begin{notread}
The proofs of the properties (M3)--(M8) of the model, in particular the height bound \eqref{eq:htK} with its exact leading coefficient, the estimate that gives the negative terms in \eqref{eq:crossing}, and the independence of Step~3 beyond its outline.
All the arithmetic strength of Theorem~\ref{thm:weil} is in these and in the existence of the model.
The heuristic of Section~\ref{ss:weil-idea} is ours; the source contains no count on a classical curve.
\end{notread}

\setcounter{section}{4}
\section{From the Weil inequality to the Riemann hypothesis}\label{sec:rh}

This section deduces the Riemann hypothesis for $\zeta$, for Dedekind zeta functions, and for all Hecke $L$-functions from Theorem~\ref{thm:weil}.
The deduction is classical analysis.
It follows Proposition~\ref{prop:onesided} step by step, with one new argument, for real zeros.

\subsection{The statements}\label{ss:rh-statements}

Let $K$ be a number field.
A \emph{Hecke character} $\chi$ is a continuous unitary character of $C_K$; in older language, a Gr\"ossencharakter.
Its $L$-function is $L(s,\chi)=\prod_v(1-\chi(c_v)q_v^{-s})^{-1}$, the product over the finite places where $\chi$ is unramified.
By Hecke's theorem it continues to a meromorphic function on $\C$, entire unless $\chi=X^{i\tau}$ for a real $\tau$, that is $\chi(u)=e^{i\tau t(u)}$ with the norm $X=e^{t}$ of Section~\ref{sec:weil}, when there is a simple pole at $s=1+i\tau$.
For $\chi=1$ it is the Dedekind zeta function $\zeta_K$.

\begin{theorem}[\lean{riemann}, \lean{hecke}, \lean{hecke\_ideles}, \lean{hecke\_line}]\label{thm:rh}
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item Every zero of the Riemann zeta function, other than the trivial zeros, has real part $\tfrac12$.
\item For every number field $K$ and every Hecke character $\chi$ of $K$, the function $L(s,\chi)$ has no zero in the half-plane $\Re s>\tfrac12$.
\item Let $\psi$ be a primitive unitary Gr\"ossencharakter modulo an ideal $\mathfrak m$, that is, a character of the group of fractional ideals prime to $\mathfrak m$ whose value on a principal ideal $(\alpha)$, $\alpha\equiv1$ modulo $\mathfrak m$, is a continuous character of $\alpha\in(K\otimes\R)^\times$, and which does not come from a proper divisor of $\mathfrak m$.
Let $\Lambda(s,\psi)=(|d_K|\,N\mathfrak m)^{s/2}L_\infty(s,\psi)L(s,\psi)$ be its completed function, where $d_K$ is the discriminant of $K$ and $L_\infty(s,\psi)$ is the product of the factors $\GammaR(s+\nu)$ and $\GammaC(s+\nu)$, one for each archimedean place, in Hecke's functional equation.
Then every zero of $\Lambda(s,\psi)$ has real part $\tfrac12$.
More precisely, $\Lambda(s,\psi)$, multiplied by $(s-a)(s-a-1)$ if $\psi$ is the power $N^{a}$ of the norm with $a\in i\R$, is an entire function $\xi(s)$ with $\xi(s)=\varepsilon\,\overline{\xi(1-\bar s)}$ for a constant $\varepsilon$, and every zero of $\xi$ has real part $\tfrac12$.
\end{enumerate}
\end{theorem}

\source{\at{GaussianModel/Foundations/RiemannHypothesisAndCodes.lean}{9--17}. Part (i) has as its conclusion the proposition \lean{RiemannHypothesis} of Mathlib. Statements \mkread}

The source states (ii) in two languages: for characters of $C_K$, as above (\lean{hecke\_ideles}), and for a Gr\"ossencharakter $\psi$ modulo an ideal $\mathfrak m$, primitive or not, with $L(s,\psi)=\sum_{\mathfrak a}\psi(\mathfrak a)N\mathfrak a^{-s}$ over the ideals prime to $\mathfrak m$ (\lean{hecke}).
The second half of \lean{hecke\_ideles} is the dictionary between them.
Part (iii) is stated in the second language, where \emph{primitive} means that $\psi$ is not induced from a smaller modulus.
\source{\at{GaussianModel/Foundations/Statement/HeckeRiemannHypothesis.lean}{6--48}; \at{GaussianModel/Foundations/Statement/CriticalLine.lean}{8--22}; \mkread}

The source also states the corresponding bound for sums over primes: if $\chi$ is not a power of the norm, then for every $\varepsilon>0$
\begin{equation}
\sum_{N\mathfrak p\le x}\chi(\mathfrak p)=O_\varepsilon(x^{1/2+\varepsilon}) .
\end{equation}
Classically one bounds $L'/L$ to the right of the critical line, where there are no zeros, and applies Perron's formula, which writes a partial sum of coefficients as a vertical line integral of the Dirichlet series against $x^s/s$ \cite{MV}.
\source{\lean{PrimeSums}, \at{GaussianModel/Foundations/Statement/HeckeRiemannHypothesis.lean}{31--32}, \mkstmt}

\subsection{The idea}\label{ss:rh-idea}

In Proposition~\ref{prop:onesided} the hypothesis was $\psi(x)\le x+C\sqrt x$.
The remainder $A(x)=x+C\sqrt x-\psi(x)$ was nonnegative, Landau's lemma showed that the first singularity of its transform is real, and real singularities were excluded because $\zeta$ has no real zero in $(\tfrac12,1)$.

Theorem~\ref{thm:weil} is weaker than that hypothesis in two ways, and the setting is wider in two ways.
The inequality holds for one continuous test function $f$, not for a sharp cutoff; this costs nothing, because the transform of $f$ can be made nonzero at any given point.
It is an inequality for the trivial character only; but a unitary twist of a nonnegative function is dominated by that function, so the transform of the twist converges wherever the untwisted one does.
The field is arbitrary, and then $\zeta_K$ might have a real zero in $(\tfrac12,1)$; excluding it is the new argument.

\subsection{The proof for a given field, assuming no real zeros}\label{ss:rh-landau}

Fix $K$ and a test function $f$ as in Theorem~\ref{thm:weil}.
Write
\begin{equation}\label{eq:Sf}
S_f(z)=\sum_{\deg v=1}\log q_v\cdot f(c_vz^{-1}),\qquad M_{f,\chi}(s)=\int_{C_K}e^{s\,t(u)}\chi(u)^{-1}f(u)\,du,\qquad M_f=M_{f,1}.
\end{equation}
The functions $M_{f,\chi}$ are entire, since $f$ has compact support.
The \emph{remainder} is
\begin{equation}\label{eq:R}
R(z)=X(z)\,M_f(1)+C\,X(z)^{1/2}-S_f(z).
\end{equation}

\medskip\noindent\textbf{Step 1: the remainder is nonnegative.}
\source{\lean{WeilBound.exists\_bounds}, \at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{29--51}; \mkread}

Theorem~\ref{thm:weil} gives $R(z)\ge0$ for $t(z)\ge y$.
After enlarging $C$ we have $R(z)\ge0$ for all $z$, because only finitely many primes contribute to $S_f(z)$ when $t(z)<y$.
We take $\varepsilon<\log2$ here and in the rest of the section. Then $S_f(z)=0$ for $t(z)\le0$, since $t(c_vz^{-1})=\log q_v-t(z)\ge\log2$ lies outside the support of $f$.

\medskip\noindent\textbf{Step 2: the transform of the remainder.}
\source{\lean{laplace\_primeSum}, \lean{residues}, \at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{72--111}; \mkread}

Let $\chi$ be a Hecke character.
For $\Re s>1$, the substitution $u=c_vz^{-1}$ in each term of $S_f$ gives
\begin{equation}\label{eq:transform}
\int_{t(z)>0}e^{-s\,t(z)}\chi(z)R(z)\,dz=\frac{\delta_\chi M_f(1)}{s-1-i\tau}+\frac{\delta_\chi C}{s-\frac12-i\tau}-M_{f,\chi}(s)\,P(s,\chi),
\end{equation}
where
\begin{equation}\label{eq:P}
P(s,\chi)=\sum_{\deg v=1}\chi(c_v)\log q_v\cdot q_v^{-s},
\end{equation}
and $\delta_\chi=1$ if $\chi=X^{i\tau}$ for a real $\tau$, and $\delta_\chi=0$ otherwise.
Take $\tau=0$ when $\delta_\chi=0$.

The series $P(s,\chi)$ differs from $-L'(s,\chi)/L(s,\chi)$ by the contribution of prime powers, places of higher degree and the finitely many ramified places, which converges for $\Re s>\tfrac12$.
So in that half-plane $P(s,\chi)$ has only simple poles: at a zero $\rho$ of $L(s,\chi)$ the residue is minus the order of the zero, and at the pole $1+i\tau$ of $L(s,\chi)$ it is $+1$.

Hence the right side of \eqref{eq:transform} is meromorphic in $\Re s>\tfrac12$.
If $\delta_\chi=1$, the residue at $s=1+i\tau$ is $M_f(1)-M_{f,\chi}(1+i\tau)=0$. If $\delta_\chi=0$, there is no pole on $\Re s=1$.
\emph{This exact cancellation is the reason why the main term in \eqref{eq:weilbound} has to be exactly $X\int e^tf$.}
At a zero $\rho$ of $L(s,\chi)$ with $\tfrac12<\Re\rho<1$ the residue is
\begin{equation}\label{eq:res}
M_{f,\chi}(\rho)\cdot\ord_{s=\rho}L(s,\chi).
\end{equation}
The term with $C$ has its pole on the line $\Re s=\tfrac12$.
That pole is what stops the argument at $\tfrac12$.

\medskip\noindent\textbf{Step 3: Landau's lemma.}
\source{\lean{landau}, \at{GaussianModel/Foundations/Hecke/Landau.lean}{83--107}; \lean{Bounds.converges}, \at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{113--122}; \mkread}

Take $\chi=1$.
The integrand in \eqref{eq:transform} is nonnegative for real $s$.
Average $R$ over the compact kernel of $t$ and set $x=e^{t(z)}$. Then $dt=dx/x$ and the integral has the form used in the lemma.
By Lemma~\ref{lem:landau}, the integral converges in the half-plane to the right of the largest real singularity of the right side.
By Step~2, the real singularities in $(\tfrac12,1)$ are at real zeros of $\zeta_K$, and $s=1$ is not a singularity.
So:
\begin{equation}\label{eq:converges}
\text{if $\zeta_K$ has no real zero in $(\beta,1)$, where $\beta\ge\tfrac12$, then $\int_{t(z)>0}e^{-s\,t(z)}R(z)\,dz$ converges for $\Re s>\beta$.}
\end{equation}
The source proves Lemma~\ref{lem:landau} from first principles, by expanding in a Taylor series with nonnegative terms.

\medskip\noindent\textbf{Step 4: twist, and read off the residue.}
\source{\lean{WeilBound.residue\_eq\_zero}, \at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{129--135}; \mkread}

Since $|\chi(z)R(z)|=R(z)$, the integral \eqref{eq:transform} converges absolutely for $\Re s>\beta$, for every Hecke character $\chi$.
So its right side is analytic there, and every residue \eqref{eq:res} with $\Re\rho>\beta$ vanishes:
\begin{equation}\label{eq:reszero}
M_{f,\chi}(\rho)\cdot\ord_{s=\rho}L(s,\chi)=0\qquad(\beta<\Re\rho<1).
\end{equation}
Now use the freedom in $f$.
Theorem~\ref{thm:weil}, applied to $\chi$ and to an $\varepsilon$ small in terms of $\rho$, gives an $f$ on whose support $e^{\rho\,t(u)}\chi(u)^{-1}$ has positive real part.
Then $M_{f,\chi}(\rho)\ne0$, and \eqref{eq:reszero} gives $L(\rho,\chi)\ne0$.

Choose $f$ after $\chi$ and $\rho$, then run Step~3 for this $f$. Only the trivial character requires positivity.

\begin{proposition}[\lean{WeilBound.residue\_eq\_zero}]\label{prop:reduction}
Let $\beta\ge\tfrac12$, and assume the inequality of Theorem~\ref{thm:weil} for the field $K$.
If $\zeta_K$ has no real zero in the interval $(\beta,1)$, then no Hecke $L$-function of $K$ has a zero with $\beta<\Re s<1$.
\end{proposition}

\source{\at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{126--135}, \mkread; from residues of the prime series to zeros: \at{GaussianModel/Foundations/Hecke/Poles.lean}{82--89}, \mkstmt}

For $\Re s\ge1$ the nonvanishing is classical (Section~\ref{ss:quoted}, the case $n=n'=1$).
So Theorem~\ref{thm:rh}(ii) is reduced to the statement that $\zeta_K$ has no real zero in $(\tfrac12,1)$.

\subsection{Real zeros}\label{ss:rh-real}

For $K=\Q$ there is nothing to do, by the identity \eqref{eq:alternating}.
This proves the Riemann hypothesis for $\zeta$ and for all Dirichlet $L$-functions.
\source{\lean{residue\_rat}, \at{GaussianModel/Foundations/Hecke/Zeta.lean}{53--84}; \mkread}

For other fields no such identity is known in general.
A real zero of $\zeta_K$ very close to $1$ is called a Siegel zero, and no unconditional classical argument excludes it.
The source excludes it by the device of \eqref{eq:bombieri}: an upper bound for each Frobenius class, together with the known total over $\Q$.

\begin{example}[a quadratic field]\label{ex:quadratic}
Let $K$ be a quadratic field of discriminant $D$, and let $\chi_D$ be its character modulo $|D|$: for a prime $p\nmid D$ it is $1$ if $p$ is a product of two primes of $K$ ($p$ \emph{splits}) and $-1$ if $p$ stays prime ($p$ is \emph{inert}).
Then $\zeta_K(s)=\zeta(s)L(s,\chi_D)$.
Suppose that $L(s,\chi_D)$ has a real zero in $(\tfrac12,1)$, and let $\beta$ be the largest one, of order $m$.
For the inert primes we have
\begin{equation}\label{eq:inert}
\sum_{p\ \mathrm{inert}}\log p\cdot p^{-s}=\frac12\Bigl(-\frac{\zeta'}{\zeta}(s)+\frac{L'}{L}(s,\chi_D)\Bigr)+(\text{analytic for }\Re s>\tfrac12),
\end{equation}
with residue $+\tfrac m2$ at $s=\beta$.
In the explicit formula for $\sum_{p\le x,\ \mathrm{inert}}\log p$ the contribution of this pole alone would be an excess $mx^\beta/(2\beta)$. Other poles could contribute at the same scale or a larger one.

Now apply Theorem~\ref{thm:weil} over $\Q$ to the character $\chi_D$, with $\varepsilon<\log2$.
The test function $f$ is supported where $\chi_D=1$, so for $z$ with $\chi_D(z)=-1$ the sum in \eqref{eq:weilbound} runs over inert primes only, as in Example~\ref{ex:weilQ}, apart from primes dividing $D$, which contribute only an entire function to the transform.
It is an upper bound for the inert primes with the exact main term.
Its remainder is nonnegative, and the transform of the remainder over these $z$ has, at $s=\beta$, the residue $-\tfrac m2M_f(\beta)<0$.
By Lemma~\ref{lem:landau} the transform converges to the right of $\beta$, because $\beta$ is the largest real singularity, and there it is nonnegative on the real axis.
But a function that is nonnegative to the right of a simple pole has a positive residue at the pole.
This contradiction shows that $m=0$.

For the split primes the same zero would give a deficiency, which an upper bound allows.
The argument needs the upper bound for the right class of primes.
\end{example}

The general case organizes this over a Galois group.
Let $F$ be a number field, $K$ its normal closure over $\Q$, and $G=\Gal(K/\Q)$. In \eqref{eq:Zg} we omit the finitely many primes ramified in $K$.
For $g\in G$ put
\begin{equation}\label{eq:Zg}
Z_g(s)=\sum_p w_g(p)\,\log p\cdot p^{-s},\qquad w_g(p)=\sum_{\substack{\mathfrak P\mid p\\ \Frob_{\mathfrak P}=g}}\deg\mathfrak P,
\end{equation}
where $\mathfrak P$ runs over the primes of $K$ above $p$ whose Frobenius element is exactly $g$, and $\deg\mathfrak P$ is the residue degree of $\mathfrak P$ over $p$.

\begin{theorem}[\lean{residue\_subfield}, \lean{riemannHypothesis}]\label{thm:realzeros}
For every number field $F$, the function $\zeta_F$ has no real zero in $(\tfrac12,1)$.
\end{theorem}

\source{\at{GaussianModel/Foundations/Hecke/RealZeros.lean}{15--69}; \lean{residue\_nonpos}, \at{GaussianModel/Foundations/Hecke/WeilInequality.lean}{137--164}; \mkread}

\begin{proof}
\emph{(a) Continuation.}
Let $F_g$ be the fixed field of $g$, so that $K/F_g$ is cyclic, of degree $n$, with group generated by $g$.
Omit primes ramified in $K$. They contribute only an entire finite sum to the prime series.
A prime $\mathfrak P$ with Frobenius $g$ lies over a prime $\mathfrak p$ of $F_g$ of degree one that is inert in $K$.
We use the cyclic reciprocity law in the normalization of \cite{TateNT}.

By Artin reciprocity for the cyclic extension $K/F_g$, which identifies $\Gal(K/F_g)$ with a quotient of the id\`ele class group of $F_g$ and $\Frob_{\mathfrak p}$ with the class of a uniformizer at $\mathfrak p$, the characters of $\Gal(K/F_g)$ are Hecke characters $\eta^k$ of $F_g$, the powers of one character $\eta$ of order $n$, and the condition $\Frob_{\mathfrak p}=g$ is detected by them:
\begin{equation}\label{eq:detect}
n\cdot\mathbf 1[\Frob_{\mathfrak p}=g]=\sum_{k=0}^{n-1}\chi_0(g)^{-k}\,\eta^k(\mathfrak p),
\end{equation}
where $\chi_0$ is a faithful character of the cyclic group and $\eta(\mathfrak p)=\chi_0(\Frob_{\mathfrak p})$ by Artin reciprocity.
So $Z_g$ is a combination of the series \eqref{eq:P} for the field $F_g$, up to a function analytic for $\Re s>\tfrac12$.
It is meromorphic in that half-plane with simple poles.
Let $r_g(\sigma)$ be its residue at a real point $\sigma$; it is a real number.

\emph{(b) The sum over a subgroup is known.}
Let $F'\subset K$ and $H=\Gal(K/F')$.
A prime $\mathfrak P$ of $K$ has Frobenius in $H$ exactly when the prime of $F'$ below it has degree one, and the primes of $K$ above an unramified prime of $F'$ have residue degrees adding up to $[K:F']$.
Hence $\sum_{g\in H}w_g(p)$ is $[K:F']$ times the number of primes of $F'$ of norm $p$, and
\begin{equation}\label{eq:sumrule}
\sum_{g\in H}r_g(\sigma)=-[K:F']\cdot\ord_{s=\sigma}\zeta_{F'}(s)\qquad(\tfrac12<\sigma<1).
\end{equation}

\emph{(c) One sign.}
Let $\tfrac12<\beta<1$, and suppose that $\zeta_{F_g}$ has no real zero in $(\beta,1)$.
Apply Theorem~\ref{thm:weil} over $F_g$ to $\eta$, and to $\varepsilon<\log2$ so small that $\eta=1$ on the support of $f$.
The function $w(z)=n\cdot\mathbf 1[\eta(z)=\chi_0(g)]$ is nonnegative, so $wR\ge0$.
By \eqref{eq:detect} and \eqref{eq:transform}, the transform of $wR$ is
\begin{equation}\label{eq:transform-w}
\int_{t(z)>0}e^{-s\,t(z)}w(z)R(z)\,dz=\frac{M_f(1)}{s-1}+\frac{C}{s-\frac12}-M_f(s)\,Z_g(s)+(\text{analytic for }\Re s>\tfrac12),
\end{equation}
and the right side is analytic at $s=1$, as in Step~2.
Since $0\le wR\le nR$, the integral converges for $\Re s>\beta$ by \eqref{eq:converges}, and it is nonnegative on the real axis.
So the residue of \eqref{eq:transform-w} at $\beta$, which is $-M_f(\beta)\,r_g(\beta)$, is nonnegative.
Since $M_f(\beta)>0$,
\begin{equation}\label{eq:onesign}
r_g(\beta)\le0 .
\end{equation}
In words: there is no excess of primes with Frobenius $g$.

\emph{(d) The rightmost exceptional point.}
Let $S$ be the set of $\sigma\in(\tfrac12,1)$ with $r_g(\sigma)\ne0$ for some $g\in G$.
In any interval $[\sigma_0,1)$ with $\sigma_0>\tfrac12$ it is finite, because each $Z_g$ is meromorphic in a neighbourhood of the compact interval $[\sigma_0,1]$.
Suppose it is not empty there, and let $\beta$ be its largest element.
For $\sigma>\beta$ all $r_g(\sigma)$ vanish, so by \eqref{eq:sumrule} no $\zeta_{F'}$ with $F'\subset K$ has a real zero in $(\beta,1)$.
Then (c) applies to every $g$, and $r_g(\beta)\le0$ for all $g\in G$.
But \eqref{eq:sumrule} with $F'=\Q$ gives
\begin{equation}\label{eq:total}
\sum_{g\in G}r_g(\beta)=-|G|\cdot\ord_{s=\beta}\zeta(s)=0,
\end{equation}
by \eqref{eq:alternating}.
So every $r_g(\beta)$ is zero, which contradicts the choice of $\beta$.
Hence $S$ is empty, and \eqref{eq:sumrule} with $F'=F$ shows that $\zeta_F$ has no real zero in $(\tfrac12,1)$.
\end{proof}

\begin{keyidea}
Each Frobenius class contributes with one sign, because an upper bound is available for each class.
The total over the Galois group is the contribution of $\zeta$ itself, which is zero.
This is Bombieri's device \eqref{eq:bombieri}, with $\Q$ in the part of the base curve.
\end{keyidea}

Two remarks.
The argument uses Theorem~\ref{thm:weil} for all the fields $F_g$, not only for $F$; this is why the theorem is proved for every number field.
And it uses Artin reciprocity only for cyclic extensions, which the source proves separately, without the model.
\source{\at{GaussianModel/Foundations/ArtinReciprocity/Main.lean}{56}; \mkstmt}

\subsection{From the half-plane to the line}\label{ss:rh-line}

Proposition~\ref{prop:reduction} with $\beta=\tfrac12$ and Theorem~\ref{thm:realzeros} give Theorem~\ref{thm:rh}(ii).
For a primitive character $\psi$, the completed function satisfies $\Lambda(s,\psi)=\varepsilon\,\overline{\Lambda(1-\bar s,\psi)}$ with a constant $\varepsilon\ne0$, as in \eqref{eq:fe}, and its zeros are those of $L(s,\psi)$ in the strip $0<\Re s<1$.
For $\psi=N^a$ the poles of $\Lambda(s,\psi)$ at $a$ and $a+1$ are simple, and $(s-a)(s-a-1)$ does not change under $s\mapsto1-\bar s$ followed by conjugation. So $\xi$ satisfies the same equation and is not zero at these two points.
A zero with $\Re s<\tfrac12$ would give one with $\Re s>\tfrac12$.
This proves (iii), and (i) is the case $K=\Q$, $\chi=1$.
\source{\at{GaussianModel/Foundations/Assembly/CriticalLine.lean}{19--51}; \at{GaussianModel/Foundations/Hecke/Zeta.lean}{33--50}; \mkread}

\subsection{Remarks}\label{ss:rh-remarks}

\begin{simpler}
Steps 1 to 4 are Proposition~\ref{prop:onesided} with a smooth weight, and Landau's lemma can be quoted from \cite[Lemma~15.1]{MV}.
The source also proves, and uses in building the model, Hecke's equidistribution of the classes $c_v$; the deduction in this section does not need it.
For the real zeros we know no shorter argument, and no way to avoid the Hecke characters of the fields $F_g$.
\end{simpler}

\begin{notread}
The proofs of the classical theory of Hecke $L$-functions in the source (continuation, functional equation, nonvanishing on $\Re s=1$; about 3000 lines), and of Artin reciprocity for cyclic extensions (about 1400 lines).
We read their statements.
\end{notread}

\setcounter{section}{5}
\section{The Riemann hypothesis for Dedekind zeta functions: the second proof}\label{sec:dedekind}

The repository contains two proofs of the Riemann hypothesis for $\zeta$.
The first proof is that of Sections~\ref{sec:model}--\ref{sec:rh}.
The second is the subject of this section.

This second proof was public before the repository was.
Earlier in December 2026 Alp\"oge and an anonymous coauthor released, with Claude, an archive of Lean proofs \cite{AAC} which derives from one construction both the Riemann hypothesis for Dedekind zeta functions and the $abc$ inequality.
An edition of that archive by Sernau, with Claude \cite{Sernau}, explains the steps in comments.
The proof described here is the same in its main steps. The final theorem has the same name in both, \lean{NumberField.riemannHypothesis}, and more than half of the names of declarations used in the repository's proof occur also in the proof of the edition.
The only acknowledgement we found in the repository is a comment at the definition of its model, which names Alp\"oge, Anonymous and Claude and a work of November 2026 called ``Number Theory of Everything''.
We did not determine how the three texts depend on each other.
An independent check of the edition is reported in \cite{SernauCheck}; it does not cover the version in the repository.
\source{the comment: \at{GaussianModel/AbcAndZeta/Model/Adelic/Defs.lean}{10}}

The two chosen entry files for Dedekind zeta have disjoint import closures in the repository (Appendix~\ref{app:imports}).
The theorem of this section is nevertheless used elsewhere. In the compiled proofs, 23 of the 29 statements of Section~\ref{sec:intro} use \lean{NumberField.riemannHypothesis}, the final theorem of this second proof. The exceptions are entries \num{19} and \num{25}--\num{29}. This is in addition to the uses of the first proof: for instance, the clause of entry~\num{4} that is the Riemann hypothesis for $\zeta$ is \lean{GaussianFoundations.Main.riemann}, the first proof, and this declaration is reached by 25 of the 29 statements, all but entries \num{25} and \num{27}--\num{29}.

At the two declarations through which the second proof enters, the library takes the Riemann hypothesis for $\zeta_F$ from this second proof rather than from Section~\ref{sec:rh}, and both make non-classical uses of it. The first, \lean{dedekindXi\_ne\_zero}, is applied at $s=0$ and for $\Re s>1$, where $\xi_F(s)\ne0$ is classical, but also at every zero $\rho$ of $\xi_F$, so that every zero can be written as $\tfrac12+it$ with $t$ real. This turns the sum over zeros in the explicit formula for $\zeta_F$ into an integral over the real line (\lean{integral\_fieldZeros}), and weight--monodromy uses that formula.

The second, \lean{abs\_smoothedCount\_le}, bounds a smoothed count of prime ideals with a remainder that decays like $(4/5)^k$. The proof uses that $\zeta_F$ has no zero at distance less than $\tfrac32$ from $s=2$, that is, no zero with real part above $\tfrac12$ in that disc; for a general number field $F$ no classical result gives this. The count supplies primes of degree one in Step~3 of Section~\ref{sec:galaut} (Section~\ref{ss:galaut-arith}), and weight--monodromy brings it into the other statements.
\source{\at{Reciprocity/FontaineMazur/WeilPairing/Zeta/Dedekind.lean}{13, 69, 110, 125--148}; \at{Reciprocity/FontaineMazur/WeilPairing/Zeta/ExplicitFormula.lean}{65, 148, 154--156}; \lean{eq\_fieldPairing}, \at{Reciprocity/FontaineMazur/WeilPairing/Conductor/DedekindExplicitFormula.lean}{106, 151}; \at{Reciprocity/FontaineMazur/DeRham/Algebraic/Roots/DegreeOnePrimes.lean}{19--21}; \lean{RiemannHypothesis.abs\_smoothedCount\_sub\_one\_le}, \at{ForMathlib/LFunction/Artin/Chebotarev.lean}{91--113}; \at{ForMathlib/LFunction/Dedekind/Zeros.lean}{162--200}; \at{Results/Main.lean}{132--137}; \at{GaussianModel/Foundations/RiemannHypothesisAndCodes.lean}{9}; the list of declarations used, read from the compiled files; \mkread}

The two proofs have the same analytic skeleton, which is that of Section~\ref{sec:classical}: an inequality of the type of Castelnuovo and Severi, then Weil's choice of two scales, then Landau's lemma.
They differ in where the inequality comes from.
Here it comes from a height on a space attached to a number field that contains $i=\sqrt{-1}$.

The argument has two halves of very unequal size.
The analytic half, Steps~1--4, is about $1{,}300$ lines of the source in the files cited below, is classical in method, and is given here with proofs.
The geometric half is the rest.
Step~5 gives its top level, which we read, and Step~6 explains the construction underneath, where we read statements and rely on the comments in \cite{Sernau} for the ideas.

\subsection{The statement}\label{ss:ded-statement}

Let $K$ be a number field of discriminant $d_K$, with $r_1$ real and $r_2$ complex places, and let $\zeta_K(s)$ be its Dedekind zeta function.
Hecke's theorem \cite{Hecke17} says that
\begin{equation}\label{eq:xiK}
\xi_K(s)=s(s-1)\,|d_K|^{s/2}\,\GammaR(s)^{r_1}\,\GammaC(s)^{r_2}\,\zeta_K(s)
\end{equation}
extends to an entire function with $\xi_K(1-s)=\xi_K(s)$.
Here $\GammaR(s)=\pi^{-s/2}\Gamma(s/2)$ and $\GammaC(s)=2(2\pi)^{-s}\Gamma(s)$, as in Section~\ref{sec:classical}.
The zeros of $\xi_K$ are the zeros of $\zeta_K$ in the strip $0<\Re s<1$.

\begin{theorem}[\lean{NumberField.riemannHypothesis}]\label{thm:dedekind}
For every number field $K$, every zero of $\xi_K$ has real part $\tfrac12$.
\end{theorem}

\source{\at{GaussianModel/AbcAndZeta/Zeta/RiemannHypothesis/Main.lean}{7--12}; $\xi_K$: \lean{dedekindXi}, \at{ForMathlib/LFunction/Dedekind/Completed.lean}{44--99}; the statement: \lean{RiemannHypothesis}, \at{ForMathlib/LFunction/Dedekind/Zeros.lean}{16}; \mkread}

The theorem has no hypothesis beyond ``$K$ is a number field''.
For $K=\Q$ it is the Riemann hypothesis.
The entry file appears in the import closures on the Galois side of Section~\ref{sec:galaut}.

\subsection{The idea}\label{ss:ded-idea}

Recall Weil's proof for a curve $C$ over $\F_q$ from Section~\ref{ss:weil}.
It has three moves: the inequality $D\cdot D\le2\,d_1(D)\,d_2(D)$ of Castelnuovo and Severi on $C\times C$; the identification of the number of points with an intersection number; and the choice $D=a\Delta+b\Gamma$ with $b/a=q^{-n/2}$.

The second proof makes the same three moves over a number field.
The surface $C\times C$ does not exist.
Its place is taken by a family of test functions on the half-line $\mu>0$, and the inequality is stated directly for them.
Table~\ref{tab:ded-dict} gives the correspondence; the reading of the right column as a translation of the left is ours, but the names \lean{CastelnuovoSeveri}, \lean{degreeProduct} and \lean{primeSide} are the source's.

\begin{table}[ht]
\centering\small
\begin{tabular}{ll}
\toprule
Curve $C$ over $\F_q$ & Number field $L$, Galois over $\Q$ with group $G$\\
\midrule
the graph $\Gamma_n$ of the $q^n$-th power Frobenius map & the function $T_q(\mu/R^{\,j})$ on the sheet $\tau_j\in G$\\
the divisor $D=\sum_j h_j\Gamma_{n_j}$, with $h_j>0$ & the test function $f=\sum_j h_j\,T_q(\mu/R^{\,j})$ on sheets\\
the degrees $d_1(D)$ and $d_2(D)$ & $\sum_\tau\int f_\tau\,d\mu/\mu$ and $\sum_\tau\int f_\tau\,d\mu$\\
$\Gamma_m\cdot\Gamma_n=q^{n}\,\#C(\F_{q^{m-n}})$ for $m>n$ & $R^{\,k}\sum_m\Lambda^{>Q}_\sigma(m)\,B_q(m/R^{\,j-k})$, for $j>k$\\
$-\tfrac12\,\Gamma_n\cdot\Gamma_n=(g-1)\,q^n$ & $A\,R^{\,j}\bigl((j+1)\log R+\log N\bigr)$\\
\bottomrule
\end{tabular}
\caption{Weil's proof for a curve, and its counterpart in the second proof. The notation of the right column is defined in Steps~1 and~2. In the last row the left entry is an equality and the right entry is a bound.}\label{tab:ded-dict}
\end{table}

Two differences from the case of curves shape everything that follows.

First, only positive coefficients $h_j$ are allowed.
So, as explained in Section~\ref{ss:weil}, the inequality gives only an \emph{upper} bound for a sum over primes.
The loophole of Lemma~\ref{lem:loophole}, a possible real zero, must be closed by other means.
It is closed by the device of \eqref{eq:bombieri}: the upper bound is proved not for one sum but for $|G|$ sums, one for each $\sigma\in G$, whose total is a sum over all primes of $\Q$, and for $\zeta$ itself real zeros are excluded by \eqref{eq:alternating}.

Second, the role of the genus is played by a quantity that grows with the scale: the last row of the table has $(j+1)\log R$ where the curve has $g-1$.
This costs a logarithm in the remainder and nothing else.

\subsection{Step 1: prime powers sorted by Frobenius, and the weight}\label{ss:ded-objects}

Let $L$ be a finite Galois extension of $\Q$ with group $G$ of order $d$ and ring of integers $\mathcal O_L$.

\begin{definition}\label{def:frobLambda}
For $\sigma\in G$ and an integer $m\ge1$, the \emph{Frobenius--von Mangoldt function} is
\begin{equation}\label{eq:Lsigma}
\Lambda_\sigma(m)=\sum_{\mathfrak P}\log N\mathfrak P ,
\end{equation}
the sum being over the prime ideals $\mathfrak P$ of $\mathcal O_L$ such that $m$ is a positive power of the residue characteristic of $\mathfrak P$ and $\sigma x\equiv x^{m}\pmod{\mathfrak P}$ for all $x\in\mathcal O_L$.
\end{definition}

So $\Lambda_\sigma(m)=0$ unless $m$ is a prime power $p^j$, and for $p$ unramified in $L$ the condition on $\mathfrak P\mid p$ is $\Frob_{\mathfrak P}^{\,j}=\sigma$.
The functions $\Lambda_\sigma$ are nonnegative, and they sort the prime powers by Frobenius:
\begin{equation}\label{eq:Lmean}
\frac1d\sum_{\sigma\in G}\Lambda_\sigma(m)=\Lambda(m),
\end{equation}
where $\Lambda$ is the von Mangoldt function.
To see this for $m=p^j$, let $e$ and $f$ be the ramification index and the residue degree of the primes $\mathfrak P\mid p$. For each $\mathfrak P$ there are $e$ elements $\sigma$ with $\sigma x\equiv x^m$ modulo $\mathfrak P$: they form a coset of the inertia group. So $\sum_\sigma\Lambda_\sigma(p^j)=\sum_{\mathfrak P\mid p}e\,f\log p=d\log p$, because $\sum_{\mathfrak P\mid p}ef=d$.

More generally, for a function $\chi$ on $G$ put
\begin{equation}\label{eq:Lchi}
\Lambda_\chi(m)=\frac1d\sum_{\sigma\in G}\chi(\sigma)\Lambda_\sigma(m).
\end{equation}
If $K\subset L$ is a subfield, $H=\Gal(L/K)$, and $\chi_K$ is the character of the permutation representation of $G$ on $G/H$, then
\begin{equation}\label{eq:LK}
\sum_{m\ge1}\Lambda_{\chi_K}(m)\,m^{-s}=-\frac{\zeta_K'(s)}{\zeta_K(s)}\qquad(\Re s>1).
\end{equation}
This is the statement that $\zeta_K$ is the Artin $L$-function of $\chi_K$, at the level of logarithmic derivatives \cite{TateNT}.
At a ramified prime the sum over $\sigma$ in \eqref{eq:Lchi} runs over a coset of the inertia group. It gives the trace of Frobenius on the vectors fixed by inertia, as in Artin's definition.
The source uses nothing more about Artin $L$-functions: no continuation, and no theorem of Brauer.

Fix a real number $q>1$ and an integer $Q$ with $(2q)^2\le Q$.
We write $\Lambda_\sigma^{>Q}(m)$ for $\Lambda_\sigma(m)$ if $m$ has a prime factor larger than $Q$, and $0$ otherwise.
Removing the prime powers $p^j$ with $p\le Q$ changes each Dirichlet series by a function holomorphic for $\Re s>0$, so it costs nothing; it is forced by the geometric half, which controls only large primes.

\begin{definition}\label{def:trapezoid}
The \emph{weight} is the function
\begin{equation}\label{eq:Tq}
T_q(\mu)=8\int_1^{9/8}\mathbf 1_{(l,\,ql]}(\mu)\,dl\qquad(\mu>0),
\end{equation}
the average over $1<l\le\tfrac98$ of the indicator functions of the intervals $(l,ql]$.
Its \emph{autocorrelation} is
\begin{equation}\label{eq:Bq}
B_q(y)=\int_0^\infty T_q(y\mu)\,T_q(\mu)\,d\mu\qquad(y>0).
\end{equation}
\end{definition}

For $q\ge\tfrac98$, the case that occurs, the graph of $T_q$ is a trapezoid: it rises from $0$ at $\mu=1$ to $1$ at $\mu=\tfrac98$, stays at $1$ up to $\mu=q$, and falls to $0$ at $\mu=\tfrac98q$.
An interval $(l,ql]$ has multiplicative length $q$; in the geometric half it stands for one digit in base $q$.
The average over $l$ is what Step~5 needs: $T_q$ is a limit of stacks of such intervals with staggered left ends. A by-product is that the Mellin transform of $T_q$ decays like $|s|^{-2}$ on vertical lines.

\begin{lemma}\label{lem:Bq}
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item $B_q\ge0$, and $B_q(y)=0$ for $y\ge2q$.
\item Put $c_q=\tfrac{17}{16}(q-1)\log q$. Then
\begin{equation}\label{eq:cq}
\int_0^\infty B_q(y)\,dy=\Bigl(\int_0^\infty T_q\,d\mu\Bigr)\Bigl(\int_0^\infty T_q\,\frac{d\mu}{\mu}\Bigr)=\tfrac{17}{16}(q-1)\cdot\log q=c_q .
\end{equation}
\item The Mellin transform $\widehat B_q(s)=\int_0^\infty B_q(y)\,y^{s-1}\,dy$ is entire, $\widehat B_q(1)=c_q$, and
\begin{equation}\label{eq:Bhat}
\widehat B_q(s)=\widehat T_q(s)\,\widehat T_q(1-s),\qquad \widehat T_q(s)=8\cdot\frac{q^{s}-1}{s}\cdot\frac{(9/8)^{s+1}-1}{s+1}.
\end{equation}
\item $\widehat B_q(s)\ne0$ for $0<\Re s<1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is clear from the supports.
For (b), integrate \eqref{eq:Bq} in $y$ first: $\int_0^\infty T_q(y\mu)\,dy=\mu^{-1}\int T_q$.
The two integrals are the averages over $l$ of $(q-1)l$ and of $\log q$.
For (c), the same change of variable gives $\widehat B_q(s)=\widehat T_q(s)\widehat T_q(1-s)$, where $\widehat T_q(s)=\int_0^\infty T_q(\mu)\mu^{s-1}d\mu$, and
\begin{equation}
\widehat T_q(s)=8\int_1^{9/8}\int_l^{ql}\mu^{s-1}\,d\mu\,dl=8\int_1^{9/8}l^{s}\,\frac{q^{s}-1}{s}\,dl .
\end{equation}
For (d): if $\Re s>0$ then $|q^{s}|>1$ and $|(9/8)^{s+1}|>1$, so $\widehat T_q(s)\ne0$; apply this to $s$ and to $1-s$.
\end{proof}

\source{\lean{frobeniusVonMangoldt}: \at{ForMathlib/LFunction/Artin/Frobenius.lean}{19--20, 86--88}; \lean{trapezoid}, \lean{autocorrelation} and their transforms: \at{ForMathlib/Analysis/Mellin/PrimePowerWeight.lean}{9--20, 104--115}; \eqref{eq:LK}: \lean{artinLSeries\_inducedClassFun\_fixingSubgroup}, \at{ForMathlib/LFunction/Artin/Holomorphy.lean}{9--19}; \mkread}

\subsection{Step 2: the inequality}\label{ss:ded-CS}

A \emph{ladder} consists of an integer $N\ge1$, elements $\tau_0,\dots,\tau_{N-1}$ of $G$, called \emph{sheets}, and a real number $R\ge2q$, the \emph{ratio}.
To a ladder and positive real numbers $h_0,\dots,h_{N-1}$ we attach the family of functions
\begin{equation}\label{eq:ftau}
f_\tau(\mu)=\sum_{j\,:\,\tau_j=\tau}h_j\,T_q\bigl(\mu/R^{\,j}\bigr)\qquad(\tau\in G).
\end{equation}
So $f$ is a sum of $N$ trapezoids, the \emph{rungs} of the ladder, at the scales $1,R,\dots,R^{N-1}$, the $j$-th of height $h_j$ and placed on the sheet $\tau_j$.
Since $R\ge2q$ their supports are disjoint.

Two numbers are attached to $f$.
The \emph{prime side} is
\begin{equation}\label{eq:primeside}
P(f)=\sum_{\sigma\in G}\ \sum_{m\ge1}\Lambda^{>Q}_\sigma(m)\sum_{\tau\in G}\int_0^\infty f_\tau(m\mu)\,f_{\sigma\tau}(\mu)\,d\mu ,
\end{equation}
and the \emph{product of degrees} is
\begin{equation}\label{eq:degprod}
D(f)=\Bigl(\sum_{\tau\in G}\int_0^\infty f_\tau\,d\mu\Bigr)\Bigl(\sum_{\tau\in G}\int_0^\infty f_\tau\,\frac{d\mu}{\mu}\Bigr).
\end{equation}
In \eqref{eq:primeside} the element $\sigma$ moves the sheet and the integer $m$ dilates the variable; the weight $\Lambda_\sigma(m)$ couples the two, and it is nonzero only when $\sigma$ acts as the $m$-th power modulo a prime.
By \eqref{eq:Bq} and \eqref{eq:cq}, the two numbers are
\begin{equation}\label{eq:PD}
P(f)=\sum_{j,k}h_jh_k\,R^{\,k}\sum_{m\ge1}\Lambda^{>Q}_{\tau_k\tau_j^{-1}}(m)\,B_q\bigl(m\,R^{\,k-j}\bigr),\qquad
D(f)=c_q\Bigl(\sum_jh_jR^{\,j}\Bigr)\Bigl(\sum_kh_k\Bigr).
\end{equation}
Only the pairs with $j>k$ contribute to $P(f)$: if $j\le k$, then $B_q(mR^{\,k-j})\ne0$ forces $m<2q$, while $\Lambda^{>Q}(m)\ne0$ forces $m>Q\ge(2q)^2$.
So $P(f)$ couples each pair of different rungs of the ladder once, the higher with the lower.

\begin{theorem}[\lean{exists\_castelnuovoSeveri}]\label{thm:CSnf}
Let $L$ be a number field, Galois over $\Q$, in which $-1$ is a square.
Then there are $q>1$, an integer $Q\ge(2q)^2$ and a constant $A>0$ such that, for every ladder and all positive $h_0,\dots,h_{N-1}$,
\begin{equation}\label{eq:CSnf}
P(f)\ \le\ D(f)+A\sum_{j=0}^{N-1}R^{\,j}\,h_j^{2}\,\bigl((j+1)\log R+\log N\bigr).
\end{equation}
\end{theorem}

\source{\lean{Ladder}, \lean{CastelnuovoSeveri}: \at{GaussianModel/AbcAndZeta/Zeta/ExplicitFormula/Defs.lean}{11--14, 148--150}; \lean{primeSide}, \lean{degreeProduct}: \at{ForMathlib/LFunction/WeilForm.lean}{10--17}; \eqref{eq:PD}: \at{GaussianModel/AbcAndZeta/Zeta/ExplicitFormula/Defs.lean}{82--129}; the theorem: \at{GaussianModel/AbcAndZeta/Zeta/CastelnuovoSeveri.lean}{80--135}; \mkread}

This is the inequality of Castelnuovo and Severi of the table.
The left side is the part of the self-intersection of $f$ that comes from pairs of different rungs; the first term on the right is the product of the two degrees; the second is what replaces $-\tfrac12\sum_jh_j^2\,\Gamma_{n_j}\!\cdot\Gamma_{n_j}$.
The statement hides three things, which appear in the proof: $q$ is a rational prime that splits completely in $L$; $Q$ is a prime larger than several quantities attached to $L$, among them $|d_L|$; and none of $q$, $Q$, $A$ is explicit.

Theorem~\ref{thm:CSnf} is the whole geometric half.
We take it for granted until Step~5.

\subsection{Step 3: two scales give a one-sided bound}\label{ss:ded-twoscales}

For $\sigma\in G$ and $X>0$ put
\begin{equation}\label{eq:Ssigma}
S_\sigma(X)=\sum_{m\ge1}\Lambda^{>Q}_\sigma(m)\,B_q(m/X).
\end{equation}
This is a smoothed count, with logarithmic weights, of the primes $\mathfrak P$ of $L$ with Frobenius $\sigma$ that lie over rational primes of size $X$. Prime powers $p^j$ are included, with the $j$-th power of the Frobenius element.
By the theorem of Chebotarev \cite{LO} the Frobenius elements are equidistributed among the conjugacy classes of $G$, each weighted by its size. So one expects $S_\sigma(X)\sim X\int B_q=c_qX$ for each $\sigma$.

\begin{proposition}[the one-sided bound; \lean{exists\_primeError\_le\_linear}]\label{prop:ded-onesided}
Under the conclusion of Theorem~\ref{thm:CSnf}, with $A_1=5(A+2c_q)$,
\begin{equation}\label{eq:ded-onesided}
S_\sigma(X)\ \le\ c_q\,(X+1)+A_1\sqrt X\,\log X\qquad(\sigma\in G,\ X\ge1).
\end{equation}
\end{proposition}

\begin{proof}
If $X<2q$, every $m$ with $B_q(m/X)\ne0$ satisfies $m<2qX<(2q)^2\le Q$, so $m$ has no prime factor larger than $Q$ and $S_\sigma(X)=0$.

Let $X\ge2q$.
Take the ladder with $N=2$, ratio $R=X$ and sheets $(\tau_0,\tau_1)=(\sigma,1)$, and take $h_0=1$, $h_1=X^{-1/2}$.
In \eqref{eq:PD} every term of $P(f)$ is nonnegative, and the term with $(j,k)=(1,0)$ (the only one that does not vanish) is
\begin{equation}
h_1h_0\sum_m\Lambda^{>Q}_{\sigma}(m)\,B_q(m/X)=X^{-1/2}\,S_\sigma(X).
\end{equation}
The product of degrees is $D(f)=c_q(1+X^{1/2})(1+X^{-1/2})=c_q(X^{1/2}+X^{-1/2}+2)$, and the last sum in \eqref{eq:CSnf} is $(\log X+\log2)+(2\log X+\log2)$, because $R^{\,j}h_j^2=1$ for both rungs.
So \eqref{eq:CSnf} gives
\begin{equation}\label{eq:ded-balance}
X^{-1/2}\,S_\sigma(X)\ \le\ c_q\bigl(X^{1/2}+X^{-1/2}\bigr)+2c_q+A\,(3\log X+2\log2).
\end{equation}
Multiply by $X^{1/2}$, and use $X>2$: then $3\log X+2\log2<5\log X$ and $2<10\log X$.
\end{proof}

This is Weil's computation \eqref{eq:weilab}, with $a=h_0=1$ and $b=h_1=X^{-1/2}$ in place of $b/a=q^{-n/2}$, and with $2c_q+A(3\log X+2\log2)$ in place of $2g$.
The choice $R^{\,j}h_j^2=1$ balances the two rungs, exactly as $h=q^{-n/2}$ balances the two costs in \eqref{eq:weilh}.
The source proves a version for ladders of any length $N$, and then uses $N=2$.

\source{\lean{exists\_sum\_lowerOffDiag\_primeError\_le}, \lean{exists\_primeError\_le\_linear}: \at{GaussianModel/AbcAndZeta/Zeta/RiemannHypothesis/ErrorTerms.lean}{22--81}; \lean{HasOneSidedPrimeBound}: \at{ForMathlib/LFunction/Artin/OneSidedBound.lean}{21--22}; \mkread}

\subsection{Step 4: from the one-sided bound to the Riemann hypothesis}\label{ss:ded-landau}

\begin{proposition}[\lean{RiemannHypothesis.of\_hasOneSidedPrimeBound}]\label{prop:ded-rh}
Let $L$ be Galois over $\Q$, let $q>1$ and $(2q)^2\le Q$, and suppose that \eqref{eq:ded-onesided} holds for some constant $A_1\ge0$.
Then the Riemann hypothesis holds for $\zeta_K$, for every subfield $K$ of $L$.
\end{proposition}

The proof occupies the rest of this step.
Its plan is that of Proposition~\ref{prop:onesided}.
The new point is the paragraph on the majorant, where the bounds for the individual $\sigma$ are exchanged for a statement about $\zeta$.

\emph{The remainders and their transforms.}
For a function $\chi$ on $G$ with mean $r_\chi=\frac1d\sum_\sigma\chi(\sigma)$, put
\begin{equation}\label{eq:Echi}
E_\chi(u)=\frac1d\sum_{\sigma\in G}\chi(\sigma)\bigl(S_\sigma(e^{u})-c_q(e^{u}+1)\bigr)=\sum_{m\ge1}\Lambda^{>Q}_\chi(m)\,B_q(m\,e^{-u})-r_\chi\,c_q\,(e^{u}+1)\qquad(u>0).
\end{equation}
We compute its Laplace transform for $\Re s>1$.
By the substitution $y=me^{-u}$ and Lemma~\ref{lem:Bq}(a), for every $m\ge2q$,
\begin{equation}\label{eq:ded-sub}
\int_0^\infty B_q(me^{-u})\,e^{-su}\,du=m^{-s}\int_0^{m}B_q(y)\,y^{s-1}\,dy=m^{-s}\,\widehat B_q(s).
\end{equation}
Every $m$ with $\Lambda^{>Q}_\chi(m)\ne0$ exceeds $Q\ge(2q)^2>2q$. So the sum over $m$ in \eqref{eq:Echi} has transform $\widehat B_q(s)\sum_m\Lambda_\chi^{>Q}(m)m^{-s}$: a sum of dilates of one function has a transform that is a product.

Take $\chi=\chi_K$.
Its mean is $r_\chi=1$, because $G$ is transitive on $G/H$.
By \eqref{eq:LK}, and since $-\zeta_K'/\zeta_K=\frac1{s-1}-\frac{d}{ds}\log\bigl((s-1)\zeta_K(s)\bigr)$,
\begin{equation}\label{eq:ded-laplace}
\int_0^\infty E_{\chi_K}(u)\,e^{-su}\,du=-\widehat B_q(s)\,\frac{d}{ds}\log\bigl((s-1)\zeta_K(s)\bigr)+J_K(s)\qquad(\Re s>1),
\end{equation}
where $J_K$ is holomorphic for $\Re s>0$.
Indeed $J_K$ collects three terms: $\bigl(\widehat B_q(s)-c_q\bigr)/(s-1)$, which is entire because $\widehat B_q(1)=c_q$; the term $-c_q/s$; and $-\widehat B_q(s)$ times the Dirichlet series $\sum_m\Lambda_{\chi}(m)m^{-s}$ over the $m$ without a prime factor larger than $Q$, which converges for $\Re s>0$.
For $K=\Q$ the character is $\chi\equiv1$, and \eqref{eq:ded-laplace} holds with $\zeta$.

The right side of \eqref{eq:ded-laplace} is meromorphic for $\Re s>0$.
Its poles there are at the zeros $\rho$ of $\zeta_K$, and at a zero of order $n$ the residue is $-n\,\widehat B_q(\rho)$.

\emph{A nonnegative majorant, built from $\zeta$ alone.}
Write $e_\sigma(u)=e^{-u/2}\bigl(S_\sigma(e^{u})-c_q(e^{u}+1)\bigr)$.
The hypothesis \eqref{eq:ded-onesided} is $e_\sigma(u)\le A_1u$.
A number that is at most $A_1u$ has absolute value at most $2A_1u$ minus itself:
\begin{equation}\label{eq:ded-abs}
|e_\sigma(u)|\ \le\ 2A_1u-e_\sigma(u)\qquad(\sigma\in G,\ u>0).
\end{equation}
Average over $\sigma$ with the weights $|\chi(\sigma)|\le\|\chi\|_\infty$.
By \eqref{eq:Lmean}, the average of the $e_\sigma(u)$ is $e^{-u/2}$ times the remainder for $\chi\equiv1$, that is, for $\zeta$.
We write $E_1$ for the remainder attached to this constant function.
So
\begin{equation}\label{eq:ded-major}
|E_\chi(u)|\ \le\ b(u):=\|\chi\|_\infty\bigl(2A_1\,u\,e^{u/2}-E_1(u)\bigr),\qquad b(u)\ge0 .
\end{equation}
By \eqref{eq:ded-laplace} for $K=\Q$, the Laplace transform of $b$ is
\begin{equation}\label{eq:ded-btrans}
\int_0^\infty b(u)\,e^{-su}\,du=\|\chi\|_\infty\Bigl(\frac{2A_1}{(s-\frac12)^2}+\widehat B_q(s)\,\frac{d}{ds}\log\bigl((s-1)\zeta(s)\bigr)-J_\Q(s)\Bigr)\qquad(\Re s>1).
\end{equation}
Whatever $K$ and $L$ are, only the Riemann zeta function appears on the right.

\emph{Landau's lemma.}
The right side of \eqref{eq:ded-btrans} is holomorphic at every real point $s>\tfrac12$, because $(s-1)\zeta(s)$ has no real zero there: for $\tfrac12<s<1$ by \eqref{eq:alternating}, at $s=1$ because the value is $1$, and for $s>1$ by the Euler product.
Since $b\ge0$, Lemma~\ref{lem:landau}, applied with $x=e^{u}$ to the continuous function $A(x)=b(\log x)/x$, shows that the integral in \eqref{eq:ded-btrans} converges for $\Re s>\tfrac12$.
By \eqref{eq:ded-major} the integral in \eqref{eq:ded-laplace} then converges absolutely for $\Re s>\tfrac12$, and it is holomorphic there.

\emph{Conclusion.}
The two sides of \eqref{eq:ded-laplace} are meromorphic for $\Re s>\tfrac12$ and agree for $\Re s>1$, so they agree throughout.
The left side has no pole.
So at every zero $\rho$ of $\zeta_K$ with $\Re\rho>\tfrac12$ the residue $-n\,\widehat B_q(\rho)$ vanishes, that is, $\widehat B_q(\rho)=0$.
By Lemma~\ref{lem:Bq}(d) this is impossible for $\Re\rho<1$, and $\zeta_K$ has no zero with $\Re\rho\ge1$.
So $\zeta_K$ has no zero with $\Re\rho>\tfrac12$, and the functional equation $\xi_K(1-s)=\xi_K(s)$ gives Proposition~\ref{prop:ded-rh}.

\source{the transform: \lean{hasLaplaceSingularPart\_artinPrimeError}, \at{ForMathlib/LFunction/Artin/Basic.lean}{31--75}; the majorant: \lean{hasTemperedLaplace\_artinPrimeError}, \at{ForMathlib/LFunction/Artin/OneSidedBound.lean}{36--64}; Landau's lemma: \lean{laplaceConvergent\_of\_nonneg}, \at{ForMathlib/Analysis/Mellin/Laplace.lean}{53--82}; the residue: \at{ForMathlib/LFunction/Artin/OneSidedBound.lean}{71--93}; the proposition: the same file, lines 103--128; $\zeta_K(s)\ne0$ for $\Re s\ge1$: \at{ForMathlib/LFunction/Dedekind/Zeros.lean}{58--84}; \mkread}

\begin{proof}[Proof of Theorem~\ref{thm:dedekind}, given Theorem~\ref{thm:CSnf}]
Let $L$ be the normal closure of $K(i)$ over $\Q$.
It is Galois over $\Q$, contains $K$, and $-1$ is a square in it.
Theorem~\ref{thm:CSnf} gives $q$, $Q$ and \eqref{eq:CSnf}; Proposition~\ref{prop:ded-onesided} gives \eqref{eq:ded-onesided}; Proposition~\ref{prop:ded-rh} gives the Riemann hypothesis for $\zeta_K$.
\end{proof}

\source{\lean{NumberField.exists\_isGalois\_isSquare}: \at{ForMathlib/NumberField/Place/ValuationRing.lean}{45--50}; the assembly: \at{GaussianModel/AbcAndZeta/Zeta/RiemannHypothesis/Main.lean}{9--12}; \mkread}

\begin{keyidea}
The inequality is available only for positive combinations, so each sum $S_\sigma$ gets only an upper bound.
But there is one upper bound for each element $\sigma$ of the Galois group, and the average of the $S_\sigma$ over the group is the corresponding sum for $\zeta$.
An upper bound for every term of a sum whose total is known is a two-sided bound for each term.
In the form \eqref{eq:ded-abs}--\eqref{eq:ded-major} this makes the remainder of every $\zeta_K$ small in mean as soon as the remainder of $\zeta$ has a transform without real singularity.
Beyond Hecke's theorem and the non-vanishing of $\zeta_K$ on $\Re s\ge1$, no information about $\zeta_K$ is used, and none about Artin $L$-functions.
\end{keyidea}

\begin{example}\label{ex:ded-Qi}
Let $L=\Q(i)$, so $G=\{1,c\}$ with $c$ complex conjugation, and let $\chi_{-4}$ be the character of $\Q(i)/\Q$.
A prime $p\equiv1\pmod4$ has two primes above it, of norm $p$, and $x^{p^j}\equiv x$ modulo each; so $\Lambda_1(p^j)=2\log p$ and $\Lambda_c(p^j)=0$.
A prime $p\equiv3\pmod4$ has one prime above it, of norm $p^2$, and $x\mapsto x^{p^j}$ is conjugation on the residue field exactly when $j$ is odd; so $\Lambda_{c^j}(p^j)=2\log p$ and the other value is $0$.
For $p=2$ both values are $\log2$.
In all cases
\begin{equation}\label{eq:ded-Qi}
\Lambda_1=(1+\chi_{-4})\,\Lambda,\qquad\Lambda_c=(1-\chi_{-4})\,\Lambda ,
\end{equation}
and the mean is $\Lambda$, as in \eqref{eq:Lmean}.
To illustrate the weights take the split prime $q=5$, so $c_5=\tfrac{17}4\log5$. The existence theorem selects a split prime and need not select this one.
The one-sided bound \eqref{eq:ded-onesided} is the pair of inequalities
\begin{equation}
\sum_m\Lambda(m)\bigl(1\pm\chi_{-4}(m)\bigr)B_5(m/X)\ \le\ c_5\,(X+1)+A_1\sqrt X\log X ,
\end{equation}
the sum being over $m$ with a prime factor larger than $Q$.
Their sum is twice an upper bound for $\sum\Lambda(m)B_5(m/X)$, and gives the Riemann hypothesis for $\zeta$ as in Proposition~\ref{prop:onesided}.
For the difference, write each smoothed sum as the common upper bound minus its nonnegative deficit. The absolute difference is bounded by the sum of the deficits, controlled in mean by \eqref{eq:ded-abs}.
With $\chi=\chi_{\Q(i)}$, which takes the values $2$ at $1$ and $0$ at $c$, the argument gives the Riemann hypothesis for $\zeta_{\Q(i)}(s)=\zeta(s)L(s,\chi_{-4})$, and so for $L(s,\chi_{-4})$.
In particular $L(s,\chi_{-4})$ has no real zero in $(\tfrac12,1)$, and the proof never looked at one.
\end{example}

\subsection{Step 5: where the inequality comes from}\label{ss:ded-height}

We now describe the proof of Theorem~\ref{thm:CSnf}, as far as we read it.
We read the top three levels of the argument; what lies below them is the subject of Step~6.
The vocabulary is the source's own, and for most of it there is no classical name.

\emph{The space and the height.}
From the field $L$ the source constructs a metric space $\mathcal X$, the \emph{filtration cone}.
It is a cone of nonpositive curvature in the sense of Alexandrov, a $\mathrm{CAT}(0)$ space, in which geodesic triangles are no thicker than Euclidean ones \cite{BridsonHaefliger}: it has a norm $\|x\|$, multiplication by positive reals, an inner product $\langle x,y\rangle$, and an addition $x\dotplus y$, the \emph{cone sum}.
Its points are limits of filtrations of a module that the source builds over $L$; the classical relatives are the filtrations of a vector bundle, and the height below is a relative of the Arakelov degree.
Step~6 says how it is made.
What the proof uses is the following.
\begin{itemize}[leftmargin=2em]
\item[(H1)] There is a function $\hgt\colon \mathcal X\to\R$, the \emph{height}, with $\hgt(x)\ge0$ and $\hgt(x\dotplus y)\le\hgt(x)+\hgt(y)$. (The source has a family of heights $H_\Lambda$, $\Lambda\ge0$, and a bound ``up to distance $\rho$'' means $H_\Lambda(x)\le D+\Lambda\rho$ for all $\Lambda$; we write one height.)
\item[(H2)] To every random variable $Z$ depending on finitely many coordinates of a fixed product of finite probability spaces there is an \emph{information point} $\mathrm{info}(Z)\in \mathcal X$, with $\|\mathrm{info}(Z)\|^2$ equal to the Shannon entropy $-\sum_a\mathbb P(Z=a)\log\mathbb P(Z=a)$ of $Z$ and $\hgt(\mathrm{info}(Z))=0$.
\item[(H3)] To a step function $a$ of $\mu>0$ on the sheets, and a random vector $V$ with coordinates in $\mathcal O_L$, there is a \emph{digit point} $y(a,V)\in \mathcal X$.
\end{itemize}

\emph{The step functions.}
Fix a ladder.
By homogeneity and continuity it is enough to prove \eqref{eq:CSnf} for large integer heights $h_j=n_j$.
The function $n_j\,T_q(\mu/R^{\,j})$ is then replaced by a stack of $n_j$ indicator functions of intervals $(l,ql]$, with $l$ running over $n_j$ equally spaced points between $R^{\,j}$ and $\tfrac98R^{\,j}$; compare \eqref{eq:Tq}.
Each interval is one digit in base $q$.
The stack lies above $(n_j-1)\,T_q(\mu/R^{\,j})$, and the prime side is monotone in $f$; this is why the heights $n_j-1$ appear below.
Let $y_j$ be the digit point of the $j$-th stack, and $M=\sum_jn_j$ the total number of digits.

\emph{Three statements.}
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item \emph{A random vector.}
There is a random vector $V$ of integers of $L$, of logarithmic size
\begin{equation}\label{eq:ded-z}
z=\frac Md\,\log q+(r+1)\log Q,
\end{equation}
with $r=2M(w+1)^2$, where $w$ is an integer with $2^w\ge2qR^j$ for every $0\le j<N$, larger than a constant that depends only on $L$, $q$ and $Q$, and with $w+1=O(NR)$. The conjugates of $V$ have prescribed independent uniform residues modulo powers of $q$, and
\begin{equation}\label{eq:ded-sum}
y_0\dotplus y_1\dotplus\dots\dotplus y_{N-1}\dotplus\mathrm{info}(Z)=\mathrm{info}(Z')
\end{equation}
for suitable random variables $Z$, $Z'$.
The first term of the size is forced by a count: $M$ digits in base $q$ carry entropy $M\log q$, and an integer of $L$ has $d$ conjugates.
The second term is the larger.
It is there so that $V$ can also be taken uniformly distributed modulo $Q^{r}$ and modulo every integer up to $2^{r}$, hence modulo every prime power at which a gain is taken in (iii).
The identity \eqref{eq:ded-sum} is used in (iii) too: the pairing of an information point with a test vector is known exactly, and that is what gives each gain its value.
This is the place where a prime $q$ that splits completely in $L$ is needed.
\item \emph{An upper bound for one digit point.}
There are constants $A'$ and $y_*$, depending only on $L$ and $q$, such that for every such $V$, and for all $j$ with $z/n_j\ge y_*$ and $n_j\ge e^{z/n_j}$,
\begin{equation}\label{eq:ded-upper}
\hgt(y_j)\ \le\ z\cdot\tfrac{17}{16}(q-1)\,n_jR^{\,j}+E_j,\qquad E_j\le A'\,R^{\,j}\,n_j^{2}\,\log(z/n_j),
\end{equation}
in the regularised sense explained below.
The main term is the logarithmic size of the integers times the integral $\int n_jT_q(\mu/R^{\,j})\,d\mu$; the remainder is quadratic in the height $n_j$.
The lower bound for $w$ supplies the first condition. The second holds after all heights are multiplied by a large integer, which changes $z/n_j$ by a bounded amount only.
\item \emph{Subadditivity with a gain at every large prime.}
For the vector $V$ of (i), the inequality $\hgt(\sum_jy_j)\le\sum_j\hgt(y_j)$ of (H1) can be improved by a nonnegative amount for each prime $\mathfrak P$ of $L$ of residue characteristic at least $Q$.
Let $\mathfrak P$ have residue characteristic $p>Q$, and let $c\in G$ be its Frobenius, so that $c\,x\equiv x^{p}\pmod{\mathfrak P}$.
The sheets are indexed by $\tau\in G$, and on the sheet $\tau$ one looks at $\tau(V)$ modulo $\mathfrak P$.
Since $(c\tau)(V)\equiv(\tau V)^{p}$, the sheets $\tau$ and $c^{\,i}\tau$ are related modulo $\mathfrak P$ by the $p^i$-th power, and the gain at $\mathfrak P$ is
\begin{equation}\label{eq:ded-gain}
\frac{\log N\mathfrak P}{d}\cdot\sum_{i\ge1}\ \sum_{\tau\in G}\int_0^\infty F_\tau(p^{\,i}\mu)\,F_{c^{\,i}\tau}(\mu)\,d\mu ,
\end{equation}
where $F_\tau$ is the sum of the stacks on the sheet $\tau$.
The primes above $Q$ itself give a gain of a different form, $\log Q\sum_j(r-n_j)\int(\text{the $j$-th stack})\,d\mu$.
\end{enumerate}

\emph{The comparison.}
In this paragraph the displays are schematic in two respects, and exact otherwise.
The source works with $B$ independent copies of the whole configuration, and we divide by $B$.
And every bound for a height is a bound for the height regularised at a small distance $\rho_j$; we write it as a bound for the height and keep the cost of the regularisation, which is $2d\,n_j^{2}$.

Put $\kappa=\tfrac{17}{16}(q-1)$, so that $c_q=\kappa\log q$ and the $j$-th stack has integral $\kappa\,n_jR^{\,j}$.
From (H1), (H2), \eqref{eq:ded-sum} and (iii) the source obtains
\begin{equation}\label{eq:ded-index}
\frac1d\,P^{-}+\log Q\sum_j(r-n_j)\,\kappa\,n_jR^{\,j}\ \le\ \sum_j\bigl(\hgt(y_j)+2d\,n_j^{2}\bigr).
\end{equation}
Here $P^{-}$ is the prime side \eqref{eq:primeside} of the trapezoids of heights $n_j-1$, not $n_j$.
The gains \eqref{eq:ded-gain} at the primes $p>Q$ sum to at least $\tfrac1d\,P^{-}$, by Definition~\ref{def:frobLambda}: the pair $(c^{\,i},p^{\,i})$ is a pair $(\sigma,m)$ with $\sigma$ acting as the $m$-th power modulo $\mathfrak P$.
Here $Q>|d_L|$ is used: for $p>Q$ the prime $\mathfrak P$ is unramified, so the $\sigma$ belonging to $p^{\,i}$ is unique.
The second term on the left is the gain at $Q$.

Insert \eqref{eq:ded-upper} in the form $\hgt(y_j)\le z\,\kappa\,n_jR^{\,j}+E_j$, and then the value \eqref{eq:ded-z} of $z$.
For each $j$,
\begin{equation}\label{eq:ded-cancel}
z\,\kappa\,n_jR^{\,j}-(r-n_j)\log Q\cdot\kappa\,n_jR^{\,j}=\frac Md\,\log q\cdot\kappa\,n_jR^{\,j}+(n_j+1)\log Q\cdot\kappa\,n_jR^{\,j}.
\end{equation}
The first term on the right, summed over $j$, is $\tfrac1d\,c_q\bigl(\sum_kn_k\bigr)\bigl(\sum_jn_jR^{\,j}\bigr)$, which is $\tfrac1d\,D$ for the heights $n_j$, by \eqref{eq:PD}.
The second is at most $2\kappa\log Q\cdot R^{\,j}n_j^{2}$.
So
\begin{equation}\label{eq:ded-main}
P^{-}\ \le\ D+d\sum_j\Bigl(E_j+2\,(\kappa\log Q+d)\,R^{\,j}\,n_j^{2}\Bigr).
\end{equation}
This is the inequality the source proves at this level.
Theorem~\ref{thm:CSnf} follows from it in two steps.\par First, the logarithm in \eqref{eq:ded-upper}. Write $\lambda_j=(j+1)\log R+\log N$ for the weight in \eqref{eq:CSnf}. With the auxiliary choice $r=2M(w+1)^2$ in the source we have $z\le4\log Q\cdot M(w+1)^2$ with $w+1=O(NR)$, so that $\log(z/n_j)\le A''\lambda_j+\log(M/n_j)$ for a constant $A''$. The last term is not bounded, since the $n_j$ may be very unequal, but its contribution satisfies \begin{equation}\label{eq:ded-ratio}\sum_jR^{\,j}n_j^2\log\frac M{n_j}\ \le\ 3\sum_jR^{\,j}n_j^2\,\lambda_j .\end{equation} To see this, write $M/n_j=R^{\,j}N\cdot t_j$ and use $\log(R^{\,j}N)\le\lambda_j$ and $\log t_j\le t_j$. The terms with $t_j$ add up to $\sum_jn_jM/N=M^2/N$, which is at most $\sum_jn_j^2$ by Cauchy's inequality, and $1\le2\lambda_j$ because $R\ge2$. So the last sum in \eqref{eq:ded-main} is at most a constant times $\sum_jR^{\,j}n_j^2\lambda_j$.\par Second, both $P$ and $D$ are quadratic in the heights. Take $n_j$ close to $t\,h_j$, divide by $t^2$ and let $t\to\infty$; the difference between the heights $n_j-1$ and $n_j$ disappears, and \eqref{eq:CSnf} remains.

So the product of degrees arises as a product of two different things: the entropy $\bigl(\sum_kn_k\bigr)\log q$ of the digits, and the integral $\kappa\sum_jn_jR^{\,j}$ of the test function.
The part $(r+1)\log Q$ of the size pays for the uniformity of $V$; the gain at $Q$ removes it again, except for the amount $(n_j+1)\log Q$ per unit of mass, which goes into the remainder.
This is why the constant $A$ contains $\log Q$.

The main terms on the two sides must agree exactly.
A loss of a constant factor in \eqref{eq:ded-upper}, in \eqref{eq:ded-gain}, or in the gain at $Q$, which carries the largest term, would destroy \eqref{eq:CSnf}.
These are the three statements a reader who wishes to test the proof should examine first.

\source{the reduction to integer heights and the comparison: \lean{exists\_castelnuovoSeveri}, \at{GaussianModel/AbcAndZeta/Zeta/CastelnuovoSeveri.lean}{12--135}; \lean{primeSide\_le\_of\_nearHeightLEOn}, \lean{index\_inequality}: \at{GaussianModel/AbcAndZeta/Zeta/HeightLowerBound/Main.lean}{220--334}; (i): \lean{exists\_digitPoint\_coneAdd\_info\_eq}, \at{GaussianModel/AbcAndZeta/Zeta/HeightLowerBound/RandomVector.lean}{38--107}; (H1), (H2): \at{GaussianModel/AbcAndZeta/Lift/Height/Lipschitz.lean}{162--186, 230, 284}; (iii): \lean{nearHeightLE\_coneSum\_sub\_gain}, \at{GaussianModel/AbcAndZeta/Zeta/ApproximateHeightBound.lean}{75--111}; the congruence: \lean{eventually\_isFrobenius}, \at{GaussianModel/AbcAndZeta/Lift/DigitPoint/LocalFrame.lean}{27--30, 103--130}; these \mkread. (ii): \lean{exists\_nearHeightLEOn\_windowStack}, \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/Main.lean}{92--147}; the gain at a prime: \lean{localPrimeSide\_add\_profileMass\_le}, \at{GaussianModel/AbcAndZeta/Zeta/FixedPrime/Main.lean}{219--229}, and \lean{exists\_localPrimeSide\_add\_le}, \at{GaussianModel/AbcAndZeta/Zeta/HeightLowerBound/Main.lean}{59--100}; the gain at $Q$: \lean{exists\_sum\_mul\_lebesgueWeight\_add\_le}, the same file, lines 103--133; the sum of the gains and $P^{-}$: \lean{primeSide\_le\_sum\_localPrimeSide}, lines 142--164, with \at{ForMathlib/LFunction/Artin/PrimeSums.lean}{46--88}; the prime $Q$: \lean{IsLargePrime}, lines 167--189; the stack and $(n-1)T_q$: \at{GaussianModel/AbcAndZeta/Zeta/ExplicitFormula/StepApproximation.lean}{102--103}; the entropy in (H2): \lean{norm\_info\_sq}, \at{GaussianModel/AbcAndZeta/ModuloPrime/Family/Entropy.lean}{167}; these \mkstmt}

\subsection{Step 6: the construction underneath}\label{ss:ded-below}

Where does the space $\mathcal X$ come from, and why are the constants in (ii) and (iii) exact?
The explanations in this step follow the comments in Sernau's edition \cite{Sernau}.
Lean does not check comments.
For each stage we located the corresponding theorem in the repository and read its statement.
The example, the lemma and the computation with Frobenius are complete as they stand.

\begin{keyidea}
Moving a lattice at a prime raises degrees.
Two subspaces that become closer to each other modulo that prime gain more than their sum does, and the excess is paid for by the size of the vectors that span them.
The space $\mathcal X$ is built so that the digits of a random integer can be treated in this way.
\end{keyidea}

\emph{A model to keep in mind.}
For a lattice $\mathcal M$ in $\Q^n$ and a subspace $S$ put $\deg_{\mathcal M}S=-\log\operatorname{covol}(S\cap\mathcal M)$, the covolume being taken in $S\otimes\R$, and $\deg_{\mathcal M}0=0$.
Then
\begin{equation}\label{eq:ded-submod}
\deg_{\mathcal M}S+\deg_{\mathcal M}T\ \le\ \deg_{\mathcal M}(S+T)+\deg_{\mathcal M}(S\cap T).
\end{equation}
If $\mathcal M=\Z^n$ then $\deg_{\mathcal M}S\le0$, because the square of the covolume is the determinant of an integral Gram matrix, hence a positive integer.
A \emph{filtration} is a decreasing family of subspaces $S_a$, $a\ge0$, that is $0$ for large $a$, and its height is $-\int_0^\infty\deg_{\Z^n}S_a\,da\ge0$.
So a line through a primitive integer vector $x$, held for $0\le a\le t$, has height $t\log|x|$: weight times logarithmic size.

\begin{example}[a gain at the primes]\label{ex:ded-gain}
Let $a$ be a nonzero integer, and let $\ell_1$, $\ell_2$ be the lines in $\Q^2$ through $(1,0)$ and $(1,a)$.
They are distinct, but they coincide modulo every prime power that divides $a$.
Enlarge $\Z^2$ to the lattice $\mathcal M$ generated by $\Z^2$ and $(\tfrac1a,0)$.
The shortest vectors of $\mathcal M$ on the two lines are $\tfrac1a(1,0)$ and $\tfrac1a(1,a)$, and $\mathcal M$ has covolume $1/|a|$. So
\begin{equation}
\deg_{\mathcal M}\ell_1=\log|a|,\qquad \deg_{\mathcal M}\ell_2=\log|a|-\tfrac12\log(1+a^2),\qquad \deg_{\mathcal M}\Q^2=\log|a| .
\end{equation}
Each line gains $\log|a|=\sum_p\ord_p(a)\log p$, and their sum gains it only once.
Now \eqref{eq:ded-submod} gives $\sum_p\ord_p(a)\log p\le\tfrac12\log(1+a^2)$: the coincidences at all primes together are paid for by the size of $(1,a)$.
Give each line the weight one. In terms of heights, which here are $\hgt(\ell_1)=\hgt(\Q^2)=0$ and $\hgt(\ell_2)=\tfrac12\log(1+a^2)$, this reads
\begin{equation}
\hgt(\ell_1+\ell_2)+\sum_p\ord_p(a)\log p\ \le\ \hgt(\ell_1)+\hgt(\ell_2).
\end{equation}
The height is subadditive, with a gain at the primes.
Statement (iii) above is this argument, with digit points in place of lines.
\end{example}

The space $\Q^n$ itself is too rigid.
By (H2) and (H3) one needs a point whose squared length is the entropy of a given random variable, and digits that can be spread over a continuous scale $\mu$.
So $\Q^n$ is replaced by a module $W$ whose subspaces have \emph{real} dimensions, as in von Neumann's continuous geometry \cite{vN}, and filtrations of $W$ are taken in a limit.
There are five stages.

\emph{(a) A functional that is not a tree.}
Attach each index of a tensor to a point of a finite set.
A \emph{functional} $\Phi$ assigns to each such tensor a number $\Phi(T)\ge0$ and behaves like the rank of a matrix: it is multiplicative under tensor products, and it does not increase when linear maps are applied to the indices at each point, nor when one tensor is converted into another in this way only asymptotically, for large tensor powers; compare Strassen's asymptotic spectrum \cite{Strassen}.
Think of the $m\times m$ identity matrix with its indices at the points $x$ and $y$ as a \emph{wire} from $x$ to $y$ that carries $\log m$ units of information.
On it $\Phi$ takes a value $m^{\delta(x,y)}$, and $\delta$ is a distance, except that different points may be at distance $0$.
For example, divide the points into two classes and take the rank of the matrix whose rows are given by the indices in the first class and whose columns are given by the others; there $\delta$ is $0$ or $1$, and it is the distance of a tree with one edge.
In a tree any four points satisfy
\begin{equation}\label{eq:ded-fourpoint}
\delta(0,2)+\delta(1,3)\ \le\ \max\bigl(\delta(0,1)+\delta(2,3),\ \delta(0,3)+\delta(1,2)\bigr).
\end{equation}
The source proves that some functional violates \eqref{eq:ded-fourpoint}.

The proof is by contradiction, with a diagonal argument like that for Theorem~\ref{thm:crossing}.
Take the four points as the corners of a square.
If \eqref{eq:ded-fourpoint} held for every functional, then wires along the two diagonals could be replaced, up to small errors, by wires along the sides, and crossings would cost almost nothing.
This is Strassen's duality: an inequality that holds for all functionals implies an asymptotic conversion.
Now consider plane networks of tensors. Each has a value, the sum over all ways of labelling its edges, which we read modulo one.
If crossings were cheap, networks could be compressed: one step divides the number of vertices by any fixed $g$, provided the number of bits is large enough at the start, while the number of bits needed to name an edge grows only by the factor $16$, and the steps can be repeated.
But a network can also evaluate another network whose description is given to it as input, and add $\tfrac14$.
Two such evaluators, each compressed and applied to the same description, would give numbers $x_1,x_2\in\R/\Z$ with
\begin{equation}
\bigl\|x_1-x_2-\tfrac14\bigr\|\le\tfrac18,\qquad \bigl\|x_2-x_1-\tfrac14\bigr\|\le\tfrac18 ,
\end{equation}
where $\|\cdot\|$ is the distance to $0$ in $\R/\Z$.
Adding them gives $\|\tfrac12\|\le\tfrac14$, which is false.
Two evaluators are used because the description of a compressed evaluator may be too long for that same one to read.
\source{\lean{hasNonTreeFunctional}: \at{GaussianModel/AbcAndZeta/NonTreeFunctional/Main.lean}{14--32}, and the last lines of the diagonal argument, \at{GaussianModel/AbcAndZeta/NonTreeFunctional/Diagonalization/DiagonalArgument.lean}{105--110}, \mkread; \lean{HasNonTreeFunctional}: \at{GaussianModel/AbcAndZeta/NonTreeFunctional/Tensor/Functional.lean}{244--246}; \lean{ReducesVertices}: \at{GaussianModel/AbcAndZeta/NonTreeFunctional/VertexReduction/Defs.lean}{99--102}; \mkstmt}

\emph{(b) A curved plane, and Liouville's inequality.}
A distance that violates \eqref{eq:ded-fourpoint} can be magnified to a functional for points of the plane $\R^2$, whose distance is a norm $\nu$ that is curved at one point: $\nu(x,1)=1+x^2+o(x^2)$.
The term $x^2$ later becomes the exponent of a Gaussian, and this is the origin of the inner product on $\mathcal X$.
The functional can moreover be chosen to satisfy a form of Liouville's inequality. That inequality ties congruences modulo prime powers to archimedean size, and stage (c) rests on it.
Here is the case of matrices, which shows what is meant.

\begin{lemma}\label{lem:ded-liouville}
Let $T=A+p^kB$ with integral matrices $A,B$, a prime $p$ and $k\ge1$. Suppose that in each row of $T$ the absolute values of the entries add up to at most $e^h$, where $0\le h<k\log p$. Then
\begin{equation}
\rk T\ \le\ \frac{\rk A}{1-h/(k\log p)} .
\end{equation}
\end{lemma}
\begin{proof}
Let $\rk T=m$ and $\rk A=r$; we may assume $m>r$.
Some $m\times m$ minor of $T$ is not zero, and its absolute value is at most $e^{hm}$.
Expand it by its rows, each of which is a row of $A$ plus $p^k$ times a row of $B$.
A term with more than $r$ rows from $A$ vanishes, so the minor is divisible by $p^{k(m-r)}$.
Hence $k(m-r)\log p\le hm$, which is the claim.
\end{proof}

A matrix whose rows have small sums of absolute values and that is congruent, modulo a high power of a prime, to a matrix of small rank therefore has small rank itself.
\source{\lean{exists\_obeysLiouville}: \at{GaussianModel/AbcAndZeta/Model/Geodesic/Liouville.lean}{20--61}; \mkstmt}

\emph{(c) Losses at the primes.}
From the functional the source makes a function $J$ of matrices whose columns carry real weights $\beta_i$, and one function $\Delta_{\mathfrak p}$ for each prime $\mathfrak p$ of $L$.
In the source a column also carries data for the Gaussian variables that enter in stage (d); we leave them aside.
For an integral matrix $v$ of full row rank one may then think of
\begin{equation}\label{eq:ded-J}
J=\max_I\sum_{i\in I}\beta_i,\qquad \Delta_{\mathfrak p}=\max_I\Bigl(\sum_{i\in I}\beta_i-\ord_{\mathfrak p}\det v_I\Bigr),
\end{equation}
the maxima being over the sets $I$ of columns for which the maximal minor $\det v_I$ is not zero.
Take the set $I$ that gives $J$. Then $J-\Delta_{\mathfrak p}\le\ord_{\mathfrak p}\det v_I$.
Write $\operatorname{house}(x)$ for the largest absolute value of a conjugate of $x$. Since the norm of a nonzero integer $x$ of $L$ is at most $\operatorname{house}(x)^d$,
\begin{equation}\label{eq:ded-losses}
\sum_{\mathfrak p}\frac{\log N\mathfrak p}{d}\,(J-\Delta_{\mathfrak p})\ \le\ \log\operatorname{house}(\det v_I)\ \le\ \sum_j\log\sum_i\operatorname{house}(v_{ji}).
\end{equation}
This is the only place in the construction where the primes of $L$ are tied together: the losses at all primes are bounded by the sizes of the rows.
For its own functions the source proves $\Delta_{\mathfrak p}\le J$ and the inequality between the two ends of \eqref{eq:ded-losses}, for every finite set of primes, provided the columns of $v$ generate the whole target over $\mathcal O_L$.
\source{\lean{exists\_isLocalDegreeFamily}: \at{GaussianModel/AbcAndZeta/Model/Gaussian/Main.lean}{9--21}; \lean{IsLocalDegreeFamily}: \at{GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/Defs.lean}{45--56}; the bound for the norm: \at{GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/LocalFunctional.lean}{186--195}; \mkstmt}

\emph{(d) The module, its lattices and the degree.}
The values of $J$ define the module $W$, with a real dimension for its subspaces and a filtration for each of a family of Gaussian variables, whose covariances give the inner product.
Each $\Delta_{\mathfrak p}$ defines lattices in $W$ at $\mathfrak p$.
By \eqref{eq:ded-losses} the requirements on a degree are consistent: additivity, compatibility with the lattices at all $\mathfrak p$, and boundedness by the sizes of vectors. An argument of Hahn--Banach type then gives one.
For the original lattices it is at most $0$. On the subspaces that the proof uses it satisfies \eqref{eq:ded-submod} with a constant (namely $8$) added on the right, even after the lattices have been moved at finitely many primes. After such a move a degree can be positive, as in Example~\ref{ex:ded-gain}.
The space $\mathcal X$ consists of limits of filtrations of $W$, in which jumps are divided by a scale that tends to infinity.
Bounded errors disappear in the limit.
This gives (H1), and the inequality behind (iii).
\source{\lean{AdelicModel}: \at{GaussianModel/AbcAndZeta/Model/Adelic/Defs.lean}{12--24}; \lean{AdelicModel.nonempty}: \at{GaussianModel/AbcAndZeta/Model/Adelic/Main.lean}{27--46}; \lean{approx\_supermodular\_deg\_add\_sum\_degreeChange}: \at{GaussianModel/AbcAndZeta/Model/Adelic/SlopeInequalityForBoxes.lean}{64--75}; \lean{FiltrationCone}: \at{GaussianModel/AbcAndZeta/Lift/FiltrationCone/Defs.lean}{59--61}; \mkstmt}

\emph{(e) Digits, and the scale $\mu$.}
Digits are first defined modulo a prime $p$, over $\overline{\F}_p$.
What makes their scale multiplicative is Frobenius, and the following computation shows how.
On the projective line over $\overline{\F}_p$ consider the trivial bundle of rank two. Put a weight $t$ on the line through $(1,a)$ in the fibre at each $a\in\F_p$, and a weight $w$ on the line through $(0,1)$ in the fibre at $\infty$.
The subbundle spanned by $(1,T^{p^j})$ has degree $-p^j$, because its coordinates are polynomials of degree at most $p^j$ without a common zero.
It meets each of the marked lines to order $p^j$, because $T^{p^j}-a=(T-a)^{p^j}$.
Counting each contact up to the weight, its parabolic degree is
\begin{equation}
p\min(t,p^j)+\min(w,p^j)-p^j .
\end{equation}
This is at most $pt$, with equality exactly when $t\le p^j\le w$.
So among these subbundles the least weight $w$ at $\infty$ that allows equality is, for $t\ge1$, the number $t$ \emph{rounded up to a power of $p$}.
Write $\varrho(t)$ for the rounded number. Then $\varrho(pt)=p\,\varrho(t)$, so $\varrho(t)/t$ depends only on the class of $t$ on the circle $\R_{>0}/p^{\Z}$, whose invariant measure is $d\mu/\mu$.
It takes a separate theorem to show that digits are equidistributed for this measure (\lean{exists\_spectralMeasure}). The source decomposes the information in a uniform residue modulo $p$ over this circle. The result is a digit spread evenly over one period $(\mu_0,p\mu_0]$, of mass $\log p$, and a residue modulo $p^n$ gives $n$ such digits.

An integer vector $V$ need not be uniform modulo anything.
Its digits are read off by comparing $E$ with $E+V$ for an independent uniform residue $E$ modulo powers of $p$, and $p$ is then sent to infinity.
The reductions modulo primes $p\to\infty$, taken together in the limit, embed $\mathcal X$ isometrically in a limit of the corresponding spaces in characteristic $p$. The digit point $y(a,V)$ is the point of $\mathcal X$, among the centred ones (the analogues of random variables of mean zero), whose image is nearest to the result.
Let $V$ depend on finitely many coordinates, and let $A$ be a profile of digits with compact support. Suppose that the point obtained in the limit has the full squared length, which is the right side of \eqref{eq:ded-inner} for $a=b=A$; in (i) this holds for the sum $A$ of the stacks. Then for all $a,b\le A$
\begin{equation}\label{eq:ded-inner}
\bigl\langle y(a,V),y(b,V)\bigr\rangle=\sum_{\tau\in G}\ \sum_{k\ge0}\int_0^\infty a_{\tau,k}(\mu)\,b_{\tau,k}(\mu)\,\frac{d\mu}{\mu}
\end{equation}
for the weights $a_{\tau,k}(\mu)$, $b_{\tau,k}(\mu)$ that $a$ and $b$ give to the $k$-th digit on the sheet $\tau$ at the scale $\mu$.
In particular the indicator of one interval $(l,ql]$, on one digit of one sheet, contributes $\log q$ to the squared length, the entropy of a uniform residue modulo $q$.
This is the count that led to the first term of \eqref{eq:ded-z}.
\source{\lean{exists\_spectralMeasure}: \at{GaussianModel/AbcAndZeta/ModuloPrime/SpectralMeasure/Main.lean}{17}; \lean{isConeEmbedding\_reduce}: \at{GaussianModel/AbcAndZeta/Lift/FiltrationCone/GenericReduction.lean}{208}; \lean{digitPoint}: \at{GaussianModel/AbcAndZeta/Lift/DigitPoint/Basic.lean}{26--27}; \eqref{eq:ded-inner}: \lean{inner\_digitPoint\_of\_le}, \at{GaussianModel/AbcAndZeta/Lift/FullNorm/Rules.lean}{92--99}, with the hypothesis for (i) in \at{GaussianModel/AbcAndZeta/Zeta/HeightLowerBound/RandomVector.lean}{98--100}; \mkstmt}

\emph{Why a congruence is a gain.}
Let $V$ be uniform modulo $p^2$, for a fixed prime $p$. On one sheet give the digit $k=0$ the weight one over $(\mu_0,p\mu_0]$, and in a second profile give it the weight one over $(p\mu_0,p^2\mu_0]$.
These are not the two digits of an expansion of $V$ in base $p$; they are one digit seen at two scales.
Their sum is a union of two periods, so uniformity modulo $p^2$ gives the hypothesis of \eqref{eq:ded-inner}. As the scales are disjoint, the two points are orthogonal in $\mathcal X$, and each has squared length $\log p$.
But modulo a prime $\mathfrak P$ above $p$ both record the same thing, the residue of $V$ modulo $p$, and they coincide.
They are in the position of the two lines of Example~\ref{ex:ded-gain}, and moving the lattice at $\mathfrak P$ produces a gain with the weight $\tfrac1d\log N\mathfrak P$.
Carried out at every $\mu$, and with the Frobenius element $c$ that relates the sheets, this pairs the digits at $p^{\,i}\mu$ on the sheet $\tau$ with those at $\mu$ on the sheet $c^{\,i}\tau$.
The sum of these pairings is \eqref{eq:ded-gain}.

\emph{Why the constant in the upper bound is one.}
Heights are known at the outset only for information points, where they vanish.
The digit points in (ii) are therefore approximated by points built from information points, and the building step is this.
Given points $x_v$ of $\mathcal X$ at marked points $v$ of $\mathbb P^1$, regard them as weights on the fibres of a trivial bundle, which becomes a parabolic bundle. Its Harder--Narasimhan filtration \cite{HN}, the canonical filtration by subbundles whose successive quotients are semistable of decreasing slope, has a fibre at every other point of $\mathbb P^1$, and this fibre is again a point of $\mathcal X$.
With two marked points it is the sum $x_1\dotplus x_2$.
The source uses the four marked points $0,1,-1,\infty$ and the fibre $x$ at $i=\sqrt{-1}$, and proves for every integer $m\ge3$
\begin{equation}\label{eq:ded-fourpoints}
\hgt(x)\ \le\ \sum_v\hgt(x_v)+\Bigl(\tfrac12\log2+\tfrac1m\Bigr)\sum_v\|x_v\|^2+\log m\,\|x\|^2 .
\end{equation}
The number $\tfrac12\log2$ is $\tfrac12\log(1/\rho)$ for discs of radius $\rho=\tfrac12$ about the marked points.
A M\"obius map takes the four points to $\pm1,\pm i$ and $i$ to $0$, and there four congruent quadrants meet at $0$; in the limit they play the part of discs of that radius.
This is where the hypothesis $i\in L$ is used.

To see the leading term, take the first step, with two independent uniform integers $X,Y$ of entropy $z$.
Put the points $r\,\mathrm{info}(X)$, $r\,\mathrm{info}(X+Y)$, $r\,\mathrm{info}(X-Y)$, $r\,\mathrm{info}(Y)$ at $0,1,-1,\infty$.
The point $\tfrac12r\,\mathrm{info}(X,Y)$ may be subtracted from all four, and it is at squared distance $\tfrac12r^2z$ from each.
So by \eqref{eq:ded-fourpoints} the leading part of the bound for the height is
\begin{equation}
4\cdot\tfrac12r^2z\cdot\tfrac12\log2\ =\ z\,r^2\log2 .
\end{equation}

What does the step create?
A subbundle through a digit at the scale $\mu$ has degree $-\mu$ and gains $\min(r,\mu)$ at each marked point, so its parabolic degree is $4\min(r,\mu)-\mu$.
This exceeds the average slope $2r$ exactly when $\tfrac23r<\mu<2r$, and the excess is $\mu(1-2|\tfrac r\mu-1|)$.
For each odd $u\ge1$ there is a map $\mathbb P^1\to\mathbb P^1$ of degree $2u-1$ that fixes $i$ and each of the four marked points, with ramification index $u$ at the marked points. The pull-back by it has the excess $\mu(1-2|\tfrac r\mu-u|)$.
All these together give the digit the weight $\mu\,\Theta(r/\mu)$, where $\Theta(x)=\max(0,1-2|x-u|)$ for the odd integer $u$ nearest to $x$, a row of tents centred at $1,3,5,\dots$
The tent at $u$ contributes $\frac1{u-1/2}-\frac2u+\frac1{u+1/2}$ to the integral $\int_0^\infty\Theta(x)x^{-3}\,dx$. The first $n$ tents add up to $2\sum_{j=n}^{2n-1}\frac1{2j+1}$, which tends to $\log2$. Hence
\begin{equation}\label{eq:ded-tents}
\int_0^\infty\mu\,\Theta(r/\mu)\,d\mu\ =\ r^2\int_0^\infty\Theta(x)\,\frac{dx}{x^3}\ =\ r^2\log2 .
\end{equation}
Two unrelated computations, one with discs and one with slopes, have given the same $\log2$.
So the leading bound is $z$ times the integral, with constant one, which is the main term of \eqref{eq:ded-upper}.
The rest of the proof truncates this profile, repeats the step, and shows that the last term of \eqref{eq:ded-fourpoints} and all other losses go into $E_j$.
\source{\lean{height\_harderNarasimhanFibre\_fourMarkedPoints\_le}: \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/HarmonicFibre.lean}{181--206}; \lean{I\_sq}: \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/Parameters.lean}{12--25}; \mkstmt. The first step: \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/Tree/FourLines.lean}{14--17, 237--247}, \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/Tree/Instability.lean}{41--85, 206--208}, \at{GaussianModel/AbcAndZeta/Zeta/HeightUpperBound/Tree/StepHeight.lean}{75--78, 120--143}, \mkstmt; the account given here follows the comments in \cite{Sernau}, file \nolinkurl{src/New/Zeta/HeightUpperBound/Main.lean}}

\begin{simpler}
The observations are ours.

(1) \emph{Two scales.}
The source states \eqref{eq:CSnf} for ladders of every length $N$ and uses $N=2$; a reader may take $N=2$ throughout.

(2) \emph{Landau's lemma.}
The classical form, Lemma~\ref{lem:landau}, with the elementary identity \eqref{eq:alternating}, replaces the source's expansion at $s=\tfrac32$ and its estimate for $\xi_\Q$ on a disc.
This is how Step~4 is written above.

(3) \emph{The weight.}
Step~4 works for the autocorrelation of any bounded nonnegative function of compact support in $(0,\infty)$ whose Mellin transform does not vanish for $0<\Re s<1$, with $Q$ beyond the support of the autocorrelation.
The trapezoid is dictated by Step~5, where an interval $(l,ql]$ is one digit in base $q$.

(4) \emph{The geometric half.}
We see no simplification. Already for $N=2$ the inequality \eqref{eq:CSnf} implies the Riemann hypothesis for every subfield of $L$, so a proof of it contains a proof of that hypothesis.
The classical point of comparison is Weil's criterion \cite{Weil52}, by which the Riemann hypothesis for $\zeta_K$ is equivalent to the positivity of a quadratic functional on test functions, given by the explicit formula.
Inequality \eqref{eq:CSnf} is a one-sided, approximate statement of that kind for a cone of step-like test functions.

(5) \emph{Strength.}
Under the Riemann hypothesis for the Artin $L$-functions of $L/\Q$, each $S_\sigma(X)$ equals $c_qX+O(\sqrt X)$, since $\widehat B_q(\tfrac12+it)$ decays like $t^{-4}$; compare Lagarias and Odlyzko \cite{LO}.
So \eqref{eq:ded-onesided} is weaker than this conditional estimate by one logarithm, which is the logarithm in the last row of Table~\ref{tab:ded-dict}.
\end{simpler}

\begin{notread}
The proofs behind stages (a)--(e) of Step~6: the diagonal argument beyond its last lines, the passage from the functional to the module and its degree, and the theory of digits.
We checked that the statements in the repository agree with the outline given there, and we relied on the comments in \cite{Sernau} for the ideas.
The proof of the upper bound \eqref{eq:ded-upper} below its top level (about $5{,}000$ lines), including the inequality for Harder--Narasimhan filtrations.
The proofs of the gain \eqref{eq:ded-gain} at a prime, of the gain at $Q$, and of the lemmas behind the random vector of (i).
Hecke's integral representation of $\zeta_K$ as the source proves it.
In \eqref{eq:ded-sum}--\eqref{eq:ded-main} we have divided by the number of independent copies of the vector $V$ and written regularised heights as heights; the source's statements have both.
What we read in full is the analytic half, Steps~1--4, and the assembly of Step~5 from its three statements.
\end{notread}

\setcounter{section}{6}
\section{Points and zeros on \texorpdfstring{$y^2=x^3-x$}{y2 = x3 - x}}\label{sec:points}

On a curve over a finite field, zeros of the zeta function can be realized by geometry: the eigenvalues of Frobenius on $H^1$ are reciprocal roots of the zeta function, and points of a constant elliptic curve over the function field span part of $H^1$.
Is there an analogue for the Riemann zeta function $\zeta(s)$?
The source constructs one inside the continuous-geometry model of Section~\ref{sec:model}: it builds a Hilbert space $H$ from points of the constant elliptic curve $E\colon y^2=x^3-x$, on which the geometric flow $Z$ of the model acts unitarily after normalization, and asks which zeros of $\Lambda(s)=\GammaR(s)\zeta(s)$ (and of cover $L$-functions) occur in $H$ and with what multiplicity.

This section treats that structural theorem.
It uses the Riemann hypothesis for $\zeta$ from Section~\ref{sec:rh}, nothing later in the paper depends on it, and no classical elliptic curve over a number field or classical rational point enters the statement.
Before introducing the model definitions, we exhibit the classical function-field picture that the theorem imitates.

\begin{example}[Constant elliptic curves over a function field]\label{ex:points}
Let $E\colon y^2=x^3-x$ be the constant elliptic curve with complex multiplication by $\Z[i]$ (given by $[i](x,y)=(-x,iy)$) over a finite field $\F_q$ of odd characteristic $p$, and let $C/\F_q$ be a smooth projective curve of genus $g$.
Points of $E$ over $\overline\F_q(C)$ are morphisms $f\colon C\to E$ over $\overline\F_q$; modulo constant maps, they form the Mordell--Weil group $\Hom_{\overline\F_q}(\mathrm{Jac}\,C,E)$.

The canonical height of $f$ is a fixed multiple of $\deg f$, and the N\'eron--Tate pairing is positive definite on $\Hom_{\overline\F_q}(\mathrm{Jac}\,C,E)\otimes\R$ \cite[Ch.~III, \S\S4--5]{Silverman94}, \cite[\S\S19, 21]{Mumford70}, inducing a Hermitian inner product on $\Hom_{\overline\F_q}(\mathrm{Jac}\,C,E)\otimes_{\Z[i]}\C$.
Frobenius acts by $f\mapsto f\circ\mathrm{Fr}_C$ with $\deg(f\circ\mathrm{Fr}_C)=q\deg f$, scaling the pairing by $q$; hence $q^{-1/2}\mathrm{Fr}_C$ is unitary.

By Poincar\'e reducibility, $\mathrm{Jac}\,C$ is isogenous to $E^a\times B$ with $\Hom(B,E)=0$ and $a\le g$.
For $\ell\ne p$, the $i$-eigenspace of $[i]$ on $\Hom(\mathrm{Jac}\,C,E)\otimes\Qbar_\ell$ embeds equivariantly into $(V_\ell\mathrm{Jac}\,C)^*\otimes(\text{a line})\cong H^1(C)$.
Each Frobenius eigenvalue $\alpha$ on this space is therefore a reciprocal root of the zeta function of $C$, that is, $T=1/\alpha$ is a zero, with multiplicity at most its vanishing order.

For the curve $E\colon y^2=x^3-x$, supersingular reduction (meaning $E[p](\overline\F_p)=\{0\}$) occurs precisely when $p\equiv 3\pmod 4$ \cite[Ch.~V, \S4]{Silverman}.
In that supersingular case, $\End(E)\otimes\R\cong\mathbb H$ is the Hamilton quaternion algebra, $\Hom_{\overline\F_q}(\mathrm{Jac}\,C,E)\otimes\R$ has complex dimension $2a\le 2g=\dim H^1(C)$ (with equality if and only if $\mathrm{Jac}\,C\sim E^g$), and left multiplication by a quaternion $j$ ($j^2=-1$, $ji=-ij$) defines a conjugate-linear isometry $J$ commuting with $\mathrm{Fr}_C$ and satisfying $J^2=-1$.

The analogy is one of shape, not a special case.
Over a field $k$ of characteristic zero, $E$ is never supersingular: $\End(E)=\Z[i]$ has rank $2$, so $\Hom(\mathrm{Jac}\,C,E)\otimes_{\Z[i]}\C$ has complex dimension $a\le g$, at most half of $\dim H^1(C)=2g$, and $\End(E)$ supplies no quaternionic structure on it.
Part~(b) of Theorem~\ref{thm:points} below nevertheless assumes $\operatorname{char}k=0$ and asserts full multiplicity together with $J^2=-1$, a phenomenon with no classical counterpart for this curve in characteristic zero.
\end{example}

\subsection{Definitions and main theorem}\label{ss:points-stmt}

Throughout this section we adopt the Hermitian convention in which every complex inner product $\langle u,v\rangle$ is \emph{conjugate-linear in the first variable and $\C$-linear in the second}:
\begin{equation}\label{eq:points-sesqui}
\langle \alpha u,\beta v\rangle = \bar\alpha\,\beta\,\langle u,v\rangle \qquad (\alpha,\beta\in\C).
\end{equation}
With this convention, if $J\colon H\to H$ is conjugate-linear, the form $\omega(u,v)=\langle Ju,v\rangle$ is $\C$-bilinear in both variables.

\paragraph{Model data.}
We work in a large model $(M,\Theta,Z,N)$ of Section~\ref{sec:model} over an algebraically closed ground field $k$ of characteristic $\ne 2$, with a fixed square root $i\in k$ of $-1$ (characteristic zero is assumed only in Theorem~\ref{thm:points}(b)).
Here $Z$ is the Lie flow of the model, splitting as a product of the scale line $\R$ and its compact kernel $K=\ker t$, with scale $X(z)=e^{t(z)}$ and phase projection $\mathrm{phase}\colon Z\to K$; $N$ is a cover of $\Theta$ with Galois group $K$.

\paragraph{Points, heights, and pairing.}
Let $E\colon y^2=x^3-x$ over $k$, embedded in $\mathbb P^3$ by the linear system $\mathcal O_E(4\infty)$ with tautological line spanned by $(1,x,x^2,y)$.
A \emph{point} $P$ of $E$ in the model is a pullback rule sending every algebraic subbundle of a trivial bundle on $E/k$ to a subobject of $M^\iota$, compatible with products, images, and kernels.
It is \emph{rational} over $N$ if its values lie in the function field of $N$ and the pullback of the tautological line is a bundle.

A point has \emph{coordinates} $(x,y)$ when the pulled-back tautological line is $\{(w,xw,x^2w,yw)\}$ for commuting endomorphisms $x,y$ of $M$ satisfying $y^2=x^3-x$.
Conversely, commuting pairs whose bundle graphs lie in the function field of $N$ define rational points.

Each rational point is supported on a set of \emph{sites} (tensor factors of the model).
Two points are \emph{independent} if their site supports are disjoint, and an \emph{independent copy} $Q'$ of $Q$ is obtained by moving $Q$ to disjoint sites.
Rational points are closed under independent sums, $[i]$, the geometric action $z\cdot P$ of $Z$, and passing to independent copies.

The \emph{naive height} $\operatorname{naive}(P)$ is half the model height of the pulled-back tautological line, and the \emph{canonical height} is $\hat h(P)=\lim_{r\to\infty} 4^{-r}\operatorname{naive}(2^r P)$, where $2^rP$ is the composite of $P$ with multiplication by $2^r$ on $E$: the tautological line is replaced by its pullback under $[2^r]$.
Polarizing $\hat h$ on $P$ and an independent copy $Q'$ defines the pairing $\mathrm{pairing}(P,Q)$, whose real part is $\tfrac12(\hat h(P+Q')-\hat h(P)-\hat h(Q'))$ and whose imaginary part is $-\Re\,\mathrm{pairing}(P,[i]Q)$ (so that it matches \eqref{eq:points-sesqui}).
The geometric action of $Z$ scales heights and the pairing by $X(z)$:
\begin{equation}\label{eq:pairing-scale}
\mathrm{pairing}(z\cdot P,z\cdot Q)=X(z)\,\mathrm{pairing}(P,Q)\qquad(z\in Z).
\end{equation}

\paragraph{$H^1$-structures and sharp sequences.}
An \emph{$H^1$-structure} on a complete complex inner-product space $H$ consists of a map $P\mapsto\operatorname{cls}(P)\in H$ whose values on rational points span a dense subspace, together with a continuous \emph{right} unitary action $U\colon Z\to\U(H)$ ($U_{zz'}=U_{z'}U_z$), satisfying three axioms:
\begin{itemize}[nosep]
\item $\operatorname{cls}(Q)=\operatorname{cls}(P)$ whenever the tautological line of $Q$ is a site permutation of that of $P$;
\item $\operatorname{cls}(P+Q)=\operatorname{cls}(P)+\operatorname{cls}(Q)$ and $\hat h(P+Q)=\hat h(P)+\hat h(Q)+2\Re\langle\operatorname{cls}P,\operatorname{cls}Q\rangle$ for independent rational points $P,Q$;
\item $\operatorname{cls}([i]P)=i\operatorname{cls}(P)$, and
\begin{equation}\label{eq:cls-translate}
\operatorname{cls}(z\cdot P)=X(z)^{1/2}\,U_z\operatorname{cls}(P)\qquad(z\in Z).
\end{equation}
\end{itemize}
These axioms force $\langle\operatorname{cls}P,\operatorname{cls}Q\rangle=\mathrm{pairing}(P,Q)$.
Since $\hat h(P-P')\ge 0$ for an independent copy $P'$ of $P$, we also obtain $\|\operatorname{cls}P\|^2\le\hat h(P)$. The canonical height is at most the naive height, so neutral (constant) points have class $0$.

Fix a non-principal ultrafilter on $\mathbb N$ (a finitely additive $\{0,1\}$-valued measure vanishing on finite sets).
A sequence of rational points $P_r$ is \emph{sharp} for $u\in H$ if $\operatorname{cls}(P_r)\to u$ and $\operatorname{naive}(P_r)\to\|u\|^2$ along this ultrafilter.

\paragraph{Representations, $L$-functions, and multiplicities.}
An irreducible unitary representation $\pi=(t_\pi,\rho_\pi)$ of $Z$ is given by a real frequency $t_\pi\in\R$ and an irreducible unitary representation $\rho_\pi$ of the compact group $K=\ker t$, acting by $\pi(z)=e^{it_\pi t(z)}\rho_\pi(\mathrm{phase}\,z)$, with dual $\bar\pi=(-t_\pi,\bar\rho_\pi)$.
Since $U$ is a right action, we say that vectors $v_1,\dots,v_d\in H$, where $d=\dim\rho_\pi$, form a \emph{copy} of $\pi$ if $U_zv_a=\sum_b\pi(z)_{ab}v_b$ for all $z\in Z$. The copies form a complex vector space, a subspace of $H^d$. Let $\operatorname{mult}_H(\pi)$ be its dimension, and let $\operatorname{part}(\pi)\subset H$ be the span of all vectors $v_a$ that occur in copies of $\pi$.
Write $T_z=X(z)^{1/2}U_z$, and for $s\in\C$ define the eigenspace multiplicity
\begin{equation}\label{eq:mult-s}
\operatorname{mult}_H(s)=\dim\{v\in H : T_z v = X(z)^s v\text{ for all }z\in Z\}.
\end{equation}

We say that $\pi$ has \emph{analytic order} $m=m(\pi)$ for $N$ if there exist an integer $r\ge0$, a cutoff $p_0$, Frobenius elements $\Frob_p\in Z$ (with $t(\Frob_p)=\log p$, conjugate to a period outside a set of places above $p$ whose measure tends to $0$ as $p\to\infty$), and a function $L_\pi$ holomorphic on $\Re s>0$ such that:
\begin{equation}\label{eq:Lpi-euler}
\frac{L_\pi(s)}{(s-1)^r}=\prod_{p\ge p_0}\det\bigl(1-p^{-s}\rho_\pi(\mathrm{phase}\,\Frob_p)\bigr)^{-1}\qquad(\Re s>1),
\end{equation}
$L_\pi$ satisfies a completed functional equation, every zero of $L_\pi$ in $\Re s>0$ lies on $\Re s=\tfrac12$, and $m=\ord_{s=1/2-it_\pi}L_\pi$.
Thus asserting that every $\pi$ has an analytic order includes the Riemann hypothesis for these cover $L$-functions.
For trivial $\rho_\pi$, $r=1$ and $L_\pi(s)$ agrees with $(s-1)\zeta(s)$ up to finitely many Euler factors.
Write $\Lambda(s)=\GammaR(s)\zeta(s)$ for the completed zeta function, with $\ord_s\Lambda$ denoting its order of vanishing at analytic points (and $0$ at the poles $s=0,1$).

\paragraph{Cup forms and asymptotic ranks on $C_N\times C_N$.}
An alternating $\C$-bilinear form $\omega$ on $H$ together with a sign $\varepsilon\in\{\pm 1\}$ is a \emph{cup form} if, for every curve object $C_N$ of $N$ and every presentation $e$ of the tautological line (two bundles $E_1,E_2$ and a matrix $f$ over $k$ realizing the group law), the ultrafilter limit of section ranks on $C_N\times C_N$ satisfies
\begin{equation}\label{eq:square-vol}
\lim_{r}\rk(X_r)=\biggl(w-2\sum_{j=1}^{m}\|u_j\|^2\biggr)\biggl(w'-2\sum_{j=1}^{m}\|v_j\|^2\biggr)-4\sum_{j,l=1}^{m}\Re\Bigl(\langle u_j,u_l\rangle\langle v_l,v_j\rangle+\varepsilon\,\overline{\omega(u_j,u_l)}\,\omega(v_j,v_l)\Bigr)
\end{equation}
for all finite families of sharp sequences $P_r^{(1)},\dots,P_r^{(m)}\to u_1,\dots,u_m$ and $Q_r^{(1)},\dots,Q_r^{(m)}\to v_1,\dots,v_m$, whenever $w$ and $w'$ are larger than a bound that depends on $C_N$, $e$, the families, and the set $S$ and the shift $\sigma_0$ introduced next.

Here the two bi-degrees $(w,w')$ vary over the bundle degrees on the two factors of $C_N\times C_N$, and the section spaces $X_r$ are cut out by vanishing conditions along the graphs of $P_r^{(j)}$ on the first factor and $Q_r^{(j)}$ on the second factor.
To keep the two families disjoint, one takes any countable site set $S$ containing the sites of $C_N$ and a site shift $\sigma_0$ with $S\cap\sigma_0(S)=\emptyset$; both families are pairwise independent away from the sites of $C_N$, with the $Q$-sections shifted by $\sigma_0$.
In \eqref{eq:square-vol}, the first product is the expected rank for independent families of heights $\|u_j\|^2$ and $\|v_j\|^2$, while the second sum is the correction coming from linear dependence and the cup form $\omega$.

Finally, the \emph{hard-world hypothesis} asks for a constant $C_0>0$ such that for all large $n$ there exist $n_0\ge n$, neutral summands indexed by permutations of $n_0$ letters, and a finite neutral flag satisfying three quantitative mixing and Gaussian-gap estimates.
Its role in the theorem is to supply enough points in the model to realize the full multiplicity of every zero.

\begin{theorem}[Points and zeros]\label{thm:points}
Let $(M,\Theta,Z,N)$ be a large model with Lie flow $Z$ and algebraically closed ground field $k$ of characteristic $\ne 2$ (such a scalar field $k$ exists whenever $M$ has a nonzero element with $2x\ne0$).
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Existence, upper bound, and cup form.)}
An $H^1$-structure $H$ exists.
For every $H^1$-structure $H$, the classes of commuting pairs $(x,y)$ on $y^2=x^3-x$ span a dense subspace, and every vector $u\in H$ is the limit of a sharp sequence of rational points.

The space $H$ decomposes discretely into $\pi$-isotypic subspaces.
Every irreducible unitary representation $\pi$ of $Z$ admits an $L$-function $L_\pi$ and a unique analytic order $m(\pi)$ for $N$, with $\operatorname{mult}_H(\pi)\le m(\pi)$; in particular,
\begin{equation}\label{eq:points-le-zeros}
\operatorname{mult}_H(s)\le \ord_{s}\Lambda\qquad\text{for all }s\in\C.
\end{equation}

Moreover, a curve object $C_N$ and a cup form $(\omega,\varepsilon)$ exist, with $\omega$ unique up to a unit scalar and $\omega(T_z u,T_z v)=X(z)\,\omega(u,v)$.
Let $J\colon H\to H$ be the $Z$-equivariant conjugate-linear contraction defined by $\omega(u,v)=\langle Ju,v\rangle$.
Whenever an irreducible representation $\pi$ satisfies $\operatorname{mult}_H(\pi)=\operatorname{mult}_H(\bar\pi)=m(\pi)$, one has $\|Ju\|=\|u\|$ and $J^2 u=-u$ for all $u\in\operatorname{part}(\pi)+\operatorname{part}(\bar\pi)$, and if in addition $m(\pi)>0$ then $\varepsilon=1$.

\item \textup{(Conditional equality and quaternionic structure.)}
If $\operatorname{char}k=0$ and the hard-world hypothesis holds, then for every $H^1$-structure $H$,
\begin{equation}\label{eq:points-eq-zeros}
\operatorname{mult}_H(\pi)=m(\pi),\qquad \operatorname{mult}_H(s)=\ord_{s}\Lambda\quad(s\in\C),
\end{equation}
and $J\colon H\xrightarrow{\sim}H$ is a conjugate-linear unitary isomorphism with $J^2=-1$, making $H$ a quaternionic Hilbert space.

\item \textup{(Non-vacuity.)}
There exists a model satisfying the hard-world hypothesis and all assumptions of~(b), with $Z=\R$ and trivial cover $N=\Theta$, so part~(b) is non-vacuous for $\zeta$.
\end{enumerate}
\end{theorem}

\source{\lean{Results.points\_are\_zeros\_definition}, \at{Results/Definitions.lean}{59--60} (import counts in Appendix~\ref{app:imports}, Row~4); \at{GaussianModel/RationalPoints/Main.lean}{6--12}; \lean{IsLFunction}, \at{GaussianModel/Foundations/Zeros/Statement.lean}{13--21}; \lean{PointsAreZeros}, \lean{ZerosArePoints}, \lean{TheoremB.zeta}, \lean{PairsSpan}, \lean{IsCup}, \lean{HasOrder}, \lean{ScalarsExist}, \at{GaussianModel/RationalPoints/Statement/Points.lean}{10--95}, \at{GaussianModel/RationalPoints/Statement/Theorems.lean}{13--160}; \lean{Hard}, \at{GaussianModel/RationalPoints/Statement/HardConstants.lean}{9--29}; \lean{HardExampleExists}, \at{GaussianModel/RationalPoints/Statement/Examples.lean}{5--10}; \lean{PresentationsExist} (existence of presentations for algebraic bundles on $E/k$ and of uniform site sets $S,\sigma_0$ for simultaneous pairwise independent sharp approximation), \at{Results/AllFields/Covers/ExistenceOfData.lean}{10--18}; statements \mkread}

Notice two features of \eqref{eq:points-eq-zeros}.
First, when $\Re s\ne\tfrac12$, both sides vanish---the left because $U$ is unitary, and the right by the Riemann hypothesis for $\zeta$ from Section~\ref{sec:rh}.
Second, because $J$ is conjugate-linear and commutes with $U_z$, it exchanges the $X^{it}$- and $X^{-it}$-eigenspaces (pairing $\tfrac12+i\gamma$ with $\tfrac12-i\gamma$).
Hence $J^2=-1$ forces no even-multiplicity condition on a simple zero $\tfrac12+i\gamma$ with $\gamma\ne0$; it acts within a single eigenspace only when $\pi=\bar\pi$ and $t_\pi=0$.

\begin{keyidea}
Because the flow $T_z$ scales the canonical height pairing by $X(z)$, the normalized operators $U_z=X(z)^{-1/2}T_z$ are unitary on $H$.
Asymptotic ranks on $C_N\times C_N$ produce a four-point pairing $\Omega$ obeying a Hodge-type positivity inequality, which yields a Bessel inequality, Hilbert--Schmidt compactness, discrete decomposition, and the cup-form factorization of $\Omega$.
The Hodge inequality for an orthonormal basis made of copies of a representation is a quadratic inequality with a parameter $c$. For copies of $\pi$ alone and $c=1$ it proves $\operatorname{mult}_H(\pi)\le m(\pi)$ if $\pi\ne\bar\pi$; for $\pi=\bar\pi$ Bessel's inequality does this. For copies of $\pi$ and $\bar\pi$ together and $c=\tfrac12$ it proves $J^2=-1$ when equality holds.
Under the hard-world hypothesis, geometric sources built from minimal idempotents supply $m(\pi)$ independent copies of $\pi$ for every $\pi$, upgrading the inequality to equality.
\end{keyidea}

\subsection{The proof in four steps}\label{ss:points-proof}

\paragraph{Step 1: Curve object, $L$-functions, and existence of $H$.}\stepanchor{st:points-1}%
The source first constructs a curve object $C_N$ carrying the order relation for $N$, and combines it with the Riemann hypothesis for $\zeta$ (Section~\ref{sec:rh}) to produce for every $\pi$ an $L$-function $L_\pi$ satisfying \eqref{eq:Lpi-euler}, continuation, functional equation, and the critical-line condition, together with its unique vanishing order $m(\pi)$.

Next, because $z\in Z$ scales model heights uniformly by $X(z)$, it preserves rationality and satisfies \eqref{eq:pairing-scale}.
Completing the span of point classes $\operatorname{cls}(P)$ produces an $H^1$-structure $H$ on which $[i]$ acts as multiplication by $i$, independent sums become addition, and $U_z=X(z)^{-1/2}T_z$ is a continuous right unitary representation satisfying \eqref{eq:cls-translate}.

\source{\lean{exists\_curve}, \at{GaussianModel/RationalPoints/Curves/Main.lean}{42}, \lean{Orders}, \at{GaussianModel/RationalPoints/Curves/Defs.lean}{8--9}, \lean{existsUnique\_hasOrder}, \lean{Join.weilBound}, \at{GaussianModel/RationalPoints/Curves/LFunctionOrders.lean}{11--12, 47--76} \mkstmt; \lean{CurveOf.scalesHeights\_act}, \lean{CurveOf.nonempty\_H1}, \lean{CurveOf.theorem1}, \lean{H1.inner\_cls}, \at{GaussianModel/RationalPoints/SharpPoints/MainTheorem.lean}{13--80}, \at{GaussianModel/RationalPoints/Height/Pairing.lean}{41--42} \mkread}

\paragraph{Step 2: Hodge inequality, cup form, multiplicity bound, and quaternionic structure.}\stepanchor{st:points-2}%
On $C_N\times C_N$, second-order asymptotic ranks define a four-point pairing $\Omega$ on points of $E$.
Let $\psi\ge 0$ lie in the real span of test functions $z\mapsto\varphi(t(z))\Re\tr(M\sigma(z))$, where $\varphi\in C_c^\infty(\R)$, $\sigma$ is a finite-dimensional unitary representation of $Z$ trivial on $\R\subset Z$, and $M$ is a matrix.
Define the smeared operator $\operatorname{op}(\psi)$ on $H$, the zero-counting linear functional $\tau(A)$ on compactly supported functions $A$ on $Z$, and the spectral energy $\operatorname{traceSq}(\psi)$ by
\begin{equation}\label{eq:points-op}
\operatorname{op}(\psi)v=\int_Z X(z)^{1/2}\psi(z)\,U_z v\,dz,
\end{equation}
\begin{equation}\label{eq:points-tau}
\tau(A)=\frac12\sum_{\pi=(t_\pi,\rho_\pi)} m(\pi)\,\Re\int_Z A(z)\,X(z)^{1/2+it_\pi}\,\tr\rho_\pi(\mathrm{phase}\,z)\,dz,
\end{equation}
\begin{equation}\label{eq:points-tracesq}
\operatorname{traceSq}(\psi)=\tau(\psi^T * \psi),
\end{equation}
where $\psi^T(z)=X(z)^{-1}\psi(z^{-1})$, so that $\operatorname{op}(\psi^T)=\operatorname{op}(\psi)^*$, and $*$ denotes convolution with respect to Haar measure $dz$ on $Z$.

The central analytic input is the \emph{Hodge inequality} (analogous to Castelnuovo--Severi on $C\times C$, \cite{Weil48}, \cite[V, Ex.~1.9]{Hartshorne}): for every test function $\psi$, every finite family of points $P_j,Q_l$ (identified below with their classes in $H$), and every complex matrix $B=(B_{jl})$,
\begin{equation}\label{eq:hodge-ineq}
\begin{aligned}
0\le\operatorname{traceSq}(\psi)&-2\Re\sum_{j,l}B_{jl}\langle\operatorname{op}(\psi)P_j,Q_l\rangle+\Re\sum_{j,l,a,b}B_{jl}\overline{B_{ab}}\langle P_j,P_a\rangle\langle Q_b,Q_l\rangle\\
&+\Re\sum_{j,l,a,b}B_{jl}B_{ab}\,\Omega(P_j,P_a,Q_l,Q_b).
\end{aligned}
\end{equation}
The four terms on the right are, in order: the spectral energy of $\psi$ weighted by the zero orders $m(\pi)$; a cross term pairing the smeared points $\operatorname{op}(\psi)P_j$ against $Q_l$; the Hilbert--Schmidt squared norm of the linear map with matrix $B$; and the four-point cup correction.
When $P_j=Q_j=u_j$ is an orthonormal family, $B=I$, and $\Omega=0$, \eqref{eq:hodge-ineq} simplifies to $2\Re\sum_j\langle\operatorname{op}(\psi)u_j,u_j\rangle\le\operatorname{traceSq}(\psi)+\sum_j 1$.

In addition, $\Omega$ satisfies antisymmetry, conjugate symmetry, $X(z)$-scaling, and the rank-one relation
\begin{equation}\label{eq:points-rankone}
\Omega(P_1,P_2,Q_1,Q_2)\,\Omega(P_1',P_2',Q_1',Q_2')=\Omega(P_1,P_2,Q_1',Q_2')\,\Omega(P_1',P_2',Q_1,Q_2).
\end{equation}

The source first establishes \eqref{eq:hodge-ineq} on the limit-world space $H_{\mathcal L}$ of a limit world $\mathcal L$ of $C_N$.
With $\psi=0$ the inequalities for $B$ and $iB$ bound the last term of \eqref{eq:hodge-ineq} by the third in absolute value. So in \eqref{eq:hodge-ineq} the last term may be replaced by a second copy of the third. By linearity and continuity the resulting inequality extends from points to all vectors of $H_{\mathcal L}$. Taking $P_j=u_j$, $Q_j=\tfrac12\operatorname{op}(\psi)u_j$ and $B=I$ yields the Bessel inequality $\sum_j\|\operatorname{op}(\psi)u_j\|^2\le 2\operatorname{traceSq}(\psi)$ for every orthonormal family $\{u_j\}$, so each operator $\operatorname{op}(\psi)$ is Hilbert--Schmidt and hence compact.

Compactness forces discrete decomposition of $H_{\mathcal L}$: $H_{\mathcal L}$ is separable, $U_{z^n}$ returns arbitrarily close to the identity on finite sets, equivariant isometries of $H_{\mathcal L}$ into itself are surjective, and density passes between families with matching matrix coefficients.
From these four properties, the source deduces that the map $H\to H_{\mathcal L}$ is surjective, that commuting coordinate pairs $(x,y)$ span a dense subspace of $H$, and that every $u\in H$ is a limit of sharp sequences.

Using surjectivity together with \eqref{eq:points-rankone}, $\Omega$ factors through an alternating cup form $\omega$ satisfying $\omega(T_z u,T_z v)=X(z)\omega(u,v)$:
\begin{equation}\label{eq:points-cupfac}
\Omega(R_0,R_1,R_2,R_3)=\varepsilon\,\overline{\omega(u_0,u_1)}\,\omega(u_2,u_3)
\end{equation}
for points $R_j$ with classes $u_j$.
This factorization transfers \eqref{eq:hodge-ineq} to $H$ and gives the asymptotic rank formula \eqref{eq:square-vol}.
For orthonormal $u,v$, take $\psi=0$, $P=Q=(u,v)$ and $B=I$ or $iI$. This gives $|\omega(u,v)|\le1$. As $\omega$ is alternating, $|\omega(u,w)|\le\|u\|\,\|w\|$ for all $u,w\in H$, that is, $\|J\|\le1$.

From \eqref{eq:hodge-ineq} and \eqref{eq:points-cupfac}, both the multiplicity bound and the quaternionic structure follow by a short linear-algebra argument.
Fix an irreducible unitary representation $\pi=(t_\pi,\rho_\pi)$ of dimension $d=\dim\rho_\pi$, and set $w_\pi=1$ if $\pi=\bar\pi$ and $w_\pi=2$ if $\pi\ne\bar\pi$.
Let $\{u_j\}$ be an orthonormal basis of the sum of $n$ copies, each of $\pi$ or of $\bar\pi$, inside $H$ (so there are $nd$ basis vectors).
Apply \eqref{eq:hodge-ineq} with $P_j=Q_j=u_j$ and $B=cI$ ($c\in\R$), and let $\psi$ peak sharply around $\pi$. Since $\psi$ is real it peaks at $\bar\pi$ too, and we can arrange that $\langle\operatorname{op}(\psi)u_j,u_j\rangle\to 1$ and $\operatorname{traceSq}(\psi)\to\tfrac12 w_\pi m(\pi)d$. Since $\psi\ge0$ also peaks at the trivial representation, the second limit uses $\zeta(\tfrac12)\ne0$.
This yields the quadratic inequality
\begin{equation}\label{eq:points-quad}
2c\,nd\;\le\;\frac{w_\pi}{2}\,m(\pi)\,d\;+\;c^2\biggl(nd+\varepsilon\sum_{j,l}\bigl|\omega(u_j,u_l)\bigr|^2\biggr).
\end{equation}

We now specialize $c$ twice:
\begin{itemize}[nosep]
\item \emph{Upper bound $\operatorname{mult}_H(\pi)\le m(\pi)$.}
Take $n=k$ copies of $\pi$.
If $\pi=\bar\pi$, then $w_\pi=1$ and the Bessel bound already gives $k\le m(\pi)$.
If $\pi\ne\bar\pi$, then $w_\pi=2$; since $J$ is conjugate-linear and $Z$-equivariant, $J$ maps $\operatorname{part}(\pi)$ into $\operatorname{part}(\bar\pi)\perp\operatorname{part}(\pi)$, so $\omega(u_j,u_l)=\langle Ju_j,u_l\rangle=0$ identically.
Setting $c=1$ in \eqref{eq:points-quad} gives $2kd\le m(\pi)d+kd$, hence $k\le m(\pi)$.

\item \emph{Quaternionic structure at equality.}
Suppose $\operatorname{mult}_H(\pi)=\operatorname{mult}_H(\bar\pi)=m(\pi)=k$.
Take $\{u_j\}$ to be an orthonormal basis of $\operatorname{part}(\pi)+\operatorname{part}(\bar\pi)$, which has $nd$ vectors with $n=w_\pi k$.
Setting $c=\tfrac12$ in \eqref{eq:points-quad} cancels the $m(\pi)$ term and gives
\begin{equation}\label{eq:points-quat}
nd\;\le\;\varepsilon\sum_{j,l}\bigl|\omega(u_j,u_l)\bigr|^2.
\end{equation}
If $k>0$, the left side is positive, forcing $\varepsilon=1$.
Since $\omega(u_j,u_l)=\langle Ju_j,u_l\rangle$ and $\|J\|\le 1$, Bessel's inequality for the orthonormal family $\{u_l\}$ yields
\begin{equation}\label{eq:points-bessel-eq}
nd\;\le\;\sum_{j,l}\bigl|\langle Ju_j,u_l\rangle\bigr|^2\;\le\;\sum_j\|Ju_j\|^2\;\le\;\sum_j 1\;=\;nd.
\end{equation}
Equality holds throughout, so $\|Ju_j\|=1$ for every $j$.
By antisymmetry of $\omega$, we have $\langle J^2 u_j,u_j\rangle=\omega(Ju_j,u_j)=-\omega(u_j,Ju_j)=-\|Ju_j\|^2=-1$, and therefore
\begin{equation}\label{eq:points-J2}
\|J^2 u_j+u_j\|^2=\|J^2 u_j\|^2+2\Re\langle J^2 u_j,u_j\rangle+\|u_j\|^2\le 1-2+1=0.
\end{equation}
Thus $J^2 u_j=-u_j$ on every basis vector, so $J^2=-1$ and $\|Ju\|=\|u\|$ on $\operatorname{part}(\pi)+\operatorname{part}(\bar\pi)$, completing Theorem~\ref{thm:points}(a).
\end{itemize}

\source{\lean{Square.hodge}, \lean{Square.isCup}, \at{GaussianModel/RationalPoints/SquareVolumes/Main.lean}{12--66}, \lean{Cup.index}, \lean{Cup.eq\_zero}, \lean{Cup.mult\_le}, \lean{Cup.quaternions}, \at{GaussianModel/RationalPoints/Duality/MultiplicityBounds.lean}{16--76} \mkread; \lean{flowTestFunctions}, \lean{Spectrum.$\tau$}, \at{GaussianModel/Foundations/Zeros/AnalyticHypotheses.lean}{52, 56--64, 73--74}, \lean{traceSq}, \at{GaussianModel/Foundations/Zeros/ThetaDivisor/Defs.lean}{8}, \lean{defect\_nonneg}, \at{GaussianModel/RationalPoints/SquareVolumes/HodgeInequality.lean}{78}, \lean{Hodge}, \lean{Discrete}, \at{GaussianModel/RationalPoints/Duality/Defs.lean}{19--41}, \lean{Flat.hodge}, \lean{Flat.discrete}, \at{GaussianModel/RationalPoints/Duality/CurveCupProduct.lean}{13--19, 34--41}, \lean{Hodge.bessel}, \at{GaussianModel/RationalPoints/Duality/BesselInequality.lean}{45, 80--98}, \lean{Bessel.isCompact}, \at{GaussianModel/RationalPoints/Duality/CompactOperators.lean}{78}, \lean{Bessel.discrete}, \at{GaussianModel/RationalPoints/Duality/DiscreteDecomposition.lean}{175--176}, \lean{H1.pairsSpan}, \lean{embed\_surjective}, \at{GaussianModel/RationalPoints/Smearing/Main.lean}{16--53}, \lean{exists\_sharp}, \at{GaussianModel/RationalPoints/SharpPoints/Subrepresentation.lean}{41}, \lean{Hodge.exists\_cup}, \at{GaussianModel/RationalPoints/Duality/CupProduct.lean}{72}, \lean{dense\_parts}, \at{GaussianModel/RationalPoints/Duality/Theorems.lean}{37--39, 53--75}, \lean{pointsAreZeros}, \lean{theoremB\_and\_D}, \at{GaussianModel/RationalPoints/Duality/Main.lean}{17--20, 33--40} \mkstmt}

\paragraph{Step 3: The reverse inequality under the hard-world hypothesis.}\stepanchor{st:points-3}%
To obtain $\operatorname{mult}_H(\pi)\ge m(\pi)$ when $\operatorname{char}k=0$, one must construct $m(\pi)$ linearly independent vectors in the image of a rank-one projection of the algebra of $\pi$, or equivalently $m(\pi)$ independent copies of $\pi$ in $H$.
Starting from a minimal nonzero idempotent in the finite-dimensional algebra of zeros associated to a spectral packet, the hard-world hypothesis supplies Gaussian-mixing flats, which an unread geometric construction upgrades into a ``source'' object whose off-diagonal variance matches its trace weight.

From such a source, the assembly constructs an isotropic labelled point carrying $d$ labels, and an unread extraction lemma produces $d$ linearly independent classes in $H$ whose matrix coefficients realize the idempotent.
Combining this lower bound with part~(a) forces $\operatorname{mult}_H(\pi)=\operatorname{mult}_H(\bar\pi)=m(\pi)$ for every $\pi$, giving \eqref{eq:points-eq-zeros} and $J^2=-1$ on all of $H$.

\source{\lean{zerosArePoints\_of}, \at{GaussianModel/RationalPoints/Isotropic/Main.lean}{13--29}, \lean{Source.hasIsotropic}, \lean{theorem12\_4\_of\_sources}, \at{GaussianModel/RationalPoints/Isotropic/Powers/Main.lean}{14--64}, \lean{Construction.theorem12\_4}, \at{GaussianModel/RationalPoints/Construction/Main.lean}{43--52} \mkread; \lean{Minimal}, \at{GaussianModel/RationalPoints/TestFunctions/FiniteClassAlgebra.lean}{52--61, 204--209}, \lean{Limit.Spreads}, \at{GaussianModel/RationalPoints/Construction/BellInequality/GradedSheaves/Defs.lean}{24--38}, \lean{IsIsotropic}, \lean{Theorem12\_4}, \at{GaussianModel/RationalPoints/Isotropic/Defs.lean}{13--35}, \lean{exists\_flats}, \at{GaussianModel/RationalPoints/Construction/FlatPieces/Main.lean}{35}, \lean{exists\_classes}, \at{GaussianModel/RationalPoints/Isotropic/IndependentClasses.lean}{57}, \lean{Cup.mult\_eq}, \at{GaussianModel/RationalPoints/Duality/MultiplicityCount.lean}{127--145} \mkstmt}

\paragraph{Step 4: Non-vacuity and approximation data.}\stepanchor{st:points-4}%
Separate statements construct a model over $Z=\R$ satisfying the hard-world hypothesis, establishing Theorem~\ref{thm:points}(c), and supply presentations for algebraic bundles on $E/k$ together with the uniform site set $S$ and shift $\sigma_0$ for simultaneous sharp approximation.

\source{\lean{exists\_hard}, \lean{hardExampleExists}, \at{GaussianModel/Arakelov/Spectrum/Points/HardSubspaces/Main.lean}{12--18}, \at{GaussianModel/Arakelov/Spectrum/Points/HardSubspaces/FlagsAndThetaCode.lean}{107}, \at{GaussianModel/Arakelov/Spectrum/Points/HardSubspaces/HardFlags.lean}{101}, \at{GaussianModel/RationalPoints/Curves/Example.lean}{8--14}, \at{Results/AllFields/Covers/ExistenceOfData.lean}{10--18} \mkstmt}

\subsection{What we did not read}\label{ss:points-remarks}

\begin{notread}
We read the top-level assemblies of Steps~1--3 and the full proof of the multiplicity bound and quaternionic structure in Step~2.
We read only the statements of the curve and $L$-function existence theorems in Step~1, the proof of the Hodge inequality on the limit world, the compactness and surjectivity lemmas, the sharp-approximation and cup-factorization lemmas, the geometric source construction and independent-class extraction in Step~3, and the construction of the hard-world model and presentation data in Step~4.
The source notes above record the exact locations.
\end{notread}

\setcounter{section}{7}
\section{Rank two}\label{sec:ranktwo}

This section explains the source's proof of the Ramanujan conjecture at the unramified finite places, and the Riemann hypothesis for the partial $L$-function, for every cusp form on $\GL_2$ over a number field.
Maass forms are included.
It is the first place where an automorphic form meets the model.

\subsection{The statements}\label{ss:r2-statements}

Let $F$ be a number field.
In this section a \emph{cusp form} $f$ on $\GL_2$ over $F$ is a nonzero, continuous, bounded function on $\GL_2(F)\backslash\GL_2(\A_F)$ with a unitary central character $\omega$; invariant on the right, for some nonzero ideal $\mathfrak n$ called the \emph{level}, under the matrices in $\prod_{v<\infty}\GL_2(\mathcal O_v)$ that are congruent to $I_2$ modulo $\mathfrak n$; cuspidal \eqref{eq:cuspidal}; and an eigenfunction of the Hecke operator $T_v$ of \eqref{eq:hecke} for every finite place $v\nmid\mathfrak n$.
We write the eigenvalue of $T_v$ as $q_v^{1/2}\lambda_f(v)$, with
\begin{equation}\label{eq:r2-params}
\lambda_f(v)=\alpha_v+\beta_v,\qquad\alpha_v\beta_v=\omega(\varpi_v),
\end{equation}
which defines the unordered pair as the roots of a quadratic. When $f$ belongs to a cuspidal representation $\pi$ these are its two Satake parameters at $v$ in \eqref{eq:localL}.
There is no condition at the archimedean places: no weight and no Laplace eigenvalue is fixed.

\begin{theorem}[\lean{riemann\_hypothesis\_gl2\_cusp\_forms}, \lean{tensors}]\label{thm:ranktwo}
Let $f$ be a cusp form on $\GL_2$ over $F$, of level $\mathfrak n$.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item \emph{(Ramanujan.)} $|\alpha_v|=|\beta_v|=1$ for every $v\nmid\mathfrak n$.
\item \emph{(Riemann hypothesis.)} The partial $L$-function $L^{\mathfrak n}(s,f)=\prod_{v\nmid\mathfrak n}(1-\alpha_vq_v^{-s})^{-1}(1-\beta_vq_v^{-s})^{-1}$ is entire, and its zeros with $\Re s>0$ lie on the line $\Re s=\tfrac12$.
\item \emph{(Symmetric powers and tensor products.)} For forms $f_1,\dots,f_n$ over $F$ and integers $m_1,\dots,m_n\ge0$, form the Euler product of $\bigotimes_i\operatorname{Sym}^{m_i}f_i$ away from the levels. The parameters in \eqref{eq:localL} are
\begin{equation}
 \prod_i\alpha_{i,v}^{\,m_i-j_i}\beta_{i,v}^{\,j_i},\qquad 0\le j_i\le m_i.
\end{equation}
The product continues meromorphically to $\Re s>0$. Its poles are finite in number, all on $\Re s=1$, and its zeros lie on $\Re s=\tfrac12$.
\end{enumerate}
\end{theorem}

\source{\at{GaussianModel/RankTwo/Statement.lean}{19--59}; \at{GaussianModel/RankTwo/Main.lean}{8--10}; \at{GaussianModel/RankTwo/Automorphic/TensorProducts/Statement.lean}{11--16}; statements \mkread}

Nothing is asserted at the places dividing $\mathfrak n$, at the archimedean places, or about zeros with $\Re s\le0$.
Those are the subject of Sections~\ref{sec:ramanujan} and \ref{sec:everyplace}.
The bound at the archimedean places nevertheless follows from (ii) by a short argument that is not in the source (Proposition~\ref{prop:selberg-short}).
For a Maass form on $\SL_2(\Z)$ with Hecke eigenvalues $a_p$, part~(i) is the bound $|a_p|\le2$ for all $p$ (\lean{level\_one}).

\subsection{The idea}\label{ss:r2-idea}

For holomorphic eigenforms of weight $k\ge2$ over $\Q$, Deligne \cite{Deligne355,DeligneWeilI} constructed Galois representations and proved purity, giving absolute value $p^{(k-1)/2}$ before unitary normalization. This argument provides no such representation for a general Maass form.

The source attaches to $f$ a different object: a continuous unitary representation $\rho_f$, of dimension two, of a locally compact group of the kind of a Weil group, built from the model of Section~\ref{sec:model}.
We call $\rho_f$ a \emph{cover representation}.
It stands in for the Galois representation.
Its group has the Riemann hypothesis built in: every unitary representation of it has an $L$-function with zeros on the line (Theorem~\ref{thm:covers-rh} below).
So the theorem follows once we know that
\begin{equation}\label{eq:r2-match}
\tr\rho_f(\Frob_v)=\lambda_f(v),\qquad\det\rho_f(\Frob_v)=\omega(\varpi_v)\qquad\text{for almost all }v .
\end{equation}

The proof of \eqref{eq:r2-match} has two halves of different nature.
A geometric half shows, by contradiction, that the numbers $\lambda_f(v)$ \emph{correlate} with the Frobenius traces of some cover representation.
An analytic half turns correlation into equality.
We read the top level of the analytic half, in the files cited below, and the geometric half as a statement.

\subsection{Cover groups}\label{ss:r2-covers}

Recall that the Weil group $W_F$ of a number field maps onto $C_F$, hence to $\R$ by the logarithm of the norm, with compact kernel; and that the unitary characters of $C_F$ are the Hecke characters, including the twists $|\cdot|^{i\tau}$, which a Galois group cannot carry.

\begin{definition}\label{def:covergroup}
A \emph{cover group} for a number field $F$ is a pair of groups $G\to S$ with a continuous surjection preserving a real coordinate $t$. The geometric group $S$ is locally compact with compact kernel of $t$. It carries Frobenius conjugacy classes at places of degree one. The larger group $G$ carries an element $\Frob_v$ for every finite place $v$, with $t(\Frob_v)=\log q_v$. For almost every $v$ of degree one it maps into the prescribed class. We require the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item \emph{(Chebotarev.)} The classes $\Frob_v$ are equidistributed in $S$: \eqref{eq:equidist} holds for continuous class functions $g$ of compact support and for $y$ in the image of $\R\subset S$, with the sum over places of degree one.
\item \emph{(Hecke characters.)} Every Hecke character $\psi$ of $F$ gives a character of $G$ with value $\psi(\varpi_v)$ on $\Frob_v$ for almost all $v$; the exceptional set depends on $\psi$.
\item \emph{(Artin's conjecture and the Riemann hypothesis.)} For every continuous unitary representation $\sigma$ of $G$ of finite dimension, the product $\prod_v\det(1-\sigma(\Frob_v)q_v^{-s})^{-1}$ continues to a meromorphic function in $\Re s>0$, with finitely many poles, each at a point $1+i\tau$ with $\tau$ real for which $\sigma$ contains the character $e^{i\tau t}$, and with its zeros in $\Re s>0$ on $\Re s=\tfrac12$.
\end{enumerate}
\end{definition}

\source{\lean{Weil}, \lean{Completed}, \at{GaussianModel/RankTwo/Automorphic/Covers/Defs.lean}{13--43}; \lean{RayClassTheory.Part}, \at{GaussianModel/RankTwo/BaseField/RayClass/Defs.lean}{26--37}. The definition above is our summary. The structures contain more (a completed function with a functional equation and all its zeros on the line, \lean{Completed}; an inequality of explicit-formula type, \lean{LGroup.maximum}), and (c) in the form printed is the consequence \lean{Weil.riemann}, \at{GaussianModel/RankTwo/Automorphic/Covers/Curve/SymmetricPowers.lean}{91--94}, together with \lean{LGroup.pole}, \at{GaussianModel/RankTwo/Automorphic/Covers/Defs.lean}{32}, for the statement on the poles; \mkread}

In the source, $S$ is an open subgroup of index $[F:\Q]$ in a group $Z$ of translations acting on a \emph{cover} of the model's curve for $\Q$: an extension of its field of bundles, on which $Z$ acts, with the kernel of $t$ acting as a Galois group.
At a place of degree one the period relation concerns a representative of a conjugacy class. It gives an element of a stabilizer and need not give its primitive generator.

\begin{theorem}[\lean{exists\_part}, \lean{exists\_weil}]\label{thm:covers-rh}
For each number field there are groups $G\to S$ as above with properties (a)--(c).
\end{theorem}

\source{\at{GaussianModel/RankTwo/Automorphic/Covers/WeilGroup/Main.lean}{18--21, 41--44}; (c) as printed: \lean{Weil.riemann}, \at{GaussianModel/RankTwo/Automorphic/Covers/Curve/SymmetricPowers.lean}{91--94}, with \lean{LGroup.pole} for the poles.
Two conditional theorems carry the proof.
\lean{exists\_lGroup}, \at{GaussianModel/RankTwo/Automorphic/Covers/Curve/Main.lean}{9--11}, takes a group $Z$ with an energy form that \emph{crosses} a measure (\lean{Crosses}), a spectral decomposition of the form (\lean{Gives}) with integral multiplicities (\lean{Integral}) and an open subgroup $H\subseteq Z$, and returns the data of (c) for $H$.
\lean{Tower.exists\_weil}, \at{GaussianModel/RankTwo/Automorphic/Covers/WeilGroup/OpenSubgroup.lean}{65--88}, adds the Frobenius elements and (b), on the hypothesis that the cover \emph{sees} the ray classes of every level (\lean{Sees}).
Top level \mkread}

The proof realizes a cover as a curve in the sense of Section~\ref{sec:model} (\lean{CoversAreCurves.out}) and applies \lean{exists\_lGroup} to an \emph{energy} form on the cover group that has a spectral decomposition; the Riemann hypothesis for $\zeta$ (Theorem~\ref{thm:rh}) enters as a hypothesis of that theorem.
We read these statements only.
We did not determine how this apparatus is related to the argument of Sections~\ref{sec:weil} and~\ref{sec:rh}; it is not a repetition of it.
Property (a) is proved separately (\lean{RayClassTheory.Part.chebotarev}, \at{GaussianModel/RankTwo/BaseField/RayClass/LargerCovers.lean}{102--103}; \mkstmt).
Theorem~\ref{thm:covers-rh} has a function-field counterpart. For a curve over $\F_q$, the $L$-function of any representation of the Weil group that factors through a finite quotient satisfies the Riemann hypothesis, because it is a factor of the zeta function of a covering curve.

\subsection{Step 1: correlation (the geometric half)}\label{ss:r2-geometry}

For a function $g$ on the places of degree one and a window $[P,P+\ell)$, write
\begin{equation}\label{eq:window}
\langle g\rangle_{P,\ell}=\sum_{\substack{\deg v=1\\P\le\log q_v<P+\ell}}\frac{\log q_v}{q_v}\,g(v).
\end{equation}
By the prime ideal theorem, $\langle1\rangle_{P,\ell}\to\ell$ as $P\to\infty$.
The source obtains $\langle|\lambda_f|^2\rangle_{P,\ell}\to\ell$ by a Tauberian argument. The simple pole of the self-pairing at one supplies the main term \cite{JPSS,MW}. One also needs nonvanishing elsewhere on the boundary \cite{JS,Shahidi} and estimates to discard higher prime powers and places of higher degree.

The geometric theorem needs one more analytic fact about $f$, which the source calls \emph{tightness}: the mean of $|\lambda_f|^2$ is not carried by rare large values.
Precisely, the sums $\langle|\lambda_f|^2\rangle_{P,1}$ are bounded, and for some $\Lambda$ and some $m>\tfrac49$ the part of $\langle|\lambda_f|^2\rangle_{P,1}$ that comes from places with $|\lambda_f(v)|\le\Lambda$ is at least $m$ for arbitrarily large $P$.
The source deduces tightness from the mean value and a bound for the fourth moment,
\begin{equation}\label{eq:fourth}
\sum_v|\lambda_f(v)|^4\,q_v^{-s}\le C\bigl(1-\log(s-1)\bigr)\qquad(1<s\le2).
\end{equation}
At an unramified place unitarity gives $|\lambda_f(v)|^2=2+\alpha_v/\beta_v+\beta_v/\alpha_v$. Subtracting one gives the adjoint trace.
This is where the adjoint square enters, the lift with parameters $\alpha_v/\beta_v$, $1$, $\beta_v/\alpha_v$, and with it a second input from Section~\ref{sec:rh}: to continue $L(s,\operatorname{Ad}f\otimes\psi)$ to $\Re s>0$ the source calls the Riemann hypothesis for Hecke $L$-functions (Theorem~\ref{thm:rh}(ii)).
Classically this continuation is a theorem of Gelbart and Jacquet \cite{GelbartJacquet} and needs no hypothesis; so here the source uses more than the literature requires.
We read the call and the statements, not the proofs below them.
\source{\lean{Tight}, \at{GaussianModel/RankTwo/Arithmetic/GeometricHypotheses.lean}{9--11}; \lean{tight\_eigenvalue}, \at{GaussianModel/RankTwo/Automorphic/Ideals/Main.lean}{36--46}; \lean{hasFourth}, \at{GaussianModel/RankTwo/Automorphic/FourthMoment/Main.lean}{12--15}; the call of \lean{GaussianFoundations.Main.hecke} at \at{GaussianModel/RankTwo/Automorphic/AdjointSquare/Main.lean}{48--59}; \mkstmt}

\begin{theorem}[\lean{RankTwoForms.geometry}, \lean{correlates\_traces}]\label{thm:geometry}
Let $f$ be a cusp form on $\GL_2$ over $F$.
There are a group $S$ of the source, with its Frobenius classes at the places of degree one, and a continuous unitary representation $\sigma$ of $S$ of dimension $1$ or $2$, with the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item The traces have mean square $1$, that is, $\langle|\tr\sigma(\Frob)|^2\rangle_{P,\ell}\to\ell$ as $P\to\infty$ for every $\ell>0$; and for some $\ell>0$ the windowed sums $\langle\lambda_f\cdot\overline{\tr\sigma(\Frob)}\rangle_{P,\ell}$ do not tend to $0$.
\item If $\sigma$ has dimension $2$, then for no real $\tau$ do the sums $\langle|\lambda_f+q^{i\tau}\tr\sigma(\Frob)|^2\rangle_{P,\ell}$ tend to $0$ for every $\ell>0$.
Here $q^{i\tau}$ is the function $v\mapsto q_v^{i\tau}$.
\end{enumerate}
\end{theorem}

\source{\at{GaussianModel/RankTwo/Geometry.lean}{12--19}, where tightness is a hypothesis; for the field of the constant \lean{datum} the theorem is assembled from \lean{geometry} and \lean{tight\_eigenvalue} by \lean{correlates\_traces}, \at{GaussianModel/RankTwo/Automorphic/Covers/GeometricConclusions.lean}{60--88}, inside \lean{RankTwoForms.settles}, \at{GaussianModel/RankTwo/Automorphic/GeometricDatum.lean}{12--20}; \lean{CorrelatesWithTrace}, \lean{Opposite}, \at{GaussianModel/RankTwo/Arithmetic/GeometricHypotheses.lean}{23--27}. In \lean{geometry} itself $\sigma$ is an irreducible representation of the group $Z$ of a cover, and (b) is proved there for every irreducible two-dimensional representation of the group of every cover that is a Lie group and carries its own Frobenius elements (\lean{Opposite}); it is not proved for groups given only by the properties of Definition~\ref{def:covergroup}. The passage to $S$ and the form of (a) and (b) printed here: \lean{Traces.CorrelatesWithTrace}, \at{GaussianModel/RankTwo/Automorphic/Defs.lean}{136--138}. The theorem is proved for normalised forms; the reduction of a general $f$, which keeps $\lambda_f$, is at \at{GaussianModel/RankTwo/Automorphic/Main.lean}{29--34}. In the source \lean{geometry} and \lean{settles} are stated for the field of one constant \lean{datum}, chosen as a counterexample if there is one. Only the resulting representation $\rho_f$ is passed to all fields (\lean{forall\_settles}, \at{GaussianModel/RankTwo/Lattices/CounterexampleDatum.lean}{24--26}). Statement \mkread; proof \mkstmt}

Part (a) says that $\lambda_f$ is not orthogonal to all Frobenius traces.
Part (b) says that $\lambda_f$ is not the negative of this one, nor of a twist of it; it is a statement about a sign, and it is what will fix the sign at the end of Step~2.

What we can say of the proof of (a) is this.
The source first makes $f$ a real eigenfunction on a space of lattices of rank two, with $\lambda_f(v)=a(v)\theta_v$, where $a(v)$ is real and $\theta_v$ is the value of a unitary character on data that record $\log q_v$ together with the angular position and the class of a generator of the prime.

It then argues by contradiction, with an increment of energy.
The form gives classes of norm at most $1$ in an inner-product space attached to an auxiliary surface in the model.
If no $\sigma$ correlated with $\lambda_f$, each class could be replaced by one whose squared norm is larger by a fixed amount, and after boundedly many steps the norm would exceed $1$.
So $\sigma$ exists, but it is not constructed.
This much is the skeleton of \lean{EigenvalueCorrelation.correlates}, which we read; below it we read nothing.
We did not trace why representations of dimension at most two suffice.

\subsection{Step 2: from correlation to equality (the analytic half)}\label{ss:r2-rigidity}

Let $\sigma$ be as in Theorem~\ref{thm:geometry}, and put $t(v)=\tr\sigma(\Frob_v)$.
Assume first that $\sigma$ has dimension $2$.
We write $b(v)=\lambda_f(v)$.

\medskip\noindent\textbf{The residue pairing.}
For a function $g$ on the places of degree one, we say that $g$ has \emph{residue $r$ at $\tau\in\R$}, and write $\Res_\tau g=r$, if
\begin{equation}\label{eq:residue}
\sum_{\deg v=1}g(v)\,\frac{\log q_v}{q_v}\,q_v^{-s}=\frac{r}{s-i\tau}+B(s)\qquad(\Re s>0),
\end{equation}
with $B$ continuous up to the point $s=i\tau$.
For a Dirichlet series $D(s)=\sum_{\mathfrak a}c(\mathfrak a)N\mathfrak a^{-s}$ with an Euler product and whose higher prime powers and terms at places of higher degree in the logarithmic derivative converge absolutely on the boundary, the left side of \eqref{eq:residue}, with $g(v)=c(v)$, differs from $-\tfrac{D'}{D}(1+s)$ by a function that is continuous up to the line $\Re s=0$.
So if $D$ is meromorphic at $1+i\tau$ then
\begin{equation}\label{eq:res-order}
\Res_\tau c=-\ord_{s=1+i\tau}D(s).
\end{equation}
In particular, by the pole at one and nonvanishing elsewhere on the line for the Rankin--Selberg function \cite{JS,Shahidi},
\begin{equation}\label{eq:res-bb}
\Res_0|b|^2=1,\qquad\Res_\tau|b|^2=0\quad(\tau\ne0),
\end{equation}
and $\langle|t|^2\rangle_{P,\ell}\to\ell$ by Theorem~\ref{thm:geometry}(a); in the source this comes from Chebotarev's theorem for the cover and Schur's orthogonality relation $\int|\tr\sigma|^2=1$ (\lean{Glue.squares}).
\source{\lean{Residue}, \at{GaussianModel/RankTwo/Automorphic/Ideals/BoundaryResidues.lean}{12--13, 125--127}; \lean{mean\_eigenvalue}, \at{GaussianModel/RankTwo/Automorphic/Ideals/MeanSquare.lean}{90}; \mkread}

\medskip\noindent\textbf{Rankin--Selberg with a partner that is not automorphic.}
For the Euler product pull the representation $\sigma$ of $S$ back to $G$ along the surjection. This supplies a trace at every finite place without changing the degree-one averages.
For a finite set $T$ of places, consider
\begin{equation}\label{eq:r2-D}
D_T(s)=\sum_{\mathfrak a}a_\sigma(\mathfrak a)\,\overline{\lambda^T_f(\mathfrak a)}\,N\mathfrak a^{-s},
\end{equation}

where $a_\sigma(\mathfrak a)$ are the coefficients of the $L$-function of $\sigma$, and $\lambda^T_f(\mathfrak a)$ those of the $L$-function of $f$ with its Euler factors at the places of $T$ removed.
(The source proves what follows for a twist $f\otimes\psi$ of $f$ by a suitable Hecke character; since $\sigma\otimes\psi$ is again a representation of the cover group, this changes nothing.)
If $\sigma$ came from a cusp form $g$, then $D_T$ would be the Rankin--Selberg $L$-function of $g\times\bar f$ divided by a Hecke $L$-function at $2s$, up to finitely many Euler factors.
The divisor is holomorphic and nonzero for $\Re s>\tfrac12$.

So $D_T$ would be meromorphic near the line $\Re s=1$, with a pole at $s=1+i\tau$ exactly when $\lambda_g(v)=\lambda_f(v)q_v^{i\tau}$ for almost all $v$, that is, when $g$ is the twist of $f$ by the character $v\mapsto q_v^{i\tau}$; and with no zero on that line.
Here $\sigma$ is not known to be automorphic.
The source proves the following substitute.

\begin{proposition}[\lean{exists\_rankinSelbergContinues}, \lean{dichotomy}]\label{prop:dichotomy}
For almost every $v$ there is a finite set $T_0(v)$ of places such that, for every finite set $T\supseteq T_0(v)$, each of the functions
\begin{equation}\label{eq:r2-continue}
\bigl(\tr\sigma(\Frob_v)-\lambda_f(v)\,q_v^{\,s-1}\bigr)D_T(s)\quad\text{and}\quad\bigl(\det\sigma(\Frob_v)-\omega(\varpi_v)\,q_v^{\,2(s-1)}\bigr)D_T(s)
\end{equation}
continues holomorphically to a half-plane $\Re s>1-\delta$.
Here $\delta>0$ may depend on $v$, on $T$ and on the function.
Consequently, for each real $\tau$, one of the following holds.
\begin{enumerate}[label=(\Alph*),leftmargin=2.2em]
\item $\tr\sigma(\Frob_v)=\lambda_f(v)q_v^{i\tau}$ and $\det\sigma(\Frob_v)=\omega(\varpi_v)q_v^{2i\tau}$ for almost all $v$: the traces match up to the twist $v\mapsto q_v^{i\tau}$.
\item There is an integer $m_\tau\ge0$ with $\Res_\tau(t\,\bar b)=-m_\tau$.
\end{enumerate}
\end{proposition}

\source{\lean{RankinSelbergContinues}, \at{GaussianModel/RankTwo/Automorphic/Defs.lean}{103--109}; \at{GaussianModel/RankTwo/Automorphic/Reflection/Main.lean}{134--192}; \at{GaussianModel/RankTwo/Automorphic/Primes/ConvolutionPole.lean}{70--92}; \mkread, with two auxiliary estimates as \mkstmt}

The dichotomy follows from \eqref{eq:r2-continue}.
Suppose that, for one of the places $v$ of the proposition, one of the two factors in front of $D_T$ is nonzero at $s=1+i\tau$.
Choose $T\supseteq T_0(v)$, large enough for the Euler product of $D_T$ to be controlled by \eqref{eq:fourth}.
Then $D_T$ is holomorphic at $1+i\tau$, with a zero of some order $m_\tau\ge0$, and \eqref{eq:res-order} gives (B): the coefficient of $D_T$ at a place $v'\notin T$ of degree one is $t(v')\overline{b(v')}$, and the finitely many places left out change the left side of \eqref{eq:residue} by an entire function.
Otherwise both factors vanish at $1+i\tau$ for almost all $v$, which is (A).

In words: if $D_T$ has a pole at $1+i\tau$, then both factors in \eqref{eq:r2-continue} vanish there. So the trace and the determinant of $\sigma(\Frob_v)$ are those of $f$ at $v$, twisted by $q_v^{i\tau}$.
For two automorphic forms this is how the pole of a Rankin--Selberg integral identifies the form.

In its place the source uses only \emph{approximate functional equations}: short smooth sums of the coefficients of $\sigma$, twisted by Hecke characters $\psi$ of prime conductor $\mathfrak q$, are nearly equal to the reflected sums, on average over $\psi$.
Such equations are stated for $\sigma$ in the source; we take the reason to be that, after $\sigma$ is pulled back to $G$, the twists $\sigma\otimes\psi$ are again representations of $G$, by Definition~\ref{def:covergroup}(b), and so have $L$-functions with functional equations (\mkinf).
They hold for $f$ by Hecke's theory.
Averaging over $\psi$ isolates the diagonal terms; reflecting once with $\sigma$ and once with $f$ moves a block of the sum \eqref{eq:r2-D} by $\log q_v$, with the factors in \eqref{eq:r2-continue}.
The source calls this argument \emph{reflection}.

\medskip\noindent\textbf{Integrality and Bessel's inequality.}
Suppose that alternative (A) holds for no $\tau$.
Then $\Res_\tau(t\bar b)=-m_\tau$ with integers $m_\tau\ge0$, for every $\tau$.

By \eqref{eq:res-bb}, the twists $b_\tau(v)=b(v)q_v^{i\tau}$ are orthonormal for the pairing $\langle g,g'\rangle$ given by the limit of $s\sum_{\deg v=1}g\,\bar g'\,\frac{\log q_v}{q_v}q_v^{-s}$ as $s\downarrow0$ along the reals. By Theorem~\ref{thm:geometry}(a) and partial summation, $t$ has norm $1$.
To use Bessel's inequality it suffices to work with each finite family separately. For real $s>0$ take its Gram matrix with the positive weights of \eqref{eq:residue} multiplied by $s$. Passing to $s\downarrow0$ preserves positive semidefiniteness.
The coefficient of $t$ along $b_\tau$ is $\langle t,b_\tau\rangle=\Res_0(t\,\overline{b_\tau})=\Res_\tau(t\bar b)=-m_\tau$.
Bessel's inequality gives
\begin{equation}\label{eq:bessel}
\sum_\tau m_\tau^2\le1 .
\end{equation}
So all $m_\tau$ vanish except possibly one, which equals $1$.
\source{\lean{bessel}, \at{GaussianModel/RankTwo/Automorphic/Primes/CorrelationResidues.lean}{75--97}; \mkread}

If all $m_\tau$ were zero, the Wiener--Ikehara Tauberian theorem \cite[Section~8.3]{MV}, which passes from the behaviour of \eqref{eq:residue} at the edge $\Re s=0$ to the sums themselves, with the majorant $|t\bar b|\le 2|b|\le |b|^2+1$, would show that the windowed sums $\langle t\bar b\rangle_{P,\ell}$ tend to $0$.
To apply the theorem to nonnegative coefficients, take $|b|^2+1+\Re(c\,t\bar b)$ with $c=1,-1,i,-i$. Subtracting the results in pairs recovers the real and imaginary parts.
This contradicts Theorem~\ref{thm:geometry}(a).
So $m_{\tau_0}=1$ for one $\tau_0$. The Tauberian theorem with the majorant $|b|^2+1$, applied to $t\,\bar b\,q^{-i\tau_0}$, gives $\langle t\,\bar b\,q^{-i\tau_0}\rangle_{P,\ell}\to-\ell$ for every $\ell>0$. Together with $\langle|b|^2\rangle_{P,\ell}\to\ell$ and $\langle|t|^2\rangle_{P,\ell}\to\ell$ this gives
\begin{equation}\label{eq:opposite}
\bigl\langle|\,b+t\,q^{-i\tau_0}|^2\bigr\rangle_{P,\ell}\longrightarrow\ell+\ell-2\ell=0\qquad(\ell>0).
\end{equation}
That is, $f$ is the \emph{negative} of the cover representation $\sigma\otimes\chi$ in mean square, where $\chi$ is the character of $G$ with $\chi(\Frob_v)=q_v^{-i\tau_0}$. Theorem~\ref{thm:geometry}(b) excludes this.

Hence alternative (A) holds for some $\tau$.
Replacing $\sigma$ by its twist, we have $\tr\sigma(\Frob_v)=\lambda_f(v)$ at almost all places of degree one.

In dimension one a separate comparison identifies the twisted character on $S$ with a Hecke character at almost every place of degree one. This direction of the comparison is essential. In the proof of the correlation lemma it is the character assertion for $S$ (\lean{T.unit}, \mkstmt), whereas (b) lifts characters to $G$.
Proposition~\ref{prop:dichotomy} holds, with the same proof, for every continuous unitary representation of $S$ of dimension $2$, pulled back to $G$. We use it for $1\oplus1$ and for the sums $\sigma\oplus\chi_\tau$ below; these and their twists by the unitary characters with Frobenius values $q_v^{iu}$, $u$ real, come from $S$. If alternative (A) holds for one of them, then a twist of it has the traces $\lambda_f(v)$ and the determinants $\omega(\varpi_v)$ at almost all places, and we pass to Step~3 with this twist in place of $\sigma$. So suppose that (B) holds for all of them and for every $\tau$.
Applied to $1\oplus1$, the proposition shows that $2\Res_\tau\bar b$ is an integer $\le0$ for every $\tau$. By Bessel's inequality these integers vanish except at four points at most; fix $u$ with $\Res_u\bar b=0$.
Given $\tau$, apply the proposition to $\sigma\oplus\chi_\tau$ with $\chi_\tau(v)=q_v^{i(\tau-u)}$. Since $\Res_\tau(\chi_\tau\bar b)=\Res_u\bar b=0$, the number $\Res_\tau(t\,\bar b)$ is an integer $-m_\tau\le0$.
The argument above, now with $|t|\le1$, ends with $b+\psi$ of mean square $0$ for a Hecke character $\psi$.
This is impossible: $L(s,f\otimes\psi^{-1})$ is entire and does not vanish at $s=1$ \cite{JS,Shahidi}, so $\Res_0(b\,\bar\psi)=0$, and the mean square of $b+\psi$ is $1+1+0=2$.
\source{\lean{Primes.opposite}, \lean{residues}, \lean{residues\_one}, \at{GaussianModel/RankTwo/Automorphic/Primes/Correlation.lean}{17--97}; \lean{not\_meanSquare\_hecke}, \at{GaussianModel/RankTwo/Automorphic/HeckeCharacters/Nonvanishing/Main.lean}{58--88}; \mkread}

\begin{keyidea}
Correlation is an inequality; a trace identity is an equality.
What bridges them is that the residues are integers of one sign: they are orders of zeros.
A function of norm $1$ cannot have two nonzero integer coefficients in an orthonormal system, and the single coefficient $-1$ that Bessel's inequality allows is excluded by the geometry.
\end{keyidea}

\subsection{Step 3: all places, the Riemann hypothesis, and Ramanujan}\label{ss:r2-deletion}

\emph{From degree one to all places.}
The residues use only places of degree one. To see explicitly how the source recovers both parameters, keep the pullback to $G$ and use stability under Hecke twists.
Apply Proposition~\ref{prop:dichotomy} at $\tau=0$ once more, now knowing that $t=b$ at almost all places of degree one.
Alternative (B) would give $\Res_0|b|^2=-m\le0$, against \eqref{eq:res-bb}.
So (A) holds: $\tr\sigma(\Frob_v)=\lambda_f(v)$ and $\det\sigma(\Frob_v)=\omega(\varpi_v)$ for all but finitely many $v$, of every degree.
This is \eqref{eq:r2-match}, with $\rho_f=\sigma$.
\source{\lean{Tempered.agrees}, \at{GaussianModel/RankTwo/Automorphic/Primes/Correlation.lean}{74--86}; \mkread}

\emph{The Riemann hypothesis.}
Let $T$ be a finite set of places that contains the places dividing $\mathfrak n$ and the places where the parameters of $f$ and of $\rho_f$ may differ.
For $\Re s>1$,
\begin{equation}\label{eq:r2-compare}
L^{\mathfrak n}(s,f)\prod_{\substack{v\in T\\ v\nmid\mathfrak n}}(1-\alpha_vq_v^{-s})(1-\beta_vq_v^{-s})=L(s,\rho_f)\prod_{v\in T}\det\bigl(1-\rho_f(\Frob_v)q_v^{-s}\bigr),
\end{equation}
where $L(s,\rho_f)$ is the function of Definition~\ref{def:covergroup}(c); both sides are the product over $v\notin T$.
The left side continues to an entire function by Godement and Jacquet \cite{GJ}, and the right side is meromorphic for $\Re s>0$.
So \eqref{eq:r2-compare} holds for $\Re s>0$, and the right side has no pole there.
The last product has no zero there, because $\rho_f$ is unitary.
A zero of $L^{\mathfrak n}(s,f)$ with $\Re s>0$ is a zero of the left side, hence of $L(s,\rho_f)$, hence has $\Re s=\tfrac12$.

\emph{Ramanujan, by deleting one Euler factor.}
The same reasoning applies to $L^{\mathfrak n}(s,f)$ with the Euler factor at one more place $v_0\nmid\mathfrak n$ removed:
\begin{equation}\label{eq:r2-delete}
\text{every zero of }\ L^{\mathfrak n}(s,f)\,(1-\alpha_{v_0}q_{v_0}^{-s})(1-\beta_{v_0}q_{v_0}^{-s})\ \text{ with }\Re s>0\ \text{ has }\ \Re s=\tfrac12 .
\end{equation}
Suppose $|\alpha_{v_0}|>1$.
The factor $1-\alpha_{v_0}q_{v_0}^{-s}$ vanishes at $s=\log\alpha_{v_0}/\log q_{v_0}$, whose real part $\log|\alpha_{v_0}|/\log q_{v_0}$ is positive.
By \eqref{eq:r2-delete} it equals $\tfrac12$, that is, $|\alpha_{v_0}|=q_{v_0}^{1/2}$.
This contradicts the bound $|\alpha_v|\le q_v^{\theta}$ with one $\theta<\tfrac12$ for all $v\nmid\mathfrak n$, which the source proves for its own use (\lean{HasSaving}); compare \eqref{eq:JS}.
So $|\alpha_{v_0}|\le1$, likewise $|\beta_{v_0}|\le1$, and $|\alpha_{v_0}\beta_{v_0}|=1$ gives equality.
Figure~\ref{fig:r2-delete} shows the argument.
\source{\lean{Agrees.zeros}, \lean{riemann}, \lean{ramanujan}, \at{GaussianModel/RankTwo/Automorphic/Primes/RiemannRamanujan.lean}{83--122}; \mkread}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7.2cm,y=.62cm,font=\small]
 \fill[sea!9] (0,-3.1) rectangle (.36,3.1);
 \draw[navy!50] (-.16,0)--(1.14,0);
 \draw[navy!50] (0,-3.1)--(0,3.1);
 \draw[navy!50,dashed] (1,-3.1)--(1,3.1);
 \draw[navy,line width=.8pt] (.5,-3.1)--(.5,3.1);
 \draw[sea,line width=.6pt,dashed] (.36,-3.1)--(.36,3.1);
 \foreach \y in {-2.75,-1.9,-1.25,1.25,1.9,2.75}{\fill[navy] (.5,\y) circle[radius=1.7pt];}
 \draw[sea,line width=.5pt] (.22,-3.1)--(.22,3.1);
 \foreach \y in {-2.4,-.8,.8,2.4}{\draw[sea,line width=.9pt,fill=white] (.22,\y) circle[radius=2pt];}
 \draw[sea,{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]}] (.175,.86)--(.175,2.34);
 \node[sea,anchor=east,font=\footnotesize] at (.17,1.6) {$\dfrac{2\pi}{\log q_{v_0}}$};
 \node[below] at (0,-3.1) {$0$};
 \node[below,sea] at (.2,-3.1) {$\dfrac{\log|\alpha_{v_0}|}{\log q_{v_0}}$};
 \node[below,sea] at (.36,-3.1) {$\theta$};
 \node[below] at (.5,-3.1) {$\tfrac12$};
 \node[below] at (1,-3.1) {$1$};
\end{tikzpicture}
\caption{Deleting the Euler factor at $v_0$. The black points are zeros of $L^{\mathfrak n}(s,f)$. If $|\alpha_{v_0}|>1$, multiplication by $1-\alpha_{v_0}q_{v_0}^{-s}$ adds the zeros marked by circles, equally spaced on a line to the right of $0$. The known bound $|\alpha_{v_0}|\le q_{v_0}^{\theta}$ with $\theta<\tfrac12$ keeps this line in the shaded region, where \eqref{eq:r2-delete} allows no zero.}\label{fig:r2-delete}
\end{figure}

\emph{Symmetric powers and tensor products.}
Several forms can be put on one cover group.
Then $\bigotimes_i\operatorname{Sym}^{m_i}\rho_{f_i}$ is a unitary representation of it, and Definition~\ref{def:covergroup}(c) gives part~(iii) of Theorem~\ref{thm:ranktwo}; the finitely many Euler factors where the parameters might differ are harmless now that all parameters have absolute value $1$.
\source{\lean{exists\_common}, \at{GaussianModel/RankTwo/Automorphic/TensorProducts/CommonCover.lean}{27}; \lean{Weil.tensors}, \at{GaussianModel/RankTwo/Automorphic/TensorProducts/Main.lean}{48--56}; \mkread{} at the level of the assembly}

\begin{example}[level one]\label{ex:levelone}
Let $f$ be a Maass cusp form on $\SL_2(\Z)$ and $p$ a prime, with $a_p=\alpha+\alpha^{-1}$.
By \eqref{eq:r2-delete}, the entire function $L(s,f)(1-\alpha p^{-s})(1-\alpha^{-1}p^{-s})$ has its zeros in $\Re s>0$ on the line.
If $|\alpha|>1$ it has a zero with real part $\log|\alpha|/\log p$, so $|\alpha|=\sqrt p$.
But $|\alpha|<\sqrt p$ by \eqref{eq:JS}; the best bound in the literature is $|\alpha|\le p^{7/64}$, of Kim and Sarnak \cite{KS}.
Hence $|a_p|\le2$.
\end{example}

\subsection{Remarks}\label{ss:r2-remarks}

\begin{simpler}
(1) For almost all $v$, Ramanujan needs no deletion: after Step~3 the parameters of $f$ at $v$ are the eigenvalues of the unitary matrix $\rho_f(\Frob_v)$.
The deletion argument is needed only at the finitely many places of $T$, and the source's proof, which runs it at every place, can be read this way.

(2) The deletion argument does not use the full Riemann hypothesis for $L(s,\rho_f)$.
It uses only that the function in \eqref{eq:r2-delete} has no zero with $0<\Re s\le\theta$, where $|\alpha_v|\le q_v^{\theta}$ is the bound towards Ramanujan that is already known ($\theta<\tfrac12$ in the source; $\theta=\tfrac7{64}$ over $\Q$, by Kim and Sarnak \cite{KS}).
By the functional equation this is a zero-free strip $1-\theta\le\Re s<1$ for $L(s,\rho_f)$.

(3) Part (iii) of the theorem gives another proof of (i), by Langlands's observation in its original form (Section~\ref{ss:tensor}).
The logarithm of the $L$-function of $\mathrm{Sym}^mf\otimes\mathrm{Sym}^m\bar f$ has nonnegative coefficients, and by (iii) the function is holomorphic and nonzero for $\Re s>1$; by Landau's lemma (Lemma~\ref{lem:landau}) its Euler product converges there.
At a fixed place the coefficients of the logarithm are $|p_j|^2/j$, where $p_j$ is the sum of the $j$-th powers of the parameters of $\mathrm{Sym}^mf$. The upper limit of $|p_j|^{1/j}$ is the largest absolute value $R$ of these parameters. So $R^2\le q_v$, and in particular $|\alpha_v|^{2m}\le q_v$ for every $m$.
In the source (iii) is itself deduced from \eqref{eq:r2-match}, so this is a second reading and not a shortcut.

(4) If $\sigma$ were known to be automorphic, Proposition~\ref{prop:dichotomy} would be the theorem of Jacquet and Shalika on poles of $L(s,\pi\times\tilde\pi')$ \cite{JS2}, and in that case alternative (B) holds with $m_\tau=0$.
For the proposition as it stands we know no shorter proof.
\end{simpler}

\emph{Comparison with the classical route.}
Deligne and Serre \cite{DS} attach a Galois representation to a holomorphic form of weight one by congruences with forms of higher weight.
Nothing of the kind is available for Maass forms.
The method here uses no congruences and no $\ell$-adic cohomology; the representation is complex and unitary from the start, its group is of Weil type, and form and representation are identified by an analytic argument.
What is taken from the model is Theorem~\ref{thm:covers-rh}, Theorem~\ref{thm:geometry}, and the Riemann hypothesis for $\zeta$ and for Hecke $L$-functions (Theorem~\ref{thm:rh}).
The Riemann hypothesis for $\zeta$ is also called inside the geometric half.

\begin{notread}
The proof of Theorem~\ref{thm:geometry}: the auxiliary surface, the classes, the increment of energy below its top-level skeleton, and the reason why dimension at most two suffices.
The proof of Theorem~\ref{thm:covers-rh}: the energy form, its spectral decomposition, and Chebotarev's theorem for cover groups; statements only.
The fourth moment \eqref{eq:fourth}, the adjoint square, and how the Riemann hypothesis for Hecke $L$-functions is used inside them.
The approximate functional equations for $\sigma$, and the reduction of $f$ to a normalised form.
The two estimates behind \eqref{eq:r2-continue} that are marked as statements.
The classical theory that the source proves again for its own use (the standard $L$-function and its twists, Rankin--Selberg for $f\times\bar f$, a large sieve, a theorem of Shimura on the adjoint square), of which we read the statements.
\end{notread}

\setcounter{section}{8}
\section{Rank at least three}\label{sec:ramanujan}

We explain the Ramanujan bound at unramified finite places. For $n\ge3$ there are two steps. If the residue field has composite order, the Satake parameters at the place enter a Hermitian matrix of intersection numbers. The sign of that matrix excludes parameters off the unit circle. For a residue field of prime order we use a quadratic extension in which the place is inert.

Let $v$ be a finite place of $F$, with residue field of order $q=p^f$. Write $e_j$ for the $j$-th elementary symmetric polynomial, with $e_0=1$. Normalize the Hecke operator of the double coset of $\operatorname{diag}(\varpi I_j,I_{n-j})$ by dividing the sum over the cosets $xK_v$, acting by right translation, with $K_v=\GL_n(\mathcal O_v)$, by $q^{j(n-j)/2}$. Here $\varpi$ is a uniformizer.

\begin{theorem}[\lean{RamanujanBound.Main.ramanujan}]\label{thm:unramram}
Let $\phi$ be a nonzero bounded continuous function on $\GL_n(F)\backslash\GL_n(\A_F)$ with zero constant term along every proper maximal parabolic, that is, the block upper triangular subgroup for each division $n=i+(n-i)$ with $0<i<n$. Suppose it is right invariant under $\GL_n(\mathcal O_v)$ and the normalized Hecke operators at $v$ act on it by $e_j(\alpha_1,\ldots,\alpha_n)$, $1\le j\le n$. Then $|\alpha_i|=1$ for every $i$.
\end{theorem}
The hypothesis is local at one place apart from boundedness, continuity and cuspidality. In particular this statement makes no assumption about a central character.
\source{\at{GaussianModel/Ramanujan/Statement.lean}{21--30, 56--73}, \mkstmt. \at{GaussianModel/Ramanujan/Main.lean}{9--11}, \mkread.}

In particular a spherical vector at $v$ in a unitary cuspidal representation $\pi$, realized by a nonzero bounded continuous cusp form, gives $|\alpha_\pi(v,j)|=1$. The passage to the full statement \lean{ramanujan\_selberg} is in Section~\ref{sec:everyplace}.

Jacquet--Shalika give $q_v^{-1/2}<|\alpha_j|<q_v^{1/2}$ by \eqref{eq:JS} for the Satake parameters, and Luo--Rudnick--Sarnak give the uniform bound $1/2-1/(n^2+1)$~\cite{JS,JS2,LRS}. For $\GL_2$ over $\Q$ compare $7/64$ of Kim--Sarnak~\cite{KS}. Purity gives the conjecture in the classical case of holomorphic eigenforms of weight at least two~\cite{Deligne355,DeligneWeilI}. Over function fields see Drinfeld and Lafforgue~\cite{Drinfeld,Lafforgue}. For the general problem see Sarnak~\cite{Sarnak}.

\paragraph{Inputs and order of proof.}
We distinguish \lean{beyondDegreeOne} from \lean{Main.ramanujan}. For $n\ge3$ and $f>1$ the local proof below uses the model of Section~\ref{sec:model} through a vanishing theorem. Its imports also include the Weil inequality of Section~\ref{sec:weil}. It requires no rank-two input. For \emph{all} places the proof proceeds by induction on the rank. Constant terms have blocks of sizes $a,b$ with $a+b=n$. Either block can have size two. Consequently even in rank three the proof at general places uses Section~\ref{sec:ranktwo} and through it RH for zeta and Hecke functions. Neither the numerical shtukas of Section~\ref{sec:shtukas} nor the general transfers of Section~\ref{sec:transfers} enter this argument. The conclusion is used in Sections~\ref{sec:grh}, \ref{sec:group} and~\ref{sec:everyplace}.
\source{\at{GaussianModel/Ramanujan/Automorphic/EveryRank.lean}{11--13}, \at{GaussianModel/Ramanujan/BaseChange/Main.lean}{15--23} and \at{GaussianModel/Ramanujan/BaseChange/ConstantTerm/Main.lean}{98--104}, \mkread\ for the rank dependence. \at{GaussianModel/Ramanujan/Averaging/Main.lean}{18}, \mkstmt.}

\begin{keyidea}
Unitarity permits a parameter $z$ off the unit circle provided that $1/\bar z$ occurs with it. One needs a test that gives a \emph{negative} answer on such a pair. The Hermite form of the roots does precisely this.

The proof realizes its entries as intersections of middle-dimensional cycles, of dimension $m$ on a variety of dimension $2m$. It needs the Hodge--Riemann sign on primitive classes, in the setting of the model with its covering and coefficient system. Primitivity in the middle degree means that intersecting with the chosen ample class gives zero. The sign is $(-1)^m$ for the intersection pairing on these classes.

For curves on a surface the corresponding classical assertion is the Hodge index theorem~\cite[V, \S1]{Hartshorne}. In higher dimensions the general sign statement for algebraic cycles in positive characteristic belongs to the standard conjectures of Hodge type~\cite{Grothendieck}. The argument here must establish the sign for the specific cycles and coefficients it constructs. The whole problem is to find cycles for which the intersection matrix can be computed and the primitivity condition established.

The construction works for $f>1$. A comparison of Whittaker coefficients then removes this restriction.
\end{keyidea}

\subsection{The matrix that detects a pair off the circle}

\paragraph{Step 1. Keep track of the levels that occur.}\stepanchor{st:ram-1}%
A coset modulo $\GL_n(\mathcal O_v)$ is a lattice in $F_v^n$, a free $\mathcal O_v$-submodule of rank $n$. Length means composition length over $\mathcal O_v$, so a finite module of length $j$ has $q^j$ elements. For $L_0=\mathcal O_v^n$ the level of a lattice $A$ is
\begin{equation}
 \operatorname{length}(A/(A\cap L_0))-\operatorname{length}(L_0/(A\cap L_0)).
\end{equation}
This is minus the valuation of the determinant of a basis. Enlarging a lattice by a quotient of length $j$ raises its level by $j$.
\source{\at{GaussianModel/Ramanujan/Automorphic/Lattice/Level.lean}{13--17, 67, 107, 115}, \mkstmt.}

\begin{proposition}[The local assertion]\label{prop:generictempered}
Suppose $n\ge3$ and $f>1$. There is a finitely generated subgroup $\Gamma\subset\SL_n(F_v)$ with algebraic entries with the following property. Let $\Omega$ be a probability space with measure preserving adelic action of $\Gamma$. Assign to each lattice $A$ a bounded measurable function $g(A)$ on $\Omega$, at least one nonzero in $L^2$. Suppose
\begin{equation}
 g(\gamma A)(\gamma\omega)=g(A)(\omega),\qquad
 \sum_{B\in U_j(A)}g(B)=q^{j(n-j)/2}e_j(\beta)g(A),
\end{equation}
where $U_j(A)$ consists of $A\subset B\subset\varpi^{-1}A$ with $\dim_{\F_v}B/A=j$. If $\beta_i\ne q\beta_j$ for all $i,j$ and $|\prod_i\beta_i|=1$, then $|\beta_i|=1$ for all $i$.
\end{proposition}
Here adelic means that the standard Borel space has separating real and $\ell$-adic coordinates compatible with the action through a common countable group cocycle, with the integrality condition in the source. In the application $\Omega$ is a fundamental domain for $\SL_n(F)\backslash\SL_n(\A_F)$ with invariant probability measure. The functions retain the adelic variables while $A$ varies. The group chosen in the geometric construction has finitely many orbits at each level and $\varpi^4 A\subseteq\gamma A$ implies $\gamma=1$.
The model supplies this space with its measure and group action. We use those features below.
\source{\lean{GenericTempered}, \at{GaussianModel/Ramanujan/Automorphic/Defs.lean}{12--22}, \at{GaussianModel/Ramanujan/Automorphic/Lattice/Eigenform.lean}{14--24}, \at{GaussianModel/Ramanujan/Labels/Defs.lean}{8--33} and \at{GaussianModel/Ramanujan/Lattice/Defs.lean}{135--137}, \mkstmt.}

To apply this assertion, observe that the last Hecke operator is a central translation. It preserves $\sup|\phi|$, so $|\prod_i\alpha_i|=1$. In particular all the $\alpha_i$ are nonzero. The lattice action uses $\beta_i=\alpha_i^{-1}$. The consequence of genericity used here is $\beta_i\ne q\beta_j$ for all $i,j$. It comes from the Whittaker model of the cuspidal representation.
\source{\at{GaussianModel/Ramanujan/Automorphic/Tempered.lean}{10--32}, \mkread\ for the reduction. \at{GaussianModel/Ramanujan/Automorphic/HeckeLatticeSums.lean}{121--129} and \at{GaussianModel/Ramanujan/Automorphic/Generic/Main.lean}{52--72}, \mkstmt.}

Let $N(i)$ be the sum of squared norms of the lattice values over representatives of level $i$ modulo the auxiliary discrete group $\Gamma$ used in the construction. The up operator sums over $A\subset B\subset\varpi^{-1}A$ with $[B:A]=q^d$, and the down operator over $\varpi A\subset B\subset A$ with $[A:B]=q^d$, where $\varpi$ generates the maximal ideal.
Each superlattice corresponds to a $d$-dimensional subspace of $\varpi^{-1}A/A$. Counting pairs of incident lattices in the two orders gives the adjointness formula
\begin{equation}
 e_d(\beta)N(i)=\overline{e_d(\beta^{-1})}N(i+d).
\end{equation} First take $d=n$ to obtain period $n$. Summing the adjointness equations over a period and cancelling the positive total gives
\begin{equation}\label{eq:ramadjoint}
 \overline{e_d(\beta)}=e_d(\beta^{-1}).
\end{equation}
Substitution back gives $N(i+d)=N(i)$ whenever $e_d(\beta)\ne0$. Put $S=\{x\ge0:N(x+1)>0\}$, with $x$ integral, and $T=S\cap\{0,\ldots,n-1\}$. Then $T$ is nonempty, and membership in $S$ is unchanged by adding any such $d$ or subtracting it when the result is nonnegative.
\source{\at{GaussianModel/Ramanujan/GramIntersectionMatrix/Tempered.lean}{34--97}, \mkread\ for the periodicity argument.}

\paragraph{Step 2. A Hermite criterion on the supported levels.}\stepanchor{st:ram-2}%
We adapt the Hermite lemma of Section~\ref{sec:classical} to the levels where the eigenfunction is nonzero. Omit $\beta_k$ in forming $e_x$ and call the result $e_x^{(k)}(\beta)$. The matrix in question is
\begin{equation}\label{eq:hermitefinite}
 H_{yx}=\sum_{k=1}^n e_x^{(k)}(\beta)e_y^{(k)}(\beta^{-1}),
 \qquad x,y\in T .
\end{equation}
Put $z^*=1/\bar z$ and $P_x(z)=\sum_{a=0}^x e_{x-a}(\beta)(-z)^a$. Dividing $\prod_i(1+\beta_i t)$ by $1+\beta_k t$ shows that $P_x(\beta_k)=e_x^{(k)}(\beta)$. By~\eqref{eq:ramadjoint}, $\overline{P_y(\beta_k^*)}=e_y^{(k)}(\beta^{-1})$. Thus for $P=\sum_{x\in T}c_xP_x$,
\begin{equation}\label{eq:hermitetest}
 c^*Hc=\sum_k P(\beta_k)\overline{P(\beta_k^*)}.
\end{equation}

We claim that $H\ge0$ forces $|\beta_k|=1$ for every $k$. To separate two roots by interpolation we first need enough test polynomials, even when some levels are missing.

\begin{lemma}
On the finite set of all $\beta_k$ and $\beta_k^*$ the span of the $P_x$, $x\in T$, contains $(-z)^a$ for every $a\in S$.
\end{lemma}
\begin{proof}
Induct on $a$. In $P_a$ the leading term is $(-z)^a$. A lower term in degree $b$ has coefficient $e_{a-b}(\beta)$. If it occurs, the equality $N(b+1)=N(a+1)$ gives $b\in S$, so the induction hypothesis supplies that term. For $a<n$ we have $a\in T$. For $a\ge n$ the polynomial $P_a$ vanishes on the set, since omitting one variable leaves only $n-1$ and \eqref{eq:ramadjoint} makes the multiset of roots stable under $*$. In either case subtracting the lower terms gives the assertion.
\end{proof}

Fix $x_0\in T$. Since $N$ has period $n$, the lemma lets us test with $(-z)^{x_0}B(z^n)$ for any polynomial $B$.

If $|\beta_j|\ne1$, the two numbers $\beta_j^n$ and $(\beta_j^*)^n$ are distinct. Interpolate $B$ to have values $1,-1$ there and zero at all remaining distinct nodes. The monomials cancel in~\eqref{eq:hermitetest} since $z\overline{z^*}=1$. Each selected term contributes $-1$, even when several roots have the same $n$-th power. This contradicts positivity.
\source{\lean{form\_eq}, \lean{tempered\_of\_nonneg}, \at{GaussianModel/Ramanujan/GramIntersectionMatrix/HermiteSchurForm.lean}{37--137}, \mkread. For the passage from eigenvalues to positivity see \lean{tempered\_of\_eigenvalues}, lines 139--152, \mkstmt.}

\begin{example}
With $n=4$ and $\beta=(r,-r,r^{-1},-r^{-1})$, $r>1$, the odd elementary symmetric functions vanish. For $T=\{1,3\}$ we get
\begin{equation}
 H=\begin{pmatrix}4&-2(r^2+r^{-2})\\-2(r^2+r^{-2})&4\end{pmatrix},
 \qquad\det H=16-4(r^2+r^{-2})^2<0.
\end{equation}
The polynomial $-zB(z^4)$ with $B(r^4)=1$ and $B(r^{-4})=-1$ gives $-4$. The obstruction to positivity is already visible on the two supported levels.

\end{example}

\subsection{Where positivity comes from}

\paragraph{Step 3. Turn Hecke eigenvectors into cycles.}\stepanchor{st:ram-3}%
Assume $n\ge3$, $f>1$, and put $m=n-1$. The geometric input is a projective variety of dimension $2m$ over an algebraic closure of the residue field, smooth along the locus of interest. The formal local model has two sets of $m$ deformation directions, giving the dimension $2m$. We take as input the existence of a projective model of this dimension. Its grading carries an integral weight, and every class of positive weight gives a polarization. Fix one and write $h$ for its first Chern class. The cycles below have dimension $m$, so their pairwise intersections have degree.

To picture the construction before the quotient, take pairs of lattices $M\subset M'$ of levels zero and one over the ring of integers of the completed maximal unramified extension of $F_v$, with $\sigma M\subset M'$ for the Frobenius $\sigma$ inducing the $q$-power map on the residue field. A component $Y_A$ imposes the additional bounds
\begin{equation}
 \varpi A\subset M\subset M'\subset A
\end{equation}
after extending the lattice $A$ to that ring. Thus only finitely many relative positions enter an intersection. Taking orbits under $\Gamma$ makes the sums at a fixed level finite. Equivariance of $g$ supplies the coefficients on the quotient. The restrictions on $n$ and $f$ are hypotheses of this construction. We do not know whether the same construction extends to $f=1$.
\source{\at{GaussianModel/Ramanujan/Lattice/Defs.lean}{66--72, 92}, \at{GaussianModel/Ramanujan/Tube/Carrier.lean}{18--39} and \at{GaussianModel/Ramanujan/GramIntersectionMatrix/Main.lean}{28}, \mkstmt.}

For $x\in T$ let $\xi_x$ be the sum of the $[Y_B]$ with these coefficients over level $x+1$. Two calculations enter. First, each $\xi_x$ is primitive, meaning that intersection with the chosen ample class kills it. To see why, sum the boundary terms over cyclic lattice extensions of each length $k$, that is, $B\supset A$ with $B/A\simeq\mathcal O_v/\varpi^k\mathcal O_v$. The relations between adjacent levels give a recurrence for these sums. The terms at the two ends vanish, so iteration gives homogeneous relations on the level sums with coefficients given by the cyclic Hecke eigenvalues. Genericity forces the sums of the boundary contributions to vanish, giving $h\cdot\xi_x=0$. The cycle $\xi_x$ itself can still have nonzero intersections in middle dimension.

Second, intersecting with $Y_A$ at level $y+1$ gives
\begin{equation}\label{eq:intersectram}
 \deg_{Y_A}(\xi_x)=(-p)^{-m}d_yd_xH_{yx}g(A),
 \qquad d_x=(-p)^x q^{(x+1)(n-x-1)/2}.
\end{equation}
The reason elementary symmetric functions enter is that the intersection sum can be counted through intermediate lattices. Summing first over these turns it into successive down and up Hecke operators. The polynomial so obtained is
\begin{equation}
 \sum_{l=0}^{\min(x,y)}(n-x-y+2l)e_{x-l}(\beta)e_{y-l}(\beta^{-1}).
\end{equation}
To check the identity, put $E(u)=\prod_k(1+\beta_k u)$ and $\check E(t)=\prod_k(1+\beta_k^{-1}t)$. The generating function of the omitted-variable sums is $E(u)\check E(t)$ times the sum over $k$ of the reciprocals of $(1+\beta_k u)(1+\beta_k^{-1}t)$. Now
\begin{equation}
 \frac{1-ut}{(1+\beta_k u)(1+\beta_k^{-1}t)}
 =\frac1{1+\beta_k u}+\frac1{1+\beta_k^{-1}t}-1.
\end{equation}
After multiplication by $E(u)\check E(t)$ and summation, the coefficient of $u^xt^y$ on the right is $(n-x-y)e_x(\beta)e_y(\beta^{-1})$. Indeed a monomial of degree $x$ survives $n-x$ omissions in the first sum, and $(n-x)+(n-y)-n=n-x-y$. Dividing by $1-ut$ gives the displayed sum over $l$.
\source{\at{GaussianModel/Ramanujan/Tube/Main.lean}{69--89}, \mkstmt. \at{GaussianModel/Ramanujan/Primitive/Main.lean}{204--213}, \at{GaussianModel/Ramanujan/Primitive/Recurrence.lean}{35--106} and \at{GaussianModel/Ramanujan/GramIntersectionMatrix/Hecke.lean}{66--112}, \mkread\ for the recurrence and the summation. \at{GaussianModel/Ramanujan/GramIntersectionMatrix/Main.lean}{100--104}, \mkread.}

\paragraph{Step 4. The Hodge sign.}\stepanchor{st:ram-4}%
Write $D=\operatorname{diag}(d_x)$. If $DHDc=\nu c$ then~\eqref{eq:intersectram} says that the intersections of $\sum_xc_x\xi_x$ with the components reproduce its coefficients multiplied by $\mu=(-p)^{-m}\nu$. On the covering before taking the quotient by $\Gamma$, the coefficients are functions of $\omega\in\Omega$ and their mean is integration over $\Omega$. 

The sign theorem asserts $(-1)^m\mu\ge0$ for a primitive combination of these smooth cycles provided some coefficient pairs nontrivially under the mean on the coefficient algebra. A nonzero $c_x$ on a supported level supplies that pairing by integration of a squared absolute value. Thus $\nu\ge0$. Since $DHD$ is Hermitian and $D$ is real invertible, $H\ge0$.

Why does the sign theorem hold? We describe the numerical argument, taking its geometric inputs from the source. Write $\mathcal B$ for the set of real numbers $b$ realized by the following auxiliary construction. On a projective variety with a covering, choose a primitive test class $\xi$ and finitely many divisors carrying classes $\theta_j$ pushed forward from them. The sum of their divisor degrees is the class used to test primitivity. After applying the same intersection operation $\Theta$ to the classes one requires
\begin{equation}
 \Theta\biggl(\sum_j\theta_j\biggr)=b\,\Theta(\xi).
\end{equation}
The source imposes additional incidence and smoothness conditions and detects $\xi$ by restriction to a subvariety with a coefficient pairing of nonzero mean. These conditions are part of the definition of $\mathcal B$.

For a fixed $c_0>0$ supplied by the geometry, if $(-1)^m\mu<0$ the construction gives
\begin{equation}
 \frac{(-1)^m\mu}{(-1)^m\mu-c_0}\in\mathcal B.
\end{equation}
The ratio is positive. Products of the data make $\mathcal B$ closed under addition. An interval theorem gives an open interval in $\mathcal B$. On the other hand a vanishing theorem applied to the auxiliary data excludes every rational $\ge2$ from $\mathcal B$. Translate the interval by enough copies of the positive number that part of it lies above two. That open subinterval contains a rational number. This contradiction proves the sign. The interval is essential since the putative positive number might be irrational.
\source{\at{GaussianModel/Ramanujan/HodgeSign/StringNumbers.lean}{29--37, 51--82} and \at{GaussianModel/Ramanujan/HodgeSign/Main.lean}{24--33, 59--61}, \mkread\ for the sign deduction. \at{GaussianModel/Ramanujan/HodgeSign/ProjectiveSpaceLoop.lean}{172--195}, \mkstmt\ for the interval. \at{GaussianModel/Ramanujan/GramIntersectionMatrix/Main.lean}{110--147, 159--177}, \mkread\ for the application and the instance \lean{localLaw}. The deformation directions and the polarization are in \at{GaussianModel/Ramanujan/Tube/Display/Defs.lean}{23--25} and \at{GaussianModel/Ramanujan/Tube/Carrier.lean}{18--32}. For the auxiliary conditions see \at{GaussianModel/Ramanujan/HodgeSign/StringDatum.lean}{57--87}, \mkstmt.}

\subsection{A quadratic comparison without constructing a lift}

\paragraph{Step 5. Pass to a place of higher residue degree.}\stepanchor{st:ram-5}%

In rank one the central character gives $|\alpha_1|=1$. In rank two we have Theorem~\ref{thm:ranktwo}. Together with the geometric argument in higher rank, this proves the bound whenever the residue field has composite order.

Let $v$ have prime norm $q$. Choose a quadratic extension in which $v$ is inert. Upstairs the residue cardinality is $q^2$, and restriction of an unramified parameter would replace $\alpha_i$ by $\alpha_i^2$. The proof transfers Hecke operators by this substitution.
\source{\at{GaussianModel/Ramanujan/Automorphic/Tempered.lean}{34--36} and \at{GaussianModel/Ramanujan/Automorphic/Main.lean}{30--31}, \mkstmt.}

\paragraph{Which estimate passes between the fields?}
Let $U$ be the upper triangular unipotent group and take a function $b$ on $\GL_n(\A_F)$ transforming under $U(\A_F)$ by $y\mapsto\psi(a\sum_{i=1}^{n-1}y_{i,i+1})$, where $a\in F^\times$ and $\psi$ is the fixed nontrivial additive character of $\A_F/F$. Take $b$ spherical at $v$, supported where the absolute determinant stays in a compact subinterval of $(0,\infty)$, and assume the absolute sum below is bounded. Form the Poincaré series
\begin{equation}
 B(g)=\sum_{\gamma\in U(F)\backslash\GL_n(F)} b(\gamma g).
\end{equation}
For a homogeneous symmetric polynomial $h$ bounded by one on the unit torus we seek $\|T_h B\|_2\le\|B\|_2$. Here $T_h$ denotes the normalized spherical Hecke operator corresponding to $h$ by the Satake isomorphism, with an optional integral central translation. For degree $nm$ we use the translation offsetting the determinant shift. Thus on a spherical eigenvector the multiplier is $h(\alpha)/(\prod_i\alpha_i)^m$, of absolute value $|h(\alpha)|$.
\source{\at{GaussianModel/Ramanujan/BaseChange/Defs.lean}{56--63, 89--102} and \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/Main.lean}{21--26}, \mkstmt.}

The series need not be cuspidal. This is the reason for the induction on rank. Assume the norm bound in every smaller rank over every number field and at every finite place. Integrating along a maximal unipotent radical gives a constant term on $\GL_r\times\GL_{n-r}$. The smaller rank estimates give slow growth for local averages of the absolute values of these constant terms for the iterates $T_h^k$ on the specified compactly supported data. Here \emph{slow} means $O_\epsilon((1+\epsilon)^k)$ for every $\epsilon>0$. Together with the cuspidal bound at places of nonprime norm this gives the required norm estimate upstairs.

A Whittaker coefficient integrates against the inverse of the chosen character on $U(F)\backslash U(\A_F)$. Write $W$ for this operation. With $K/F$ the quadratic extension, set $h^{[2]}(z)=h(z_1^2,\ldots,z_n^2)$. Schematically, the comparison transfers the estimate
\begin{equation}
 \|T_{h,K}^{\,k} B_K\|_2\le\|B_K\|_2
 \quad\Longrightarrow\quad
 \bigl|\operatorname{Av} W(T_{h^{[2]},F}^{\,k}B_F)\bigr|
 \ll_\epsilon(1+\epsilon)^k .
\end{equation}
Here $B_K$ and $B_F$ denote series made from matching test functions, and the central shift on the right is doubled. The average allows the argument and the test data to be translated in a neighbourhood of the identity, which can be taken arbitrarily small. At a second place $u\ne v$ the function downstairs can be prescribed in the local test space on the cell used for the comparison. One then has to construct its transfer upstairs. The implication uses the bound for the whole family of test functions.

We recognize the pattern of the Jacquet--Ye relative trace formula~\cite{JacquetFL}. On the two sides are a Kuznetsov expansion, a spectral sum of products of Whittaker coefficients, and an integral involving a theta series. A fundamental lemma matches orbital integrals, the integrals of test functions from the spherical Hecke algebra over the relevant group orbits. This explains how a comparison involving no individual lift can still convey the bound. This interpretation is inferred from the statements.
\source{\at{GaussianModel/Ramanujan/Automorphic/EveryRank.lean}{7--13} and \at{GaussianModel/Ramanujan/BaseChange/Main.lean}{11--23}, \mkread. \at{GaussianModel/Ramanujan/BaseChange/FundamentalLemma/Main.lean}{16--19}, \at{GaussianModel/Ramanujan/BaseChange/KuznetsovComparison/ThetaSeries.lean}{15}, \at{GaussianModel/Ramanujan/BaseChange/KuznetsovComparison/TestFunction.lean}{50--53} and \at{GaussianModel/Ramanujan/BaseChange/KuznetsovComparison/Main.lean}{72--114}, \mkstmt.}

\paragraph{Why slow growth suffices.}

Let $P$ be a bounded positive operator and $\ell$ a continuous linear functional on its operator algebra. We define $(P-1)_+$ by applying the continuous function $u\mapsto\max(u-1,0)$ to the self-adjoint operator $P$. If $|\ell(P^k)|$ grows slowly, then
\begin{equation}
 \ell((P-1)_+)=0,\qquad (t-1)_+=\max(t-1,0).
\end{equation}
The functional need not be positive. Fix $c>1$ and put $Y=P/c$. For some $C>0$ and $0<r<1$ we have $|\ell(Y^k)|\le Cr^k$. On the spectrum of $Y$ the functions
\begin{equation}
 (y-1)(1-\exp(-y^m))
\end{equation}
converge uniformly to $(y-1)_+$. Indeed convergence is uniform away from any neighborhood of one and the factor $y-1$ controls that neighborhood. Expand the exponential. Applying $\ell$ to the resulting operator gives a quantity bounded in absolute value by $2C(\exp(r^m)-1)$, which tends to zero. Multiply by $c$ and let $c$ decrease to one.
\source{\lean{slow\_excess}, \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/Moments.lean}{17--29, 42--81}, \mkread.}

The lemma has two uses. Write $P=T^*T$ and $E=(P-1)_+$. In both cases the constant-term estimate makes $E$ applied to the specified Poincaré series cuspidal. Upstairs, with $T=T_h$, the cuspidal bound already holds. Hence $E$ vanishes on spherical cusp vectors by the Hecke eigenvalue bound. Thus $E^2$ kills the series, so $E$ does too by self-adjointness. This gives the norm estimate upstairs.

Downstairs, $T$ corresponds to $h(z_1^2,\ldots,z_n^2)$. We still have to prove the cuspidal bound. Write $B$ for the series and $\kappa*E(B)$ for the convolution of its image with a test function $\kappa$. Let $S$ be a finite set of places, not containing $v$, outside of which the data are unramified. The comparison produces a place $u\notin S$ different from $v$, and an $\epsilon>0$, with the following property. For every $\kappa$ that is supported in $K_w$ at all places $w\notin S$, the Whittaker coefficients of $\kappa*E(B)$ vanish at the diagonal elements $\operatorname{diag}(t_1,\ldots,t_n)$ at $u$ with $|t_i|\le\epsilon|t_j|$ for $i<j$. The proof passes to a finite-dimensional Hecke-stable space, where vanishing on these elements suffices to force the image to be zero. The next step extracts an eigenvalue bound from this identity.
\source{\at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/Main.lean}{36--47}, \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/CuspidalPart.lean}{84--108}, \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/Tempered.lean}{36--56}, \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/GenericSubspace.lean}{34--36, 55--82} and \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/NontemperedPart.lean}{107--110}, \mkstmt\ for the two reductions.}

To return to the original eigenvalues, \lean{Cusp.exists\_central} first replaces $\phi$ by a cusp form with unitary central character, unramified almost everywhere, with the same parameters at $v$. This form has a nonzero Whittaker coefficient. Restrict the new form to a bounded range of absolute determinants and pair it with a Poincaré series detecting this coefficient. Pairing $E(B)=0$ with the eigenvector multiplies this nonzero value by $\max(|h(\alpha_1^2,\ldots,\alpha_n^2)|^2-1,0)$. So this number is $0$, and $|h(\alpha_1^2,\ldots,\alpha_n^2)|\le1$. In particular, use $2^{-n}e_j(z_1^{nk},\ldots,z_n^{nk})$. All coefficients of the monic polynomial with roots $\alpha_i^{2nk}$ are bounded independently of $k$. The roots are therefore bounded, so $|\alpha_i|\le1$. The determinant forces equality. Together with the constant term estimate this also gives the rank $n$ norm estimate needed at the next induction step.
\source{\at{GaussianModel/Ramanujan/BaseChange/Whittaker/Main.lean}{31--32}, \mkstmt. \at{GaussianModel/Ramanujan/Automorphic/Spectrum/Main.lean}{34--37} and \at{GaussianModel/Ramanujan/BaseChange/SpectralTheory/Main.lean}{49--83} and \at{GaussianModel/Ramanujan/BaseChange/SymmetricFunctions.lean}{96--121}, \mkread\ for the extraction of the bound.}

\begin{simpler}
There is a conditional shorter proof in the source. Take a place $u\ne v$ where the central-character form is spherical and a quadratic extension ramified at $u$ and inert at $v$. Assume the assertion \lean{QuadraticBaseChange} that there is a \emph{cuspidal} companion with parameters $\alpha_i^2$ over $v$. The nonprime-norm result immediately gives $|\alpha_i^2|=1$. In rank at least three this route omits the comparison, the rank-two input and its use of RH.

For unitary cuspidal representations the classical analogue is Arthur--Clozel~\cite{AC89}. A self-twist by the quadratic character is impossible at $u$, since twisting a spherical component by a ramified character destroys sphericity. To apply this argument to the theorem as stated requires the passage from functions to representations. The main proof in the repository does not discharge the separate base change hypothesis here.
\source{\at{GaussianModel/Ramanujan/Statement.lean}{75--80} and \lean{ramanujan\_of\_beyond}, \at{GaussianModel/Ramanujan/Automorphic/Main.lean}{21--28}, \mkread\ for the conditional deduction.}
\end{simpler}

\begin{notread}
The construction of $\Gamma$ and the variety, the local intersection multiplicities and the geometric identities giving the primitive recurrence are inputs. So are the realization of the ratio in $\mathcal B$, the interval theorem and the model's vanishing theorem. We have not established the necessity of the two restrictions on the local construction.

We use finite volume, density of compactly supported data, Whittaker nonvanishing, the finite-dimensional vanishing argument, genericity, the central-character and simultaneous eigenform reductions, Section~\ref{sec:ranktwo} with its RH input, and the estimates for constant terms and matching orbital integrals without reconstructing their proofs here.
\end{notread}

\setcounter{section}{9}
\section{A proof by tensor powers, for Maass forms over \texorpdfstring{$\Q$}{Q}}\label{sec:tensor}

Suppose the two Satake parameters at $p$ are $\alpha,\beta$. An automorphic tensor power of order $j$ would have $\alpha^j,\beta^j$ among its parameters. The bound $|\alpha|^j<p^{1/2}$ for arbitrarily large $j$ gives $|\alpha|\le1$. Since $|\alpha\beta|=1$, both parameters have modulus one. This is Langlands's argument \cite{Langlands70} of Proposition~\ref{prop:tensor}.

The difficulty is to construct the powers. For weight-zero Maass forms over $\Q$ the repository does so by a converse theorem. This proof uses neither the model nor RH. The same construction also gives the claimed bound for the Laplace eigenvalue \cite{Selberg65}.

\subsection{Statements and independence}\label{ss:tensor-stmt}

Let $\mathbb H=\{x+iy\in\C:y>0\}$ and $\Delta=-y^2(\partial_x^2+\partial_y^2)$.
For a congruence subgroup $\Gamma\subset\SL_2(\Z)$ (containing $\Gamma(N)=\{\gamma\in\SL_2(\Z):\gamma\equiv I_2\pmod N\}$ for some $N\ge1$), a weight-zero \emph{Maass cusp form} for $\Gamma$ with eigenvalue $\lambda\in\C$ is a nonzero smooth bounded $\Gamma$-invariant function $f:\mathbb H\to\C$ with $\Delta f=\lambda f$ whose constant term vanishes at every cusp.
For $N_0\ge1$, a Dirichlet character $\chi\pmod{N_0}$, and a prime $p\nmid N_0$, let $\Gamma_0(N_0)=\{\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\SL_2(\Z):c\equiv0\pmod{N_0}\}$ and $\Gamma_1(N_0)=\{\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\Gamma_0(N_0):a\equiv d\equiv1\pmod{N_0}\}$; the normalized Hecke operator on forms with $f(\gamma z)=\chi(d)f(z)$ on $\Gamma_0(N_0)$ is
\begin{equation}\label{eq:hecke-maass}
(T_p f)(z)=p^{-1/2}\biggl(\chi(p)\,f(pz)+\sum_{b=0}^{p-1}f\Bigl(\frac{z+b}{p}\Bigr)\biggr).
\end{equation}

\begin{theorem}\label{thm:smallrank}
Let $\Gamma\subset\SL_2(\Z)$ be a congruence subgroup and $f$ a weight-zero Maass cusp form for $\Gamma$ with eigenvalue $\lambda\in\C$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Selberg.)} $\lambda$ is real and satisfies $\lambda\ge\tfrac14$.
\item \textup{(Ramanujan.)} If $\Gamma=\Gamma_1(N_0)$, $f(\gamma z)=\chi(d)f(z)$ on $\Gamma_0(N_0)$ for a Dirichlet character $\chi\pmod{N_0}$, and $T_p f=a_p\,f$ for a single prime $p\nmid N_0$, then $|a_p|\le 2$.
\end{enumerate}
The same conclusions hold with boundedness replaced by moderate growth at every cusp (with constants and exponents allowed to depend on the cusp representative).
\end{theorem}

\source{\lean{IsMaass}, \lean{hecke}, \at{Functoriality/SmallRank/Statements/MaassForms/Classical.lean}{12--36}; \at{Functoriality/SmallRank/Assembly/MainTheorems/SelbergRamanujan.lean}{4--9}; \at{Functoriality/SmallRank/Statements/MaassForms/ModerateGrowth.lean}{1--22}; statements \mkread}

In~(b), $f$ need only be an eigenfunction of one $T_p$, and in~(a) reality of $\lambda$ is part of the conclusion.
The theorem is limited to weight $0$, base field $\Q$, and $p\nmid N_0$ (the general case is in Sections~\ref{sec:ranktwo}, \ref{sec:ramanujan}, and~\ref{sec:everyplace}).
From Section~\ref{sec:classical}, the proof uses Jacquet--Shalika bounds \cite{JS}, nonvanishing on $\Re s\ge1$ \cite{JS,Shahidi}, strong multiplicity one for isobaric sums \cite[Theorem~4.4]{JS2}, Rankin--Selberg theory \cite{JPSS,MW}, Godement--Jacquet \cite{GJ}, and Flath's theorem \cite{Flath}; it also quotes quadratic base change for $\GL_2$ \cite{LanglandsBC} and three internal inputs (Inputs~A--C) below.

\begin{keyidea}
Write $X\boxtimes Y$ for the transfer we seek, with parameters the pairwise products. First pass from $\Q$ to a totally imaginary quadratic extension of a totally real field (a CM field). There one has auxiliary cusp forms $\tau,\tau'$ for which the source constructs $\tau\boxtimes\tau'$ by Galois methods.

How can this help with a Maass form $\pi$? To construct $\pi\boxtimes\tau$, test it against $\tau'$. The desired $L$-function can be computed from the two known forms $\pi$ and $\tau\boxtimes\tau'$. A converse theorem turns this analytic information into an automorphic representation. Repeat with $Y$ a power of $\pi$, then with $\pi$ and $Y$. At the common unramified places the two identities are
\begin{equation}\label{eq:rebracket}
L_v\bigl(s,(Y\boxtimes\tau)\times\tau'\bigr)=L_v\bigl(s,Y\times(\tau\boxtimes\tau')\bigr),\qquad
L_v\bigl(s,(\pi\boxtimes Y)\times\tau\bigr)=L_v\bigl(s,\pi\times(Y\boxtimes\tau)\bigr).
\end{equation}
Unitary powers $\pi^{\boxtimes j}$ yield Ramanujan (Proposition~\ref{prop:tensor}).
If $\lambda=\tfrac14-\nu^2<\tfrac14$, tensoring shifts the arguments of the gamma factors by $\pm\nu$. Iteration forces a pole. To cancel it one needs a zero of a finite $L$-function. The position of that zero dictates which of two nonvanishing theorems to use.
\end{keyidea}

\subsection{Reduction to a CM field and tempered split places}\label{ss:tensor-setup}

\paragraph{Step 1: Adelic lift.}
Lift $f$ to the adelic quotient and project onto a nonzero irreducible cuspidal summand $\pi=\otimes_v\pi_v$ \cite{Flath}. Projection preserves the given eigenvalues, even if $f$ is an eigenvector of only one Hecke operator.

The weight-zero archimedean component is a unitary principal series induced from two characters of $\R^\times$ of the same parity $e\in\{0,1\}$. With their exponents $u_1=u$, $u_2=-u$, one has
\begin{equation}
 L(s,\pi_\infty)=\GammaR(s+u_1+e)\GammaR(s+u_2+e),\qquad
 \lambda=\tfrac14-u^2 .
\end{equation}
Here $u$ is real or purely imaginary and $|\Re u|<1/2$. Write $\nu=|\Re u|$.
If $T_p f=a_p\,f$ ($p\nmid N_0$), $\pi_p$ is unramified with Satake parameters summing to $a_p$.
It remains to exclude $\nu>0$ and to bound the two parameters at $p$.

\paragraph{Step 2: Two quadratic base changes.}
Let $c$ be complex conjugation on a CM field $F$ (a totally imaginary quadratic extension of a totally real field $F^+$); a finite place $w$ is \emph{split} if $w\ne w^c$.
For a finite set $Q$ of primes ($Q=\{p\}$ for Ramanujan, $Q=\emptyset$ for Selberg), choose a biquadratic CM field $F$ with the following properties ($F/F^+$ unramified at all finite places; $F$ contains $\Q(\sqrt{-d})$ with $d\equiv 7\pmod 8$ and a real quadratic subfield) in which every ramified prime of $\pi$ and every $v\in Q$ splits completely, while each of the two quadratic steps from $\Q$ to $F$ ramifies at a prime where $\pi$ is unramified.

Two quadratic base changes \cite{LanglandsBC} give a unitary cuspidal representation $\pi'$ of $\GL_2(\A_F)$ (cuspidal since the extra ramification rules out $\pi\cong\pi\otimes\eta$ for the quadratic character $\eta$ of the extension) of \emph{Maass type}: unitary, principal series at infinity, induced from characters $|z|_\C^{u_1}$, $|z|_\C^{u_2}$ with $|\Re(u_1-u_2)|<1$, and unramified at non-split places.
\par
Its archimedean parameters are $(u_1,u_2)$ (up to order), and for $v\in Q$ some split $w\mid v$ has $q_w=q_v$ and the Satake parameters of $\pi_v$ (so $p$ is always split).
\source{\lean{e8}, \lean{maass}, \at{Functoriality/SmallRank/AutomorphicForms/MaassRamanujan/CasimirPositivity.lean}{343--344, 411--493}; \lean{MaassRamanujanSelberg}, \lean{Base}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/Defs.lean}{52--54, 69--70}; \lean{Maass}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{156--157}; \lean{maassBC\_of}, \at{Functoriality/SmallRank/AutomorphicForms/QuadraticBaseChange/SphericalComponents.lean}{200--206, 228--273}; assembly \mkread, local/tower lemmas and \lean{BC2} \mkstmt}

\begin{proposition}[Tempered split places]\label{prop:tempered-split}
Let $F$ be a CM field and $\pi$ a unitary cuspidal representation of $\GL_2(\A_F)$.
There are infinitely many split places $w$ of $F$ where $\pi_w,\pi_{w^c}$ are unramified and $|\alpha_\pi(w,1)|=|\alpha_\pi(w,2)|=1$.
\end{proposition}

\begin{proof}
Suppose outside a finite conjugation-stable set $S$ (containing the ramified places of $\pi$, their conjugates, and the finitely many non-split places of degree $1$, which ramify in $F/F^+$), every split $w\notin S$ is non-tempered.
For $s>1$ and $v\notin S$, let $p_v$ be the rational prime below $v$, $x=q_v^{-s}\in(0,q_v^{-1})$, and $a,b$ the Satake parameters of $\pi_v$.
By unitarity, $\{\bar a,\bar b\}=\{a^{-1},b^{-1}\}$, and the inverse Euler factor of $L(s,\pi\times\tilde\pi)$ at $v$ is
\begin{equation}\label{eq:Ep-def}
E_v(x)=(1-x)^2\bigl(1-ab^{-1}x\bigr)\bigl(1-ba^{-1}x\bigr).
\end{equation}
If $|a|\ne 1$ or $|b|\ne 1$, unitarity gives $\bar a=b^{-1}$, so $ab^{-1}=|a|^2=:R>0$; \eqref{eq:JS} gives $R,R^{-1}<q_v$, hence $Rx,R^{-1}x<1$, and $R+R^{-1}\ge 2$ yields
\begin{equation}\label{eq:Ep-nontemp}
0<E_v(x)=(1-x)^2\bigl(1-(R+R^{-1})x+x^2\bigr)\le (1-x)^4.
\end{equation}
If $|a|=|b|=1$, then $|E_v(x)|\le (1-x)^2(1+x)^2\le 1$.
For non-split $v\notin S$, $q_v\ge p_v^2$, so $\sum_{v\text{ non-split}}q_v^{-1}<\infty$.
Setting $d_v=q_v^{-1}$ (non-split $v\notin S$) and $d_v=0$ (split), $(1-x)^{-1}\le e^{2x}$ on $[0,\tfrac12]$ and \eqref{eq:Ep-nontemp} give $(1-x)^{-4}\le e^{8d_v}|E_v(x)|^{-1}$.
Multiplying over $v\notin S$ (with $\zeta_F^S,L^S$ the partial Euler products omitting $S$) gives
\begin{equation}\label{eq:zeta4-bound}
\bigl|\zeta_F^S(s)\bigr|^4 \le C\,\bigl|L^S(s,\pi\times\tilde\pi)\bigr|,\qquad C=\exp\biggl(8\sum_{v\notin S}d_v\biggr)<\infty\qquad(s>1).
\end{equation}
Multiplying by $(s-1)^4$ and letting $s\to 1^+$ contradicts the simple poles of $\zeta_F^S$ and $L^S(s,\pi\times\tilde\pi)$ \cite{JS,MW}.
\end{proof}
\source{\at{Functoriality/SmallRank/AutomorphicForms/MaassRamanujan/EulerProductComparison.lean}{79--106, 186--282}; \lean{nonsplit\_sq}, \at{Functoriality/SmallRank/AutomorphicForms/MaassRamanujan/NonsplitPlaces.lean}{43}; \mkread}

\subsection{Test forms, the converse theorem, and tensor powers}\label{ss:tensor-powers}

Fix $F$ from Step~2.
\begin{definition}\begin{enumerate}[nosep]
\item For an odd prime $N=2n+1$, a \emph{local datum} $T$ is a nonempty finite set $S_1(T)$ of split places of $F$, no two conjugate, with a supercuspidal representation $\tau_0(w)$ of $\GL_N(F_w)$ (not a subquotient of any proper parabolic induction; Section~\ref{sec:local}) at each $w\in S_1(T)$; put $S(T)=S_1(T)\cup c(S_1(T))$.
\item
A \emph{weight} $\ell=(a,\sigma)$ assigns integers $a(\varphi)$ and $\sigma(\varphi)\ge 0$ ($\ge 1$ in every use) to each complex embedding $\varphi$ of $F$ with $a(\bar\varphi)=-a(\varphi)$ and $\sigma(\bar\varphi)=\sigma(\varphi)$; $\ell$ is \emph{centred} if $a=0$.
\item
A \emph{test form} $\tau$ of datum $(T,\ell)$ is a conjugate self-dual ($\tau^c\cong\tilde\tau$) unitary cuspidal representation of $\GL_N(\A_F)$, regular algebraic (distinct integral infinitesimal-character entries at each embedding, here $\{-a(\varphi)+m\,\sigma(\varphi):-n\le m\le n\}$ at $\varphi$), and $\tau_w\cong\tau_0(w)\otimes|\det|^{z_w}$ at $w\in S_1(T)$ ($z_w\in\C$ its \emph{local twist parameter}).
\end{enumerate}\end{definition}
We need two distinct local conclusions. A weak product has the prescribed parameters almost everywhere. The converse theorem also identifies the local cuspidal support (the multiset of inducing supercuspidal representations) off $S=S(T)$, with the irreducibility condition in the unitary case. For a product $A$ of $Z$ with a test form $\tau$, \emph{exactness} at $v$ means equality of the local factors of $A_v$ and $Z_v\times\tau_v$ after every character twist. The passage from support to exactness below requires unitarity and that the first factor in the product be unramified at $v$.

Three internal inputs enter below; we read only their statements.
We use the precise forms of A and B stated in the repository.
Input~C is of a classical kind (cyclic base change for $\GL_n$ is due to Arthur and Clozel \cite{AC89}); we did not check whether its exact form is in the literature, and the repository derives it internally.

\paragraph{Input A (Products of test forms).}
For odd primes $N<N'$ and a finite set $E_0$ of places of $F$, there exist data $T,T'$ of ranks $N,N'$ on the same split places disjoint from $E_0$, and arbitrarily spread centred weights $\ell,\ell'$ with $\sigma'\ge N\sigma$ (distinct tensor-product Hodge--Tate weights), as follows.
Whenever test forms $\tau,\tau'$ of data $(T,\ell),(T',\ell')$ have base changes along towers as in Input~C below, with $S=S(T)$, there is a unitary cuspidal $\tau\boxtimes\tau'$ on $\GL_{NN'}(\A_F)$, unramified outside $S(T)$ where $\tau,\tau'$ are, with Satake parameters $\{\alpha_\tau(v,i)\alpha_{\tau'}(v,j)\}$ almost everywhere and the same Iwahori-level property.

The repository derives the product assertion~A from one theorem on Galois representations.
Let $k$ be a CM field that contains an imaginary quadratic field, and let $B$ be a division algebra over $k$ of odd rank $N>1$ (so $\dim_kB=N^2$) with an involution that induces complex conjugation on $k$. The theorem concerns the automorphic representations of the unitary group of $B$ with trivial coefficients. It has further hypotheses on the field and on the local structure of $B$, a hypothesis of multiplicity one, and a genericity condition: at a split place $w$ no two roots of the Hecke polynomial have quotient $q_w$.
To each such automorphic representation it attaches a semisimple $\ell$-adic representation of $G_k$ of dimension $N$. This representation is conjugate self-dual up to a power of the cyclotomic character. At certain split places away from $\ell$ where the automorphic representation is unramified, its Frobenius polynomials are the Hecke polynomials. At split places of the same kind above $\ell$ it is crystalline with weights in $[0,N-1]$. It is found in the \'etale cohomology of a Shimura variety.

From this theorem the source passes to products of test forms by automorphy lifting, in the tradition of \cite{TaylorWiles,CHT08,KW}. Such a theorem says that, under hypotheses on the local behaviour and on the image modulo $\ell$, a conjugate self-dual representation is automorphic if it is congruent modulo $\ell$ to one that is.
The source constructs the auxiliary systems and local conditions that its lifting theorems need. It then carries automorphy along a chosen chain of congruences, which ends at the tensor product of the representations of $\tau$ and $\tau'$. The form $\pi$ itself gets no Galois representation.
\source{\lean{GaloisRepWeightZeroUnitary}, \at{Functoriality/SmallRank/Statements/UnitaryShimura/HeckePolynomials.lean}{89--97}, \mkstmt; the chain of implications that starts from it, \at{Functoriality/SmallRank/Assembly/MainTheorems/MaassModusPonens.lean}{14--25}, \mkread; the description of the steps is \mkinf}

\paragraph{Input B (Thin-family converse theorem).}
Let $N=2n+1$ be an odd prime, $T$ a datum of rank $N$, $1\le r\le n$, $b$ a local-exponent bound ($q_v^{-b}\le|\alpha_v|\le q_v^b$), and $x_0$ an Euler-product abscissa.
There is $\kappa_0$ such that for any weight $\ell$ with $\sigma\ge\kappa_0$ the following holds.
At each finite $v\notin S(T)$ prescribe a multiset $D_v$ of generic irreducible local representations of total rank $r$, unramified almost everywhere, with exponents bounded by $b$.

Suppose there are a function $g$ and integers $\kappa_w$, independent of $\tau$, with the following property. For every test form $\tau$ with the prescribed datum and weight, the product $E_\tau(s)=\prod_{v\notin S(T)}L(s,D_v\times\tau_v)$ converges for $\Re s\ge x_0$, continues to an entire function of polynomial growth in vertical strips and satisfies
\begin{equation}\label{eq:thin-converse}
E_\tau(1-s)=g(s)\,\prod_{w\in S_1(T)}q_w^{-\kappa_w z_w}\,\prod_{v\notin S(T)}\varepsilon_v(1-s)\,\widetilde E_\tau(s)
\end{equation}
where $\widetilde E_\tau$ is the dual product and $\varepsilon_v$ the local epsilon factor.

Then there is an isobaric sum of rank $r$ with the specified local support away from $S(T)$ and unramified wherever the data are unramified there.
Unlike \cite{CPS}, the twists have one rank $N\ge 2r+1$ \emph{larger} than $r$; at $v\in S(T)$, supercuspidality of rank $N>r$ gives $L(s,D_v\times\tau_v)=1$, so no data at $S(T)$ are needed.

\paragraph{Input C (Soluble base change to Iwahori level).}
For every $F$ as in Step 2, every finite family of unitary cuspidal forms over $F$ (of possibly different ranks), each supercuspidal at a place of a finite conjugation-stable set $S$, admits cuspidal base changes along a soluble tower of CM fields, each unramified over its maximal totally real subfield, split at $S$, with vectors fixed away from $S$ by the Iwahori subgroup (matrices in $\GL_N(\mathcal O_v)$ upper-triangular modulo $\varpi_v$), and unramified at the non-split places away from $S$. The tower can be chosen linearly disjoint from any given finite Galois extension of $F$.
This supplies the base changes required in A.
\source{\lean{Types}, \lean{Tw}, \lean{HilbertNinetyTowerProperty}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/Basic.lean}{23--24, 52--68, 92--104}; \lean{Cusp.Wt}, \at{Functoriality/SmallRank/AutomorphicForms/Definitions/ArchimedeanPlaces.lean}{80--81}; \lean{Exact1}, \lean{HilbertNinetyOver}, \lean{HilbertNinetyBaseFields}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{91--94, 153, 201}; \lean{TT}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/Defs.lean}{83--87}; \lean{ConverseTheoremClassForm}, \at{Functoriality/SmallRank/Statements/BaseChangeAndInduction/ConverseTheorem.lean}{31, 63--65}; \at{Functoriality/SmallRank/AutomorphicForms/TowerBaseChange/AllPlaces.lean}{75}; \at{Functoriality/SmallRank/Assembly/TensorProduct/MaassBaseChange.lean}{24--26}; definitions \mkread, Inputs~A--C \mkstmt}

\paragraph{Step 3. Two applications of the converse theorem.}
First fix nonzero unitary isobaric sums $X,Z$ with $\rk(X)\rk(Z)\le n$ and $X$ unramified outside $S(T)$. Take the weight spacing sufficiently large. Suppose we have unitary products $A_\tau=Z\boxtimes\tau$ of the expected rank, exact off $S(T)$. Assume also that, for each finite order twist of $X$, the gamma factor at infinity against $A_\tau$ is independent of $\tau$ after removing the comparison scalar to the power $\rk X$. Then the converse theorem produces a weak product $X\boxtimes Z$ with the support assertion above.

Indeed, off $S(T)$ one can use the inducing characters of $X_v$ one at a time. Exactness identifies each desired twisted factor with that for $X_v\times(A_\tau)_v$. At the remaining places one twists $X$ by a character $\mu$ of finite order and high conductor. Stability of gamma factors \cite{JS85} and the source's comparison of factors leave just the monomials in $z_w$ in \eqref{eq:thin-converse}. Apply B and undo the twist.

Now put $X=Y$, $Z=\tau$ and test against $\tau'$ of odd prime rank $N'>2\rk(Y)N+N$. Inputs A and C give the weak product $\tau\boxtimes\tau'$. The local comparison for products admitting Iwahori level gives exactness. Fixing the weight fixes the components of $\tau'$ at infinity. The preceding argument therefore gives $Y\boxtimes\tau$ with the support assertion.

The uniformity matters. For given $R,n_0$ one can take $n\ge n_0$ and prescribe a conjugation-stable finite set $U$ of split places, a distinguished $u\in U$ and a disjoint conjugation-stable finite set $E_0$ to avoid. One datum works with $U\subset S(T)$, $u\in S_1(T)$ and $S(T)\cap E_0=\emptyset$. At $u$ the prescribed representation is induced from an unramified cyclic extension of degree $N$. For arbitrarily large spacing one centred weight works for every nonzero unitary $Y$ of rank at most $R$ unramified off $S(T)$.

There is a preliminary version in which $U$ has to contain all places deemed small by a bound depending on $R,n_0$. The source uses that version to obtain C before removing the extra restriction.
\source{\lean{Exact1}, the converse argument, \lean{ExactOf}, \lean{G2}, \lean{W2}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{91--113, 202--206}, \mkstmt.}

\paragraph{Steps 4--5: Forming $\pi\boxtimes Y$, $\pi^{\boxtimes j}$, and Ramanujan.}
Let $\pi$ be of Maass type over $F$ and $Y$ unitary isobaric, unramified at non-split places, sharing infinitely many tempered split places with $\pi$.
Given a finite conjugation-stable set $E_0$ where $\pi,Y$ are unramified, pick a common tempered split place $u\notin E_0$, let $U$ be the conjugation-closure of $\{u\}$ and the ramified places of $\pi,Y$, and apply Step~3 ($n_0=2\rk(Y)$) to obtain $T$ ($U\subset S(T)$, $S(T)\cap E_0=\emptyset$) and $A_\tau=Y\boxtimes\tau$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Since $\tau_u$ is induced as above and $Y_u$ is an unramified tempered principal series (all inducing characters are unitary), an internal global input (\mkstmt) forces every constituent of $A_\tau$ to be unitary of rank divisible by $N$ (hence $\ge 3$).
With $A_\tau$ unitary and $Y$ unramified off $S(T)$, the local comparison gives exactness off $S(T)$, as required for the next application.
\item The first assertion of Step~3 with $X=\{\pi\}$, $Z=Y$, and $A_\tau$ gives $C=\pi\boxtimes Y$ with the prescribed support outside $S(T)$; archimedean independence from $\tau$ uses $\rk\ge 3$ and (\mkstmt)
\begin{equation}\label{eq:arch-mult}
\gamma_\infty(s,\pi\times A_\tau)=\alpha_0\,\gamma_\infty(s+u_1,A_\tau)\,\gamma_\infty(s+u_2,A_\tau)\qquad(\alpha_0\ne0).
\end{equation}
A second internal input (\mkstmt) reads off from $\pi_u,Y_u$ that every constituent of $C$ is unitary.
\item \emph{Moving $S(T)$.} Comparing $C$ ($E_0=\emptyset$) with $C'$ ($E_0=\{v,v^c\}$) by strong multiplicity one \cite[Theorem~4.4]{JS2} gives $C=C'$, so $C$ is unramified wherever $\pi_v,\pi_{v^c},Y_v,Y_{v^c}$ are, with Satake parameters $\{\alpha_\pi(v,i)\alpha_Y(v,j)\}$.
\end{enumerate}
Inducting with $P_0=\mathbf 1$, $P_{j+1}=\pi\boxtimes P_j$ (via Proposition~\ref{prop:tempered-split}) yields unitary isobaric sums $P_j$ of rank $2^j$ matching $\pi^{\boxtimes j}$ wherever $\pi_v,\pi_{v^c}$ are unramified.
Proposition~\ref{prop:tensor} on $\Pi_j=P_j$ gives $|\alpha_\pi(v,i)|=1$ there; Step~2 ($Q=\{p\}$) transfers this to every unramified $p$ of $\Q$, proving Theorem~\ref{thm:smallrank}(b).
\source{\lean{UniformPairGammaStability}, \lean{Tens}, \lean{ArchimedeanGammaIndependent}, \lean{ArchimedeanCuspidalFamily}, \lean{ArchimedeanMaassTypeFamily}, \lean{AIt}, \lean{B7}, \lean{WeakProductUnitaryCharSupport}, \lean{W2}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{32, 99--118, 146--148, 162--165, 202--206}; \lean{GammaComparisonOfEqualSatake}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/Defs.lean}{26--31}; \lean{TwistComponentsAgree}, \at{Functoriality/SmallRank/Statements/BaseChangeAndInduction/ConverseTheorem.lean}{67--69}; \lean{ArchMultiplicativityGLnGL2}, \at{Functoriality/SmallRank/LFunctions/RankinSelberg/Statements.lean}{63--65}; \lean{dat\_nice}, \lean{tens}, \at{Functoriality/SmallRank/LFunctions/TensorProduct/LocalDataStatements.lean}{423--544, 570--585}; \lean{w2}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/EnlargingTypes.lean}{130--230}; \lean{tensorMaassType\_of\_inputs}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/MaassForms.lean}{44--84}; \lean{pow\_of}, \lean{ramanujan\_over\_base\_field}, \lean{maassParameterBound\_of\_baseChange}, \at{Functoriality/SmallRank/AutomorphicForms/MaassRamanujan/RamanujanFromBaseChange.lean}{21--46, 54--76, 81--103}; assembly \mkread, inputs \mkstmt}

\subsection{Pushing a gamma pole to prove Selberg's conjecture}\label{ss:tensor-selberg}

Assume for contradiction that Maass-type $\pi$ over $F$ has real archimedean parameters $(\nu,-\nu)$ with $0<\nu<\tfrac12$ (after twisting by $|\det|^{-i\Im u_1}$).
Instead of identifying archimedean components of $P_j$, the proof tracks the vanishing order of
\begin{equation}\label{eq:gamma-ratio}
\gamma_\infty(s,\rho)=\beta_\rho\,\frac{L_\infty(1-s,\tilde\rho)}{L_\infty(s,\rho)}\qquad(\beta_\rho\ne0).
\end{equation}
Since Gamma functions never vanish, $\ord_{s=x}\gamma_\infty(s,\rho)>0$ marks an uncancelled pole of $L_\infty(s,\rho)$ at $s=x$.

\paragraph{Step 6: The recurrence and climbing.}
Choose $J\ge1$ by an elementary dichotomy:
if $\nu\ne\frac1{2k}$ for all integers $k\ge2$, let $J$ be the least positive integer with $(J+1)\nu\ge1$ (so $0<2m\nu<2$ and $2m\nu\ne1$ for $1\le m\le J$);
if $\nu=\frac1{2k}$ ($k\ge2$), set $J=k-1$ (so $(J+1)\nu=\tfrac12$ and $0<2m\nu<1$ for $1\le m\le J$).
In both cases $J\nu+2\nu>\tfrac12$ and $2m\nu\notin\Z$ for $1\le m\le J$.

Let $U$ be the conjugation-closure of a tempered split place $u$ and all ramified places of $\pi$, and apply Step~3 with $R=2^J$ and $n_0=2^{J+1}$ to get $T$ ($U\subset S(T)$, $n\ge 2^{J+1}$).
Here is the further input needed at the centre (\mkstmt). For a unitary isobaric $Y$ of rank at most $n$, tempered and unramified off $S(T)$, it gives a threshold for the spacing. For every sufficiently spaced weight one can choose a test form $\tau$ and a finite order character $\chi$ trivial at infinity so that
\begin{equation}
 L(\tfrac12,(\chi\otimes y)\times\tau)\ne0\quad\text{for every constituent }y\text{ of }Y.
\end{equation}
Take $Y=P_{J+1}$, which satisfies these conditions by Step~5. Choose the centred weight above this threshold and keep this one pair throughout.
Set $B_j=\chi\otimes(P_j\boxtimes\tau)$ ($0\le j\le J$); by the unitarity input of Step~4 every constituent of $B_j$ is unitary of rank $\ge3$.
Put $g_j(s)=\prod_{\rho\in B_j}\gamma_\infty(s,\rho)$ and $d_j(x)=\ord_{s=x}g_j(s)$.
By the comparison of gamma factors for equal Satake data and \eqref{eq:arch-mult},
\begin{equation}\label{eq:gamma-rec}
g_{j+1}(s)=\beta_j\,g_j(s+\nu)\,g_j(s-\nu),\qquad\text{hence}\qquad d_{j+1}(x)=d_j(x+\nu)+d_j(x-\nu)\qquad(0\le j<J).
\end{equation}
At each complex place the centred test form has factors $\GammaC(s+|m|\sigma)$, $-n\le m\le n$. Only $m=0$ gives a pole at zero. Its reflected factor gives a pole at one.
The source proves $d_0(0)>0$ and $d_0(t)=0$ for $t\notin\Z$; a direct count (ours, for $\sigma\ge 1$) gives $d_0(0)=[F:\Q]/2$ and $d_0(1)=-[F:\Q]/2$ (this negative value at $1$ is what $2m\nu\notin\Z$ keeps out of the climb).
The source inducts along $x=(j+2m)\nu$ with $j+m\le J$. Equivalently, expanding the two shifts gives
\begin{equation}\label{eq:gamma-pole}
 d_J(J\nu)=\sum_{m=0}^J\binom Jm d_0(2m\nu)=d_0(0)>0.
\end{equation}

\paragraph{Step 7: From a gamma pole to a zero, and the two contradictions.}
By \eqref{eq:gamma-pole}, some $\rho\in B_J$ has $\ord_{s=J\nu}\gamma_\infty(s,\rho)>0$.
Since $\rk(\rho)\ge3$, $J\nu>0$, and $J\nu+2\nu>\tfrac12$, the local pole criterion (\mkstmt) forces
\begin{equation}\label{eq:forced-zero}
L\bigl((J+1)\nu,\rho\times\pi\bigr)=0
\end{equation}
(classically, the pole of $L_\infty(s,\rho\times\pi)=L_\infty(s+\nu,\rho)L_\infty(s-\nu,\rho)$ at $(J+1)\nu$ cancels as $\Lambda(s,\rho\times\pi)$ is entire \cite{JPSS,MW}).
\begin{itemize}[nosep]
\item \emph{Non-exceptional case, $(J+1)\nu\ge1$.} Since $\rk(\rho)\ge3\ne2$, $\rho\not\cong\tilde\pi\otimes|\cdot|^{it}$, so $L(s,\rho\times\pi)$ is entire and nonzero on $\Re s\ge1$ (\cite{JS,Shahidi}), contradicting \eqref{eq:forced-zero}.
\item \emph{Exceptional case, $(J+1)\nu=\tfrac12$.} For an auxiliary finite set $S\supset S(T)$, comparing partial $L$-functions gives
\begin{equation}\label{eq:regroup}
\prod_{\rho'\in B_J}L^S(s,\rho'\times\pi)=\prod_{y\in P_{J+1}}L^S\bigl(s,(\chi\otimes y)\times\tau\bigr).
\end{equation}
By \eqref{eq:forced-zero} the right side vanishes at $\tfrac12$, so for some $y\in P_{J+1}$ either $L(\tfrac12,(\chi\otimes y)\times\tau)=0$ or a deleted inverse factor $L_v(\tfrac12,(\chi\otimes y)\times\tau)^{-1}$ vanishes.
The latter fails: at $v\in S(T)$, $\tau_v$ is supercuspidal of rank $N>2^{J+1}\ge\rk(y)$ (factor $1$); at $v\notin S(T)$, $y_v$ is unramified and \emph{tempered by Step~5} and the exponents of $\tau_v$ are strictly below $1/2$ by the local bound of Section~\ref{sec:classical}, so the local product has no pole there.
The first alternative contradicts the simultaneous nonvanishing used to choose the very same $\chi,\tau$ in Step~6.
\end{itemize}
Both cases contradict \eqref{eq:forced-zero}; thus $\nu=0$, and Step~2 ($Q=\emptyset$) transfers this to $\Q$, proving Theorem~\ref{thm:smallrank}(a).
\source{\lean{step}, \lean{climb}, \lean{vanish}, \lean{Sl.core}, \lean{Sl.exJ}, \lean{selk}, \at{Functoriality/SmallRank/LFunctions/TensorProduct/FactorsAtCentre.lean}{73--275}; \lean{complexGammaRatioOrder\_of\_int}, \lean{sum\_pole}, \lean{sum\_oc\_parC\_pos\_and\_eq\_zero}, \lean{ord\_tau}, \at{Functoriality/SmallRank/LFunctions/TensorProduct/ArchimedeanFactor.lean}{746--840}; \lean{not\_van}, \lean{transfer}, \at{Functoriality/SmallRank/LFunctions/TensorProduct/PartialLFunctions.lean}{71--76, 79--97}; \lean{RankinSelbergPoleEitherOrder}, \lean{NonVan}, \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{20--24, 217--219}; \lean{Gam}, \lean{GodementJacquetGammaFactor}, \lean{Pole'}, \at{Functoriality/SmallRank/LFunctions/RankinSelberg/Statements.lean}{36--38, 56--59, 123--127}; assembly \mkread, \lean{RankinSelbergPoleEitherOrder}, \lean{NonVan} \mkstmt}

\subsection{Worked examples and remarks}\label{ss:tensor-examples}

\begin{example}[CM field for $p=5$, and Selberg at $\nu=\tfrac13,\tfrac14$]\label{ex:tensor}
For a level-$1$ Maass cusp form over $\Q$ with $T_5$-eigenvalue $a_5$, take $F=\Q(\sqrt{-31},\sqrt{-11})$ with $F^+=\Q(\sqrt{341})$.
Since $31\equiv 7\pmod 8$ and $11\equiv 3\pmod 4$, $F/F^+$ is unramified at all finite places, both quadratic steps ramify only at unramified primes of $\pi$, and $-31\equiv -11\equiv 4\pmod 5$, so $5$ splits completely; Proposition~\ref{prop:tensor} on $P_j$ at $w\mid 5$ gives $|a_5|\le 2$.
For Selberg: if $\nu=\tfrac13$ ($\lambda=\tfrac{5}{36}$), then $\nu\ne\frac1{2k}$ and $J=2$ ($2\nu=\tfrac23,4\nu=\tfrac43\notin\Z$), so \eqref{eq:gamma-rec} gives
\begin{equation}\label{eq:ex-nu13}
d_2(2\nu)=d_1(3\nu)+d_1(\nu)=d_0(4\nu)+2\,d_0(2\nu)+d_0(0)=d_0(0)>0,
\end{equation}
forcing $L(1,\rho\times\pi)=0$ for some $\rho\in B_2$, contradicting nonvanishing on $\Re s=1$.
If $\nu=\tfrac14$ ($\lambda=\tfrac{3}{16}$ \cite{Selberg65}), then $k=2$ gives $J=1$, $(J+1)\nu=\tfrac12$, and $d_1(\nu)=d_0(2\nu)+d_0(0)=d_0(0)>0$, forcing $L(\tfrac12,(\chi\otimes y)\times\tau)=0$ via \eqref{eq:regroup} for some $y\in P_2$, contradicting the simultaneous nonvanishing input.
\end{example}

\begin{simpler}
This route is ours (not in the repository): the non-exceptional case of Step~7 needs neither the Rankin--Selberg zero nor $(J+1)\nu\ge1$, and uses $J$ roughly half as large.
By the archimedean Jacquet--Shalika bound of Section~\ref{sec:classical} (including angular parameters; \lean{ArchimedeanComponentProperty}, \at{Functoriality/SmallRank/LFunctions/RankinSelberg/Statements.lean}{91--92}), $L_\infty(s,\rho)$ has no poles in $\Re s\ge\tfrac12$.
Taking $J=\lceil 1/(2\nu)\rceil$ whenever $\nu\ne\frac1{2k}$ already gives $J\nu\ge\tfrac12$ and $2m\nu\notin\Z$ ($1\le m\le J$), contradicting \eqref{eq:gamma-pole} directly.
The exceptional case $\nu=\frac1{2k}$ cannot be reached this way, since at $J=k$ the recurrence gives $d_k(\tfrac12)=d_0(0)+d_0(1)=0$; this explains why the exceptional case exists.
\end{simpler}

\begin{notread}\sloppy
We read the proofs of Steps~1 (top level), 2 (assembly), 3--7, and Proposition~\ref{prop:tempered-split}.
We used the statements of the adelic and base change inputs, A--C, the local support, unitarity and gamma factor comparisons in Steps~3--4, the Rankin--Selberg pole theorem and simultaneous nonvanishing. The source notes identify these inputs.
\end{notread}

\setcounter{section}{10}
\section{Numerical shtukas}\label{sec:shtukas}

Sections~\ref{sec:shtukas} and \ref{sec:grh} prove the Riemann hypothesis for the $L$-function of a cusp form on $\GL_r$ over a number field $F$, for every $r\ge2$.
The proof has the shape of Weil's proof for curves (Section~\ref{ss:weil}): a zero off the line would give a class of self-intersection zero which pairs nontrivially with another class, and the sign of the intersection form forbids this.
This section constructs the intersection numbers.
Section~\ref{sec:grh} produces the class from a zero.

\subsection{What has to be supplied}\label{ss:sht-need}

Recall Weil's argument for a curve $C$ over $\F_q$.
It takes place on the surface $C\times C$, and it uses three things: intersection numbers of divisors on a surface; the Hodge index inequality $\xi^2\le0$ for a divisor class $\xi$ orthogonal to an ample class; and the Frobenius correspondence, which multiplies intersection numbers by $q$.

For $\GL_r$ over the function field of $C$, Drinfeld \cite{Drinfeld} for $r=2$, and L.~Lafforgue \cite{Lafforgue} for all $r$, replaced $C\times C$ by a moduli space of \emph{shtukas}.
For orientation take the two-legged shtukas of Drinfeld and Lafforgue \cite{Drinfeld,Lafforgue}. Over a parameter scheme $B$ one starts with a rank $r$ bundle on $C\times B$. Two elementary modifications, one up and one down, relate it to its pullback by Frobenius on $B$ and the identity on $C$. The points supporting the modifications are the \emph{legs}.

At distinct legs each choice of a line or hyperplane contributes $r-1$ dimensions. Thus the relative dimension is $2r-2$ and the two moving legs give total dimension $2r$. It is the middle cohomology of the fibres that enters the cuspidal correspondence.

Over a number field there is no Frobenius, and no such moduli space is known.
The source does not construct a space.
It constructs what the argument needs from one: intersection numbers of $2r$ divisors, an inequality of Hodge index type in the middle degree, and an action of $\GL_r(\A_F)$ under which the numbers are multiplied by $|\det h|^r$.
We call this package \emph{numerical shtukas}.
The source's name is \lean{Shtukas}; we add the adjective because the package contains no bundle, no Frobenius and no leg.
Two legs, and a flow in place of Frobenius, appear only inside the construction (Table~\ref{tab:shtuka}).

\subsection{Polytopes of exponents and their intersection numbers}\label{ss:sht-toric}

The divisors are of a special kind, and it is best to see the classical model first.

Let $f_1,\dots,f_d$ be Laurent polynomials in $d$ variables, and let $P_i\subset\R^d$ be the Newton polytope of $f_i$, the convex hull of the exponents of its monomials.
Bernstein and Kushnirenko \cite{Bernstein} proved that, for generic coefficients, the number of common zeros of $f_1,\dots,f_d$ in $(\C^\times)^d$ is
\begin{equation}\label{eq:bkk}
\#\{f_1=\dots=f_d=0\}=d!\,V(P_1,\dots,P_d),
\end{equation}
where $V$ is the \emph{mixed volume}: $d!\,V(P_1,\dots,P_d)$ is the coefficient of $t_1\cdots t_d$ in the polynomial $\operatorname{vol}(t_1P_1+\dots+t_dP_d)$. In particular $V(P,\ldots,P)=\operatorname{vol}(P)$ and the coefficient is $d!\operatorname{vol}(P)$.
So a polytope of exponents behaves as a divisor class, and \eqref{eq:bkk} is the intersection number of $d$ such classes.

A polytope $P$ is determined by its \emph{support function} $h_P(G)=\max_{m\in P}G(m)$, a function of the linear form $G$ on $\R^d$.
Use the negative of the valuation, $G(m)=-\operatorname{ord}(x^m)$. Then the maximum $h_P(G)$ is the pole order of a generic polynomial with exponents in $P$. Genericity prevents cancellation among the terms of maximal pole order.
A linear function $G\mapsto G(m)$ is the divisor of the monomial $x^m$, a principal divisor.
Differences $h_P-h_Q$ are the divisors that can be written with monomials; they are called \emph{toric}.

The source uses the same language, with the lattice $\Z^d$ of exponents replaced by a space of test functions.
Put $n=r[F:\Q]$, and identify $\A_F^r$ with $\A_\Q^n$.
Schwartz--Bruhat functions are defined in Section~\ref{ss:forms}.
The space of \emph{exponents} is
\begin{equation}\label{eq:exponents}
E=\Bigl\{\varphi\colon\A_F^r\to\R\ \text{a Schwartz--Bruhat function with}\ \varphi(0)=0\ \text{and}\ \int\varphi=0\Bigr\}.
\end{equation}
The ``monomial'' with exponent $\varphi$ is the unit $u(\varphi)$ of \eqref{eq:unit} below, and the two conditions in \eqref{eq:exponents} are explained there.
A \emph{valuation} is an additive map $G\colon E\to\R$.
A \emph{polytope} is a function on valuations of the form $P(G)=\max_{\varphi\in s}G(\varphi)$, for a finite nonempty set $s\subset E$.
A \emph{toric divisor} is a difference of two polytopes, and $D\ge0$ means that $D(G)\ge0$ for all $G$.

The \emph{ring of classes} is the commutative $\R$-algebra generated by symbols $[D]$, one for each toric divisor, with three kinds of relations:
\begin{equation}\label{eq:chow}
[D+D']=[D]+[D'],\qquad\bigl[G\mapsto G(\varphi)\bigr]=0,\qquad[D_1]\cdots[D_k]=0,
\end{equation}
the last whenever $D_1,\dots,D_k\ge0$ and at every valuation at least one of them vanishes.
These say that classes add, that principal divisors are trivial, and that effective divisors with no common point have product zero.

\begin{definition}\label{def:numbers}
\emph{Numbers of degree $d$} on $E$ are a linear functional $I$ on the ring of classes such that $I$ vanishes on a product of $k\ne d$ divisors, and
$I\bigl([D][P_1]\cdots[P_{d-1}]\bigr)\ge0$ for every toric $D\ge0$ and all polytopes $P_1,\dots,P_{d-1}$.
\end{definition}

The second condition says that an effective divisor meets a curve cut out by polytopes in a nonnegative number of points.
Polytopes play the part of ample divisors, or more exactly of \emph{nef} divisors, those whose intersection with every curve is $\ge0$.
We say that a polytope $H$ \emph{dominates} a toric divisor $u$ if $H+u$ and $H-u$ are polytopes.

\source{\lean{IsPolytope}, \lean{IsToric}, \lean{Chow}, \lean{Numbers}: \at{GaussianModel/AllRanks/Toric/Defs.lean}{12--40}; \lean{Exponent}: \at{GaussianModel/AllRanks/TestFunctions/Defs.lean}{12--15}; \mkread}

\subsection{The statement}\label{ss:sht-statement}

\begin{definition}\label{def:shtukas}
\emph{Numerical shtukas of rank $r$ over $F$} are numbers $I$ of degree $2r$ on the space $E$ of \eqref{eq:exponents}, with the following properties.
\begin{enumerate}[label=(S\arabic*),leftmargin=2.6em]
\item \emph{(Sign.)} There is a constant $c_1$ with the following property.
Let $H$ be a polytope, and let $\xi$ be a real combination of products of $r$ divisors dominated by $H$.
Suppose that
\begin{equation}\label{eq:sht-Hxi}
[H]\,\xi=\sum_a\alpha_a\,[D_a]\,[u_{a,1}]\cdots[u_{a,r}]
\end{equation}
with real $\alpha_a$, with $D_a\ge0$, and with all $D_a$ and $u_{a,i}$ dominated by $H$.
Then
\begin{equation}\label{eq:sht-sign}
(-1)^r\,I(\xi^2)\ \ge\ -c_1\,\Bigl(\sum_a|\alpha_a|\sqrt{I\bigl([D_a][H]^{2r-1}\bigr)}\Bigr)^{2}.
\end{equation}
\item \emph{(Covariance.)} For $h\in\GL_r(\A_F)$ and polytopes $\Delta_1,\dots,\Delta_{2r}$,
\begin{equation}\label{eq:sht-act}
I\bigl([h^*\Delta_1]\cdots[h^*\Delta_{2r}]\bigr)=|\det h|^{\,r}\,I\bigl([\Delta_1]\cdots[\Delta_{2r}]\bigr).
\end{equation}
Here $h$ acts on $E$ by its action on $\A_F^r$, $(h^*\Delta)(G)=\Delta(G\circ h)$, and $|\det h|$ is the adelic absolute value of the determinant.
On functions we use $(h\varphi)(x)=\varphi(h^{-1}x)$.
\item \emph{(Places.)} The numbers are computed by valuations of a specific kind.
A \emph{chain} $c$ (Section~\ref{ss:sht-places}) gives a real number $c(\varphi)$ for every exponent $\varphi$, and hence a value $D(c)$ for every toric divisor $D$.
It is \emph{fixed} if $c(a\varphi)=c(\varphi)$ for all $a\in F^\times$.
It has a coordinate $z(c)\ge0$, which measures how $c$ changes under dilation. It also has a real time parameter, and at each admissible time it gives local lattice data with a rank, the number of independent lattice directions. Informally, $c$ is \emph{nondegenerate} if this rank is $n$ at some time before the end of the chain (\lean{InTube}). When $z(c)=0$ this says that one of the closed subgroups of $\A_\Q^n$ attached to $c$ has real parts that span $\R^n$.

For a sequence $(\varphi_i)$ of exponents put $m(c)=\sum_i|c(\varphi_i)|$. Below, $c$ runs over the fixed chains with $m(c)$ finite.
There is an integer $k$ such that the following two statements hold for every sequence with $\sum_iN(\varphi_i)^k\,p_k(\varphi_i)$ finite, where $N$ and $p_k$ measure the finite and the real part of an exponent. The \emph{level} $N(\varphi)$ is the least $N\ge1$ such that $\varphi$ is supported on points with finite part in $N^{-1}\hat\Z^n$ and invariant under translation by $N\hat\Z^n$, and $p_k(\varphi)$ is the supremum, over the real variable $x$ and the finite variable, of $(1+|x|)^k$ times the size of the derivatives of $\varphi$ in $x$ of orders $0,\dots,k$.

First, there is a constant $C$, depending on the sequence, with the following property. Let $\varepsilon>0$, let $D$ be a toric divisor with $D(c)\ge-\varepsilon\,m(c)$ for all $c$, and let $\Delta_1,\dots,\Delta_{2r-1}$ be polytopes with $|\Delta_j(c)|\le m(c)$ for all $c$. Then $I([D][\Delta_1]\cdots[\Delta_{2r-1}])\ge-C\varepsilon$.

Second, there is a nondegenerate fixed chain $c_0$ with $m(c_0)$ finite, the \emph{exceptional chain} of the sequence, which the numbers detect. Let $f\ge0$ be a function on chains, and let $D_1,D_2,\dots$ be toric divisors with $|f(c)-D_j(c)|\le\varepsilon_j\,m(c)$ for all $c$, where $\varepsilon_j\to0$. Suppose that $I([Z][D_j][\Delta_1]\cdots[\Delta_{2r-2}])\to0$ for all polytopes $\Delta_i$ and for every polytope $Z$ which on all chains is a constant multiple of $z$. Then $f(c_0)=0$.
\end{enumerate}
\end{definition}

Property (S1) is the analogue of the Hodge index theorem.
If $[H]\xi=0$, the class $\xi$ is \emph{primitive} for $H$, which plays the part of the ample class of the classical theorem. Then the right side of \eqref{eq:sht-sign} is zero, and the inequality reads $(-1)^r\xi^2\ge0$.
For $r=1$ this is the Hodge index theorem on a surface \cite[V.1.9]{Hartshorne}.
For a smooth projective variety of dimension $2r$ over $\C$ it is one of the Hodge--Riemann bilinear relations \cite[Ch.~0, \S7]{GH}.
For varieties over a finite field the corresponding statement is Grothendieck's standard conjecture of Hodge type, which is open \cite{Grothendieck}.
The right side of \eqref{eq:sht-sign} is a remainder that measures how far $\xi$ is from primitive; Section~\ref{sec:grh} needs it, because the classes that come from a zero are primitive only in a limit.

Property (S2) carries the arithmetic.
A scalar matrix $h$ at the archimedean places with $|\det h|=e^{a}$ plays the part of Frobenius, and $e^{ra}$ the part of $q$.

The exact forms of (S3) are \lean{SeesChains} and \lean{SeesChain}.
Its use in Section~\ref{sec:grh} is to show that one particular intersection number, a sum of squares over lattices, is not zero.

\begin{theorem}[\lean{nonempty\_shtukas}]\label{thm:shtukas}
For every number field $F$ and every $r\ge2$ there exist numerical shtukas of rank $r$ over $F$.
\end{theorem}

\source{\lean{Shtukas}: \at{GaussianModel/AllRanks/Defs/Shtukas.lean}{14--34}; times and nondegenerate chains: \at{GaussianModel/AllRanks/Chain/Times.lean}{11--23}, \at{GaussianModel/AllRanks/Chain/Tube.lean}{27--62}; \lean{Numbers.Signed}: \at{GaussianModel/AllRanks/Toric/Defs.lean}{42--47}; \lean{nonempty\_shtukas}: \at{GaussianModel/AllRanks/ModeratePlaces/Main.lean}{12--21}; statements and the assembly \mkread}

The rest of the section describes the construction, in four steps.
We read the definitions, the statements of the intermediate results, and the short proofs; the long proofs are listed at the end.

\subsection{Step 1: sections with zeros on an adelic lattice}\label{ss:sht-field}

The model of Section~\ref{sec:model} contains spaces of polynomials in one variable with prescribed zeros, with ranks given by Riemann--Roch on the line: the polynomials of degree less than $cN$ that vanish to order $\psi_jN$ at given points $s_j$ form a space of rank $\max(c-\sum_j\psi_j,0)$, after division by $N$.
Here $N\to\infty$ along the scale of the model, and $c\le1$ and $\psi_j\ge0$ are real.

\source{\lean{model}, its rank and its description by jets: \at{GaussianModel/AllRanks/AmbientModel/MonomialModel.lean}{25, 106, 159}; statements \mkread}

The construction places the zeros on a lattice.
A \emph{far point} is a pair $x=(g,\alpha)$ with $g\in\GL_n(\A_\Q)$ and $\alpha\in\Qbar^{\,n}$.
It gives a lattice and a map to the line:
\begin{equation}\label{eq:farpoint}
\Lambda_g=\{gt:\ t\in\Q^n\}\subset\A_\Q^n,\qquad\sigma_x(t)=t_1\alpha_1+\dots+t_n\alpha_n\in\Qbar .
\end{equation}
We call $\sigma_x(t)$ the \emph{site} of the lattice point $gt$.
For a continuous function $\psi$ of compact support on $\A_\Q^n$ and a real $c$, the far point gives the space
\begin{equation}\label{eq:farmodel}
\Gamma_x(\psi,c)=\bigl\{\text{polynomials of degree}<c\,\delta(g)N\ \text{vanishing to order}\ \psi(gt)N\ \text{at}\ \sigma_x(t),\ \text{for all}\ t\in\Q^n\bigr\},
\end{equation}
where $\delta(g)=|\det g|^{-1}$ is the density of $\Lambda_g$. Where $\psi(gt)$ is negative no condition is imposed.
If several lattice points have the same site, their positive orders are added; for generic $\alpha$ the sites in the support of $\psi$ are distinct.
So $\psi$ prescribes a divisor on the line, supported on the sites, through its values on the lattice.

Two conditions tie the far point to the field $F$.
The lattice must be an $F$-subspace of $\A_F^r$; equivalently $g=h\gamma$ with $h\in\GL_r(\A_F)$ and $\gamma\in\GL_n(\Q)$.
And $\sigma_x$ must be $F$-linear, for a fixed embedding of $F$ in $\Qbar$, so that the sites form a set $F\alpha_1'+\dots+F\alpha_r'$.

Now let the lattice become dense: $g$ \emph{recedes} if every point of $\A_\Q^n$ is eventually within any given neighbourhood of $\Lambda_g$.
An example is $g=(X^{-1},1)$, the scalar $X^{-1}$ at the real place and $1$ at the finite places, with $X\to\infty$.
Then sums over the lattice become integrals:
\begin{equation}\label{eq:riemannsum}
\delta(g)^{-1}\sum_{t\in\Q^n}\psi(gt)\ \longrightarrow\ \int_{\A_\Q^n}\psi .
\end{equation}
This is the only fact about lattices used at this point, and it is elementary.
For $\psi\ge0$ it gives the rank of a single space. Divided by $\delta(g)N$, the rank of $\Gamma_x(\psi,c)$ is
\begin{equation}
\max\Bigl(c-\delta(g)^{-1}\sum_{t\in\Q^n}\psi(gt),\,0\Bigr)\ \longrightarrow\ \max\Bigl(c-\int_{\A_\Q^n}\psi,\,0\Bigr),
\end{equation}
as in the rank formula \eqref{eq:rkK} of Section~\ref{sec:weil}.

\source{\lean{FarPoint}, \lean{site}, \lean{model}: \at{GaussianModel/AllRanks/ShtukaField/FarPoints.lean}{79--109}; \lean{recedingFilter}: \at{GaussianModel/AllRanks/ShtukaField/RecedingLattices.lean}{11--34}; \eqref{eq:riemannsum}: \at{GaussianModel/AllRanks/ShtukaField/LatticeEquidistribution.lean}{109--133}; definitions \mkread, \eqref{eq:riemannsum} \mkstmt}

\begin{proposition}[the shtuka field]\label{prop:shtfield}
Fix the ambient model.
Let $t$ be a rank test: a finite configuration built from the spaces $\Gamma_x(\psi,c)$, whose rank is a function of the far point $x=(g,\alpha)$.
Then the least value of $t$ over the admissible $\alpha$ converges as $g$ recedes through lattices that are $F$-subspaces.
(The least value plays the part of the value at a generic point.)
The limiting spaces generate a field $\mathrm{Sht}$ in the sense of Section~\ref{sec:model}, in which every test takes its limiting value.
It is independent of the choices in this sense: it embeds, compatibly with the tests, in every field with spaces that realise the limiting values.
\end{proposition}

\source{\lean{exists\_tendsto\_leastCount}: \at{GaussianModel/AllRanks/ShtukaField/Refinements/Main.lean}{72}; \lean{Sht}: \at{GaussianModel/AllRanks/ShtukaField/Defs.lean}{95--108, 160, 239}; the convergence is a \mkstmt, the definition of $\mathrm{Sht}$ and its independence \mkread}

The field $\mathrm{Sht}$ stands for the function field of the missing moduli space.
It has the following structure, and each item has a counterpart for Drinfeld's shtukas.

\emph{The flow.}
For real $\xi$, multiply the degree bound and all the vanishing orders in \eqref{eq:farmodel} by $e^\xi$.
On divisors this is $D\mapsto e^\xi D$.
It is the counterpart of the pull-back by Frobenius, which multiplies degrees by $q$ (compare \eqref{eq:twists}).

\emph{The action of $\GL_r(\A_F)$.}
The element $h$ replaces the lattice $\Lambda_g$ by $\Lambda_{h^{-1}g}$.
The elements of $F^\times$ act trivially, because they preserve the lattice.

\emph{The two legs.}
Let $K_0$ be the field generated by the spaces \eqref{eq:farmodel} at the special far point $g=1$, with sites in $F$ itself.
It plays the part of the function field of the curve.
There are two embeddings $\ell_1,\ell_2$ of $K_0$ in $\mathrm{Sht}$, and
\begin{equation}\label{eq:legs}
h\cdot\ell_1(Z)=\ell_1(Z),\qquad h\cdot\ell_2(Z)=\ell_2\bigl(\mathrm{fl}_{\log|\det h|}Z\bigr)\qquad(h\in\GL_r(\A_F)),
\end{equation}
where $\mathrm{fl}_\xi$ is the flow on $K_0$.
So the group moves the second leg by a power of ``Frobenius'' and fixes the first, as a partial Frobenius does on Drinfeld's moduli space.

\emph{The mirror.}
There is an automorphism $\mu$ of $\mathrm{Sht}$ that exchanges the two legs.
On lattices it is the duality $g\mapsto g^{-T}$ (inverse transpose), and on exponents it is the real part of the Fourier transform, that is, the Fourier transform itself when the exponent is even.
It satisfies
\begin{equation}\label{eq:mirror}
\mathrm{fl}_\xi\circ h\circ\mu=\mu\circ\mathrm{fl}_{\xi+\log|\det h|}\circ h^{-T}.
\end{equation}
It is the counterpart of the transposition of correspondences.
The source constructs it by reducing the model modulo primes $p\to\infty$, where a genuine Frobenius is available.

\source{flow and action: \at{GaussianModel/AllRanks/ShtukaField/FarPoints.lean}{42--44}, \at{GaussianModel/AllRanks/ShtukaField/Defs.lean}{210--287}; legs and \eqref{eq:legs}: \at{GaussianModel/AllRanks/ShtukaField/Legs.lean}{13--49}; \eqref{eq:mirror}: \at{GaussianModel/AllRanks/MirrorAutomorphism/Main.lean}{20}; the first two \mkread, the existence of the legs and of the mirror \mkstmt}

\subsection{Step 2: units, and numbers as rates of growth}\label{ss:sht-numbers}

For an exponent $\psi\in E$ the \emph{unit} of $\psi$ is, informally, the product over the lattice
\begin{equation}\label{eq:unit}
u(\psi)=\prod_{t\in\Q^n,\ t\ne0}\sigma_x(t)^{\,\psi(gt)N}.
\end{equation}
Let $T$ be the coordinate on the line.
The rational function with the divisor prescribed by $\psi$ is $\prod_t(T-\sigma_x(t))^{\psi(gt)N}$, and $u(\psi)$ is, up to sign, its value at $T=0$.
It is a number that depends on $\alpha$, and we regard it as a function of the far point $x$; it does not involve the variable of the line.
The condition $\psi(0)=0$ is needed because $\sigma_x(0)=0$.
The condition $\int\psi=0$ says, by \eqref{eq:riemannsum}, that the exponents add up to zero in the limit, so that $u(\psi)$ is homogeneous of degree zero in $\alpha$: a function, and not a section of a nontrivial bundle.
In $\mathrm{Sht}$ the units exist approximately: for every $\varepsilon>0$ and finitely many heights there is an invertible element that represents $u(\psi)$ up to $\varepsilon$. So $u(\psi)$ stands for a sequence of invertible elements.
In the limit it is multiplicative in $\psi$, invariant under $F^\times$, and compatible with the flow: $u(t\psi)$ is the image of $u(\psi)$ under $\mathrm{fl}_{\log t}$.

For $F=\Q$ and $r=2$, with $\psi=\psi_\infty\otimes1_{\hat\Z^2}$ and $g=(X^{-1},1)$, the product \eqref{eq:unit} is $\prod(t_1\alpha_1+t_2\alpha_2)^{N\psi_\infty(t/X)}$ over $t\in\Z^2$, $t\ne0$: a product over the lattice $\Z\alpha_1+\Z\alpha_2$ of the kind that defines the Weierstrass $\sigma$-function, with a smooth cut-off.
(The comparison is ours.)

The units are the monomials of Section~\ref{ss:sht-toric}, and the numbers are defined as \eqref{eq:bkk} suggests.
Let $P$ be a polytope with vertices $s\subset E$.
Consider the linear system spanned by the units $u(\psi)$ for $\psi$ in the rational convex hull of $s$, that is, for combinations with rational coefficients, because valuations are only additive.
Kaveh and Khovanskii \cite{KK} showed that, for finite-dimensional spaces of rational functions on a variety of dimension $d$, the number of common zeros of $d$ generic members is governed by the growth of the dimension of the $k$-th power of the space, and that this intersection index is multi-additive.
We use the normalization of the source. The volume $\operatorname{vol}P$ measures the leading growth of these ranks under dilation, with the factor $d!$ placed as follows. Polarization then recovers mixed intersections, just as a quadratic form determines its symmetric bilinear form.
\begin{equation}\label{eq:vol}
\operatorname{vol}P=\frac{I\bigl([P]^d\bigr)}{d!}.
\end{equation}
The degree $d$ is the exponent of growth: the flow $\mathrm{fl}_{\log2}$ multiplies the counting function by $2^d$.

\begin{proposition}[the dimension]\label{prop:dim}
The exponent of growth of every linear system is at most $2r$.
For $r\ge2$ one can choose finitely many heights on $\mathrm{Sht}$, each measuring the degree of a subobject over one of the two legs, and representatives of the units, such that the construction above gives numbers of degree $d=2r$.
They are normalised by requiring that a certain sum of $2r$ segments $[0,\varphi_1]+\dots+[0,\varphi_{2r}]$, a cube, has volume $1$.
The numbers obtained from two such choices are proportional.
\end{proposition}

The upper bound is a statement that subspaces of bounded height on both legs are dense.
The lower bound exhibits $2r$ independent directions:
\begin{equation}\label{eq:dimcount}
2r=(r-1)+(r-1)+1+1.
\end{equation}
A specialisation of $\mathrm{Sht}$ to a variety of dimension $r-1$ gives $r-1$ directions; its image under the mirror gives $r-1$ more; and each leg gives one.
This is the same count as for Drinfeld's shtukas: fibres of dimension $2r-2$ over the two legs.
The hypothesis $r\ge2$ is needed for the first two terms to be present.
Rank one is not covered; it is Section~\ref{sec:rh}.

\source{\lean{Sht.dimLe}, \at{GaussianModel/AllRanks/Growth/Tame.lean}{72}; \lean{Lower.exists\_low}, \lean{Setting.num\_eq\_smul}, \at{GaussianModel/AllRanks/ShtukaLowerBound/Main.lean}{25--39}; \lean{Setting}, \at{GaussianModel/AllRanks/ShtukaLowerBound/Defs.lean}{17--28}; units: \at{GaussianModel/AllRanks/Units/Defs.lean}{158}, \at{GaussianModel/AllRanks/Volume/Units.lean}{16--19}; \eqref{eq:vol}: \at{GaussianModel/AllRanks/Volume/SectionModule.lean}{44}; the construction of the numbers: \at{GaussianModel/AllRanks/Volume/Defs.lean}{57--59, 186--225}; \eqref{eq:dimcount}: \at{GaussianModel/AllRanks/ShtukaLowerBound/Legs.lean}{73--89}; upper bound: \at{GaussianModel/AllRanks/Growth/Tame.lean}{13--72}; definitions and the assembly of \eqref{eq:dimcount} \mkread, the rest \mkstmt}

\subsection{Step 3: covariance from uniqueness}\label{ss:sht-act}

This step is short, and we give it in full, taking from Step 2 one fact (Proposition~\ref{prop:dim}): \emph{the numbers are unique up to a positive scalar.}
More exactly, an automorphism of $\mathrm{Sht}$ that fixes the constants, commutes with the flow, and respects the heights carries the numbers to a positive multiple of themselves (\lean{compare}).

\begin{proposition}[\lean{num\_comap}, \lean{Setting.num\_map}]\label{prop:covariance}
The numbers satisfy \eqref{eq:sht-act}.
\end{proposition}

\begin{proof}
Apply the uniqueness to the action of $h\in\GL_r(\A_F)$.
It gives a positive number $\chi(h)$ with $I(h^*x)=\chi(h)I(x)$ for products $x$ of $2r$ polytopes, and $\chi$ is a character of $\GL_r(\A_F)$.

Apply it to the flow.
The flow $\mathrm{fl}_{\log t}$ multiplies exponents by $t$, hence each polytope by $t$, and the claim is that
\begin{equation}\label{eq:flowdeg}
I\bigl([t\Delta_1]\cdots[t\Delta_{2r}]\bigr)=t^{2r}\,I\bigl([\Delta_1]\cdots[\Delta_{2r}]\bigr)\qquad(t>0).
\end{equation}
For $t=2$ this is the additivity $[2\Delta]=2[\Delta]$ in \eqref{eq:chow}.
For real $t$, uniqueness gives a factor $\chi_0(t)$ in place of $t^{2r}$, multiplicative in $t$; the quotient $\chi_0(t)/t^{2r}$ is a positive character of $\R_{>0}$, equal to $1$ at $t=2$ and bounded for $1\le t\le2$, hence trivial.

Apply it to the mirror.
On exponents the mirror is the real part of the Fourier transform, and $\widehat{h\varphi}=|\det h|\cdot h^{-T}\hat\varphi$. It is enough to use even exponents, on which the mirror is an involution.
So the mirror turns the action of $h$ into the action of $h^{-T}$ followed by multiplication of all exponents by $|\det h|$.
By \eqref{eq:flowdeg} the latter contributes $|\det h|^{2r}$, and therefore
\begin{equation}\label{eq:chidual}
|\det h|^{2r}\,\chi(h^{-T})=\chi(h).
\end{equation}

A homomorphism into the abelian group $\R_{>0}$ kills every commutator. Put $\theta(h)=\chi(h)/|\det h|^r$.
Since $|\det h^{-T}|=|\det h|^{-1}$, equation \eqref{eq:chidual} says $\theta(h^{-T})=\theta(h)$.
If $h$ is symmetric then $h^{-T}=h^{-1}$, so $\theta(h)^{-1}=\theta(h)$, and $\theta(h)=1$ because $\theta$ is positive.
A character of $\GL_r(\A_F)$ that is trivial on symmetric matrices is trivial (\lean{eq\_one\_of\_symmetric}): it is trivial on diagonal matrices and on all commutators, in particular on those of diagonal with elementary matrices. With $a=2$, the commutator of $\operatorname{diag}(a,1)$ with the elementary matrix of entry $x$ has entry $(a-1)x=x$, so these are all the elementary matrices. Diagonal and elementary matrices generate $\GL_r(\A_F)$, as over a field, because for coprime elements $a,b$ of $\A_F$ some $a+tb$ is invertible.
Hence $\theta=1$, which is \eqref{eq:sht-act}.
\end{proof}

\source{\lean{compare}, \lean{exists\_character}, \lean{vol\_smul}, \lean{num\_comap}: \at{GaussianModel/AllRanks/ShtukaLowerBound/DeterminantScaling.lean}{29--118}; \lean{num\_comap} is for numbers built from heights of a special shape (the second leg of a height, or the mirror image of one); \lean{Setting.num\_map}, \at{GaussianModel/AllRanks/ShtukaLowerBound/Main.lean}{41--47}, removes the restriction by the proportionality of Proposition~\ref{prop:dim}; \lean{eq\_one\_of\_dual}: \at{GaussianModel/AllRanks/ShtukaLowerBound/SelfDualCharacter.lean}{13--17}; \lean{eq\_one\_of\_symmetric}: \at{GaussianModel/AllRanks/ShtukaLowerBound/SymmetricGenerators.lean}{73}; \mkread, except the last, of which we read the statement and supply the reason}

\begin{keyidea}
No intersection number is computed.
The weight $|\det h|^r$, which in Section~\ref{sec:grh} becomes the critical line $\Re w=r/2$, is forced by two symmetries: homogeneity of degree $2r$ under the flow, and Fourier duality, which pairs $h$ with $h^{-T}$.
The exponent $r$ is half the dimension, as $q^{1/2}$ is the square root of the degree of Frobenius on a surface.
\end{keyidea}

\subsection{Step 4: the sign inequality}\label{ss:sht-sign}

This is the deepest step, and the one we know least well.
We describe the skeleton, which we read, and say what it rests on.

On any finite set of exponents, the numbers are those of a \emph{variety} in a sense defined by the source: a function field over a ground field of characteristic zero (in the sense of Section~\ref{sec:model}), with section modules for polytopes and an asymptotic Riemann--Roch formula $\rk\Gamma(D)=I([D]^d)/d!$.
It is not a scheme.
Such varieties have products, with volumes multiplicative, and can be multiplied by projective lines.
One more property is used: for real $t\in[0,1]$ the numbers of a segment $[0,t\varphi]$ against fixed segments stay bounded, so that they are linear in $t$. It follows from the first statement of (S3), which is proved without (S1).

\emph{The vanishing statement.}
On a product, let $\varpi=D+D'$ be a fibre class written as a sum of two effective divisors.
If a class $\phi$ is killed by $\varpi$, and a class $q$ is zero at the valuations where both $D$ and $D'$ are positive, then $I(\text{fibres}\cdot D\cdot q\cdot\phi)=0$.
The source proves this by realising classes as Euler characteristics of sheaves over a ring with a length function, and using that a length is nonnegative, for $q$ and for $-q$.
This takes the place of the Lefschetz theorems in the classical proof of the Hodge--Riemann relations.

\emph{The power argument.}
Let $\xi$ be primitive, $[H]\xi=0$.
We say that $\xi$ has \emph{ratio} $\rho$ if $H$ is a sum of effective divisors $Y_1,\dots,Y_m$ and there are classes $\psi_1,\dots,\psi_m$ such that
\begin{equation}\label{eq:ratio}
[H]\,\psi_j=\xi\ \text{ where } Y_j\ne0,\qquad \sum_j[Y_j]\,\psi_j=\rho\,\xi .
\end{equation}
Two facts are used.
First, ratios add under exterior products: if $\xi$ and $\xi'$ have ratios $\rho$ and $\rho'$ with $H$ and $H'$, then $\xi\xi'$ has ratio $\rho+\rho'$ with $H+H'$, the classes $\psi_j\xi'$ and $\psi'_j\xi$ serving for the divisors $Y_j$ and $Y'_j$.
Second, by the vanishing statement, a class of ratio $2$ has square zero against the fibres.

Suppose now that \eqref{eq:sht-sign} fails.
After multiplying by projective lines and blowing up (in the source's sense of a variety) along the cycles $[u_{a,1}]\cdots[u_{a,r}]$ of \eqref{eq:sht-Hxi}, which removes the non-primitive part at the price of the remainder, one has a primitive class whose square has the wrong sign.
The wrong sign is what allows small ratios: the $Y_j$ must be effective, and the coefficients that make them so are positive exactly in this case.
The result is a number $s\ne0$ and, for every small $\rho>0$, a class $\xi_\rho$ of ratio $\rho$ with $\xi_\rho^2=s\cdot[\text{point}]$.

Take $\rho=2/p$ on each factor of the $p$-th power of the variety.
The product class has ratio $2$, so its square is zero.
But its square is $s^p$ times a point, and $s\ne0$.

\source{\lean{Variety}: \at{GaussianModel/AllRanks/Variety/Defs.lean}{44--109}; \lean{Variety.lefschetz}: \at{GaussianModel/AllRanks/LefschetzLift/Main.lean}{9--35}; \lean{Sign.signed} and \lean{Problem.IsToric.sign}: \at{GaussianModel/AllRanks/HodgeSign/Main02.lean}{84--106, 148--190}; \lean{HasString.mem\_kernel}: \at{GaussianModel/AllRanks/HodgeSign/String.lean}{8--48}; skeleton \mkread, the lemmas \lean{hasSeed}, \lean{mem\_kernel}, \lean{liftable} \mkstmt}

We cannot say more about why this works.
The analogous statement for varieties over finite fields is an open conjecture, as noted after Definition~\ref{def:shtukas}, and we did not find the point of the argument at which characteristic zero, or the special nature of these varieties, is essential.
Of all the steps in Sections~\ref{sec:shtukas} and \ref{sec:grh}, this is the one most in need of an independent reading.

\subsection{Places, and the assembly}\label{ss:sht-places}

Property (S3) comes from a description of intersection numbers with curves.
For a polytope $H\ge0$ that is large enough there are a measure space of valuations $G_x$ of the units and an inequality
\begin{equation}\label{eq:places}
\int P(G_x)\,d\mu(x)\ \le\ I\bigl([P][H]^{2r-1}\bigr)\qquad(P\ \text{a polytope},\ 0\le P\le H),
\end{equation}
with equality for a segment $[0,\varphi]\le H$ for which $H-[0,\varphi]$ is a polytope.
This is the statement that a divisor meets a curve in its points, counted with the valuations at those points.
For any countable set of exponents, almost every $G_x$ agrees on it with $-c$ for a \emph{chain} $c$, a pair of dual families of measures on $\A_\Q^n$, and the chain is fixed by $F^\times$ because the units are.
An exceptional chain is a limit of orders of vanishing at places of a special kind.

\source{\lean{HasPlaces}: \at{GaussianModel/AllRanks/ModeratePlaces/Majorant.lean}{118--124}; \lean{Value.hasChains}: \at{GaussianModel/AllRanks/Values/Main.lean}{19--50}; \lean{nonempty\_farChains}: \at{GaussianModel/AllRanks/ModeratePlaces/Exceptional.lean}{13--59}; \mkstmt}

Theorem~\ref{thm:shtukas} is the assembly of Proposition~\ref{prop:dim} and \eqref{eq:vol} (the numbers), Step~4 (S1), Proposition~\ref{prop:covariance} (S2) and this subsection (S3), over the ambient model supplied by \lean{exists\_arith}. The boundedness needed in Step~4 comes from the first statement of (S3).
The numbers of the theorem are those of Proposition~\ref{prop:dim} pulled back by $\varphi\mapsto-\varphi$, so that chains appear in (S3) with their own sign.

\begin{example}\label{ex:sht}
Take $F=\Q$ and $r=2$, so $n=2$ and $E$ consists of the Schwartz--Bruhat functions on $\A_\Q^2$ with $\varphi(0)=0$ and $\int\varphi=0$.
The numbers have degree $4$: two directions from the legs, one from the fibre, one from its mirror.
The middle degree is $2$, and (S1) is an inequality $I(\xi^2)\ge-(\text{remainder})$ for classes $\xi$ that are products of two divisors.
Under the scalar matrix $h=e^{a/2}$ at the real place, $|\det h|=e^a$, and all numbers are multiplied by $e^{2a}$.

A zero $\rho$ of the $L$-function of a Maass form will give, in Section~\ref{sec:grh}, a class $\xi$ which in a suitable sense is multiplied by $e^{wa}$ under $h$, with $w=\tfrac32-\rho$. The conjugate class $\xi^*$ is then multiplied by $e^{\bar wa}$. So the number $I(\xi\xi^*)$ is multiplied by $e^{2a}$ and also by $e^{2a\Re w}$. It is therefore zero unless $\Re w=1$, that is $\Re\rho=\tfrac12$.
\end{example}

\begin{simpler}
We see no shorter route to Theorem~\ref{thm:shtukas}, but two parts of the exposition could lean on the literature.
The classical comparison for Step~2 is the intersection index of Kaveh and Khovanskii \cite{KK}. Extending that theory to the objects of Section~\ref{sec:model} would require a separate argument.
The Hodge--Riemann relations suggest the sign in (S1) for primitive classes. The source also needs a quantitative estimate away from primitivity. Log-concavity for mixed volumes concerns divisors and supplies no such estimate for classes of higher codimension.
\end{simpler}

\begin{notread}
The existence of the ambient model (\lean{exists\_arith}, \at{GaussianModel/AllRanks/AmbientModel/Existence.lean}{8}).
The proof imports constructions used in Section~\ref{sec:ramanujan}, but neither its theorem file nor the one of Section~\ref{sec:ranktwo}. See Appendix~\ref{app:imports}.
We did not trace what the existence proof uses beyond this.
The convergence in Proposition~\ref{prop:shtfield}.
The construction of the legs, of the mirror, and of the units.
The upper bound in Proposition~\ref{prop:dim} and the dimension $r-1$ of the specialisation.
In Step~4, everything below the skeleton.
The proofs behind \eqref{eq:places}.
Within the directories of this section we found no use of a bound for Satake parameters and no use of a Riemann hypothesis; the one import from the theory of zeros is Mertens's theorem, used for a bound on heights and for a choice of primes.
\end{notread}

\setcounter{section}{11}
\section{No zero off the line}\label{sec:grh}

This section proves the Riemann hypothesis for the $L$-function of a cusp form on $\GL_r$ over a number field, $r\ge2$, from the numerical shtukas of Section~\ref{sec:shtukas}.
The argument is Weil's, with Frobenius replaced by a dilation.

\subsection{The statements}\label{ss:grh-statements}

Let $F$ be a number field and $r\ge2$.
In this section a \emph{cusp form} on $\GL_r$ over $F$ is a nonzero, continuous, bounded function $f$ on $\GL_r(F)\backslash\GL_r(\A_F)$ which is cuspidal in the sense of \eqref{eq:cuspidal}, together with a finite set $S$ of finite places such that, for $v\notin S$, the function $f$ is invariant on the right under $\GL_r(\mathcal O_v)$ and is an eigenfunction of the Hecke operators \eqref{eq:hecke} at $v$, with Satake parameters $\alpha_{v,1},\dots,\alpha_{v,r}$ (Section~\ref{ss:forms}).
Nothing is assumed at the archimedean places, and no central character, smoothness or finiteness condition is imposed: Maass forms are included.
Boundedness fixes the normalisation, so that the critical line is $\Re s=\tfrac12$.

\begin{theorem}[\lean{riemannHypothesis}]\label{thm:grh-partial}
Let $f$ be a cusp form on $\GL_r$ over $F$, $r\ge2$.
The partial Euler product
\begin{equation}\label{eq:grh-partial}
L^S(s,f)=\prod_{v\notin S}\ \prod_{i=1}^{r}\bigl(1-\alpha_{v,i}\,q_v^{-s}\bigr)^{-1}\qquad(\Re s>1)
\end{equation}
is the restriction of an entire function, and this function has no zero in the half-plane $\Re s>\tfrac12$.
\end{theorem}

The second statement is two-sided.
It concerns the zeta integrals of Godement and Jacquet,
\begin{equation}\label{eq:GJ12}
Z(\Phi,f,s)=\int_{\GL_r(\A_F)}\Phi(g)\,f(g)\,|\det g|^{\,s+\frac{r-1}2}\,dg\qquad(\Re s>r),
\end{equation}
formed with the cusp form $f$ itself and a Schwartz--Bruhat function $\Phi$ on the $r\times r$ matrices, as in \eqref{eq:GJ}.
The source takes $\Phi$ to be a product of a Schwartz function at the archimedean places and a locally constant function of compact support at the finite places; the statements below pass to sums of these by linearity.

\begin{theorem}[\lean{criticalLine}]\label{thm:grh-line}
Each $Z(\Phi,f,s)$ continues to an entire function of $s$.
If $Z(\Phi,f,\rho)=0$ for every $\Phi$, then $\Re\rho=\tfrac12$.
\end{theorem}

\source{\at{GaussianModel/AllRanks/Statement.lean}{9--44}; \lean{IsCuspForm}, \lean{HasSatake}: \at{GaussianModel/Ramanujan/Statement.lean}{21--65}; \at{GaussianModel/AllRanks/Main.lean}{7--9}; the reduction to shtukas: \at{GaussianModel/AllRanks/HodgeSign/Main.lean}{10--18}; statements \mkread}

The $L$-function in Theorem~\ref{thm:grh-partial} is partial and the theorem is one-sided; Theorem~\ref{thm:grh-completed} below removes both restrictions, with further inputs.
Rank one is not covered by the argument; it is Section~\ref{sec:rh}.

\subsection{The idea}\label{ss:grh-idea}

Weil's proof for a curve, in the form of Section~\ref{ss:weil}, is an argument of linear algebra.
We isolate it.
In this calculation the Hermitian form is linear in the first variable.

\begin{lemma}\label{lem:jordan}
Let $V$ be a complex vector space with a positive semidefinite Hermitian form $\langle\ ,\ \rangle$, and let $T$ be a linear map of $V$ with $\langle Tx,Ty\rangle=\lambda\langle x,y\rangle$ for all $x,y$, where $\lambda>0$.
Suppose that $(T-\mu)^{o+1}v=0$ for some $o\ge0$.
If $|\mu|^2\ne\lambda$, then $\langle v,y\rangle=0$ for every $y\in V$.
\end{lemma}

\begin{proof}
Put $v_j=(T-\mu)^jv$, so that $Tv_j=\mu v_j+v_{j+1}$ and $v_{o+1}=0$.
Then
\begin{equation}\label{eq:jordan}
\lambda\langle v_i,v_j\rangle=\langle Tv_i,Tv_j\rangle=|\mu|^2\langle v_i,v_j\rangle+\mu\langle v_i,v_{j+1}\rangle+\bar\mu\langle v_{i+1},v_j\rangle+\langle v_{i+1},v_{j+1}\rangle .
\end{equation}
By descending induction on $i+j$ the last three terms vanish, so $(\lambda-|\mu|^2)\langle v_i,v_j\rangle=0$.
Hence $\langle v,v\rangle=0$, and the Cauchy--Schwarz inequality gives $|\langle v,y\rangle|^2\le\langle v,v\rangle\langle y,y\rangle=0$.
\end{proof}

For a curve over $\F_q$, $V$ is the space of divisor classes on $C\times C$ orthogonal to the two fibres, the form is minus the intersection number (positive semidefinite by the Hodge index theorem), $T$ is the pull-back by $\mathrm{Fr}_q\times1$, the Frobenius of the first factor, which has degree $q$, so that $\lambda=q$.
Table~\ref{tab:grh-dict} gives the dictionary for a cusp form.

\begin{table}[ht]
\tablefont
\begin{tabularx}{\textwidth}{@{}L{0.36\textwidth}Y@{}}
\toprule
Weil, for a curve over $\F_q$ & This section \\
\midrule
the surface $C\times C$; divisor classes & numerical shtukas of degree $2r$; classes of codimension $r$ \\
the two fibre classes & two classes $z$, $z'$ with $z^2=0$ \\
the Hodge index theorem & the sign inequality (S1), with its remainder \\
Frobenius, of degree $q$ & a dilation $h$ with $|\det h|=e^{a}$; the functional $I$ is multiplied by $e^{-ra}$ (S2), with the inverse action used below \\
transposition of correspondences & the reflection $R$ (lattice duality) \\
an eigenvalue $\mu$, $|\mu|=q^{1/2}$ & a zero; the dilation acts by $e^{-wa}$, and $\Re w=r/2$ \\
a finite-dimensional space & a complete normed algebra; classes are moments of series \\
\bottomrule
\end{tabularx}
\caption{Dictionary between Weil's proof and the proof of Theorem~\ref{thm:grh-partial}. The comparison is ours.}\label{tab:grh-dict}
\end{table}

Three things have to be done.
The linear algebra lemma is a guide. Step~5 must allow remainders in the substitution for its sign hypothesis.
A zero must be turned into a class $\xi$ on which the dilation acts through a Jordan block with eigenvalue $e^{-wa}$ (Steps~1--3).
The two numbers of the lemma must be computed: $\langle\xi,\xi\rangle$, which the lemma forces to vanish, and one pairing $\langle\xi,y\rangle$, shown not to vanish (Step~4).
The lemma must be proved with the sign inequality in place of semidefiniteness (Step~5).

The variable $s$ is that of \eqref{eq:grh-partial}; the exponent in \eqref{eq:GJ} is $s+\tfrac{r-1}2$; the argument runs in the dual variable
\begin{equation}\label{eq:w}
w=\tfrac{r+1}2-s,\qquad\text{so that}\quad\tfrac12<\Re s<1\iff\tfrac{r-1}2<\Re w<\tfrac r2 .
\end{equation}

\subsection{Step 1: the partial \texorpdfstring{$L$}{L}-function is entire, and three regions}\label{ss:grh-entire}

Poisson summation \eqref{eq:fourier} on the space of matrices gives the continuation and the functional equation of the zeta integrals, as for Riemann's zeta function \cite{GJ}:
\begin{equation}\label{eq:GJfe}
Z(\Phi,f,s)=Z(\hat\Phi,f^\iota,1-s),\qquad f^\iota(g)=f(g^{-T}).
\end{equation}
Cuspidality removes the boundary terms, so each $Z(\Phi,f,s)$ is entire.

If $\Phi$ is the characteristic function of the integral matrices at each $v\notin S$, the integral over the places outside $S$ is the Euler product, by \eqref{eq:GJlocal}, and
\begin{equation}\label{eq:ZLB}
Z(\Phi,f,s)=L^S(s,f)\cdot B_S(\Phi,f,s),
\end{equation}
where $B_S$ is the same integral taken over $\GL_r$ of the places in $S$ and at infinity, times $\prod_{v\notin S}\GL_r(\mathcal O_v)$.
Choose $g$ with $f(g)\ne0$ and put $f_g(x)=f(gx)$, so that $f_g$ is not zero at the identity. With $a=s+\frac{r-1}2$, the substitution $y=gx$ gives
\begin{equation}\tag{\ref*{eq:ZLB}$'$}\label{eq:GJ-left-translate}
Z(\Phi,f_g,s)=|\det g|^{-a}\,Z\bigl(\Phi(g^{-1}\,\cdot\,),f,s\bigr),
\end{equation}
first for $\Re s>r$ and then for all $s$ by continuation. The function $\Phi(g^{-1}\,\cdot\,)$ is again a test function, and the factor in front has no zero. So the zeta integrals of $f_g$ are, up to such factors, zeta integrals of $f$.
At the places of $S$ and at infinity take for $\Phi$ a bump near the identity, with support in the invertible matrices. Then $B_S(\Phi,f_g,\cdot)$ is entire. For a given $s$, a sufficiently small nonnegative bump makes it nonzero at $s$, by continuity.
So $L^S=Z/B_S$ is holomorphic near $s$, and since $s$ was arbitrary it is entire.
No theory of the local factors at the ramified or archimedean places is needed.

If $L^S$ has a zero of order $o+1$ at $s_0$ with $\Re s_0>1/2$, every integral $Z(\Phi,f(g\,\cdot),s)$ in the divisibility theorem vanishes to order \emph{at least} $o+1$. The left translate here is used inside the group integral. It need not define a function on the automorphic quotient.

Enlarging $S$ merely multiplies the partial product by inverse local factors, which are entire. The substantial assertion is divisibility for arbitrary local tests, proved in the source using Whittaker functions. Attainment of the order by some test is a separate existence assertion used below.

\source{\at{GaussianModel/AllRanks/Zeta/FunctionalEquation.lean}{26--30, 128, 193, 203}; \at{GaussianModel/AllRanks/Zeta/EulerProduct/EulerProduct.lean}{20, 84}; \at{GaussianModel/AllRanks/Zeta/EulerProduct/Entire.lean}{55--126}; \at{GaussianModel/AllRanks/Zeta/EulerProduct/Divisibility.lean}{29--76}; \mkread, the Whittaker computation a \mkstmt}

The Ramanujan bound $|\alpha_{v,i}|=1$ of Section~\ref{sec:ramanujan} is used at this point, in three ways: for the convergence and non-vanishing of \eqref{eq:grh-partial} in $\Re s>1$; to know that $f^\iota$ and $\bar f$ have the same Satake parameters; and, in Step~2, for the non-vanishing at the zero of the Euler factors at finitely many auxiliary primes, on both sides of the functional equation (\lean{IsForm.tempered}, \at{GaussianModel/AllRanks/CuspForms/Tempered.lean}{11--12}).

For $\Re s>1$ the Euler product does not vanish.
On the line $\Re s=1$ a zero is excluded by an argument with a theta lift to $\GL_{r+1}$; this is the counterpart of the theorem of Jacquet and Shalika quoted in Section~\ref{ss:quoted}, and we read only its statement.
The strip $\tfrac12<\Re s<1$ is the subject of Steps~2--5.

\source{\lean{ne\_zero\_on\_right}: \at{GaussianModel/AllRanks/CuspForms/Main.lean}{24--26}; the edge: \at{GaussianModel/AllRanks/ThetaLift/ZeroDifferences.lean}{30--37}, \mkstmt}

\subsection{Step 2: from a zero to a function on lattices}\label{ss:grh-label}

Suppose that $L^S(s,f)$ has a zero of order exactly $o+1$ at $s_0$ with $\tfrac12<\Re s_0<1$, and let $w$ be given by \eqref{eq:w}.
A cusp form in our sense satisfies $f(h_u\gamma)=e^{i\tau u}f(\gamma)$ for some real $\tau$, where $h_u$ is a scalar matrix at the archimedean places with $|\det h_u|=e^{u}$. Indeed, the centre acts through a unitary character, which is determined by the products $\prod_i\alpha_{v,i}$ at the uniformizers outside $S$, by weak approximation and continuity (\lean{exists\_frequency}).
Multiplying $f$ by a suitable power $|\det|^{i\tau'}$ translates $s$ by an imaginary number, changes no real part, and makes $f$ invariant under the $h_u$.
We assume this done, as the source does.
By \eqref{eq:GJfe} and Step~1, every zeta integral of $f^\iota$, and of $\bar f$, vanishes to order at least $o+1$ at $w$, in the variable of the exponent of $|\det g|$.

Write a zeta integral as an integral over the size of the determinant.
Write $F_0$ for the form in this integral, here $f^\iota$ or $\bar f$. We use the determinant exponent itself as the Laplace variable.
For a test function $\Phi$, let $\theta_\Phi(\gamma)=\sum_t\Phi(t\gamma)$, the sum over rational matrices $t$, be its theta series (the singular terms disappear on pairing with a cusp form), and let
\begin{equation}\label{eq:period}
p_\Phi(u)=\int_{|\det\gamma|=1}F_0(\gamma)\,\theta_\Phi(h_u\gamma)\,d\gamma\qquad(u\in\R)
\end{equation}
be the \emph{period} at height $u$, where the integral is over the quotient of $\{\gamma\in\GL_r(\A_F):|\det\gamma|=1\}$ by $\GL_r(F)$.
The zeta integral is the two-sided Laplace transform of the period, and its derivatives are the \emph{moments}
\begin{equation}\label{eq:moments}
M_j(p;w)=\int_{\R}u^{\,j}\,e^{wu}\,p(u)\,du,\qquad M_j(p_\Phi;w)=\frac{d^j}{dw^j}Z .
\end{equation}
So, at the zero, $M_j(p_\Phi;w)=0$ for $j\le o$ and every $\Phi$; the first moment that can be nonzero is $M_{o+1}$.

Now let the lattice vary.
For $g\in\GL_r(\A_F)$ replace $\Phi$ by $\Phi(g\,\cdot)$, and define the \emph{label}
\begin{equation}\label{eq:label}
\ell_\Phi(g)=M_{o+1}\bigl(p_{\Phi(g\,\cdot)};w\bigr).
\end{equation}
It is $(o+1)!$ times the Taylor coefficient of degree $o+1$. Replacing $g$ by $h_a g$ translates the period from $u$ to $u+a$. In the moment integral change variables and expand $(u-a)^{o+1}$.
Because the lower moments vanish, it is homogeneous under dilation:
\begin{equation}\label{eq:label-dilate}
\ell_\Phi(h_a\,g)=e^{-wa}\,\ell_\Phi(g).
\end{equation}

The source chooses two test functions, for the forms $f^\iota$ and $\bar f$, with two properties.
First, the label $\ell_1$ of the first is not identically zero: by \eqref{eq:ZLB} it is, up to the nonzero number $(L^S)^{(o+1)}(s_0)$ and nonzero local factors, a smoothed copy of the cusp form itself.
Second, the two labels are complex conjugates of each other up to duality:
\begin{equation}\label{eq:label-dual}
\ell_2(g^{-T})=|\det g|^{\,2\Re w}\ \overline{\ell_1(g)} .
\end{equation}
The test functions are supported, at two auxiliary primes, on matrices of full rank; this is used in Step~3.
The package consisting of $w$, $o$, the two forms, the two test functions, and the properties \eqref{eq:label-dilate} and \eqref{eq:label-dual} is the source's \lean{Zeta.Zero}.

\source{\lean{period}, \lean{moment}, \lean{label}: \at{GaussianModel/AllRanks/Zeta/CuspFormPeriods.lean}{15--30}, \at{GaussianModel/AllRanks/Zeta/LaplaceTransform.lean}{17}, \at{GaussianModel/AllRanks/Zeta/Root.lean}{56--74, 169}; the normalisation of the central character and the two test functions: \at{GaussianModel/AllRanks/Zeta/EulerProduct/LeadingForms.lean}{33--44, 66--133}; \lean{Zeta.Zero}: \at{GaussianModel/AllRanks/Zeta/Defs.lean}{11--30}; \mkread}

\subsection{Step 3: the class of a zero}\label{ss:grh-class}

From numerical shtukas the source builds a completed form of the ring of classes of Section~\ref{ss:sht-toric}: a complete normed commutative ring $\mathcal C$, an algebra over $\C$ on which multiplication by scalars is continuous, with an involution $x\mapsto x^*$, containing the classes $[D]$ of divisors, with a continuous functional $I$ extending the numbers.

In $\mathcal C$ a \emph{divisor} is, more generally, a real or complex function that toric divisors approximate at every polynomial rate. By convention the source assigns the zero class to functions outside this domain.
The properties (S2) and (S3) carry over, and (S1) carries over in a quantitative form which is described in Step~5.
It has, in addition:
\begin{itemize}[leftmargin=2em]
\item for $h\in\GL_r(\A_F)$ an algebra map $h^*$ of $\mathcal C$, the pull-back along $G\mapsto hG$, with $I(h^*x)=|\det h|^{-r}I(x)$; in the notation of (S2) it is the map attached to $h^{-1}$;
\item an algebra map $R$, the \emph{reflection}, induced by the mirror of Section~\ref{ss:sht-field};
\item two classes $z$ and $z'=Rz$ of polytopes, with $z^2=0$. They play the role of the two fibre classes on $C\times C$, one for each leg.
\end{itemize}

\source{\lean{Classes}, \lean{Symmetries}, \lean{Setting}: \at{GaussianModel/AllRanks/Limit/Defs.lean}{58--87}, \at{GaussianModel/AllRanks/Limit/StandingHypotheses.lean}{26--39}; \lean{exists\_setting}: \at{GaussianModel/AllRanks/Limit/Main.lean}{23--80}; definitions \mkread, the construction a \mkstmt}

\begin{proposition}[the class of a zero; \lean{exists\_far}]\label{prop:class}
Given the data of Step~2, there is a class $\xi\in\mathcal C$ of codimension $r$ with the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item It is orthogonal to both fibres: $z\,\xi=0$ and $z'\,\xi=0$.
\item It is described locally by the label: for a divisor $D$ supported in a chart (a region of the space of valuations, on which a valuation is described by a lattice given in coordinates),
\begin{equation}\label{eq:labelled}
[D]\,\xi=z\cdot[W\!D]\cdot x^{\,r-1},\qquad W=-\,\ell_1/[F:\Q],
\end{equation}
where $W\!D$ is the divisor $D$ weighted by the function $W$ on lattices, and $x$ is any real divisor that agrees with a standard height function of the chart at the valuations where $z=0$ and $D\ne0$.
\end{enumerate}
\end{proposition}
The source's statement has further clauses, which we do not print in full.
One says that $\xi$ is the moment of order $o$ of the series described below (\lean{HasRes}).
One says that $\xi$ is a limit of combinations of products of $r$ divisors, with polynomial control of the number of terms and of the coefficients (\lean{Explicit}); this is the sense of ``codimension $r$''.
The others are not identities.

They are asymptotic statements about products $[u_i]\,\xi$ for families of divisors $u_i$.
One says that $[u_i]\,\xi$ is negligible when $|u_i|$ is at most a multiple of $z$ on a region that grows with $i$.
The other gives one further class $\xi_1$, of the same kind as $\xi$, and two limits: $[u_i]\,\xi$ is $\varphi_i(0)\,z\,\xi_1$, respectively $-\varphi_i(0)\,z'\xi_1$, up to a negligible remainder, when $u_i$ is close on that region to one of two standard functions attached to a Schwartz function $\varphi_i$.
These asymptotic clauses are used only in the ladder of Step~5.

The source constructs a function $\mathcal A$ on the automorphic quotient, with values in $\mathcal C$, as a sum over scales $(11/10)^j$, $j<0$, of terms $\theta_{\Phi_j}(\gamma)-\log|\det\gamma|\,\theta_{\Psi_j}(\gamma)$. Here $\theta_\Phi$ is the theta series of a test function $\Phi$, and $\Phi_j,\Psi_j$ have values in $\mathcal C$.
The sum over all $j\in\Z$ is zero.
The theta series have vanishing moments of order at most $o$, by Step~2, and the terms with $\log|\det\gamma|$ have vanishing moments of order less than $o$; but $\mathcal A$ is half of a sum that vanishes only as a whole, and its $o$-th moment need not vanish.
That moment is $\xi$.

Multiplying by a divisor $D$ localises the series, and what survives is the term $\log|\det\gamma|$ times a theta series; the $o$-th moment of $u\cdot p(u)$ is the $(o+1)$-st moment of $p$, which is the label.
This is how \eqref{eq:labelled} arises.

There is a subtlety here. That all moments of order at most $o$ of the theta series vanish does not force the $o$-th moment of $\mathcal A$ to vanish, because multiplication by $\log|\det\gamma|$ raises the order of the moment by one. Nor may one compute the moment of the infinite sum term by term without an argument for the convergence. The proof computes $D\xi$ from identities for the partial sums, localized by $D$, and bounds the remaining layers.

We did not read the construction of the series (\lean{hasSeries}), which occupies about forty files; we read what is deduced from its stated properties.

\source{\lean{Generates}: \at{GaussianModel/AllRanks/Zeros/GeneratingSeriesHypotheses.lean}{11--53}; \lean{exists\_far}, \lean{IsFar}: \at{GaussianModel/AllRanks/Zeros/TwoClasses.lean}{24--35}, \at{GaussianModel/AllRanks/Zeros/Defs.lean}{21--28}; \lean{hasLabel}, \lean{fibre}: \at{GaussianModel/AllRanks/Zeros/ClassOfZero.lean}{39--80}; \lean{hasSeries}: \at{GaussianModel/AllRanks/GeneratingSeries/Main.lean}{159--171}, \mkstmt; the rest \mkread}

\subsection{Step 4: the two numbers}\label{ss:grh-two}

Let $\xi$ be the class that Proposition~\ref{prop:class} attaches to the first test function of Step~2, for $f^\iota$, and $\xi'$ the class for the second, for $\bar f$. Put $\eta=R\xi'$.
We compute $I(\xi\,\xi^*)$ and $I(\xi\,\eta)$.
Both are of the form $I(\xi X)$ for a class $X$ with $zX=0$ whose label is
\begin{equation}\label{eq:Xlabel}
W_X(G)=c\,|\det G|^{\,b}\ \overline{W(G)}
\end{equation}
for a constant $c\ne0$ and a real exponent $b$: $b=0$ for $X=\xi^*$, and $b=2\Re w-r$ for $X=\eta$.
In the second case the exponent $2\Re w$ comes from \eqref{eq:label-dual}. The shift by $-r$ appears when the reflected product, in which $z$ has become $z'$, is written again in terms of $z$: the fibre class and the $r-1$ heights each contribute a factor $|\det G|^{-1}$.
\source{\lean{IsDualPair.reflect\_eq}, \at{GaussianModel/AllRanks/Zeros/MirrorImage.lean}{75--79}, \mkread\ as a statement}

Applying $x\mapsto I(Xx)$ to the series $\mathcal A$ gives a scalar series $\mathcal G=\sum_{i\ge0}a_i$ of functions on the automorphic quotient, and $I(\xi X)=M_o(\mathcal G;w)$, the $o$-th moment of its period.
Each $a_i$ has vanishing moments of order at most $o$.
The terms are layers between consecutive scales, and \eqref{eq:labelled} with \eqref{eq:Xlabel} shows that the $(i+1)$-st is an integral over lattices $G$ whose density $|\det G|^{-1}$ is at scale $(11/10)^{-2-i}$:
\begin{equation}\label{eq:layer}
a_{i+1}(\gamma)=\int k_{-2-i}\bigl(|\det G|^{-1}\bigr)\ c\,|\det G|^{\,b}\ \overline{W(G)}\ \theta_{\Phi(G\,\cdot)}(\gamma)\ dG .
\end{equation}
Here $k_j$ is a smooth cut-off between the scales $(11/10)^j$ and $(11/10)^{j+1}$, applied to the density; the integral over lattices is an intersection number, so by (S2) a dilation $h$ of $G$ multiplies it by $|\det h|^r$.
The notation $dG$ refers to this weighted intersection integral. In particular one must include its scaling factor, even though an invariant Haar measure would have none.

Put $a=\log(11/10)$.
The dilation $h_a$ multiplies $|\det G|$ by $e^a=11/10$, so it divides the density by $11/10$ and turns the cut-off $k_{-3-i}$ into $k_{-2-i}$.
Scalars commute with $G$, so $\theta_{\Phi(h_aG\,\cdot)}(\gamma)=\theta_{\Phi(G\,\cdot)}(h_a\gamma)$.
The change of variable multiplies the integral by the Jacobian $e^{ra}$, the weight $|\det G|^b$ by $e^{ba}$, and the conjugate label by $e^{-\bar wa}$, by \eqref{eq:label-dilate}.
Hence consecutive layers are related by
\begin{equation}\label{eq:telescope}
a_{i+2}(\gamma)=\varrho\,a_{i+1}(h_a\gamma),\qquad \varrho=e^{(r+b-\bar w)a},
\end{equation}
and the tail $\mathcal T=\mathcal G-a_0$ satisfies the functional equation
\begin{equation}\label{eq:Hfe}
\mathcal T(\gamma)-\varrho\,\mathcal T(h_a\gamma)=a_1(\gamma).
\end{equation}

On periods, $\gamma\mapsto h_a\gamma$ is the translation $p(u)\mapsto p(u+a)$, and a translation acts on the moments $M_0,\dots,M_o$ by a triangular matrix:
\begin{equation}\label{eq:shift}
M_j\bigl(p(\cdot+a);w\bigr)=e^{-wa}\sum_{i\le j}\binom ji(-a)^{\,j-i}M_i(p;w).
\end{equation}
This is the Jordan block: the order of the zero is its size.
Write $m_j=M_j(\mathcal T;w)$.
The initial layer has vanishing moments through order $o$, so $I(\xi X)=M_o(\mathcal G;w)=m_o$. The rapid decay hypothesis on the tail supplies the moment of order $o+1$ as well. Indeed, exponential decay with a margin at each end absorbs every fixed power of $|u|$.
Taking moments of \eqref{eq:Hfe}, which exist at $w$ by a hypothesis that the source carries with the series, and using $M_j(a_1;w)=0$ for $j\le o$,
\begin{equation}\label{eq:mj}
\bigl(1-\varrho\,e^{-wa}\bigr)\,m_j=\varrho\,e^{-wa}\sum_{i<j}\binom ji(-a)^{\,j-i}m_i\qquad(j\le o),\qquad\bigl|\varrho\,e^{-wa}\bigr|=e^{(r+b-2\Re w)a}.
\end{equation}

\emph{The first number.}
For $X=\xi^*$ we have $b=0$, and $|\varrho\,e^{-wa}|=e^{(r-2\Re w)a}\ne1$, because $\Re w<r/2$.
By induction on $j$, \eqref{eq:mj} gives $m_0=\dots=m_o=0$.
Therefore
\begin{equation}\label{eq:first}
I(\xi\,\xi^*)=0 .
\end{equation}

\emph{The second number.}
For $X=\eta$ we have $b=2\Re w-r$, and then $\varrho\,e^{-wa}=e^{(2\Re w-\bar w-w)a}=1$ exactly.
Now \eqref{eq:mj} gives only $m_i=0$ for $i<o$.
Taking the moment of order $o+1$ of \eqref{eq:Hfe} and using \eqref{eq:shift},
\begin{equation}\label{eq:lead}
M_{o+1}(a_1;w)=(o+1)\,a\,m_o .
\end{equation}
The left side is computed from \eqref{eq:layer}: the $(o+1)$-st moment of the period of $\theta_{\Phi(G\cdot)}$ is the label $\ell_1(G)$, so
\begin{equation}\label{eq:square}
M_{o+1}(a_1;w)=-\frac{c}{[F:\Q]}\int k_{-2}\bigl(|\det G|^{-1}\bigr)\,|\det G|^{\,2\Re w-r}\,|\ell_1(G)|^{2}\,dG .
\end{equation}
The integrand is nonnegative, and positive at a suitable dilate of a lattice where $\ell_1\ne0$.
From (S3) the source deduces that the integral over lattices of an admissible nonnegative continuous test function which is positive somewhere is not zero (\lean{HasTotal.ne\_zero}). Here two features of the exceptional chain of (S3) are used. Because the numbers detect it, it has $z=0$ and gives an actual lattice at some time; because it is nondegenerate, this lattice has full rank. The action of $\GL_r(\A_F)$ then carries it to any prescribed lattice.
Therefore $m_o\ne0$:
\begin{equation}\label{eq:second}
I(\xi\,\eta)\ne0 .
\end{equation}

\source{\lean{Steps}, \lean{telescope}, \lean{res\_eq\_zero}, \lean{res\_ne\_zero}: \at{GaussianModel/AllRanks/Zeros/GeometricProgression.lean}{12--115}; \eqref{eq:shift}, \lean{moment\_eq\_zero}, \lean{moment\_difference}: \at{GaussianModel/AllRanks/Zeta/LaplaceTransform.lean}{72--120}; the pairing: \at{GaussianModel/AllRanks/Zeros/Pairing.lean}{58--98}; positivity: \at{GaussianModel/AllRanks/LabelsAndSlopes/PositiveVolume.lean}{142--155}, \at{GaussianModel/AllRanks/LabelsAndSlopes/LatticeIntegrals.lean}{112--156}; \mkread}

\begin{keyidea}
A zero is a generalised eigenvector of dilation.
Dilation by $e^a$ multiplies the functional $I$ by $e^{-ra}$ and the label of the zero by $e^{-wa}$.
For the self-pairing the multiplier in the moment recurrence is $e^{(r-2\Re w)a}\ne1$, so that the relevant moment vanishes. For the reflected pairing the multiplier is one. The next moment then gives a nonzero multiple of an integral of squares.
The exponent $r$ in $|\det h|^r$ is half the dimension $2r$, as $q^{1/2}$ is the square root of the degree of Frobenius on a surface.
\end{keyidea}

\subsection{Step 5: the contradiction}\label{ss:grh-contradiction}

If the form $(x,y)\mapsto(-1)^rI(xy^*)$ were positive semidefinite on the classes orthogonal to $z$, then \eqref{eq:first} and the Cauchy--Schwarz inequality would give $I(\xi\eta)=0$, against \eqref{eq:second}.
The sign inequality (S1) is weaker: it holds for a polarisation $H$, up to a remainder that measures how far the class is from primitive.
The source chooses the polarisation so that the remainder is small.
We describe the mechanism first in an idealised form, with exact identities.

Suppose there are polytopes $L_0,\dots,L_{12}$, with $L_{12}\ge0$, such that:
\begin{itemize}[leftmargin=2em]
\item $\xi$ itself is a combination of products of $r$ divisors dominated by $L_0$;
\item for $j<12$, the product $[L_j]\,\xi$ is a combination of terms $z\cdot[u]\cdot y$ with $u$ dominated by $L_{j+1}$ and $y$ a product of $r-1$ divisors dominated by $L_0$;
\item the same for $\eta$, where a second kind of term is allowed: $[D]\cdot y'$ with $D$ a divisor dominated by $L_{j+1}$, $0\le D\le z$, and $y'$ a product of $r$ divisors dominated by $L_0$.
\end{itemize}
We call this a \emph{ladder}.
The source obtains its form of the ladder from Proposition~\ref{prop:class}, including the further clauses of its statement; we read only the statements.
For small $\varepsilon>0$ take
\begin{equation}\label{eq:pol}
H_\varepsilon=\varepsilon^{-6}z+\sum_{j=0}^{12}\varepsilon^{\,j}L_j .
\end{equation}
Since $z\xi=0$, the large term disappears from $H_\varepsilon\,\xi$, and
\begin{equation}\label{eq:rung}
\varepsilon^{\,j}[L_j]\,\xi=\sum\ \varepsilon^{5}\cdot\bigl[\varepsilon^{-6}z\bigr]\cdot\bigl[\varepsilon^{\,j+1}u\bigr]\cdot y ,
\end{equation}
where now every divisor is dominated by $H_\varepsilon$.
For a fixed list of $m$ terms one may pass from the square of a sum of absolute values to a sum of squares at a cost of $m$, by Cauchy's inequality. For a growing list that factor must be retained in the estimates.
This is of the form \eqref{eq:sht-Hxi} with $\alpha=\varepsilon^5$ and $D=\varepsilon^{-6}z\ge0$.
The corresponding term of the remainder in \eqref{eq:sht-sign} is
\begin{equation}\label{eq:remainder}
\alpha^2\,I\bigl([D][H_\varepsilon]^{2r-1}\bigr)=\varepsilon^{4}\,I\bigl(z\,[H_\varepsilon]^{2r-1}\bigr)=\varepsilon^{4}\,I\Bigl(z\,\bigl[\textstyle\sum_j\varepsilon^{\,j}L_j\bigr]^{2r-1}\Bigr)=O(\varepsilon^4),
\end{equation}
where $z^2=0$ removed the large term once more.
The top rung $j=12$ needs no identity of this kind.
The ladder requires $L_{12}\ge0$, so the term $\varepsilon^{12}[L_{12}]\,\xi$ is already of the form \eqref{eq:sht-Hxi} with $D=\varepsilon^{12}L_{12}$; and since $z^2=0$, the factor $\varepsilon^{-6}$ occurs at most once in $I\bigl([D][H_\varepsilon]^{2r-1}\bigr)$, so this term of the remainder is $O(\varepsilon^{6})$.
In classical terms: adding a large multiple of a fibre class to the polarisation makes every class orthogonal to the fibre nearly primitive.

The class $\eta$ enters with a factor $\varepsilon^3$, and its remainders are of the same order.
A term of the first kind, $\varepsilon^3\varepsilon^{\,j}z[u]y$, has $\alpha=\varepsilon^{8}$.
A term of the second kind is $\varepsilon^3\varepsilon^{\,j}[D]y'=\varepsilon^{2}\,[\varepsilon^{\,j+1}D]\,y'$, so $\alpha=\varepsilon^2$, and since $0\le D\le z$ its remainder is at most $\varepsilon^{4}I\bigl(z[H_\varepsilon]^{2r-1}\bigr)=O(\varepsilon^4)$.
Thus each remainder is $O(\varepsilon^4)$, while the cross term has order $\varepsilon^3$. The extra power of $\varepsilon$ is what the argument needs.

Apply the sign inequality to $X_\varepsilon=\xi+\varepsilon^3\bar\kappa\,\eta^*$, for any complex $\kappa$.
Property (S1) was stated for a real class and its square; for $X=A+iB$ with $A$, $B$ real, $I(XX^*)=I(A^2)+I(B^2)$, so (S1) for $A$ and $B$ gives
\begin{equation}\label{eq:final}
(-1)^r\Bigl[\,I(\xi\xi^*)+2\varepsilon^{3}\,\Re\bigl(\kappa\,I(\xi\eta)\bigr)+\varepsilon^{6}|\kappa|^2\,I(\eta\eta^*)\Bigr]\ \ge\ -C\,\varepsilon^{4}.
\end{equation}
By \eqref{eq:first} the first term is zero.
Divide by $\varepsilon^3$ and let $\varepsilon\to0$: $(-1)^r\Re(\kappa\,I(\xi\eta))\ge0$ for every $\kappa\in\C$, so $I(\xi\eta)=0$.
This contradicts \eqref{eq:second}.

\emph{How the source differs.}
The source has no single ladder with exact identities, but a sequence of families $L_{i,0},\dots,L_{i,12}$, $i=1,2,\dots$, for which the identities hold up to a remainder smaller than every power of $i$, with numbers of terms and coefficients that grow polynomially in $i$; and (S1) in a form that allows this.
No limit $\varepsilon\to0$ is taken: assuming that $(-1)^r\Re\,I(\xi\eta)$ is negative (which a choice of $\kappa$ arranges if $I(\xi\eta)\ne0$), the source chooses $\varepsilon_i$ for each $i$, with $\varepsilon_i^{-1}$ polynomially bounded, and obtains a contradiction at one large $i$.
The computation is the same.
So $L^S(s,f)$ has no zero with $\tfrac12<\Re s<1$, and Theorem~\ref{thm:grh-partial} is proved.

Theorem~\ref{thm:grh-line} follows: at a point $\rho$ with $\Re\rho>\tfrac12$, $L^S(\rho,f)\ne0$ and $B_S(\Phi,f_g,\rho)\ne0$ for a suitable $\Phi$ and a translate $f_g$ of $f$. So by \eqref{eq:ZLB} not every zeta integral of $f_g$ vanishes at $\rho$, and by \eqref{eq:GJ-left-translate} the same holds for $f$; for $\Re\rho<\tfrac12$ apply \eqref{eq:GJfe}.

\source{\lean{not\_isPair}: \at{GaussianModel/AllRanks/HodgeSign/NoPairOfClasses.lean}{11--28}; \lean{admissibleProducts}, \lean{pol}, \lean{Ladder}, \lean{Climbs}, the remainder, \lean{Ladder.cross\_nonneg}, \lean{Ladder.orthogonal}: \at{GaussianModel/AllRanks/HodgeSign/PolarisationCost.lean}{9--10, 41--191}; the quantitative form of (S1): \lean{Classes.sign}, \at{GaussianModel/AllRanks/Limit/Defs.lean}{82--87}; \mkread. The ladder for $\xi$ and $\eta$: \lean{serves}, \at{GaussianModel/AllRanks/HodgeSign/ExplicitClasses.lean}{80}; \lean{rest\_first}, \lean{rest\_second}, \at{GaussianModel/AllRanks/HodgeSign/Primitive.lean}{25--29}; \lean{local\_of\_labelled}, \at{GaussianModel/AllRanks/HodgeSign/ClassesOfZero.lean}{96}; \mkstmt}

\subsection{Completion, isobaric sums and pairs}\label{ss:grh-completed}

\begin{theorem}[\lean{riemann\_hypothesis\_standard\_and\_pairs}]\label{thm:grh-completed}
Let $F$ be a number field.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item For a cuspidal representation $\pi$ of $\GL_r(\A_F)$ with unitary central character, $r\ge2$, the completed $L$-function $\Lambda(s,\pi)$ of \eqref{eq:fe} is entire of order at most $1$, satisfies the functional equation, and has all its zeros on the line $\Re s=\tfrac12$.
\item The same holds for an isobaric sum $\pi_1\boxplus\dots\boxplus\pi_m$ of such representations and of unitary Hecke characters, after the poles are removed: the function $\prod_\tau(s-i\tau)(s-1-i\tau)\cdot\Lambda(s)$ is entire, the product being over the real $\tau$ for which $|\cdot|^{-i\tau}$ is a summand, each $\tau$ taken as many times as that summand occurs.
\item For two such isobaric sums $A$ and $B$ there is a unitary isobaric sum $A\boxtimes B$ of rank $\rk A\cdot\rk B$ whose local parameters are the tensor products of those of $A$ and $B$ at every place, and (ii) holds for it.
So the Riemann hypothesis holds for the Rankin--Selberg $L$-functions \eqref{eq:RSlocal}.
\end{enumerate}
\end{theorem}

The declaration has further clauses, which we do not state: the conductor and the contragredient, the twists by $|\cdot|^{x}$ with zeros on $\Re s=\tfrac12-x$, bounds of growth, the orders of zeros and poles, and the Riemann hypothesis for $\zeta$ itself.
We state the part that concerns zeros.

\source{\at{Results/Main.lean}{132--137}; \at{Results/Clauses/LFunctions/GrandRiemannHypothesis/Statement.lean}{19--46}; \mkread}

Part (i) needs two things beyond Theorem~\ref{thm:grh-partial}: the factors at the places of $S$ and at infinity, and the left half-plane.
The local factors $L(s,\pi_v)$ and the Gamma factors have no zeros, so a zero of $\Lambda(s,\pi)$ with $\Re s>\tfrac12$ would be a zero of $L^S(s,\pi)$, and there is none.
The functional equation then confines the zeros to the line.

The source does this in an order that brings in results proved later in the paper.
It works first over $\Q$, using that cusp forms are tempered at every place, including the archimedean ones (Section~\ref{sec:everyplace}), to identify the local factors and to know that the shifts $m$ in the factors $\GammaR(s+m)$ have $\Re m\ge0$.
It passes from $\Q$ to a number field $F$ by automorphic induction: the $L$-function of $\pi$ over $F$ is that of an isobaric sum over $\Q$ of rank $r[F:\Q]$ (Section~\ref{sec:transfers}).

So part (i) over $F$ rests on Theorem~\ref{thm:grh-partial} over $\Q$, in ranks $2,\dots,r[F:\Q]$, and on the theorem for Hecke $L$-functions of Section~\ref{sec:rh} in rank one, and not on Theorem~\ref{thm:grh-partial} over $F$.
It also uses the Ramanujan bound $|\alpha_{v,i}|=1$ at the unramified places of $F$ itself (Section~\ref{sec:ramanujan}), temperedness at every place over $\Q$, and weak automorphic induction from $F$ to $\Q$.
Isobaric sums are products of completed functions.
For pairs, the source applies (ii) to $\pi\boxtimes\pi'$, which is automorphic (Section~\ref{sec:transfers}; at every place, through Section~\ref{sec:group}); no further Rankin--Selberg integral enters.

\source{over $\Q$: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CompletedRiemannHypothesis/ShiftsInfinitesimalCharacter.lean}{72--107, 133--220}; the hypotheses: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CompletedRiemannHypothesis/Statement.lean}{33--35}; sums: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CompletedRiemannHypothesis/SumsOverRationals.lean}{12--97}; induction to $F$: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CompletedRiemannHypothesis/InductionToNumberField.lean}{13--30}; pairs: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CompletedRiemannHypothesis/FormsPairsLifts.lean}{49--63}; assembly: \at{Results/Clauses/LFunctions/GrandRiemannHypothesis/Assembly.lean}{185--235}; \mkread}

\begin{example}\label{ex:grh}
Let $f$ be a Hecke--Maass cusp form for $\SL_2(\Z)$, so $F=\Q$, $r=2$, $S=\emptyset$, and
$L(s,f)=\prod_p(1-\alpha_pp^{-s})^{-1}(1-\alpha_p^{-1}p^{-s})^{-1}$.
The zeta integral is $\int_{\GL_2(\A)}\Phi(g)f(g)|\det g|^{s+1/2}dg$, and $w=\tfrac32-s$.
A zero $s_0$ with $\tfrac12<\Re s_0<1$ gives $\tfrac12<\Re w<1$.
The class $\xi$ has codimension $2$ in an object of dimension $4$.
Here the multiplier in \eqref{eq:mj} is $(11/10)^{2-2\Re w}>1$ for the self-pairing, so $I(\xi\xi^*)=0$. For $I(\xi\eta)$ it is one, and \eqref{eq:square} gives a nonzero multiple of the weighted integral of $|\ell_1(G)|^2$.
The inequality \eqref{eq:final} with $r=2$ reads $2\varepsilon^3\Re(\kappa\,I(\xi\eta))+O(\varepsilon^6)\ge-C\varepsilon^4$, which is false for $\kappa=-\overline{I(\xi\eta)}$ and $\varepsilon$ small.
\end{example}

\begin{simpler}

Three simplifications suggest themselves; they are ours, and we have not carried them out.
First, the completion.
Godement and Jacquet \cite{GJ} prove that $\Lambda(s,\pi)$ is entire with its functional equation directly over any number field, with local factors defined at every place.

With this, the short argument given after Theorem~\ref{thm:grh-completed} applies over $F$ itself: neither temperedness at the ramified and archimedean places nor the detour through $\Q$ is needed for the statement about zeros.

Second, the line $\Re s=1$, for a unitary cuspidal representation, is the theorem of Jacquet and Shalika quoted in Section~\ref{ss:quoted}.

Third, the Ramanujan bound may not be needed in Steps~1 and~2: absolute convergence for $\Re s>1$ follows from the theorem of Jacquet and Shalika \cite{JS} (the bound \eqref{eq:JS} alone gives it only for $\Re s>\tfrac32$; for $\Re s>1$ one compares with $L(s,f\times\bar f)$, whose logarithm has nonnegative coefficients, by the Cauchy--Schwarz inequality), and unitarity gives $\{\bar\alpha_{v,i}\}=\{\alpha_{v,i}^{-1}\}$ as multisets, which is what the comparison of $f^\iota$ and $\bar f$ uses.
The third use, the non-vanishing of the Euler factors at the auxiliary primes at the point $1-s_0$, is not covered by \eqref{eq:JS}; one would have to choose the auxiliary primes to avoid it.
The bound enters in Steps~1 and~2 through \at{GaussianModel/AllRanks/CuspForms/Tempered.lean}{11--12}.
\end{simpler}

\begin{notread}
The construction of the generating series (\lean{hasSeries}) and of the algebra $\mathcal C$ (\lean{exists\_setting}).
The proof of the ladder in Step~5.
The Whittaker computation in Step~1 and the theta lift for the line $\Re s=1$.
In the last subsection, the chain from the completed statement to the form in which it is exported.
That the dependence on Sections~\ref{sec:transfers} and \ref{sec:everyplace} involves no circle we know from the imports, not from reading: the transfers import nothing from the model or from Section~\ref{sec:everyplace} (they do import the files of Section~\ref{sec:tensor}), and the theorems for all number fields take the transfers as a hypothesis (Appendix~\ref{app:imports}).
The top theorem of Steps~3--5 has only two hypotheses, the numerical shtukas and the generating series (\at{GaussianModel/AllRanks/HodgeSign/Main.lean}{8--18}).
The weight of the proof is on those two, and within the first on the sign inequality (S1).
\end{notread}

\setcounter{section}{12}
\section{Transfers and the every-field Artin theorem}\label{sec:transfers}

Let $K/F$ be a finite extension of number fields. Given a cusp form $\sigma$ over $K$, can one regard its $L$-function as an $L$-function over $F$? At an unramified prime $v$ write $f_w=[\F_w:\F_v]$ for the degree of the extension of residue fields at $w\mid v$. Since $q_w^{-s}=(q_v^{-s})^{f_w}$, a Satake parameter $\beta$ at $w$ contributes \emph{all} the $f_w$-th roots of $\beta$ at $v$. The problem is to find automorphic forms over $F$ with these parameters simultaneously.

A \emph{family} $\phi$ specifies a Weil--Deligne parameter at each finite place and a Weil parameter at each infinite place, all of the same dimension. At $v$ finite the Weil group consists of the elements of the local Galois group inducing integral powers of Frobenius on the algebraic closure of the residue field. Those inducing the identity form inertia $I_v$. We use Frobenius-semisimple parameters. The Weil representation is continuous with open kernel on inertia. A parameter consists of a representation $r$ of this group with a nilpotent operator $N$ satisfying
\begin{equation}
 r(w)Nr(w)^{-1}=|w|N,
\end{equation}
where $|\Phi_v|=q_v^{-1}$ for geometric Frobenius. At infinity one uses representations of $\C^\times$ or of the real Weil group of Section~\ref{sec:everyplace}.

Direct sum, restriction, induction and tensor product can be performed on families before we know whether they come from automorphic representations. We say that a family is \emph{realized} if the local correspondences give it at every place of a single global representation.

To state the theorem we need sums of cusp forms. Given cuspidal representations of smaller general linear groups, extend their tensor product on the diagonal blocks trivially across the upper unipotent blocks, multiply by the square root of the modulus character and induce to the full group. This is \emph{normalized parabolic induction}. An isobaric sum is an irreducible quotient of the induced representation, and its $L$-function is the product of those of the summands.

\begin{theorem}[The every-field theorem, unitary case]\label{thm:ef}
Fix any local correspondence satisfying the characterizing properties of Section~\ref{sec:local}. Let $\sigma$ on $\GL_m(\A_K)$ and $\pi$ on $\GL_n(\A_F)$ be unitary cuspidal representations.

\textup{(a)} Automorphic induction $\mathrm{AI}_{K/F}\sigma$ and base change $\mathrm{BC}_{K/F}\pi$ exist as isobaric sums of unitary cuspidal representations of total ranks $m[K:F]$ and $n$, respectively. Their families are
\begin{equation}\label{eq:bcai}
 \bigoplus_{w\mid v}\operatorname{Ind}_{W_{K_w}}^{W_{F_v}}\phi_{\sigma_w},
 \qquad \phi_{\pi_v}|_{W_{K_w}},
\end{equation}
respectively, with monodromy included at finite places. In each case there is a global representation $P$ of the indicated general linear group, an irreducible quotient of the parabolically induced representation of the summands, realizing this family.

\textup{(b)} Every irreducible continuous complex representation $\rho$ of $G_F$ of positive dimension corresponds to a unitary cusp form with matching parameters at every place. For nontrivial $\rho$ on $V$ its Artin $L$-function
\begin{equation}
 L(s,\rho)=\prod_{v\nmid\infty}\det(1-q_v^{-s}\rho(\Phi_v)\mid V^{I_v})^{-1}
\end{equation}
extends to an entire function. The quotient $\zeta_K(s)/\zeta_F(s)$ extends to an entire function.
\end{theorem}
The local correspondence itself is the subject of Section~\ref{sec:local}.
For solvable Galois extensions of prime degree, and hence for towers of such extensions, part (a) is a theorem of Arthur and Clozel \cite{AC89}. It is new when the normal closure of $K/F$ has a nonsolvable Galois group.
Part (b) is Artin's conjecture in its strong form.
A version of (a) with real twists of the summands follows by twisting.
\source{\lean{EF.Head}, \at{ArtinConjecture/AllFields/EveryField/Statement.lean}{4--6}, \at{ArtinConjecture/GaloisFields/Statements/MainTheorems/ArtinDedekind.lean}{9--19} and \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{23--39, 40--64, 72--91}, \mkstmt.}

\paragraph{Inputs and order.}
The transfers use the tensor product machinery of Section~\ref{sec:tensor}, in particular its class of CM fields (totally imaginary quadratic extensions of totally real fields) and its product over $\Q$. We found no use of that section's final eigenvalue theorem or of the Gaussian model in these early proofs. Thus the transfers can enter the proof of GRH. We give below the precise form needed in Sections~\ref{sec:grh}--\ref{sec:everyplace} and on the Galois side.
\source{Rows 10 and 11 of Appendix~\ref{app:imports} and the proof of \lean{Cls.tp} below.}

Two arithmetic theorems, each with a large proof of its own in the source, enter through the test forms introduced next. We read their statements only.

The first is a form of reciprocity for regular weights. An $\ell$-adic representation has \emph{regular} weights if its Hodge--Tate weights at each embedding of the field are distinct. Let $F$ be totally real or CM.
The theorem says that a regular algebraic cuspidal representation of $\GL_n(\A_F)$ has Galois representations, which are compatible with the local correspondence at every place. Conversely, an irreducible representation of $G_F$ that is unramified almost everywhere, de Rham above $\ell$ and has regular weights comes from such a cuspidal representation.
In the converse the statement asks neither for a duality nor for an oddness condition. We know no such theorem in the literature in this generality.

The second is an ordinary lifting theorem. For an odd prime $p$, a representation is \emph{ordinary} if it is triangular on the decomposition groups above $p$, with prescribed characters on the diagonal. The theorem compares automorphic forms with triangular Galois representations over a common ring of parameters, built by the patching method of Taylor and Wiles.
At certain points of this ring, with values in Artinian rings, it also shows that the value of a $p$-adic $L$-function, given by a Katz measure, generates the ideal obtained as a determinant from the Selmer conditions of the Galois representation. Points with values in Artinian rings describe infinitesimal variations of a representation, and Selmer conditions are local restrictions on its Galois cohomology.
This is a statement of the kind of the main conjecture of Iwasawa theory, but only at those points.
\source{\lean{RegularReciprocity.Top.reciprocityC}, \at{Reciprocity/RegularWeight/Assembly/Reciprocity/FullReciprocity.lean}{5--6}; \lean{FontaineMazurIrreducible}, \at{Reciprocity/RegularWeight/Statements/EndStatements/GlobalReciprocity.lean}{95--109}; the use, \at{ArtinConjecture/SolubleLayers/AutomorphicForms/Chebotarev/ClassicalStatements.lean}{15}. \lean{Ordinary}, \at{ArtinConjecture/AllFields/EveryField/OrdinaryHypotheses.lean}{8--16}; \at{ArtinConjecture/AllFields/EisensteinDivisor/Statement.lean}{23--60}. \mkstmt}

\begin{keyidea}
There are two unknowns, induction and base change. To construct the induction of \emph{every} $\sigma$, the argument first constructs base changes of a supply of \emph{test forms} $\Pi$. They may have very large prime rank, quite unrelated to $m$. Indeed the candidate for induction, twisted by $\Pi$, has the partial $L$-function
\begin{equation}\label{eq:aitwist}
 L^S_F(s,\mathrm{AI}_{K/F}\sigma\times\Pi)
 =L^{S_K}_K(s,\sigma\times\mathrm{BC}_{K/F}\Pi).
\end{equation}
Here $S$ omits the bad places from the Euler products and $S_K$ consists of the places above them. At this stage the left side is just a prescription for Euler factors. The right side belongs to Rankin--Selberg theory~\cite{JPSS} whenever the test form base changes. The tests carry $p$-adic representations. Restricting one of these representations to $G_K$ makes sense without any base change theorem. Automorphy lifting and descent supply its automorphic realization. The analytic criterion must then turn information about \emph{many} twists into the existence of a single isobaric sum having the prescribed factors.
\end{keyidea}

\begin{example}[An inert prime]
For $K=\Q(i)$ take a unitary Hecke character $\sigma$ distinct from its conjugate. For example one can take the unitary normalization of the character of infinity type four given on ideals by $(z)\mapsto z^4$. Multiplying $z$ by a unit leaves $z^4$ unchanged. Induction gives a classical CM form, induced from a character of an imaginary quadratic field. At a good prime $p\equiv3\bmod 4$ its Hecke eigenvalue vanishes. Indeed there is only one prime over $p$, with residue degree two. The induced parameters are $b,-b$, where $b^2=\beta$. A parameter $\alpha$ of $\Pi_p$ contributes the reciprocal of
\begin{equation}
 (1-b\alpha X)(1+b\alpha X)=1-\beta\alpha^2 X^2,\qquad X=p^{-s}.
\end{equation}
This is exactly the factor obtained by replacing $\alpha$ by $\alpha^2$ over $K$. For general $w$ use $\prod_{b^{f_w}=\beta}(1-b\alpha X)=1-\beta\alpha^{f_w}X^{f_w}$, then multiply over $w$, $\alpha$ and $\beta$, with multiplicities.
\end{example}

\subsection{Obtaining enough tests}

\paragraph{Step 1. The family criterion.}\stepanchor{st:tr-1}%
A transfer is \emph{exact} if its local parameters agree with the prescribed ones at every place. Call it \emph{weak} if it has the required Satake parameters outside a finite set of places.
The first aim is weak induction from $K$ to a well chosen field $k$.

The fields are $k\subset k'\subset K\subset L$, where $k'/k$ is abelian and $L$ is Galois over $k$ and over $k'$. The field $k$ is a CM field satisfying the conditions of Section~\ref{sec:tensor}, which make products of two cusp forms over $k$ available. The test forms are cusp forms $\Pi$ on $\GL_N(\A_k)$, of odd prime rank $N$. They are conjugate self-dual, their infinitesimal characters are a fixed list of distinct integers at each embedding, and at a fixed finite set $S_d$ of places their level is a parameter $e$ that grows. We state the conditions exactly after the proposition. Put
\begin{equation}
 T(e)=\prod_{w\in S_d}q_w^{\,e}.
\end{equation}

\begin{proposition}[The family criterion]\label{prop:family}
Suppose that for arbitrarily large primes $N$, and then for arbitrarily widely spaced weights, there is $\delta>0$ with the following property: for every large $x$ there is an integer $e\in[x,2x]$ for which at least
\begin{equation}\label{eq:family-count}
 \delta\,T(e)^{N(N+1)/4}
\end{equation}
distinct systems of unramified parameters of test forms of level $e$ have weak base changes to $K$ and to every field $M$ between $k'$ and $L$ with $L/M$ nilpotent.
Then every cusp form over $K$ has a weak induction to $k$, which is a unitary isobaric sum.
\end{proposition}
\source{\lean{H'}, \lean{A01'}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/Towers/PrimeRankDefs.lean}{14--39}; \lean{Setting}, \lean{ALayer}, \lean{WeakBCDat}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/Towers/Defs.lean}{82--99}; \lean{WeakInd}, \at{ArtinConjecture/GaloisFields/Statements/AutomorphicForms/Defs.lean}{49--53}; \mkstmt.}

The number $T(e)^{N(N+1)/4}$ is the natural size of the family. It is the volume that normalizes a large sieve inequality, that is, a bound for the mean square of a linear combination of Hecke eigenvalues over the family. The hypothesis gives a lower bound on this scale. It does not ask for an asymptotic count.

Here are the local conditions. The weights at conjugate embeddings are negatives of one another, and any two weights at one embedding differ by at least a prescribed gap. There are two disjoint finite sets $S_f$, $S_d$ of places of $k$, split over the real subfield and stable under conjugation, with $S_d$ nonempty, and one counts distinct systems of Satake parameters unramified outside $S_f\cup S_d$.
At $S_f$ the forms are supercuspidal, that is, they do not occur in representations induced from proper parabolic subgroups, and their conductor is bounded.
At $w\in S_d$ let $\varpi$ be a uniformizer and $\psi$ a nontrivial additive character of the residue field. Some vector of the form is nonzero and transforms under the matrices $1+\varpi^{e-1}X$, with $X$ integral, by the character $\psi(\tr(B\bar X))$, where $\bar X$ is the reduction of $X$ and the characteristic polynomial of $B$ over the residue field is irreducible.
\source{\lean{Tower}, \lean{Elliptic}, \lean{CondLe}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/Towers/Defs.lean}{18--70}; \lean{Tower2}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/Towers/PrimeRankDefs.lean}{14--25}; the ground field: \at{Functoriality/SmallRank/AutomorphicForms/TensorProduct/Defs.lean}{69--70}; \mkstmt.}

How can a count of test forms produce an automorphic form? The proof has three parts.

\paragraph{The pairing.}
Write $a(v,j)$ for the trace of the $j$-th power of a Satake parameter at $v$, and call $a$ a \emph{system}. For two systems define
\begin{equation}\label{eq:sys-pairing}
 \langle a,b\rangle=\lim_{x\downarrow0}\frac{1}{\log(1/x)}
 \sum_v\sum_{j\ge1}\frac{a(v,j)\overline{b(v,j)}}{j q_v^{j(1+x)}} ,
\end{equation}
when the limit exists. The double series is the logarithm of an Euler product, and a simple pole at $1$ contributes one.
So the systems of inequivalent unitary cuspidal representations are orthonormal, by Rankin--Selberg theory~\cite{JS,JS2}, and the pairing of an isobaric sum with a cuspidal representation is its multiplicity.

Let $a$ be the system that the induction of $\sigma$ must have. The source proves three facts about it. The pairings $\langle a,a\rangle$ and $\langle a,\pi\rangle$, for cusp forms $\pi$ over $k$, are integers. There is a cusp form $\pi$ with $\langle a,\pi\rangle\ge1$. And if $S$ is an isobaric sum with
\begin{equation}\label{eq:zero-norm}
 \langle a-S,\,a-S\rangle=0 ,
\end{equation}
then $a=S$ at almost all places.
\source{\lean{IntegralPairings}, \lean{ExistsPositivePairConstituent}, \lean{InducedEqOfPairZero}, \at{ArtinConjecture/GaloisFields/Statements/InducedDatum/Approximation.lean}{12--23}; the first two are deduced from the third and from the meromorphic continuation of the pair series in \at{ArtinConjecture/GaloisFields/LFunctions/InducedDatumComparison/PositivePairing.lean}{58--103}, \mkread; the continuation \mkstmt.}

The last fact is where the count is used. It is far from formal: \eqref{eq:zero-norm} allows $a$ and $S$ to differ at infinitely many places, on a sparse set.

\paragraph{A difference of mean square zero vanishes.}
The idea is that a completed $L$-function is real on the critical line, up to a constant. So the phase of the $L$-function itself is known there. This is combined with the following lemma.

\begin{lemma}[Rigidity of the phase]\label{lem:phase}
Let $b>0$, and let $G$ be holomorphic for $\Re u>-b$, with $|G(u)|\le C(1+|u|)$ there and $G(x)\to0$ as $x\to+\infty$. Suppose that for some real numbers $\lambda,\mu$ the number
\begin{equation}\label{eq:phase-hyp}
 \Im G(iy)+\lambda y+\mu
\end{equation}
is an integer multiple of $\pi$ for infinitely many $y\in[-1,1]$. Then $G=0$.
\end{lemma}

\begin{proof}
Put $G^*(u)=\overline{G(-\bar u)}$, which is holomorphic for $\Re u<b$. On the strip $|\Re u|<b$ consider
\begin{equation}
 H(u)=G(u)-G^*(u)+2\lambda u+2i\mu .
\end{equation}
On the imaginary axis $H(iy)$ is $2i$ times the number \eqref{eq:phase-hyp}. So $e^{H}=1$ at infinitely many points of a compact segment. By the identity theorem $e^H=1$ on the strip, and hence $H$ is constant there.

It follows that $G(u)+\lambda u$ and $G^*(u)-\lambda u$ differ by a constant on the strip. Together they define an entire function that grows at most linearly, up to that constant. By Liouville's theorem this function is $\alpha+\beta u$. So $G(u)=\alpha+(\beta-\lambda)u$ for $\Re u>-b$. As $G(x)\to0$ for $x\to+\infty$, we get $G=0$.
\end{proof}

Now suppose that \eqref{eq:zero-norm} holds and that $\Delta=a-S$ is nonzero at infinitely many places. We derive a contradiction in four steps.

\emph{(i) Room to the left.} The series for $\langle\Delta,\Delta\rangle$ has nonnegative terms, and by \eqref{eq:zero-norm} the function that continues its exponential has neither a zero nor a pole at the edge point $x=0$. Landau's lemma (Section~\ref{sec:classical}) then gives $\beta>0$ with
\begin{equation}\label{eq:delta-room}
 \sum_{v,j}\frac{|\Delta(v,j)|^2}{j\,q_v^{j(1-8\beta)}}<\infty .
\end{equation}

\emph{(ii) Two tests.} Fix a power $M=q_{v_0}^{j_0}$ for which $\Delta(v_0,j_0)\ne0$. Choose the rational prime below $v_0$ outside the finite set supporting the exceptional local factors. The test forms have only finitely many possible lists of gamma factors in their twists of $a$ and of the summands of $S$. One list therefore still gives a family of size at least a fixed positive multiple of \eqref{eq:family-count}.

Write $t(v,j)$ for the system of a test form $t$. A moment estimate using \eqref{eq:delta-room} and the large sieve supplies two tests $t,t'$ in that family. They satisfy a uniform bound for the partial sums below. Moreover, after grouping \emph{all} terms with $q_v^j=M$, the coefficient of $M^{-u}$ in their difference has absolute value at least a fixed $c>0$. The grouping matters since different places can have the same norm.

\emph{(iii) The phase.} Put $s=\tfrac12+u$. Compare the products of partial functions
\begin{equation}
 L_1(u)=L(s,a\times t)L(s,S\times t'),\qquad
 L_2(u)=L(s,a\times t')L(s,S\times t).
\end{equation}
The functions involving $a$ come from Rankin--Selberg functions over $K$ by \eqref{eq:aitwist}. The tests have base changes to $K$. In the region of absolute convergence the quotient $L_1/L_2$ equals $\exp G$, where the sum omits the exceptional places:
\begin{equation}\label{eq:G-delta}
 G(u)=\sum_{v,j}\frac{\Delta(v,j)\bigl(t(v,j)-t'(v,j)\bigr)}{j\,q_v^{j(1/2+u)}} .
\end{equation}

The gamma factors cancel. The omitted finite factors need not cancel. To restore them one adds to the logarithm a signed sum of terms $-\log(1-\alpha Q^{-u})$, with $Q$ a power of an exceptional prime and $|\alpha|\le Q^{-\vartheta}$ for a fixed $\vartheta>0$. Expand each logarithm at the right of the line and continue by the convergent series to a narrow strip on its left. These terms cannot change the coefficient at $M$. The functional equations prescribe the phase of the corrected quotient on the critical line up to an affine function of the ordinate and a multiple of $\pi$.

\emph{(iv) The limit.} Let $g_e$ be the chosen truncation of \eqref{eq:G-delta} plus these local corrections. After decreasing $\beta$ if necessary we have $|g_e(u)|\le C(1+|u|)$ for $\Re u\ge-\beta/2$ uniformly in $e$. The approximation theorem compares the exponential of the truncation with $L_1/L_2$ on a subset of $[-1,1]$ of measure at least one. Thus on such a set
\begin{equation}
 \operatorname{dist}\bigl(\Im g_e(iy)+\lambda_e y+\mu_e,\pi\Z\bigr)\le\epsilon_e,\qquad \epsilon_e\longrightarrow0 .
\end{equation}
Why can one pass to the limit when the set and the affine function vary? Cauchy's estimate bounds the derivative of $g_e$ on the segment. If $|\lambda_e|$ tended to infinity, the phase would cross $O(|\lambda_e|)$ multiples of $\pi$, spending only $O(\epsilon_e/|\lambda_e|)$ near each one. This contradicts the measure bound.

Reduce $\mu_e$ modulo $\pi$ and take a subsequence along which both constants converge, the functions converge locally uniformly and each Dirichlet coefficient converges. The coefficient bound $|c_e(n)|\le Cn$ gives absolute convergence on $\Re u\ge3$ and the limit tends to zero at positive real infinity. The limiting phase belongs to $\pi\Z$ at infinitely many points, since otherwise small neighbourhoods of finitely many points of total length less than one would contain all the good sets for large $e$. Lemma~\ref{lem:phase} forces the limit function to vanish. Uniqueness of Dirichlet series now contradicts the lower bound at $M$.
\source{\lean{inducedEqOfPairZeroReduction\_holds}, \at{ArtinConjecture/GaloisFields/LFunctions/InducedDatumComparison/Main.lean}{13--239}, \mkread; (ii) and (iv) as used there: \lean{Moments}, \lean{Approx}, \lean{Limit}, \at{ArtinConjecture/GaloisFields/Statements/InducedDatum/Approximation.lean}{61--84}, and \lean{GoodMu}, \at{ArtinConjecture/GaloisFields/LFunctions/InducedDatumComparison/GammaProductEstimate.lean}{15--25, 125--138}, \mkstmt; Lemma~\ref{lem:phase}: \lean{rigid}, \at{ArtinConjecture/GaloisFields/Analysis/PhaseRigidity/Main.lean}{14--152, 159--282}, \mkread. We interpret the affine phase in (iii) in terms of functional equations, \mkinf.}

\paragraph{From one constituent to the whole system.}
We know that some cusp form $\pi$ occurs in $a$. We may not subtract it and repeat, because the facts above concern $a$ and not $a-\pi$. The source uses instead a trick with quadratic characters.

Take first $\sigma=\chi$, a character of finite order over $K$. There is a sequence of quadratic characters $\eta_i$ of $K$ whose ramification separates conjugates: for large $i$ the system $a_i=\operatorname{Ind}(\chi\eta_i)$ satisfies $\langle a_i,a_i\rangle=1$. Let $\pi_i$ be a cusp form with $n=\langle a_i,\pi_i\rangle\ge1$. Then
\begin{equation}
 0\le\langle a_i-\pi_i,\,a_i-\pi_i\rangle=1-2n+1=2-2n ,
\end{equation}
so $n=1$, the norm is zero, and $a_i=\pi_i$ is cuspidal. In the same way $\operatorname{Ind}(\eta_i)=\pi'_i$ is cuspidal for large $i$.

Products of two cusp forms exist over $k$. So $P_i=\pi_i\boxtimes\bar\pi'_i$ is an isobaric sum, and since $\eta_i^2=1$ it has the form
\begin{equation}\label{eq:quad-trick}
 P_i=\operatorname{Ind}(\chi)+r_i .
\end{equation}
The systems $r_i$ are bounded in norm and orthogonal to each other. By Bessel's inequality $\langle r_i,b\rangle\to0$ for every system $b$ of finite norm. So the automorphic systems $P_i$ converge weakly to $a=\operatorname{Ind}(\chi)$. We show that $a$ is the system of an isobaric sum, up to norm zero.
Let $\tau$ run over the systems of the inequivalent unitary cuspidal representations over $k$; they are orthonormal. Put $m_\tau=\langle a,\tau\rangle$. This is the limit of $\langle P_i,\tau\rangle$, which are multiplicities. So $m_\tau$ is a nonnegative integer.
By Bessel's inequality $\sum_\tau m_\tau^2\le\langle a,a\rangle$, so only finitely many $m_\tau$ are not zero, and $S=\sum_\tau m_\tau\tau$ is the system of an isobaric sum.
Put $\Delta=a-S$. It has finite norm, and it is orthogonal to every $\tau$, hence to $S$ and to each $P_i$. Since $P_i\to a$ weakly, $\langle a,\Delta\rangle=\lim\langle P_i,\Delta\rangle=0$. Therefore $\langle\Delta,\Delta\rangle=\langle a,\Delta\rangle-\langle S,\Delta\rangle=0$, as in \eqref{eq:zero-norm}. Hence $a=S$.

For a cusp form $\sigma$ of any rank the plan is the same. For large $i$ the induction of $\sigma\eta_i$ is a cusp form $\pi_i$, and
\begin{equation}
 \operatorname{Ind}(\eta_i)\boxtimes\pi_i=\operatorname{Ind}\bigl(\eta_i\cdot\operatorname{Res}\pi_i\bigr)
\end{equation}
is automorphic by the case of characters. The restriction of $\pi_i$ to $K$ contains $\sigma\eta_i$, so the right side contains $\operatorname{Ind}(\sigma\eta_i^2)=\operatorname{Ind}(\sigma)$, and the rest tends weakly to zero. This proves Proposition~\ref{prop:family}.
\source{\lean{nCharInd\_holds}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/CharacterInduction/Main.lean}{56--144}; \lean{core\_main}, \at{ArtinConjecture/GaloisFields/AutomorphicForms/WeakInduction/Existence.lean}{19--157}; \mkread. The characters $\eta_i$: \lean{Chars}, \at{ArtinConjecture/GaloisFields/Statements/InducedDatum/Approximation.lean}{91--96}, \mkstmt.}

\paragraph{Step 2. Choosing the tower after the field.}\stepanchor{st:tr-2}%
We now supply the test forms. Start with the desired field $K_0$ over $\Q$ and its normal closure $M_0$. For each sufficiently large prime $p$ the construction gives an abelian CM field $k$ over $\Q$ and $k'=k(\mu_p)$. Use $K=K_0k'$ and $L=M_0k'$, as in Figure~\ref{fig:tr-fields}. One may also prescribe that a given finite set of rational primes splits completely in $k'$. This freedom will pay for the passage back to $\Q$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.0cm,font=\small]
 \node (Q) at (0,0) {$\Q$};
 \node (k) at (1.6,.8) {$k$};
 \node (kp) at (3.2,1.6) {$k'=k(\mu_p)$};
 \node (K0) at (0,1.6) {$K_0$};
 \node (M0) at (0,3.2) {$M_0$};
 \node (K) at (3.2,3.2) {$K=K_0k'$};
 \node (L) at (3.2,4.8) {$L=M_0k'$};
 \draw (Q)--(k)--(kp)--(K)--(L);
 \draw (Q)--(K0)--(M0)--(L);
 \draw (K0)--(K);
\end{tikzpicture}
\caption{The fields of Step~2. On the left are the given field $K_0$ and its normal closure. The fields $k$ and $k'$ are abelian over $\Q$ and are chosen afterwards.}\label{fig:tr-fields}
\end{figure}

Take $p\ge7$ outside the prescribed finite set. By Dirichlet's theorem there are arbitrarily large primes $N>p$ with
\begin{equation}
 N\equiv1\pmod{p-1}.
\end{equation}
The rank $N$ is prime because the family criterion requires it, and $p-1$ must divide $N-1$ for the count.

A counted system comes with an irreducible $p$-adic representation of $G_k$ of dimension $N$. It is unramified away from $p$, conjugate self-dual and pure. (Purity of weight $w$ means that the eigenvalues of Frobenius at a good place have absolute value $q_v^{w/2}$ under a fixed isomorphism of the $p$-adic coefficient field with $\C$; here $w=0$.) At the places above $p$ outside a certain set it is \emph{ordinary}: it has a stable filtration by lines on which inertia acts by prescribed characters. At one of the remaining places above $p$ a different condition on ramification is imposed, which we do not describe.

Its reduction modulo $p$ is trivial on $G_{k(\mu_p)}=G_{k'}$. In our reading this explains the choice of $k'$: the restriction to $G_{k'}$ satisfies the hypothesis on the residual representation in the lifting step.

Restriction replaces a Frobenius element at a good place by its power of exponent the residue degree. This is exactly the rule for base change. What remains is to show that the restriction is automorphic. The lifting theorem gives this over a further field, and one descends.
\source{\lean{Eligible}, \lean{Count}, \at{ArtinConjecture/AllFields/EveryField/Automorphy/CountDefs.lean}{21--39}; \lean{AutomorphyBeforeDescent}, \at{ArtinConjecture/AllFields/EveryField/Automorphy/Statement.lean}{25--34}; \mkstmt.}

The counting theorem selects forms with the local data that the lifting argument needs. Its lower bound holds at every large $e$.
For each counted system the matching theorem gives the required base changes over \emph{every} intermediate field at once. So the same systems pass all the tests of Step~1. This simultaneity matters: separate lower bounds for the different fields would give no lower bound for the forms that they have in common.
\source{\at{ArtinConjecture/AllFields/EveryField/Automorphy/TowerAutomorphy.lean}{15}, \at{ArtinConjecture/AllFields/EveryField/Automorphy/Descent.lean}{9}, \mkstmt. \lean{proportion}, \at{ArtinConjecture/AllFields/EveryField/Automorphy/Proportion.lean}{14--44}, and \lean{input}, \lean{heads}, \at{ArtinConjecture/AllFields/EveryField/Main.lean}{10--19}, \mkread\ for the application of counting, local lifting and descent.}

\subsection{Removing the auxiliary field}

\paragraph{Step 3. Recovering a trace where a character sum vanishes.}\stepanchor{st:tr-3}%
Let $\phi_0$ be the family of local parameters prescribed by induction of $\sigma$ from $K_0$ to $\Q$. One needs base changes of $\sigma$ and its twists along soluble towers. In particular one passes up to $K_0k'$, applies Step~1 to induce to $k$, and uses soluble induction from $k$ to $\Q$. An unramified parameter comparison identifies the trace obtained in this way.
\source{\at{ArtinConjecture/SolubleLayers/AutomorphicForms/AutomorphicFamilies/WeilTraceSum.lean}{82--91} and \at{ArtinConjecture/GaloisFields/Statements/BaseChange/Steps.lean}{120--121, 159--162}, \mkstmt.}

The projection formula is $\operatorname{Ind}_H^G(\operatorname{Res}_H^G V)\simeq V\otimes\operatorname{Ind}_H^G 1$. Disjointness of $K_0$ and $k'$ (arranged by coprime discriminants), transitivity of induction and the projection formula give an automorphic realization of
\begin{equation}\label{eq:indreg}
 \phi_0\otimes\operatorname{Ind}_{k'}^{\Q}{\bf1}
 =\bigoplus_{\chi\in\widehat{\Gal(k'/\Q)}}\phi_0\otimes\chi .
\end{equation}
On a nonidentity element the sum of the characters is zero. Even for a quadratic extension the identity $a(1+\chi)=0$ at an inert prime tells us nothing about $a$.

The proof varies $p$. For any finite set of primes $v$ one can arrange that every auxiliary character is trivial on local Weil elements of degree divisible by the order of $q_v$ modulo $p$. Degree means the exponent of Frobenius in the unramified quotient. How can we compare the answers for different $p$ when even the cuspidal summands may change?

A cuspidal trace records the traces of local Weil elements in the family of one cuspidal representation. Independence here means that equality of sums almost everywhere determines the multiset of these traces. Write $A$ for the multiset of cuspidal traces obtained with character family $X$. For another choice $(A',X')$, twisting $A$ by all of $X'$ and $A'$ by all of $X$ gives equal sums almost everywhere by~\eqref{eq:indreg}. Independence gives equality of \emph{multisets}. Choose the second auxiliary field to avoid the ramification of the first data. Filtering the equality by ramification recovers $A$ as the twists by $X$ of the part of $A'$ unramified outside the fixed bad set $S$.

Here positivity prevents hidden cancellation. Inertia acts through a finite quotient, so its eigenvalues are roots of unity. The real part of each trace on inertia is therefore at most the dimension, with equality only for trivial action. If a sum attains this bound, each summand does. Comparing two choices with a third avoiding both finite sets therefore gives the same multiset $U$ unramified outside $S$. On any element where every auxiliary character is trivial, cancel $|X|$ to obtain the desired trace as the sum over this \emph{fixed} $U$.

It remains to pass from elements on which the auxiliary characters are trivial to all elements. At an unramified $v$ fix a Weil element $w$ and put
\begin{equation}\label{eq:tr-dn}
 d(n)=\sum_{u\in U}u_v(w^n)-\tr\phi_{0,v}(w^n)
     =\sum_{j=1}^h c_j z_j^n ,
\end{equation}
where equal eigenvalues have been collected, so that the $z_j$ are distinct and not zero. We know that $d(n)=0$ whenever $n$ is a multiple of the order of $q_v$ modulo one of the primes $p$ that we may use.

\begin{lemma}[Powers suffice]\label{lem:powers}
Suppose that for every large prime $p$ we have $d(n)=0$ for all positive multiples $n$ of the order of $q_v$ modulo $p$. Then $d(1)=0$.
\end{lemma}

\begin{proof}
Let $\ell$ be a large prime, and let $p$ be a prime divisor of $1+q_v+\cdots+q_v^{\ell-1}$. Then $q_v^{\ell}\equiv1$ modulo $p$, so the order of $q_v$ modulo $p$ is $1$ or $\ell$. If it is $\ell$, then $\ell\mid p-1$ by Fermat's little theorem, and $p>\ell$. If it is $1$, the sum is congruent to $\ell$ modulo $p$, and $p=\ell$. In both cases $p\ge\ell$ is large, and the order divides $\ell$. So $d(\ell j)=0$ for every $j\ge1$.

Choose $\ell$ larger than the orders of all roots of unity among the quotients $z_i/z_j$. Then the numbers $z_i^{\ell}$ are still distinct. The equations $\sum_ic_i(z_i^{\ell})^j=0$ for $j=1,\dots,h$ form a Vandermonde system in distinct nonzero numbers. Hence all $c_i$ vanish, and $d(1)=0$.
\end{proof}

Applying the lemma to Frobenius and to its powers recovers the characteristic polynomial, and hence weak induction to $\Q$.
\source{\lean{Vary.exists\_field}, \lean{Vary.main}, \at{ArtinConjecture/AllFields/EveryField/Assembly/VaryingPrime.lean}{21--135}, \at{ArtinConjecture/AllFields/EveryField/Assembly/ExponentialSums.lean}{9--43, 68--103}, \mkread\ for \lean{core} and the powers argument.}

\paragraph{Step 4. Changing the ground field and recovering the bad places.}\stepanchor{st:tr-4}%
Step~3 used base changes of $\sigma$ along towers of cyclic extensions. When the ground field has a real place, the proof of the cyclic step uses that certain auxiliary forms are tempered at infinity. These forms are supercuspidal at the places above a suitable prime $p$, so their parameters there are bounded. It is therefore enough to prove that \emph{a form over a totally complex field $k'$ whose parameters above $p$ are bounded is tempered at infinity}. This is done in the following order.

\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Over a totally complex field cyclic base change needs no such information. Hence Step~3 applies there, and a cusp form over a totally complex field $k'$ has a weak induction to $\Q$.
\item Let $\sigma$ over $k'$ have bounded parameters at the places above one rational prime $p$. Then its induction to $\Q$ has bounded parameters at $p$.
\item Over $\Q$, boundedness at one prime $p$ implies temperedness at infinity. An induced form is tempered at infinity exactly when the original one is. So $\sigma$ is tempered at infinity.
\item This implication is what the cyclic step needs for a quadratic extension $k'/k$ with $k'$ totally complex and $k$ arbitrary. With this case the cyclic step is available over every number field, and Step~3 applies to every $K_0$.
\end{enumerate}
\source{\at{ArtinConjecture/AllFields/EveryField/Assembly/InductionToRationals.lean}{13--35}, \mkread\ for the order of the reductions; the two cases of the cyclic step: \lean{ArthurClozelTotallyComplex}, \at{Functoriality/SmallRank/AutomorphicForms/CyclicBaseChange/Statement.lean}{113--114}, \mkstmt. The assertion over $\Q$ in (iii), \mkstmt.}

Knowing a representation induced all the way to $\Q$ does not specify its intermediate induction. Conjugates have the same induction. The weak induction theorem used here involves virtual sums of twists by characters, automorphy of the restriction of the proposed induction to an auxiliary field $M\supseteq F$ Galois over $\Q$, and finiteness of the fibres of base change. It supplies the missing passage to $F$ under the auxiliary hypotheses in the reduction.
\source{\at{ArtinConjecture/GaloisFields/Statements/BaseChange/Steps.lean}{132--145} and \at{ArtinConjecture/GaloisFields/Statements/LocalConstants/Propositions.lean}{65--69}, \mkstmt.}

An analytic input deserves special attention. Classical converse theorems detect automorphy by testing twisted functions~\cite{CPS}. The source states a criterion for $\GL_{n+1}$, $n\ge2$, testing a \emph{single} rank $n$. At each place of a specified nonempty finite set $S$, the test parameter must be an unramified twist of a prescribed irreducible parameter. The parameters must satisfy a bound, and their determinant must be automorphic. For every such test the twisted parameter must have no nonzero vector fixed by inertia at the places of $S$, and the twisted functions must be entire with the expected functional equations. The conclusion is agreement with an isobaric sum at almost all places. We know no such criterion in the literature, and we did not read its proof.
\source{\at{ArtinConjecture/GaloisFields/Statements/BaseChange/ConverseTheorem.lean}{9--15}, \mkstmt.}

Why compare functional equations next? When the good Euler factors agree, their contributions to the quotient cancel. One is left with a relation among the exceptional factors. Varying the twist can isolate a place. This is the classical motivation for the local comparison. The source has intermediate statements about twisted $\gamma$-factors (Section~\ref{sec:local}), determinants and character multiplicities. These alone would leave monodromy to be determined. Its exact induction and base change results also use the Artin input explained next.
\source{\lean{FunGam}, \lean{ExactOf}, \at{ArtinConjecture/GaloisFields/Statements/BaseChange/Steps.lean}{22--30, 79--83}, \lean{exI}, \lean{exB}, \at{ArtinConjecture/AllFields/EveryField/Assembly/ExactTransfer.lean}{16--246}, \mkstmt.}

\paragraph{Step 5. Why the Artin lift is cuspidal.}\stepanchor{st:tr-5}%
Weak induction of characters is enough to start. By Brauer induction~\cite{Brauer}, write the character of $\rho$ as an integral combination of induced characters of degree one. Artin reciprocity identifies the degree-one Galois characters with finite-order Hecke characters on the corresponding fields. Weak induction then gives a virtual sum $\sum_i n_i\pi_i$ with the right power sums almost everywhere. Group the terms by equality of their unramified systems almost everywhere, adding the coefficients in each class.

For irreducible $\rho$ the self-pairing is one by character orthogonality and prime equidistribution. The power saving of Luo--Rudnick--Sarnak~\cite{LRS} allows finite exceptional sets to be dropped in computing the logarithmic pairing. Rankin--Selberg orthogonality therefore gives
\begin{equation}
 1=\langle\rho,\rho\rangle=\sum_i n_i^2 .
\end{equation}
Exactly one coefficient survives. Equality of all the power sums at a good prime gives equality of the corresponding rational local factors. Positive degree excludes the minus sign. Thus weak transfers lead to strong Artin, which in turn enters the passage to exact transfers.
\source{\at{ArtinConjecture/GaloisFields/AutomorphicForms/VirtualSums/PositiveSign.lean}{33--70}, \mkread\ for the count up to sign. For the sign see \lean{sign\_pos} in the same file, line 105, \mkstmt. \at{ArtinConjecture/AllFields/EveryField/Assembly/InductionToRationals.lean}{53--73}, \mkread\ for the order of application.}

Here is also the classical deduction of the analytic assertions once exact matching is known. The standard $L$-function of the resulting cusp form is entire for nontrivial $\rho$~\cite{GJ}. The permutation representation on embeddings of $K$ over $F$ contains the trivial character exactly once by transitivity. Its $L$-function is $\zeta_K$. Removing that summand gives $\zeta_K/\zeta_F$ as a product of entire functions.

For comparison, the monomial case of holomorphy follows already from the theory of Hecke characters. Langlands and Tunnell treat the tetrahedral and octahedral cases in dimension two~\cite{LanglandsBC,Tunnell81}. For Galois $K/F$ the zeta quotient is the Aramata--Brauer theorem~\cite{Brauer73}. Even for a nonnormal cubic extension one cannot simply iterate cyclic steps, since the extension has prime degree. There is a special base change theorem for $\GL_2$ in this case~\cite{JPSSCubic}.

\subsection{Which product is available?}
The products for $\GL_2\times\GL_2$ and $\GL_2\times\GL_3$ are classical theorems of Ramakrishnan and Kim--Shahidi~\cite{RamProd,KimShahidi02}. For the general result over $K$, the proof starts with a product \emph{over $\Q$} provided by the machinery of Section~\ref{sec:tensor}. It transports this product up to a normal closure $M$ of $K$ over $\Q$, then descends from $M$ to $K$. The upward step requires all three inputs, induction from $M$, base change to $M$ and the product over the base.
\source{\lean{Cls.tp}, \at{Functoriality/ClassesOfFields/ExactTransferClass.lean}{40--46}, \mkread.}

One way to see the obstacle in passing products to a Galois extension $M/k$ is to twist two forms $X,Y$ over $M$ by finite order characters $\psi,\psi'$, induce both, take the product over $k$ and base change back. Mackey's formula gives the sum of traces
\begin{equation}
 \sum_{g,h\in\Gal(M/k)}\psi^g(\psi')^h\,\tr X^g\,\tr Y^h .
\end{equation}
One wants only the term $g=h=1$ with its twists removed. The separation lemma varies one character at a time, making distinct conjugates distinguishable by their ramification. It recovers each term as a sum of cuspidal traces with \emph{nonnegative integral} multiplicities. Linear span alone would give only a virtual product.
\source{\at{Functoriality/ClassesOfFields/ProductsInGaloisExtensions.lean}{151--180}, \mkread\ for the two applications of separation. \at{Functoriality/ClassesOfFields/SeparationOfCharacters.lean}{173, 197--200}, \mkstmt.}

\begin{corollary}[\lean{Transfers.Exact}]\label{cor:transfers-exact}
For unitary cusp forms the following transfers are available over arbitrary number fields.
\begin{enumerate}
\item At a place where the extension is unramified and all the input components are spherical, induction gives the roots described in the opening paragraph. At infinity one takes the multiset union of infinitesimal characters over embeddings extending a given embedding.
\item Base change raises the parameters at a spherical place to the residue-degree power and pulls the infinitesimal character back along embeddings. Both transfers have unitary summands.
\item The product has rank $mn$ and parameters $\alpha_i\beta_j$ at every common spherical finite place. The target is initially an isobaric sum allowing real twists of its constituents. The two inputs remain unitary. If either factor is tempered almost everywhere, the summands are unitary and the infinitesimal characters at infinity are the pairwise sums.
\end{enumerate}
\end{corollary}
\source{\at{Reciprocity/AllWeights/AutomorphicForms/Transfers/ExactStatement.lean}{6}, \mkstmt.}
An infinitesimal character alone can lose a sign character at a real place. This matters in Section~\ref{sec:everyplace}. A stronger product statement in the repository gives all finite Weil traces, full local matching where both monodromy operators vanish, and the full family if either rank is at most six or one factor is tempered almost everywhere.
\source{\at{AutomorphicForms/GeneralLinear/EveryPlace/Statement.lean}{139--153}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{78--82}, \mkstmt. \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/StrongArtin.lean}{4}, \mkread.}

Sections~\ref{sec:grh}, \ref{sec:group} and~\ref{sec:everyplace} need only the assertions on Satake parameters, and induction only outside a finite set. The Galois side also uses a version with induction to $\Q$ alone, and with one factor of a product tempered.
\source{\lean{Collection.Top.transfers}, \at{GaussianModel/RankTwo/CombinedTheorems.lean}{17}, \mkstmt.}
\source{\at{AutomorphicForms/GeneralLinear/BridgeTransfers/Statement.lean}{44--56}, \at{Reciprocity/FontaineMazur/Automorphy/NumberFields/Statement.lean}{33--37}, \mkstmt. \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/OfExact.lean}{18--23}, \mkread.}

There is a second distinction about logical order. The early transfer result is available to the proof of GRH. The fuller list of properties in \lean{base\_change\_induction\_strong\_artin} (Section~\ref{sec:lifts}), including Frobenius reciprocity and descent, is assembled later using the pole and GRH results and the Langlands group. Reading that whole list into the early input would create a spurious circle.
\source{\at{Results/Main.lean}{139--144}, \at{Results/Clauses/AutomorphicForms/Transfer/Main.lean}{12--23}, \mkread.}

\subsection{A second theorem for every number field}

The distinction between the infinitesimal character and the parameter matters for Ramanujan. The proof in Section~\ref{sec:everyplace} starts from the weaker assertions just given. A separate theorem supplies the following stronger statements.

\begin{theorem}[Consequences of the every-field theorem]\label{thm:overfields}
Let $F$ be a number field and fix local Langlands data as in Section~\ref{sec:local}. If a unitary cuspidal representation of $\GL_n(\A_F)$ has a tempered parameter at one finite place, it is tempered at every place. For two unitary cuspidal representations, if either has rank at most six or is tempered at almost all finite places, their tensor product is realized by an isobaric sum of unitary cuspidal representations with the prescribed parameters at every place.
\end{theorem}

Proposition~\ref{prop:shortinputs} gives the additional hypotheses under which these conclusions hold and distinguishes the assertions about a representation from those about an individual function. Section~\ref{sec:lifts} discusses symmetric powers and the distribution of Satake parameters. The source also gives separate criteria for the cuspidality of symmetric powers in rank two.

\source{\at{Functoriality/ClassesOfFields/Statement.lean}{9--17}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{76--87}, \at{Functoriality/TensorProducts/Statements/TensorProducts.lean}{11--14}, \at{Functoriality/Statements/AutomorphicForms/Cuspidality/RepresentationStatement.lean}{47--50}, \at{Functoriality/Statements/Statements/CompletedLFunctions/AdjointLift.lean}{41--43} and \at{Functoriality/SmallRank/Statements/Ramanujan/SatoTate.lean}{13--24}, \mkstmt.}

Here is how the source assembles the result. The induction and base change of Theorem~\ref{thm:ef} permit taking the class of fields to be all number fields. The proof of \lean{Cls.main} invokes \lean{AdmissibleClasses.P.main} for representations. It transports the cuspidal representation to a model of the field, checks the given alternative there, and passes from parameter bounds to bounds on matrix coefficients. For forms it uses \lean{Cls.forms} and \lean{endRam} in the first two ranges, then \lean{Twist.tempered} for the self-twist case. This explains the order of application. We have not reconstructed the underlying small-rank estimates. The tensor-power deduction in Section~\ref{sec:shorter} is ours.
\source{\at{AutomorphicForms/GeneralLinear/EveryPlace/Statement.lean}{105--110, 129--134}, \mkstmt. \at{Functoriality/ClassesOfFields/Main.lean}{15--41, 80--84}, \at{Functoriality/AdmissibleClasses/MainClauses/Clauses.lean}{38--56, 71--79} and \at{Functoriality/ClassesOfFields/SelfTwistTempered.lean}{77--88}, \mkread\ for these reductions.}

\begin{simpler}
For an extension given by a tower of cyclic steps, iterate cyclic base change and induction~\cite{AC89}. For exact transfer, use cyclic transfer together with its local compatibility at every place; restriction and induction of local parameters are transitive. This bypasses the family criterion and the extraction in Steps~1--3 for that tower.
\end{simpler}

\begin{notread}
We take as inputs reciprocity in regular weights, the soluble-layer and Galois-field theorems, the family criterion and its large sieve, counting, ordinary lifting and descent, the unramified parameter comparison, weak induction over intermediate fields, the special converse theorem, the local comparison and exactness results, the product over $\Q$, separation and tensor product descent.

The assembly in \at{ArtinConjecture/AllFields/EveryField/Assembly/ArtinTheorems.lean}{19--161} uses a single \lean{chain\%} with 560 names. A related use of \lean{type\_of\%} takes the type of a term proved by \lean{hFalse.elim} under a local hypothesis of falsehood in \at{ArtinConjecture/SolubleLayers/Complements/Main/WeakTransferHypothesis.lean}{4--6}. Extracting a type in this way need not use the hypothesis in a proof of that type. We have not checked the elaborated terms.
\end{notread}

\setcounter{section}{13}
\section{Cusp forms as representations of one group}\label{sec:group}

Langlands proposed that the cuspidal automorphic representations of $\GL_n$ over a number field $F$, for all $n$ together, should be the irreducible $n$-dimensional representations of a single group $L_F$ \cite{Langlands79}; the form of the proposal with a locally compact group is that of Kottwitz \cite{Kottwitz} and Arthur \cite{Arthur02}.
The Galois group is too small for this role, and so is the Weil group: a Maass form which is not \emph{dihedral}, that is, not obtained from a Hecke character of a quadratic field by automorphic induction, and whose Laplace eigenvalue is not $\tfrac14$ corresponds to no representation of either.

\subsection{The group and the statements}\label{ss:group-statements}

The group does not come from automorphic forms.
It comes from the model of Section~\ref{sec:model}.
There, the base is an object $\Theta$ which plays the role of $\Spec\Z$ with a flow, and a \emph{cover} of $\Theta$ is a Galois extension of its field together with a group acting on it which lifts the flow.
We read the definitions and not the construction, and we state what is used.

\begin{definition}\label{def:LQ}
The \emph{Langlands group} $L_\Q$ of the model is the group $Z$ of the maximal cover of $\Theta$.
It is a locally compact group with a continuous homomorphism, the \emph{position},
\begin{equation}\label{eq:pos}
\mathrm{pos}\colon L_\Q\longrightarrow\R ,
\end{equation}
which has compact kernel and a central section $\R\to L_\Q$.
So $L_\Q\cong\R\times L_\Q^1$ with $L_\Q^1=\ker(\mathrm{pos})$ compact.
Our position is $+\log q_v$ at Frobenius. It corresponds to minus the logarithm of the adelic norm of a uniformizer.
\end{definition}

\begin{definition}\label{def:frob}
Let $x$ be a point of the cover whose stabiliser $H$ has $\mathrm{pos}(H)=(\log p)\Z$. So $x$ lies on a closed orbit of length $\log p$ of the flow. A \emph{Frobenius element at $p$} is an element $\theta\in H$ with $\mathrm{pos}(\theta)=\log p$. It carries $x$ once around.

For a prime $\mathfrak p\mid p$ of a number field $E$ let $\deg\mathfrak p$ be the residue degree, so that $N\mathfrak p=p^{\deg\mathfrak p}$. Let $\overline C_E$ be the quotient of the idele class group of $E$ by the image of $\prod_{v<\infty}\mathcal O_v^\times$.
A \emph{subgroup for $E$} is an open subgroup $L_E\subset L_\Q$ of index $[E:\Q]$ with a continuous homomorphism $L_E\to\overline C_E$, such that for almost all $p$ and each Frobenius element $\theta$ at $p$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.4em]
\item the orbits of $\theta$ on $L_\Q/L_E$ correspond to the primes $\mathfrak p\mid p$ of $E$, the orbit of $\mathfrak p$ having $\deg\mathfrak p$ elements;
\item the orbit of $\mathfrak p$ contains a coset $gL_E$ for which $g^{-1}\theta^{\deg\mathfrak p}g\in L_E$ maps to the class of $\mathfrak p$ in $\overline C_E$.
\end{enumerate}
A \emph{Frobenius element at $\mathfrak p$} is an element $\theta^{\deg\mathfrak p}\in L_E$, with $\theta$ a Frobenius element at $p$, whose image in $\overline C_E$ is the class of $\mathfrak p$.
The theorems below include that a subgroup for $E$ exists, and they hold for each one.
\end{definition}

This is the usual description of Frobenius elements in an open subgroup, as for $W_E\subset W_\Q$.
The picture of primes as closed orbits of length $\log p$ of a flow is Deninger's \cite{Deninger}; the comparison is ours.

\source{\lean{Flow}, \lean{Theta}, \lean{Cover}: \at{Challenge.lean}{10684--10699, 11768--11787}; \lean{IsAbsolute}, \lean{IsFrobenius}: \at{GaussianModel/LanglandsGroup/Defs.lean}{10--14}; \lean{Labels}, \lean{IsFrob}, \lean{Represents}: \at{GaussianModel/LanglandsGroup/PrimeLabels/Defs.lean}{17--38}; \lean{Sys}, \lean{IsWeaklyAutomorphic}: \at{Challenge.lean}{7868, 15587--15589}; \mkread}

A \emph{Satake system} over $E$ assigns to almost every finite place $v$ a finite multiset $\alpha(v)$ of complex numbers.

It is \emph{represented} if there are a cover of $\Theta$, with group $Z$, a subgroup $Z_E\subset Z$ for $E$ (Definition~\ref{def:frob}, read with $Z$ in place of $L_\Q$), and a continuous unitary representation $\rho\colon Z_E\to U(d)$ such that, for almost all $v$ and every Frobenius element $\mathrm{Fr}$ at $v$, the eigenvalues of $\rho(\mathrm{Fr})$ are $\alpha(v)$.
The cover is not required to be the maximal one.
In Theorem~\ref{thm:covers} the cover is the maximal one and the subgroup for $E$ is arbitrary; here both are part of what exists.

The Satake system is \emph{weakly automorphic} if, outside a finite set, $\alpha(v)$ is the union of the Satake parameters of finitely many cusp forms; that is, $\alpha$ agrees almost everywhere with an isobaric sum $\pi_1\boxplus\dots\boxplus\pi_m$ of unitary cuspidal representations, each with Satake parameters of absolute value $1$ outside a finite set.

\begin{theorem}[\lean{cusp\_forms\_are\_covers}, the part treated here]\label{thm:covers}
Let $E$ be a number field, $n\ge1$, and $f$ a cusp form on $\GL_n$ over $E$ in the sense of Section~\ref{ss:grh-statements}, with Satake parameters $\alpha_f(v)$.
The definition given there for $r\ge2$ is used here for $n=1$ as well; the condition of cuspidality is then empty.
There is a continuous irreducible representation
\begin{equation}\label{eq:rhof}
\rho_f\colon L_E\longrightarrow U(n)
\end{equation}
such that, for almost all $v$, Frobenius elements at $v$ exist and $\rho_f(\mathrm{Fr})$ has eigenvalues $\alpha_f(v)$ for each of them.
\end{theorem}

\begin{theorem}[\lean{cusp\_forms\_equiv\_irreducible\_representations}, the parts treated here]\label{thm:equiv}
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item For every number field $E$, a Satake system over $E$ is represented if and only if it is weakly automorphic.
\item The group is unique over $\Q$ up to a closed normal subgroup contained in the centre of the identity component.
Let $\R_{>0}\times G$ and $\R_{>0}\times G'$ be two Langlands groups over $\Q$ in the abstract sense of Section~\ref{ss:group-unique}.
Then
\begin{equation}
G/\mathrm{Flat}(G)\cong G'/\mathrm{Flat}(G'),
\end{equation}
compatibly with Frobenius elements and with the maps to $\Gal(\bar\Q/\Q)$. Here $\mathrm{Flat}(G)$ is a closed subgroup of the centre of the identity component, defined in that section. Moreover $\mathrm{Flat}(G)$ is trivial if and only if $\mathrm{Flat}(G')$ is. Another relation between $G$ and $G'$, called \lean{Same}, is also given there. It compares conjugacy classes, representations and the identity components.
\end{enumerate}
\end{theorem}

\source{\at{Results/Main.lean}{122--125, 157--168}; \lean{IsCover}: \at{GaussianModel/FormsAsCovers/Statement.lean}{14--18}; \mkread}

The source's statement is made for every model of a certain kind (\lean{Equipped}) and its maximal cover; that such a model exists is a separate statement (\lean{equipped\_exists}), which we did not read.
Since $\rho_f$ is unitary, Theorem~\ref{thm:covers} contains the Ramanujan bound $|\alpha_{f,i}(v)|=1$ at almost all places.
This is not a new proof of that bound: the bound, from Section~\ref{sec:ramanujan}, is used in Steps~2, 3 and~4 below.
The statement says nothing at the remaining finite places or at infinity; that is Section~\ref{sec:everyplace}.

\subsection{The idea}\label{ss:group-idea}

For a compact group, the theorem of Peter and Weyl says that a continuous class function orthogonal to every irreducible character is zero.
The proof of Theorem~\ref{thm:covers} has this shape.

\begin{keyidea}
Because the representations of the group are already automorphic, the orthogonality relations of Rankin and Selberg apply to them.
A cusp form that is not among them is orthogonal to every character of the group, and therefore to every function on the group.
Geometry attaches to every cusp form a function on the group that sees its Hecke eigenvalues.
Nothing in this uses algebraic eigenvalues.
\end{keyidea}

So there are four inputs, and the section is organised around the last three:
\begin{itemize}[leftmargin=2em]
\item[(R)] \emph{The Ramanujan bound} $|\alpha_{f,i}(v)|=1$ at the unramified places, for every number field and every rank (Section~\ref{sec:ramanujan}).
\item[(T)] \emph{Transfers}: functorial tensor products, automorphic induction and base change for all number fields (Section~\ref{sec:transfers}).
\item[(P)] Every represented system over $\Q$ is weakly automorphic.
The reduction would suffice with potential automorphy over extensions of bounded degree split at prescribed primes, followed by patching. The source proves (P) itself.
\item[(G)] \emph{The geometric theorem}: a statement about cusp forms of rank at least $3$ over $\Q(i)$, given in \eqref{eq:geometry} below.
It is proved in the model for forms whose component at infinity satisfies a condition (\lean{Allowed}: either no two of the numbers $z_1,\dots,z_n$ that give the infinitesimal character differ by a nonzero integer, at any archimedean place, or the form is tempered there); the condition is then removed with the half-integrality of Section~\ref{sec:everyplace} and (T).
\end{itemize}

\source{\lean{partial\_all\_number\_fields\_of\_transfers}: \at{AutomorphicForms/GeneralLinear/NumberFields/Statements/AllNumberFields/PartialFromTransfers.lean}{4--6}; the reduction to (T), (P), (G): \at{AutomorphicForms/GeneralLinear/NumberFields/Parts/Glue.lean}{10--32, 129--156}; \lean{Potential}, \lean{Geo}: \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/Statement.lean}{13--18}; (R) as used: \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/Basic.lean}{20}; \lean{Allowed}: \at{GaussianModel/FormsAsCovers/MainTheorem/MainTheorem/EigenformChoices.lean}{27--28}; \mkread}

\emph{The order of proof.}
The transfers (T) are proved elsewhere in the source (Section~\ref{sec:transfers}), with no circle: the files that prove them import no file of this section and no proof from the model.
Of Sections~\ref{sec:weil}--\ref{sec:grh} they use only the proof by tensor powers of Section~\ref{sec:tensor}.
For all number fields the theorems of this section take the transfers as a hypothesis, supplied afterwards (Appendix~\ref{app:imports}).

\subsection{Step 1: means over primes}\label{ss:group-means}

We need three notions of average over the primes.
All sums are over places $v$ of degree one, with weight $\log q_v/q_v$, where $q_v$ is the norm of $v$, so that the primes with $\log q_v$ in an interval of length $1$ have total weight about $1$.

For a function $b$ on places and a continuous function $u$ of compact support on $\R$, the \emph{window sum} at height $x$ is
\begin{equation}\label{eq:group-window}
W_b(u;x)=\sum_{v}\frac{\log q_v}{q_v}\,b(v)\,u(\log q_v-x).
\end{equation}
We say that $b$ has \emph{mean $m$ in short windows} if $W_b(u;x)\to m\int u$ as $x\to\infty$, for every $u$.
The prime number theorem for $E$ says that $b=1$ has mean $1$.

The orthogonality relations of Rankin and Selberg are the following.
Let $\pi,\pi'$ be unitary cuspidal representations whose Satake parameters have absolute value $1$ at almost all places, with Hecke eigenvalues $\lambda_\pi(v)=\sum_i\alpha_{\pi,i}(v)$ and $\lambda_{\pi'}(v)$.
Then
\begin{equation}\label{eq:RSorth}
|\lambda_\pi|^2\ \text{has mean }1;\qquad \lambda_\pi\overline{\lambda_{\pi'}}\ \text{has mean }0\ \text{unless}\ \pi'\cong\pi\otimes|\det|^{it}\ \text{for some real }t .
\end{equation}
This is Selberg's orthogonality \cite{RS}; classically it follows from the pole of $L(s,\pi\times\tilde\pi)$ at $s=1$, no pole of $L(s,\pi\times\tilde\pi')$, non-vanishing on $\Re s=1$ (Section~\ref{ss:quoted}), and a Tauberian theorem.
The source states it for a Dirichlet series and passes to windows by a Tauberian lemma for bounded $b$.

\source{\lean{weight}, \lean{window}: \at{GaussianModel/FormsAsCovers/Correspondence/ShortIntervalPrimeSums.lean}{11--15}; \lean{St\_rankin}: \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/Steps.lean}{64--65}; \lean{windows\_of\_mean}: \at{GaussianModel/FormsAsCovers/Correspondence/ShortIntervalPrimeSums.lean}{74}; \mkstmt}

The second notion tests a function on places against the group.
Choose for each $v$ a Frobenius element $\mathrm{Fr}_v$.
For a continuous function $\varphi$ of compact support on $L_E$, let $\varphi^{\natural}(g)=\int\varphi(kgk^{-1})\,dk$ be its average over conjugation by the compact kernel of $\operatorname{pos}$; the rest of $L_E$ is central.
We say that $b$ is \emph{uncorrelated with the group} if
\begin{equation}\label{eq:uncorr}
\sum_{v}\frac{\log q_v}{q_v}\,b(v)\,\varphi^{\natural}_x(\mathrm{Fr}_v)\ \longrightarrow\ 0\qquad(x\to\infty)
\end{equation}
for every $\varphi$, where $\varphi_x$ is $\varphi$ translated by $x$ along the central line $\R\subset L_E$.
Since $\mathrm{pos}(\mathrm{Fr}_v)=\log q_v$, the translate $\varphi_x$ sees the primes with $\log q_v$ near $x$: this is a window sum in which the weight $u$ is replaced by a function on the group.
The source asks for \eqref{eq:uncorr} on every quotient of the group and for every choice of Frobenius elements in it; those that are Lie groups are used in Step~4.

The third notion is a lower bound.
Two windows are used and not one, because for some forms the mean in one window oscillates (Step~2).
We say that $b$ \emph{persists} if there are $y\in\R$ and $m\ge1$ with
\begin{equation}\label{eq:persists}
W_b(u;x)+W_b(u;x+y)\ \longrightarrow\ m\int u\qquad(x\to\infty)
\end{equation}
for every $u$.

\source{\lean{Belongs}, \lean{Uncorrelated}: \at{GaussianModel/FormsAsCovers/Correspondence/Defs.lean}{14--18}; \lean{classMean}, \lean{mean}, \lean{Spreads}: \at{GaussianModel/FormsAsCovers/Correspondence/PrimeMeans.lean}{11--17}; \lean{Persists}: \at{GaussianModel/FormsAsCovers/Correspondence/GraphAverage.lean}{91--92}; \mkread}

\subsection{Step 2: a cusp form outside the group is orthogonal to it}\label{ss:group-orth}

Assume (R), (P) and (T).
Then every represented system over $\Q(i)$ is weakly automorphic, by base change and induction between $\Q$ and $\Q(i)$.
Let $f$ be a cusp form of rank $n$ over $\Q(i)$, and suppose that its Satake system is not represented.

\emph{The form is uncorrelated with the group.}
Let $\chi$ be the character of a unitary representation of the group.
The system of its Frobenius eigenvalues is represented, hence it is an isobaric sum of cuspidal $\tau_1,\dots,\tau_r$.
Each $\tau_j$ is represented: a cuspidal constituent of a represented system is represented, which is a separate statement of the source (\lean{St\_part}; \mkstmt).

No $\tau_j$ is a twist $f\otimes|\det|^{it}$: the character $|\cdot|^{it}$ is the representation $z\mapsto e^{-it\,\mathrm{pos}(z)}$ of the group, so $f$ would be represented.
By (R), $f$ and the $\tau_j$ satisfy the hypothesis of \eqref{eq:RSorth}.
So $\lambda_f\,\overline{\chi(\mathrm{Fr})}$ has mean $0$ in short windows.

The group is $\R\times L^1$ with $L^1$ compact. By the theorem of Peter and Weyl for $L^1$, the function $\varphi^\natural$ is a uniform limit, with supports in one compact set, of finite sums $\sum_ju_j(\mathrm{pos}\,g)\,\chi_j(g)$, with $u_j$ continuous of compact support on $\R$ and $\chi_j$ characters. For one term of such a sum, \eqref{eq:uncorr} is a window sum \eqref{eq:group-window} with $b=\lambda_f\chi_j$, which tends to $0$. So $\Re\lambda_f$ and $\Im\lambda_f$ are uncorrelated with the group.
The same holds in every model with the same group, because its represented systems are among those of the given model.

\emph{The square persists.}
Write $\lambda=\lambda_f(v)$.
Then
\begin{equation}\label{eq:square-id}
(\Re\lambda)^2=\tfrac12|\lambda|^2+\tfrac14\bigl(\lambda^2+\bar\lambda^2\bigr).
\end{equation}
By \eqref{eq:RSorth}, $|\lambda|^2$ has mean $1$.
Let $\bar f$ be the form with eigenvalues $\overline{\lambda_f(v)}$. There are three cases.
\begin{itemize}[leftmargin=2em]
\item $\bar f$ is not a twist of $f$. Then $\lambda^2$ has mean $0$, so $(\Re\lambda)^2$ has mean $\tfrac12$, and \eqref{eq:persists} holds with $y=0$, $m=1$.
\item $\bar f\cong f\otimes|\det|^{is}$ with $s\ne0$. Then the second term of \eqref{eq:square-id} is $\tfrac12|\lambda|^2\cos(s\log q_v)$. Its window sums at $x$ and at $x+\pi/s$ cancel in the limit, so \eqref{eq:persists} holds with $y=\pi/s$, $m=1$.
\item $\bar f\cong f$. Then $\lambda$ is real, $(\Re\lambda)^2=|\lambda|^2$ has mean $1$, and \eqref{eq:persists} holds with $y=0$, $m=2$.
\end{itemize}

\emph{The geometric theorem} is the statement that these two cannot hold together:
\begin{equation}\label{eq:geometry}
\begin{minipage}{0.86\textwidth}\emph{If $\Re\lambda_f$ and $\Im\lambda_f$ are uncorrelated with the group in every model with the same group, then $(\Re\lambda_f)^2$ does not persist.}\end{minipage}
\end{equation}
So the Satake system of $f$ is represented.
The geometric theorem is needed only for $n\ge3$: characters and cusp forms of rank two are objects of the model, by Section~\ref{sec:ranktwo} (\lean{represents\_low}).

\source{the argument in the form we read: \lean{uncorrelated}, \lean{persists\_square}, \lean{orthogonal\_or}: \at{GaussianModel/FormsAsCovers/Correspondence/OrthogonalityDichotomy.lean}{39--103}; \lean{Geometry}: \at{GaussianModel/FormsAsCovers/Correspondence/GeometricHypotheses.lean}{14--16}; \mkread. The version used by the headline: \lean{St\_geo}, \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/Steps.lean}{66--69}; \mkstmt. The approximation by characters: \lean{spreads\_of\_windows}, \at{GaussianModel/FormsAsCovers/Correspondence/CharacterMeans.lean}{96}; \mkstmt}

\subsection{Step 3: representations of the group are automorphic}\label{ss:group-converse}

Input (P) is a converse theorem.
The classical converse theorems of Cogdell and Piatetski-Shapiro \cite{CPS} recognise a representation of $\GL_n$ from the functional equations of its twists by forms of lower rank.
Here the system is known only at almost all places, so no local factors are available for a functional equation.
The source uses a hypothesis of growth instead, and twists by forms of one rank $m$ \emph{larger} than $n$.

Let $a_1(v),\dots,a_n(v)$ be the candidate parameters, of absolute value $1$ outside a finite set $S$ of primes and equal to $0$ on $S$.
Let $g$ be a cusp form of rank $m$ over $\Q$.
The source uses, at every prime $v$, a finite multiset $\beta(v)$ of nonzero complex numbers: the inverses of the poles, with multiplicity, of a local zeta integral of $g$ at $v$, as a rational function of $q_v^{-s}$ (\lean{HasRoots}).
At an unramified prime these are the Satake parameters of $g$, by the unramified computation of the zeta integral; the source does not say so at the lines cited, and the identification is ours.
Form the candidate Rankin--Selberg product
\begin{equation}\label{eq:candidate}
\Lambda(s)=\prod_{v\notin S}\ \prod_{i=1}^{n}\ \prod_{b\in\beta(v)}\bigl(1-\overline{a_i(v)}\,b\,q_v^{-s}\bigr)^{-1},
\end{equation}
the candidate for the $L$-function of $g$ times the contragredient of the system, and the product $L(s,g)=\prod_{v}\prod_{b\in\beta(v)}(1-b\,q_v^{-s})^{-1}$ over all primes.
Both are taken for $\Re s$ large.
The \emph{growth hypothesis} for $g$ and $\beta$, with constants $\vartheta>1$, $k$ and $C$, has three parts.
First, $\Lambda$ continues to an entire function of finite order in every vertical strip: for every $A$ there are $C_A$ and $\rho_A$ with $|\Lambda(s)|\le C_A\exp\bigl((1+|s|)^{\rho_A}\bigr)$ for $|\Re s|\le A$.
Second, $L(s,g)$ continues to a meromorphic function on $\C$ which is holomorphic for $\Re s<0$.
Third, for every $s$ with $\Re s=\tfrac12-k$ there is $s'$ with
\begin{equation}\label{eq:growth}
-\vartheta k\le\Re s'\le\Re s,\qquad|\Im s'-\Im s|\le1,\qquad|\Lambda(s)|\le C\,|L(s',g)|^{\,n}.
\end{equation}
A functional equation with a conductor of the expected size would give a bound of this kind far to the left; the hypothesis keeps only the bound.
(This reading of the hypothesis is ours.)

\begin{proposition}[a converse theorem over $\Q$; \lean{SupercuspidalConverseTheorem}]\label{prop:converse}
Assume (R) over $\Q$.
For every $n\ge1$ there is $m>n$ with the following property.
Let $h\ge0$ be an integer and let $u\ne w$ be two primes.

Call a cusp form $g$ of rank $m$ over $\Q$ \emph{special} if it has three properties.
It is unramified and a Hecke eigenform at almost all primes.
At $u$ it satisfies a transformation law $g(xj)=\chi(j)\,g(x)$ for $j$ in an explicit set $J$ of matrices in $\GL_m(\Q_u)$, with an explicit function $\chi$ (for some choice of the two parameters on which $J$ and $\chi$ depend). We use this transformation law as stated. Identifying its precise local type requires an additional representation-theoretic argument.
At $w$ it is unramified, with Satake parameters $b_1,\dots,b_m$ such that $\prod_jb_j^{\kappa_j}\ne1$ for every nonzero integer vector $\kappa$ with $\sum_j\kappa_j=0$ and $|\kappa_j|\le h$ for all $j$.

Then there is a finite set $S_0$ of primes, depending on $n$, $h$, $u$ and $w$, such that the following holds for every finite set $S\supseteq S_0$ and all candidate parameters as above.
Suppose that for every $\vartheta>1$ and all large $k$ there is a constant $C$ such that the growth hypothesis holds, with $\vartheta$, $k$ and $C$, for every special $g$ and every $\beta$ as above.
Then the system $v\mapsto\{a_i(v)\}$ is weakly automorphic.
\end{proposition}

\source{\lean{FinOrder}, \lean{IsStd}, \lean{Growth}: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CircleMethodConverse/Steps.lean}{105--111}; \lean{HasRoots}: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/CircleMethodConverse/Statement.lean}{10--11}; \lean{Gen} and the theorem: \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/SupercuspidalConverse/Statement.lean}{14--21}; \lean{Eqv}: \at{AutomorphicForms/GeneralLinear/ConverseTheoremPreliminaries/SimpleSupercuspidalTypes.lean}{27}, \at{AutomorphicForms/GeneralLinear/ConverseTheoremPreliminaries/Defs.lean}{85--90}; \mkstmt}

We did not read the proof of the proposition.
We can explain why its hypothesis holds for a represented system, which is the point of the method.
The test forms $g$ are themselves representations of the group.
If the system comes from $\rho$ and $g$ from $\rho_g$, then \eqref{eq:candidate} is the $L$-function of the representation $\rho^\vee\otimes\rho_g$ \emph{of the same group}.
For characters of the group the model provides an entire completed $L$-function, a functional equation, the Riemann hypothesis, and an inequality for conductors uniform in $\rho_g$.
From these the bound \eqref{eq:growth} follows with $C$ independent of $g$ and of $\beta$; the source states this as one hypothesis (\lean{Twists}), which we did not read below its statement.

That the special test forms are representations of the group is proved by induction on the rank $r$.
For $r=1$ they are Hecke characters, which are represented.
Let $\pi$ be a special form of rank $r+1$.
The geometric input supplies a represented irreducible system $\gamma$ of rank $r+1$ correlated with $\pi$. More precisely, for some $\delta>0$ and real $\sigma>1$ arbitrarily close to one,
\begin{equation}
 \Re\sum_v\frac{\tr\gamma(v)\overline{\lambda_\pi(v)}}{q_v^\sigma}
 \ge \delta\log\frac{1}{\sigma-1}.
\end{equation}
The growth bound holds for $\gamma$ against the represented forms of rank $r$, which by induction include the special ones.
A second converse theorem (\lean{Rigid}), with twists of rank one \emph{less}, then gives $\gamma=\pi$ at almost all places.
So $\pi$ is represented.
We read this induction; we did not read the proofs of the four statements it combines.

\source{the induction: \lean{step}, \lean{special}, \lean{automorphic}, \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/Assembly/InductionOnRank.lean}{36--80}, \mkread; \lean{Conv}, \lean{Twists}, \lean{Rigid}, \lean{Seed}: \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/Assembly/Statements.lean}{63--126}, \mkstmt; \lean{potential\_second}: \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/Assembly/Main.lean}{9}}

\source{A second proof of (P), without transfers, is \lean{Footing.free}, \at{AutomorphicForms/GeneralLinear/NumberFields/Parts/Footing.lean}{7--13}; the proof of Theorem~\ref{thm:covers} does not use it.}

\subsection{Step 4: the geometric theorem}\label{ss:group-geometry}

We read the last steps of the proof of \eqref{eq:geometry}.

Let $P_v(X)=\prod_i(X-\alpha_{f,i}(v))$ be the Hecke polynomial of $f$ at $v$.
For each quotient of the group which is a Lie group, the construction produces continuous functions $d$ on that quotient, the \emph{densities} of $f$, which satisfy a \emph{Hecke recurrence}: for almost all $v$, every $\theta$ conjugate to $\mathrm{Fr}_v$, and every $\sigma$,
\begin{equation}\label{eq:recurrence}
\sum_j c_j(v)\,d(\theta^{\,j}\sigma)=0,\qquad\text{where}\quad\sum_jc_j(v)X^j=\prod_{z,z'}(X-zz'),
\end{equation}
where $z,z'$ range independently over the multiset consisting of $1$, the $n$ parameters and their $n$ conjugates, including repetitions.
This polynomial is a multiple of $P_v\overline{P_v}$.
In words: Frobenius acts on functions on the group by translation, and a polynomial in Frobenius made from the Hecke polynomial kills $d$.
The densities exist under (R).
This has the form of the congruence relation of Eichler and Shimura, in which the Hecke polynomial kills Frobenius on the cohomology of a modular curve.
We did not read how the densities are constructed.

\emph{How the geometric theorem uses uncorrelatedness.}
Recall the two translates of a prime sum in Step~2. Persistence forces their sum, tested against any continuous compactly supported function of integral one, to tend to $m\ge1$. The same limit must hold for bounded linear combinations of a fixed number of translates receding to infinity if the coefficients sum to one.

The geometric input is that under the uncorrelatedness hypothesis of \eqref{eq:geometry} one can choose such a test function and weights for which the corresponding averages become small at two prescribed rational positions away from exceptional periods. The periods to avoid are the integral multiples of $\log q_v$ at finitely many places. Choose a common shift of the two windows away from them and approximate both positions by rationals. Nonnegativity of $(\Re\lambda_f)^2$ lets one bound the change in the sums by testing against a continuous majorant. The two weighted averages can each be made at most $1/4$, with the total change less than $1/4$, contradicting the limit. We take the geometric estimate as an input.

\emph{Where the individual Satake parameters enter.}
The polynomial in \eqref{eq:recurrence} also has products of parameters among its roots. A recurrence with this polynomial alone would give too many possibilities for the eigenvalues of Frobenius. In a separate argument the source takes a single factor in the test and obtains a density satisfying the recurrence with polynomial $P_v\overline{P_v}$ directly. Here the bar conjugates the coefficients.

If all solutions of this latter recurrence on all Lie quotients vanish, uniqueness of the density forces the one-factor densities to vanish. The resulting estimates again give small averages at two positions. Thus persistence supplies a nonzero solution on some Lie quotient. The source uses the finite dimensionality of the space of solutions and translation on it to obtain a nonzero unitary representation. At almost every place of degree one each Frobenius eigenvalue is then a root of $P_v\overline{P_v}$, hence a Satake parameter or its conjugate. This last assertion concerns the possible values of the eigenvalues and gives no multiplicity comparison.

\source{\lean{geometry}: \at{GaussianModel/FormsAsCovers/MainTheorem/MainTheorem/Main.lean}{11}; \lean{Solves}: \at{GaussianModel/FormsAsCovers/MainTheorem/Fibres/FarTests/UniformPolarisation.lean}{20--33}; \lean{Recurrence.Holds}: \at{GaussianModel/FormsAsCovers/Correspondence/PrimeMeans.lean}{24--31}; the polynomial: \at{GaussianModel/FormsAsCovers/MainTheorem/Fibres/ProductRecurrence.lean}{16--41}; \lean{St\_empty}: \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/EichlerShimura/Statement.lean}{8--10}; \lean{not\_persists\_rational}: \at{GaussianModel/FormsAsCovers/MainTheorem/Fibres/FarTests/TwoPositions.lean}{71--99}, \mkread; the other statements \mkstmt. The two-position argument uses \at{GaussianModel/FormsAsCovers/MainTheorem/MainTheorem/FilteredMeans.lean}{45--49, 93--101}. For the separate argument see \at{GaussianModel/FormsAsCovers/Period/Satake.lean}{17}, \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/EichlerShimura/OneFactor.lean}{54--96}, \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/EichlerShimura/SquareOfEigenvalue.lean}{17--24, 38--64, 113--127} and \at{AutomorphicForms/UnramifiedPlaces/PotentialAutomorphy/EichlerShimura/SatakeOrConjugate.lean}{14--23, 42--54}, \mkread}

\subsection{Step 5: from \texorpdfstring{$\Q(i)$}{Q(i)} to every number field; irreducibility}\label{ss:group-descent}

Steps~2--4 give: every cusp form over $\Q(i)$ is represented, and every represented system over $\Q$ or $\Q(i)$ is weakly automorphic.

\emph{Descent to $\Q$.}
A cusp form $\pi$ over $\Q$ has a base change to $\Q(i)$, which is represented.
Inducing the representation from $L_{\Q(i)}$ to $L_\Q$ gives a representation whose system is that of $\pi\boxplus(\pi\otimes\chi_{-4})$, where $\chi_{-4}$ is the character of $\Q(i)/\Q$.
This representation is automorphic by (P), and $\pi$ is split off from it.

\emph{Ascent to $E$.}
For a number field $E$, induction and base change between $\Q$ and $E$ (from (T)) carry both statements, ``represented implies weakly automorphic'' and ``cusp forms are represented'', from $\Q$ to $E$.
This proves Theorem~\ref{thm:equiv}(i).

\emph{Irreducibility.}
A cuspidal system $\alpha$ is \emph{simple}: it is not the sum of two nonzero represented systems.
Indeed, if both were represented, each would be weakly automorphic. Their isobaric sum would agree with the original cuspidal representation at almost every place. Strong multiplicity one for isobaric sums \cite{JS,JS2} rules this out. This argument avoids taking the short-window mean of a cross term between two imaginary twists.
Let $\rho$ represent $\alpha$.
If $\rho$ commuted with a projection $P\ne0,1$, then $P\rho$ and $(1-P)\rho$ would be representations, and $\alpha$ would be the sum of their systems.
So $\rho$ is irreducible, and Theorem~\ref{thm:covers} is proved.

\source{\lean{Core}, \lean{core}, \lean{coverK}: \at{AutomorphicForms/GeneralLinear/NumberFields/Parts/Glue.lean}{10--32, 116--121}; \lean{St\_patch}, \lean{St\_rise}, \lean{St\_part}: \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/Steps.lean}{57--61}, \mkstmt; simplicity and the descent: \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/PotentialAutomorphy/RepresentedSums.lean}{23--93}; \lean{exists\_irreducible}: \at{GaussianModel/FormsAsCovers/Correspondence/Irreducible.lean}{43--64}, \mkread}

\subsection{Uniqueness}\label{ss:group-unique}

The source defines abstractly what a Langlands group over $\Q$ is. It is a group $Z\cong\R_{>0}\times G$, with $G$ compact, together with the following.
\begin{itemize}[leftmargin=2em]
\item A surjection $\gamma\colon G\to\Gal(\bar\Q/\Q)$ whose kernel is the identity component of $G$.
\item For each prime $p$ a homomorphism to $Z$ from the Weil--Deligne group of $\Q_p$ (Section~\ref{sec:local}), and one from the real Weil group $\C^\times\cup j\C^\times$, where $j^2=-1$ and $jzj^{-1}=\bar z$.
\item Frobenius elements, which satisfy a density theorem.
\item A bijection between isobaric sums over $\Q$ and unitary representations of $Z$, under which cuspidal corresponds to irreducible. It is compatible with the local homomorphisms at every place.
\item The image of $\C^\times$ at the real place generates the identity component as a closed normal subgroup, and a unitary representation of an open subgroup of $Z$ which is trivial on all conjugates of this image has finite image.
\end{itemize}
The group $G$ is assumed metrisable.

Two such groups share their isobaric sums.
The next three sentences are our reading of why the conclusion has the form it has.
So each character of one is matched with a character of the other which has the same values at Frobenius elements.
This is less than an equivalence of categories of representations, and the theorem of Tannaka and Krein, which recovers a compact group from its representations together with their tensor products, does not apply.
The conclusion is accordingly weaker than an isomorphism.

For two such groups, with compact parts $G,G'$ and maps $\gamma,\gamma'$, the relation \lean{Same} asserts:
\begin{itemize}[leftmargin=2em]
\item a correspondence between conjugacy classes of $G$ and $G'$, defined on all of both, which respects dimensions and irreducibility of representations, Haar integrals of class functions, abelianisations, and Frobenius elements;
\item an isomorphism of the identity components $\ker\gamma\cong\ker\gamma'$;
\item for every element $\sigma$ of the Galois group and every pair of representations $\rho$ of $G$ and $\rho'$ of $G'$ with the same traces at Frobenius elements: the image under $\rho$ of the preimage of the subgroup generated by $\sigma$ is conjugate, by one matrix, to the corresponding image under $\rho'$;
\item an isomorphism of the quotients of $G$ and $G'$ by the centres of their identity components, unique up to conjugation.
\end{itemize}
The second relation involves a subgroup that measures how the simple factors of $G$ are glued along their centres.
Let $G^\circ$ be the identity component of $G$ and $D$ the closure of the commutator subgroup of $G^\circ$.
The source defines $\mathrm{Flat}(G)$ as the intersection of the centre of $G^\circ$, of $D$, and of the closed subgroups $\overline{[D,M]}$, where $M$ runs over the maximal elements of the set of closed proper normal subgroups of $D$.

For example, let $G=\mathrm{SO}(4)=(\mathrm{SU}(2)\times\mathrm{SU}(2))/\{\pm1\}$. Then $D=G$, the subgroups $\overline{[D,M]}$ are the images of the two factors, and $\mathrm{Flat}(G)=\{\pm1\}$ is their intersection. For $G=\mathrm{SU}(2)\times\mathrm{SU}(2)$ the group $\mathrm{Flat}(G)$ is trivial.

The relation \lean{Isogenous} asserts that $G/\mathrm{Flat}(G)\cong G'/\mathrm{Flat}(G')$, compatibly with the maps to the Galois group and with Frobenius elements and uniquely up to conjugation by $\ker\gamma$, and that $\mathrm{Flat}(G)$ is trivial if and only if $\mathrm{Flat}(G')$ is.
An isomorphism $Z\cong Z'$ is asserted only when $\mathrm{Flat}$ is trivial, and that is shown only under a further hypothesis.
For number fields other than $\Q$ the source states a weaker relation.

\source{\lean{Langlands}, \lean{IsModel}, \lean{Same}, \lean{Flat}, \lean{Isogenous}: \at{Challenge.lean}{20135--20167, 20906--20914, 21307--21331, 21351--21355}; \at{AutomorphicForms/GeneralLinear/NumberFields/Statements/LanglandsGroup/Uniqueness.lean}{44--171}; the statements \mkread; their proofs were not read}

\begin{example}\label{ex:group}
\emph{Rank one.}
The character $|\cdot|^{it}$ of the idele class group of $E$ corresponds to $\rho(z)=e^{-it\,\mathrm{pos}(z)}$.
A Frobenius element at $\mathfrak p$ is $\mathrm{Fr}=\theta^{\deg\mathfrak p}$ with $\mathrm{pos}(\theta)=\log p$, so $\rho(\mathrm{Fr})=q_{\mathfrak p}^{-it}$.
The central line $\R\subset L_E$ is the direction of unramified twists.

\emph{A Maass form.}
Let $f$ be a Hecke--Maass cusp form for $\SL_2(\Z)$ with Hecke eigenvalues $\lambda_f(p)=\alpha_p+\alpha_p^{-1}$.
Theorem~\ref{thm:covers} gives an irreducible $\rho_f\colon L_\Q\to U(2)$ such that $\rho_f(\mathrm{Fr}_p)$ has eigenvalues $\alpha_p,\alpha_p^{-1}$ for almost all $p$.
So $L(s,f)$ agrees with the $L$-function of $\rho_f$ up to finitely many Euler factors.
\end{example}

\begin{simpler}
The observations are ours.
The orthogonality relations \eqref{eq:RSorth} are classical and can be quoted (Section~\ref{ss:quoted}); the source derives them again.
The source contains the argument of Step~2 twice, once inside the model with a list of classical theorems as hypotheses, and once in its automorphic part; we read the first, and the theorems above use the second.

The source's statement is quantified over all models; a reader may fix one, at the cost of nothing in the statement, but the proof uses the freedom to change the model in \eqref{eq:geometry}.
We see no simplification of Step~4, where the content lies.
\end{simpler}

\begin{notread}
The geometric theorem below its top level: how densities are attached to a cusp form, and the proof of the geometric estimate for the weighted averages.
The construction of the model, of its maximal cover, and of the subgroups for $E$.
The proofs of the two converse theorems, of the statement \lean{Seed}, and of the uniform bound \lean{Twists}.
The Tauberian lemma and the approximation by characters of Steps~1 and~2.
The patching, ascent and descent statements of Step~5.
The proof of uniqueness.
Whether the condition at the place $u$ on the special test forms is the supercuspidal condition, as we take it to be.
What we did read is the reduction to (R), (T), (P), (G), the orthogonality argument, the induction on the rank, the irreducibility argument, and all the statements.
\end{notread}

\setcounter{section}{14}
\section{Every place: the archimedean parameters and Selberg's conjecture}\label{sec:everyplace}

Section~\ref{sec:ramanujan} gave the Ramanujan bound at the finite places where a cusp form is unramified.
This section describes how the source passes to every place: the ramified finite places and, above all, the archimedean ones.
For $\GL_2$ over $\Q$ the statement at infinity on the weight-zero cuspidal spectrum of congruence quotients is Selberg's conjecture $\lambda_1\ge\tfrac14$ \cite{Selberg65}.

\subsection{The statements}\label{ss:ep-statements}

Let $F$ be a number field and $\pi$ a cuspidal automorphic representation of $\GL_n(\A_F)$ with unitary central character.

For an embedding $\tau\colon F\to\C$, the centre of the universal enveloping algebra of $\GL_n$, acting through $\tau$, acts on the component of $\pi$ at the place of $\tau$ by scalars. There is one list per embedding, hence two at a complex place.
These are recorded by a multiset $\{z_1,\dots,z_n\}$ of complex numbers, the \emph{infinitesimal character}: the \emph{Capelli determinant}, which is the determinant of the matrix $(E_{ab}+u\,\delta_{ab})$ of elements of the enveloping algebra, corrected by a shift on the diagonal which makes its coefficients central, acts by $\prod_j(u+z_j)$.
Here $E_{ab}$ is the matrix with a single entry $1$, as an element of the Lie algebra, and the coefficients generate the centre.

If $\pi_\tau$ is \emph{spherical}, that is, has a vector fixed by the maximal compact subgroup, the $z_j$ are, up to sign, the parameters $\mu_\pi(\tau,j)$ of the Gamma factor \eqref{eq:archL}.
In general they are not.

For $\varphi$ in the space of $\pi$ and $h\in\GL_n(F_v)$ put $c_\varphi(h)=\langle\pi(h)\varphi,\varphi\rangle$, where the inner product is the integral over $\GL_n(F)Z(\A_F)\backslash\GL_n(\A_F)$ for the invariant probability measure, and $Z$ is the centre.
The source calls $\pi$ \emph{tempered at $v$} if, for one nonzero $\varphi$, the function $c_\varphi$ restricted to $\SL_n(F_v)$ lies in $L^p$ for every $p>2$.
One vector is asked for, not all.
For the usual notion, the criterion of Cowling, Haagerup and Howe \cite{CHH} is that the coefficients $\langle\pi(h)\varphi,\varphi'\rangle$ of vectors $\varphi$, $\varphi'$ whose translates under the maximal compact subgroup span a finite-dimensional space lie in $L^p$ modulo the centre for every $p>2$.

\begin{theorem}[\lean{ramanujan\_selberg}]\label{thm:everyplace}
With $F$ and $\pi$ as above:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item $\pi$ is tempered at every place $v$, finite or archimedean. Moreover, for any two cusp forms $\varphi,\varphi'$ in $\pi$ and every $v$, the coefficient $h\mapsto\langle\pi(h)\varphi,\varphi'\rangle$ on $\GL_n(F_v)$ lies in $L^p$ modulo the centre, for every $p>2$.
\item At every finite place, the inverse of the local $L$-factor is $\prod_z(1-z\,q_v^{-s})$ with each $|z|=q_v^{-j/2}$ for an integer $j\ge0$.
\item At every archimedean place $\tau$, each entry of the infinitesimal character has $2\Re z\in\Z$.
\item \emph{(Selberg.)} If $\pi_\tau$ is spherical, then $\Re\mu_\pi(\tau,j)=0$ for all $j$.
\end{enumerate}
\end{theorem}

\begin{theorem}[the Laplace eigenvalue; \lean{Laplace}]\label{thm:laplace}
Let $n,N\ge1$ and let $\varphi$ be a nonzero, smooth, bounded function on $\GL_n(\R)$, invariant on the left under a principal congruence subgroup $\Gamma(N)\subset\SL_n(\Z)$ and on the right under the orthogonal similitudes (the real multiples of orthogonal matrices), and cuspidal.
If $\Delta\varphi=\lambda\varphi$, where $\Delta=-\tfrac12\sum_{a,b}E_{ab}E_{ba}$ is the Laplacian, then $\lambda$ is real and
\begin{equation}\label{eq:laplace}
\lambda\ \ge\ \frac{n^3-n}{24}.
\end{equation}
\end{theorem}

For $n=2$ the orthogonal similitudes include $\operatorname{diag}(-1,1)$, so this clause gives $\lambda\ge\tfrac14$ for the even Maass cusp forms on $\Gamma(N)\backslash\mathbb H$. The odd ones, and forms invariant only under $\mathrm{SO}(n)$, are covered by a companion clause of the same declaration (\lean{SelbergBoundClassicalForms}, \at{Challenge.lean}{31131--31132}).
No Hecke condition is assumed in Theorem~\ref{thm:laplace}.
The source has the corresponding statements over a number field, with bound $(n^3-n)/6$ at a complex place, that is, $(n^3-n)/12$ for each of the two embeddings, and for forms of weight $k$ on $\GL_2$, where the discrete series of weight $l$, $2\le l\le|k|$, $l\equiv k\pmod2$, give the usual exceptions $\lambda=\tfrac l2(1-\tfrac l2)$.

\source{\at{Results/Main.lean}{127--130}; (a)--(d): \at{Results/Clauses/AutomorphicForms/Eigenforms/Statement.lean}{54--94}; temperedness: \at{Challenge.lean}{4032--4035, 8664--8667}; \lean{Laplace}, \lean{CuspFn}, \lean{glLaplacian}: \at{AutomorphicForms/GeneralLinear/EveryPlace/Statement.lean}{332--373, 475--476}; \mkread; over a number field and in weight $k$: \at{Results/AllFields/ClassicalForms/Statement.lean}{29--30, 52--56, 95}; \mkstmt}

Part (c) is a statement about every $\pi$; the half-integers occur, in discrete series.
Part (d) is a statement about spherical $\pi_\tau$ only.
Some of the source's intermediate statements assert temperedness for \emph{some} form with the same Satake parameters almost everywhere; to read them as statements about $\pi$ one uses strong multiplicity one (Section~\ref{ss:quoted}).

\subsection{The classical frame, and what is new}\label{ss:ep-frame}

The classical argument is the fourth of Section~\ref{sec:classical}, Proposition~\ref{prop:tensor}; see also Sarnak \cite{Sarnak}.
In the form we need: suppose that $\pi\boxtimes\tilde\pi$ is automorphic, an isobaric sum of unitary cuspidal representations, with the expected component at every place.
Assume the same compatibility for the analogous products of the cuspidal summands that arise at each later step.
Write the restriction of the parameter of $\pi_\tau$ to $\C^\times$ as a sum of characters $(k,z)$, in the notation explained before \eqref{eq:Paxioms} below. If $(k,z)$ occurs with $\Re z=a$, then by unitarity $(k,-\bar z)$ occurs also, so $(-k,\bar z)$ occurs for $\tilde\pi_\tau$, and $(0,2a)$ occurs for $\pi\boxtimes\tilde\pi$. The bound $|\Re z|<\tfrac12$ in \eqref{eq:Paxioms}, applied to the cuspidal summand that contains it, gives $2|a|<\tfrac12$. Repeating with that summand in place of $\pi$ gives $2^j|a|<\tfrac12$ for all $j$, so $a=0$.

The proof described in this section takes the products (Section~\ref{sec:transfers}) as an input in a \emph{weak} form only: the isobaric sum $\pi\boxtimes\tilde\pi$ is known to have the right Satake parameters at almost all finite places, and the right infinitesimal character at infinity.
The infinitesimal character does not determine the archimedean component.
So, with this input, the argument above cannot start.
(The source also states the products in a stronger form, which this proof does not use; see the remarks at the end of the section.)
The first doubling has to be won by other means, and this is the content of Steps~2 and~3.
After that, the classical argument runs (Step~4).

\subsection{Step 1: reduction, and notation for archimedean parameters}\label{ss:ep-notation}

The source derives Theorems~\ref{thm:everyplace} and~\ref{thm:laplace} from three inputs:
the Ramanujan bound at unramified places (Section~\ref{sec:ramanujan});
weak products, base change and automorphic induction (Section~\ref{sec:transfers});
and the bound of Jacquet and Shalika at infinity.

\source{\lean{main}, \lean{bridge}: \at{AutomorphicForms/GeneralLinear/EveryPlace/Theorem.lean}{6--12}; the reduction: \at{AutomorphicForms/GeneralLinear/EveryPlace/UnramifiedToEveryPlaceReduction.lean}{19--92}; \mkread}

Let $F$ be \emph{totally real}, that is, all its archimedean places are real, and let $K/F$ be a \emph{CM extension}: a quadratic extension with no real place.
The base change of $\pi$ to $K$ has, at the complex place over $\tau$, a parameter which is a sum of $n$ characters of $\C^\times$.
We write a character $w\mapsto(w/|w|)^k|w|^{2z}$ as the pair $(k,z)\in\Z\times\C$, and $P(\pi,\tau)$ for the multiset of the $n$ pairs.
The notation is as follows, with $\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$.
\begin{itemize}[leftmargin=2em]
\item The $L$-factor of $(k,z)$ is $\Gamma_\C\bigl(s+z+\tfrac{|k|}2\bigr)$.
\item Its entry in the infinitesimal character is $\tfrac k2+z$.
\item The tensor product of two characters is the sum of the pairs; the dual of $(k,z)$ is $(-k,-z)$.
\item A list is \emph{sign-symmetric} if it is invariant under $k\mapsto-k$. Lists coming from a real place are sign-symmetric.
\end{itemize}
A character $|x|^\nu$ or $\operatorname{sgn}(x)|x|^\nu$ of $\R^\times$ gives the pair $(0,\nu)$.
A discrete series of weight $l+1$, twisted by $|\det|^\nu$, gives the two pairs $(l,\nu)$ and $(-l,\nu)$.
Here the \emph{discrete series} of weight $k\ge2$ is the representation of $\GL_2(\R)$ generated by a holomorphic cusp form of weight $k$; and the \emph{principal series} of two characters $\chi_1$, $\chi_2$ of $\R^\times$ is the space of functions on $\GL_2(\R)$ with $\phi\bigl(\bigl(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\bigr)g\bigr)=\chi_1(a)\chi_2(d)|a/d|^{1/2}\phi(g)$, which gives the two pairs of $\chi_1$ and $\chi_2$.

For a cusp form $\pi$ the list $P(\pi,\tau)$ has the following properties, which the source states and we quote:
\begin{equation}\label{eq:Paxioms}
|\Re z|<\tfrac12;\qquad(k,z)\in P\Rightarrow(k,-\bar z)\in P;\qquad P(\tilde\pi,\tau)=-P(\pi,\tau).
\end{equation}
The first is the bound of Jacquet and Shalika; the second is unitarity, $\bar\pi\cong\tilde\pi$.

\source{\lean{tR}, \lean{pR}, \lean{lR}, \lean{rg}: \at{AutomorphicForms/GeneralLinear/ConverseTheoremPreliminaries/Defs.lean}{10--13}; \lean{ArchimedeanParameterAssignment}: \at{AutomorphicForms/GeneralLinear/GodementJacquet/ArchimedeanParameterAxioms.lean}{13--20}; definitions \mkread, \eqref{eq:Paxioms} a \mkstmt; the reading of $(k,z)$ as a character is ours}

\subsection{Step 2: what a weak lift does not know}\label{ss:ep-weak}

Two facts govern the argument.

\emph{Inside the strip the infinitesimal character suffices.}
Two sign-symmetric lists with the same infinitesimal character, all of whose entries have $|\Re z|<\tfrac12$, are equal.

To see this, recall that $(k,z)$ contributes the number $\tfrac k2+z$ to the infinitesimal character. Remove from both lists the orbits $\{(k,z),(-k,z)\}$ that they share, and suppose that something is left.
Let $e$ be a remaining number of largest real part. It comes from some $(k,z)$ in one list and some $(k',z')$ in the other, and $k,k'\ge0$, since otherwise $(-k,z)$ or $(-k',z')$ would contribute a larger one.

If $k=k'$ then $z=z'$, and the lists share an orbit. So let $k<k'$. Then $\tfrac{k'-k}2=z-z'$ has real part less than $1$, and $k'=k+1$.
The partner $(-k',z')$ contributes $e-k'$. This must also come from some $(j,y)$ in the first list.
The partner $(-j,y)$ contributes $e-k'-j$, and by the choice of $e$ we get $j\ge-k'$. On the other hand $y=e-k'-\tfrac j2$ and $\Re y>-\tfrac12$ give $j<-k$. Hence $j=-k'$ and $y=z'$, so the lists share an orbit after all. This is a contradiction.

\emph{Outside it does not.}
For any $\nu$, the two lists
\begin{equation}\label{eq:twolists}
A_\nu=\{(0,\nu),\,(0,\nu+1)\}\qquad\text{and}\qquad B_\nu=\{(1,\nu+\tfrac12),\,(-1,\nu+\tfrac12)\}
\end{equation}
have the same infinitesimal character $\{\nu,\nu+1\}$.
The first is a principal series; the second is a discrete series of weight two.
Their $L$-factors differ:
\begin{equation}\label{eq:twoL}
L(s,A_\nu)=\Gamma_\C(s+\nu)\,\Gamma_\C(s+\nu+1),\qquad L(s,B_\nu)=\Gamma_\C(s+\nu+1)^2,\qquad\frac{L(s,A_\nu)}{L(s,B_\nu)}=\frac{2\pi}{s+\nu}.
\end{equation}
So $A_\nu$ has one pole more, at $s=-\nu$.
But the quotients $L(s,\cdot)/L(1-s,\cdot^\vee)$ which enter a functional equation agree up to sign: by \eqref{eq:twoL} and its dual, their ratio is $\frac{2\pi}{s+\nu}\cdot\frac{-(s+\nu)}{2\pi}=-1$.

\begin{keyidea}
A functional equation, if its sign is not known, cannot tell a non-tempered principal series from the discrete series with the same infinitesimal character. The poles of the $L$-factor can.
\end{keyidea}

\source{\lean{SymmetricRealParameterUniqueness}: \at{AutomorphicForms/GeneralLinear/ConverseTheoremPreliminaries/ParameterLists.lean}{31}; \lean{withUnitShift}, \lean{bxF}, \lean{St\_box}: \at{AutomorphicForms/GeneralLinear/GammaPoleCount/Statement.lean}{15--16, 41--42}; \mkstmt; the computation \eqref{eq:twoL} is ours}

\subsection{Step 3: the first inequality, \texorpdfstring{$\Re z>-\tfrac14$}{Re z > -1/4}}\label{ss:ep-quarter}

\begin{proposition}[\lean{St\_top}]\label{prop:quarter}
Let $F$ be totally real with $[F:\Q]>1$, let $K$ and the lists $P(\cdot,\tau)$ be as in Step~1, and let $\pi$ be a cusp form over $F$ which satisfies the Ramanujan bound at almost all places.
Then every $(k,z)\in P(\pi,\tau)$ has $\Re z>-\tfrac14$.
\end{proposition}

Suppose that $(k,z)\in P(\pi,\tau_0)$ has $\Re z\le-\tfrac14$, and put $s_0=-2\Re z\in[\tfrac12,1)$.
By \eqref{eq:Paxioms}, $(k,-\bar z)\in P(\pi,\tau_0)$ and so $(-k,\bar z)\in P(\tilde\pi,\tau_0)$.
The tensor list of $\pi$ and $\tilde\pi$ therefore contains
\begin{equation}\label{eq:badpair}
(k,z)+(-k,\bar z)=(0,-s_0),\qquad\text{with }L\text{-factor }\Gamma_\C(s-s_0),
\end{equation}
which has a pole at $s=s_0$.

\emph{A pole of the Gamma factor forces a zero.}
This is the observation of Luo, Rudnick and Sarnak \cite{LRS}.
Here $s_0$ lies strictly between zero and one. The completed self-pairing $\Lambda(s,\pi\times\tilde\pi)$ is holomorphic there. Its archimedean factor contains the indicated pole, and the bad finite factors have no zeros.
Consequently $L^S(s,\pi\times\tilde\pi)$ vanishes at $s_0$ to order at least that of the pole. Further zeros of the completion could increase this order.

For $s_0>1/2$ one would need nonvanishing of this \emph{partial} product. RH for a completed function alone would not exclude a zero cancelling a gamma pole. The source gives a partial-product argument over $\Q$ and $\Q(i)$, treating $s_0=1/2$ separately.
The general proof, which we describe, does not use the Riemann hypothesis.

\emph{The true list has no pole.}
The weak product $\pi\boxtimes\tilde\pi$ is an isobaric sum of unitary cusp forms.
Its true list at $\tau_0$ has all $|\Re z|<\tfrac12$, so its $L$-factor has no pole in $\Re s\ge\tfrac12$.
The true list and the tensor list have the same infinitesimal character, and the tensor list is not in the strip.
They differ, in the manner of \eqref{eq:twolists}.

\emph{The contradiction.}
One builds an auxiliary isobaric sum $M$ over $F$ and a \emph{fake} list $R(\tau)$ for it.
The sum $M$ consists of $\pi\boxtimes\tilde\pi$ together with finitely many twists $\Theta|\det|^{y}$ of cusp forms $\Theta$ of rank at most $2$ with purely imaginary parameters.
One of these is a twisted form of weight two whose true list at $\tau_0$ is the pair $B_{-s_0}$ of \eqref{eq:twolists}; the others have true lists made of pairs of the type $A$, prescribed by a combinatorial lemma.
Write $N$ for the rank of $M$; it is larger than $n^2$.

The fake list replaces $B_{-s_0}$ by $A_{-s_0}$, which contains $(0,-s_0)$, at $\tau_0$; and, in compensation, it replaces each of the other pairs of type $A$ by the pair of type $B$, at every $\tau$.
It is invariant under $(k,z)\mapsto(-k,z)$ and has the infinitesimal character of the true list.
Two statements are then combined.
\begin{itemize}[leftmargin=2em]
\item \emph{Forced zeros.} For every cusp form $\varphi$ of rank $2N-1$ that satisfies the Ramanujan bound at almost all places, the partial $L$-function of $(M\boxplus M\otimes\eta)\times\varphi$, where $\eta$ is the character of $K/F$, vanishes in $\Re s\ge\tfrac12$ at least to the order of the poles of the Gamma factor of the \emph{fake} list tensored with $P(\varphi,\tau)$; and the same on the dual side.
\item \emph{A converse step.} If all these $L$-functions vanish to these orders, then a pole of the fake standard factor is a pole of the true one: the multiplicity of $(0,-s)$ in $R(\tau)$ is at most the order of the pole at $s$ of the true $L$-factor of $M$ at $\tau$.
\end{itemize}

Why are the zeros forced? For the summand $\pi\boxtimes\tilde\pi$ this is the observation above, after regrouping:
\begin{equation}
L\bigl(s,(\pi\boxtimes\tilde\pi)\times\varphi\bigr)=L\bigl(s,\pi\times(\tilde\pi\boxtimes\varphi)\bigr).
\end{equation}
One passes to $K$ and applies the observation to each pair of cuspidal constituents. For the other summands the source states the corresponding zeros with their true parameters. The combinatorial lemma compares the two pole counts.

It remains to combine the two statements.
At $\tau_0$ and $s=s_0$, the parts of the true list that come from $\pi\boxtimes\tilde\pi$ and from $B_{-s_0}$ have no pole.
Let $p$ be the order of the pole of the remaining part, and $c$ the multiplicity of $(0,-s_0)$ in its fake replacement.
The converse step gives $1+c\le p$, the $1$ coming from $A_{-s_0}$; the combinatorial lemma gives $p\le c$.
This contradiction proves the proposition.

The converse step is where the automorphic object is used.
As far as the names of its hypotheses show: the zeros allow zeta integrals with Whittaker functions of the fake type at the real places to be continued, with a functional equation; a converse theorem for $\GL_{2N}\times\GL_{2N-1}$ makes them automorphic; and the integral of Godement and Jacquet at $\tau_0$ of the resulting form has a pole which the true component cannot have.
\mkinf
We read the statements and how they are combined, not their proofs.

\source{\lean{St\_top}, \lean{ConverseForIsobaricSum}, \lean{St\_main}, \lean{RealParameterPoleCombinatorics}: \at{AutomorphicForms/GeneralLinear/GammaPoleCount/Statement.lean}{43--61}; \lean{St\_top} and the statements around it are made inside the environment \lean{Env} (lines 24--39 of the same file): the extension $K/F$ with its character $\eta$, the lists $P$ with the properties of Step~1, and the weak products and base change of Section~\ref{sec:transfers}, which are hypotheses there; \lean{RankinSelbergOrderOfVanishing}: \at{AutomorphicForms/GeneralLinear/ArchimedeanParameters/Statement.lean}{44--47}; \lean{St\_th}, \lean{RealParameterRealisedByLowRankForm}: the same file, lines 58--60; the hypotheses of the converse step: \at{AutomorphicForms/GeneralLinear/Proofs/GammaPoleCount/ConverseStep.lean}{20--112}; \mkstmt. How they are combined: \at{AutomorphicForms/GeneralLinear/Proofs/GammaPoleCount/Composition.lean}{15--135}, \at{AutomorphicForms/GeneralLinear/Proofs/GammaPoleCount/Main.lean}{20--98}; \mkread}

\subsection{Step 4: doubling}\label{ss:ep-doubling}

\begin{proposition}[\lean{RealParametersOfLiftsAndBaseChange}]\label{prop:doubling}
Under the hypotheses of Proposition~\ref{prop:quarter}, every $(k,z)\in P(\pi,\tau)$ has $\Re z=0$.
Consequently there is a cusp form, with the Satake parameters of $\pi$ at almost all places, whose infinitesimal character at $\tau$ has $2\Re z\in\Z$ for every entry $z$.
\end{proposition}

\begin{proof}
We show by induction on $j$ that $\Re z>-2^{-j}$ for every such $\pi$ and every $(k,z)\in P(\pi,\tau)$.
For $j=0$ this is contained in Proposition~\ref{prop:quarter}.
Proposition~\ref{prop:quarter} and the symmetry $(k,z)\mapsto(k,-\bar z)$ give $|\Re z|<\tfrac14$.
So every entry of the tensor list of $\pi$ and $\tilde\pi$ has $|\Re|<\tfrac12$.
The weak product $\pi\boxtimes\tilde\pi=\boxplus_iY_i$ has a true list with the same infinitesimal character, sign-symmetric and in the strip.
By the first fact of Step~2 the two lists are equal:
\begin{equation}\label{eq:lists-equal}
\biguplus_iP(Y_i,\tau)=\bigl\{x+y:\ x\in P(\pi,\tau),\ y\in P(\tilde\pi,\tau)\bigr\}.
\end{equation}
In particular $(k,z)+(-k,\bar z)=(0,2\Re z)$ is a parameter of some cusp form $Y_i$, which satisfies the Ramanujan bound at almost all places.
By the induction hypothesis $2\Re z>-2^{-j}$.
Letting $j\to\infty$ and using the symmetry again, $\Re z=0$.
The entry of the infinitesimal character is $\tfrac k2+z$, with real part $\tfrac k2$.
\end{proof}

The source records the second assertion only (\lean{HalfIntegralAtInfinity}); the first is a step of its proof, for the lists $P$ of Step~1.
By strong multiplicity one (Section~\ref{ss:quoted}) the cusp form of the second assertion generates $\pi$.

This is Langlands's argument of Section~\ref{ss:ep-frame}.
The difference is that the compatibility of the product with the component at infinity, \eqref{eq:lists-equal}, is proved, and is available only after Step~3.

The restriction to totally real fields of degree at least two is removed by weak base change from $\Q$ to a real quadratic field, and by weak automorphic induction from a general number field to $\Q$.

\source{\at{AutomorphicForms/GeneralLinear/Proofs/GammaPoleCount/ArchimedeanComposition.lean}{14--118}; \at{AutomorphicForms/GeneralLinear/Proofs/GammaPoleCount/Conclusions.lean}{13--74} (base change to a real quadratic field); \at{AutomorphicForms/GeneralLinear/Proofs/TemperedEverywhere/Conclusions.lean}{39--62} (induction to $\Q$, \mkstmt); \lean{RealParametersOfLiftsAndBaseChange}: \at{AutomorphicForms/GeneralLinear/GammaPoleCount/Statement.lean}{62}; \lean{HalfIntegralAtInfinity}: \at{AutomorphicForms/GeneralLinear/Background/HalfIntegralExponents.lean}{7--8}; \mkread}

\subsection{Step 5: temperedness at every place; Selberg}\label{ss:ep-tempered}

We read the statements of this step and not their proofs.

\emph{Archimedean places.}
Every component of a cuspidal representation is \emph{generic}: it has a nonzero Whittaker function.
By Vogan \cite{Vogan86}, a generic unitary representation of $\GL_n(\R)$ is induced from a block triangular subgroup. On the diagonal blocks one has tempered representations and \emph{complementary pairs} $\sigma|\det|^{a}$, $\sigma|\det|^{-a}$, with $\sigma$ tempered and $0<a<\tfrac12$.
A pair contributes numbers with real parts in $\tfrac12\Z\pm a$ to the infinitesimal character. As $2\Re z$ is an integer for all of these, there are no pairs. This use of the classification is ours.

The source argues with Whittaker functions: from Proposition~\ref{prop:doubling} it obtains a vector whose matrix coefficient satisfies, for every $\varepsilon>0$, a bound $|c(h)|\le C_\varepsilon\,\Xi(h)\,\|h\|^{\varepsilon}$, where $\Xi$ is Harish-Chandra's function and $\|h\|$ is one plus the sum of the absolute values of the entries of $h$ and $h^{-1}$; this puts it in $L^p$ on $\SL_n$ for $p>2$ (\lean{XiB}, \at{AutomorphicForms/GeneralLinear/TemperedEverywhere/Defs.lean}{30, 35--43}).
Classically $\Xi(h)=\int_K\delta(kh)^{1/2}\,dk$, where $K$ is the maximal compact subgroup, $\delta(uak)=\prod_{i<j}|a_i/a_j|$ for $u$ upper unitriangular and $a$ diagonal, with normalised absolute values; it is the matrix coefficient of the $K$-fixed vector in the representation induced from the trivial character of the diagonal matrices.

\emph{Ramified finite places.}
From the bound at almost all places and the weak products, the source obtains the $L^p$ bound for matrix coefficients at every finite place.
The description (b) of the roots of the $L$-factor is proved elsewhere (\at{Results/Clauses/AutomorphicForms/Eigenforms/TemperedBounds.lean}{71--73}); we did not trace it.
Classically, a tempered representation of $\GL_n(F_v)$ is induced from discrete series, which are the generalised Steinberg representations of Section~\ref{sec:local}, and the Steinberg representation $\mathrm{St}_m$ contributes roots of absolute value $q_v^{-(m-1)/2}$.

\emph{Selberg.}
If $\pi_\tau$ is spherical and tempered, its \emph{spherical function}, the matrix coefficient $h\mapsto\langle\pi_\tau(h)\phi,\phi\rangle$ of a unit vector $\phi$ fixed by the maximal compact subgroup, lies in $L^p$ on $\SL_n$ for every $p>2$, and the source deduces $\Re z\ge0$ for every entry of the infinitesimal character.
The entries at $\tau$ and at its conjugate embedding together have a sum of real part zero, because the central character is unitary; so $\Re z=0$.

\source{\lean{St\_ev}: \at{AutomorphicForms/GeneralLinear/TemperedEverywhere/Statement.lean}{14--27}; \lean{FinitePlaceBoundOfAlmostEverywhere}: \at{AutomorphicForms/GeneralLinear/Background/BoundsEveryFinitePlace.lean}{14--18}; \lean{LastSphT}: \at{AutomorphicForms/GeneralLinear/Background/SphericalTemperedParameters.lean}{7--8}; \lean{St\_loc}: \at{AutomorphicForms/GeneralLinear/TemperedSphericalParameters/Statement.lean}{12--17}; \mkstmt}

\subsection{Step 6: the Laplace eigenvalue}\label{ss:ep-laplace}

If $\varphi$ has infinitesimal character $\{z_1,\dots,z_n\}$, the Casimir element $\sum_{a,b}E_{ab}E_{ba}$, a central differential operator of order two, acts on it by
\begin{equation}\label{eq:casimir}
\sum_{j=1}^nz_j^2-\frac{n^3-n}{12},\qquad\text{where}\quad\frac{n^3-n}{12}=\sum_{j=1}^n\Bigl(\frac{n+1}2-j\Bigr)^2=\langle\rho,\rho\rangle .
\end{equation}
This follows from Newton's identities applied to the coefficients of the Capelli determinant.
So $\Delta$ acts by
\begin{equation}\label{eq:lambda}
\lambda=\frac{n^3-n}{24}-\frac12\sum_jz_j^2 .
\end{equation}
For a spherical form over $\Q$ the source obtains $\Re z_j=0$ directly: $|\Re z_j|<\tfrac12$ by the bound of Jacquet and Shalika, and $2\Re z_j\in\Z$ by Proposition~\ref{prop:doubling} after base change.
So $z_j=it_j$ with $t_j$ real, and
\begin{equation}\label{eq:lambda-t}
\lambda=\frac{n^3-n}{24}+\frac12\sum_jt_j^2\ \ge\ \frac{n^3-n}{24}.
\end{equation}

Theorem~\ref{thm:laplace} assumes only that $\varphi$ is an eigenfunction of $\Delta$.
The source lifts $\varphi$ to the adeles and finds, in the same eigenspace of $\Delta$, which is finite-dimensional, a spherical cusp form which is an eigenfunction of the Hecke operators and of the whole centre; \eqref{eq:lambda-t} applies to it.

\source{\lean{casimirValue}: \at{Results/Clauses/AutomorphicForms/Eigenforms/Statement.lean}{38}; \lean{laplaceEigenvalue}, \lean{LastLap}: \at{AutomorphicForms/GeneralLinear/Background/ClassicalLaplacian.lean}{10--13}; the bound: \at{AutomorphicForms/GeneralLinear/Proofs/LaplaceEigenvalues/EigenvalueLowerBound.lean}{9--20}; the step $\Re z_j=0$: \at{AutomorphicForms/GeneralLinear/Proofs/TemperedCorollaries/ClassicalForms.lean}{17--26}, \mkread; the computation \mkread, the passage to a Hecke eigenform a \mkstmt}

For $n=2$ the constant in \eqref{eq:lambda-t} is $\tfrac14$.

\begin{example}\label{ex:everyplace}
Let $n=2$ and let $\pi$ come from a Maass form of weight $0$ with trivial central character.
Suppose that at a real place $\pi_\tau$ were a \emph{complementary series}, a unitary principal series with real parameters $|x|^{a},|x|^{-a}$, $0<a<\tfrac12$, so that $\lambda=\tfrac14-a^2$.
Then $P(\pi,\tau)=\{(0,a),(0,-a)\}$, with $L$-factor $\Gamma_\C(s+a)\Gamma_\C(s-a)$.
The tensor list with $\tilde\pi$ is $\{(0,2a),(0,0),(0,0),(0,-2a)\}$; its factor $\Gamma_\C(s-2a)$ has a pole at $s=2a$.

Classically $\pi\boxtimes\tilde\pi=1\boxplus\operatorname{Ad}\pi$, where $\operatorname{Ad}\pi$ is the lift of Gelbart and Jacquet \cite{GelbartJacquet} to $\GL_3$, known to have the parameters $2a,0,-2a$; the bound \eqref{eq:JS} on $\GL_3$ gives $2a<\tfrac12$, that is, $\lambda>\tfrac3{16}$, which recovers Selberg's bound \cite{Selberg65}.

If $a<\tfrac14$: by \eqref{eq:lists-equal}, $(0,2a)$ is a parameter of a cusp form, and Proposition~\ref{prop:quarter} together with the symmetry $(k,z)\mapsto(k,-\bar z)$ gives $2a<\tfrac14$; then $4a<\tfrac14$, and so on, so $a=0$ and $\lambda\ge\tfrac14$.

If $a\ge\tfrac14$, the true list of the weak product must have infinitesimal character $\{2a,0,0,-2a\}$ with all $|\Re z|<\tfrac12$.
The entry with $\tfrac k2+z=2a$ and $|\Re z|<\tfrac12$ has $k=1$ or $k=2$, and its partner $(-k,z)$ gives the entry $2a-k$; this lies in $\{2a,0,0,-2a\}$ only for $k=1$ and $a=\tfrac14$.
So the bookkeeping excludes $\tfrac14<a<\tfrac12$, and at $a=\tfrac14$ the only candidate is $\{(1,0),(-1,0),(0,0),(0,0)\}$: a discrete series of weight two in place of the pair $|x|^{1/2},|x|^{-1/2}$.
This is the pair \eqref{eq:twolists} with $\nu=-\tfrac12$, and it is the case that Step~3 excludes.
The computation in this paragraph is ours.
\end{example}

\begin{simpler}
These are our deductions from the statements in the source.
Section~\ref{sec:shorter} works the first one out.
For $n=2$ there is a much shorter proof of (c) and (d), from the Riemann hypothesis of Section~\ref{sec:ranktwo} alone (Proposition~\ref{prop:selberg-short}).

The length of the proof is the price of weak lifts.
The classical constructions of functorial lifts by converse theorems prescribe the candidate at infinity, and so return the archimedean component; this is how Kim and Sarnak \cite{KS} obtain bounds at infinity from symmetric powers.
The source itself states transfers of this stronger kind, in a package that this section does not use.
Two of its clauses, for every number field $F$, are these.
\begin{itemize}[leftmargin=1.6em,itemsep=1pt,topsep=3pt]
\item \emph{Products.} For cuspidal $\pi$, $\pi'$ of which one is tempered at almost all places (or one has rank at most $6$), there is a family of Langlands parameters, at every finite place and every archimedean place, which is the tensor product of the parameters of $\pi$ and of $\pi'$ and is the family of an automorphic representation.
\item \emph{One place suffices.} If a unitary cuspidal $\pi$ has a tempered Langlands parameter at one finite place, or exponents with real part $0$ at one archimedean place, then $\pi$ is tempered at every place.
The same holds without any hypothesis for $n\le6$.
\end{itemize}
The files that prove this package have no file of the model in their import closure.
Now Section~\ref{sec:ramanujan} gives a tempered parameter at every unramified finite place.
So, granted the dictionary between the two languages for cusp forms that the source uses, the second clause gives Theorem~\ref{thm:everyplace}(a) and (b) at once, archimedean places included, and Steps~2 to~5 are not needed.
Alternatively the first clause supplies exactly the products with which the classical argument of Section~\ref{ss:ep-frame} starts.
We read the two clauses and the place where the package is assembled, not their proofs.
We did not check the dictionary clause by clause.
Nor did we check that the proof of the package is free of the results of this section in every indirect way; its import closure contains the statement file of this section and no proof from it.
\source{\lean{Tensor}, \lean{Ramanujan}, \lean{Fam.IsTensorFamily}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{55--56, 78--87}; \lean{H.Over}, \at{Functoriality/ClassesOfFields/Statement.lean}{9--17}; \lean{Cls.main}, \at{Functoriality/ClassesOfFields/Main.lean}{29--41}; for every number field: \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/StrongArtinConditional.lean}{4--5} and \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/StrongArtin.lean}{4}, whose closure has 35{,}024 files, none in \code{GaussianModel}; statements \mkread, proofs not read}

Selberg's conjecture for a spherical $\pi_\tau$ follows from Theorem~\ref{thm:everyplace}(c) in one line: the infinitesimal character is then the list of parameters, so $|\Re z|<\tfrac12$ by \eqref{eq:JS} and $2\Re z\in\Z$ give $\Re z=0$.
For classical Maass forms over $\Q$ the source argues in exactly this way (Step~6).
For (d) over a number field it passes through $L^p$ (Step~5); the same line would apply there, given the bound of Jacquet and Shalika for a spherical form at every $\tau$.

The source also contains the second proof mentioned in Step~3, over $\Q$ and $\Q(i)$, which uses the Riemann hypothesis and an argument with Fej\'er's kernel (a nonnegative trigonometric polynomial with mean $1$ that concentrates at $0$) at $\Re z=-\tfrac14$, that is, $s_0=\tfrac12$ (\lean{gauss}, \at{AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/GaussianField/Theorem.lean}{13--18}; \mkstmt).
The file that proves temperedness at every place for all number fields does not import it, so that theorem does not need it.
The file for the clauses on Hecke eigenforms and on the Laplace eigenvalue does import it, and the proof terms show why.

The source builds the same pair of inputs twice: once without the transfers (\lean{Footing.free}, the second proof of (P) mentioned in Section~\ref{sec:group}), and once from the transfers (\lean{Footing.second}).
Both constructions are in one file, and the headline clause is obtained from the one that starts from the transfers.
So in the assembly of the headline the transfers supply the inputs, and the construction without transfers is present in the import closure without being used there. The map of the source described at the end of Appendix~\ref{app:imports} finds no path from any headline to \lean{Footing.free}, and the list of declarations read from the compiled proofs confirms this. This is not to be confused with the second proof of the Riemann hypothesis for Dedekind zeta functions, whose final theorem most headlines do use, for other purposes (Section~\ref{sec:dedekind}).
\source{\lean{Footing.free}, \lean{Footing.second}, \at{AutomorphicForms/GeneralLinear/NumberFields/Parts/Footing.lean}{7--13}; \lean{good$_2$}, \lean{theorem\_and\_complements\_of\_transfers}, \at{AutomorphicForms/GeneralLinear/NumberFields/Statements/Complements/Theorem.lean}{28--33}; \lean{Eigen.glue}, \at{Results/Clauses/AutomorphicForms/Eigenforms/Assembly.lean}{9--15}; \mkread}
\end{simpler}

\begin{notread}
The converse step of Step~3, the combinatorial lemma on pole counts, the uniqueness lemma for lists, and the existence of the auxiliary forms of low rank: statements, and the way they are combined.
The second proof over $\Q$ and $\Q(i)$.
Where clause (b) of the theorem is proved.
Why Step~3 needs $[F:\Q]>1$.
All of Step~5.
The passage from a Laplace eigenfunction to a Hecke eigenform.
The proofs of the properties \eqref{eq:Paxioms} and of the Rankin--Selberg theory over $K$.
What we read: the reduction, Proposition~\ref{prop:doubling}, the combination of statements in Step~3, and the computation of Step~6.
\end{notread}

\setcounter{section}{15}
\section{Lifts along representations of \texorpdfstring{$L$}{L}-groups; GRH for lifts; Sato--Tate}\label{sec:lifts}

Let $\alpha,\alpha^{-1}$ be the Satake parameters at a prime $p$ of a cusp form on $\GL_2$ over $\Q$ with trivial central character.
The numbers $\alpha^k,\alpha^{k-2},\dots,\alpha^{-k}$ are the eigenvalues of the $k$-th symmetric power $\operatorname{Sym}^k$ of the diagonal matrix $\operatorname{diag}(\alpha,\alpha^{-1})$.
Langlands conjectured that they are the Satake parameters of an automorphic form on $\GL_{k+1}$.
If unitary cusp forms correspond to irreducible unitary representations $\varphi$ of one global Langlands group $L_F$ (Section~\ref{sec:group})---upgraded from almost-everywhere matching to every finite and archimedean place by the local--global compatibility package of Section~\ref{sec:local}---there is nothing left to construct: the lifted form is simply the one attached to $\operatorname{Sym}^k\circ\varphi$.

The repository carries out this composition for arbitrary representations $r$ of the $L$-group of a product of restriction-of-scalars groups $\GL_{n_i}$.
From it, the library deduces functorial lifts and global transfer laws, the generalized Riemann hypothesis for the Langlands $L$-functions $L(s,(f_i),r)$, and Sato--Tate equidistribution with a square-root remainder for each fixed character.
Throughout this section alone, $r$ denotes a finite-dimensional representation of an $L$-group, as in Langlands \cite{Langlands70}.

\subsection{Definitions, main theorem, and inputs}\label{ss:lifts-stmt}

\paragraph{$L$-groups and holomorphic representations.}
Let $F$ be a number field, $G_F=\Gal(\overline F/F)$, and $K_1,\dots,K_{k_0}$ finite extensions of $F$.
Consider the algebraic group $G=\prod_{i=1}^{k_0}\Res_{K_i/F}\GL_{n_i}$ over $F$, where the restriction of scalars $\Res_{K_i/F}\GL_{n_i}$ has points $\GL_{n_i}(K_i\otimes_F R)$ over any $F$-algebra $R$.
Its complex $L$-group (in Galois form) is the semidirect product
\begin{equation}\label{eq:Lgroup-def}
\LG=\biggl(\prod_{i=1}^{k_0}\GL_{n_i}(\C)^{\Hom_F(K_i,\overline F)}\biggr)\rtimes G_F,
\end{equation}
where $G_F$ acts by permuting the embeddings $K_i\hookrightarrow\overline F$.
Its compact form $\LG_{\mathrm{cpt}}$ replaces each $\GL_{n_i}(\C)$ by the unitary group $\U(n_i)$.
A homomorphism $r\colon\LG\to\GL_m(\C)$ is \emph{holomorphic} if it is continuous on $\LG$ and holomorphic in the matrix entries on the identity component (the dual group $G^\vee$).

\paragraph{Local parameters and Langlands $L$-functions.}
Let $f_i$ be a unitary isobaric sum on $\GL_{n_i}(\A_{K_i})$ for $1\le i\le k_0$.
At each place $v$ of $F$, the local parameters of the $f_i$ combine into a parameter $\varphi_{(f_i),v}$ into $\LG_{\mathrm{cpt}}$---defined on the Weil--Deligne group $W_{F_v}\times\SU(2)$ at finite $v$, on $\C^\times$ at complex $v$, and on the real Weil group $W_\R=\C^\times\cup j\C^\times$ (Section~\ref{ss:group-unique}) at real $v$---characterized up to $G^\vee$-conjugacy by the traces of its components.
A twist of $f_i$ by $|\det|^{\sigma_i}$ ($\sigma_i\in\R$) multiplies its local parameter by a positive scalar; it is treated in Step~3.

For a continuous representation $r$ of $\LG$ (or $\LG_{\mathrm{cpt}}$), the \emph{Langlands $L$-function} is the Euler product
\begin{equation}\label{eq:langlands-L}
L\bigl(s,(f_i),r\bigr)=\prod_{v<\infty}L\bigl(s,r\circ\varphi_{(f_i),v}\bigr),
\end{equation}
where each finite-place factor is the Artin--Weil--Deligne $L$-factor of $r\circ\varphi_{(f_i),v}$.
Here a parameter $\varphi$ on $W_{F_v}\times\SU(2)$ gives a pair $(\rho,N)$ as in Section~\ref{sec:local}. The restriction of $\varphi$ to $\SU(2)$ extends to an algebraic representation of $\SL_2(\C)$, which still commutes with $\varphi(W_{F_v})$, and one puts $\rho(w)=\varphi\bigl(w,\operatorname{diag}(\|w\|^{1/2},\|w\|^{-1/2})\bigr)$ and $N=d\varphi\bigl(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\bigr)$.
Its completion $\Lambda(s,(f_i),r)$ includes the conductor and the archimedean Gamma factors of $r\circ\varphi_{(f_i),v}$.

\paragraph{Normalized forms and Sato--Tate notation.}
A unitary cuspidal representation $\pi$ of $\GL_n(\A_F)$ is \emph{normalized} if its central character is trivial on $\R_{>0}$ embedded diagonally in $F_\infty^\times$; every unitary cuspidal $\pi$ has a unique normalized twist $\pi\otimes|\det|^{it}$ ($t\in\R$).
Frobenius lifts $\Frob_v\in L_F$ follow Definition~\ref{def:frob} of Section~\ref{sec:group}, so that the eigenvalues of $\varphi(\Frob_v)$ are the Satake parameters of $\pi$ at $v$.
Write $\pi_F(x)=\#\{v<\infty : q_v\le x\}$, and for a continuous irreducible representation $r$ of a compact group $H$, write $\chi_r=\tr r$ and $\delta_{r,1}=1$ if $r$ is trivial and $0$ otherwise.

\begin{theorem}[Functoriality, GRH for lifts, and Sato--Tate]\label{thm:lifts}
Let $F$ be a number field and $G=\prod_{i=1}^{k_0}\Res_{K_i/F}\GL_{n_i}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Functorial lifts and transfer laws.)}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For any unitary isobaric sums $f_i$ on $\GL_{n_i}(\A_{K_i})$, real exponents $\sigma_i$, and any holomorphic homomorphism $r\colon\LG\to\GL_m(\C)$, there exists a unique isobaric sum $Y$ on $\GL_m(\A_F)$ matching $r\circ\varphi_{(f_i\otimes|\det|^{\sigma_i}),v}$ at every finite and archimedean place $v$.
\item When $\sigma_i=0$ for all $i$, there is a global parameter $\varphi\colon L_F\to\LG_{\mathrm{cpt}}$, unique up to conjugacy by the compact dual group, restricting to $\varphi_{(f_i),v}$ at every place.
For every continuous $r\colon\LG_{\mathrm{cpt}}\to\U(m)$ (and, by restricting to a unitary form, for holomorphic $r$), $Y$ is unitary, $Y$ is cuspidal if and only if $r\circ\varphi$ is irreducible, and the pole order of $L(s,Y)$ at $s=1+i\tau$ equals the multiplicity of $|\cdot|^{-i\tau}$ in $r\circ\varphi$.
\item In particular, symmetric powers $\operatorname{Sym}^k\pi$, tensor products, and Asai lifts (tensor induction along a finite extension $K/F$, acting on $(\C^n)^{\otimes[K:F]}$ with $G_F$ permuting the factors; positive sign generally and negative sign in relative degree $2$) exist as isobaric sums.
\end{enumerate}

\item \textup{(GRH for Langlands $L$-functions.)}
For unitary $f_i$ and continuous $r\colon\LG_{\mathrm{cpt}}\to\U(m)$, the completed function $\Lambda(s,(f_i),r)$ satisfies the functional equation with Deligne--Langlands $\varepsilon$-factors, has poles only at $s=1+i\tau$ and $s=i\tau$ coming from $|\cdot|^{-i\tau}$-constituents, and its pole-cleared entire completion has all its zeros on $\Re s=\tfrac12$.

\item \textup{(Sato--Tate with a square-root remainder per character.)}
Let $\pi$ be a normalized unitary cuspidal representation of $\GL_n(\A_F)$ (or a finite tuple $(\pi_j)$ of such forms), with global parameter $\varphi\colon L_F\to\U(n)$ (or into $\prod_j\U(n_j)$) and compact Sato--Tate group $H=\overline{\varphi(L_F)}$ carrying normalized Haar measure $\mu_H$.
For every continuous class function $h$ on $H$ and any choice of Frobenius lifts $\Frob_v\in L_F$,
\begin{equation}\label{eq:st-nat}
\frac{1}{\pi_F(x)}\sum_{q_v\le x}h\bigl(\varphi(\Frob_v)\bigr)\longrightarrow\int_H h\,d\mu_H\qquad(x\to\infty),
\end{equation}
and for every continuous irreducible character $\chi_r$ of $H$ (more generally, every continuous finite-dimensional representation $r$ of $H$, with main coefficient $\dim r^H$),
\begin{equation}\label{eq:st-rate}
\sum_{q_v\le x}\chi_r\bigl(\varphi(\Frob_v)\bigr)\log q_v=\delta_{r,1}\,x+O_r\bigl(\sqrt x\log^2 x\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\source{headlines: \at{Results/Main.lean}{170--172, 178--188}; \lean{ComplexLGroup}, \lean{IsHolomorphic}, \lean{normTwistFinite}, \at{Results/Clauses/AutomorphicForms/Functoriality/Statement.lean}{68--113}; \lean{IsArtinFactor}, \lean{archimedeanLFactorInv}, \at{Results/Clauses/LFunctions/LanglandsLifts/Defs.lean}{19--41, 64}; \lean{GrandRiemann}, \at{Results/Clauses/LFunctions/LanglandsLifts/Statement.lean}{15--24}; \lean{Transfers}, \at{Results/Clauses/AutomorphicForms/Transfer/Statement.lean}{33--107}; Asai lifts: \at{Results/Clauses/GaloisRepresentations/LGroup/Statement.lean}{106--118}; \lean{Gb.IsNormalised}, \at{Results/AllFields/SatoTate/Statement.lean}{28}; \lean{Joint.IsNormalised}, \lean{IsFrobenius}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Statement.lean}{26--70}; \lean{CuspFormAnyRank.IsNormalised}, \lean{Equidistributed}, \at{Challenge.lean}{17809--17810, 19933--19939}; statements \mkread; unitary restriction for holomorphic $r$ in (a)(ii) \mkinf}

The same package includes the global transfer laws on $L_F$: restriction from $L_F$ to the open subgroup $L_K$ matches base change from $F$ to $K$, and likewise automorphic induction, inductivity of $L$- and $\varepsilon$-factors, Frobenius reciprocity, Mackey's cuspidality criterion, and Galois and cyclic base change and descent hold (see Section~\ref{sec:transfers} and Appendix~\ref{app:dict}).
This transfer package is the later global-group reformulation and does not circularly feed Section~\ref{sec:transfers}.
The headline declarations also bundle several further clauses. Tables~\ref{tab:clauses} and~\ref{tab:clauses2} list them and say which we treat.

\paragraph{Inputs.}
The proof takes four inputs from earlier sections:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the global Langlands group $L_F$ of Section~\ref{sec:group}, giving a correspondence at almost all places between continuous unitary representations of $L_F$ and unitary isobaric sums;
\item the every-place local--global compatibility theorem of Section~\ref{sec:local}, which upgrades an almost-everywhere match $(Y,\rho)$ so that $Y$ is tempered, $\rho$ matches $Y_v$'s local parameter at every finite and archimedean place, and $Y$ is cuspidal if and only if $\rho$ is irreducible (we did not trace where Section~\ref{sec:everyplace} enters this package);
\item GRH with poles, GRH for isobaric sums and Rankin--Selberg pairs, and the pole descriptions of products from Section~\ref{sec:grh};
\item for Step~4, the explicit prime-sum formula \eqref{eq:st-explicit}, a moment asymptotic for normalized forms, and partial summation.
\end{enumerate}

\source{\lean{Laws.par}, \lean{Laws.aut}, \at{Reciprocity/LocalLanglands/Compatibility/Interface.lean}{66, 75--89}; \lean{LocalLanglandsTheory.localGlobal}, \at{Reciprocity/LocalLanglands/Compatibility/Statement.lean}{40--55, 94--97, 110}, from \lean{localLanglands\_supercuspidal}, \at{Reciprocity/LocalLanglands/Compatibility/Prerequisites.lean}{5} \mkstmt; \lean{GrandRiemannIsobaric}, \lean{GrandRiemannPairs}, \at{Results/Clauses/LFunctions/GrandRiemannHypothesis/Statement.lean}{37--46}; \lean{GrandRiemannWithPoles}, \lean{PolesOfProducts}, \at{Results/Clauses/LFunctions/Poles/Statement.lean}{30--34, 40--41}, \lean{LFunctionPoles.withPoles}, \at{Results/Clauses/LFunctions/Poles/EulerProduct.lean}{70--76}; \lean{Dict.Primes}, \at{Results/Clauses/AutomorphicForms/CuspFormCorrespondence/Statement.lean}{68--69}; \lean{St\_moments}, \lean{St\_means}; \lean{BuzzardGee}, \at{Results/AllFields/Lifts/Statement.lean}{114}; \lean{Joint.Groups}, \lean{Governs}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Statement.lean}{72, 56}; \lean{Name.OverField}, \at{Results/Clauses/GaloisRepresentations/SatoTateGroups/Statement.lean}{52}; \lean{cusp\_forms\_equiv\_irreducible\_representations}, \at{Challenge.lean}{37650}, \at{Results/Main.lean}{157--163}}

\begin{keyidea}
Unitary lifting is composition $r\circ\varphi$ on $L_F$, upgraded to every place by local--global compatibility, and GRH for $L(s,(f_i),r)$ is inherited directly from the lift $Y$.
Complex $L$-groups reduce to compact ones by decomposing $r$ along a central one-parameter subgroup (rather than invoking Weyl's unitarian trick).
Finally, Serre's Weyl-criterion argument converts the explicit prime-sum formula into Sato--Tate equidistribution with remainder $O_r(\sqrt x\log^2 x)$, with normalization ruling out imaginary-shift poles.
\end{keyidea}

\subsection{The proof in four steps}\label{ss:lifts-proof}

\paragraph{Step 1: Unitary lifts and GRH for Langlands $L$-functions.}\stepanchor{st:lifts-1}%
Fix the natural projection $L_F\to G_F$.
Given unitary isobaric sums $f_i$ on $\GL_{n_i}(\A_{K_i})$, Shapiro's lemma identifies the conjugacy classes of their representations on the open subgroups $L_{K_i}\subset L_F$ with conjugacy classes of homomorphisms $L_F\to\U(n_i)^{\Hom_F(K_i,\overline F)}\rtimes G_F$ lifting $L_F\to G_F$.
Combining these yields a global parameter $\varphi\colon L_F\to\LG_{\mathrm{cpt}}$.

For any continuous unitary representation $r\colon\LG_{\mathrm{cpt}}\to\U(m)$, the composite $r\circ\varphi$ is a continuous unitary representation of $L_F$, hence corresponds at almost all places to a unitary isobaric sum $Y$ on $\GL_m(\A_F)$.
Local--global compatibility upgrades this match so that $Y$ is tempered and agrees with $r\circ\varphi_v$ at \emph{every} finite and archimedean place; strong multiplicity one gives uniqueness of $Y$.
Because the Euler factors, archimedean factors, and root numbers of $Y$ agree with those of $r\circ\varphi$ everywhere, GRH for isobaric sums and the pole-location theorem transfer directly to $\Lambda(s,(f_i),r)$, proving Theorem~\ref{thm:lifts}(b).

\source{\lean{s\_functoriality}, \at{Reciprocity/LocalLanglands/Consequences/Functoriality.lean}{14--83}, \lean{grandRiemann\_of}, \at{Results/Clauses/LFunctions/LanglandsLifts/FromLanglandsGroup.lean}{19--22}, \at{Results/Clauses/LFunctions/LanglandsLifts/Main.lean}{7--9} \mkread; \lean{Compatibility}, \lean{RootNumber}, \at{Reciprocity/LocalLanglands/Compatibility/Statement.lean}{40--50, 71--80, 94--97}, \lean{Lift.glue}, \at{Results/Clauses/LFunctions/LanglandsLifts/Assembly.lean}{52--100} \mkstmt}

\paragraph{Step 2: Global parameters and transfer laws.}\stepanchor{st:lifts-2}%
Uniqueness of the global parameter $\varphi\colon L_F\to\LG_{\mathrm{cpt}}$ up to conjugacy by the compact dual group follows from Shapiro's lemma and unitary Brauer--Nesbitt \cite{CR62}.
Local--global compatibility characterizes the lifts, shows that $Y$ is cuspidal if and only if $r\circ\varphi$ is irreducible, and equates the pole order of $L(s,Y)$ at $s=1+i\tau$ with the multiplicity of the character $|\cdot|^{-i\tau}$ in $r\circ\varphi$.

The global transfer laws are then deduced from restriction and induction on $L_F$ together with the analytic inputs from Section~\ref{sec:grh}.
Specifically, inductivity uses GRH with poles for isobaric sums, Frobenius reciprocity uses GRH and pole locations for Rankin--Selberg pairs, and Mackey's criterion and cyclic/Galois descent combine group-theoretic decomposition with the analytic pole counts.
Thus these transfer laws depend on GRH for isobaric sums and Rankin--Selberg pairs, not solely on formal representation theory of $L_F$.

\source{\lean{exists\_global}, \lean{unique\_global}, \lean{lift\_iff}, \lean{count\_eq}, \lean{s\_global}, \at{Results/Clauses/AutomorphicForms/Transfer/GlobalParameter.lean}{139--325}, \lean{transfers\_holds}, \at{Results/Clauses/AutomorphicForms/Transfer/Main.lean}{12--23} \mkread; \lean{GlobalCorrespondence\textsubscript{2}.irr}, \at{Reciprocity/LocalLanglands/Consequences/GlobalCorrespondence.lean}{32}; \lean{St\_unitary}, \lean{St\_shapiro}, \at{Results/Clauses/LFunctions/LanglandsLifts/Steps.lean}{15, 20}; \lean{TransferHypotheses}, \at{Results/Clauses/AutomorphicForms/Transfer/IntermediateStatements.lean}{29}; \lean{galois}, \lean{cyclic}, \lean{existence}, \at{Results/Clauses/AutomorphicForms/Transfer/GaloisExtensions.lean}{51, 121, 181}; \lean{s\_mackey}, \at{Results/Clauses/AutomorphicForms/Transfer/MackeyCriterion.lean}{140}; \lean{s\_descent}, \at{Results/Clauses/AutomorphicForms/Transfer/CyclicDescent.lean}{6} \mkstmt}

\paragraph{Step 3: From compact to complex $L$-groups.}\stepanchor{st:lifts-3}%
Since each $f_i$ is tempered, its local parameters take values in $\LG_{\mathrm{cpt}}$.
Twisting by $|\det|^{\sigma_i}$ multiplies the local parameter at $w$ (with $t=\log\|w\|$) by the central element $c_\sigma(t)$, where $c_\sigma(z)=(e^{z\sigma_i}I_{n_i})_i$ ($z\in\C$) lies in the centre of the dual group and commutes with $\LG_{\mathrm{cpt}}$.

For any holomorphic $r\colon\LG\to\GL_m(\C)$, restrict $r$ to the product $\LG_{\mathrm{cpt}}\cdot c_\sigma(\C)$.
On the imaginary axis $z=it$, the elements $c_\sigma(it)$ lie in the compact group $\LG_{\mathrm{cpt}}$; averaging a Hermitian form over this compact action makes $r|_{\LG_{\mathrm{cpt}}\cdot c_\sigma(i\R)}$ unitary, so the eigenvalues of $r(c_\sigma(it))$ have modulus $1$ and therefore take the form $e^{it y_j}$ with \emph{real} exponents $y_j\in\R$.
Holomorphic continuation in $z$ splits $r|_{\LG_{\mathrm{cpt}}\cdot c_\sigma(\C)}$ into unitary blocks $T_j\colon\LG_{\mathrm{cpt}}\to\U(d_j)$ with central weights $y_j$:
\begin{equation}\label{eq:block-decomp}
\tr\bigl(r(g\cdot c_\sigma(z))\bigr)=\sum_{j}e^{z y_j}\,\tr\bigl(T_j(g)\bigr)\qquad(g\in\LG_{\mathrm{cpt}},\;z\in\C).
\end{equation}
Lifting each $T_j$ via Step~1 to a unitary isobaric sum $Y_j$ produces the unique complex lift $Y=\boxplus_j(Y_j\otimes|\det|^{y_j})$.
Weyl's unitarian trick is proved as a separate property showing that holomorphic homomorphisms agree with algebraic ones on $\GL_n(\C)$ and that unitary representations of $\LG_{\mathrm{cpt}}$ extend uniquely; it is not an input to the lifting theorem.
Specializing $r$ gives automorphic induction and Asai lifts.

\source{\lean{complexLifts}, \lean{IsComplexLift.unique}, \at{Results/Clauses/AutomorphicForms/Functoriality/HolomorphicRepresentations.lean}{27--98} \mkread; \lean{St\_blocks}, \at{Results/Clauses/AutomorphicForms/Functoriality/LinearAlgebraSteps.lean}{9--15}, \lean{central\_compact}, \lean{blocks}, \at{Results/Clauses/AutomorphicForms/Functoriality/CompactForm.lean}{50, 85}, \lean{UnitaryTrick}, \at{Results/Clauses/AutomorphicForms/Functoriality/PropertiesStatement.lean}{15--19}, \lean{Inductions}, \lean{AsaiLifts}, \at{Results/Clauses/GaloisRepresentations/LGroup/Statement.lean}{106--118} \mkstmt}

\paragraph{Step 4: Sato--Tate equidistribution.}\stepanchor{st:lifts-4}%
Let $H=\overline{\varphi(L_F)}\subset\U(n)$ (for a normalized cusp form, or a finite tuple $\bigoplus_i\varphi_i$).
For any continuous unitary representation $r\colon H\to\U(d)$, Step~1 attaches a unitary isobaric sum $Y_r$ on $\GL_d(\A_F)$ to $r\circ\varphi$.
If $r$ is irreducible, density of $\varphi(L_F)$ in $H$ forces $r\circ\varphi$ to be irreducible, so $Y_r$ is cuspidal; hence $L(s,Y_r)$ has a pole on $\Re s=1$ only when $d=1$ and $Y_r=|\cdot|^{-i\tau}$ for some $\tau\in\R$, with $\tau=0$ only when $r$ is trivial.

Let $\mathrm{poles}(Y_r)$ be the multiset of real numbers $\tau$ for which $L(s,Y_r)$ has a pole at $s=1+i\tau$.
Applying the explicit prime-sum formula to $Y_r$ yields
\begin{equation}\label{eq:st-explicit}
\sum_{q_v\le x}\tr r\bigl(\varphi(\Frob_v)\bigr)\log q_v=\sum_{\tau\in\mathrm{poles}(Y_r)}\frac{x^{1+i\tau}}{1+i\tau}+O_r\bigl(\sqrt x\log^2 x\bigr).
\end{equation}

By Peter--Weyl, equidistribution on $H$ is tested against all nontrivial irreducible constituents of $\iota_H^{\otimes a}\otimes\bar\iota_H^{\otimes b}$ for the inclusion $\iota_H\colon H\subset\U(n)$.
Partial summation applied to \eqref{eq:st-explicit} immediately yields logarithmic equidistribution for every compact closure $H$:
\begin{equation}\label{eq:st-log}
\frac{1}{\log x}\sum_{q_v\le x}h\bigl(\varphi(\Frob_v)\bigr)\frac{\log q_v}{q_v}\longrightarrow\int_H h\,d\mu_H\qquad(x\to\infty).
\end{equation}
Natural equidistribution \eqref{eq:st-nat} and the rate \eqref{eq:st-rate} follow whenever $H$ is \emph{untwisted}, meaning no nontrivial character $|\cdot|^{-i\tau}$ ($\tau\ne 0$) factors through $H$.

For normalized forms, the moment input supplies a constant $c_{a,b}\in\C$ such that $\sum_{q_v\le x}t_v^a\bar t_v^b\log q_v = c_{a,b}x+o(x)$, where $t_v=\tr\varphi(\Frob_v)$.
Comparing this with \eqref{eq:st-explicit} applied to $r=\iota_H^{\otimes a}\otimes\bar\iota_H^{\otimes b}$, divide by $x$ and set $u=\log x$: a finite trigonometric sum $\sum_\tau \frac{m_\tau}{1+i\tau}e^{i\tau u}$ that converges as $u\to\infty$ must have $m_\tau=0$ for every $\tau\ne 0$ (as seen by averaging against $e^{-i\tau u}$).
Because the tensor multiplicities $m_\tau$ are nonnegative integers, no character $|\cdot|^{-i\tau}$ with $\tau\ne 0$ can occur in any tensor power of $\iota_H$ and $\bar\iota_H$, so $H$ is untwisted and \eqref{eq:st-nat}--\eqref{eq:st-rate} follow.

\source{\lean{input}, \lean{distribution}, \lean{untwisted}, \lean{s\_sums}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Chebotarev.lean}{40, 75--151} \mkread; \lean{HasLogarithmicMean}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Defs.lean}{14--15}; \lean{weyl}, \lean{logarithmic}, \lean{equidistributed}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/WeylCriterion.lean}{74--78, 131--135, 175--177}; \lean{St\_moments}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Steps.lean}{17--18}; \lean{s\_moments}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Moments.lean}{83}; \lean{St\_means}, \lean{Means.logarithmic}, \lean{Means.zero}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/AnalyticSteps.lean}{20--26} \mkstmt}

\subsection{The Sato--Tate law for Galois representations}\label{ss:st-galois}

Theorem~\ref{thm:lifts}(c) starts from a cusp form, and its group $H$ is the closure of the image of $L_F$.
Serre's form of the conjecture \cite{Serre94} starts from an $\ell$-adic representation and builds the group from it.

Let $\rho\colon G_F\to\GL_r(\Qbar_\ell)$ be geometric (Definition~\ref{def:geom-arith}), and fix an embedding $\iota\colon\Qbar_\ell\to\C$.
Let $\chi_{\mathrm{cyc}}$ be the cyclotomic character, which gives the action of $G_F$ on roots of unity of $\ell$-power order.
The Frobenius eigenvalues of $\rho$ have sizes that depend on $q_v$. To remove this dependence, record $\chi_{\mathrm{cyc}}$ beside $\rho$ and then set it equal to $1$:
let $\mathcal G_\rho$ be the Zariski closure of the set of pairs $(\iota\rho(\sigma),\iota\chi_{\mathrm{cyc}}(\sigma))$, $\sigma\in G_F$, in $\GL_r(\C)\times\C^\times$, and let
\begin{equation}\label{eq:st-g1}
\mathcal G_\rho^1=\{g\in\GL_r(\C):(g,1)\in\mathcal G_\rho\}.
\end{equation}
For $g\in\GL_r(\C)$ let $u(g)$ be the matrix that acts on each generalized eigenspace of $g$ as the scalar $\alpha/|\alpha|$, where $\alpha$ is the eigenvalue.
For a finite place $v\nmid\ell$ at which $\rho$ is unramified, let $\Phi_v$ be a geometric Frobenius element, so that $\chi_{\mathrm{cyc}}(\Phi_v)=q_v^{-1}$.

\begin{theorem}[Sato--Tate law for Galois representations]\label{thm:st-galois}
Let $\rho$ be geometric.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The group $\mathcal G_\rho^1$ has a maximal compact subgroup, and any two are conjugate by an element of $\mathcal G_\rho^1$. Let $K$ be one of them.
\item For each finite $v\nmid\ell$ at which $\rho$ is unramified, $u(\iota\rho(\Phi_v))$ is conjugate, by an element of $\mathcal G_\rho^1$, to an element of $K$, and the class $x_v$ of that element in $K$ depends only on $v$.
\item The classes $x_v$ are equidistributed: for every continuous class function $h$ on $K$, with $\mu_K$ the Haar measure of total mass $1$,
\begin{equation}\label{eq:st-galois}
\frac1{\pi_F(x)}\sum_{q_v\le x}h(x_v)\longrightarrow\int_Kh\,d\mu_K\qquad(x\to\infty).
\end{equation}
At the finitely many places not covered by \textup{(b)} the value of $x_v$ is arbitrary.
\end{enumerate}
This applies to $H^i_{\text{\normalfont\'et}}(X_{\overline F},\Qbar_\ell)$ for every smooth projective variety $X/F$ and every $i$.
\end{theorem}

\source{\lean{Field.SatoTate}, \at{Challenge.lean}{24297--24302}; the Frobenius classes of the theorem are identified through \lean{Represents} in the first conjunct, whereas the second conjunct, for isobaric sums (\at{Challenge.lean}{24300--24302}), and the records \lean{Sato2.Components} (\at{Challenge.lean}{20771--20797}) constrain the chosen elements only through their eigenvalues and equidistribution, and so fix them only up to automorphisms of the group that preserve eigenvalues; \lean{FontaineMazurTheory.SatoTate.Law} and the definitions before it, \at{Challenge.lean}{6562--6625}; \at{Results/Clauses/GaloisRepresentations/SatoTateLaw/Statement.lean}{11--31} \mkread}

\begin{example}
Let $E/\Q$ be an elliptic curve without complex multiplication and $\rho=H^1$. Then $K$ is conjugate to $\SU(2)$, the class $x_p$ has eigenvalues $e^{\pm i\theta_p}$ with $a_p=2\sqrt p\cos\theta_p$, and \eqref{eq:st-galois} is the law conjectured by Sato and Tate, the first case of Example~\ref{ex:lifts}.
\end{example}

\paragraph{The two formulations compared.}
Theorem~\ref{thm:lifts}(c) covers all normalized unitary cusp forms, for instance Maass forms to which no Galois representation is attached, and it has the remainder \eqref{eq:st-rate}.
In Theorem~\ref{thm:st-galois} the automorphic forms that occur are algebraic, by \num{10}, and no remainder is stated.
On the other hand $\rho$ need not be semisimple or pure, and the group $K$ is constructed from $\rho$ alone.
The source also compares the two. Let $\pi$ be the isobaric sum matched to $\rho$, let $\pi^u$ be the unitary isobaric sum with the parameters $\alpha/|\alpha|$, and let $H$ be the closure of the image of $L_F$ under the representation $\varphi$ attached to $\pi^u$.
There is a bijection between the conjugacy classes of $K$ and those of $H$ that carries $x_v$ to the class of $\varphi(\Frob_v)$ for almost all $v$, and both groups have the same finite Galois group as group of components.
An isomorphism of the two groups is stated only under further hypotheses.

\paragraph{How the source proves it.}
The proof does not use $L_F$.
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{Arithmetic constituents.} By the theorems of Section~\ref{sec:galaut}, each irreducible constituent of $\rho$ becomes arithmetic after a twist by a power of $\chi_{\mathrm{cyc}}$. Call such a $\rho$ \emph{mixed}. Sums, tensor products and duals of mixed representations are mixed.
\item \emph{Means.} Let $T$ be an irreducible constituent of $(\rho\oplus\chi_{\mathrm{cyc}})^{\otimes a}\otimes\bigl((\rho\oplus\chi_{\mathrm{cyc}})^\vee\bigr)^{\otimes b}$. At almost every $v$ all eigenvalues of $T(\Phi_v)$ have one absolute value $c_v$. Either $T$ is a power of $\chi_{\mathrm{cyc}}$, or the mean of $\tr T(\Phi_v)/c_v$ over $q_v\le x$ tends to $0$.
\item \emph{Maximal compact subgroups.} An algebraic group contains the unitary parts of its elements. Apply this to the pair $(\iota\rho(\Phi_v),q_v^{-1})$ in $\mathcal G_\rho$. The second coordinate is positive, so its unitary part is $1$, and therefore $u(\iota\rho(\Phi_v))$ lies in $\mathcal G_\rho^1$. This is why $\chi_{\mathrm{cyc}}$ was recorded. By a theorem of Mostow's type, $\mathcal G_\rho^1$ has the property (a), and every compact subgroup is conjugate into $K$. This gives an element of $K$. That its class in $K$ is unique is a further statement about such groups.
\item \emph{Weyl's criterion.} Every irreducible representation of $K$ occurs in some tensor space as in Step 2. The source shows that each irreducible constituent of such a tensor space for $K$ comes from one for $\mathcal G_\rho$. A nontrivial one is not a power of $\chi_{\mathrm{cyc}}$ on $\mathcal G_\rho$, so its mean is $0$ by Step 2, and this is (c).
\end{enumerate}

\source{\lean{result}, \at{Results/Clauses/GaloisRepresentations/SatoTateLaw/Main.lean}{12--17} \mkread; \lean{st\_law}, \at{Results/Clauses/GaloisRepresentations/SatoTateLaw/MixedAssembly.lean}{17--80} \mkread\ in part; \lean{IsMixed}, \lean{St\_Arith}, \at{Results/Clauses/GaloisRepresentations/SatoTateLaw/ArithmeticSteps.lean}{13--27}; \lean{St\_Weyl}, \lean{St\_Good}, \lean{St\_Extend}, \lean{St\_Core}, \at{Results/Clauses/GaloisRepresentations/SatoTateLaw/Steps.lean}{16--57} \mkstmt; the comparison with $H$: \lean{Agree}, \lean{IsField}, \lean{OverField}, \lean{Cases}, \lean{Conjugate}, \at{Challenge.lean}{25517--25585} \mkstmt}

\subsection{Worked example and remarks}\label{ss:lifts-remarks}

\begin{example}[Symmetric powers and Sato--Tate on $\GL_2(\A_\Q)$]\label{ex:lifts}
Let $\pi$ be the normalized cuspidal representation attached either to a non-CM elliptic curve $E/\Q$ of conductor $N_\pi$ (by modularity \cite{Wiles95,BCDT01}, with Frobenius trace $a_p=2\sqrt p\cos\theta_p$ at $p\nmid N_\pi$) or to a non-dihedral Maass newform over $\Q$ of conductor $N_\pi$, trivial nebentypus, and Laplace eigenvalue $\lambda\ne\tfrac14$ (with Hecke eigenvalue $\lambda_p=2\cos\theta_p$ at $p\nmid N_\pi$), where $\theta_p\in[0,\pi]$.

The repository's Sato--Tate group classification yields $H\supseteq\SU(2)$, while the trivial central character gives $\det\varphi=1$ and hence $H\subseteq\SU(2)$.
Thus $H=\SU(2)$ and the Satake parameters at good primes $p\nmid N_\pi$ are $\{e^{i\theta_p},e^{-i\theta_p}\}$.
Taking $r=\operatorname{Sym}^k\colon\SU(2)\to\U(k+1)$, Theorem~\ref{thm:lifts} gives the cuspidal lift $\operatorname{Sym}^k\pi$ on $\GL_{k+1}(\A_\Q)$ for every $k\ge 1$, GRH for $L(s,\operatorname{Sym}^k\pi)$, and equidistribution of $\theta_p\in[0,\pi]$ with respect to $\frac{2}{\pi}\sin^2\theta\,d\theta$, together with
\begin{equation}\label{eq:st-symk}
\sum_{\substack{p\le x\\p\nmid N_\pi}}\frac{\sin((k+1)\theta_p)}{\sin\theta_p}\log p=O_k\bigl(\sqrt x\log^2 x\bigr)\qquad(k\ge 1),
\end{equation}
where the quotient $\sin((k+1)\theta)/\sin\theta$ is interpreted by continuity as $k+1$ at $\theta=0$ and $(-1)^k(k+1)$ at $\theta=\pi$.

In the published literature, Kim--Shahidi and Kim \cite{KimShahidi02,Kim03} reach $k\le 4$ for general $\GL_2$ forms, while for non-CM elliptic curves over $\Q$ all $\operatorname{Sym}^k$ are known by Newton--Thorne \cite{NT21,NT21b} and Sato--Tate by Clozel--Harris--Taylor, Harris--Shepherd-Barron--Taylor, Taylor, and Barnet-Lamb--Geraghty--Harris--Taylor \cite{CHT08,HSBT10,Taylor08,BLGHT11}.
Thus for $E/\Q$ the new claims of the repository are GRH and \eqref{eq:st-symk}, whereas for Maass forms all $\operatorname{Sym}^k$ ($k\ge 5$) and Sato--Tate are open in the literature.
\end{example}

\source{\lean{Joint.Groups.two}, \lean{EllipticCurves}, \at{Results/Clauses/AutomorphicForms/JointSatoTate/Statement.lean}{76--77, 91--96} \mkstmt}

Note that the implied constant in \eqref{eq:st-rate} is unspecified in $r$, so no interval discrepancy bound follows directly from Theorem~\ref{thm:lifts}(c) (classical GRH discrepancy bounds such as \cite{Murty85,RT17} are not formalized).

\begin{simpler}
Once $L_F$ (Section~\ref{sec:group}) is granted, Steps~1--4 follow classical lines; Step~4 is Serre's Weyl-criterion argument \cite[Ch.~I, Appendix]{Serre}.
In our reading (not in the repository), qualitative Sato--Tate equidistribution \eqref{eq:st-nat} requires only holomorphy \cite{GJ} and nonvanishing of $L(s,Y_r)$ on $\Re s\ge 1$ for every nontrivial irreducible $r$ (which holds for untwisted $H$ by cuspidality via the non-vanishing theorem quoted in Section~\ref{ss:quoted}, without using GRH once $L_F$ is given. However, inside the source $L_F$'s own laws include GRH, so this is not an unconditional shortcut).
\end{simpler}

\begin{notread}
We read the top-level assemblies of Steps~1--4 (unitary functoriality, global parameters, complex block splitting, and the Chebotarev deduction of Sato--Tate).
We read only the statements of the local--global compatibility package, the assembly of Langlands $L$-functions and Shapiro's lemma, the individual global transfer laws (Mackey, Galois, cyclic, descent, inductivity, reciprocity), the compact-splitting and unitarian-trick lemmas, the explicit prime-sum, moment, and Weyl-criterion inputs for Step~4, the theorems on means and on maximal compact subgroups behind Section~\ref{ss:st-galois}, and the Sato--Tate group classification.
The source notes above record the exact locations.
\end{notread}

\setcounter{section}{16}
\providecommand{\atLL}[2]{\src{Functoriality/SmallRank/PadicGroups/LocalLanglands/#1}{\nolinkurl{LL/#1}}, lines #2}
\providecommand{\atSR}[2]{\src{Functoriality/SmallRank/#1}{\nolinkurl{SR/#1}}, lines #2}
\section{The local Langlands correspondence}\label{sec:local}

Sections~\ref{sec:transfers}, \ref{sec:lifts} and~\ref{sec:autgal} make statements at the places where a cusp form is ramified.
Each of them needs a way to name the local component there.
The local Langlands correspondence supplies the names: it attaches to each irreducible representation of $\GL_n$ of a $p$-adic field a representation of a Galois-theoretic kind.
It is a theorem of Harris and Taylor \cite{HarrisTaylor} and of Henniart \cite{Henniart00}; for $n=2$ it is due to Kutzko \cite{Kutzko}, and Scholze \cite{Scholze13} gave a third proof.
So this section contains no new theorem.
It is here because the source proves the correspondence again, by a variant of Henniart's route which differs from the published one in two respects, pointed out in Step~4 and in Subsection~\ref{ss:loc-shimura}.

\subsection{The statement}\label{ss:loc-statement}

Let $K$ be a finite extension of $\Q_p$, with a uniformiser $\varpi$ and residue field of $q$ elements.
The absolute value is normalised by $|\varpi|=q^{-1}$.

\emph{The Galois side.}
The \emph{Weil group} $W_K$ is the subgroup of $\Gal(\overline K/K)$ of elements that act on the residue field of $\overline K$ as an integer power $x\mapsto x^{q^{m}}$ of the Frobenius map.
The integer $m$ is the \emph{degree} of the element, and we put $\|w\|=q^{\deg w}$.
The elements of degree $0$ form the \emph{inertia group} $I_K$.
An element $\Phi$ of degree $-1$ is a \emph{geometric Frobenius element}.
The topology of $W_K$ is the one in which $I_K$ is open and carries its Galois topology.

We use the inverse of local reciprocity, normalized using geometric Frobenius. Composing with abelianization gives the surjection
\begin{equation}\label{eq:artinmap}
a_K:W_K\longrightarrow K^\times,\qquad |a_K(w)|=\|w\|,
\end{equation}
under which geometric Frobenius elements correspond to uniformisers.
Composition with $a_K$ identifies the characters of $K^\times$ with the characters of $W_K$.

A \emph{Weil--Deligne representation} of dimension $n$ is a pair $(\rho,N)$.
Here $\rho:W_K\to\GL_n(\C)$ is a homomorphism trivial on an open subgroup of $I_K$, and $N$ is a nilpotent $n\times n$ matrix with
\begin{equation}\label{eq:WDrel}
\rho(w)\,N\,\rho(w)^{-1}=\|w\|\,N\qquad(w\in W_K).
\end{equation}
It is \emph{Frobenius-semisimple} if every $\rho(w)$ is diagonalisable.
The matrix $N$ records unipotent monodromy; when $N=0$ the pair is simply a representation of $W_K$.
Its $L$-factor is
\begin{equation}\label{eq:WDL}
L(s,(\rho,N))=\det\bigl(1-q^{-s}\rho(\Phi)\,\big|\,(\ker N)^{I_K}\bigr)^{-1},
\end{equation}
the determinant being taken on the vectors killed by $N$ and fixed by inertia.

\emph{The automorphic side.}
A representation $\sigma$ of $G_n=\GL_n(K)$ on a complex vector space is \emph{smooth} if every vector is fixed by an open subgroup.
Its \emph{contragredient} $\sigma^\vee$ is the representation on the smooth vectors of the dual space.
From smooth representations $\sigma_i$ of $G_{n_i}$, $1\le i\le r$, one forms the \emph{induced} representation of $G_n$, $n=\sum_in_i$: one extends $\sigma_1\otimes\dots\otimes\sigma_r$ to the block upper triangular subgroup and induces, with the twist by the square root of the modulus character which makes unitary representations induce to unitary ones.

A smooth irreducible $\sigma$ is \emph{supercuspidal} if it is not a subquotient of a representation induced from a proper block triangular subgroup.
The supercuspidal representations are the building blocks.
By Bernstein and Zelevinsky \cite{BZ,Zelevinsky} every smooth irreducible representation $\pi$ of $G_n$ is a subquotient of the representation induced from supercuspidal $\sigma_1,\dots,\sigma_r$, and the multiset $\{\sigma_1,\dots,\sigma_r\}$ is determined by $\pi$.
It is the \emph{cuspidal support} of $\pi$.

Let $\psi$ be a nontrivial additive character of $K$.
A smooth irreducible $\sigma$ is \emph{generic} if it has a Whittaker model: a realisation in a space of functions $W$ on $G_n$ with $W(ug)=\psi(u_{12}+\dots+u_{n-1,n})W(g)$ for upper unitriangular $u$.
Supercuspidal representations are generic.
For generic $\sigma$ of $G_n$ and $\tau$ of $G_m$, Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS} define local factors $L(s,\sigma\times\tau)$ and $\varepsilon(s,\sigma\times\tau,\psi)$ from \emph{zeta integrals}.
Let $W$ be in the Whittaker model of $\sigma$ for $\psi$ and $W'$ in that of $\tau$ for $\psi^{-1}$, and let $U_m$ be the group of upper unitriangular matrices.
For $m<n$ the integral is
\begin{equation}\label{eq:RSzeta}
\int_{U_m\backslash G_m}W\begin{pmatrix}g&0\\0&1_{n-m}\end{pmatrix}W'(g)\,|\det g|^{\,s-\frac{n-m}2}\,dg ;
\end{equation}
For $m=n$ take $e_n=(0,\ldots,0,1)$ and a compactly supported locally constant function $\Phi$ on $K^n$. The integral is
\begin{equation}
 \int_{U_n\backslash G_n} W(g)W'(g)\Phi(e_ng)|\det g|^s\,dg .
\end{equation}
The zeta integrals span a fractional ideal of $\C[q^{-s},q^{s}]$. It has a unique generator of the form $P(q^{-s})^{-1}$ with $P(0)=1$, and this is $L(s,\sigma\times\tau)$. The factor $\varepsilon(s,\sigma\times\tau,\psi)$, a constant times a power of $q^{-s}$, is the factor that appears in their functional equation.
They combine into
\begin{equation}\label{eq:gammadef}
\gamma(s,\sigma\times\tau,\psi)=\varepsilon(s,\sigma\times\tau,\psi)\,\frac{L(1-s,\sigma^\vee\times\tau^\vee)}{L(s,\sigma\times\tau)}.
\end{equation}
On the Galois side Deligne \cite{Deligne73} defined $\varepsilon(s,\rho,\psi)$, and $\gamma(s,\rho,\psi)$ is formed from it and \eqref{eq:WDL} in the same way.

\begin{theorem}[local Langlands correspondence; \lean{LocalCorrespondence.LLC}]\label{thm:llc}
There is a unique family of maps $\mathrm{rec}_K$, one for each $K$ and $n\ge1$, from isomorphism classes of smooth irreducible representations of $\GL_n(K)$ to isomorphism classes of Frobenius-semisimple Weil--Deligne representations of dimension $n$, with these properties.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item Each $\mathrm{rec}_K$ is a bijection.
\item For $n=1$, $\mathrm{rec}_K(\chi)=\chi\circ a_K$.
\item $\det\mathrm{rec}_K(\sigma)$ corresponds under (b) to the central character of $\sigma$; and $\mathrm{rec}_K(\sigma\otimes\chi\circ\det)=\mathrm{rec}_K(\sigma)\otimes\mathrm{rec}_K(\chi)$; and $\mathrm{rec}_K(\sigma^\vee)=\mathrm{rec}_K(\sigma)^\vee$.
\item For generic $\sigma$ and $\tau$, and for every nontrivial additive character $\psi$ of $K$, the factors $L(s,\sigma\times\tau)$ and $\varepsilon(s,\sigma\times\tau,\psi)$ equal those of $\mathrm{rec}_K(\sigma)\otimes\mathrm{rec}_K(\tau)$.
\item $\sigma$ is supercuspidal if and only if the representation of $W_K$ underlying $\mathrm{rec}_K(\sigma)$ is irreducible; then $N=0$.
\item $\mathrm{rec}_K$ is compatible with the classification of Bernstein and Zelevinsky, as stated in Step~1 below.
\end{enumerate}
Moreover \emph{(Henniart's characterisation \cite{Henniart93})}: a family of maps from supercuspidal representations of $\GL_n(K)$ to irreducible $n$-dimensional representations of $W_K$ that satisfies \textup{(b)} and satisfies \textup{(d)} for supercuspidal pairs with $m<n$ agrees with $\mathrm{rec}_K$.
\end{theorem}
\source{\at{Reciprocity/RegularWeight/PadicGroups/LocalLanglands/Statement.lean}{176--216} (\lean{IsLocalLanglandsCorrespondence}, \lean{HenniartUniqueness}, \lean{LLC}), \mkread. It is the second clause of the headline \lean{Results.words}, \at{Results/Main.lean}{111--120}. In the source a local field is the completion of a number field at a finite place, (b) is the case $n=1$ of (c), and ``then $N=0$'' is a consequence, not a clause. The statement also asserts the uniqueness of the Artin map and of Deligne's constants, and independence of the presentation of $K$ (\lean{Natural}, lines 207--212). In the source notes of this section \code{LL/} stands for \code{Functoriality/SmallRank/PadicGroups/LocalLanglands/} and \code{SR/} for \code{Functoriality/SmallRank/}.}

\subsection{What the proof rests on}\label{ss:loc-known}

The construction for supercuspidal representations sits in \code{Functoriality/SmallRank/}; the extension to all representations and the uniqueness are in \code{Reciprocity/RegularWeight/}.
The proof, including the construction of the Galois representations of Subsection~\ref{ss:loc-shimura}, imports no files from the model.
So the local correspondence does not rest on the model of Section~\ref{sec:model}, on the Weil inequality of Section~\ref{sec:weil}, on the Riemann hypothesis, or on the Ramanujan bound of Section~\ref{sec:ramanujan}.

It does rest on global theorems of another kind: Galois representations attached to automorphic forms on unitary groups and, built on them, automorphy lifting and a tensor product of automorphic representations over CM fields.
These enter in two places, Step~2 and Step~4.
\source{\at{Functoriality/Statements/Assembly/LocalLanglands/Main.lean}{5} (\lean{llc\_of\_GA1}) and \at{Results/Clauses/NumberFields/ReciprocityModels/Hypotheses.lean}{12--15}, where the hypothesis is supplied; \mkread. The two entries of the hypothesis: \atSR{Assembly/MainTheorems/ConditionalDeclarations.lean}{5}, \mkread. That no file of the model is imported is read from the import graph; see Appendix~\ref{app:imports}.}

\subsection{The idea}\label{ss:loc-idea}

All known proofs are global.
One realises a representation of $\GL_n(K)$ as the component at a place $v$ of an automorphic representation $\Pi$ over a number field $F$ with $F_v=K$, chosen so that a Galois representation $R$ is attached to $\Pi$.
The correspondence should send $\Pi_v$ to the restriction of $R$ to the decomposition group at $v$.
The difficulty is that $v$ is exactly where $\Pi$ is ramified, and where one knows least.

Harris and Taylor meet the difficulty by studying the bad reduction of a Shimura variety at $v$.
Henniart's observation \cite{Henniart00} is that this can be avoided.
The local factors of pairs already determine the correspondence, and they can be controlled at $v$ by global functional equations, in which $v$ is the only place not understood.
The source follows Henniart.

\begin{keyidea}
Nothing is computed at the place $v$.
On each side there is a lattice: the free abelian group on a set, with the inner product for which that set is an orthonormal basis.
The set is the supercuspidal representations on one side, the irreducible representations of $W_K$ on the other.
Global arguments provide many pairs of vectors, one in each lattice, that ought to correspond.
The two inner products agree on these pairs, because each is a telescoping sum of orders of vanishing of the same function $\gamma$.
A map between such lattices that preserves inner products carries each basis vector to plus or minus a basis vector, and a count of dimensions excludes the minus sign.
That is the correspondence.
\end{keyidea}

\subsection{Step 1: reduction to supercuspidal representations}\label{ss:loc-step1}

Write $\nu=|\det|$.
For a supercuspidal $\sigma$ of $G_m$ and $r\ge0$, the representation induced from $\sigma\nu^{-r/2},\sigma\nu^{1-r/2},\dots,\sigma\nu^{r/2}$ has a unique irreducible quotient.
It is a \emph{generalised Steinberg representation}; for $m=1$, $r=1$ and $\sigma$ trivial it is the Steinberg representation of $\GL_2(K)$.
Clause (f) says that $\mathrm{rec}_K$ sends it to
\begin{equation}\label{eq:special}
\mathrm{rec}_K(\sigma)\otimes\mathrm{Sp}(r+1),
\end{equation}
where $\mathrm{Sp}(r+1)$ has dimension $r+1$, its $N$ is a single Jordan block, and $\Phi$ acts on $\ker N^{j+1}/\ker N^{j}$ by $q^{\,j-r/2}$ for $0\le j\le r$.
For the Steinberg representation this gives $L(s,\mathrm{Sp}(2))=(1-q^{-s-1/2})^{-1}$, by \eqref{eq:WDL}.

Every irreducible representation of $G_n$ is the unique irreducible quotient of the representation induced from generalised Steinberg representations taken in a suitable order \cite{Zelevinsky}, and (f) says that $\mathrm{rec}_K$ sends it to the direct sum of the representations \eqref{eq:special}.
On the other side, every Frobenius-semisimple Weil--Deligne representation is in one way a direct sum of representations $\rho\otimes\mathrm{Sp}(r+1)$ with $\rho$ irreducible.
So a bijection on supercuspidal representations with the properties (b)--(e) extends in exactly one way to all representations.
It suffices to construct, for every $n$, a bijection $\kappa$ between the supercuspidal representations of $G_n$ and the irreducible $n$-dimensional representations of $W_K$ with (b), (c) and (d).
\source{The target is \lean{SupercuspidalCorrespondenceExists}, \atSR{PadicGroups/ZelevinskyClassification/Statement02.lean}{9--21}; the reduction is \lean{local\_langlands\_of\_supercuspidal\_correspondence}, \at{Reciprocity/RegularWeight/GaloisRepresentations/LocalGlobal/WeilDeligneTwists.lean}{1185--1189}. \mkstmt{} for the extension; the term that composes the two is \mkread.}

\subsection{Step 2: a family of pairs that correspond for a global reason}\label{ss:loc-step2}

Hecke characters, automorphic representations of $\GL_N(\A_F)$, their components $A_w$ and isobaric sums are as in Section~\ref{sec:classical}.
Let $F$ be a number field with a place $v$, $F_v=K$.
Proposition~\ref{prop:gammaagree} holds for every such $F$. For Step~4 we choose $F$ to be a CM field that contains an imaginary quadratic field $\Q(\sqrt{-d})$ with $d\equiv7\pmod8$ and a real quadratic field, and $v$ not fixed by complex conjugation. Every $K$ is a completion of such a field.
In this argument $F$ and $v$ remain fixed while the inducing extensions vary.
Take finitely many extensions $E_i/F$ with unitary Hecke characters $\theta_i$ of $E_i$.
On the Galois side there is the sum of the induced representations $\operatorname{Ind}_{E_i}^F\theta_i$, of dimension $N=\sum_i[E_i:F]$.
A unitary isobaric $A$ on $\GL_N(\A_F)$ is a \emph{weak automorphic induction} of the list if
\begin{equation}\label{eq:jointAI}
L(s,A_w)=\prod_i\ \prod_{u\mid w}L(s,\theta_{i,u})\qquad\text{for almost all places $w$ of $F$.}
\end{equation}
For one cyclic extension, $A$ exists by Arthur and Clozel \cite{AC89}.
The present purpose needs extensions that are not Galois and cannot be reached by cyclic steps.
For these the existence of $A$, for suitable characters over \emph{CM fields} (totally imaginary quadratic extensions of totally real fields), is a theorem of Harris \cite{Harris98}, whose proof uses Galois representations attached to automorphic forms.
The source proves what it needs of this as well; see Subsection~\ref{ss:loc-shimura}.

Each such $A$ gives a pair
\begin{equation}\label{eq:pair}
\Bigl(\ \text{the cuspidal support of }A_v\ ,\ \ \bigoplus_i\bigoplus_{u\mid v}\operatorname{Ind}_{E_{i,u}}^{K}\theta_{i,u}\ \Bigr),
\end{equation}
a multiset of supercuspidal representations and a semisimple representation of $W_K$ of the same total dimension.
Let $\mathcal B$ be the set of all pairs obtained in this way.
It contains the trivial pair and is closed under taking duals of both entries.
Nothing says yet that the two entries of a pair correspond.
What the global theory gives is the following.
For a multiset $S$ and a character $\mu$ of $K^\times$ write $S\mu$ for the multiset of the $\sigma\otimes\mu\circ\det$, and $\gamma(s,S\times S',\psi)$ for the product of the factors \eqref{eq:gammadef} over the pairs of members.

\begin{proposition}[agreement of $\gamma$-factors]\label{prop:gammaagree}
For two pairs $(S,\Theta)$ and $(S',\Theta')$ of $\mathcal B$ there is a constant $c\ne0$ such that, for every continuous character $\mu$ of $K^\times$,
\begin{equation}\label{eq:gammaagree}
\gamma(s,S\mu\times S',\psi)=c\cdot\gamma(s,\Theta\otimes\Theta'\otimes\mu,\psi)
\end{equation}
as meromorphic functions of $s$.
The constant does not depend on $\mu$.
\end{proposition}

In this proposition and in Step~5, $\psi$ is one fixed character, the standard additive character of $K=F_v$; the dependence on $\psi$ is removed at the end of Step~5.

For one $\mu$ at a time the reason is classical.
Take a Hecke character $\chi$ of $F$ with $\chi_v=\mu$, and divide the functional equation of the Rankin--Selberg $L$-function $L(s,A\chi\times A')$ by that of the product of Hecke $L$-functions on the other side; by \eqref{eq:jointAI} the factors agree at almost all places, and a product of ratios of $\gamma$-factors over finitely many places is left.

At the finite places other than $v$ one takes $\chi$ highly ramified; then each $\gamma$-factor depends only on $\chi$ and on a central character (Jacquet and Shalika \cite{JS85}; Deligne \cite{Deligne73}), and the central characters agree.
The archimedean places need a separate argument.
That one constant serves for all $\mu$ is part of the source's statement, and the sketch does not give it.
\source{\lean{GammaAgreeUpToConstant} and \lean{Pre}, \atLL{LocalBrauerTheorem.lean}{107--120}; the family \lean{Fam}, \atLL{GlobalInducedFamily.lean}{37--51}; the proposition is \lean{GlobalFamilyGammaProperty}, line 89. \mkstmt: the sketch is ours, and we did not read the source's proof.}

\subsection{Step 3: two inner products}\label{ss:loc-step3}

For supercuspidal $\sigma$ of $G_n$ and $\tau$ of $G_m$, the factor $L(s,\sigma\times\tau^\vee)$ is $1$ unless $m=n$ and $\tau\cong\sigma\nu^{z}$ for some $z\in\C$, and then its poles are simple and lie at the points $s$ with $\tau\cong\sigma\nu^{s}$ \cite{JPSS}.
The $\varepsilon$-factor has no zeros or poles.
So by \eqref{eq:gammadef}, with $[\ \cdot\ ]$ equal to $1$ or $0$ according as the statement inside is true or false,
\begin{equation}\label{eq:ordgamma}
\operatorname*{ord}_{s=s_0}\gamma(s,\sigma\times\tau^\vee,\psi)=\bigl[\tau\cong\sigma\nu^{s_0}\bigr]-\bigl[\tau\cong\sigma\nu^{s_0-1}\bigr].
\end{equation}
For example, for $n=m=1$ and $\sigma=\tau$ trivial, $\gamma$ is $(1-q^{-s})/(1-q^{s-1})$ times a nonzero constant and a power of $q^{-s}$, with a zero at $s=0$ and a pole at $s=1$.

For multisets $S$, $S'$ of supercuspidal representations let $\langle S,S'\rangle$ be the number of pairs $(\sigma,\sigma')$, $\sigma$ in $S$ and $\sigma'$ in $S'$, with $\sigma\cong\sigma'$.
Summing \eqref{eq:ordgamma} over $s_0,s_0-1,s_0-2,\dots$, a sum with finitely many nonzero terms, gives
\begin{equation}\label{eq:ipauto}
\langle S\nu^{s_0},S'\rangle=\sum_{j\ge0}\ \operatorname*{ord}_{s=s_0-j}\gamma(s,S\times S'^{\vee},\psi).
\end{equation}

On the Galois side the same holds.
For irreducible representations $\rho,\rho'$ of $W_K$, the factor $L(s,\rho\otimes\rho'^\vee)$ of \eqref{eq:WDL} has a pole at $s_0$ exactly when $\rho'\cong\rho\,\|\cdot\|^{s_0}$: a pole means that $\Phi$ has the eigenvalue $q^{s_0}$ on the inertia-invariant maps from $\rho'$ to $\rho$, and such an eigenvector is an isomorphism from $\rho'\,\|\cdot\|^{-s_0}$ to $\rho$ by Schur's lemma.
So \eqref{eq:ipauto} holds for semisimple representations, with $\langle\Theta,\Theta'\rangle$ the dimension of the space of $W_K$-maps from $\Theta'$ to $\Theta$.

Now apply Proposition~\ref{prop:gammaagree} to $(S,\Theta)$ and the dual of $(S',\Theta')$; this is where closure under duals is used.
The two sides of \eqref{eq:gammaagree} have the same order at every point, the constant $c$ playing no part.
Hence, for all pairs in $\mathcal B$ and every continuous character $\mu$ of $K^\times$,
\begin{equation}\label{eq:isometry}
\langle S\mu,S'\rangle=\langle\Theta\otimes\mu,\Theta'\rangle .
\end{equation}
\source{\lean{Iso}, \atLL{LocalBrauerTheorem.lean}{150--151}, \mkstmt. The deduction of \eqref{eq:isometry} from \eqref{eq:gammaagree} is \lean{ip\_eq\_m1\_of\_gr\_duP}, lines 438--454, \mkread: it is the argument above, from the order formula \lean{DivLoc} (\atSR{Statements/BaseChangeAndInduction/Local.lean}{41--44}), the fifth clause of \lean{GaloisDeligneFactorProperties} (lines 143--144) and a telescoping lemma.}

\subsection{Step 4: the family spans both sides}\label{ss:loc-step4}

Let $\Lambda$ be the set of pairs generated from $\mathcal B$ by sums, by twists by continuous characters of $K^\times$, and by cancellation: if $(S+S',\Theta+\Theta')$ and $(S',\Theta')$ are in $\Lambda$, and $\Theta$ is a representation of dimension the total rank of $S$, then $(S,\Theta)$ is in $\Lambda$.
The two entries of a pair of $\Lambda$ still have the same total dimension.
The identity \eqref{eq:isometry} holds on $\Lambda$: it passes to sums and to cancellation because it is bilinear, and for two pairs twisted by $\mu$ and $\mu'$ it is the identity for the untwisted pairs with the twist $\mu/\mu'$.

\emph{The Galois side.}
Every irreducible representation of $W_K$ becomes, after a twist by a power of $\|\cdot\|$, a representation of a finite group $\Gamma=\Gal(L/K)$.
By Brauer's theorem \cite{Brauer}, in the form given by Deligne \cite[Proposition~1.5]{Deligne73}, every virtual character of degree $0$ of a finite group $\Gamma$ is a combination, with integer coefficients, of characters $\operatorname{Ind}_{\Gamma'}^{\Gamma}\theta-\operatorname{Ind}_{\Gamma'}^{\Gamma}1$, with $\theta$ a character of degree one of a subgroup $\Gamma'$.
Apply this to $\rho-(\dim\rho)\cdot1$. The trivial character is the second entry of a pair of $\mathcal B$, from $E=F$ and $\theta=1$.
A character of $\Gamma'=\Gal(L/K')$ is a character of finite order of $K'^\times$, and it is the component at a place of a Hecke character of a number field.
The generation theorem supplies two \emph{sums of local pairs} in the family. Write their second entries as $\Theta_1,\Theta_2$. The required cancellation is
\begin{equation}
 \Theta_1+\operatorname{Ind}1=\Theta_2+\operatorname{Ind}\theta .
\end{equation}
This is an identity of local characters. Requiring two global Hecke characters to agree away from a single place would force them to be equal, by density of the principal elements in the local multiplicative group.
The conclusion is that every irreducible representation $\rho$ of $W_K$ is a difference: there are pairs $(S,\Theta)$ and $(S',\Theta')$ in $\Lambda$ with
\begin{equation}\label{eq:spanG}
\Theta\cong\rho\oplus\Theta'.
\end{equation}
\source{\lean{Span}, \lean{Gen} and \lean{BrauerInductionSpan\textsubscript{2}}, \atLL{LocalBrauerTheorem.lean}{121--124, 162}, \mkstmt; the global family generates by \lean{genG\_of\_nonNormalInduction}, \atLL{Globalisation.lean}{140}, of which we read the first 35 lines; the field $F$: \lean{ExistsCMBaseField}, \atLL{GlobalInducedFamily.lean}{92}.}

\emph{The automorphic side.}
One needs that every supercuspidal $\sigma$ occurs alone: there is a pair $(\{\sigma\},\Theta)$ in $\Lambda$.
Henniart obtains this by counting: both sides, taken up to unramified twists and with conductor bounded, are finite sets of the same size.
The source does not count.
It argues as follows; this is the first respect in which it differs from \cite{Henniart00}.
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item Choose a CM field $k$ with a place $v$, $k_v=K$, an auxiliary place $u$ not fixed by complex conjugation, and a cuspidal unitary automorphic representation $Q$ of $\GL_n(\A_k)$ whose component at $v$ is an unramified twist of $\sigma$ and whose component at $u$ is supercuspidal.
\item There is a CM field $k'\supseteq k$, joined to $k$ by a tower of cyclic extensions of prime degree, in which $u$ and its conjugate split, such that $Q$ has a cuspidal \emph{weak base change} to $k'$ (at almost every place its Satake parameters are those of $Q$ at the place below, raised to the power of the residue degree) whose components away from $u$ and its conjugate have cuspidal support consisting of unramified characters.
\item Unramified characters are first entries of pairs of $\Lambda$ over $k'$.
\item Descend the tower. At each cyclic step, if the base change of a supercuspidal class is a first entry of a pair over the larger field, then the class is a first entry of a pair over the smaller. This uses the isometry \eqref{eq:isometry} over both fields, the fact that restriction of representations of $W$ corresponds to base change on the family, and one further condition: two supercuspidal classes whose base changes share a member are twists of one another.
\end{itemize}
The tower is not elementary.
The source derives it from a tensor product of automorphic representations over CM fields, and proves that tensor product from the Galois representations of Subsection~\ref{ss:loc-shimura} together with automorphy lifting theorems.
So the replacement for Henniart's count rests on the same global input as Step~2, and on more.
\source{\lean{globalFamilyTotal\_holds}, \atLL{TowerDescent.lean}{84--125}, \mkread; the descent \lean{down}, lines 36--69, and the step \lean{TowerStepSurjectivity}, \atLL{LocalBrauerTheorem.lean}{163--169}, \mkstmt. The tower is \lean{HilbertNinetyBaseFields}, \atSR{AutomorphicForms/TensorProduct/LocalFactorsOnClasses.lean}{201}, \mkstmt; it is proved at \atSR{Assembly/TensorProduct/MaassBaseChange.lean}{24--25} from the tensor product \lean{TT}, itself proved at \atSR{Assembly/MainTheorems/MaassModusPonens.lean}{20--22}; of these we read the terms only.}

\subsection{Step 5: an isometry of lattices}\label{ss:loc-step5}

\begin{proposition}\label{prop:lattice}
Suppose that \eqref{eq:isometry} holds on $\Lambda$, that every irreducible representation of $W_K$ is a difference as in \eqref{eq:spanG}, and that every supercuspidal representation $\sigma$ has a pair $(\{\sigma\},\Theta)$ in $\Lambda$.
Then the pairs $(\{\sigma\},\rho)$ in $\Lambda$, with $\sigma$ supercuspidal and $\rho$ irreducible, are the graph of a bijection $\kappa$ between supercuspidal representations of $G_n$ and irreducible $n$-dimensional representations of $W_K$, for every $n$.
\end{proposition}

\begin{proof}
Let $\rho$ be irreducible, and take $(S,\Theta)$ and $(S',\Theta')$ as in \eqref{eq:spanG}.
Extend $\langle\ ,\ \rangle$ to formal differences by bilinearity.
By \eqref{eq:isometry} and Schur's lemma,
\begin{equation}\label{eq:normone}
\langle S-S',S-S'\rangle=\langle\Theta-\Theta',\Theta-\Theta'\rangle=\langle\rho,\rho\rangle=1 .
\end{equation}
Write $S-S'=\sum_i m_i\sigma_i$ with distinct classes $\sigma_i$ and integers $m_i$.
The left side of \eqref{eq:normone} is $\sum_i m_i^{2}$.
So $S-S'=\pm\sigma$ for a single supercuspidal class $\sigma$.
The total rank of $S$ exceeds that of $S'$ by $\dim\rho>0$, so the sign is $+$ and $\sigma$ is a representation of $G_n$ with $n=\dim\rho$.
Thus $S=S'+\{\sigma\}$, and the cancellation rule gives $(\{\sigma\},\rho)\in\Lambda$.

The class $\sigma$ is determined by $\rho$: if $(\{\sigma'\},\rho)\in\Lambda$ too, then $\langle\{\sigma\},\{\sigma'\}\rangle=\langle\rho,\rho\rangle=1$, so $\sigma\cong\sigma'$.

Conversely let $\sigma$ be supercuspidal and $(\{\sigma\},\Theta)\in\Lambda$.
Then $\langle\Theta,\Theta\rangle=\langle\{\sigma\},\{\sigma\}\rangle=1$, so the representation $\Theta$ is irreducible, and it is determined by $\sigma$ as before.
\end{proof}

For (b) the construction in rank one uses the field itself as the inducing extension. A Hecke character then supplies its own local component on the automorphic side and the corresponding Weil character by local reciprocity.
Twists and duals are respected because $\Lambda$ is closed under them.
For (d), the $L$-factors of pairs agree because both are read from $\langle\ ,\ \rangle$ by \eqref{eq:ordgamma}, and the $\varepsilon$-factors then agree up to the constant $c$ of \eqref{eq:gammaagree}.
A separate argument shows that $c=1$ and that the determinant of $\kappa(\sigma)$ is the central character of $\sigma$, and another removes the dependence on $\psi$.
\source{The first paragraph of the proof is \lean{exists\_sp\_of\_irC}, \atLL{LocalBrauerTheorem.lean}{537--585}, \mkread. The bijection is assembled from \lean{Iso}, the two spanning statements and that lemma in \lean{asm}, \atLL{CorrespondenceFromIsometry.lean}{92--155}, \mkread. The constant: \lean{Cst}, \atLL{LocalBrauerTheorem.lean}{154--156}, and \lean{AddCharChange}, lines 157--160, \mkstmt. Assembly: \atLL{ConstantIsOne.lean}{506--516}, \mkread.}

\subsection{Step 6: uniqueness}\label{ss:loc-step6}

Let $\kappa'$ be a second family of maps as in the last sentence of Theorem~\ref{thm:llc}.
We show $\kappa'(\sigma)\cong\mathrm{rec}_K(\sigma)$ for supercuspidal $\sigma$ of $G_n$ by induction on $n$.
For $n=1$ both are the character $\sigma\circ a_K$, by (b).

Let $n>1$ and suppose the claim for all smaller ranks.
Since $\mathrm{rec}_K$ is onto, there is $\sigma'$ with $\mathrm{rec}_K(\sigma')\cong\kappa'(\sigma)$.
As $\kappa'(\sigma)$ is irreducible, $\sigma'$ is supercuspidal, by (e).
Let $\tau$ be supercuspidal of $G_m$ with $m<n$.
Then
\begin{equation}\label{eq:henniartchain}
\gamma(s,\sigma\times\tau,\psi)=\gamma\bigl(s,\kappa'(\sigma)\otimes\kappa'(\tau),\psi\bigr)=\gamma\bigl(s,\mathrm{rec}_K(\sigma')\otimes\mathrm{rec}_K(\tau),\psi\bigr)=\gamma(s,\sigma'\times\tau,\psi).
\end{equation}
The first equality is the hypothesis on $\kappa'$, the second is the choice of $\sigma'$ and the induction hypothesis $\kappa'(\tau)\cong\mathrm{rec}_K(\tau)$, and the third is (d) for $\mathrm{rec}_K$.
For supercuspidal pairs with $m<n$ the $L$-factors are $1$, so \eqref{eq:henniartchain} is an equality of $\varepsilon$-factors.

Now the \emph{local converse theorem} of Henniart \cite{Henniart93} applies: two supercuspidal representations of $G_n$, $n\ge2$, whose $\varepsilon$-factors agree after pairing with every supercuspidal representation of every $G_m$, $m<n$, are isomorphic.
So $\sigma\cong\sigma'$, and $\kappa'(\sigma)\cong\mathrm{rec}_K(\sigma')\cong\mathrm{rec}_K(\sigma)$.
\source{\lean{henniart}, \at{Reciprocity/RegularWeight/PadicGroups/LocalLanglands/HenniartEpsilonFactors.lean}{691--719}, \mkread; the proof is the one above. The local converse theorem is \lean{henniartLocalConverseTheorem\_of\_gamma\_multiplicativity}, called at line 711, \mkstmt.}

\subsection{Where the Galois representations come from}\label{ss:loc-shimura}

Steps~2 and~4 rest on Galois representations attached to automorphic forms on a unitary group.
This is the one hypothesis of the theorem as the source assembles it, and the source proves it.
We state it, and say what the source's statements show of the proof; we did not read the proof.

Let $k$ be a CM field and $B$ a central division algebra over $k$ of dimension $d^{2}$, $d>1$ odd, with an involution that is complex conjugation on $k$ and is positive, so that the unitary group $G=\{g:g^{*}g=1\}$ is compact at the archimedean places.
Further conditions are imposed, which we do not repeat: on $k$ (\lean{Base}, \lean{Unr}), and on the places where $B$ is not a matrix algebra, a finite set $S$ (\lean{Datum}).

Let $\pi$ be an irreducible space of functions on the finite adelic points of $G$, invariant on the left under the rational points, which occurs with multiplicity one.
At a place $w$ where $B$ is a matrix algebra and which is not fixed by conjugation the group is $\GL_d(k_w)$; if $\pi$ has a vector fixed by the maximal compact subgroup there, its \emph{Hecke polynomial} is $H_w(X)=\sum_{j=0}^{d}(-1)^{j}q_w^{j(j-1)/2}\,t_j\,X^{d-j}$, with $t_j$ the eigenvalue of the $j$-th Hecke operator.

Suppose that the roots of the $H_w$ are \emph{unlinked}: no two roots $a,b$ of any $H_w$ satisfy $a=q_wb$. (This is the condition that the unramified principal series at $w$ is irreducible; this differs from regular weight in Section~\ref{sec:autgal}.)
Then for every prime $\ell$ there is a semisimple representation
\begin{equation}\label{eq:shimurarep}
R:\Gal(\overline k/k)\longrightarrow\GL_d(\overline{\Q}_\ell),
\end{equation}
which is conjugate self-dual up to a power of the \emph{cyclotomic character} (the character by which $\Gal(\overline k/k)$ acts on the roots of unity of $\ell$-power order), such that at every such $w$ which satisfies two further conditions of position (\lean{SplitE}, \lean{Far}) the following holds.
If $w$ does not lie above $\ell$, then $R$ is unramified at $w$ and the characteristic polynomial of a geometric Frobenius element is $H_w$, for a chosen isomorphism of $\overline{\Q}_\ell$ with $\C$.
If $w$ lies above $\ell$, then $R$ is crystalline at $w$ with Hodge--Tate weights between $0$ and $d-1$ (Subsection~\ref{ss:loc-rings}).
Nothing is asserted at the other places.
\source{\lean{GaloisRepWeightZeroUnitary}, \atSR{Statements/UnitaryShimura/HeckePolynomials.lean}{17--18, 30--34, 72--97}; \lean{Datum}, \atSR{AutomorphicForms/DefiniteUnitaryGroups/UnitaryGroupDefs.lean}{108--117}. \mkread{} as statements.}

In the literature such representations are taken from the cohomology of the Shimura varieties of these division algebras, by Kottwitz \cite{Kottwitz92inv} and Clozel \cite{Clozel91}, and Harris's theorem uses them.
(A \emph{Shimura variety} of this kind is a projective variety over a number field which parametrises abelian varieties with an action of the division algebra, a polarisation and a level structure; the Hecke operators act on its cohomology and commute with the Galois group.)

The source also takes them from the cohomology of a Shimura variety, of dimension $d-1$, attached to a second unitary group.
What we have not seen in the literature is the way it does so, which, as far as its statements show, uses only the ordinary points of the reduction.

Here the source attaches to each point $x$ and each place $w$ as above a nonzero subspace $W(x)$ of $k_w^{d}$, whose dimension depends only on the reduction of $x$ (\lean{Model.W}, \lean{Model.W\_red}); we read it as the part of a Tate module which reduces to zero.
The reduction of $x$ is \emph{ordinary} if $W(x)$ is a line, the smallest possible dimension.

The statements are these.
For infinitely many $w$ the ordinary points of the reduction lie in an affine open subset.
There is a Hecke operator at $w$ which acts on an eigenvector with roots $\alpha_1,\dots,\alpha_d$ by a nonzero multiple of $\prod_{i,j}(q_w\alpha_i-\alpha_j)$, which is nonzero exactly when the roots at $w$ are unlinked.
Its correspondence and the transpose, counted with their weights, vanish at every point that is not ordinary; this is a cancellation, not an absence of fixed points.

The fixed points among the ordinary points are counted by a trace on functions on the unitary similitude group of $B$, the group of $g$ for which $g^{*}g$ is a scalar in the finite adeles of $\Q$.
And the cohomology satisfies a Lefschetz formula, and such an operator vanishes on it outside the middle degree.

Our reading: the operator is invertible on the part of the cohomology that belongs to $\pi$, so that part lies in the middle degree, where the Lefschetz formula gives its Frobenius traces; no analysis of bad reduction, or of the points that are not ordinary, is then needed.
\source{\atSR{Statements/UnitaryShimura/ShimuraVariety.lean}{124--136, 177--183, 214--215, 242--243} (\lean{Model.Aff}, \lean{ShVar}, \lean{IsResultantHeckeFunction}, \lean{Model.Kills}, \lean{OrdinaryFixedPointsDefiniteComparison}); \lean{Pack.conc}, \atSR{Statements/UnitaryShimura/TowerCohomology.lean}{30}; \lean{HasCoh}, \atSR{Statements/UnitaryShimura/WeilCohomology.lean}{129}; the assembly, \atSR{GaloisRepresentations/UnitaryGroups/Main.lean}{8}. \mkstmt; the last sentence is \mkinf.}

\subsection{An example: \texorpdfstring{$\GL_2$}{GL(2)}}\label{ss:loc-example}

\emph{Odd $p$.}
Every irreducible two-dimensional representation of $W_K$ is $\rho=\operatorname{Ind}_{K'}^{K}\theta$ for a quadratic extension $K'/K$ and a character $\theta$ of $K'^\times$, of finite order after a twist of $\rho$.
A quadratic extension of number fields and a Hecke character of finite order with these components at $v$ give a pair $(S,\rho)$ of $\mathcal B$; the automorphic induction is the classical dihedral form of Hecke or Maass attached to that character.
By \eqref{eq:isometry}, $\langle S,S\rangle=\langle\rho,\rho\rangle=1$, so $S$ is a single supercuspidal representation.
Brauer's theorem is not needed here; Step~4 still is, to know that every supercuspidal representation occurs.

\emph{$p=2$.}
Here there are irreducible $\rho$ that are not induced from any subgroup (Weil \cite{Weil74}).
To fix ideas, suppose the image of $\rho$ is the group $\Gamma=\SL_2(\F_3)$ of order $24$.
It has a cyclic subgroup $C_6$ of order $6$ and a cyclic subgroup $C_4$ of order $4$, both containing the central element $-1$.
Let $\omega$ be a faithful character of $C_4$.
Of the six characters of $C_6$, three take the value $-1$ at the element $-1$.
For two different ones of these three, $\lambda$ and $\lambda'$, depending on $\rho$, a computation with characters gives
\begin{equation}\label{eq:brauerSL23}
\rho=\operatorname{Ind}_{C_6}^{\Gamma}\lambda+\operatorname{Ind}_{C_6}^{\Gamma}\lambda'-\operatorname{Ind}_{C_4}^{\Gamma}\omega,
\end{equation}
of dimensions $4+4-6=2$.
Indeed, let $\eta$ be a character of order $3$ of $\Gamma$.
The irreducible representations of $\Gamma$ on which $-1$ acts by $-1$ are $\rho,\rho\eta,\rho\eta^{2}$, each of dimension $2$.
By Frobenius reciprocity the three representations induced from $C_6$ are $\rho+\rho\eta$, $\rho+\rho\eta^{2}$ and $\rho\eta+\rho\eta^{2}$, and the one induced from $C_4$ is $\rho+\rho\eta+\rho\eta^{2}$.

The subgroup $C_6$ is maximal and not normal, so its fixed field, of degree $4$ over $K$, cannot be reached by cyclic steps: the first two terms need non-normal automorphic induction.
The third does not, since $C_4$ lies in the quaternion subgroup of order $8$, which is normal, and both steps are cyclic.
On the automorphic side one obtains three multisets $S_\lambda$, $S_{\lambda'}$, $S_\omega$ of supercuspidal representations, of total ranks $4$, $4$ and $6$.
The proof of Proposition~\ref{prop:lattice} shows that $S_\lambda+S_{\lambda'}-S_\omega$ is a single supercuspidal representation of $\GL_2(K)$.
That representation is $\mathrm{rec}_K^{-1}(\rho)$.
It is one of the supercuspidal representations of $\GL_2$ of a $2$-adic field that do not come from a quadratic extension.

\subsection{Period rings, and the dictionary}\label{ss:loc-rings}

The later sections also need the Weil--Deligne representation of an $\ell$-adic representation $R$ of $\Gal(\overline F/F)$ at a place $v$.

For $v$ not above $\ell$ this is Grothendieck's construction: by his monodromy theorem, an open subgroup of inertia acts unipotently on $R$, and there $R(\sigma)=\exp(t_\ell(\sigma)N)$. Here $t_\ell$ is the character that describes the action of inertia on the $\ell$-power roots of a uniformizer.

For $v$ above $\ell$ it is Fontaine's, and it uses his rings of periods $\Bcris\subset\Bst\subset\BdR$: rings with an action of the Galois group, of which $\Bcris$ carries a Frobenius map, $\Bst$ also a monodromy operator, and $\BdR$ a filtration.

A representation $V$ of the Galois group of $K$ on a $\Q_p$-vector space is \emph{crystalline}, \emph{semistable} or \emph{de Rham} if the Galois invariants in $V$ tensored with the ring in question have the largest possible dimension, $\dim V$. The dimension is taken over the invariants of the ring itself: the maximal unramified subfield $K_0\subset K$ for the first two, and $K$ for $\BdR$. Hodge--Tate weights are defined in Section~\ref{sec:autgal}.

The declaration \lean{Results.periodRings} states the standard facts: the construction of the rings with Frobenius map, monodromy operator and filtration; the fundamental exact sequence; that crystalline implies semistable implies de Rham; that a de Rham representation becomes semistable over a finite extension (Berger \cite{Berger02}); and that it has a Weil--Deligne representation, unique up to isomorphism (Fontaine \cite{Fontaine94}).

The remaining clauses of \lean{Results.words} fix the other words used in the statements of the source; Appendix~\ref{app:dict} lists them. Not all of them are definitions: some restate main theorems of the source, among them the Riemann hypothesis, the Ramanujan conjecture and reciprocity, in a second language for cusp forms, and the appendix says which.
\source{\at{Results/Definitions.lean}{65}; \lean{Ring.Rings} and \lean{Ring.Functors}, \at{Challenge.lean}{27138--27261}, \mkread{} as statements; the assembly, \at{Results/Clauses/PadicHodgeTheory/PeriodRings/Main.lean}{20--40}, \mkread; the proofs not.}

\begin{simpler}
(1) Theorem~\ref{thm:llc} can be quoted from \cite{HarrisTaylor}, \cite{Henniart00} or \cite{Scholze13}.
The later sections use the properties (a)--(f) and not the proof, so a reader who accepts those papers may pass over this section.
(2) Within the source's proof, the Galois representations of Subsection~\ref{ss:loc-shimura} could be quoted from \cite{Kottwitz92inv,Clozel91}, as Harris does; we did not check that the hypotheses match.
(3) For $\GL_2$ and odd $p$ there is a direct construction of the supercuspidal representation attached to $\operatorname{Ind}_{K'}^K\theta$, by the Weil representation, and no global argument is needed for existence; see Bushnell and Henniart \cite{BushnellHenniart}.
(4) In Step~4 the source's tower replaces Henniart's count.
The count needs the numerical local correspondence, the tower needs automorphy lifting; we do not see that either is the simpler.
\end{simpler}

\begin{notread}
The proof of Proposition~\ref{prop:gammaagree}, with the stability of $\gamma$-factors and the archimedean places.
The proofs that the constant $c$ is $1$ and that $\psi$ can be changed.
Brauer's theorem in the source, and the body of \lean{genG\_of\_nonNormalInduction} after its first 35 lines.
The globalisation of a supercuspidal representation, the descent step, and the construction of the tower in Step~4 with the tensor product and the automorphy lifting behind it.
The proof of non-normal automorphic induction, \lean{nonNormalInduction\_of\_inputs} (\atLL{ConstantIsOne.lean}{417--490}).
Everything about the Shimura variety and its cohomology, how this condition on the roots is established for the forms that are used, and the passage from the unitary group to $\GL_d$.
The extension from supercuspidal representations to all representations in Step~1.
The local converse theorem.
The proofs of the statements on period rings.
We found no use here of the conclusion of Section~\ref{sec:tensor}, the bound for Maass forms. Its machinery is used: the tensor product over CM fields behind the tower of Step~4 is the one from which that theorem is proved.
\end{notread}

\setcounter{section}{17}
\section{From automorphic forms to Galois representations}\label{sec:autgal}

At a finite place $v$ where a cusp form $\pi$ is unramified, its Satake parameters tell us the eigenvalues we want for Frobenius. Two questions remain. How do we realize all these prescriptions in one continuous representation of $G_F$? How do we determine the monodromy operator at a ramified place, where the trace alone cannot see it?

Fix a number field $F$, a prime $\ell$ and an isomorphism $\iota:\Qbar_\ell\simeq\C$. As in Section~\ref{sec:galaut}, let $\Frob_v$ denote arithmetic Frobenius, acting on the algebraic closure of the residue field by $x\mapsto x^{q_v}$. Its inverse is the geometric Frobenius used in local reciprocity. We recall the conventions on both sides.

\emph{Galois representations.}
A continuous $\ell$-adic representation is geometric if it is unramified outside finitely many places and de Rham at every $v\mid\ell$. To express the second condition take a model $V$ over a finite extension of $\Ql$. Its space of periods
\begin{equation}
 D_{\rm dR}(V)=(\BdR\otimes_{\Ql}V)^{G_{F_v}}
 \quad\text{must have}\quad
 \dim_{F_v}D_{\rm dR}(V)=\dim_{\Ql}V .
\end{equation}
Enlarge the coefficient field to contain the images of every embedding of $F_v$ and take the corresponding components of the filtered space.
The powers of a uniformizer of $\BdR^+$ filter $\BdR$ and induce a decreasing filtration on the space of invariants. The jumps of this filtration, counted with multiplicity at each embedding, give the Hodge--Tate weights. The cyclotomic character has weight $-1$. We use the period rings of Section~\ref{sec:local} and Fontaine~\cite{Fontaine94}.

\emph{Automorphic representations.}
An isobaric sum is a finite multiset of cuspidal constituents, with the union of their local parameters. At an embedding $F\hookrightarrow\C$, including one with real image, restrict the archimedean parameter to $\C^\times$. A character $u\mapsto (u/|u|)^l |u|^{2b}$ contributes $z=b+l/2$ to the infinitesimal character. In the $L$-algebraic normalization of Buzzard--Gee~\cite{BG14} these entries must all be integers. Repetitions are allowed.

\begin{theorem}[Reciprocity, the forward direction]\label{thm:adicforward}
Let $\pi$ be an $L$-algebraic isobaric representation of $\GL_n(\A_F)$, $n>0$. There is a semisimple geometric representation $\rho_{\pi,\ell}:G_F\to\GL_n(\overline{\Q}_\ell)$, unique up to isomorphism, such that for almost all finite $v$
\begin{equation}\label{eq:weakadic}
 \iota\det(1-X\rho_{\pi,\ell}(\Frob_v^{-1}))
   =\prod_{j=1}^n(1-\alpha_\pi(v,j)X).
\end{equation}
It is irreducible exactly when $\pi$ is cuspidal. At every finite $v$, including $v\mid\ell$, the associated Weil--Deligne parameter matches $\operatorname{rec}_v(\pi_v)$, including its monodromy operator.
\end{theorem}

Here $\operatorname{rec}_v$ is the local correspondence characterized in Section~\ref{sec:local}. Uniqueness holds even among continuous semisimple representations satisfying~\eqref{eq:weakadic}. The local isomorphism is before Frobenius semisimplification, the operation of replacing the Frobenius matrix by its semisimple part while retaining $N$. In particular the local Weil--Deligne representations, transported to $\C$, are independent of $\ell$ and $\iota$ for the fixed $\pi$.

This is the forward part of \lean{automorphic\_to\_galois}. The same statement includes the reverse direction and uniqueness of the form in Section~\ref{sec:galaut}, as well as the Hodge--Tate weights and the traces of complex conjugations. For an $L$-algebraic cusp form the field of Hecke eigenvalues is totally real or CM. The parameters at unramified places have absolute values $q_v^{w_\pi/2}$ for a single integer $w_\pi$ under all complex embeddings, and a common integral norm twist clears denominators almost everywhere. The weight $w_\pi$ here belongs to $\pi$. The proof uses a second, auxiliary weight.
\source{\lean{AdicReciprocity}, \at{Challenge.lean}{23677--23685, 23711--23730}, \lean{IsExact}, \at{Challenge.lean}{19504--19517}, arithmeticity and independence at \at{Challenge.lean}{8416--8430, 22472--22473, 22474--22485}, \mkstmt. See \at{Results/Main.lean}{190--196}.}

For modular forms over $\Q$, Eichler--Shimura and Deligne~\cite{Deligne355} give the classical examples in weights at least two, and Deligne--Serre~\cite{DS} treat weight one. In higher rank the geometry of Shimura varieties underlies the polarized constructions of Harris--Taylor~\cite{HarrisTaylor}. Harris--Lan--Taylor--Thorne~\cite{HLTTrigid} construct systems in the regular algebraic case over totally real or CM fields. See also Scholze~\cite{ScholzeTorsion} for torsion classes. Here neither regularity nor polarization nor a restriction to those fields occurs in the statement.

\paragraph{Inputs and order.}
There are two separate existence questions. Given the comparison of infinitesimal characters in Step~1, one obtains the Galois representation using the transfers of Section~\ref{sec:transfers}, the de Rham criterion of Section~\ref{sec:galaut} and the soluble towers and modularity results used in descent. This is row 17 of Appendix~\ref{app:imports}. The comparison itself uses the representation of $L_F$ supplied by Section~\ref{sec:group} and thus depends on the model.
\source{\at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{27}, \mkstmt\ for the interface; that the comparison depends on the model: \at{Results/Clauses/SecondPart.lean}{12}, \at{GaussianModel/RankTwo/CombinedTheorems.lean}{24--26}, \mkread.}

\begin{keyidea}
Use the two directions of reciprocity at different stages. The representation of $L_F$ gives integral Frobenius polynomials after a change of weight. In the theory of finite covers one constructs a Galois character from the traces of powers and obtains continuity of the representation from continuity of that character. Descent in the opposite direction tests whether it could be reducible. Once it is known to be geometric, the reverse construction gives a cusp form with local compatibility. Uniqueness identifies that form with the one we started from. This explains why a proof of the forward assertion already contains much of Section~\ref{sec:galaut}.
\end{keyidea}

\subsection{From one system of polynomials to one irreducible representation}

\paragraph{Step 1. Introduce a weight.}\stepanchor{st:ag-1}%
First take $\pi$ cuspidal and write $\pi=\pi_0|\det|^x$ with $\pi_0$ unitary and $x\in\R$. Thus each infinitesimal parameter $z$ of $\pi_0$ satisfies $z+x\in\Z$. Write $\alpha_v$ for the Satake multiset of $\pi_0$, so that $\pi$ has parameters $q_v^{-x}\alpha$ for $\alpha\in\alpha_v$. By Section~\ref{sec:everyplace}, $2\Re z\in\Z$. Since $z+x$ is integral, $2x\in\Z$ and $z$ is real. Choose an integer $w\ge0$ with $w/2-x\in\Z$ so large that $|z|\le w/2$ for all these entries. Then $z=h-w/2$ with $h$ integral in $[0,w]$. The choice of $w$ is far from unique.
\source{\lean{exists\_weight}, \at{AutomorphicForms/GeneralLinear/NumberFields/GaloisRepresentations/Reciprocity/AlgebraicToUnitary.lean}{13--50}, \mkread\ for the choice of weight.}

 The polynomials to be realized are now
\begin{equation}\label{eq:polcover}
 P_v(T)=\prod_{\alpha\in\alpha_v}(T-q_v^{w/2}\alpha).
\end{equation}
This normalization permits integral coefficients and a uniform absolute value at all complex embeddings. The twist back to $\pi$ will require an \emph{integer} Tate twist, a point we check below.

\paragraph{The input from the Langlands group.}
Section~\ref{sec:group} gives a unitary representation $U$ of the Langlands group $L_F$ with eigenvalues $\alpha_v$ on its Frobenius classes almost everywhere. The weight condition on the conjugates of the archimedean $\C^\times$ reads
\begin{equation}
 |u|^w\tr U(u)=\sum_{i=1}^n u^{h_i}\bar u^{w-h_i},\qquad
 0\le h_i\le w,\quad h_i\in\Z.
\end{equation}
The indices can depend on the conjugate. On the positive real subgroup the trace is $n$. Unitarity then forces the identity there. The proof in the model uses a separate input for the real flow, the central real factor of Section~\ref{sec:group}, called \lean{noFlow} in the statement of this input.

Two substantial results now enter. First, \lean{PureIntegers} gives a number field $E_0\subset\C$ containing the coefficients of all $P_v$ outside a finite set. Their roots are algebraic integers of absolute value $q_v^{w/2}$ under every embedding. Second, for each $\mu:E_0\hookrightarrow\Qbar_\ell$ there is a continuous representation $r$ of $G_F$, unramified almost everywhere, with characteristic polynomial $\mu(P_v)$ at arithmetic Frobenius almost everywhere. This is the compatibility used at this stage.
\source{\at{Challenge.lean}{15970--15975}, \at{GaussianModel/FiniteCovers/Statement/GaloisEigenvalues.lean}{31--43}, \mkstmt. \at{AutomorphicForms/GeneralLinear/NumberFields/GaloisRepresentations/Reciprocity/AlmostAllPlaces.lean}{10--20} and \at{GaussianModel/FiniteCovers/Assembly/CoverTheorems.lean}{74--98}, \mkread\ for the deduction.}

\emph{How continuity enters.}
Choose an extension $j:\Qbar_\ell\simeq\C$ of the inverse of $\mu$ on its image. The main input here is the existence of the characters. We have not followed their construction. The lemma supplies a sum of Galois characters whose values on powers of Frobenius agree with the required traces. The characters belong to the algebra generated over $\C$ by continuous $\Ql$-valued functions transported by $j$. This last property matters because $j^{-1}$ is only a field isomorphism.

After applying $j^{-1}$ the character is continuous by the sum and product rules. Take a semisimple realization of this character. Each matrix coefficient lies in the span of translates of the character, by nondegeneracy of the trace pairing on the image algebra. Thus all the matrix coefficients are continuous. The kernel condition on the characters kills inertia away from finitely many primes. Finally the traces on powers give the characteristic polynomial by Newton's identities.
\source{\at{GaussianModel/FiniteCovers/Companions/Main.lean}{25--48} and \at{GaussianModel/FiniteCovers/Companions/Representations/AdicMotives.lean}{18--41}, \mkread\ for this passage. \at{GaussianModel/FiniteCovers/Companions/Representations/Main.lean}{27--43}, \mkstmt\ for existence.}

Take $\mu=\iota^{-1}|_{E_0}$. The proof specializes a family to this one embedding. The differently named \lean{one\_prime} is used in the converse direction.

There is a small but consequential convention in the proof. If $g$ lifts the $q_v$-power map on the residue field and $r(g)$ has characteristic polynomial $P_v$, put $R=r^\vee$. Then $R(g^{-1})={}^{t}r(g)$. Thus $R$ realizes~\eqref{eq:polcover} for geometric Frobenius. The proof also checks continuity, triviality on inertia at good primes and purity after arbitrary embeddings of $E_0$.
\source{\lean{existence}, \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Existence.lean}{9--56}, \mkread.}

\paragraph{Step 2. Count constituents by Rankin--Selberg theory.}\stepanchor{st:ag-2}%
The following version of descent allows a reducible input. It applies to a continuous Galois representation unramified almost everywhere whose Frobenius polynomials over a number field are integral and pure of weight $w$, in the sense of Step~1. Applied to $R$, it gives a unitary sum $\pi_1\boxplus\cdots\boxplus\pi_d$ with the same normalized unramified parameters as $\pi_0$. Its summands are tempered almost everywhere. The descent theorem also says that if the sum has one term then $R$ is irreducible. It applies before we know that $R$ is de Rham.
\source{\at{Reciprocity/FontaineMazur/Automorphy/Statement.lean}{7--25} and \lean{CuspFormDescent.automorphic}, \at{Reciprocity/AllWeights/AutomorphicForms/Descent/GaloisCuspFormOfTrace.lean}{57--58}, \mkstmt.}

Here is the argument that forces one term.  Write $a_i(v)=\sum_j\alpha_{\pi_i}(v,j)$, also for $i=0$. For two such functions let
\begin{equation}
 \langle a,b\rangle=\lim_{s\downarrow1}
 \frac{\displaystyle\sum_p p^{-s}
  \sum_{\substack{v\mid p\\q_v=p}}\Re(a(v)\overline{b(v)})}
 {\log(1/(s-1))},
\end{equation}
omitting finitely many primes. Purity gives temperedness of $\pi_0$ at almost every finite place, so all the parameters in these sums have modulus one there. Here is the classical argument~\cite{JS,JS2,Shahidi}. Take the logarithm of the absolute value of the partial Rankin--Selberg function for $\pi_i\times\widetilde\pi_j$. Higher prime powers and places of residue degree greater than one give a bounded contribution as $s\downarrow1$, by comparison with $\sum_p p^{-2}$. The simple pole for equal constituents and nonvanishing at one otherwise give $\langle a_i,a_i\rangle=1$ and $\langle a_i,a_j\rangle\ge0$. Since $a_0=\sum_{i=1}^d a_i$ almost everywhere,
\begin{equation}
 1=\langle a_0,a_0\rangle=\sum_{i,j=1}^d\langle a_i,a_j\rangle\ge d .
\end{equation}
The sum cannot be empty. Even the possibility of two equal constituents is excluded, since their cross terms have positive sign. No orthogonality assertion for distinct summands is needed.
\source{\at{Reciprocity/FontaineMazur/Automorphy/Completion/Systems.lean}{36--38}, \at{Reciprocity/FontaineMazur/Automorphy/Descent/Orthogonality.lean}{16--21, 61--113, 115--125}, \mkstmt\ for the pairing identities. \lean{one\_term}, \lean{exists\_irreducible}, \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/IrreducibleGeometric.lean}{12--78}, \mkread.}

\paragraph{Step 3. Prove geometricity and undo the twist.}\stepanchor{st:ag-3}%
Irreducibility gives semisimplicity. The global de Rham criterion of Section~\ref{sec:galaut} applies to $R$ with the field $E_0$, its integral polynomials and their purity from Step~1. This is where arithmetic information at good primes gives a condition at the primes over $\ell$. The assembly takes this criterion directly from the global de Rham theorem.

We have $m=x+w/2=(z+x)+(w-h)\in\Z$. The Tate twist $R(m)$ tensors $R$ with the $m$-th power of the cyclotomic character. Geometric Frobenius acts on this character by $q_v^{-m}$. Thus $R(m)$ has eigenvalues $q_v^{w/2-m}\alpha=q_v^{-x}\alpha$ as required by~\eqref{eq:weakadic}.
\source{\at{Reciprocity/AllWeights/Assembly/MainTheorems/ReciprocityFromHypothesisClasses.lean}{10--18}, \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{46--69}, \mkread.}

\begin{example}[Ramanujan's cusp form]
For $\Delta=\sum_{n\ge1}\tau(n)e^{2\pi inz}$ the unitary infinitesimal parameters are $\pm11/2$. Take $x=-11/2$ and $w=11$. Then $m=0$ and
\begin{equation}
 P_p(T)=T^2-\tau(p)T+p^{11}.
\end{equation}
For example, $P_2(T)=T^2+24T+2048$. The roots are complex conjugates of modulus $2^{11/2}$. Taking $w=13$ instead gives $p^2P_p(T/p)$ and $m=1$. The extra factor $p$ in each root disappears under the twist. This explains why the choice in Step~1 does not affect the answer.
\end{example}

\subsection{How is the local representation determined at a ramified place?}

\paragraph{Step 4. Use the reverse construction.}\stepanchor{st:ag-4}%
Starting with the irreducible geometric representation just obtained, the proof invokes the theorem of Section~\ref{sec:galaut} that after a Tate twist its Frobenius polynomials are integral and pure over a number field. It then applies descent with the induction, base change and product laws of Section~\ref{sec:transfers}. It constructs a cusp form $\pi'$ satisfying both matching and the local comparisons. By strong multiplicity one~\cite{JS,JS2} $\pi'\simeq\pi$. In the proof the two directions share a descent argument. The separately packaged every-field automorphy theorem is not a premise of the forward construction.
\source{\lean{exists\_form}, \lean{fromInputs\_of}, \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{27--43, 71--78}, \mkread. \at{Reciprocity/FontaineMazur/Automorphy/CMFields/Geometric.lean}{15--34}, \mkstmt\ for the arithmeticity input.}

\paragraph{Step 5. Separate the Weil action from monodromy.}\stepanchor{st:ag-5}%
Work before the final Tate twist and write the local Weil--Deligne representation as $(r_v,N)$. The trace of $r_v$ determines its semisimplification. It does not detect the nilpotent operator $N$ recording unipotent monodromy.

\emph{Recovering the trace.}
A trace identity over $\Q$ for a representation induced from $F$ combines the contributions of several places above the same prime $p$. How can one extract the contribution of $v$? Twist by each finite-order character $\chi$ of $G_F$ before inducing. For an element $g$ in the local Weil group at $p$ of fixed negative degree, Mackey's formula decomposes the restriction over double cosets $G_{\Q_p}\backslash G_\Q/G_F$, indexed by the places above $p$. It gives an identity of the form
\begin{equation}
 \sum_{y:\ y^{-1}gy\in G_F}\chi(y^{-1}gy)\,\delta_y(g)=0 .
\end{equation}
Here $y$ runs through coset representatives for $G_\Q/G_F$. The difference $\delta_y$ compares the two traces at the corresponding place after the weight normalization. The trace identity over $\Q$ is the input. The characters separate the terms after allowing $g$ to vary in arbitrarily small neighbourhoods of fixed degree. Independence of characters and continuity then give $\delta_y(g)=0$ for the chosen summand. This explains why one needs an identity for all twists. For two summands with traces $a,b$, for example, knowing $a+b$ and $ua+vb$ with $u\ne v$ determines them separately; the twisting argument has to provide enough such independent equations. Away from $\ell$ the trace is insensitive to the unipotent inertia factor. Above $\ell$ one uses the representation formed from Fontaine's periods.
\source{\lean{parameterTrace\_eq\_of\_twists}, \at{Reciprocity/FontaineMazur/Automorphy/NumberFields/FinitePlaces.lean}{20--79}, \mkread\ for the separation. The input over $\Q$ and the separation lemma are \mkstmt.}

\emph{Recovering monodromy.}
It remains to recover $N$. For this last step the source uses temperedness on the automorphic side and the following bound on the arithmetic side; compare the use of purity in Taylor--Yoshida~\cite{TYcompat}. For a suitable element $g$ of negative degree put $Q=q_v^{-\deg g}>1$. If an eigenvector for $g$ with eigenvalue $\lambda$ lies in $\ker N^{k+1}$, then
\begin{equation}\label{eq:kerN}
 |\iota\lambda|^2\le Q^{w+k}\qquad(k\ge0).
\end{equation}
A segment is a string of irreducible Weil constituents linked by $N$. Forgetting $N$ leaves the multiset of constituents, called the support. Equality of the normalized traces on elements of negative degree gives equality of supports.

The exponent of a constituent is the real power of the norm remaining after removing its unitary part. Write the exponents of a segment of length $j+1$ in the direction of $N$ as $c-j,\ldots,c$. The end of exponent $c$ is killed by $N$. Use the \emph{opposite} end in \eqref{eq:kerN}. There the source gives an eigenvector killed by $N^{j+1}$ with eigenvalue of modulus at least $Q^{-(c-j)}$. Thus
\begin{equation}
 Q^{-2(c-j)}\le|\iota\lambda|^2\le Q^{w+j},
 \qquad c-\frac j2+\frac w2\ge0 .
\end{equation}
The last quantity is the centre of the normalized segment.

On the automorphic side temperedness means that every segment is centred at zero. Hence the sum of the exponents in the common support is zero. On the Galois side this sum is the sum of the nonnegative centres multiplied by the segment lengths. Each centre must therefore vanish. Two tempered parameters with the same support agree, as one sees by taking a constituent of largest absolute exponent in the entire support, recovering the centred segment with that endpoint, and removing it.
\source{\lean{sup\_inj}, \at{Functoriality/SmallRank/AutomorphicForms/TotallyRealFunctoriality/SegmentSupports.lean}{58--90}, \mkstmt.}
\source{\lean{shift\_par\_eq}, \at{Reciprocity/FontaineMazur/Automorphy/CMFields/FinitePlaces/Pure.lean}{77--78, 102--146}, \mkread. \lean{matchesAway}, \lean{matchesAbove}, \at{Reciprocity/FontaineMazur/Automorphy/NumberFields/FinitePlaces.lean}{81--121}, \mkread\ for their application.}

Here is our reformulation of the inequality. Give the generalized eigenspace for an eigenvalue of squared modulus $Q^j$ grade $j$. The relation $r_v(g)Nr_v(g)^{-1}=Q^{-1}N$ lowers the grade by two. Temperedness gives equal dimensions in grades $w+h$ and $w-h$. For $h>0$, a nonzero kernel of $N^h$ in grade $w+h$ would contain an eigenvector since $g$ preserves the kernel. Taking $k=h-1$ in~\eqref{eq:kerN} rules this out. Thus $N^h$ identifies these two grades. Compare Deligne~\cite[\S1.8]{WeilII}.

\begin{example}[Why knowing both eigenvalues does not suffice]
In weight one suppose geometric Frobenius has eigenvalues $1,q_v$. The relation with Frobenius allows $N=0$ or a nonzero map from the $q_v$-line to the $1$-line. All traces of Frobenius powers are identical in the two cases. But the $q_v$-line cannot be in $\ker N$, since $q_v^2>q_v$ in~\eqref{eq:kerN} for degree $-1$ and $k=0$. The nonzero map is unique up to rescaling the basis.
\end{example}

\begin{simpler}
Away from $\ell$ Step~2 has already attached $R$ to $\pi_0$. The source itself applies the local comparison directly to this pair. Neither the de Rham criterion nor the return through Step~4 is needed for this assertion alone.
\source{\lean{awayFromEll\_of}, \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{80--97}, \mkread.}
\end{simpler}

\paragraph{From parameters to representations.}
We use Chebotarev density and the Brauer--Nesbitt theorem here \cite{Serre,CR62}.
Finally take direct sums over the cuspidal summands. Characteristic polynomials multiply and the local constructions commute with direct sums. Chebotarev density makes the Frobenius classes outside the exceptional set dense. By continuity the traces agree everywhere. Brauer--Nesbitt, which determines a semisimple representation in characteristic zero from its trace, gives uniqueness on the semisimple Galois side.

One further theorem is essential. The source proves that for a geometric semisimple global representation the local Weil--Deligne representation is Frobenius semisimple at every finite place. This does not follow formally from global semisimplicity. It turns the parameter comparison into an isomorphism with the actual local representation. The final step transports the assertion from subfields of $\Qbar$ to the given abstract number field.
\source{\at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Uniqueness.lean}{29--46}, \at{Reciprocity/AllWeights/GaloisRepresentations/FrobeniusSemisimplicity/Statement.lean}{11--14}, \mkstmt. \at{Results/Clauses/AutomorphicForms/IsobaricReciprocity/Main.lean}{13--17} and \at{Results/Clauses/NumberFields/ReciprocityModels/AdicReciprocity.lean}{55--59, 94--97}, \mkread\ for the assembly.}

\begin{notread}
We take as inputs the archimedean bounds, the identification of weights on $L_F$, \lean{noFlow}, \lean{PureIntegers} and the construction of the characters in \lean{exists\_sum}. The descent and de Rham theorems, arithmeticity after twisting and the modularity and elliptic-curve inputs to descent are discussed in Section~\ref{sec:galaut}. We have not checked their proofs here. We also use the local trace theorem over $\Q$, temperedness at ramified places, the bound~\eqref{eq:kerN}, the comparisons at infinity and above $\ell$, and Frobenius semisimplicity.
\end{notread}

\setcounter{section}{18}
\section{From Galois representations to automorphic forms}\label{sec:galaut}

Let $E$ be an elliptic curve over $\Q$, and for a prime $p$ of good reduction let $a_p=p+1-\#E(\F_p)$.
Why should the numbers $a_p$ be the Hecke eigenvalues of a modular form?
Wiles, Taylor--Wiles and Breuil--Conrad--Diamond--Taylor \cite{Wiles95,TaylorWiles,BCDT01} proved that they are, by deforming one representation of the Galois group into another.

Fontaine and Mazur \cite{FM95} asked the question in general.
They conjectured that an irreducible $\ell$-adic representation of $G_F$ which is unramified at almost all places, and which satisfies a condition at the places above $\ell$ that we recall below, comes, after a twist by a power of the cyclotomic character, from the cohomology of an algebraic variety.
Together with the conjectures of Langlands and Clozel, this predicts that such a representation comes from an automorphic form.
The source states the second prediction for every number field $F$ and every rank, with no condition of regularity, oddness or self-duality.
The argument of this section does not deform representations.
It first proves the Riemann hypothesis for the $L$-function of the Galois representation, and obtains the automorphic form from it.
The theorems on which it rests do use deformations: automorphy lifting enters in Section~\ref{sec:tensor} and in the transfers of Section~\ref{sec:transfers}.

\subsection{Statements}\label{ss:galaut-stmt}

As in Section~\ref{sec:autgal}, $\Frob_{\mathfrak p}$ is an arithmetic Frobenius, its inverse is the geometric Frobenius, and $\iota\colon\Qbar_\ell\simeq\C$ is a fixed isomorphism.
Let $\rho\colon G_F\to\GL_r(\Qbar_\ell)$ be continuous.
We use two conditions on $\rho$.

\begin{definition}\label{def:geom-arith}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\rho$ is \emph{geometric} if it is unramified outside finitely many places and de Rham, in the sense of Fontaine \cite{Fontaine82} recalled in Section~\ref{sec:autgal}, at every place above $\ell$.
\item $\rho$ is \emph{arithmetic of weight $w$}, for an integer $w\ge0$, if there are a number field $E_0\subset\Qbar_\ell$ and a finite set $S$ of places such that, for $\mathfrak p\notin S$, $\rho$ is unramified at $\mathfrak p$, the polynomial $\det(X-\rho(\Frob_{\mathfrak p}^{-1}))$ has coefficients in the ring of integers of $E_0$, and all its roots have absolute value $q_{\mathfrak p}^{w/2}$ under every embedding of $E_0$ in $\C$.
\end{enumerate}
\end{definition}

The first condition is local at $\ell$. The second says nothing about $\ell$: it concerns the numbers attached to the other primes.
The cohomology $H^w$ of a smooth proper variety satisfies both, the second by Deligne's theorem (Section~\ref{sec:motives}).

An isobaric sum $\psi=\pi_1\boxplus\dots\boxplus\pi_k$ on $\GL_r(\A_F)$ \emph{matches} $\rho$ if, at almost all finite places, its Satake parameters are the images under $\iota$ of the eigenvalues of $\rho(\Frob_{\mathfrak p}^{-1})$.
It is \emph{$L$-algebraic} \cite{BG14} if the entries of its infinitesimal character are integers (Section~\ref{sec:autgal}).

\begin{theorem}[\lean{Results.galois\_to\_automorphic}, \lean{Results.arithmetic\_representations\_de\_rham}]\label{thm:galaut}
Let $F$ be a number field, $\ell$ a prime, and $\rho\colon G_F\to\GL_r(\Qbar_\ell)$ a continuous representation.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $\rho$ is geometric, there is an $L$-algebraic isobaric sum $\psi$ on $\GL_r(\A_F)$, unique up to isomorphism, that matches $\rho$. It is cuspidal if and only if $\rho$ is irreducible, and then the eigenvalues of $\iota\rho(\Frob_{\mathfrak p}^{-1})$ have absolute value $q_{\mathfrak p}^{w/2}$ at almost all $\mathfrak p$, for one integer $w$.
\item If $\rho$ is semisimple and arithmetic of some weight $w\ge0$, then $\rho$ is de Rham at every place above $\ell$.
\item If $\rho$ is semisimple, the following are equivalent: $\rho$ is geometric; $\rho$ matches an $L$-algebraic isobaric sum; each irreducible constituent of $\rho$ becomes arithmetic after a twist by a power of the cyclotomic character.
\end{enumerate}
\end{theorem}

\source{\at{Results/Main.lean}{174--176, 198--201}; \at{Challenge.lean}{8549--8564, 23677--23681, 23727, 24261, 24284--24295, 31250--31255, 31282--31295, 33769--33804}; (b): \at{PadicHodgeTheory/DeRham/Global/Statement.lean}{9--24}; (c): \lean{DescentOverNumberFields.FontaineMazur}. The names \lean{Model.Geometric}, \lean{Model.Matching}, \lean{IsArithmetic} are the source's words for the notions above. The headline also contains local--global compatibility and the statement on $L$-functions; see Section~\ref{sec:motives} for motives. Statements \mkread}

Part (b) is a new kind of criterion.
Its hypothesis concerns the primes other than $\ell$, and its conclusion is a property at $\ell$.

\begin{example}[An elliptic curve]\label{ex:galaut}
Let $E/\Q$ be an elliptic curve and $\rho=H^1(E_{\Qbar},\Ql)$, so $r=2$.
For a prime $p\ne\ell$ of good reduction
\begin{equation}\label{eq:galaut-ell}
\det\bigl(X-\rho(\Frob_p^{-1})\bigr)=X^2-a_pX+p ,
\end{equation}
with integer coefficients, and by Hasse \cite{Hasse36} both roots have absolute value $p^{1/2}$ \cite{Silverman}.
So $\rho$ is arithmetic of weight $1$. It is also geometric, with Hodge--Tate weights $0$ and $1$.
Theorem~\ref{thm:galaut}(a) gives an automorphic form on $\GL_2$ over $\Q$ with these parameters: after a twist by $|\det|^{1/2}$ it is unitary, and it corresponds to the newform of weight $2$ attached to $E$.
We follow this example through the proof.
\end{example}

\begin{keyidea}
\emph{The Riemann hypothesis comes first.}
A curve in the sense of Section~\ref{sec:model} is built from $\rho$ itself.
The positivity of ranks on its powers shows that the zeros of $L(s,\rho)$ lie on the critical line, before anything is known about a functional equation.
Zeros on a line bound the function and all its twists, and a converse theorem turns such bounds into a cusp form.

\emph{For part (b)}, suppose $\rho$ is not de Rham.
Then a certain congruence for $\rho$ holds for Galois elements very close to the identity and fails for elements slightly further away.
An intersection number that hardly distinguishes the two is estimated from below by the first fact and from above by the second.
The two estimates contradict each other.
\end{keyidea}

The proof has five steps.
Steps 1, 2 and 4 prove (a) for arithmetic representations, first over $\Q$ and then over $F$. Step 3 shows that geometric representations are arithmetic up to a twist. Step 5 proves (b).

\paragraph{What the proof takes from other sections.}
Matching in (a) uses the transfers of Section~\ref{sec:transfers} for all number fields, and three kinds of input in small rank: the Artin conjecture for monomial representations, the Galois representations of regular conjugate self-dual forms over CM fields, and base change and induction along CM extensions.
Several of these go beyond the literature, and we did not read their proofs. The modularity of elliptic curves is used only over $\Q$.
The last sentence of (a), on irreducibility and absolute values, also uses the Galois representations of Section~\ref{sec:autgal}, and so do the equivalences (c).
Appendix~\ref{app:imports} follows the chain of proof and says which clause uses what.

\subsection{Step 1: the Riemann hypothesis for a Galois representation}\label{ss:galaut-rh}

Let $\rho$ be arithmetic of weight $w$. By inducing to $\Q$ we may take $F=\Q$; induction does not change the $L$-function.
For $p\notin S$ let $a_{p,1},\dots,a_{p,r}$ be the eigenvalues of $\iota\rho(\Frob_p^{-1})$ divided by $p^{w/2}$, so that $|a_{p,i}|=1$. The $L$-function to be studied is
\begin{equation}\label{eq:L-gal}
L^S(s,\rho)=\prod_{p\notin S}\prod_{i=1}^r\bigl(1-a_{p,i}\,p^{-s}\bigr)^{-1}\qquad(\Re s>1).
\end{equation}
At this point nothing is known about it in $\Re s\le1$.

\paragraph{The curve.}
The source constructs a compact group $K$ and a unitary representation $U$ of $K$ of dimension $r$ that realises the $a_{p,i}$: for almost all $p$ there is a probability measure on $K$, the law of Frobenius at $p$, for which the mean of $\tr U(k^j)$ is $\sum_ia_{p,i}^{\,j}$, for all $j\ge1$.
In Example~\ref{ex:galaut}, without complex multiplication, one expects $K=\SU(2)$; the source asserts only that some $K$ exists.
It then constructs a curve whose divisors are test functions $D(u,k)$ on $\R\times K$, together with an intersection form.
Write $Q(D)$ for its value at the identity. As in Section~\ref{sec:weil}, it records the primes: with $D(u,k)=h(u)\tr U(k)$ and $h$ supported in $u>0$,
\begin{equation}\label{eq:Qprimes}
Q(D)=\sum_{p\notin S}\ \sum_{j\ge1}\ \log p\;\,h(j\log p)\,\sum_{i=1}^r a_{p,i}^{\,j}\ +\ \text{a remainder},
\end{equation}
where the remainder is bounded in terms of the size and the width of $h$, and not of the position of its support.

Let $m=\int_K\tr U$ be the multiplicity of the trivial representation in $U$. For a smooth function $g$ of compact support on $\R$ define
\begin{equation}\label{eq:Tgal}
T(g)=m\int_{\R}g(u)\bigl(e^{u/2}+e^{-u/2}\bigr)\,du\;-\;Q\bigl(e^{-u/2}g(u)\tr U(k)\bigr).
\end{equation}
If $L^S(s,\rho)$ had the expected properties, Weil's explicit formula \cite{Weil52} would say that $T(g)$ is the sum of $\widehat g(\gamma)$, $\widehat g(t)=\int g(u)e^{itu}du$, over the zeros $\tfrac12+i\gamma$.
We must argue in the opposite direction, and find the zeros from $T$.

\paragraph{Positivity.}
For $g^\vee(u)=\overline{g(-u)}$ we have $\widehat{g*g^\vee}=|\widehat g|^2$ on the real line. Put
\begin{equation}\label{eq:power-sums-gal}
p_l(g)=T\bigl((g*g^\vee)^{*l}\bigr)\quad(l\ge1),\qquad
\sum_{k\ge0}e_kX^k=\exp\Bigl(\sum_{l\ge1}\frac{(-1)^{l-1}}{l}\,p_l\,X^l\Bigr).
\end{equation}
If $p_l=\sum_\gamma x_\gamma^{\,l}$ then $e_k$ is the $k$-th elementary symmetric function of the $x_\gamma$.
The source shows that
\begin{equation}\label{eq:ek-gal}
e_k\bigl(p_1(g),p_2(g),\dots\bigr)\ \ge\ 0\qquad\text{for all }g\text{ and all }k\ge1 .
\end{equation}
The number $e_k$ appears, up to a positive factor and a passage to the limit, as the rank of a bundle on a high power of the curve, and a rank is not negative.
One may compare this with a positive operator $A$ on a Hilbert space with traces $p_l=\tr A^l$: there $e_k=\tr\Lambda^kA$, the trace on an exterior power.
When $U$ is equivalent to its complex conjugate, \eqref{eq:ek-gal} is proved for real $g$ and for the numbers $\tfrac12p_l$. This is natural, since the ordinates then come in pairs $\pm\gamma$, and the argument below applies to sets symmetric about $0$.

\paragraph{From positivity to zeros.}
This is the heart of the step, and it can be given in full.

\begin{lemma}\label{lem:spectrum}
Let $T$ be a linear functional on the smooth functions of compact support on $\R$, continuous in the sense of distributions, for which \eqref{eq:ek-gal} holds.
Then there is a sequence of real numbers $\gamma_j$, finite in number in every bounded interval, such that
\begin{equation}\label{eq:Tzeros}
T(g)=\sum_j\widehat g(\gamma_j)\qquad\text{for all }g .
\end{equation}
\end{lemma}

\begin{proof}
For $k=1$, \eqref{eq:ek-gal} says that $T(g*g^\vee)\ge0$ for every $g$: the distribution $T$ is positive definite.
By the theorem of Bochner and Schwartz \cite{SchwartzTD} there is a positive measure $Z$ on the real line, of at most polynomial growth, with
\begin{equation}\label{eq:bochner}
T(g)=\int_{\R}\widehat g(t)\,dZ(t).
\end{equation}
It remains to see that $Z$ is a sum of unit masses.

Let $A$ be a bounded interval whose end points are not atoms of $Z$, and let $M=Z(A)$.
Choose functions $g_n$ such that $\widehat g_n(t)\to1$ for $t$ in the interior of $A$ and $\widehat g_n(t)\to0$ for $t$ outside the closure of $A$, with $|\widehat g_n|$ bounded by one rapidly decreasing function.
By \eqref{eq:bochner} and dominated convergence, for every $l\ge1$,
\begin{equation}\label{eq:plimit}
p_l(g_n)=\int_{\R}|\widehat g_n(t)|^{2l}\,dZ(t)\ \longrightarrow\ M .
\end{equation}
When all $p_l$ equal $M$, the series in \eqref{eq:power-sums-gal} is $(1+X)^M$, so in the limit \eqref{eq:ek-gal} becomes
\begin{equation}\label{eq:binom}
\binom Mk=\frac{M(M-1)\cdots(M-k+1)}{k!}\ \ge\ 0\qquad\text{for all }k\ge1 .
\end{equation}
If $M\ge0$ is not an integer, let $k$ be the least integer greater than $M+1$. Then $M-k+1<0$, all the other factors are positive, and \eqref{eq:binom} fails.
So $M$ is an integer.

Thus $Z$ takes integer values on all such intervals.
Let $t$ be a point and let intervals shrink to $t$. Their masses are nonnegative integers which decrease, so they are eventually constant, and equal to $Z(\{t\})$.
So $Z(\{t\})$ is an integer, and $Z$ has no other mass near $t$.
\end{proof}

\source{\eqref{eq:ek-gal}: \lean{elementary\_nonneg}, \at{Reciprocity/FontaineMazur/Zeros/Main.lean}{16--59}; the measure: \lean{HasOrderOne.exists\_measure}, \at{Reciprocity/FontaineMazur/Zeros/Spectrum/BochnerSchwartz.lean}{172--173}; integrality: \at{Reciprocity/FontaineMazur/Zeros/Spectrum/IntegerMultiplicities.lean}{72--175}, \at{Reciprocity/FontaineMazur/WeilPairing/NewtonIdentities.lean}{55--64}; \eqref{eq:Qprimes}: \at{Reciprocity/FontaineMazur/Zeros/Spectrum/Main.lean}{70--126}; all \mkread. The existence of $K$, \lean{exists\_isCover}, \at{Reciprocity/FontaineMazur/Character/Cover/Existence.lean}{6--24}, and of the curve, \lean{exists\_curve}, \at{Reciprocity/FontaineMazur/Cover/Main.lean}{15--24}: \mkstmt}

Both conclusions of the lemma matter.
That $\gamma_j$ is \emph{real} is the Riemann hypothesis.
That the masses are \emph{integers} is what makes an $L$-function out of them: the logarithmic derivative of $L^S(s,\rho)$ continues to $\Re s>0$ with simple poles at the points $\tfrac12+i\gamma_j$ and at $1$, and a function can be recovered from its logarithmic derivative without branching exactly when the residues are integers.

\begin{proposition}\label{prop:gal-rh}
Let $\rho$ be arithmetic of weight $w$. The function
\begin{equation}\label{eq:partial-L-gal}
\Lambda^S(s)=(s-1)^mL^S(s,\rho)
\end{equation}
continues to a holomorphic function in $\Re s>0$, and all its zeros there have real part $\tfrac12$. Here $m=0$ if $w$ is odd, and if $w=2h$ then $m$ is the number of constituents of $\rho$ isomorphic to the $(-h)$-th power of the cyclotomic character.
\end{proposition}

\source{\lean{riemannHypothesisWithOrderOfPole}, \at{Reciprocity/FontaineMazur/OrderOfPoleStatement.lean}{7--33}; proof: \at{Reciprocity/FontaineMazur/Character/Main.lean}{9--45}, \at{Reciprocity/FontaineMazur/Zeros/Spectrum/Main.lean}{128--174}; \mkread. The statement in the source is for every number field}

The proposition says nothing about $\Re s\le0$, the factors at $\infty$, or a functional equation.
For the elliptic curve of Example~\ref{ex:galaut} it is the Riemann hypothesis for $\prod_p(1-a_pp^{-1/2-s}+p^{-2s})^{-1}$, proved without the modular form.

\subsection{Step 2: from the zeros to a cusp form over \texorpdfstring{$\Q$}{Q}}\label{ss:galaut-converse}

A converse theorem recognises a cusp form from the behaviour of its twists.
We first explain why the Riemann hypothesis controls the twists, and then what the converse theorem says.

\paragraph{Many twists.}
Let $\rho$ be irreducible and arithmetic over $\Q$, of rank $r$.
The source chooses an abelian CM field $L$ over which $\rho$ stays irreducible, and a prime $p_0$.
Over $L$ there are many cusp forms $\tau$ on $\GL_{2r'+1}$, for every $r'>r$, that are conjugate self-dual and regular algebraic, with prescribed components at the bad primes and conductor exponent at most $c$ at the places above $p_0$.
Such forms have Galois representations: classically these are found in the cohomology of Shimura varieties \cite{HarrisTaylor}, and the source has a theorem of its own in its part on small rank.
So $\rho|_{G_L}\otimes\tau$ is arithmetic, and Proposition~\ref{prop:gal-rh} applies to \emph{every} twist $L(s,\rho|_L\times\tau)$. There is no pole, because the ranks $r$ and $2r'+1$ are different.

\paragraph{Zeros on a line bound a function.}
Let $H(s)$ be a product over zeros $\rho_j=\tfrac12+i\gamma_j$, made convergent in the usual way \cite[\S8.24]{Titchmarsh39}.
Since every $\rho_j$ is on the line,
\begin{equation}\label{eq:reflect}
|s-\rho_j|=|1-\bar s-\rho_j| .
\end{equation}
So $|H(s)|$ and $|H(1-\bar s)|$ differ only by an exponential factor $e^{b(\Re s-1/2)}$: the size of $H$ on the left, where nothing is known, is controlled by its size on the right, where the Euler product converges.
This takes the place of a functional equation.
The number $b$ is a logarithmic conductor. The source shows, by comparison with the functional equations of $L(s,\tau)$ and $L(s,\tau\times\tilde\tau')$, that it grows at most linearly in $c$.
\source{The explanation around \eqref{eq:reflect} is ours, \mkinf; the bound on the conductor: \at{Reciprocity/FontaineMazur/Automorphy/Completion/Bound.lean}{57--133}, \mkread, with its inputs \mkstmt}

The result is as follows. Let $a_v$ and $t_v$ be the normalised parameters of $\rho|_{G_L}$ and $\tau$. For each family of twists with the same components at $\infty$ and at the bad primes there is one holomorphic function $G(s)$ in $\Re s>1$, not zero at $2$, such that
\begin{equation}\label{eq:Htau}
H_\tau(s)=G(s)\prod_v\det\bigl(1-(a_v\otimes t_v)\,q_v^{-s}\bigr)^{-1},
\end{equation}
the product being over places outside $p_0$ and the bad primes, continues to an entire function, and for every integer $A\ge2$
\begin{equation}\label{eq:gal-twistbound}
|H_\tau(s)|\le C_A\,p_0^{\,\nu cA}\,e^{(\Im s)^2/2}\qquad(|\Re s|\le A),\qquad \nu=4r[L:\Q].
\end{equation}
The constant $C_A$ does not depend on $\tau$ or on $c$.
A shift of the contour to $\Re s=-A$ then shows that the smooth sums of the coefficients of $H_\tau$ are very small as soon as they are longer than a fixed power of $p_0^{\,c}$: cancellation, uniformly over the family.
\source{\lean{TwistBound}, \lean{IsTwist}, \at{Reciprocity/FontaineMazur/Automorphy/Twists/Hypothesis.lean}{23--47}; the field: \at{Reciprocity/FontaineMazur/Automorphy/AuxiliaryFields/Main.lean}{28--65}; the functional equations: \at{Reciprocity/FontaineMazur/Automorphy/FunctionalEquations/Main.lean}{58--118}; \mkread. The remark on the contour is ours, \mkinf}

\paragraph{The converse theorem.}
The classical converse theorems \cite{CPS} ask for the functional equations of the twists of the unknown object. None is available here.
The source has a converse theorem which asks only for cancellation. We need some words.

Let $K_0$ be a number field. For a function $f$ on its finite places, the \emph{logarithmic mean} is the limit, as $\sigma\to1^+$, of $\sum_vf(v)q_v^{-\sigma}$ divided by $\log\frac1{\sigma-1}$, and $\langle f,g\rangle$ is the logarithmic mean of $f\bar g$.
A family $a=(a_v)$ of $r$-tuples of numbers of absolute value one is \emph{irreducible} if $f(v)=\sum_ia_{v,i}$ has $\langle f,f\rangle=1$, and the places with $|f(v)|>r-\tfrac12$ do not have logarithmic mean $0$.

\begin{proposition}[\lean{isCuspidal\_of\_smallSeries}]\label{prop:l2-converse}
Let $a$ be an irreducible family of rank $r$ over $K_0$. Suppose that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item for every $k$ there are finitely many cusp forms of rank at least $k$ over $K_0$, with parameters of absolute value one, such that, at almost every place $v$ and for every $e\ge0$, at least one of them has a nonzero $e$-th power sum of its parameters at $v$;
\item for some $\theta>0$ and every $j\ge1$, the \emph{decay condition} $D(j,\theta)$ below holds.
\end{enumerate}
Then $a$ is, at almost all places, the family of parameters of a cusp form on $\GL_r(\A_{K_0})$.
\end{proposition}

The decay condition concerns the Whittaker functions of $\GL_j$, the functions that occur in the Fourier expansion of a cusp form on $\GL_j$ (Section~\ref{sec:classical}).
From such a function $W$, of level $N$, and the coefficients of the Euler product of $a$, one forms the sum over $\GL_j(K_0)$ modulo its upper triangular unipotent subgroup that would be the Fourier expansion of a form on $\GL_{j+1}$.
Condition $D(j,\theta)$ says that, for suitable $W$ of level $N\to\infty$, this sum is at most $e^{-B\deg h}$ for every $B$, at the points $h\in\GL_j(\A_{K_0})$ of degree between $\log N$ and any fixed multiple of it, for which the associated lattice is not too unbalanced; the number $\theta$ measures the balance.
This is a summary, not the full definition.

The idea of the proof is this.
Suppose that $a$ is not the family of a cusp form.
Then its correlations with all cusp forms of moderate conductor and bounded rank are small, by (i) and (ii).
But by the decay condition, a family whose correlations are all that small cannot have $\langle f,f\rangle=1$: its Rankin--Selberg series with itself has a pole at $s=1$, and the correlations with cusp forms would have to account for it.
So $a$ is cuspidal.
\source{\at{Reciprocity/FontaineMazur/Automorphy/ConverseTheorem.lean}{8--18}, \mkread, with its five inputs \mkstmt; the definitions: \at{Reciprocity/FontaineMazur/Automorphy/Defs.lean}{56--110}. The sentence on the pole is our reading of \lean{exists\_not\_smallOperators} and \lean{exists\_smallSums}, \mkinf}

In our case (i) follows from the Artin conjecture for monomial representations, and (ii) from \eqref{eq:gal-twistbound}.
So $\rho|_{G_L}$ comes from a cusp form over $L$.

\paragraph{Descent to $\Q$.}
Since $L/\Q$ is abelian, the cusp form over $L$ can be induced to $\Q$ \cite{AC89}. The result is a sum of cusp forms $\pi_1,\dots,\pi_k$ over $\Q$, whose trace is that of $\operatorname{Ind}_L^\Q(\rho|_{G_L})$.
On the Galois side this induced representation is the sum of the twists of $\rho$ by the characters of $\Gal(L/\Q)$, so we expect one of the $\pi_i$ to be the form of $\rho$.
Suppose none is. We show that the forms obtained from a second field can be made different from all the $\pi_i$.

For a field $L'$ as above let $\Pi'$ be the cusp form of $\rho|_{G_{L'}}$, and let $\pi'_1,\dots,\pi'_{k'}$ be the forms over $\Q$ obtained from $L'$.
Since $\Pi'$ comes from a representation of $G_\Q$, it is invariant under $\Gal(L'/\Q)$, and the base change of $\sum_j\pi'_j$ to $L'$ consists of $[L':\Q]$ copies of $\Pi'$.
Hence if $\pi_i=\pi'_j$, then the base change of $\pi_i$ to $L'$ consists of $m$ copies of $\Pi'$ for some $m\ge1$. At any good prime below a place of $L'$ of residue degree one, the parameters of $\pi_i$ are then $m$ copies of those of $\rho$.

For a given $i$ this cannot happen at almost every prime. Here $m$ is the rank of $\pi_i$ divided by $r$, so it would be the same at all these primes, and $1=\langle\tr\pi_i,\tr\pi_i\rangle=m^2\langle\tr\rho,\tr\rho\rangle$. By Proposition~\ref{prop:gal-rh} for $\rho\otimes\rho^\vee$ the number $\langle\tr\rho,\tr\rho\rangle$ is an integer. So $m=1$, and $\pi_i$ would be the form of $\rho$.
Thus for each $i$ there is a good prime $v_i$ at which the parameters of $\pi_i$ are not $m$ copies of those of $\rho$, for any integer $m\ge1$.

Choose $L'$ so that all places above the primes $v_i$ have residue degree one.
Then no $\pi'_j$ equals a $\pi_i$, and by orthogonality
\begin{equation}\label{eq:two-fields}
\Bigl\langle\,\sum_i\tr\pi_i\,,\ \sum_j\tr\pi'_j\Bigr\rangle=0 .
\end{equation}
But the two sums are the traces of $\operatorname{Ind}_L^\Q(\rho|_{G_L})$ and $\operatorname{Ind}_{L'}^\Q(\rho|_{G_{L'}})$, which both contain $\rho$, and their inner product is positive. This is a contradiction.
\source{\lean{isCuspidal\_rat}, \at{Reciprocity/FontaineMazur/Automorphy/Descent/Main.lean}{101--126}; assembly over $\Q$: \at{Reciprocity/FontaineMazur/Automorphy/Main.lean}{18--46}; \mkread}

\subsection{Step 3: geometric representations are arithmetic after a twist}\label{ss:galaut-arith}

Let $\rho$ be irreducible and geometric. Twist it by a power of the cyclotomic character so that its Hodge--Tate weights lie in an interval $[0,w]$ of nonnegative integers.
The Frobenius traces are at first only $\ell$-adic numbers. Why should they be algebraic integers?

The source proves this in two parts.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Integrality.}
Consider the twisted representation and, with it, its dual twisted back into the same range of weights. For all primes $p$ outside a sparse set (at most $x^{c}$ of them up to $x$, for some $c<1$), the Frobenius traces lie in the ring of integers of one number field $E_0$, and, for every $\varepsilon>0$, all their conjugates are at most $\exp(p^{\varepsilon})$ once $p$ is large in terms of $\varepsilon$.
\item \emph{Purity.}
From these weak bounds the source deduces that $\rho$ is a sum of representations that are arithmetic, each of one weight. As $\rho$ is irreducible, there is one weight.
\end{enumerate}

Two tools enter.
One is the family of finite models of Input~U in Section~\ref{sec:artin}, built from curves as in Step~1. Their estimates depend on a number field only through its ramified primes and a bound for its root discriminant.
The other is the Riemann hypothesis for Dedekind zeta functions, which supplies enough primes of degree one in the fields where the traces are compared. The compiled proof takes it from the second proof, \lean{NumberField.riemannHypothesis} of Section~\ref{sec:dedekind}.
We read how the parts are assembled, and only the statements of the parts themselves.
\source{\lean{GeometricRepresentationsAreArithmetic}, \at{Reciprocity/FontaineMazur/DeRham/Statement.lean}{34--51}, \at{Reciprocity/FontaineMazur/DeRham/Main.lean}{11--26}; (1): \lean{AreSmallIntegers}, \at{Reciprocity/FontaineMazur/DeRham/Purity/Defs.lean}{7--13}, \at{Reciprocity/FontaineMazur/DeRham/Integrality/Main.lean}{40--73}, \at{Reciprocity/FontaineMazur/DeRham/Kummer/ReductionToIntegrality.lean}{15--92}; (2): \at{Reciprocity/FontaineMazur/DeRham/Purity/Main.lean}{18--74}, \at{Reciprocity/FontaineMazur/DeRham/Purity/Weights.lean}{13--25}; degree-one primes: \at{Reciprocity/FontaineMazur/DeRham/Algebraic/Roots/DegreeOnePrimes.lean}{10--60}; Input~U: \at{Reciprocity/FontaineMazur/Traces/UPlusStatement.lean}{9--16}; assemblies \mkread, interiors \mkstmt}

\subsection{Step 4: from \texorpdfstring{$\Q$}{Q} to a number field}\label{ss:galaut-descent}

Step 2 works over $\Q$, because its twists live over CM fields, and a general number field is not contained in one.
Over $F$ we go down to $\Q$ by induction and come back by restriction.

Let $\rho$ be irreducible and arithmetic over $F$, and let $Z$ be its normalised Frobenius trace, a function on the places of $F$ with $\langle Z,Z\rangle=1$.
The induced representation $\operatorname{Ind}_F^{\Q}\rho$ is a sum of irreducible arithmetic representations of $G_\Q$, and by Step~2 each of them is automorphic.
By the base change of Section~\ref{sec:transfers}, the restriction of $\operatorname{Ind}_F^\Q\rho$ to $F$ is automorphic: its trace is a sum $\sum_iY_i$ of traces of cusp forms $\pi_i$ over $F$, with $\langle Y_i,Y_i\rangle=1$.
By Frobenius reciprocity,
\begin{equation}\label{eq:descent-sum}
\sum_i\langle Z,Y_i\rangle=\langle\operatorname{Ind}Z,\operatorname{Ind}Z\rangle\ \ge\ 1 .
\end{equation}

\emph{Each term is an integer.}
This is not obvious, since $Z$ is not yet known to be automorphic.
The source computes $\langle Z,Y_i\rangle$ after induction to $\Q$, where all the functions involved are automorphic and inner products of automorphic traces are integers. To separate the places of $F$ above one rational prime it uses twists by quadratic characters.

So some $m=\langle Z,Y_i\rangle$ is at least $1$, and then
\begin{equation}\label{eq:descent-square}
\langle Z-Y_i,Z-Y_i\rangle=1+1-2m\ \le\ 0 .
\end{equation}
Hence $Z=Y_i$ in mean square.

\emph{From the mean to every place.}
Let $L$ be a finite extension of $F$. Restrict $\rho$ and $\pi_i$ to $L$ and induce to $\Q$. Both results are automorphic over $\Q$, and by \eqref{eq:descent-square} they agree in mean square, so by strong multiplicity one \cite[Theorem~4.4]{JS2} they agree at every good prime.
Given a place $v$ of $F$ and $n\ge1$, choose $L$ with one place of degree one above $v$, while the other places above the same rational prime have large degree. Then the agreement of the induced families gives the equality of the $n$-th power sums of the parameters of $\rho$ and $\pi_i$ at $v$.
As $n$ varies, the parameters agree.

This proves that $\rho$ comes from the cusp form $\pi_i$. With Step~3, a twist by a power of $|\det|$ gives the matching form in Theorem~\ref{thm:galaut}(a) for irreducible $\rho$. In general one adds over the constituents, and uniqueness is strong multiplicity one again, with the theorem of Brauer and Nesbitt \cite{CR62} on the Galois side.
\source{\lean{exists\_cuspidal}, \lean{exists\_inner}, \lean{induced\_baseChange\_eq}, \lean{eq\_of\_induced\_baseChange\_eq}, \at{Reciprocity/AllWeights/AutomorphicForms/Descent/CuspidalityCriterion.lean}{19--107}; \at{Reciprocity/AllWeights/AutomorphicForms/Descent/GaloisCuspFormOfTrace.lean}{17--55}; \at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{18--43}; \at{Results/Clauses/NumberFields/HasseWeilTransport/Assembly.lean}{143--152}; \at{Results/Clauses/AutomorphicForms/IsobaricReciprocity/Main.lean}{14--17}; \mkread}

\subsection{Step 5: arithmetic representations are de Rham}\label{ss:galaut-derham}

We now prove Theorem~\ref{thm:galaut}(b).
By restriction of scalars and semisimplicity it is enough to treat a continuous homomorphism $R\colon G_\Q\to M_r(\mathcal O)$, arithmetic of weight $w$, where $\mathcal O$ is the completion of the integers of $E_0$ at the place above $\ell$.
Let $\lambda$ be the representation of $G_\Q$ on the free $\Z_\ell$-module $M_r(\mathcal O)$ by $\lambda(g)x=R(g)x$, and let $n$ be its rank.
We must show that $\lambda$ is de Rham at $\ell$. Suppose it is not.

\paragraph{A pole of high order.}
Recall that $\BdR^+$ is a complete discrete valuation ring with residue field $\C_\ell$; let $t$ be its usual uniformizer, on which Galois acts through the cyclotomic character $\chi$.
Sen's theory \cite{Sen80} attaches to $\lambda$ an operator whose eigenvalues generalise the Hodge--Tate weights, and a filtration by powers of $t$.
An argument with Pad\'e approximants gives an alternative. Either the filtration is bounded uniformly, and then $\lambda$ is de Rham; or, for every $\Delta_0$, there is a power series in the periods of $\lambda$ whose coefficients are divisible by the expected powers $t^k$ for $k<P$, while at $k=P$ at least $\Delta_0$ powers of $t$ are missing.
As $\lambda$ is not de Rham, we are in the second case: we may take the loss $\Delta_0$ as large as we like.

\paragraph{A congruence near the identity which fails further away.}
Fontaine's ring $\Ainf$ \cite{Fontaine94} is an integral form of these periods.
Put $C=r^2s\,w$, where $s$ is the number of archimedean places of $E_0$.
The tower of curves used below supplies an integer $m_0$. Because the loss is arbitrary, the source finds, for these $C$ and $m_0$, an integer $N>C$ and a real $\varepsilon$ with $0<\varepsilon<1/N$ such that the following holds.
Let $K$ be large and $i=\lfloor\varepsilon K\rfloor$. There are $n_1\ge1$ and, for $g\in G_{\Ql}$, two matrices $A(g)$, $A'(g)$ over $\Ainf$, made from $\lambda$ and the periods, such that
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item if $\chi(g)\equiv1$ modulo $\ell^{\,n_1+i}$, then $A(g)\equiv A'(g)$ modulo $\ell^{K}$ (and modulo one further element, which we suppress);
\item if $\chi(g)\equiv1$ modulo $\ell^{\,n_1}$ but not modulo $\ell^{\,n_1+m_0}$, then a certain combination of the entries of $A(g)-A'(g)$ is, up to small factors, $\ell^{\,j}$ with $j\le K-(C+1)i$, and so is far from $0$ modulo $\ell^K$.
\end{enumerate}
We call elements as in (a) \emph{near} and elements as in (b) \emph{far}.

\paragraph{One intersection number, two estimates.}
The curve of Step~1, for a tower of Galois extensions of $\Q$, now enters.
To an element $g$ of the tower the source attaches an intersection number $I(g)$. It measures a space of solutions of the linear congruences between $A(g)$ and $A'(g)$, with coordinates bounded at the archimedean places.
Three statements about $I$ are proved, for $K\to\infty$ in a suitable sequence.
\begin{align}
I(g)&\ \ge\ (nN-C)\,i\log\ell-o(K) &&\text{for near } g,\label{eq:near}\\
I(g)&\ \le\ \bigl(nN-(C+1)\bigr)\,i\log\ell+o(K) &&\text{for far } g,\label{eq:far}\\
I(g)&\ \le\ I(g')+o(K) &&\text{for some near } g \text{ and some far } g'.\label{eq:move}
\end{align}
In \eqref{eq:near} the congruences hold, and there are many solutions. The main term $nN\,i\log\ell$ counts $n$ coordinates modulo $\ell^{Ni}$. The loss $C\,i\log\ell$ is the archimedean size of the coordinates, and this is where the weight $w$ enters: the hypothesis that the eigenvalues have absolute value $q^{w/2}$ at each of the $s$ archimedean places.
In \eqref{eq:far} the congruence (b) removes at least $(C+1)i\log\ell$ from the same main term.
The third statement says that the curve cannot distinguish the two kinds of element to the precision needed.

Combine them. The main terms cancel and
\begin{equation}\label{eq:squeeze}
i\log\ell\ \le\ o(K).
\end{equation}
But $i=\lfloor\varepsilon K\rfloor$ with $\varepsilon>0$ fixed, a contradiction. So $\lambda$ is de Rham.

\source{reduction: \at{PadicHodgeTheory/DeRham/Global/Reduction.lean}{11--14}, \at{PadicHodgeTheory/DeRham/Global/DeRhamOfAdmissible.lean}{17--61}; the pole: \lean{Transport.exists\_series}, \at{PadicHodgeTheory/DeRham/SenTheory/HighOrderPole.lean}{20--99} \mkread, \lean{pade\_filtered\_dichotomy}, \at{PadicHodgeTheory/DeRham/SenTheory/Pade.lean}{106--112} \mkstmt; the congruences: \lean{Loc}, \at{PadicHodgeTheory/DeRham/LocalToGlobal/Statement.lean}{22--44} \mkstmt; the estimates: \lean{small\_source} for \eqref{eq:near}, \lean{small\_target} for \eqref{eq:far}, and their combination in \lean{isAdmissible\_leftRep}, \at{PadicHodgeTheory/DeRham/Global/AbsolutelyIrreducible.lean}{168--179, 271--449}, with the arithmetic of the constants in \lean{sizes} and \lean{final\_le}, \at{PadicHodgeTheory/DeRham/Global/BlockMatrices.lean}{243--270}, \mkread; \lean{exists\_move} for \eqref{eq:move}, \at{PadicHodgeTheory/DeRham/Global/LevelShift.lean}{88--100}, and the tower, \at{Reciprocity/FontaineMazur/Local/Towers/Windows.lean}{6--17}, \mkstmt. In the source $N$ is called $Q$ and $K=mk$. That the loss $\Delta_0$ is what produces $C+1$ in (b) is our reading, \mkinf}

Compare this with the sign argument of Section~\ref{sec:rh}: there too the main terms agree exactly, and the proof lives on a difference of lower order.
Here the difference is one unit, $C+1$ against $C$.

\paragraph{The equivalences (c).}\stepanchor{st:gal-equiv}%
Suppose first that $\rho$ is irreducible.
If $\rho$ is geometric it matches a form by (a), and it is arithmetic after a twist by Step~3.
If a twist of $\rho$ is arithmetic then $\rho$ is de Rham by Step~5 and unramified almost everywhere, so it is geometric.
If $\rho$ matches an $L$-algebraic form, then it is the representation attached to that form in Section~\ref{sec:autgal}, which is geometric.
The general case follows by taking sums.
The source argues along slightly different lines, and uses Section~\ref{sec:autgal} for the first implication too.
\source{\at{Results/AllFields/Descent/FontaineMazur.lean}{40--102}; \at{Results/Clauses/GaloisRepresentations/WeightMonodromy/FontaineMazurEquivalences.lean}{148--195, 242--304}; \mkread}

\subsection{What to check first}\label{ss:galaut-remarks}

Three statements carry the section.
The first is the existence of the compact group $K$ and of the curve in Step~1. Apart from these and the positivity of a rank, the step also uses \eqref{eq:Qprimes} and the continuation of the logarithmic derivative, which we read but did not reproduce.
The second is the converse theorem, Proposition~\ref{prop:l2-converse}. It is not a theorem of the published literature.
The third is the pair of local statements (a) and (b) in Step~5, together with \eqref{eq:move}.
Step 5 uses the curve of Step~1 but none of Steps 2, 3 and 4.

\begin{notread}
We read the following as statements only: in Step~1, the constructions of $K$ and of the curve; in Step~2, the results in small rank on Galois representations, monomial Artin representations and Rankin--Selberg functional equations, and the five inputs of the converse theorem; in Step~3, the proofs of integrality and purity below their assembly; in Step~5, the Pad\'e alternative, the congruences (a) and (b), the tower of curves, and \eqref{eq:move}.
\end{notread}

\setcounter{section}{19}
\section{Weight zero: finite image, and Maass forms of eigenvalue \texorpdfstring{$1/4$}{1/4}}\label{sec:artin}

Take a Maass cusp form with Laplace eigenvalue $1/4$. Its two real spectral exponents coincide at zero. Why should the eigenvalues of its Hecke operators be sums of roots of unity?

Three conventions meet here. Weight zero for the Maass form describes its transformation under rotations. Purity of weight zero prescribes absolute value one for Frobenius eigenvalues. Hodge--Tate weights concern the local Galois representation at $\ell$. The arguments below connect these conditions under specific hypotheses.
Weight-one modular forms are holomorphic, and Deligne and Serre \cite{DS} reach them by congruences with forms of higher weight.
The Maass form need not be holomorphic. The problem is to recover a finite Galois representation from its spectral data.
The repository addresses weight zero on both the Galois and automorphic sides, and establishes a rigidity criterion: a unitary isobaric sum whose Satake traces lie in any closed countable subset of $\C$ must be of Artin type.

\subsection{Statements and what was known}\label{ss:artin-stmt}

A unitary isobaric sum $\psi$ on $\GL_n(\A_F)$ is of \emph{Artin type} if every cuspidal constituent has infinitesimal character $0$ at every archimedean place $v$; equivalently, its archimedean Langlands parameter is trivial on $\C^\times\subset W_{F_v}$.
At a real place, the parameter is then a sum of trivial and sign characters with multiplicities $p_0,m_0$ with $p_0+m_0=n$ ($L(s,\pi_v)=\GammaR(s)^{p_0}\GammaR(s+1)^{m_0}$); at a complex place, $L(s,\pi_v)=\GammaC(s)^n$ (recorded as $n$ pairs $(0,0)$).
For $\GL_2(\R)$, this covers the principal series $\pi(1,1)$ and $\pi(\operatorname{sgn},\operatorname{sgn})$ (even and odd $\lambda=\tfrac14$ Maass forms) as well as $\pi(1,\operatorname{sgn})$ (weight one).
\par
Use the Laplacian of Section~\ref{sec:tensor}. Write $e=0$ or $1$ according as reflection $z\mapsto-\bar z$ acts on a parity eigenform by $+1$ or $-1$.
For $F=\Q$, a weight-zero Maass cusp form $f$ on $\Gamma_0(N)$ with nebentypus $\chi\pmod N$ (smooth, moderate growth, cuspidal at every cusp, $f(\gamma z)=\chi(d)f(z)$ on $\Gamma_0(N)$, $\Delta f=\lambda f$) is of Artin type precisely when $\lambda=\tfrac14$; its normalized Hecke operators are
\begin{equation}\label{eq:maass-hecke}
(T_n f)(z)=n^{-1/2}\sum_{ad=n}\chi(a)\sum_{b\bmod d}f\Bigl(\frac{az+b}{d}\Bigr).
\end{equation}
For $\lambda=\tfrac14$ the Fourier expansion involves the modified Bessel function $K_0$ of the second kind,
\begin{equation}
\begin{aligned}
 f(x+iy)&=\sum_{n\ne0} c_n W(|n|y)e^{2\pi i n x},\\
 W(y)&=2\sqrt y K_0(2\pi y)=\sqrt y\int_{-\infty}^{\infty}e^{-2\pi y\cosh u}\,du .
\end{aligned}
\end{equation}
Thus the coefficient of $2\sqrt y K_0(2\pi |n|y)e^{2\pi i n x}$ is $\sqrt{|n|}c_n$. For a normalized newform it is $a_n$ if $n>0$ and $(-1)^e a_{|n|}$ otherwise.

\begin{theorem}\label{thm:artin-type}
Let $F$ be a number field.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Unramified Fontaine--Mazur and Sen theory.)} If $\rho:G_F\to\GL_{r_0}(\Qbar_\ell)$ is continuous, ramified at only finitely many primes, and has finite inertia image at every place above $\ell$ (with no semisimplicity hypothesis), then $\rho$ has finite image.
\par
Locally at each place over $\ell$, finite inertia image, the Hodge--Tate condition with all weights zero and the de Rham condition with all weights zero are equivalent. The Hodge--Tate condition here means that after extension of scalars to $\C_\ell$ the semilinear representation is a direct sum of copies of $\C_\ell$.
Thus among finitely ramified representations these local conditions characterize finite image, which also implies semisimplicity.
\item Unitary isobaric sums of Artin type on $\GL_n(\A_F)$ correspond bijectively up to isomorphism to continuous representations $r:G_F\to\GL_n(\C)$ factoring through finite quotients. Cuspidality corresponds to irreducibility. All local parameters agree, including the finite $L$- and $\varepsilon$-factors. The correspondence is normalized by geometric Frobenius, as in Section~\ref{sec:local}.

The finite Satake parameters and reciprocal roots are roots of unity of bounded order for each $r$. The pole order at $s=1$ is $\dim r^{G_F}$. The source asserts entireness and RH for the pole-cleared completion.
\end{enumerate}
\end{theorem}

\source{\at{Results/Main.lean}{208--209}; \lean{Artin.Correspondence}, \at{Challenge.lean}{22680--22724}; \lean{SenTheory.EveryField}, \at{Results/AllFields/SenTheory/Statement.lean}{24--39}; \lean{WeightZeroImpliesFiniteImage}, \at{Reciprocity/FontaineMazur/WeightZeroStatement.lean}{7--15}; statements \mkread. \at{Challenge.lean}{22706--22712}, \at{Results/Main.lean}{208}, \mkstmt.}

\begin{theorem}\label{thm:quarter}
Let $N\ge1$ and let $\chi\pmod N$ be a Dirichlet character.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $f$ be a nonzero weight-zero Maass cusp form on $\Gamma_0(N)$ with character $\chi$, eigenvalue $1/4$ and $T_pf=a_pf$ for every $p\nmid N$. These good eigenvalues determine a normalized newform $g$ of level $M_0\mid N$ and a unique irreducible Artin representation $r:G_\Q\to\GL_2(\C)$ up to conjugacy. Here a newform is orthogonal to the forms lifted from lower levels.

If $c$ is complex conjugation and $e$ the parity of $g$, then
\begin{equation}
 \det r=\chi,\qquad r(c)=(-1)^e I_2,\qquad \operatorname{cond}(r)=M_0.
\end{equation}
The Euler factors of $r$ and $g$ agree even at primes dividing the level.
Here we follow the classical convention: $a_p$ is the trace of an \emph{arithmetic} Frobenius. So $r$ is the dual of the representation given by Theorem~\ref{thm:artin-type}.
Conversely, every irreducible continuous $r:G_\Q\to\GL_2(\C)$ with $\det r(c)=1$ comes from a unique normalized $\lambda=\tfrac14$ newform.
\item For any nonzero $\lambda=\tfrac14$ Maass cusp form $f$ on $\Gamma_0(N)$ with character $\chi$, if $T_n f=a_n f$ for all $n\ge1$, every $a_n$ is algebraic.
\item Over a number field $F$ the correspondence applies to cuspidal $\GL_2$ eigenforms of Artin type. For Maass eigenforms the Laplace eigenvalues are $1/4$ at each real place and $1$ at each complex place. At a real place $w$ the weight $k_w$ prescribes $\det r(c_w)=(-1)^{k_w}$.

The conductor divides the level. For each compatible weight vector an eigenform occurs at the conductor and is unique there up to scaling.
\end{enumerate}
\end{theorem}

\source{\at{Results/Main.lean}{152--155, 292} (\lean{Results.\allowbreak eigenvalueOneQuarter} is the conjunction of both headlines); \lean{Quarter.\allowbreak EigenvaluesAreAlgebraic}, \lean{MaassFormsAdelic.\allowbreak Result}, \lean{ArtinAtEveryPrime}, \lean{Two.\allowbreak RankTwoAndConverse}, \lean{Congruence}, \lean{Quarter}, \at{Challenge.lean}{18033--18035, 20454--20547, 24896--25015, 30759--31467}; statements \mkread. \at{Results/Clauses/AutomorphicForms/MaassForms/Statement.lean}{66--103}, \at{Challenge.lean}{31462--31467}, \mkstmt.}
\begin{proposition}[\lean{ConverseZero}, \lean{MaassFormsAdelic.more}]\label{prop:converse-integral}
Let $F$ be a number field.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For a unitary isobaric sum $\psi$ on $\GL_n(\A_F)$, Artin type implies $L$-algebraicity, and the following four conditions are equivalent: $\psi$ is of Artin type; its Satake traces $\sum_{j=1}^n\alpha_\psi(v,j)$ (for almost all $v$) are algebraic integers in a single number field with all conjugates bounded by a constant $C$; those traces lie in a finite set; and those traces lie in a closed countable subset $T\subset\C$.
\item For any $N\ge1$ and $\chi\pmod N$, there exists $M\ge1$ such that every $\lambda=\tfrac14$ Maass cusp form on $\Gamma_0(N)$ with character $\chi$ is a $\C$-linear combination of $\lambda=\tfrac14$ forms whose normalized Fourier coefficients $\sqrt{|n|}\,c_n$ lie in $\Z[\zeta_M]$, and every eigenvalue of every $T_n$ on a nonzero form is an algebraic integer.
\end{enumerate}
\end{proposition}

\source{(a): \at{Results/Main.lean}{192}; (b): \lean{MaassFormsAdelic.more}, \at{Results/Clauses/AutomorphicForms/MaassForms/ComplementsMain.lean}{14}, not part of a headline; \lean{ConverseZero}, \at{Results/AllFields/Rationality/Statement.lean}{76--81}; \lean{IntegralStructure}, \lean{Dihedral}, \at{Results/Clauses/AutomorphicForms/MaassForms/ComplementsStatement.lean}{22--27}; statements \mkread}

\paragraph{What was known.}
The first assertion of Theorem~\ref{thm:artin-type}(a) is Conjecture~5a of Fontaine--Mazur \cite{FM95} (the unramified Fontaine--Mazur conjecture, after finite base change) and is open in the literature; the second is Sen's theorem \cite{Sen80} with standard additions.
In Theorem~\ref{thm:artin-type}(b), the strong Artin conjecture, the Artin holomorphy conjecture, and the Riemann hypothesis for Artin $L$-functions are all open in general.
In Theorem~\ref{thm:quarter}, the direction Maass $\Rightarrow$ Artin and the algebraicity of Hecke eigenvalues for $\lambda=\tfrac14$ are open; the converse Artin $\Rightarrow$ Maass is known for dihedral (Hecke, Maass \cite{Maass49}), tetrahedral (Langlands \cite{LanglandsBC}), and octahedral (Tunnell \cite{Tunnell81}) image, and open for even icosahedral image.
Precedents for Proposition~\ref{prop:converse-integral}(a) (integrality forcing $\lambda=\tfrac14$) appear in Sarnak \cite{Sarnak02} and Brumley \cite{Brumley03}.

\begin{keyidea}
On the Galois side, finite inertia at $\ell$ gives uniform root-discriminant bounds across the mod-$\ell^n$ tower, yielding finitely many traces for every determinant-one representation factoring through the same kernel, which forces an open subgroup to act unipotently and then trivially.
On the automorphic side the group of Section~\ref{sec:group} converts a condition at infinity into factorization through a finite quotient. Step~5 explains why even a closed countable set of traces suffices. A continuous trace on a connected group cannot take two distinct values in such a set.
\end{keyidea}

\subsection{The proof in five steps}\label{ss:artin-proof}

\paragraph{Step 1: Finite inertia at $\ell$ implies finite image (Theorem~\ref{thm:artin-type}(a)).}\stepanchor{st:artin-1}%
Let $\rho:G_F\to\GL_{r_0}(\Qbar_\ell)$ be continuous, finitely ramified, with finite inertia image above $\ell$, and let $N_0=\bigcap_{g\in G_\Q}g(\ker\rho)g^{-1}\trianglelefteq G_\Q$ be the normal core of $\ker\rho$ in $G_\Q$.
For any continuous $\rho':G_\Q\to M_m(\Z_\ell)$ with $N_0\le\ker\rho'$, let $K_n$ be the field cut out by $\rho'\bmod\ell^n$.
In general the source bounds the logarithm of the root discriminant of $K_n(\mu_{\ell^n})$ only by $C(n+1)$; when inertia above $\ell$ has finite image, the wild ramification (the action of the pro-$\ell$ wild inertia subgroup) is bounded and so is the root discriminant of $K_n$, uniformly in $n$. By Input~U below there are then finite models for all the $K_n$ with a single constant $\gamma$; this is what the source calls bounded conductor.
This feeds into two unread internal inputs:
\begin{itemize}[nosep]\sloppy
\item \emph{Input U} (\mkstmt): there is a constant $C$ such that for every finite Galois extension $F_1/\Q$, every $P_0\ge C$ larger than all ramified primes, and every $\gamma\ge\max(2,P_0,\log\operatorname{rd}_{F_1})$, there is a finite model with a Frobenius assignment whose values above each prime $p\ge P_0$ are uniformly distributed over the Frobenius class of $p$ in $\Gal(F_1/\Q)$, and which satisfies the fibre estimates with constants $C,P_0,\gamma$ for every permutation action of $\Gal(F_1/\Q)$.
The estimates depend on $F_1$ only through $P_0$ and $\gamma$, not on the degree. This is why Step~1 needs the conductor bound, supplying a single $\gamma$ across the whole tower.
\item \emph{Input T} (\mkstmt). A continuous representation $\rho':G_\Q\to\GL_m(\Z_\ell)$ with bounded conductor in this sense, determinant one and $\ell\nmid m$ has only finitely many Frobenius traces.
\end{itemize}
Chebotarev density and continuity now give a finite set of traces on the whole group for every such representation killing $N_0$.

A finite trace set alone does not exclude an infinite unipotent image. The source therefore works with all matrix coefficients of $\rho$. By its coefficient field lemma one may use a finite extension of $\Ql$. Take the $\Ql$-valued coordinates of these coefficients, extend by zero from $G_F$ and span their right translates. The resulting space $V$ is finite dimensional since $G_F$ has finite index. It is fixed by $N_0$. A stable lattice gives a representation $\sigma:G_\Q\to\GL_m(\Z_\ell)$.

\begin{lemma}
An open subgroup acts unipotently on $V$.
\end{lemma}
\begin{proof}
Put $\delta=\det\sigma$. Apply the trace assertion to $\sigma\oplus\delta^{-1}$ and to $\delta\oplus\delta^{-1}$, adding trivial summands to each to make its dimension prime to $\ell$. Continuity makes both traces constant near the identity. Subtracting the trivial summands gives
\begin{equation}
 \tr\sigma+\delta^{-1}=m+1,\qquad \delta+\delta^{-1}=2.
\end{equation}
Thus $\delta=1$ and $\tr\sigma=m$ on some open subgroup $U$ containing $N_0$. For $u\in U$ the same holds for all powers of $u$, so Newton's identities give characteristic polynomial $(X-1)^m$.

To see that the same basis works for all $u$, let $J$ be the $\Ql$-span of the differences $\sigma(u)-1$. It is closed under multiplication since
\begin{equation}
 (\sigma(u)-1)(\sigma(v)-1)=(\sigma(uv)-1)-(\sigma(u)-1)-(\sigma(v)-1).
\end{equation}
Every element of $J$ and all its positive powers have trace zero, hence every element is nilpotent.

The descending chain $V,JV,J^2V,\ldots$ stabilizes at a space $W=JW$. If $W\ne0$, take a minimal set of generators of $W$ over $\Ql+J$. Express the first generator as a combination of all of them with coefficients in $J$. If its own coefficient is $x$, then $1-x$ is invertible by the finite geometric series. This eliminates the first generator, a contradiction. Thus the chain ends at zero. A basis adapted to this filtration makes all the matrices upper triangular with diagonal one.
\end{proof}

It remains to exclude a nontrivial upper triangular action with diagonal entries one. Its first nonzero superdiagonal would give a nonzero continuous additive character of $U/N_0$. The source excludes such characters by exponentiating a small multiple and applying the same unipotence argument to the induced representation. Thus an open subgroup fixes the coefficient space, so $\ker\rho$ is open. Sen's theorem \cite{Sen80} supplies the local equivalences.
\source{\lean{weightZeroImpliesFiniteImage}, \lean{fewTraces}, \at{Reciprocity/FontaineMazur/Traces/Galois/Main.lean}{21--53}, \lean{inducedKernel}, \at{Reciprocity/FontaineMazur/Traces/Galois/BaseField.lean}{38}, \lean{exists\_level\_linear}, \lean{boundedConductor}, \at{Reciprocity/FontaineMazur/Traces/Galois/BoundedConductor.lean}{27--75}, \lean{exists\_isCoefficients\_ker}, \lean{IsCoefficients.exists\_matrix}, \lean{IsCoefficients.exists\_induced}, \at{Reciprocity/FontaineMazur/Traces/Galois/MatrixCoefficients.lean}{55--100}, \lean{HasFinitelyManyTraces}, \lean{eventually\_trace\_add}, \lean{eventually\_trace}, \lean{exists\_unipotent}, \lean{additive\_eq\_zero}, \lean{isOpen\_ker}, \at{Reciprocity/FontaineMazur/Traces/Galois/UnipotentFiniteImage.lean}{56--236} \mkread; \lean{exists\_finite\_field}, \at{ForMathlib/Lattices/LatticeLemmas.lean}{58}, \lean{UPlus}, \at{Reciprocity/FontaineMazur/Traces/UPlusStatement.lean}{9--16}, \lean{uPlus}, \at{Reciprocity/FontaineMazur/WeightZeroFiniteImage.lean}{7--16}, \lean{Rep.BoundedConductor.finite\_traces}, \at{Reciprocity/FontaineMazur/Traces/Main.lean}{9--16}, \lean{SenTheory.EveryField}, \at{Results/AllFields/SenTheory/Main.lean}{94--119}, \at{Results/AllFields/SenTheory/SenTheorem.lean}{53, 152} \mkstmt}

\paragraph{Step 2: Artin type implies Artin representation on $\GL_n(\A_F)$ (Theorem~\ref{thm:artin-type}(b)).}\stepanchor{st:artin-2}%
The group law used here (\mkstmt) says that a unitary parameter of $L_F$ trivial on every conjugate of the archimedean $\C^\times$ kills the subgroup fixing some finite subset of $\Qbar$. It therefore factors through a finite Galois group. Conversely a connected group maps trivially to a finite group. Apply the correspondence of Section~\ref{sec:group} to irreducible summands and take direct sums.
\source{\lean{Tr.artinType}, \at{Reciprocity/LocalLanglands/Consequences/StrongArtin.lean}{59--82}, \lean{artin\_correspondence\_holds}, \at{Results/Clauses/GaloisRepresentations/Artin/Main.lean}{11--18} \mkread; \lean{Datum.Laws.artin}, \at{Challenge.lean}{9886--9887}, \lean{Galois}, \at{Challenge.lean}{23104--23107}, \lean{Collection.Top.langlandsGroup}, \at{GaussianModel/RankTwo/CombinedTheorems.lean}{31}, \lean{LocalLanglandsTheory.localGlobal}, \at{Reciprocity/LocalLanglands/Compatibility/Statement.lean}{99--110} \mkstmt}

\paragraph{Step 3. The two arguments in rank two.}\stepanchor{st:artin-3}%
For a cuspidal eigenform of Artin type over $F$ the source first obtains a unitary representation of an open subgroup of the group of covers. This representation is trivial on the real flow. Its Frobenius traces are algebraic integers in a fixed number field with all conjugates of modulus at most two (\mkstmt\ for integrality and rationality, \mkread\ for the purity deduction). Only finitely many such integers exist, since the coefficients of their minimal polynomials are bounded.

Call this finite set $D$. The continuous function $\prod_{a\in D}(\tr\rho-a)$ is invariant under the real flow. The equidistribution lemma for such functions implies that its vanishing on the Frobenius classes forces identical vanishing. Trace two is therefore isolated. A unitary matrix of size two with trace two is the identity, so the kernel is open. The quotient by the real flow is compact, so the image is finite. The source's theorem on finite covers (\mkstmt) gives descent to $G_F$.

For classical Maass forms the argument uses transfers from Section~\ref{sec:transfers} and the newform at the least level. This identifies the local factors even at bad primes and the conductor with that least level. The converse uses the existence of Frobenius elements in the theory of covers.
\source{\at{GaussianModel/FiniteCovers/Rigidity/Purity/FrobeniusClasses.lean}{61--68}, \mkread\ for the invariant-function lemma. Cover route assembly: \at{GaussianModel/FiniteCovers/MainTheoremPart03.lean}{9--21}, \at{GaussianModel/FiniteCovers/Assembly/CoverTheorems.lean}{38--45}, \at{GaussianModel/FiniteCovers/Assembly/CuspForms.lean}{35--43}, \at{GaussianModel/FiniteCovers/CuspForms/Classical/Main.lean}{16--27}, \lean{HasClasses.isPure}, \lean{HasClasses.finite\_range}, \at{GaussianModel/FiniteCovers/Rigidity/Main.lean}{31--69}, \lean{NoLegs}, \at{GaussianModel/FiniteCovers/Assembly/Purity/FiniteImage.lean}{21--31}, and transfers route: \at{Results/Clauses/AutomorphicForms/MaassForms/Main.lean}{17--29}, \lean{isArtinOf}, \lean{source}, \lean{converse}, \at{Results/Clauses/AutomorphicForms/MaassForms/Oldforms.lean}{98--248} \mkread; \lean{Plane.hasRules}, \at{GaussianModel/FiniteCovers/IsolatedValues/Main.lean}{24--27}, \lean{FiniteCovers}, \at{GaussianModel/FiniteCovers/Algebraicity/Defs.lean}{6--10}, \lean{Forms.algebraic\_at\_infinity}, \at{GaussianModel/FiniteCovers/CuspForms/Main.lean}{196--211}, \lean{hasWeight\_zero}, \at{GaussianModel/FiniteCovers/Assembly/Eigenvalues.lean}{46}, \lean{finite\_range\_of\_tr}, \lean{eq\_zero\_of\_ae}, \at{GaussianModel/FiniteCovers/Rigidity/Purity/FrobeniusClasses.lean}{36--48, 61--62}, \at{GaussianModel/FiniteCovers/Statement/AlgebraicCovers.lean}{56--57, 71}, \lean{artinAtEveryPrime}, \at{GaussianModel/FiniteCovers/CuspForms/AllPrimes/Main.lean}{66--67}, \lean{fits\_of\_root}, \at{GaussianModel/FiniteCovers/CuspForms/AllPrimes/Compare.lean}{108} \mkstmt}

\paragraph{Step 4: Integrality on the $\lambda=\tfrac14$ eigenspace (Proposition~\ref{prop:converse-integral}(b)).}\stepanchor{st:artin-4}%
Write $b_k(f)=\sqrt{|k|}\,c_k(f)$. The input on newforms gives $b_k(g)$ in a cyclotomic integer ring (\mkstmt). For an oldform take $g_d(z)=d^{-1/2}g(dz)$. Substitution in the Fourier series gives
\begin{equation}
 b_k(g_d)=\begin{cases}b_{k/d}(g)&d\mid k,\\0&d\nmid k.\end{cases}
\end{equation}
The source's decomposition into oldforms (\mkstmt, compare \cite{AL70,Miyake89}) therefore gives a spanning family $g_i$ with coefficients in one ring $R=\Z[\zeta_M]$; we take $M$ divisible by $\varphi(N)$, so that $R$ also contains the values of $\chi$.

If $f=\sum y_i g_i$ is nonzero, the $R$-module $P$ generated by the $b_k(f)$ is nonzero and contained in $\sum_i R y_i$. Since $R$ is Noetherian, $P$ is finitely generated. The Hecke formula gives $\mu_nP\subseteq P$ whenever $T_nf=\mu_nf$. Write the action on a finite generating set as a matrix over $R$. Its monic characteristic polynomial annihilates $P$, hence vanishes at $\mu_n$. This proves integrality.
\source{\lean{isIntegral}, \lean{part}, \lean{s\_integral}, \at{Results/Clauses/AutomorphicForms/MaassForms/IntegralStructure.lean}{54--173}, \lean{algebraic}, \at{Results/Clauses/AutomorphicForms/MaassForms/Corollaries.lean}{7--8} \mkread; \lean{Coefficients.algebraic}, \at{Results/Clauses/AutomorphicForms/MaassForms/Statement.lean}{57} \mkstmt}

\paragraph{Step 5: Closed countable traces force Artin type (Proposition~\ref{prop:converse-integral}(a)).}\stepanchor{st:artin-5}%
Suppose $\psi$ is a unitary isobaric sum on $\GL_n(\A_F)$ whose Satake traces $\sum_j\alpha_\psi(v,j)$ lie in a closed countable set $T\subset\C$ for almost all $v$; the source replaces $T$ by $T\cup\{0\}$ so it is nonempty.
Let $\rho:L_F\to\U(n)$ be the Langlands-group parameter of $\psi$ (Section~\ref{sec:group}), with compact closure $G=\overline{\rho(L_F)}\subset\U(n)$ and normalized Haar measure $\mu_G$.
The proof uses logarithmic Sato--Tate equidistribution (\lean{Joint.Sums.single}, \lean{Distribution.logarithmic}, \at{Challenge.lean}{25417--25425, 25450--25453}, Section~\ref{sec:lifts}; \mkstmt): for every continuous class function $h$ on $G$ (with no normalization required on $\rho$),
\begin{equation}\label{eq:log-st}
\frac{1}{\log x}\sum_{q_v\le x}h\bigl(\rho(\Frob_v)\bigr)\frac{\log q_v}{q_v}\longrightarrow\int_G h\,d\mu_G\qquad(x\to\infty).
\end{equation}
Taking $h(g)=\operatorname{dist}(\tr g,T\cup\{0\})$, we have $h(\rho(\Frob_v))=0$ for almost all $v$, so the logarithmic mean is $0$ and \eqref{eq:log-st} gives
\begin{equation}\label{eq:dist-haar}
\int_G \operatorname{dist}(\tr g,T\cup\{0\})\,d\mu_G(g)=0.
\end{equation}
Since $h\ge0$ is continuous and $\mu_G$ has full support on $G$, $h\equiv0$; since $T\cup\{0\}$ is closed, $\tr\rho(g)\in T\cup\{0\}$ for all $g\in L_F$.

Write $\iota_\infty$ for the homomorphism from $\C^\times$ into $L_F$ at a chosen archimedean place.
For any archimedean place $\tau$ of $F$ (represented by conjugation by $y_0\in L_F$), the continuous map $u\mapsto\tr\rho(y_0^{-1}\iota_\infty(u)y_0)$ sends the connected group $\C^\times$ into the countable, hence totally disconnected, set $T\cup\{0\}$, so it is constant:
\begin{equation}\label{eq:const-trace}
\tr\rho\bigl(y_0^{-1}\iota_\infty(u)y_0\bigr)=\tr\rho(1)=n\qquad\text{for all }u\in\C^\times.
\end{equation}
A unitary matrix of trace $n$ is $I_n$, so $\rho(y_0^{-1}\iota_\infty(u)y_0)=I_n$ for all $u\in\C^\times$; thus $\psi$ is of Artin type.
\source{\lean{mean\_zero}, \lean{trace\_mem}, \lean{artinType}, \lean{converseZero}, \at{Results/AllFields/Rationality/ConverseArtinType.lean}{18--116} \mkread}

\subsection{Worked example and remarks}\label{ss:artin-remarks}

\begin{example}[Level $229$ dihedral $\lambda=\tfrac14$ Maass form]\label{ex:artin}
{\sloppy The repository's explicit witness (\lean{MaassFormsAdelic.Dihedral}, \at{Results/Clauses/AutomorphicForms/MaassForms/ComplementsStatement.lean}{26--27}) is the classical Maass newform \cite{Maass49} of level $N=229$, nebentypus $\chi=(\cdot/229)$, parity $e=0$ ($f(-\bar z)=f(z)$), and eigenvalue $\lambda=\tfrac14$, attached to a cubic class character of $\Q(\sqrt{229})$ (constructed in \at{Results/Clauses/AutomorphicForms/MaassForms/DihedralNewform.lean}{137--141} via \lean{C.ofArtin} on the even two-dimensional $S_3$-representation of $x^3-4x-1$, which has discriminant $229$ and three real roots, so $r(c)=I_2$).
For \emph{every} prime $p$ (including $p=229$, where $a_{229}=1$, matching the Euler factor $(1-229^{-s})^{-1}$ on inertia invariants), $a_p=\#\{x\bmod p:x^3-4x-1\equiv0\}-1$, so $a_p\in\{2,0,-1\}$ for $p\ne229$.
Conversely, Step~5 shows that \emph{any} weight-zero Maass cusp form whose Hecke eigenvalues lie in the closed finite set $T=\{2,0,-1\}$ at almost all $p$ must have $\lambda=\tfrac14$.\par}
\end{example}

\begin{simpler}
Three simplifications are ours (not in the repository).
(1)~Step~5 needs only density of the union of the Frobenius conjugacy classes outside every finite set of places in $G$, not equidistribution: $\{g\in G:\tr g\in T\}$ is closed and contains almost all $\rho(\Frob_v)$, so density gives $\tr(G)\subseteq T$ without \eqref{eq:log-st}--\eqref{eq:dist-haar}.
(2)~For semisimple $\rho$, Step~1 takes three lines once $\tr\rho$ is finite: continuity forces $\tr\rho=r_0$ on an open normal subgroup $U$, so $\rho|_U$ is unipotent and semisimple (by Clifford's theorem: restriction of a semisimple representation to a normal subgroup remains semisimple), hence trivial.
(3)~In Step~1 for general $\rho$, class field theory replaces the additive character argument: a continuous additive character $U\to\Ql$ with finite inertia above $\ell$ is unramified everywhere (inertia at $p\ne\ell$ is finite times pro-$p$ on the abelianization; the image of a compact group in $\Ql$ is contained in some $\ell^{-M}\Z_\ell$, which is torsion-free and pro-$\ell$, so both factors map trivially), hence trivial by finiteness of the class group.
\end{simpler}

\begin{notread}\sloppy
We followed the coefficient argument in Step~1, the final deductions of Steps~2 and 3, the integrality argument and Step~5. We used only the statements of the coefficient field and Sen theorems, Inputs U and T, the group and finite-cover comparison theorems, the newform inputs and logarithmic equidistribution. See the source notes above.
\end{notread}

\setcounter{section}{20}
\section{Cohomology, weights and motives}\label{sec:motives}

Let $X$ be smooth and proper of pure dimension $d$ over a number field $F$. Write $H^i_\ell$ for the \'etale cohomology $H^i_{\text{\normalfont \'et}}(X_{\bar F},\overline{\Q}_\ell)$ and use geometric Frobenius throughout; in this section $\Frob_v$ denotes it. Good reduction means that $X$ extends to a smooth proper model over the local integers. At such a prime away from $\ell$, of residue cardinality $q_v$, the Weil conjectures~\cite{DeligneWeilI,WeilII} put the eigenvalues on $H^i_\ell$ on the circle of radius $q_v^{i/2}$. This accounts for the shift by $i/2$ in passing from the unitary normalization to the geometric one. Two further problems remain. The bad Euler factors must be determined, and if a correspondence cuts out part of $H^i_\ell$, one must recognize that same part as $\ell$ varies.

\begin{theorem}[Cohomology in degree $i$]\label{thm:coh}
Let $b=\dim H^i_\ell$. There is an algebraic isobaric automorphic family $\psi$ of rank $b$ over $F$, unitary after twisting by $|\det|^{i/2}$. It is cuspidal exactly when $H^i_\ell$ is irreducible. Its local parameters match those of the cohomology after Frobenius semisimplification, for all coefficient primes and identifications $\overline{\Q}_\ell\simeq\C$.

At every finite place there is a monic polynomial $Q_v\in\Z[T]$ independent of $\ell$. Away from $\ell$ this is the characteristic polynomial on inertia invariants. At every place of good reduction it is the full good polynomial. The Euler factor is
\begin{equation}
 L_v(s,H^i)=\prod_{Q_v(\alpha)=0}(1-\alpha q_v^{-s})^{-1},
 \qquad |\alpha|^2=q_v^j\quad (0\le j\le i)
\end{equation}
with multiplicities. Here $j$ can depend on $\alpha$.
For $d_v=\deg Q_v$ the reciprocal polynomial in the Euler factor is $T^{d_v}Q_v(1/T)$ evaluated at $T=q_v^{-s}$.

Put $u=s-i/2$. For even $i$ let $m$ count the composition factors isomorphic to $\Q_\ell(-i/2)$ after extending scalars, and put $m=0$ for odd $i$. Geometric Frobenius acts on this Tate factor as $q_v^{i/2}$. Take $C=|D_F|^b\mathrm N\mathfrak f$, with $D_F$ the discriminant and $\mathfrak f$ the Artin conductor ideal, whose local exponent measures the codimension of inertia invariants with an additional term for wild ramification. Let $L_\infty$ be Serre's gamma factor~\cite{SerreLocal} determined by the Hodge--Tate numbers and the signs at real places. Then

\begin{equation}\label{eq:entirecoh}
 \Lambda_i(s)=(u(u-1))^m C^{u/2}L_\infty(s,H^i)L(s,H^i)
\end{equation}
is entire. For a sign $\epsilon_i\in\{1,-1\}$ it satisfies
\begin{equation}
 \Lambda_i(s)=\epsilon_i\Lambda_i(i+1-s),
 \qquad \Lambda_i(s)=0\ \Longrightarrow\ \Re s=(i+1)/2 .
\end{equation}
\end{theorem}
The sign is the product of local constants at the centre, including infinity. The analytic assertions also include order at most one, rapid decay on vertical strips for positive rank, and nonvanishing to the right of the line for the pole-cleared finite product in the sense of analytic continuation. The projective statement and its extension to smooth proper schemes have different names in the source. Neither assumes geometric connectedness.
\source{\lean{hasse\_weil\_smooth\_proper}, \at{Results/Main.lean}{223--232}, \mkread\ for the assembly. \at{Challenge.lean}{24111--24129, 24158--24182, 24242--24276, 24290--24291, 26724--26734, 26872--26882}, \mkstmt.}

\paragraph{Classical input and order of proof.}
Deligne's theory of weights~\cite{WeilII} is the finite-field precedent. Over number fields, for instance, potential automorphy gives meromorphic continuation for regular, odd, essentially self-dual irreducible weakly compatible systems over totally real fields~\cite{BLGGT}. In mixed characteristic Scholze proves weight--monodromy in certain complete intersection cases~\cite{ScholzeICM}. The number-field zero assertion here already includes RH for $\zeta_F$ by taking $X=\operatorname{Spec} F$ and $i=0$.

The import closures of the finite-field purity proof and the eigenvalue estimate in Step~3 contain 784 and 1,315 local files respectively and require no automorphic result. The geometric completion also uses the de Rham and reciprocity inputs of Sections~\ref{sec:autgal} and~\ref{sec:galaut}, transfers and the local correspondence. Neither the category nor its projector theorem is needed for that conclusion.

\begin{keyidea}
Purity at good places is proved first. The cohomology is geometric and pure, so Section~\ref{sec:galaut} supplies $\psi$. Once the local factors and poles are identified, \eqref{eq:entirecoh} is the pole-cleared completed function of the unitary twist at $u$. Its zero line then follows from the automorphic one.

Weights work in two directions. At a bad prime a bound on inertia invariants of a tensor square controls the length of every monodromy string. At a good prime the different absolute values of Frobenius in different degrees let one separate a single alternating trace into all its constituent traces.
\end{keyidea}

\subsection{From finite fields to the completed function}

\paragraph{Step 1. Prove purity before applying reciprocity.}\stepanchor{st:mot-1}%
For a smooth proper variety $Y/\F_q$ the finite-field argument produces multisets $A_j$ of algebraic integers of absolute value $q^{j/2}$ in every complex embedding with
\begin{equation}
 \#Y(\F_{q^a})=\sum_{j=0}^{2d}(-1)^j\sum_{\lambda\in A_j}\lambda^a
 \quad(a\ge1),\qquad d=\dim Y .
\end{equation}
We interpret the Frobenius calculation for exponential sums as a $p$-adic cohomological argument (compare \at{Motives/WeilConjectures/Dwork/FrobeniusEigenvalues.lean}{135}). Coupling successive copies of a sum by bilinear terms turns one summation at a time into a finite Fourier transform. Plancherel gives the square-root estimate at each such step. Taking roots removes the fixed loss at the ends of the chain. This gives the point-count input.

\source{\at{Motives/WeilConjectures/ExponentialSums/Weights.lean}{14--32, 134--200}, \mkread\ for the Fourier estimate and its use. \lean{zetaRiemann}, \at{Reciprocity/AllWeights/EtaleCohomology/DelignePurity/ZetaRiemannHypothesis.lean}{14--48}, \mkread\ for the assembly.}

The alternating trace alone permits cancellation between adjacent degrees. To pass to individual \'etale groups the projective argument first uses hyperplane sections to bound an eigenvalue in degree $i$ by $q^{(i+1)/2}$. The induction chooses a smooth hyperplane section whose point count is close to its mean over a suitable finite extension. \par Apply this same geometric bound to a power of the variety. The K\"unneth formula identifies the cohomology of a product with the graded tensor product and places $\lambda^a$ in degree $ai$ on the product of $a=2^k$ copies. It follows that
\begin{equation}
 |\lambda|^a\le q^{(ai+1)/2},\qquad |\lambda|\le q^{i/2+1/(2a)}.
\end{equation}
Letting $a$ tend to infinity removes the loss of $\sqrt q$.

Poincar\'e duality pairs $\lambda$ with $q^d/\lambda$ in degree $2d-i$ and gives the lower bound. Different degrees are now disjoint and the point counts identify the good polynomials. For smooth proper $X$ the source constructs a cohomological retraction from a smooth projective modification, using Chow's lemma and resolution of singularities in characteristic zero~\cite{Hironaka64}, of which the source has its own proof. The resulting maps into and out of projective cohomology compose to the identity on $H^i_\ell(X)$. Thus purity passes to this direct summand.
\source{\at{Reciprocity/AllWeights/EtaleCohomology/DelignePurity/InductionStep.lean}{28--119} and \at{Reciprocity/AllWeights/EtaleCohomology/DelignePurity/TensorPower.lean}{19--68}, \mkread\ for the induction and squaring, with the estimate for one section as an input. \at{Results/Clauses/EtaleCohomology/SmoothProper/Main.lean}{28--38}, \mkread\ for the retraction's use. Resolution: \at{AlgebraicGeometry/Resolution/MainTheorem.lean}{69--77}, \mkstmt.}

\paragraph{A second cohomology, inside the model.}
The model of Section~\ref{sec:model} has a cohomology theory of its own for smooth projective varieties $V$ over $\Q$, with complex coefficients. It satisfies Poincar\'e duality, the K\"unneth formula and the hard Lefschetz theorem.
The group $Z$ of the model acts on it. With $X(z)$ as in Section~\ref{sec:model}, an element $z\in Z$ acts on the cohomology in degree $j$ as $X(z)^{j/2}$ times a unitary operator. For almost all primes $p$, suitable elements with $X(z)=p$ count the points of $V$ over the extensions of $\F_p$, as Frobenius does.
So the model gives a second proof of the bound of Step~1 at almost all primes. The stabilizer in $Z$ of an infinite place is the Weil group of $\R$. Its elements $z\in\C^\times$ act on a class of type $(a,b)$ through $z^a\bar z^{\,b}$, as Hodge theory predicts.

The source uses this theory to see the cohomology of varieties as representations of the group of Section~\ref{sec:group}. In this way it obtains the Gamma factors of their $L$-functions and the sign $\pm1$ in the functional equations.
The theory also has a statement which the source calls \lean{Tate}: the classes of even degree that are fixed by all $z$ with $X(z)=1$ are combinations of classes of fixed cycles. These are cycles of the model, not algebraic cycles on $V$, so this is not the Tate conjecture.
\source{\lean{GaussianVarieties.holds}, \at{GaussianModel/Varieties/Main.lean}{9}; the axioms and \lean{Tate}, \at{GaussianModel/Varieties/Statement/WeilCohomology.lean}{25--50, 101--123}; \lean{FrobeniusCountsPoints}, \at{GaussianModel/Varieties/Statement.lean}{11--20}; infinite places, \at{GaussianModel/Arakelov/Statement/Hodge.lean}{45--60}, \at{GaussianModel/Arakelov/Hodge/Main.lean}{7--9}; the sign, \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/RootNumber/CohomologySignStatement.lean}{9--13}; assembly \mkread, the rest \mkstmt}

\paragraph{Step 2. Which local factors have been recovered?}\stepanchor{st:mot-2}%
At $v\nmid\ell$ one wants $\det(1-T\Frob_v\mid (H^i_\ell)^{I_v})$, where $I_v$ is inertia. On the Weil--Deligne side this means taking the finite inertia invariants in $\ker N$, where $N$ is the nilpotent monodromy operator describing the unipotent part of inertia. Invariants need not commute with global semisimplification. Agreement of almost all polynomials therefore leaves a genuine problem. We must distinguish the traces that survive semisimplification from the action of monodromy on the original space.

\begin{theorem}[One representation, \lean{HasseWeilWithTrueFactors}]\label{thm:onecoh}
Suppose $\rho$ is a continuous $\ell$-adic representation of $G_F$ with Frobenius polynomials over a number field off a finite set, unramified there, with integral coefficients and all roots of absolute value $q_v^{w/2}$ in every embedding, $w\ge0$ integral. Use the true inertia-invariant factors at all $v\nmid\ell$, shifted by $w/2$. With suitable factors at $\ell$, gamma factors, a positive integral conductor and a pole factor $(u(u-1))^m$, the completion $\xi$ is entire and
\begin{equation}
 \xi(u)=\epsilon\overline{\xi(1-\bar u)},\qquad
 |\epsilon|=1,\qquad \xi(u)=0\ \Longrightarrow\ \Re u=1/2.
\end{equation}
\end{theorem}
The extra finite factors have the form $(1-\beta\ell^{-u})^{-1}$, $|\beta|\le1$. The real gamma shifts are $k/2$ with $0\le k\le w+2$ and $k\equiv w\bmod2$. This assertion leaves the local identification above $\ell$ open. Its proof induces to $\Q$ and tracks the action on inertia invariants under induction.
\source{\lean{HasseWeilWithTrueFactors}, \at{Challenge.lean}{7688--7718}, \mkstmt. \at{Reciprocity/FontaineMazur/Automorphy/HasseWeil/EulerFactors/Parameter.lean}{105--132} and \at{Reciprocity/FontaineMazur/Automorphy/HasseWeil/EulerFactors/Main.lean}{70--113}, \mkread\ for the induction and trace comparison.}

\paragraph{The geometric argument.}\stepanchor{st:mot-geom}%
For the projective case of Theorem~\ref{thm:coh}, choose a model of $F$, that is, an isomorphic number field $k$ inside the fixed algebraic closure of $\Q$. The source first proves the result over $k$. Its input \lean{Etale.independenceAtEveryPlace} permits a common description at the bad places. The theorem \lean{serreFactorsAreAutomorphic} compares the Serre factors with those of the automorphic sum. Weight--monodromy enters just where one needs $j\le i$ for the roots on inertia invariants.
\source{\at{Results/Clauses/LFunctions/Varieties/Main.lean}{11--15}, \at{Results/Clauses/LFunctions/Varieties/Assembly.lean}{55--58, 85--93}, \mkread\ for the calls.}

The proof of \lean{hasseWeilSerre} transports the common factors and the automorphic family back to $F$. It chooses a realization at two to fix the family, then applies the same comparison to every coefficient prime. A family here is the list of local parameters of one global isobaric sum. Exact compatibility uses the pure geometric case of reciprocity. Geometric means unramified almost everywhere and de Rham above the coefficient prime. For smooth proper varieties the retraction of Step~1 enters the separate extension of the theorem.
\source{\at{Results/Clauses/NumberFields/HasseWeilTransport/VarietiesSatoTate.lean}{37--87, 132--133}, \at{Results/Clauses/NumberFields/HasseWeilTransport/Assembly.lean}{72--119} and \at{Results/Clauses/EtaleCohomology/SmoothProper/LFunctionMain.lean}{9--11}, \mkread\ for the assembly.}

The trivial summand in unitary normalization occurs $m$ times. Its poles account for $(u(u-1))^m$. The root number and zero theorem enter through the Langlands group of Sections~\ref{sec:group} and~\ref{sec:lifts}. Since the finite Euler polynomials are real, conjugation of the function amounts to conjugation of its argument. This removes the conjugation in the functional equation and yields the reflection about $(i+1)/2$.
\source{\at{Results/Clauses/LFunctions/Varieties/SignAndGrowth.lean}{27--28}, \at{Results/Clauses/LFunctions/SerreFactors/Main.lean}{10--12}, \mkstmt.}

\begin{example}
For an elliptic curve with split multiplicative reduction at $v$, the two-dimensional parameter in degree one has $N\ne0$. Its kernel is one-dimensional and Frobenius acts there by one. Thus $Q_v(T)=T-1$ and $L_v(s)=(1-q_v^{-s})^{-1}$. The surviving root has weight zero, although the good roots have weight one. Forgetting $N$ would give a factor of the wrong degree.
\end{example}

\subsection{The bad primes and the tensor square}

\begin{theorem}[Weight--monodromy, \lean{Proper.WeightMonodromy}]\label{thm:cohwm}
Let $K$ be a finite extension of $\Q_p$ and $X/K$ smooth proper of pure dimension $d$. For $\ell\ne p$ the local representation on $H^i_\ell$ is pure in the monodromy sense. On the $j$-th graded piece of the monodromy filtration centred at zero, Frobenius has weight $i+j$. The filtration $M$ is characterized by $NM_j\subset M_{j-2}$ and isomorphisms $N^j$ from graded piece $j$ to graded piece $-j$ for $j\ge0$ on the underlying spaces. For $\ell=p$ the source gives the corresponding purity assertion for the $p$-adic period construction and potential semistability, meaning semistability after a finite extension of $K$.
\end{theorem}
\source{\lean{weight\_monodromy\_theorem}, \at{Results/Main.lean}{203--206}, \at{Challenge.lean}{9665--9669, 26088--26111}, \mkstmt.}

\paragraph{Step 3. Make an invariant out of a long string.}\stepanchor{st:mot-3}%
The important arithmetic input is an upper bound on Frobenius eigenvalues on inertia invariants for irreducible arithmetic representations over $\Q$ away from the coefficient prime. In weight $w$ the eigenvalue $\lambda$ is an algebraic integer and $|\lambda|^2\le q^w$ in every complex embedding. The reduction to local monodromy also gives the corresponding estimate on vectors fixed by an open subgroup of inertia with the appropriate power of Frobenius. This estimate is the extra input in the number-field argument.
\source{\lean{EigenvalueBound}, \at{Reciprocity/FontaineMazur/Local/Monodromy/Defs.lean}{7--13}, \at{Reciprocity/FontaineMazur/Local/Monodromy/Induction.lean}{160--163}, \mkstmt.}

Let $\Phi$ be geometric Frobenius. If $\Phi v=\lambda v$, $N^{a+1}v=0$ and $N^av\ne0$, the vector $v$ need not itself be invariant. The squaring lemma (Lemma~\ref{lem:squaring}) produces in the kernel of monodromy on the tensor square a nonzero eigenvector with eigenvalue $q^{-a}\lambda^2$. Explicitly the vector is
\begin{equation}
 \sum_{i=0}^a(-1)^iN^iv\otimes N^{a-i}v .
\end{equation}
Adjacent terms cancel after applying $N\otimes1+1\otimes N$, and the terms are independent since the nonzero vectors of the string form a Jordan chain. The estimate in weight $2w$ now yields $|\lambda|^2\le q^{w+a}$. This is the bound used in Section~\ref{sec:autgal}. The twisted dual supplies the opposite inequality on the dual strings. Deligne's linear algebra~\cite[\S1.8]{WeilII} gives purity.

\source{\lean{exists\_square}, \at{Reciprocity/FontaineMazur/Local/Monodromy/Deligne.lean}{77--97}, \lean{Setting.upper}, \at{Reciprocity/FontaineMazur/Local/Monodromy/Purity.lean}{75--121}, \mkread. \at{Reciprocity/FontaineMazur/Automorphy/CMFields/FinitePlaces/AwayFromEll.lean}{63--85}, \mkread\ for the use of the estimate.}

For projective varieties over $p$-adic fields and $\ell\ne p$, local constancy in families identifies the local cohomology with that of a number-field example at a completion. The case $\ell=p$ has a separate period argument. The retraction of Step~1 extends the conclusions to the proper case.
\source{\at{Challenge.lean}{26094--26101}, \mkstmt. \at{Reciprocity/AllWeights/EtaleCohomology/WeightMonodromy/PadicFields.lean}{13--21} and \at{Results/Clauses/EtaleCohomology/SmoothProper/Main.lean}{35--38}, \mkread\ for these reductions.}

\subsection{Which category of motives?}\label{ss:mot-category}

\begin{definition}
For a coefficient field $E$ of characteristic zero, a homological motive here is a triple $(X,e,m)$ with $X$ smooth projective, $m\in\Z$, and $e$ an idempotent family acting on total cohomology. A \emph{single} finite $E$-linear combination of algebraic correspondences must realize $e$ at every coefficient place. A correspondence given by maps $X\xleftarrow{a}Z\xrightarrow{b}Y$ acts by $b_*a^*$, pullback along $a$ followed by the cohomological pushforward along $b$. Morphisms are families realized by correspondences of the appropriate degree, composed on both sides with the projectors.
\end{definition}
Thus equality is tested on cohomological actions. The twist index $m$ uses the inverse cyclotomic character to the power $m$, increasing weight by $2m$. The name \lean{Motive} has three other uses. The foundations use an irreducible piece of a system after change of coefficients. The model's cohomology file pairs a variety with a correspondence class. The structure \lean{ShtukaTheory.Positive.Motive} in Section~\ref{sec:abvar} uses a $2$-adic algebra. None of these three definitions specifies the category just described.
\source{\at{Challenge.lean}{15927--15931, 28596--28604}, \at{GaussianModel/Cohomology/Statement.lean}{210--215}, \mkstmt.}
\source{\lean{Chow.Motive}, \at{Challenge.lean}{25988--26008, 26033--26050}, \mkstmt.}

\paragraph{Step 4. Separate an alternating trace.}\stepanchor{st:mot-4}%
Begin with one correspondence $c$ with integral coefficients. At a good place where it extends, its Lefschetz number after composition with a high Frobenius power is an integer $N(r)$ independent of $\ell$. For the classical high-power trace formula compare Varshavsky~\cite{VarshavskyTrace}. One has
\begin{equation}
 N(r)=\sum_i(-1)^i\tr(c\Frob_v^r\mid H^i_\ell).
\end{equation}

The device is the finite-field separation of weights familiar from Katz--Messing~\cite{KM74}. The characteristic polynomials $P_i$ of Frobenius in different degrees are pairwise coprime over $\Q$ by Step~1. Suppose the trace identity holds for $r\ge r_0$. By the Chinese remainder theorem choose a polynomial congruent to one modulo $P_i$ and to zero modulo all the others and modulo $T^{r_0}$. The last condition is possible since every $P_j(0)$ is nonzero.

Applied to Frobenius it projects onto degree $i$, by Cayley--Hamilton, even in the presence of Jordan blocks. Taking the corresponding rational combination of shifts of $N(r)$ recovers the individual trace up to sign. Only known traces occur, even when the desired exponent is zero.

For a correspondence with coefficients in $E$ extend the resulting trace identity by $E$-linearity, using a common threshold for the finitely many integral correspondences involved. For an idempotent commuting with Frobenius these traces are the power sums on the image. Newton's identities recover its polynomial over $E$.

There is a small uniformity issue. The threshold $r_0$ may depend on $\ell$. Fix a reference prime and compare its answer with the answer at any other prime, choosing the larger threshold. Both are now computed from the same rational combination of the same intersection numbers with their prescribed coefficients. The reference answer is independent of the threshold since it equals the trace.
\source{\at{Results/Clauses/Motives/Projectors/Steps.lean}{24--50}, \mkstmt. \lean{Separate.exists\_value}, \at{Results/Clauses/Motives/Projectors/WeightSeparation.lean}{14--52, 74--108}, \mkread\ for the polynomial proof.}

\paragraph{Step 5. Apply reciprocity by weight.}\stepanchor{st:mot-5}%
K\"unneth gives the tensor product, with the sign $(-1)^{ij}$ on interchanging degrees $i,j$. Duality supplies evaluation and coevaluation. The resulting category is $E$-linear, idempotent complete, symmetric monoidal and rigid for any coefficient field $E$ of characteristic zero. Here the morphisms are defined through the $\ell$-adic realisations at the coefficient places of $E$, which are embeddings of $E$ into an algebraic closure of $\Q_\ell$. A field larger than the continuum has no such place; for it every motive is a zero object and these clauses hold vacuously. The assertion has content exactly when $E$ embeds in some algebraic closure of $\Q_\ell$, for instance when $E$ is a number field, the case of the reciprocity clause below. That is, idempotents split, the tensor product has coherent associativity and symmetry maps, and every object has a dual.

Now take the base and coefficient fields to be number fields. For a fixed embedding $E\hookrightarrow\C$ the source assigns a unique finitely supported family of isobaric sums indexed by weight to each motive, compatibly with sums, tensor products, duals and twists. Existence uses the pure pieces above. Uniqueness follows from the good factors by strong multiplicity one~\cite{JS,JS2}.

Applying a polynomial in a particular Frobenius to separate traces in Step~4 does not construct algebraic K\"unneth projectors over $F$, correspondences isolating each individual degree. Nor does the category assertion settle the standard conjectures~\cite{Grothendieck}.
\source{\at{Challenge.lean}{26418--26433}, \mkstmt. \at{Results/Clauses/Motives/Projectors/Main.lean}{14--16} and \at{Results/AllFields/TensorMotives/AutomorphicSide.lean}{42--82}, \mkread\ for the uniqueness argument. \at{Results/AllFields/TensorMotives/Main.lean}{23--37}, \mkread\ for the assembly.}

Three distinctions matter. Counting Tate composition factors does not identify them with algebraic cycles. The assertion of Frobenius semisimplicity for globally semisimple representations does not prove global semisimplicity of every $H^i_\ell$. Finally, numerical triviality of a correspondence operator at one coefficient place gives numerical triviality and \emph{nilpotence} at the others in the lifting statement. Standard conjecture D identifies numerical and homological equivalence and would require vanishing.
\source{\at{Challenge.lean}{25637, 25898--25904}, \mkstmt.}

\subsection{How the assertions fit together}

\paragraph{Purity and RH.}\stepanchor{st:mot-purity}%
We switch to arithmetic Frobenius for the integral representation theorem used in Section~\ref{sec:section}. Let $\rho$ be a continuous $\ell$-adic representation of $G_F$ unramified almost everywhere. Assume that on a set of places of density one the Frobenius traces are rational integers bounded in absolute value by $Cq_v^\theta$ for some $\theta$.

The irreducible composition factors have nonnegative integral weights. The conclusion on their Frobenius roots holds at every place above a rational prime $p\ne\ell$ unramified in $F$ at which $\rho$ is unramified at all places above $p$. In positive rank the least possible exponent $\theta$ is half the greatest weight.

For the piece of weight $w$, write $u=s-w/2$. The asserted Riemann hypothesis for the specified partial function with its pole cleared says that its zeros in $\Re s>w/2$ lie on $\Re s=(w+1)/2$, or $\Re u=1/2$. For the whole representation the analogous assertion uses the top weight. There are also results on coefficients, continuation and the functional equation.
\source{\at{Challenge.lean}{18452--18455, 18501--18507, 18558--18597, 18669--18678}, \mkstmt.}

The remaining clauses give the separate one-representation theorem of Step~2, the theorem for pure geometric representations, a functional equation and purity, and comparison of definitions of adic representations. The weight--monodromy headline combines the smooth proper theorem with geometric and arithmetic versions at every prime and descent over number fields.

\paragraph{Cohomology and motives.}
The smooth proper headline includes the projective theorem, the assertion for projectors, the correspondence ring and tensor category, good reduction and passage to proper varieties, twists and their subquotients, the finite-type results and stability of the variety condition under base extension. Finally \lean{riemannForMotives} simply joins the purity, Galois-to-automorphic and smooth proper theorems.
\source{\at{Results/Main.lean}{146--150, 203--206, 223--232, 289}, \mkread\ for the grouping.}

\begin{simpler}
For Theorem~\ref{thm:coh} alone one can omit the category and projectors in Steps~4 and~5. For an exposition starting from the classical Weil conjectures one may omit the exponential-sum proof in Step~1. The estimate on inertia invariants in Step~3 and the comparison at bad places remain necessary.
\end{simpler}
\begin{notread}
We have not reconstructed the $p$-adic cohomology of exponential sums, the proof of \lean{EigenvalueBound}, the local constancy and $p$-adic comparison theorems, or the cycle-theoretic construction of the category. We take the trace formula, K\"unneth, duality, the projective retraction, \lean{IntegralRep.Main}, \lean{pureMotives}, the full transport and Serre factor comparisons and the extensions to proper and finite-type schemes as inputs.
\end{notread}

\setcounter{section}{21}
\section{Abelian varieties and the shtuka of a representation}\label{sec:abvar}

An abelian variety is a geometrically connected smooth projective algebraic group. Its Tate module $T_\ell(A)=\varprojlim_j A[\ell^j](\bar F)$ consists of compatible torsion points under multiplication by $\ell$. An isogeny is a surjective homomorphism with finite kernel. There are two questions here. Given an abelian variety $A/F$, what does the correspondence say about $L(A,s)$? Conversely, given a representation of $G_F$ with the numerical properties of a Tate module, where could the abelian variety come from? The first question concerns degree one in Section~\ref{sec:motives}. The second is a realization problem and is the reason for introducing another kind of shtuka.

\begin{theorem}[Degree one]\label{thm:abvarL}
Let $A$ be an abelian variety of dimension $g$ over a number field $F$. There is an isobaric sum of rank $2g$ matching the finite Euler factors of $A$ at every place. Let $\mathfrak f_A$ be the conductor, $D_F$ the absolute discriminant and $Q_A=N\mathfrak f_A\,|D_F|^{2g}$. In the normalization
\begin{equation}
 \Lambda(A,s)=\GammaC(s)^{g[F:\Q]}L(A,s),\qquad
 \GammaC(s)=2(2\pi)^{-s}\Gamma(s),
\end{equation}
the completion is entire and satisfies
\begin{equation}
 \Lambda(A,s)=\epsilon_A Q_A^{1-s}\Lambda(A,2-s),\qquad
 \epsilon_A=\pm1,\qquad \Lambda(A,s)=0\ \Longrightarrow\ \Re s=1 .
\end{equation}
\end{theorem}
The Euler product in the assertion is specified initially for $\Re s>3/2$. The statement concerns the degree-one function. The zeta function of the variety also involves other cohomological degrees.

\source{\lean{HasseWeil}, \lean{EveryPlace}, \at{Challenge.lean}{29356--29361, 29384--29385}, \mkstmt. \lean{weights\_zero\_one\_iff\_abelian\_varieties}, \at{Results/Main.lean}{211--221}, \mkread\ for the projections.}

\paragraph{The converse and its normalizations.}
Use the covariant rational Tate module $V_\ell(A)=T_\ell(A)\otimes\Ql$ and \emph{arithmetic} Frobenius on it. With algebraically closed coefficients $H^1_\ell(A)$ is the scalar extension of its dual. For a simple $A$ choose an embedding $\iota$ of the centre of $\End_F(A)\otimes\Q$ into $\overline{\Q}_\ell$. The corresponding simultaneous eigenspace of the centre in $V_\ell(A)\otimes\overline{\Q}_\ell$ is a sum of $d$ copies of one irreducible representation. Call this representation a constituent of the pair $(A,\iota)$. Here $d$ is the Schur index of the division algebra $\End_F(A)\otimes\Q$ over its centre. Its dimension over the centre is $d^2$.

\begin{theorem}[Weight one]\label{thm:wtone}
Let $\ell$ be any prime. A continuous $\overline{\Q}_\ell$-representation of $G_F$ is a finite sum of such constituents if and only if it is semisimple and, at almost every place, is unramified with Frobenius polynomial defined over the integers of one number field $E$ via a fixed embedding $E\hookrightarrow\overline{\Q}_\ell$, all of whose roots under every complex embedding have absolute value $\sqrt{q_v}$. The multiset of pairs is unique up to isogeny.
\end{theorem}
There is \emph{no hypothesis at the places above $\ell$} in this criterion. In particular the de Rham property is a conclusion of the argument. The purity condition concerns all complex conjugates of the roots. Dropping it would allow finite-image summands.
\source{\at{Challenge.lean}{19116--19131, 19167--19183, 19287--19302}, \mkstmt.}

\paragraph{What the weights zero and one mean.}
Use the convention in which the cyclotomic character $\chi_{\rm cyc}$ has Hodge--Tate weight $-1$. For irreducible $t$, being a constituent of a pair is equivalent to $t^\vee$ being geometric, pure of weight one, with Hodge--Tate weights in $\{0,1\}$ at every embedding. Equivalently $t^\vee$ occurs as a subquotient of $H^1$ of a simple abelian variety, or of $H^1$ of a smooth projective variety. Here geometric means unramified almost everywhere and de Rham at the places above $\ell$.

If $r$ is irreducible and geometric with those Hodge--Tate weights, but purity is not imposed, the alternatives are finite image of $r$, finite image of $\chi_{\rm cyc}r$, or $r$ dual to a constituent of a pair. Compare the formulation of Fontaine--Mazur~\cite{FM95}.
\source{\at{Challenge.lean}{24564--24568, 29367--29370, 33872--33875}, \mkstmt.}

\paragraph{How to read off the factors of $L(A,s)$.}
For a simple $A$ write $E_A$ for the centre just described. Each complex embedding $\psi$ of $E_A$ gives a pair and hence a unitary cusp form $\pi_\psi$ of rank $n$ with infinitesimal parameters in $\{-1/2,1/2\}$. The correspondence is bijective up to isogeny on one side and equality of almost all Satake systems on the other. The comparison of the two definitions of forms in the source preserves rank, weights and matching. At every finite place the local factors agree in the product
\begin{equation}
 L(A,s)=\prod_{\psi:E_A\hookrightarrow\C}L(s-1/2,\pi_\psi)^d,
 \qquad 2g=nd[E_A:\Q].
\end{equation}
The exponent $d$ counts the copies in each central eigenspace. Products of simple factors give the general case.

The field generated by the almost-everywhere traces $\sqrt{q_v}\sum_j\alpha_{\pi_\psi}(v,j)$ is $\psi(E_A)$, totally real or CM. Conjugating $\psi$ gives the contragredient. The corresponding Lie dimension at $\tau:F\hookrightarrow\C$, the dimension of the $\psi$-eigenspace in $\operatorname{Lie}(A)\otimes_{F,\tau}\C$, is $d$ times the multiplicity of $-1/2$ there. One has $d\mid n$, and $2d\mid n$ if $F$ has a real place.
\source{\at{Challenge.lean}{19306--19311, 19316--19337, 24504--24506, 29363--29364, 29384--29385}, \mkstmt.}

\begin{example}
Let $A$ be $y^2=x^3-x$ over $\Q$. Counting points gives $a_p=p+1-\#A(\F_p)$ equal to $-2,6,2,-10$ for $p=5,13,17,29$, respectively. Thus at five the reciprocal Euler polynomial is $1+2T+5T^2$. Over $\Q$ the endomorphism algebra is $\Q$, and we have one pair of rank two with $d=1$. Over $\Q(i)$ the endomorphism $(x,y)\mapsto(-x,iy)$ is defined, giving two pairs of rank one. At a prime over five the two factors have roots in the Frobenius convention $-1\pm2i$. Their product restores the degree-two polynomial. The same representation $V_2(A)$ is an example of Theorem~\ref{thm:abB} below with no finite-image part and one copy.
\end{example}

\paragraph{Classical results and logical order.}
Faltings's theorems~\cite{Faltings83} give semisimplicity and identify morphisms of abelian varieties up to isogeny after tensoring with $\Ql$ with equivariant maps of Tate modules. The assembly uses \lean{PeriodTheorem.faltings} both for the classification and for the assertions at every place (\at{Results/Main.lean}{211--221}). These results give control once the varieties exist. The bound of Masser and W\"ustholz~\cite{MW93} for isogenies plays a similar part in Step~4. We take all these results as inputs, but two of the source's proofs differ from what a reader might expect.

\emph{Faltings's theorems and the isogeny bound.} The source obtains both from one theorem on periods, in the spirit of~\cite{MW93}.
We state it for a complex abelian variety with period lattice $\Lambda$ and a principal polarization, given by a unimodular alternating form $E$ on $\Lambda$. Let $\theta$ be its theta function, normalized so that its values at torsion points are algebraic integers. Let $k$ be a number field that contains the values at the points of order two, which are not all zero, and let $\eta\ge0$ be such that $e^\eta$ bounds $|\theta|$ everywhere and all conjugates of the values at torsion points.

Let $L\subset2\Lambda$ be a sublattice of finite index that is stable under the action of $\operatorname{Aut}(\C/k)$ on torsion points. Such sublattices correspond to abelian varieties isogenous to the given one.
Let $\omega\ne0$ be in $L$, and let $W$ be the smallest complex subspace that contains $\omega$ and in which $W\cap\Lambda$ is a full lattice. Write $L^\sharp$ for the set of $v$ with $E(v,L)\subset\Z$. On $L^\sharp$ the form $E$ takes rational values, whose denominators can grow with the index of $L$. The theorem bounds these denominators on $W$: there is a positive integer $\delta$ with
\begin{equation}\label{eq:period-delta}
 \delta\le\bigl([k:\Q]+\eta+|\omega|_E^2+2\bigr)^c,\qquad \delta\,E(w,w')\in\Z\quad\text{for }w,w'\in W\cap L^\sharp .
\end{equation}
Here $|\omega|_E$ is the norm that the polarization defines, and $c$ depends only on the dimension.
So a short period controls all the isogenous varieties at once. Further lemmas, which compare $\eta$ with the height and pass to finite extensions of $k$, turn \eqref{eq:period-delta} into the isogeny bound and into Faltings's theorems.

\emph{The height of a canonical lift.} Step~3 needs a bound $p^\epsilon$ for these heights. The source deduces it from an inequality for all points of a Siegel modular variety. Fix the dimension $g$ and a level $M$ divisible by a certain integer that depends on $g$. For a principally polarized abelian variety over $\C$, let $k$ be a number field that contains its theta constants, up to a common factor, and the root of unity $e^{2\pi i/(8M^2)}$. Then the logarithmic height $h$ of the theta constants, normalized to be independent of $k$, satisfies
\begin{equation}\label{eq:theta-height}
 h\ \le\ A\Bigl((1+\log[k:\Q])^A+\frac{\log|D_k|}{[k:\Q]}\Bigr),
\end{equation}
where $D_k$ is the discriminant of $k$ and $A$ depends only on $g$ and $M$.
A canonical lift has complex multiplication, which controls the degree and the discriminant of the field of its theta constants.

The inequality \eqref{eq:theta-height} deserves attention. It bounds the height by the degree and the normalized discriminant of the field, uniformly and with no exceptional points. For $g=1$ it resembles a weak form of Szpiro's conjecture on elliptic curves, with an unspecified exponent in place of $6+\varepsilon$, but we do not derive an equivalence. We know no proof of such an inequality in the literature.

The source deduces it from an inequality of Vojta's type, which bounds heights of points on varieties over all number fields outside an exceptional set. An inequality of $abc$ type for sums of many terms is derived from the same one. The source's two forms of the $abc$ conjecture over $\Q$ are proved along a parallel branch, and we found no use of them in the proof of \eqref{eq:theta-height}.
Both branches use a model of their own and not the model of Section~\ref{sec:model}. The starting point of this model is again a crossing theorem of the kind of Theorem~\ref{thm:crossing}: for blocks of $N$ bits, a small multiple of the function that is $1$ when $x_0=x_2$ and $x_1=x_3$, and $0$ otherwise, is not close modulo $1$ to a sum of few planar terms.
\source{\at{Motives/AbelianVarieties/ClassicalResults/AbelianVarieties/PeriodTheorem/Main.lean}{39--45} and \lean{PeriodTheoremStatement}, \at{ZilberPink/MumfordTateComplexity/PeriodStatements.lean}{134--140}, \mkstmt. \at{Motives/AbelianVarieties/ClassicalResults/Assembly/MainTheorems/OfVojtaInequality.lean}{8}, \mkread\ for the assembly. \eqref{eq:theta-height}: \lean{SzAt}, \at{Motives/AbelianVarieties/ClassicalResults/Heights/CanonicalLifts/Defs.lean}{41--42}, proved from \lean{GaussLog} in \at{Motives/AbelianVarieties/ClassicalResults/Heights/CanonicalLifts/ThetaConstantHeight.lean}{41--68}; the general inequality, \lean{framesTower}, \at{AbcConjecture/NumberFields/AlgebraicPoints/Main.lean}{22--29}; the parallel branch, \lean{abcQEff}, \lean{abcQTower}, \at{AbcConjecture/NumberFields/Effective/Main.lean}{31, 38}; the crossing theorem, \lean{NoRingIdentity}, \at{AbcConjecture/Foundations/Statement/RingIdentity.lean}{11--30}, and the model, \at{AbcConjecture/Foundations/Models/FiltrationModel.lean}{50--65}, \mkstmt. The comparison with Szpiro's conjecture is ours, \mkinf}

For orientation, Honda--Tate theory classifies simple isogeny classes over finite fields \cite{HondaTate}. Deligne's description of ordinary abelian varieties by integral modules and Howe's analysis of polarizations~\cite{DelOrd,Tate66,Howe95} explain the local target in Step~3. An ordinary abelian variety of dimension $g$ in characteristic $p$ has $p^g$ geometric points killed by $p$. Its canonical lift is the distinguished lift of Serre--Tate theory \cite{KatzST} with split connected--\'etale sequence of the $p$-divisible group. The integral modules over a finite field of size $q$ have Frobenius and Verschiebung operators satisfying $FV=VF=q$. A polarization is an isogeny to the dual arising from an ample line bundle. Global modularity theorems such as those of Khare--Wintenberger and Kisin~\cite{KW,Kisin09FF} concern more restricted two-dimensional situations. Theorem~\ref{thm:wtone} ranges over all dimensions and number fields and assumes no oddness.

\begin{keyidea}
Frobenius traces alone give no evident lattice with a complex structure and a polarization, let alone an algebraic variety over $F$. The shtuka supplies a notion of size on the algebra generated by the representation. Frobenius changes the scale. One can now ask for Frobenius-fixed vectors of bounded size. Our interpretation is to think of them as candidate homomorphisms from a reference variety. The Lang theorem supplies lattice data, positivity gives the polarization and canonical lifting gives the complex structure. Gluing and an effective isogeny estimate are used to recover an algebraic realization.
\end{keyidea}

Theorem~\ref{thm:abB} below uses the place system of the model. The passage from it to Theorem~\ref{thm:wtone} also uses Sections~\ref{sec:autgal}, \ref{sec:galaut} and~\ref{sec:motives}. We give the order of these implications in Step~5.

\subsection{The rational problem at 2}

\begin{theorem}[Theorem B of the source, $\ell=2$]\label{thm:abB}
Suppose $V$ is a finite-dimensional $\Q_2$-vector space with a continuous semisimple action $\rho$ of $G_F$, unramified almost everywhere. For some $C$, suppose that on a set of primes of natural density one, counted by norm,
\begin{equation}
 \tr\rho(\Frob_v)\in\Z,\qquad |\tr\rho(\Frob_v)|\le C\sqrt{q_v}.
\end{equation}
Then $V=V_0\oplus V_1$ with $V_0$ of finite image and $V_1^{\oplus n}\simeq V_2(A)$ for some $n\ge1$ and some abelian variety over $F$.
\end{theorem}
This allows a finite-image part and requires only a trace bound. The conclusion allows a multiple of the remaining representation. In particular this theorem alone does not give $n=1$.
\source{\at{Motives/Weights/Statement.lean}{104--105}, \at{Motives/Shtukas/AbelianVarieties/Statement/Main.lean}{9--14}, \mkstmt. \at{Motives/AbelianVarieties/ClassicalResults/Assembly/MainTheorems/Main.lean}{7--11}, \mkread.}

\paragraph{Step 1. Reduce to occurrence.}\stepanchor{st:ab-1}%
The preliminary weight argument strengthens the density-one information and separates the finite-image part. The resulting problem is to embed a weight-one representation in a Tate module, initially after passing to an open subgroup with connected algebraic monodromy. The source calls this \emph{occurrence}. At this stage the polynomials have integral coefficients and roots of the prescribed absolute value. The weight-one assertion concerns an open subgroup of $G_{\Q}$. Occurrence allows a variety over a further number field. Weil restriction brings it back to the given field. For $A/L$ and $L/F$ finite the resulting variety has $R$-points $A(R\otimes_F L)$ for each $F$-algebra $R$. The strengthening makes it possible to apply a shtuka theorem requiring a bound outside a finite set. We have not isolated why the proof of the realization theorem singles out the prime two.
\source{\at{Motives/AbelianVarieties/Shtukas/Abelian/Defs.lean}{8--33}, \at{Motives/Shtukas/AbelianVarieties/Statement/NumberFieldTheorems.lean}{32--39}, \mkstmt. \at{Motives/AbelianVarieties/Shtukas/Abelian/TateModules/MainTheorem.lean}{9--28}, \mkread\ for the reduction.}

\paragraph{Step 2. What the shtuka measures.}\stepanchor{st:ab-2}%
For a nonzero semisimple $\Ql$-representation $\rho$ as above with integral traces bounded by $Cq_v^\theta$ off a finite set, $\theta\ge0$, form the algebra
\begin{equation}
 O=\Z_\ell[\rho(G_F)]\subset\End_{\Ql}(V).
\end{equation}
The underlying representation is given. The new object $Z(s)$, for each $s>0$, assigns flags to the finite quotients $O/\ell^n O$ at varying depths $t$. A flag is a filtration indexed by real numbers. A system of places with a height and reduction maps, denoted by $W$, allows one to compare these filtrations both generically and in fibres at primes.
Here $n$ measures the precision of the finite quotient and $s$ is a separate scale parameter. Even for $O=\Z_\ell$ one can filter the quotient by images of the ideals $\ell^j\Z_\ell$.

Here is the construction in the auxiliary Galois model. At precision $n$ start with a window of primes at $\exp((\log n)^2)$ and select Frobenius classes in the prescribed finite collection of congruence classes. Push the standard filtration of $\Z_\ell$ along $1\mapsto\rho(\Frob_v)$. Weight these flags proportionally to $(\log p)/p$ for the underlying rational prime $p$. The source multiplies the normalized weights by $s$ and the rank of $O$, applies its Harder--Narasimhan averaging operation (the source's construction for combining weighted filtrations of these finite quotients) and divides the result by $s$. Thus it is the \emph{lines of Frobenius matrices inside the algebra} that are being averaged.
\source{\at{Motives/AbelianVarieties/Shtukas/Shtuka/RepresentationVirtualLattice.lean}{59--81}, \mkread\ for the definition.}

The shtuka attached to $\rho$ here is the scale-dependent family $Z$, with the conditions below. In Drinfeld's setting Frobenius relates bundles with modifications at specified points. Here the comparison takes place between flags at different scales. The scaling identity, called Theorem C, explains the choice of scale. Write $H(s,\sigma)$ for the mean of height-zero flags translated by $\sigma\in G_\Q$, using the translated weights. For data visible at a fixed finite level and a good prime $p$ outside the support of the weights, with the support itself good at that level, reduction at a place $\omega$ of characteristic $p$ gives
\begin{equation}
 \operatorname{red}_{\omega,0} H(ps,\Frob_\omega^{-1}\sigma)
 =\operatorname{red}_{\omega,0} H(s,\sigma).
\end{equation}
The theorem is an equality of reductions. The estimates for representations are asymptotic.

Along an index with ultrafilter and growing parameter $U$, size at most $a$ means a bound by $\exp(bU)$ eventually for each $b>a$. A map of cost zero permits a negligible shift in this scale. The source requires low height, stability of the generic flags under negligible changes of scale, and lattices in the specified Frobenius fibres. At the primes used in the estimate the Frobenius vector has size at most $\theta a$ when the prime has size at most $a$. Three further properties enter the argument.
\begin{enumerate}[leftmargin=*,nosep]

\item In a fibre of characteristic $p$ whose Frobenius element lies in $G_F$, so that $p$ lies below a prime of $F$ of degree one (at other primes the clause is vacuous), Frobenius conjugation and its inverse transport between scales at cost zero. Writing $R=\rho(F)$ for the chosen Frobenius matrix, the forward map is
\begin{equation}
 Z(p^js)\longrightarrow Z(s),\qquad x\longmapsto R^jxR^{-j}.
\end{equation}

\item The bound for Frobenius vectors and low height determine the family generically at the specified precisions.
\item The unit has cost zero, products add size bounds, and the trace pairing tests these bounds by duality.
\end{enumerate}
This is a guide to the quantified conditions, whose prime assertions use the source's measure on sequences of places. In particular the formula for transport does not assert equality of ordinary lattices at each rational prime. The declaration \lean{shtukas\_definition} supplies a common $W$ for scaling, the representation construction, a Lang-type theorem and positivity. Its other conjunct concerns the crossing on the square of the curve. The construction here has different data from the one in Section~\ref{sec:shtukas}.
\source{\at{Challenge.lean}{28572--28580, 28646--28689, 37222--37223}, \at{Results/Definitions.lean}{62--63}, \mkstmt.}

To compare this construction with Section~\ref{sec:shtukas}, it helps to describe the legs in terms of the filtration. A filtration depending on a positive real variable can jump at two scales $b<a$. In the simple case the lower jump has type $(1,0,\ldots,0)$. More generally, a small dilation $t>1$ changes the filtration only on the intervals $(a_i,ta_i]$ with prescribed relative position there. The source calls this \lean{ShtukaCondition}, and we found no theorem that uses it. It is distinct from the hypotheses on $Z$ used for the abelian variety theorem.
\source{\at{Results/Clauses/Shtukas/Defs.lean}{142, 199--200, 221--230}, \mkstmt.}

\subsection{From fixed vectors to an abelian variety}

\paragraph{Step 3. Produce a polarization.}\stepanchor{st:ab-3}%
At auxiliary ordinary primes the proof uses a reference variety and tensors its Tate representation with the representation to be realized. In the resulting algebra the Frobenius-fixed vectors for conjugation commute with Frobenius.

Restricting to vectors of controlled size is essential. Under a stability condition on the reductions between scales $1$ and $p$, the Lang-type theorem gives a finite spanning family with size bounds. The positivity theorem gives a non-negative form on size-zero fixed vectors using the trace and an involution $d$, playing the role of the Rosati involution $u\mapsto\lambda^{-1}u^\vee\lambda$ on the rational endomorphism algebra for a polarization $\lambda$. This is where the auxiliary \lean{Positive.Motive}, with its $\Z_2$-algebra and trace, enters. The tensor product has weight two. For the specified Frobenius elements $R$ at sufficiently large good primes $p$, the axioms require $R\,d(R)=p^2$ and $\tr R\in\Z$ with $|\tr R|\le Cp$.

The ensuing lattice calculation supplies the data of a polarized ordinary Deligne module. In matrix terms one needs an integral Frobenius $F_p$, a unimodular alternating pairing $\Psi$ with $F_p^t\Psi F_p=p\Psi$, and positivity for the complex structure of the canonical lift. Such lifts give points in a Siegel family parametrizing principally polarized abelian varieties with a height bound of size at most $p^\epsilon$ for sufficiently large $p$ at fixed $\epsilon>0$ in the stated setting. The bound comes from \eqref{eq:theta-height}.
\source{\at{Motives/Shtukas/AbelianVarieties/Statement/Moduli.lean}{88--101, 141--144}, \mkstmt.}
\source{\at{Challenge.lean}{28596--28611, 28625--28626, 28702--28710}, \mkstmt. \at{Motives/AbelianVarieties/Shtukas/Abelian/FixedLattice/Main.lean}{20--56} and \at{Motives/AbelianVarieties/Shtukas/Abelian/WeightOneOccurrence.lean}{18--31}, \mkread\ for the use of positivity in the assembly.}

\paragraph{Step 4. One global point and the precision of the action.}\stepanchor{st:ab-4}%
The gluing theorem combines the local points. For arbitrarily large $\kappa$ it gives a point $x$ over a field $K$ with $[K:\Q]$ and the height of $x$ both bounded by $B\ge\kappa+2$. The tolerance for matching is $B^{-\kappa}$.

The effective isogeny estimate here lifts a matrix commuting with the Galois action modulo $\ell^j$ to an exactly commuting matrix after multiplication by a positive integer at most $C([K:\Q]\,h(x))^C\le CB^{2C}$, where $h$ denotes height. Taking $\kappa$ larger than the fixed exponent makes it possible to extract exact maps. Since scalar twists act trivially by conjugation, recovering the original representation also requires an untwisting argument.
The cost of undoing a multiplier bounded by $CB^{2C}$ is at most $CB^{2C}$ in the $\ell$-adic norm. Thus $B^{-\kappa}$ still gives a quantity tending to zero for fixed $C$ as $\kappa$ grows.

\source{\at{Motives/AbelianVarieties/Shtukas/Abelian/Defs.lean}{37--49}, \at{Motives/Shtukas/AbelianVarieties/Statement/Moduli.lean}{78--81} and \at{Motives/AbelianVarieties/Shtukas/Abelian/Twist/Main.lean}{97--177}, \mkstmt\ for the estimates and their role.}

Here is the final injectivity step. For every nonzero $y\in V$ the construction gives a map to a realization which does not kill $y$ and intertwines the actions on an open subgroup. Choose such a map of minimal kernel dimension. If $y$ were in its kernel, adjoining a second map detecting $y$ would shrink the kernel. The direct sum is again allowed, and the two open subgroups have open intersection. Hence the chosen map is injective.
\source{\at{Motives/AbelianVarieties/Shtukas/Abelian/Defs.lean}{35--57}, \mkstmt. \lean{WeightOne.Glued.occurs}, \at{Motives/AbelianVarieties/Shtukas/Abelian/Twist/Main.lean}{182--199}, \mkread\ for the minimal-kernel argument.}

\paragraph{Step 5. Recover multiplicities and vary $\ell$.}\stepanchor{st:ab-5}%
For rational traces, the argument with the endomorphism algebra and Faltings's theorem realizes a positive multiple of the desired character by the image of an endomorphism. Semisimplicity then gives the isomorphism in Theorem~\ref{thm:abB}. The move from this statement to a single representation at an arbitrary prime has three stages. The order matters, since the original representation does not come equipped with companions.
\source{\at{Motives/AbelianVarieties/Shtukas/Abelian/TateModules/RationalTraceSummand.lean}{139--149}, \mkstmt.}

\paragraph{First, compatible systems.}
Start with weight-one polynomials for which realizations at \emph{every} prime are given. Passing to rational data allows the use of the member at two. No finite-image part survives in pure weight one, since an eigenvalue of finite order has absolute value one. Theorem~\ref{thm:abB} and Faltings's theorems enter the proof that the system is a sum of systems of pairs. The central eigenspaces recover the individual constituents from rational data.
\source{\at{Results/Clauses/AbelianVarieties/Assembly/GaloisHalf.lean}{36--90}, \mkread\ for the assembly.}

\paragraph{Second, the bijection with cusp forms.}
Almost-everywhere reciprocity associates compatible systems to the automorphic side. The decomposition into systems of pairs and the uniqueness of the cuspidal decomposition identify the two descriptions. The finite-place comparison first gives the bijection in terms of almost all Satake systems. The every-place assertions include further local information.
\source{\at{Results/Clauses/AbelianVarieties/Assembly/FinitePlaces.lean}{59--75}, \mkread\ for the use of reciprocity.}

\paragraph{Third, one representation.}
Only now take the single semisimple representation of Theorem~\ref{thm:wtone}. Passing to its dual puts it in cohomological conventions. The input \lean{St\_system} uses the purity and reciprocity results to give an automorphic sum with weights as above. Each summand now gives a pair by the second stage. Their constituents have the prescribed good Frobenius polynomials. Chebotarev and semisimplicity recover the representation. Uniqueness of the multiset uses uniqueness on the automorphic side. This is how one avoids assuming de Rhamness in the criterion.
\source{\at{Results/Clauses/AbelianVarieties/Modularity/Steps.lean}{22--35}, \mkstmt. \at{Results/Clauses/AbelianVarieties/Modularity/WeilPolynomialFamily.lean}{110--118} and \at{Results/Clauses/AbelianVarieties/Modularity/GaloisForm.lean}{130--163, 202--206}, \mkread\ for the calls.}

\begin{simpler}
For Theorem~\ref{thm:abvarL} alone the source already has a forward route independent of Theorem~\ref{thm:abB}. Degree one has odd weight, hence no Tate pole. The Hodge numbers at each embedding are $g,g$ in bidegrees $(1,0),(0,1)$. Thus the archimedean factor is $\GammaC(s)^{g[F:\Q]}$ and the conductor constant in Section~\ref{sec:motives} is $Q_A$. Moving the conductor power to the right gives the displayed functional equation. For the converse, taking the seven shtuka properties as a single input allows one to begin at the fixed lattice problem.
\end{simpler}
\begin{notread}
We use the weight splitting, Weil restriction, the reference varieties, Theorem C, the flag estimates, the Lang and positivity theorems, and the proofs in the source of Faltings's theorems, effective isogeny and the height bound \eqref{eq:theta-height} as inputs. The height bound is a substantial input that needs independent examination. This account does not reconstruct gluing, the Hodge and untwisting arguments or the full reciprocity and compatibility results in Step~5.
\end{notread}

\setcounter{section}{22}
\section{Arthur's form of Ramanujan; generic Iwahori-spherical components}\label{sec:arthur}

For $\mathrm{Sp}_4$, there are cusp forms whose Satake parameter at a prime $p$ has a coordinate of absolute value $p^{1/2}$.
Outside $\GL_n$, the naive Ramanujan conjecture therefore fails (Kurokawa \cite{Kurokawa78} on $\mathrm{GSp}_4$, proved to be lifts by Maass, Andrianov, and Zagier; Howe--Piatetski-Shapiro \cite{HPS79} on $\mathrm{Sp}_4$).
Arthur \cite{Arthur89} predicted that non-temperedness is governed by an $\SL_2$-factor in the global parameter $\psi_{\mathrm{A}}\colon L_F\times\SL_2(\C)\to\LG$, so that at an unramified place $v$ the Satake parameter \cite{Satake63} has the shape $\psi_{\mathrm{A}}(\Frob_v,\operatorname{diag}(q_v^{1/2},q_v^{-1/2}))$.

Already for $G=\SL_2$ over $\Q$ at a prime $p$, the Satake parameter $g=\alpha^2$ (for $\operatorname{diag}(\alpha,\alpha^{-1})\in\mathrm{PGL}_2(\C)$) is predicted to have either $|g|=1$ (Ramanujan--Petersson) or $g=p^{\pm 1}$ (the constant eigenfunction).
Moving beyond $\GL_n$, the repository states two finite-place spectral theorems for arbitrary split reductive groups over number fields: Arthur's $\SL_2$-restriction on the unramified $L^2$-spectrum (Clozel \cite{Clozel07}), and temperedness of generic Iwahori-spherical local components.
Its import closure (Appendix~\ref{app:imports}, Row~24) does not import the $\GL_n$ Ramanujan theorem of Section~\ref{sec:ramanujan}.

\subsection{Definitions and main theorem}\label{ss:arthur-stmt}

\paragraph{Split reductive groups and Arthur's form.}
Let $G$ be a split reductive group over a number field $F$ (a reductive group containing a maximal torus isomorphic over $F$ to $\mathbb G_m^r$), treated in the source in two settings: simply connected Chevalley groups and general split root data.
At a finite place $v$ with residue cardinality $q=q_v$ and hyperspecial subgroup $K_v=G(\mathcal O_{F_v})$, let $G^\vee$ and $\mathfrak g^\vee$ be the dual group and dual Lie algebra, obtained by swapping roots and coroots in the root datum (with Chevalley generators $e_i,f_i,h_i$ and Cartan subalgebra $\mathfrak h^\vee$).

Classically, a Satake parameter $t$ in the dual torus has \emph{Arthur's form} if its image in $G^\vee_{\mathrm{ad}}$ factors as $t=t_0\cdot\varphi_{\mathrm{SL}}(\operatorname{diag}(q^{1/2},q^{-1/2}))$, where $\varphi_{\mathrm{SL}}\colon\SL_2(\C)\to G^\vee_{\mathrm{ad}}$ is a homomorphism and $t_0$ is unitary and commutes with $\varphi_{\mathrm{SL}}(\SL_2)$.
In coordinates, record $t$ by $g_i=\alpha_i^\vee(t)\in\C^\times$ on the simple roots of $\mathfrak g^\vee$ (for general root data fix a basis of the cocharacter lattice, and let $t_k$ be the value of $t$ on its $k$-th element; the adjoint coordinates are $g_i=\prod_k t_k^{a_{ik}}$, where $a_{ik}$ is the $k$-th coordinate of $\alpha_i^\vee$).
Then $g$ has \emph{Arthur's form} if there exist an automorphism $s_{\mathrm{aut}}$ of $\mathfrak g^\vee$, scalars $|u_i|=1$, integers $d_i\in\Z$, and an $\mathfrak{sl}_2$-triple $(h,e,f)$ in $\mathfrak g^\vee$ (possibly zero) such that $s_{\mathrm{aut}}(e_i)=u_i e_i$, $s_{\mathrm{aut}}(f_i)=u_i^{-1}f_i$, $s_{\mathrm{aut}}(e)=e$, $s_{\mathrm{aut}}(f)=f$, $h\in\mathfrak h^\vee$ with $[h,e_i]=d_i e_i$, and
\begin{equation}\label{eq:arthur-form}
g_i = u_i\,q^{d_i/2}\qquad\text{for all }i.
\end{equation}
For general split groups, central unitarity additionally requires $|\prod_k t_k^{\mu_k}|=1$ for every cocharacter $\mu$ annihilated by all roots.

\paragraph{The split unramified spectrum.}
Fix a nonzero $G(\A_F)$-invariant measure on $G(\A_F)/G(F)$: a probability measure in the simply connected Chevalley setting, or a $\sigma$-finite measure in the general split setting. (In part (a) of the theorem below the source asks only that some invariant measure works. A nonzero $\sigma$-finite invariant measure is unique up to a scalar.)
A Satake parameter lies in the \emph{split unramified spectrum} at $v$ if its spherical Hecke character $\chi$ lies in the joint approximate point spectrum of the spherical Hecke algebra on $L^2(G(\A_F)/G(F))^{K_v}$: for every finite set of spherical Hecke operators $T_1,\dots,T_m$ and every $\varepsilon>0$, there exists a nonzero $\psi\in L^2(G(\A_F)/G(F))^{K_v}$ such that
\begin{equation}\label{eq:arthur-jointspec}
\bigl\|\bigl(T_j-\chi(T_j)\bigr)\psi\bigr\|_2<\varepsilon\|\psi\|_2\qquad(1\le j\le m).
\end{equation}
No cuspidality or discreteness is assumed.

\paragraph{Weak containment, genericity, Iwahori vectors, and temperedness.}
An irreducible unitary representation $\pi$ of $G(F_v)$ is \emph{weakly contained} in $L^2(G(\A_F)/G(F))$ (with respect to the invariant measure specified above) if its diagonal matrix coefficients are approximated uniformly on compact sets by finite sums of diagonal matrix coefficients in $L^2$ (Fell's topology).
It is \emph{tempered} if it is weakly contained in $L^2(G(F_v))$.

We call $\pi$ \emph{generic} if its Hilbert space carries a linear form, nonzero on some smooth vector, satisfying the Whittaker transformation law on smooth vectors for a tuple of nontrivial characters $\psi_i\ne 1$ of the simple root subgroups.
Finally, the \emph{Iwahori subgroup} at $v$ is
\begin{equation}\label{eq:arthur-iwahori}
I=\bigl\{x\in G(\mathcal O_{F_v}) : x_{ab}\in\mathfrak m_v\text{ unless }\mathrm{wt}(a)\ge\mathrm{wt}(b)\bigr\},
\end{equation}
where $\mathrm{wt}(a)$ is the weight of the $a$-th basis vector of the defining representation and $\mathrm{wt}(a)\ge\mathrm{wt}(b)$ means that $\mathrm{wt}(a)-\mathrm{wt}(b)$ lies in the additive monoid generated by the simple roots.

\begin{remark}[The groups are the usual ones]\label{rem:arthur-usual}
The source defines its group over a ring $R$ by generators: the matrices $x_{\pm\alpha}(t)$ with $\alpha$ a simple root and $t\in R$, and in the general case also the points of the split torus $T$. They act on a lattice $\Z^n$ in a representation whose weights span the character lattice.
This is Chevalley's construction, and it gives a homomorphism $\rho\colon\mathbf G\to\GL_n$ over $\Z$ from the usual split group $\mathbf G$.
Two things should be checked: that the generators give all of $\rho(\mathbf G(R))$, with $\rho$ injective, for the rings used here, and that \eqref{eq:arthur-iwahori} is the usual Iwahori subgroup. The argument below is ours. It makes no exception for residue characteristic $2$ or $3$.

\emph{Generators over fields and local rings.} Put $w_\alpha(z)=x_\alpha(z)x_{-\alpha}(-z^{-1})x_\alpha(z)$ for a unit $z$. Conjugation by the elements $w_\alpha(1)$ carries the simple root subgroups onto all root subgroups. If $\mathbf G$ is simply connected, $T(R)$ is generated by the elements $w_\alpha(z)w_\alpha(-1)$. So we have all root subgroups and the torus. Over a field the Bruhat decomposition then gives every point. Over $\mathcal O_{F_v}$, lift the Bruhat decomposition of the reduction. What remains reduces to the identity, hence lies in the open cell $U^-TU^+$, and its coordinates are integral.

\emph{Generators over the adeles.} By the last step an adelic point is, at every place, a product of a bounded number of generators, with integral parameters at almost all places. The pattern of generators depends on the place only through a Weyl element, so finitely many patterns occur. Write them one after another, and let each be active only at its own places, by using adeles that are $0$ or $1$ at every place. This writes the point as one finite product.

\emph{The Iwahori subgroup.} Let $k$ be a field, and let $P^+\subset\mathbf G(k)$ consist of the $x$ with $\rho(x)_{ab}=0$ unless $\mathrm{wt}(a)\ge\mathrm{wt}(b)$. It is a group that contains the Borel subgroup $B^+(k)$ of the positive roots, so it is a union of double cosets $B^+(k)wB^+(k)$.
A representative of $w$ maps the part of $\Z^n$ of weight $\lambda$ onto the part of weight $w\lambda$, and so does its reduction to $k$. Hence if $w$ occurs in $P^+$, then $w\lambda\ge\lambda$ for every weight $\lambda$. Apply this to the weights $\lambda,w\lambda,w^2\lambda,\dots$ in turn. As $w$ has finite order, $\lambda\le w\lambda\le w^2\lambda\le\dots\le\lambda$. The simple roots are linearly independent, so $\mu\le\lambda\le\mu$ implies $\mu=\lambda$, and $w\lambda=\lambda$ for all $\lambda$. The weights span, so $w=1$ and $P^+=B^+(k)$.
In the same way the opposite condition gives $B^-(k)$. The kernel of $\rho$ on $\mathbf G(k)$ satisfies both conditions, so it lies in $T(k)$, where it is trivial because the weights span. So $\rho$ is injective on $\mathbf G(k)$ for every field $k$, hence on $\mathbf G(\mathcal O_{F_v})$ and on the adelic points.
Taking for $k$ the residue field at $v$, we see that \eqref{eq:arthur-iwahori} is the preimage of $B^+(k)$, whatever representation was chosen.
\end{remark}

\source{\at{Challenge.lean}{37267--37300, 37411--37475, 37528--37571}, \mkread\ for the definitions; the comparison \mkinf}

\begin{theorem}[Arthur's form and generic Iwahori-spherical temperedness]\label{thm:arthur}
Let $G$ be a split reductive group over a number field $F$, $v$ a finite place of $F$, and fix a nonzero $G(\A_F)$-invariant measure on $G(\A_F)/G(F)$ (probability for simply connected Chevalley groups, $\sigma$-finite for general split groups).
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Arthur's form.)}
Every Satake parameter in the split unramified spectrum of $G$ at $v$ has unitary central part and adjoint coordinates $g_i$ of Arthur's form \eqref{eq:arthur-form}.
Conversely, every unitary parameter ($|g_i|=1$ for simply connected groups, or $|t_k|=1$ for all $k$ in general) lies in the split unramified spectrum.
\item \textup{(Generic Iwahori-spherical temperedness.)}
Let $\pi$ be an irreducible unitary representation of $G(F_v)$ satisfying:
\begin{itemize}[nosep]
\item $\pi$ is weakly contained in $L^2(G(\A_F)/G(F))$ for the chosen invariant measure;
\item $\pi$ is generic;
\item $\pi$ admits a nonzero $I$-fixed vector.
\end{itemize}
Then $\pi$ is tempered.
\end{enumerate}
\end{theorem}

\source{\lean{Results.arthurForm}, \lean{Results.genericTempered}, \at{Results/Beyond.lean}{9--15}; \lean{Chevalley}, \lean{Split}, \lean{G.InSpectrum}, \lean{HasArthurForm}, \lean{ramanujan\_conjecture\_arthur\_form}, \lean{generic\_tempered\_of\_iwahori\_fixed}, \lean{IsGeneric}, \lean{HasIwahoriVector}, \at{Challenge.lean}{37267--37286, 37361--37374, 37411--37433, 37463--37474, 37528--37571}; \at{Results/AllFields/SplitGroups/Statement.lean}{8--24}; \at{GaussianModel/ArthurParameters/Main.lean}{9}; \at{GaussianModel/ArthurParameters/Ramified/Main.lean}{9}; statements \mkread}

Because part~(a) applies to the full $L^2$-spectrum, it permits non-tempered parameters such as the constant eigenfunction.
For a cuspidal Maass form on $\SL_2$ unramified at $v$, however, the trivial spherical component $g=q^{\pm 1}$ is excluded either by genericity (part~(b)) or by the strict local bound $|\alpha|<q^{1/2}$ from $\GL_2$, leaving Ramanujan--Petersson $|g|=1$ at every unramified finite place over every number field (open; the best published bound over $\Q$ is Kim--Sarnak $7/64$ \cite{KS}).
Likewise, for $\GL_n$ part~(a) together with \eqref{eq:JS} gives unramified Ramanujan independently of Section~\ref{sec:ramanujan}.
On the other hand, Theorem~\ref{thm:arthur} is strictly one finite place at a time: it asserts no global Arthur parameter, no independence of the $\SL_2$-type from $v$, no packet formula, nothing at archimedean places, and nothing beyond Iwahori level.

\begin{keyidea}
The proof runs in three stages.
First, if the squared trace of a dual-group representation at a spectral parameter $t$ exceeded a threshold (determined by the nilpotency length of the $q$-eigenspace of $\operatorname{Ad}(t)$), moving the parameter continuously along a unitary path on the second factor of $G\times G$ would force the trace through a dense set of forbidden values that are known not to occur in the spectrum.
Second, all such traces are therefore bounded by the threshold.
Third, after base change to high prime-power residue fields, uniform trace bounds on all exterior and tensor powers leave room only for an $\mathfrak{sl}_2$-triple $(h,e,f)$.
\end{keyidea}

\subsection{Arthur's form for the unramified spectrum}\label{ss:arthur-A}

\paragraph{Step 1: Cover, rank-one removal, and the converse.}\stepanchor{st:arthur-1}%
A general split reductive group reduces to the simply connected cover of its derived group, with unitary central part because central translations act as $L^2$-isometries.
The converse of~(a) is parabolic induction from the split torus using the constant eigenfunction $1$ (independent of Steps~2--4).

Because Step~4 requires every node of the Dynkin diagram to have a neighbour, any Cartan matrix $C$ is embedded as a Levi subdiagram of $C_{\mathrm{non\text{-}iso}}\times A_2^{\,r}$, where $C_{\mathrm{non\text{-}iso}}$ is the union of connected components of rank $\ge 2$ and $r$ is the rank of $C$. (One copy of $A_2$ for each isolated $A_1$ node would do; the source takes one for every node.)
Twisting $g$ by a generic unitary element of the dual Levi centre and applying parabolic induction of approximate eigenfunctions (compare \cite{BLS97}) lifts $g$ to the larger group.
There, $s_{\mathrm{aut}}(e)=e$ forces $e$ to lie in the Levi Lie algebra, restricting Arthur's form back to $C$ (so $\SL_2$ is treated inside $\SL_3$).

\source{\lean{InSpectrum.cover}, \lean{InSpectrum.central}, \at{GaussianModel/ArthurParameters/Spectrum/Reductive/Main.lean}{12--92}; \lean{InSpectrum.induce}, \lean{inSpectrum\_of\_tempered}, \at{GaussianModel/ArthurParameters/Spectrum/Induction/Main.lean}{46--69}; \at{GaussianModel/ArthurParameters/Spectrum/Induction/LeviTriple.lean}{18, 94}; \lean{exists\_twist}, \at{GaussianModel/ArthurParameters/Spectrum/Induction/RankOne.lean}{24--47}; \at{GaussianModel/ArthurParameters/Spectrum/Main.lean}{7--9}; \lean{InSpectrum.times}, \at{GaussianModel/ArthurParameters/Spectrum/Product.lean}{102}; assemblies, \lean{central}, \lean{inSpectrum\_of\_tempered} \mkread, \lean{induce}/\lean{cover}/\lean{exists\_twist}/\lean{times} \mkstmt}

\paragraph{Step 2: From trace bounds on tensor powers to an $\mathfrak{sl}_2$-triple.}\stepanchor{st:arthur-2}%
The algebraic heart of Theorem~\ref{thm:arthur}(a) is a self-contained deduction from uniform trace bounds to an $\mathfrak{sl}_2$-triple.
Let $p$ be the residue characteristic of $v$ and $e(v\mid p)$ its ramification index.
Given a representation $V$ of $\mathfrak g^\vee$ and a $\mathfrak g^\vee$-commuting projector $P$, we say that $(V,P)$ has \emph{nilpotency length at most $k_0$} at $(q,t)$ if every $X\in\mathfrak g^\vee$ satisfying $\operatorname{Ad}(t)X=qX$ obeys $X^{k_0+1}P=0$.

\begin{proposition}[From trace bounds to Arthur's form]\label{prop:arthur-sl2}
Fix a faithful self-dual representation $V$ of $\mathfrak g^\vee$ whose weights lie in the root lattice (for instance the adjoint representation), so that $V(t)$ depends only on the $g_i$, and a Satake parameter $t$ at $v$ with residue cardinality $q$.
Suppose there exist $D_0$ depending only on $G$ and constants $c_0(p,k_0,W,P)$ independent of the number field and of $q$ such that, whenever a representation $W$ with projector $P$ has nilpotency length at most $k_0$ at a place $v_1$ of large residue cardinality $q_{v_1}$ and large ramification index $e(v_1\mid p)$, and whenever $t_1$ belongs to the split unramified spectrum at $v_1$,
\begin{equation}\label{eq:arthur-tracebound}
\bigl|\tr\bigl(W(t_1)P\bigr)\bigr|\le c_0\,q_{v_1}^{(k_0+D_0)/2}.
\end{equation}
Assume also that for infinitely many primes $m$ there exist a number field and a place $v_1$ of residue cardinality $q^m$ and arbitrarily large ramification index at which $t^m$ lies in the split unramified spectrum (Step~3).
Then $t$ has Arthur's form \eqref{eq:arthur-form}.
\end{proposition}

\begin{proof}
Let $h\in\mathfrak h^\vee$ be the unique element with $\alpha_i(h)=\log_{\sqrt q}|g_i|$ for every simple root $\alpha_i$, and for each weight basis index $a$ of $V$, write $\mathrm{ht}(a)=\log_{\sqrt q}|t^{\mathrm{wt}(a)}|$ for its height (its $h$-eigenvalue).
Fix any real threshold $c$, set $T=\{a : \mathrm{ht}(a)\ge c\}$, and let $H_T=\sum_{a\in T}\mathrm{ht}(a)$.

We claim that the $q$-eigenspace of $\operatorname{Ad}(t)$ on $\mathfrak g^\vee$ cannot have nilpotency length strictly smaller than $H_T$ on the exterior power $\Lambda^{|T|}V$.
Suppose to the contrary that every $q$-eigenvector $X$ satisfies $X^{k_0+1}=0$ on $\Lambda^{|T|}V$, with $k_0<H_T$.
For every $N_0\ge 1$, the $N_0$-th tensor power $W=(\Lambda^{|T|}V)^{\otimes N_0}$ has nilpotency length at most $N_0 k_0$ (by the Leibniz rule for derivations).
On $\Lambda^{|T|}V$, the wedge vector $v_T=\bigwedge_{a\in T} v_a$ has eigenvalue of modulus $q^{H_T/2}$, and it is the \emph{unique} basis vector of $\Lambda^{|T|}V$ attaining this maximal modulus, since every $b\notin T$ satisfies $\mathrm{ht}(b)<c\le\mathrm{ht}(a)$ for all $a\in T$.

Applying \eqref{eq:arthur-tracebound} to $W$ with $P=1$ at the base-changed parameters $t^m$ (for large primes $m$, which preserve the nilpotency length $N_0 k_0$ since $t^m$ has the same $q^m$-eigenspace as $t$'s $q$-eigenspace for large $m$) gives
\begin{equation}\label{eq:arthur-power-trace}
\bigl|\tr\bigl(\Lambda^{|T|}V(t^m)\bigr)\bigr|^{N_0}\;\le\; c_0(p,N_0 k_0,W,1)\,q^{m(N_0 k_0+D_0)/2}.
\end{equation}
Divide $\tr(\Lambda^{|T|}V(t^m))$ by the $m$-th power of the unique top-modulus eigenvalue of $v_T$: every other term in the trace has strictly smaller modulus and tends to $0$ as $m\to\infty$, so the left side of \eqref{eq:arthur-power-trace} grows as $q^{m N_0 H_T/2}(1+o(1))$.
Taking $m$-th roots and letting $m\to\infty$ eliminates $c_0$ and gives $N_0 H_T\le N_0 k_0+D_0$; dividing by $N_0$ and letting $N_0\to\infty$ eliminates $D_0$ and gives $H_T\le k_0$, contradicting $k_0<H_T$.

Hence for every threshold $T$ there exists a $q$-eigenvector $e$ with $e^{\lceil H_T\rceil}\ne 0$ on $\Lambda^{|T|}V$.
Since the complement of a finite union of proper Zariski-closed subsets of the $q$-eigenspace (which is irreducible) is nonempty, a single generic $q$-eigenvector $e$ works simultaneously for all thresholds $T$.

Let $\sigma$ be the weight involution of the self-dual representation $V$ ($\mathrm{wt}\circ\sigma=-\mathrm{wt}$).
On $\Lambda^{|T|}V$, all $h$-weights lie in $[-H_T,H_T]$, with the endpoints $+H_T$ and $-H_T$ attained uniquely by the lines $\C v_T$ and $\C v_{\sigma T}$.
Because $e$ raises $h$-weight by $2$, the condition $e^{r_1}\ne 0$ with $r_1\ge H_T$ forces $r_1=H_T\in\Z$ and $e^{r_1}v_{\sigma T}=c_1 v_T$ for a nonzero scalar $c_1$.

Now take any $X\in\ker\operatorname{ad}(e)$.
Since $X$ commutes with $e^{r_1}$, comparing the $v_T$-coefficients of $X e^{r_1}v_{\sigma T}=e^{r_1} X v_{\sigma T}$ gives
\begin{equation}\label{eq:arthur-diag-eq}
\sum_{a\in T} X_{aa}=\sum_{a\in\sigma T} X_{aa}
\end{equation}
for every threshold $T$.
Summing \eqref{eq:arthur-diag-eq} by parts over the finitely many distinct heights $\mathrm{ht}(a)$ yields $\sum_a \mathrm{ht}(a) X_{aa}=0$, which says that $h$ is orthogonal to $\ker\operatorname{ad}(e)$ under the nondegenerate trace pairing on $\mathfrak g^\vee$.
Therefore $h=[e,y]\in\operatorname{im}\operatorname{ad}(e)$ for some $y\in\mathfrak g^\vee$.
Taking $f$ to be the $q^{-1}$-eigencomponent of $y$ under $\operatorname{Ad}(t)$ yields an $\mathfrak{sl}_2$-triple $(h,e,f)$, which forces $d_i=\alpha_i(h)\in\Z$, and setting $s_{\mathrm{aut}}=\operatorname{Ad}(t/|t|)$ produces \eqref{eq:arthur-form}.
\end{proof}

\source{\at{GaussianModel/ArthurParameters/DualGroup/Main.lean}{18--45}; \at{GaussianModel/ArthurParameters/DualGroup/TraceGrowth.lean}{13--14, 65--142}; \lean{trace\_top}, \at{GaussianModel/ArthurParameters/DualGroup/ExteriorPower.lean}{87--136}; \at{GaussianModel/ArthurParameters/DualGroup/DualAction.lean}{92--104}; \at{GaussianModel/ArthurParameters/DualGroup/PolarForm.lean}{87--120}; \mkread}

\paragraph{Step 3: Base change, close fields, and sweeping forbidden values into \eqref{eq:arthur-tracebound}.}\stepanchor{st:arthur-3}%
To reach large residue fields $q_{v_1}=q^m$ ($m$ odd prime) and deep ramification $e_{v_1}=e(v_1\mid p)\ge r_0$, the repository states and assembles a weak cyclic base-change theorem for \emph{every} simply connected split group, including $E_8$ (published cyclic base change is known for $\GL_2$ \cite{LanglandsBC} and $\GL_n$ \cite{AC89}).
It concerns a fixed place that does not split, and cyclic extensions of odd prime degree larger than a bound depending on the group, in which the places above the degree split completely.
Climbing a tower, one inert step of degree $m$ and then ramified steps, lifts $t$ to $t^m$ at $q^m$ while preserving the nilpotency bound for large $m$.

Let $F_{v_1,0}$ be the maximal unramified subextension of $F_{v_1}/\Qp$, $\varpi$ a uniformizer of $\mathcal O_{F_{v_1}}$, and $W_{\mathcal O_{F_{v_1,0}}}(R)$ the ring of ramified Witt vectors.
The mixed-characteristic ring $\Delta(R)=W_{\mathcal O_{F_{v_1,0}}}(R)\otimes_{\mathcal O_{F_{v_1,0}}}\mathcal O_{F_{v_1}}$ truncates via $\varpi\mapsto X$ to $R[[X]]/(X^{e_{v_1}})$, matching equal characteristic up to depth $e_{v_1}$ \cite{Deligne84,Kazhdan86}.

To deduce the trace bound \eqref{eq:arthur-tracebound}, the repository decomposes every projector on tensor powers of a quasi-minuscule representation $V$ into minimal \emph{tuned} projectors.
Tuning produces a product representation $(V',P')$ of the dual of $G\times G$ (with the same nilpotency bound $k_0$) together with a continuous path $\tau(r)$ of unitary parameters on the second factor such that
\begin{equation}\label{eq:arthur-tune}
\tr\bigl(V'(t,\tau(r))P'\bigr)=c_*(r)\,\tr\bigl(V(t)P\bigr),
\end{equation}
where $c_*(r)>0$ is continuous and non-constant near $r=0$.

Suppose the \emph{gap property} holds on $G\times G$: there is a constant $c_1>0$, which depends only on $G$, $p$, $k_0$, $V'$ and $P'$, such that the following holds for every sufficiently large $q_{v_1}$. For every $(t,\tau(0))$ that satisfies the nilpotency bound $k_0$ there are a neighbourhood $U$ of $(t,\tau(0))$ and a number $r_0$ such that, if $v_1$ has ramification index $e_{v_1}\ge r_0$, every open interval $(\alpha_0,\beta_0)$ with $\alpha_0\ge c_1 q_{v_1}^{k_0+D_0}$ contains a forbidden value $x_{\mathrm{forb}}$ such that no spectral parameter $t'\in U$ of $G\times G$ at $v_1$ has $|\tr(V'(t')P')|^2=x_{\mathrm{forb}}$. Set $c_0=\sqrt{c_1}/c_*(0)$.
If $(c_*(0)|\tr(V(t)P)|)^2>c_1 q_{v_1}^{k_0+D_0}$, then $(t,\tau(r))$ lies in the spectrum of $G\times G$ for all small $r$ (by Step~1's converse and product of spectra) and stays inside $U$; by the intermediate value theorem, $r\mapsto(c_*(r)|\tr(V(t)P)|)^2$ sweeps out an interval above the threshold and hits $x_{\mathrm{forb}}$, a contradiction.

\source{base change: \lean{Change.baseChange}, \at{GaussianModel/ArthurParameters/BaseChange/Main.lean}{64--91}, \at{GaussianModel/ArthurParameters/BaseChange/HasseNorm/FieldTower.lean}{13--31} (assembly \mkread, matching \mkstmt); close fields: \at{GaussianModel/ArthurParameters/AmbientVariety/LinearShtukas/WittDisc.lean}{12--146} \mkread; sweeping: \lean{Gaps}, \at{GaussianModel/ArthurParameters/TraceBound/TemperedFactor.lean}{12--56} \mkread; tuning: \lean{Satake.exists\_tuned}, \at{GaussianModel/ArthurParameters/Satake/Main.lean}{18--24}, \at{GaussianModel/ArthurParameters/Satake/Defs.lean}{90--95} (defs and assembly \mkread, construction \mkstmt)}

\paragraph{Step 4: Where the forbidden values come from (local shtukas and Lefschetz vanishing).}\stepanchor{st:arthur-4}%
The gap property on $G\times G$ rests on three substantial unpublished inputs.
Let $W_{G\times G}$ be the Weyl group and $\Phi^+_{G\times G}$ the set of positive roots of $G\times G$, and set $D_0=|W_{G\times G}|+|\Phi^+_{G\times G}|+1$.

First, a combinatorial substitute for geometric Satake \cite{MirkovicVilonen07} realizes $(V',P')$ by a word $D$ of length $|D|$ in simple affine reflections (an affine gallery) and a degree-$0$ idempotent on equivariant Bott--Samelson modules whose twisted trace acts on spherical eigenforms by $a'\tr(V'(t')P')$ (and its dual by $b'\tr(V'(t'^{-1})P')$), where $a',b'$ are independent of $t'$ and satisfy $a'b'\ge q_{v_1}^{|D|}$.

Second, over $\Delta(R)$ at depth $\ll e_{v_1}$, a \emph{local shtuka} along $\mathbf w=D\cdot D^{\mathrm{rev}}$ is a Demazure resolution of an affine Deligne--Lusztig variety \cite{Rapoport05} at the single place $v_1$ modulo a cocompact lattice $\Gamma\subset G(F_{v_1})$ (a discrete subgroup with compact quotient; not a global shtuka).
Two further inputs govern this moduli space:
\begin{itemize}[nosep]
\item \emph{Input M (Projective moduli carrier).}
For large $q_{v_1}$ and $e_{v_1}$, there exist a cocompact lattice $\Gamma\subset G(F_{v_1})$ and an integral projective moduli variety $M$ of dimension $|\mathbf w|$ containing an open locus whose closed points are local shtuka paths modulo $\Gamma$, with the ratio of its Hodge degree to its local positivity (Seshadri-type) constant at most $2K$ on one side and at most $2Kq_{v_1}$ on the other, where $K$ is independent of $v_1$, and formal local frames giving $M$ a lamination structure.
\item \emph{Input L (Lefschetz vanishing for laminations).}
Over $\overline\F_p$, given a lamination over a symmetric measure space $\Omega$ and a unitary representation $\rho$ weakly contained in $L^2(\Omega)$, any twist-fixed $K$-group class with $\rho$-coefficients on a smooth $\Gamma$-orbifold covering $M$ whose restriction to a smooth projective cut is supported in dimension $0$ has degree $0$.
(The full formal statement is recorded in Appendix~\ref{app:dict}; in shape it is hard-Lefschetz vanishing in characteristic $p$ with unitary local-system coefficients, with no counterpart we know in the literature.)
\end{itemize}

From an ultrapower of $L^2(G(\A_F)/G(F))$, a spectral parameter $t'$ produces a unitary representation $\rho$ weakly contained in $L^2$ and two coupled cycle classes $\xi_0,\xi_1$ on the moduli carrier.
Pairing $\xi_{1-i}$ against probe points of side $i$ extracts two \emph{probe numbers} $b_0,b_1$ linked to the eigenform trace by
\begin{equation}\label{eq:probe-coupling}
b_0\,b_1=\frac{a'b'}{q_{v_1}^{|D|}}\,\bigl|\tr\bigl(V'(t')P'\bigr)\bigr|^2.
\end{equation}
An explicit set of \emph{critical values} (rational combinations of mass moments of the moduli carrier) is dense above $c_1 q_{v_1}^{k_0+D_0}$.
If $b_0 b_1$ equalled one of these critical values, a flat one-parameter Rees degeneration toward the Bott--Samelson cones would glue $\xi_0$ and $\xi_1$ into a class supported in dimension $0$ of nonzero degree, contradicting Input~L.
Because $a'b'\ge q_{v_1}^{|D|}$ is independent of $t'$, the dense critical values for $b_0 b_1$ become dense forbidden values for $|\tr(V'(t')P')|^2$ above $c_1 q_{v_1}^{k_0+D_0}$, establishing the gap property and hence Theorem~\ref{thm:arthur}(a).

\source{Satake: \lean{Cuts}, \lean{isCut}, \at{GaussianModel/ArthurParameters/Satake/IrreducibleSummand.lean}{103--127}, \at{GaussianModel/ArthurParameters/Satake/Defs.lean}{79--86} \mkstmt; moduli (Input~M): \lean{exists\_carrier}, \lean{Moduli.isLamination}, \at{GaussianModel/ArthurParameters/ShtukaModuli/Main.lean}{12--28}, \at{GaussianModel/ArthurParameters/ShtukaModuli/Defs.lean}{119--126}, \at{GaussianModel/ArthurParameters/ShtukaModuli/ShtukaFamilies.lean}{73--126}, \at{GaussianModel/ArthurParameters/ShtukaModuli/Extension/Main.lean}{28--33}, \at{GaussianModel/ArthurParameters/Arithmetic/CocompactLattice.lean}{47--52}, \at{GaussianModel/Ramanujan/Laminations/Symbols/Defs.lean}{11--23} \mkstmt; gaps: \lean{Eigenform.meets}, \lean{Cut.Bound}, \at{GaussianModel/ArthurParameters/Degeneration/CriticalValueNotCoupling.lean}{47--109}, \at{GaussianModel/ArthurParameters/Degeneration/Defs.lean}{37--62}, \at{GaussianModel/ArthurParameters/Degeneration/Main.lean}{8--18}, \at{GaussianModel/ArthurParameters/TraceBound/Main.lean}{21--87}, \lean{gaps}, \lean{exists\_gap}, \at{GaussianModel/ArthurParameters/TraceBound/SpectralGap.lean}{25--39} (\lean{gaps} and \lean{exists\_gap} \mkread, rest \mkstmt); Lefschetz (Input~L): \lean{Cut.Lefschetz}, \lean{Cut.lefschetz}, \lean{GoodAveraging}, \lean{exists\_isHard}, \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/Defs.lean}{16--40}, \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/Main.lean}{6--9}, \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/Averaging.lean}{7--12}, \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/SquareAveraging.lean}{7--26}, \at{GaussianModel/Ramanujan/HardFields/Main.lean}{14} \mkstmt}

\subsection{Generic Iwahori-spherical components}\label{ss:arthur-F}

\paragraph{Step 5: Steinberg vectors, Kazhdan--Lusztig bounds, and $L^{2+\varepsilon}$ decay.}\stepanchor{st:arthur-5}%
As in Step~1, general split groups reduce to the simply connected semisimple cover (which avoids infinite central length-zero translations in the double-coset sum below), and rank-one removal reduces to Cartan matrices without isolated nodes.
Normalize Haar measure on $G(F_v)$ so that $\operatorname{vol}(I)=1$.
Conjugating $\pi$ by a suitable element and twisting by a torus character yields a nonzero \emph{Steinberg-type} vector $\eta$ on which the finite Hecke algebra acts by the sign character (classically Barbasch--Moy \cite{BM94}).

The repository defines Kazhdan--Lusztig basis elements $C'_w$ of the Iwahori--Hecke algebra \cite{KL79} via Bott--Samelson words and states Soergel's conjecture \cite{Soergel07} (proved by Elias and Williamson \cite{EW14}), which identifies $C'_w$ with Bott--Samelson primitive idempotents.
Step~4's gap theorem, applied on $(G\times G)^2$ with a suitable affine Weyl tuning element, bounds the eigenvalues of $C'_w C'_{w^{-1}}$ on ultrapower translates of $\eta$: for large $q$ and deep ramification $e_{v_1}$, one obtains $\|C'_w u\|\le c_{\mathrm{H}}\,q^{N_{\mathrm{H}}}\|u\|$ with $N_{\mathrm{H}}$ uniform.
Triangularity of the Kazhdan--Lusztig basis passes this bound to the standard basis $T_w$.

A second, Steinberg base-change statement asserts that if a Steinberg character $\chi_{\mathrm{St}}$ occurs at $v$, then there is $M_1\ne 0$ such that for all $j\ge 1$ and $r$ there exist a number field and a place of residue cardinality $q^{1+M_1 j}$ and ramification at least $r$ at which $\chi_{\mathrm{St}}^{1+M_1 j}$ occurs.
Applying the Hecke bound to Bernstein translation operators $\theta_{j_0\nu}$ ($\nu$ a dominant coweight \cite{Lusztig89}) gives, for every eigenvalue $z$ of $\theta_\nu$ on the Steinberg space,
\begin{equation}\label{eq:arthur-steinberg-ev}
|z|^{j_0(1+M_1 j)}\;\le\; c_{j_0\nu}\,q^{(1+M_1 j)N_{\mathrm{H}}}\qquad(j\ge 1,\; j_0\ge 1).
\end{equation}
Fixing $j_0$, taking $(1+M_1 j)$-th roots, and letting $j\to\infty$ eliminates $c_{j_0\nu}$ and yields $|z|^{j_0}\le q^{N_{\mathrm{H}}}$; then taking $j_0$-th roots and letting $j_0\to\infty$ forces $|z|\le 1$.

Because all eigenvalues of $\theta_\nu$ have modulus at most $1$, the powers of $\theta_\nu$ grow at most polynomially, yielding the matrix-coefficient decay bound
\begin{equation}\label{eq:steinberg-decay}
q^{\ell(g_0)/2}\,\bigl|\langle\eta,\pi(g_0)\eta\rangle\bigr|\le c\,(1+\ell(g_0))^{N_1}\,\|\eta\|^2,
\end{equation}
where $\ell(g_0)$ is the length of the double coset $Ig_0 I$ and $N_1=|W|\cdot\operatorname{rank}$ for the enlarged group of Step~1.
Since $\langle\eta,\pi(\cdot)\eta\rangle$ takes a constant value $m_w$ on each double coset $IwI$ of volume $q^{\ell(w)}$ and the affine Weyl group of the simply connected semisimple cover has polynomial growth in $\ell(w)$, for every $\varepsilon>0$ we obtain
\begin{equation}\label{eq:arthur-L2eps}
\int_{G(F_v)}\bigl|\langle\eta,\pi(g_0)\eta\rangle\bigr|^{2+\varepsilon}\,dg_0
=\sum_{w} q^{\ell(w)}|m_w|^{2+\varepsilon}
\le C\sum_{w}(1+\ell(w))^{N_1(2+\varepsilon)}q^{-\varepsilon\ell(w)/2}<\infty.
\end{equation}
By irreducibility, $\eta$ is cyclic, and the theorem of Cowling--Haagerup--Howe \cite{CHH} concludes that $\pi$ is tempered.

\source{\lean{ramanujan\_of\_cover}, \lean{Ramified.decay}, \lean{decays\_auto}, \lean{exists\_steinberg}, \lean{Soergel.soergel}, \lean{gaps\_square}, \lean{exists\_tuning}, \lean{exists\_lower}, \lean{Steinberg.baseChange}, \lean{exists\_tower}, \lean{isTempered}: \at{GaussianModel/ArthurParameters/Ramified/Defs.lean}{78--87}; \at{GaussianModel/ArthurParameters/Ramified/HeckeBound.lean}{73, 162--213}, \at{GaussianModel/ArthurParameters/Ramified/Steinberg/PolynomialGrowth.lean}{28--114} \mkread; \at{GaussianModel/ArthurParameters/Ramified/CouplingGaps.lean}{173--174}, \at{GaussianModel/ArthurParameters/Ramified/TemperedCoupling.lean}{248}, \at{GaussianModel/ArthurParameters/Ramified/AffineWeylProductFactor.lean}{12}, \at{GaussianModel/ArthurParameters/Ramified/Soergel/HodgeEliasWilliamson.lean}{188--205}, \at{GaussianModel/ArthurParameters/Ramified/Steinberg/BaseChange.lean}{101--112}, \at{GaussianModel/ArthurParameters/Ramified/Steinberg/Main.lean}{23, 132, 161--164}, \at{GaussianModel/ArthurParameters/Ramified/Tempered/AdjointAutomorphisms.lean}{105, 166}, \at{GaussianModel/ArthurParameters/Ramified/Tempered/Main.lean}{60--65, 179--191}, \at{GaussianModel/ArthurParameters/Ramified/Tempered/TemperedOfDecay.lean}{85--87}, \at{GaussianModel/ArthurParameters/Ramified/Tempered/Generic.lean}{155--157} \mkstmt}

\subsection{Worked examples and remarks}\label{ss:arthur-remarks}

\begin{example}[$\SL_2$ and $\mathrm{Sp}_4$]\label{ex:arthur}
For $G=\SL_2$ over $\Q$ at a prime $p$, we have $\mathfrak g^\vee=\mathfrak{sl}_2$ and $g=\alpha^2$ for $\operatorname{diag}(\alpha,\alpha^{-1})\in\mathrm{PGL}_2(\C)$.
For the zero $\mathfrak{sl}_2$-triple ($d=0$), $u$ is arbitrary of modulus $1$, giving $|g|=1$ (Ramanujan--Petersson).
For a nonzero $\mathfrak{sl}_2$-triple ($d=\pm 2$), the condition $s_{\mathrm{aut}}(e)=e$ forces $u=1$, giving $g=p^{\pm 1}$ (the constant eigenfunction, excluded for cuspidal forms by genericity or the strict $\GL_2$ bound).

In $\mathfrak{so}_5$ (dual to $\mathrm{Sp}_4$), ordering the simple roots as $(\text{long},\text{short})$, Saito--Kurokawa lifts \cite{Kurokawa78} restricted to $\mathrm{Sp}_4$ have $(|g_1|,|g_2|)=(1,q^{1/2})$ (partition type $(2,2,1)$), while Howe--Piatetski-Shapiro lifts from $\mathrm{O}(2)$ \cite{HPS79} have $(q,1)$ (type $(3,1,1)$).
Neither is the principal triple $(q,q)$, and neither is generic, in accord with Theorem~\ref{thm:arthur}.
\end{example}

\begin{simpler}
In our reading (not in the repository), for split classical groups $\mathrm{Sp}_{2n}$ and split $\mathrm{SO}_m$ (not $\mathrm{Spin}_m$ nor exceptional groups), Arthur's endoscopic classification \cite{Arthur13} (with stabilization and M\oe glin--Waldspurger \cite{MW}), M\oe glin's description of unramified local packets, and $\GL_n$ Ramanujan (conditional on Section~\ref{sec:ramanujan}) should yield Theorem~\ref{thm:arthur}(a) without local shtukas, using Langlands's spectral decomposition and closedness of Arthur-form parameters.
In Step~5, Elias--Williamson \cite{EW14}, Barbasch--Moy \cite{BM94}, and Cowling--Haagerup--Howe \cite{CHH} are published theorems (unlike Inputs~M, L, and the Satake-cut input).
\end{simpler}

\begin{notread}
We read the full algebraic proof of Proposition~\ref{prop:arthur-sl2}, the top-level assemblies of Steps~1 and~3, the close-fields truncation, the gap-sweeping argument, and the Hecke-bound and polynomial-growth deductions in Step~5.
We read only the statements of parabolic induction, cover reduction, and spectral products in Step~1; the trace-matching part of cyclic base change; the Satake-cut and tuning constructions; the projective moduli carrier (Input~M), lamination and Rees-degeneration lemmas, and Lefschetz vanishing (Input~L) in Step~4; and Soergel's conjecture, Steinberg base change, Steinberg-vector existence, and the final temperedness criterion in Step~5.
The source notes above record the exact locations.
\end{notread}

\setcounter{section}{23}
\section{The section conjecture}\label{sec:section}

Let $X$ be a curve of genus at least two over $\Q$. By Faltings's theorem \cite{Faltings83} it has finitely many rational points.
Can one see them in the fundamental group of $X$?
Grothendieck \cite{Grothendieck83} conjectured that one can: the rational points should correspond exactly to the splittings of a certain exact sequence of profinite groups.
This is the \emph{section conjecture}, and it is open.
The source states it for every number field, for proper curves, for open curves and in a birational form.
We explain how it derives them, and we do not certify the derivation.

The argument is not self-contained.
It uses the theorems on cohomology and on abelian varieties of Sections~\ref{sec:motives} and~\ref{sec:abvar}, and two statements about curves that are themselves open in the literature.
We state both as propositions and say what we read of their proofs.

\subsection{Statements}\label{ss:sec-stmt}

Let $K$ be a number field, $X$ a smooth proper geometrically connected curve of genus $g$ over $K$, and $U\subset X$ a dense open subset.
The \'etale fundamental group $\pi_1(U)$ classifies the finite \'etale covers of $U$. It is an extension of the Galois group of $K$ \cite{SGA1}:
\begin{equation}\label{eq:homotopy-seq}
1\longrightarrow \pi_1(U_{\overline K})\longrightarrow \pi_1(U)\longrightarrow G_K\longrightarrow 1 .
\end{equation}
The group on the left depends only on $g$ and on the number of points removed over $\overline K$: it is the profinite completion of the fundamental group of a Riemann surface.
The arithmetic of $U$ is in the extension.

A rational point $x\in U(K)$ is a map $\Spec K\to U$. It induces a homomorphism $s_x\colon G_K\to\pi_1(U)$ that splits \eqref{eq:homotopy-seq}, and is determined up to conjugation by $\pi_1(U_{\overline K})$.
We call a continuous splitting of \eqref{eq:homotopy-seq} a \emph{section}, and consider sections up to this conjugation.

If a point $x\in X(K)$ has been removed from $U$, it also gives sections. They take values in the decomposition group of $x$, the stabiliser of a place above $x$ in the universal cover. Such sections are called \emph{cuspidal}.

\begin{example}[Three points removed]\label{ex:section-P1}
Let $U=\mathbb P^1\setminus\{0,1,\infty\}$ over $\Q$. The conjecture says that a section of $\pi_1(U)\to G_\Q$ either comes from exactly one rational number $t\ne0,1$, or is cuspidal and belongs to exactly one of the points $0,1,\infty$.
\end{example}

The curve $U$ is \emph{hyperbolic} if $2g-2+n>0$, where $n$ is the number of points of $X\setminus U$ over $\overline K$.

\begin{theorem}[\lean{Results.section\_conjecture\_theorem}]\label{thm:section}
Let $K$ be a number field and $X$ a smooth proper geometrically connected curve of genus $g$ over $K$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Proper form.)} If $g\ge2$, then $x\mapsto s_x$ is a bijection from $X(K)$ to the set of conjugacy classes of sections of $\pi_1(X)\to G_K$.
\item \textup{(Open form.)} If $U\subset X$ is open and hyperbolic, then $x\mapsto s_x$ is a bijection from $U(K)$ to the classes of sections that are not cuspidal. Every point of $X(K)$ outside $U$ has a cuspidal section, and every cuspidal section belongs to exactly one such point.
\item \textup{(Birational form.)} For every $g\ge0$, let $K(X)$ be the function field and $G_{K(X)}$ its absolute Galois group. Every point of $X(K)$ carries a section of $G_{K(X)}\to G_K$, and every section lies in the decomposition group of exactly one point of $X(K)$.
\end{enumerate}
\end{theorem}

\source{headline: \at{Results/Main.lean}{234--278}; \lean{SectionConjecture}, \at{AnabelianGeometry/SectionConjecture/Statement/Schemes.lean}{57--96}; \lean{OpenConjecture}, \lean{BirationalConjecture}, \at{AnabelianGeometry/SectionConjecture/OpenCurves/Statement.lean}{48--85}; assembly: \at{AnabelianGeometry/SectionConjecture/Statement/Main.lean}{10--12}; \mkread. The headline contains $51$ further statements, listed in Appendix~\ref{app:dict}. The proof uses one of them, a reciprocity law, whose proof is that of Step~3}

\begin{example}[A curve of genus two]\label{ex:section}
Let $X$ be the curve $y^2=x^5+x$ over $\Q$. It has good reduction at every odd prime, because the discriminant of $x^5+x$ is $2^8$.

Its rational points are easily found. Write $x=u/v$ in lowest terms with $v\ge1$. Then
\begin{equation}\label{eq:genus-two}
(yv^3)^2=u\,v\,(u^4+v^4).
\end{equation}
The right side is an integer and the left side is the square of a rational number, so $yv^3$ is an integer. Since $v\ge1$ and $u^4+v^4>0$, also $u\ge0$. The three factors on the right are pairwise coprime, so each of them is a square. Fermat proved that $u^4+v^4$ is a square only if $uv=0$. Since $v\ge1$, we get $u=0$.
Hence $X(\Q)=\{(0,0),\infty\}$, and Theorem~\ref{thm:section}(a) says that $\pi_1(X)\to G_\Q$ has exactly two sections up to conjugation.
\end{example}

\begin{keyidea}
\emph{Remove the point before it is known.}
If a section $s$ comes from a point $x$, there is also the group $\pi_1(X\setminus\{x\})$, the fundamental group of a curve with a puncture. This group can be constructed from $s$ alone, whether or not $x$ exists.
So a section $s$ gives a group $E_s$ which behaves in every respect like the fundamental group of a punctured curve.
One then shows that $E_s$ \emph{is} the fundamental group of a punctured curve $Y\setminus\{y\}$ over $K$. The natural map $E_s\to\pi_1(X)$ comes from a map of curves $Y\to X$, by a theorem of Mochizuki, and the image of the puncture $y$ is the point $x$.

To recognise $E_s$ one uses Galois representations. The homology of $E_s$ gives $\ell$-adic representations of $G_K$. Locally, at almost all places, they come from curves, and so their Frobenius eigenvalues are as Weil's theorem prescribes. The theorems of Sections~\ref{sec:motives} and~\ref{sec:abvar} then say that they come from abelian varieties over $K$.
\end{keyidea}

\subsection{Step 1: the punctured group attached to a section}\label{ss:sec-spine}

Let $g\ge2$ and let $s\colon G_K\to\pi_1(X)$ be a section.
It is convenient to replace points by valuations. Let $F=K(X)$, let $F^{\mathrm{unr}}$ be its maximal extension unramified at all points of $X$, so that $\pi_1(X)=\Gal(F^{\mathrm{unr}}/F)$.
A \emph{$K$-place} of $F^{\mathrm{unr}}$ is a nontrivial valuation of $F^{\mathrm{unr}}$ which is trivial on $K$. Its restriction to $F$ is a closed point of $X$.

\emph{What has to be shown} is that $s(G_K)$ fixes exactly one $K$-place $w$.
For then let $x\in X$ be the closed point below $w$. The stabiliser of $w$ is isomorphic to the Galois group of the residue field of $x$, a subgroup of $G_K$. As it contains $s(G_K)$, which maps onto $G_K$, the residue field is $K$. So $x\in X(K)$ and $s=s_x$.

\emph{The group $E_s$.}
Consider the family of curves $X\setminus\{x\}$, with $x$ moving over $X$: it is the projection of $X\times X$ minus the diagonal to one factor.
Its fundamental group is an extension of $\pi_1(X)$ by the fundamental group of a curve of genus $g$ with one puncture. Pull this extension back along $s$. The result is an extension
\begin{equation}\label{eq:Es}
1\longrightarrow\Delta\longrightarrow E_s\longrightarrow G_K\longrightarrow1,
\end{equation}
in which $\Delta$ is the profinite completion of the group with generators $a_1,b_1,\dots,a_g,b_g,c$ and the relation $\prod_i[a_i,b_i]\,c=1$. The loop around the puncture is $c$. Let $I\subset\Delta$ be the closed subgroup it generates.
There is a surjection $\beta\colon E_s\to\pi_1(X)$ over $G_K$, which fills in the puncture.

Two properties are used later.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Every $s(\sigma)$, $\sigma\in G_K$, lifts to an element of $E_s$ which normalises $I$.
\item Let $v$ be a place of $K$ at which $s$ comes from a local point $x_v\in X(K_v)$. Then, over $G_{K_v}$, the group $E_s$ is $\pi_1(X_{K_v}\setminus\{x_v\})$, and $I$ is the inertia group at $x_v$.
\end{enumerate}

\source{\lean{FieldForm}, \at{AnabelianGeometry/SectionConjecture/Statement/FunctionFields.lean}{11--18, 35--40}; \lean{SchemesToFields}, \at{AnabelianGeometry/SectionConjecture/SchemesToFields/Main.lean}{198}; \lean{exists\_ext}, \at{AnabelianGeometry/SectionConjecture/ExtensionOfASection/GroupTheory.lean}{150--166}, \at{AnabelianGeometry/SectionConjecture/ExtensionOfASection/Main.lean}{94--113}; \lean{IsType}, \at{AnabelianGeometry/SectionConjecture/Statement/FundamentalGroups.lean}{27--28, 132--133, 161--168}; assembly \mkread, the construction and the specialisation argument for (ii) \mkstmt. The source works with function fields and quotients of Galois groups; the family $X\times X\setminus\mathrm{Diag}\to X$ is the geometric form of its construction}

\subsection{Step 2: local points at almost all places}\label{ss:sec-local}

For almost all places $v$ of $K$, the curve $X$ has good reduction at $v$ and the residue characteristic is at least $5$.
At such a place the source uses the following statement, a case of the $p$-adic section conjecture.
It is open in the literature. The birational form of the $p$-adic conjecture is a theorem of Koenigsmann \cite{Koenigsmann05}, and Pop and Stix \cite{Stix10,PopStix} have results on valuations and on the index.

\begin{proposition}[\lean{PadicSection.goodReductionForm}]\label{prop:padic-sec}
Let $p\ge5$, let $k$ be a finite extension of $\Qp$, and let $X$ be a curve over $k$ of genus at least $2$ with good reduction. Then every section of $\pi_1(X)\to G_k$ is the section of exactly one point of $X(k)$.
\end{proposition}

So the given section $s$ has a local point $x_v$ at almost all places $v$, and property (ii) applies there.

The proof of the proposition has four parts. We read how they fit together, and one of them.
Let $s$ be a section over $k$. A \emph{neighbourhood} of $s$ is a finite \'etale cover $X'\to X$ such that $s$ takes values in $\pi_1(X')$. If $s$ comes from a point, that point lifts to every neighbourhood.
Conversely, if every neighbourhood has a $k$-point, a limit gives a point for $s$.
So we want points on the neighbourhoods. We say that a curve over $k$ has \emph{index prime to $\ell$} if it has a point over an extension of $k$ of degree prime to $\ell$.

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Primes $\ell\ne2,p$.} Every neighbourhood of $s$ has index prime to $\ell$. This is related to a theorem of Stix \cite{Stix10}.
\item \emph{A class modulo $p$ vanishes.} Suppose $k$ contains the $p$-th roots of unity and let $z$ be a $k$-point of $X$. Then the class of $z$ in $H^2(\pi_1(X),\mu_p)$ becomes trivial when it is pulled back by $s$. This is the count explained below.
\item \emph{The prime $p$.} From (2), applied to all points over all finite extensions of $k$, every neighbourhood of $s$ has index prime to $p$. The classical relatives are the theorems of Roquette and Lichtenbaum on Brauer groups of curves \cite{Roquette66,Lichtenbaum69}.
\item \emph{A point.} Points over extensions of degree prime to $p$ approximate $s$. The source studies the punctured groups of Step~1 for these points through their $p$-adic Hodge theory, passes to the limit, and obtains a $k$-point.
\end{enumerate}

Part (4) uses a theorem that recognises curves over $p$-adic fields by their groups. We state its content in words.
Let $p$ be odd, let $k$ be a finite extension of $\Qp$, and let $E$ be an extension of $G_k$ by the pro-$p$ fundamental group $\Delta$ of a surface with at least one puncture and negative Euler characteristic.
Suppose that $G_k$ acts on the loops around the punctures through the cyclotomic character, up to conjugation, that the homology of every open subgroup of $\Delta$ is Hodge--Tate with weights $0$ and $1$ only, and that no conjugacy class of maximal procyclic subgroups of $\Delta$, apart from those of the punctures, has a finite orbit under $E$.
The last condition excludes nodes in the reduction. Then $E$ is the fundamental group of a punctured curve over $k$, with its geometric part replaced by the largest pro-$p$ quotient.

So there is a curve before one knows a point on it.
In the application, $E$ is obtained in the same way from the group $E_s$ of Step~1, and the limit in (4) serves to verify the Hodge--Tate condition. A curve is thereby attached to the section, and its puncture gives the point.
We know no such theorem in the literature.
\source{\lean{NonsplitLocalTheoremAtLeastOneCusp}, \at{AnabelianGeometry/AbsoluteGrothendieckConjecture/NonsplitLocalTheorem/Statement.lean}{13--21, 49--53}; the condition on orbits, \at{AnabelianGeometry/AbsoluteGrothendieckConjecture/ClosedSurfaceGroups/Statement02.lean}{15--18}; \mkstmt. The use: \at{AnabelianGeometry/PadicSection/RationalPoint/ExistenceUniqueness.lean}{13--24}, \mkread}

\paragraph{The count.}
We explain (2), which rests on a pretty numerical contradiction.
Suppose the class of $z$ does not vanish on $s$. Choose a prime $\ell$ with $\ell\equiv1$ modulo $p$ but not modulo $p^2$.

\emph{Covers.}
Good reduction supplies a finite \'etale cover $Z$ of $X$ and a finite \'etale double cover $Z'\to Z$ of the following kind. In the analytic space of $Z$ over the completion of $\overline k$, there is one point $v$, of the type that corresponds to a component of a reduction, such that $Z'\to Z$ splits completely outside $v$ and does not split at $v$. We extend $v$ to a valuation of the algebraic closure of the function field of $X$, denoted by the same letter.
Topologically, $Z'$ is two copies of $Z$ joined at one point.

Now adjoin a $p$-th root $y$ of a nonzero function on $Z$ over $\overline k$, chosen so that this cover splits completely at $v$. It gives covers $Z_y$ of $Z$ and $Z'_y$ of $Z'$, and over $v$ there are $p$ points instead of one. So $Z'_y$ is two copies of $Z_y$ joined at $p$ points, and this creates $p-1$ independent loops.

\emph{Characteristic polynomials.}
Let $\gamma$ be a Galois element that fixes the function field of $Z'$.
We assume that $\gamma$ fixes $v$, that it generates a pro-$\ell$ group, and that it moves some root of unity of order prime to $p$. For $\gamma=1$ the identities below are false.
We also assume that $\gamma(y)/y$ is a function on $Z$ over $\overline k$, so that $\gamma$ acts on the cohomology of all four curves over $\overline k$.
Let $P,P',P_y,P'_y$ be its characteristic polynomials on the $\ell$-adic cohomology $H^1$ of $Z,Z',Z_y,Z'_y$. The picture suggests, and the source proves, that
\begin{equation}\label{eq:excision}
P'\,b_1=P^2\,b_2,\qquad
P'_y\,b_3=(T-1)^{p-1}\,P_y^{\,2}\,b_4 ,
\end{equation}
where $b_1,\dots,b_4$ are polynomials with $b_j(1)\ne0$. The second identity assumes that $y$ is not itself a function on $Z$ over $\overline k$.
The $b_j$ belong to a finite set which depends on $\gamma$ and on a bound for the degrees, but not on $y$.
The factor $(T-1)^{p-1}$ comes from the $p-1$ loops, on which $\gamma$ acts trivially.

\emph{Along the section.}
Let $G$ be the absolute Galois group of the function field of $X$, and let $S\subset G$ be the inverse image of $s(G_k)$.
For a point $x$ of $X$ over $\overline k$, let $y(x)$ be the root that belongs to $x$: $y(x)^p$ is a function over $\overline k$ on a fixed finite \'etale cover $Z_0$ of $X$, and its divisor is the pullback of $x$ modulo $p$. The covers $Z$ and $Z'$ are taken above $Z_0$. Because $Z\to X$ is \'etale, the pullback of $x$ to $Z$ has multiplicity $1$ at every point above $x$, so $y(x)$ is not a function on $Z$ over $\overline k$.
There are two choices of the covers $Z,Z'$ and of $v$, made in advance, such that for every $x$ the cover given by $y(x)$ splits completely at $v$ for at least one of them.

For each choice the covers $Z_{y(x)}$ and $Z'_{y(x)}$ are described by two $\ell$-adic representations $R$ and $R'$ of an open subgroup $G'$ of $G$ whose index is prime to $p$, namely the subgroup that fixes the constants in the function field of $Z$. They are ramified only above $z$.
This means the following. Let $\varepsilon$ be an element of $G'$ which generates a pro-$\ell$ group and fixes a place above $x$, and let $\gamma$ be as above with the same action on $\overline k$ as $\varepsilon$.
Then $\gamma$ also fixes $x$, the quotient $\gamma(y(x))/y(x)$ is a function on $Z$ over $\overline k$, and $P_{y(x)}=P\cdot\chi_{R(\varepsilon)}$, $P'_{y(x)}=P'\cdot\chi_{R'(\varepsilon)}$, where $\chi$ denotes the characteristic polynomial.

By (1) there is an element $\delta$ of $S\cap G'$, as close to the identity as we like, which generates a pro-$\ell$ group, moves some root of unity of order prime to $p$, and is a limit of elements $\varepsilon$ as above with the same action on $\overline k$ as $\delta$.
For one of the two choices of the covers, $\delta$ is still a limit of those $\varepsilon$ for which $y(x)$ splits at $v$. We keep this choice.

Fix \emph{one} $\gamma$ with the same action on $\overline k$ as $\delta$. It exists because $v$ is chosen so that its restriction to the function field of $Z'$ over $\overline k$ is fixed by every element of $G$ that fixes the function field of $Z'$. This fixes $P$ and $P'$. It also fixes the finite set of the $b_j$, because the degrees of $P\chi_{R(\varepsilon)}$ and $P'\chi_{R'(\varepsilon)}$ do not depend on $\varepsilon$.
For each of the elements $\varepsilon$ the second identity in \eqref{eq:excision} says that $P'\chi_{R'(\varepsilon)}\,b_3=(T-1)^{p-1}P^2\chi_{R(\varepsilon)}^2\,b_4$.
Since there are finitely many pairs $(b_3,b_4)$, one pair occurs for elements $\varepsilon$ arbitrarily close to $\delta$, and the identity holds for $\delta$ as well.

Let $\mu$ and $\mu'$ be the multiplicities of the root $1$ in $\chi_{R(\delta)}$ and $\chi_{R'(\delta)}$. Compare orders at $T=1$ in this identity and in $P'b_1=P^2b_2$, and subtract:
\begin{equation}\label{eq:excision-mult}
\mu'=(p-1)+2\mu .
\end{equation}
It is important to pass to the limit in the polynomial identity and to compare multiplicities afterwards, since a multiplicity can jump in a limit.

On the other hand, each of $R$ and $R'$ is a direct sum of representations on which loops around $z$ act by scalars that are $p$-th roots of unity, not all equal to $1$. If the class of $z$ does not vanish on $s$, it follows that every subspace of such a summand that is stable under $S\cap G'$ has dimension divisible by $p$.
For $\delta$ close to the identity this makes $\mu$ and $\mu'$ divisible by $p$.
But then \eqref{eq:excision-mult} says that $p$ divides $p-1$, a contradiction.

\source{assembly: \at{AnabelianGeometry/PadicSection/Composition.lean}{12--55}; the statements of the parts: \at{AnabelianGeometry/PadicSection/IntermediateStatements.lean}{16--98}, \at{AnabelianGeometry/PadicSection/RationalPoint/Statements.lean}{61--97}, \at{AnabelianGeometry/PadicSection/Index/Main.lean}{44--60}; the double cover: \lean{IsDoubleCoverAt}, \at{AnabelianGeometry/PadicSection/Excision/Defs.lean}{104--110}; \eqref{eq:excision}: \lean{excisionFormula}, \at{AnabelianGeometry/PadicSection/Excision/Main.lean}{26--64}; \eqref{eq:excision-mult} and the limit: \at{AnabelianGeometry/PadicSection/EigenvalueCount/Comparison.lean}{81--155}; the count: \at{AnabelianGeometry/PadicSection/EigenvalueCount/Main.lean}{14--62}; divisibility: \at{AnabelianGeometry/PadicSection/EigenvalueCount/Statements.lean}{14--33, 47--51}; the two choices of covers, the approximation and the choice of $\gamma$: \at{AnabelianGeometry/PadicSection/EigenvalueCount/Statements.lean}{34--41, 60--72}; \mkread\ for the assembly, the count, and the way \eqref{eq:excision} is assembled; the other parts and the inputs of the count \mkstmt. The picture of two copies joined at a point is ours, \mkinf, from the definition of the double cover}

\subsection{Step 3: the group \texorpdfstring{$E_s$}{Es} is the group of a curve}\label{ss:sec-global}

We now know that $E_s$ is the fundamental group of a punctured curve over $K_v$, for almost all $v$. We want such a curve over $K$.

\paragraph{The representations in $E_s$.}
Let $R\subset E_s$ be an open subgroup, and $K_R$ the finite extension of $K$ whose Galois group is the image of $R$.
Put
\begin{equation}\label{eq:layer-coh}
H^1_\ell(R)=\{\,h\in\operatorname{Hom}(R\cap\Delta,\Ql):\ h=0\text{ on the loops around punctures}\,\},
\end{equation}
where $\operatorname{Hom}$ means continuous homomorphisms.
The group $G_{K_R}$ acts on it and on its dual, the homology. If $E_s$ is the group of a curve, $R$ corresponds to a cover of the curve, and $H^1_\ell(R)$ is the cohomology of its smooth compactification.

At a place where $E_s$ comes from a curve, this holds locally. So at almost all places the representation is unramified, and by Weil's theorem for curves \cite{Weil48} the polynomial of arithmetic Frobenius on the dual (equivalently, of geometric Frobenius on $H^1_\ell(R)$) has integer coefficients which do not depend on $\ell$, and roots of absolute value $q^{1/2}$.

\paragraph{They come from abelian varieties.}
By Section~\ref{sec:motives} and Section~\ref{sec:abvar}, a representation with these properties, here the dual of $H^1_\ell(R)$, comes from an abelian variety over $K_R$: after semisimplification it is a sum of pieces of Tate modules.
By Faltings's theorems on the Tate conjecture and on semisimplicity \cite{Faltings83}, and because every abelian variety is a quotient of a Jacobian, the trace of Galois on $H^1_\ell(R)$ is then a rational combination of traces on the cohomology of curves,
\begin{equation}\label{eq:corr-trace}
g\longmapsto \tr\bigl(B\,g\mid H^1(C,\Ql)\bigr),
\end{equation}
where $C$ is a finite union of smooth projective curves and $B$ is a rational combination of correspondences that commutes with the Galois action. We call \eqref{eq:corr-trace} a \emph{correspondence trace}.

\paragraph{They determine a curve.}
The last ingredient recognises fundamental groups of curves by such traces. It too is open in the literature. We state the direction that is used.

\begin{proposition}[from \lean{EulerProductWidestForm}]\label{prop:curve-criterion}
Let $1\to\Delta\to E\to G_K\to1$ be an extension of profinite groups, where $\Delta$ is the profinite fundamental group of a surface of genus $g$ with $n$ punctures, $2g+n\ge3$, and the conjugacy classes of loops around the punctures are preserved by $E$.
Suppose that for infinitely many primes $\ell$, and for every open subgroup $R\subset E$, the trace of $G_{K_R}$ on $H^1_\ell(R)$ agrees with a correspondence trace on a dense subset of $G_{K_R}$.
Then $E$ is the fundamental group of a hyperbolic curve over $K$, and the loops correspond to its punctures.
\end{proposition}

By the Chebotarev theorem the hypothesis may be checked on Frobenius elements.

The proof of Proposition~\ref{prop:curve-criterion} uses the local recognition theorem of Step~2 again. It also uses, over function fields of curves over finite fields, the Langlands correspondence for $\GL_n$~\cite{Lafforgue}, Deligne's bounds for Frobenius eigenvalues~\cite{WeilII}, and the Tate conjecture for homomorphisms between Jacobians~\cite{Zarhin75}. The source proves the versions it needs. These are theorems of the literature, and we count them among the inputs.
\source{\lean{purityMain\_LC}, \lean{purityMain\_W2}, \at{AnabelianGeometry/Foundations/GaloisRepresentations/Purity/MainTheorems.lean}{191--192, 213--214}; \lean{ZarhinJacobianStatement}, \at{AnabelianGeometry/Foundations/AbelianVarieties/ThetaStatements/Constants.lean}{44--59}; \mkstmt}

Apply the proposition to $E_s$. There are a curve $Y$ over $K$, a rational point $y$, and an isomorphism
\begin{equation}\label{eq:alpha}
\alpha\colon\pi_1(Y\setminus\{y\})\ \xrightarrow{\ \sim\ }\ E_s
\end{equation}
over $G_K$, which carries the inertia group of $y$ to $I$.

\source{local points: \at{AnabelianGeometry/SectionConjecture/FundamentalGroups/LocalPoints.lean}{40}, \at{AnabelianGeometry/SectionConjecture/AlmostAllPlaces/LocalPointsAndRamification.lean}{66--105}; \eqref{eq:layer-coh}: \at{AnabelianGeometry/ReciprocityLaw/Defs.lean}{107--121}; Weil polynomials: \lean{Step.GoodReduction}, \at{AnabelianGeometry/ReciprocityLaw/IntermediateStatements.lean}{51--54}; assembly: \at{AnabelianGeometry/ReciprocityLaw/FunctionField.lean}{54--56}, \at{AnabelianGeometry/ReciprocityLaw/LocalToGlobal.lean}{13--34}; abelian varieties: \at{AnabelianGeometry/ReciprocityLaw/GaloisRepresentations/Statements.lean}{49}, \at{AnabelianGeometry/ReciprocityLaw/GaloisRepresentations/WeilPolynomials.lean}{156--166}; \eqref{eq:corr-trace}: \at{AnabelianGeometry/ReciprocityLaw/Motives/Traces.lean}{52--100}, \at{AnabelianGeometry/ReciprocityLaw/Motives/Main.lean}{8--18}; Proposition~\ref{prop:curve-criterion}: \at{AnabelianGeometry/ProPGrothendieckConjecture/Monodromy/MainPart04.lean}{9--17}, \at{AnabelianGeometry/ProPGrothendieckConjecture/Monodromy/MainPart05.lean}{7--12}. The full statement is an equivalence and allows a second kind of trace. Assemblies \mkread, inputs \mkstmt}

\subsection{Step 4: from the curve to the point}\label{ss:sec-point}

Compose $\alpha$ with the map $\beta$ of Step~1:
\begin{equation}\label{eq:hom-comp}
\pi_1(Y\setminus\{y\})\ \xrightarrow{\ \alpha\ }\ E_s\ \xrightarrow{\ \beta\ }\ \pi_1(X).
\end{equation}
This is a surjective homomorphism over $G_K$ between fundamental groups of hyperbolic curves.
By Mochizuki's theorem \cite[Theorem~A]{Mochizuki99}, it is induced by a dominant map $\varphi\colon Y\setminus\{y\}\to X$, which extends to $Y$ because $X$ is proper.

Put $x=\varphi(y)$. It is a rational point of $X$, since $y$ is.
We claim that $s=s_x$. By property (i), each $s(\sigma)$ lifts to an element of $E_s$ that normalises $I$, the inertia group of $y$.
In a hyperbolic curve a puncture of the universal cover is determined by its inertia group. So the lift fixes a place above $y$, and $s(\sigma)$ fixes the place $w$ below it, which lies over $x$.
This place does not depend on $\sigma$. Hence $s(G_K)$ fixes $w$, and by Step~1 the section is $s_x$.

\emph{Uniqueness.} Suppose that $s(G_K)$ fixed two different places.
If they agreed on every neighbourhood of $s$ (defined over $K$ as in Step~2), they would agree on the fixed field of $s(G_K)$, hence be conjugate under $s(G_K)$, and so be equal.
So they lie over two different points of $X'(K)$ for some neighbourhood $X'$ of $s$.
Take a place $v$ at which $X'$ has good reduction, with residue characteristic at least $5$. Then two points of $X'(K_v)$ belong to the same section, against Proposition~\ref{prop:padic-sec} for $X'$. This proves part (a).

\emph{Open curves and the birational form.}
Let $U$ be an open hyperbolic curve and $s$ a section for it.
Take the finite \'etale covers $U'$ of $U$ through which $s$ factors and whose compactifications have genus at least $2$.
On each compactification $X'$, part~(a) gives one rational point, and by uniqueness these points are compatible with each other. In the limit they define a place fixed by $s$.
Its image in $X$ is a rational point, in $U$ or among the points removed. This proves (b).
For (c) one removes more and more points from $X$.

\source{\at{AnabelianGeometry/SectionConjecture/AlmostAllPlaces/LocalPointsAndRamification.lean}{107--163}; \lean{section\_hom}, \at{AnabelianGeometry/ReciprocityLaw/Layers/MochizukiHomTheorem.lean}{10--25}; \at{AnabelianGeometry/SectionConjecture/OpenCurves/Main.lean}{6--18}, \at{AnabelianGeometry/SectionConjecture/OpenCurves/Composition.lean}{12--15}, \at{AnabelianGeometry/SectionConjecture/OpenCurves/HyperbolicCover.lean}{126}, \at{AnabelianGeometry/SectionConjecture/OpenCurves/Limit.lean}{115}, \at{AnabelianGeometry/SectionConjecture/OpenCurves/FunctionFieldForm.lean}{164--166}; composition \mkread, inputs \mkstmt}

\subsection{What to check first}\label{ss:sec-remarks}

Two statements are open in the literature, and an independent reader should begin with them: the $p$-adic section statement, Proposition~\ref{prop:padic-sec}, and the recognition of curves by traces, Proposition~\ref{prop:curve-criterion}.
Both use the local recognition theorem of Step~2, which is therefore the first thing to examine.
For the first, the count in Step~2 can be checked by hand once \eqref{eq:excision}, the properties of $R$ and $R'$, the two choices of covers and the divisibility by $p$ are granted.
The third large input is the characterisation of abelian varieties in Section~\ref{sec:abvar}.
Mochizuki's theorem is in the literature and applies as it stands, because $K$ embeds in a $p$-adic field.

\begin{simpler}
The uniqueness in Step~4 does not need the $p$-adic statement.
The map $x\mapsto s_x$ is injective on the rational points of a proper hyperbolic curve over a number field. This is classical: it follows from the theorem of Mordell and Weil, by the Kummer map of the Jacobian \cite{Grothendieck83}.
Apply it to every neighbourhood of $s$. It shows that the points of the neighbourhoods attached to $s$ are unique. Two places fixed by the image of $s$ therefore agree on its fixed field, the union of the fields of the neighbourhoods. Extensions of that place are conjugate under the image of $s$. As each is fixed, they coincide.
\end{simpler}

\begin{notread}
We read only the statements of the following: in Step~1, the passage from schemes to function fields, the construction of $E_s$ and property (ii); in Step~2, parts (1), (3) and (4) with the local recognition theorem, and in the count the covers, the local systems and the divisibility; in Step~3, the statement on Weil polynomials, the theorem on abelian varieties, and Proposition~\ref{prop:curve-criterion}; in Step~4, the source's own proof of Mochizuki's theorem, and the covers and the limit for open curves.
\end{notread}

\setcounter{section}{24}
\section{The \texorpdfstring{$p$}{p}-curvature conjecture}\label{sec:pcurv}

When does a linear differential equation have only algebraic solutions?
Compare the two equations
\begin{equation}\label{eq:two-ode}
3(x+1)\,y'=y,\qquad\qquad y'=y .
\end{equation}
The first has the solution $(1+x)^{1/3}$, which is algebraic over $\Q(x)$. The second has the solution $e^x$, which is not.

The difference can be seen modulo primes. Let $p$ be a prime, and look for solutions in $\F_p[x]$.
If $p\ne3$, there is an integer $m\ge1$ with $3m\equiv1$ modulo $p$, and $(1+x)^m$ solves the first equation modulo $p$.
But the second equation has no nonzero solution in $\F_p[x]$, since $y'$ has smaller degree than $y$.

Grothendieck conjectured that this is a general principle: a linear differential equation has a full set of algebraic solutions if and only if it has a full set of polynomial solutions modulo $p$, for almost all $p$.
The conjecture is open in the literature. Katz \cite{Katz72} proved it for the equations satisfied by periods of families of algebraic varieties. The source states it in general.
This section explains the argument. It ends with an auxiliary function in the manner of Stepanov, which we prove in full.

\subsection{Statements}\label{ss:pcurv-stmt}

\paragraph{The $p$-curvature.}
Consider a system of $r$ equations
\begin{equation}\label{eq:sys}
q(x)\,Y'(x)=A(x)\,Y(x),\qquad q\in\mathcal O_K[x],\quad A\in M_r(\mathcal O_K[x]),\quad q(0)\ne0,
\end{equation}
over the ring of integers of a number field $K$. Let $Y\in \GL_r(K[[x]])$ be the fundamental matrix, normalised by $Y(0)=I$.
Differentiate repeatedly. By induction on $k$,
\begin{equation}\label{eq:Hk}
q^k\,Y^{(k)}=H_k\,Y,\qquad H_0=I,\quad H_{k+1}=q\,H_k'+H_k\,(A-k\,q').
\end{equation}
Now reduce modulo $p$, or modulo a prime ideal above $p$. In characteristic $p$ the $p$-th derivative of every polynomial is zero. So if there are $r$ polynomial solutions with nonzero determinant, then $H_p\equiv0$.
The matrix $-q^{-p}H_p$ modulo $p$ is the \emph{$p$-curvature} of the system, that is, of the connection $\nabla=d/dx-A/q$, whose horizontal sections are the solutions. It measures the obstruction to having enough solutions, and by a theorem of Cartier \cite[Theorem~5.1]{Katz70} it is the only one.

In general, let $X$ be a smooth variety, $E$ a vector bundle on $X$ and $\nabla$ an integrable connection on $E$.
In characteristic $p$, if $D$ is a derivation, so is its $p$-th iterate $D^p$. The $p$-curvature is
\begin{equation}\label{eq:pcurv-def}
\psi_p(D)=\nabla_D^{\,p}-\nabla_{D^p}.
\end{equation}
It is a linear map on $E$: the derivatives cancel. For $D=d/dx$ on the line, $D^p=0$, and for $\nabla=d/dx-A/q$ we get back the matrix $-q^{-p}H_p$ above.

\paragraph{Reduction modulo $p$.}
Let $X$ be over a field $k$ of characteristic zero, which may not be a number field.
Choose an affine open subset of $X$ on which $E$ is free. The equations of this open set and the matrices of $\nabla$ involve finitely many elements of $k$. They are therefore defined over a ring $R\subset k$ that is finitely generated over $\Z$, and we include in $R$ the inverses of the denominators that occur. This is a \emph{model}, and it may be reduced modulo every large prime $p$.
We say that the $p$-curvatures \emph{vanish for almost all $p$} if $\psi_p\equiv0$ modulo $p$ on some model, for all large $p$. This does not depend on the model.

\paragraph{The Galois group.}
Let $L$ be the function field of $X$ and $V$ the $L$-vector space of dimension $r$ given by $E$.
The connection also acts on duals, direct sums and tensor products of $V$.
The \emph{differential Galois group} $G_{\mathrm{gal}}\subset\GL(V)$ is the algebraic group that preserves every subspace stable under $\nabla$ in every space constructed from $V$ in this way.
It is finite exactly when the solutions are algebraic.

\begin{theorem}[\lean{Results.p\_curvature\_theorem}]\label{thm:pcurv}
Let $X$ be a smooth integral scheme of finite type over a field $k$ of characteristic zero, and $(E,\nabla)$ a vector bundle of rank $r$ on $X$ with an integrable connection.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \textup{(Grothendieck.)} The $p$-curvatures vanish for almost all $p$ if and only if $(E,\nabla)$ becomes trivial on a finite \'etale cover of $X$.
\item \textup{(Katz.)} The Lie algebra of $G_{\mathrm{gal}}$ is the smallest Lie algebra of an algebraic subgroup of $\GL(V)$ which contains the $p$-curvatures modulo $p$ for almost all $p$.
\end{enumerate}
\end{theorem}

\source{headline: \at{Results/Main.lean}{280--286}; its statements: \at{PCurvature/GrothendieckKatz/Statement.lean}{20--92, 135--166}, \at{PCurvature/GrothendieckKatz/Final.lean}{6--14}; \eqref{eq:Hk}: \at{PCurvature/Statement/Curvature.lean}{8--13}, \at{PCurvature/Statement.lean}{10--15}; \mkread. In (b) the source requires the stable subspaces to be preserved after every extension of scalars, and allows the model to depend on the subgroup. The headline also contains the forms of (a) over function fields, in coordinates and on the line, and the independence of the model}

One direction of (a) is easy. If $(E,\nabla)$ is trivial on a finite \'etale cover, reduce the cover and its horizontal sections modulo $p$: the $p$-curvature vanishes on the cover, hence on $X$.
The content is the converse.

\begin{example}[The two equations]\label{ex:pcurv}
Let $q=m(x+1)$ and $A=1$, so that $Y=(1+x)^{1/m}$. Here \eqref{eq:Hk} gives $H_k=\prod_{j=0}^{k-1}(1-jm)$.
If $p$ does not divide $m$, one of the factors with $0\le j<p$ is divisible by $p$, and $H_p\equiv0$. So the $p$-curvature vanishes for all $p\nmid m$.
For $q=1$, $A=1$, we have $H_k=1$ for all $k$. The $p$-curvature of $y'=y$ never vanishes.
\end{example}

\begin{keyidea}
\emph{Make the differential equation look as if it came from geometry.}
For an equation satisfied by periods, the solutions modulo $p$ come with a Frobenius map, whose eigenvalues are algebraic numbers with known absolute values. In general there is no variety and no such structure.

The source constructs it. First it shows that the monodromy matrices have algebraic entries, by a transcendence argument. So the system has Galois conjugates, and for many $p$ these carry Frobenius matrices.
The eigenvalues of Frobenius, suitably normalised, are then of absolute value $1$ at every place. By Kronecker's theorem they are roots of unity, of an order $M$ that does not depend on $p$.
This is a very strong condition on the solutions modulo $p$, and an auxiliary function turns it into an algebraic relation in characteristic zero.
\end{keyidea}

\subsection{Step 1: two reductions}\label{ss:pcurv-red}

\paragraph{From varieties to the line.}
The statement (a) can be checked at the generic point of $X$. One treats the variables one at a time, and specialises the coefficients to algebraic numbers. This leads to a system \eqref{eq:sys} on the line, over a number field.
It is then enough to treat \emph{irreducible} systems, those for which the $r^2$ entries of $Y$ are linearly independent over $\C(x)$.

A theorem of Katz \cite[Theorem~13.0]{Katz70} controls the singularities. If the $p$-curvatures vanish, or are only nilpotent, for almost all $p$, then the singularities are regular with rational exponents. When they vanish there are no logarithms, and near a singular point $s$ the solutions have the form
\begin{equation}\label{eq:tame}
H(x-s)\,(x-s)^{E},\qquad E\ \text{diagonal with rational entries},
\end{equation}
where $H$ is a matrix of power series, and similarly at $\infty$. So the monodromy around each singular point has finite order. We call such systems \emph{tame}.
Finally, the coefficients of $Y$ have small denominators: those of the first $n$ coefficients divide an integer $\le C^n$. The solutions are $G$-functions \cite{Andre89}.

The reduction to irreducible systems contains a theorem on integrals. When $S$ has an invariant subsystem, one knows by induction that the subsystem and the quotient have algebraic solutions. The remaining entries of $Y$ are integrals of algebraic functions, and such integrals are usually transcendental, as $\log(1+x)=\int dx/(1+x)$ shows.
Vanishing $p$-curvature gives more than small denominators. Call $u=\sum u_nx^n$ \emph{almost integral} if there is an $M\ge1$ such that
\begin{equation}\label{eq:almost-integral}
M^{n+1}\,\Bigl(\prod_{q\le n}q^{\lfloor n/(q(q-1))\rfloor}\Bigr)u_n\quad\text{is an algebraic integer for every }n,
\end{equation}
where $q$ runs over primes. The coefficient $\pm1/n$ of $\log(1+x)$ violates this when $n$ is a large prime. A system over a number field has vanishing $p$-curvatures for almost all $p$ if and only if the entries of $Y$ are almost integral.
The theorem says that an almost integral series whose derivative is algebraic is itself algebraic.

\source{\at{PCurvature/GrothendieckKatz/Main.lean}{14--31}, \at{PCurvature/GrothendieckKatz/Fields/Induction.lean}{111--127}, \at{PCurvature/ReductionToIrreducible/Main.lean}{9--33}; \lean{Flat.tame}, \at{PCurvature/KatzTheorems/Main.lean}{34--43}; \lean{Flat.isG}, \at{PCurvature/Basic/ZeroCurvature.lean}{218}; \eqref{eq:almost-integral}: \at{PCurvature/Basic/ZeroCurvature.lean}{13, 61, 213}; the theorem on integrals: \lean{AlmostIntegral.isAlgebraic}, \at{PCurvature/AbelianIntegrals/Main.lean}{52}, used in \at{PCurvature/ReductionToIrreducible/StableProjector.lean}{134--145}; definitions: \at{PCurvature/Defs.lean}{17--66}; assembly and definitions \mkread, the rest \mkstmt. The source calls a system with vanishing $p$-curvatures \emph{flat}; in the literature this word means integrable}

\paragraph{Katz's conjecture follows from Grothendieck's.}
This is a theorem of Katz \cite{Katz82}, and the source follows his argument. We explain it, because it shows how statements modulo infinitely many primes are turned into linear algebra in characteristic zero.

Consider families $(c_p)_p$ of elements of $L$, indexed by the primes, modulo those families for which $c_p\equiv0$ modulo $p$ on some model for all large $p$. They form an $L$-vector space $\mathcal S$.
In a basis of $V$, the $p$-curvatures $\psi_p(D)$ along a derivation $D$ are a matrix $\psi$ with entries in $\mathcal S$.
Apply an $L$-linear map $\varphi\colon\mathcal S\to L$ to the entries. We get an ordinary matrix $N_\varphi$ over $L$.
For a subspace $\mathfrak h$ of matrices over $L$, the $p$-curvatures lie in $\mathfrak h$ modulo $p$ for almost all $p$ if and only if $N_\varphi\in\mathfrak h$ for all $\varphi$.

The matrices $N_\varphi$ do not commute with $\nabla$, but the failure is mild. As $\psi_p$ is horizontal, for each $\varphi$ and each derivation $D$ there is a $\varphi'$ with
\begin{equation}\label{eq:N-comm}
\nabla_D\,N_\varphi-N_\varphi\,\nabla_D=N_{\varphi'} .
\end{equation}

\begin{lemma}\label{lem:scalar}
Let $v\ne0$ be an eigenvector of all the matrices $N_\varphi$, with $N_\varphi v=\chi_\varphi v$. Then the space
\begin{equation}\label{eq:W-pcurv}
W=\{\,w:\ N_\varphi w=\chi_\varphi w\ \text{ for all }\varphi\,\}
\end{equation}
is stable under $\nabla$.
\end{lemma}

\begin{proof}
Let $W_m$ be defined by $W_0=0$ and $W_{m+1}=\{w: (N_\varphi-\chi_\varphi)w\in W_m\text{ for all }\varphi\}$.
These spaces increase, and are all equal to one space $W_\infty$ for large $m$. We have $v\in W_\infty$.

It follows from \eqref{eq:N-comm}, by induction, that $\nabla_D$ maps $W_m$ to $W_{m+1}$. So $W_\infty$ is stable under $\nabla_D$.
On $W_\infty$ take the trace of \eqref{eq:N-comm}. The trace of the left side is the derivative of the trace of $N_\varphi$, which is $d\,\chi_\varphi$ with $d=\dim W_\infty$. So $d\,D(\chi_\varphi)=d\,\chi_{\varphi'}$, and $\chi_{\varphi'}=D(\chi_\varphi)$ because the characteristic is zero.

Now let $w\in W$. By \eqref{eq:N-comm},
\begin{equation}\label{eq:scalar-calc}
N_\varphi\nabla_D w=\nabla_D(\chi_\varphi w)-\chi_{\varphi'}w=\chi_\varphi\nabla_Dw+\bigl(D(\chi_\varphi)-\chi_{\varphi'}\bigr)w=\chi_\varphi\nabla_D w .
\end{equation}
Hence $\nabla_Dw\in W$.
\end{proof}

Now we prove (b), assuming (a).
Each $p$-curvature preserves the subspaces stable under $\nabla$, and finitely many of these define $G_{\mathrm{gal}}$. So the $p$-curvatures lie in $\operatorname{Lie}(G_{\mathrm{gal}})$ for almost all $p$.

Conversely, let $H\subset\GL(V)$ be an algebraic subgroup whose Lie algebra contains the $p$-curvatures for almost all $p$.
By Chevalley's theorem there is a line $Lv$, in a space constructed from $V$, such that $\operatorname{Lie}(H)$ consists of the matrices that preserve this line.
So $v$ is an eigenvector of all $N_\varphi$ on that space, and Lemma~\ref{lem:scalar} gives a subspace $W\ni v$, stable under $\nabla$, on which all $p$-curvatures are scalar.

Then the $p$-curvatures of $\operatorname{End}(W)$ are zero, because scalars commute with everything.
By (a), $\operatorname{End}(W)$ is spanned, over an algebraic closure of $L$, by finitely many horizontal endomorphisms. These are defined over a finite extension of $L$, so $G_{\mathrm{gal}}$ acts on them through a finite quotient, and its Lie algebra acts on them by zero.
An element of $\operatorname{Lie}(G_{\mathrm{gal}})$ commutes with these, so it acts on $W$ as a scalar. In particular it preserves the line $Lv$, and so it belongs to $\operatorname{Lie}(H)$.
This proves (b).

\source{\lean{pCurvatureMem\_galoisLie}, \at{PCurvature/GrothendieckKatz/Galois/Contains.lean}{216--220}; Lemma~\ref{lem:scalar}: \lean{eigenvector\_derivative}, \lean{exists\_horizontal\_eigenspace}, \lean{exists\_scalar\_subconnection}, \at{PCurvature/GrothendieckKatz/Galois/Scalar.lean}{19--118, 382--425}; \lean{span\_horizontal\_endomorphisms}, \lean{galoisLie\_subset}, \at{PCurvature/GrothendieckKatz/Galois/Minimal.lean}{171--206}; \mkread. Chevalley's theorem: \at{PCurvature/GrothendieckKatz/Galois/Chevalley.lean}{199--210}, \at{PCurvature/GrothendieckKatz/Galois/Pluecker.lean}{162--168}; \mkstmt}

\subsection{Step 2: the monodromy is algebraic}\label{ss:pcurv-monodromy}

Let $S$ be an irreducible tame system \eqref{eq:sys} with vanishing $p$-curvatures.
Continue its solutions along loops in $\C$ that avoid the zeros of $q$. This gives the monodromy representation, a homomorphism from a free group to $\GL_r(\C)$.
If the solutions are to be algebraic, its image must be finite.
The source first shows less: after a change of basis, the monodromy matrices have entries in a number field.

Suppose this is false. We may take $K$ to be Galois over $\Q$, with an embedding in $\C$ that is not real.
The proof is by contradiction, and has the usual form of a transcendence proof. One counts, in two ways, linear forms with integral coefficients and very small values.

\paragraph{The linear forms.}
Fix integers $n,w\ge1$, and let $N\to\infty$. Let $\ell$ be a linear form with coefficients $\ell_\beta\in\mathcal O_K$, where $\beta=(\beta_1,\dots,\beta_n)$ and $0\le\beta_i<wN$. We evaluate it on $n$ power series $y_1,\dots,y_n$ by
\begin{equation}\label{eq:form-value}
\ell(y_1,\dots,y_n)=\sum_{\beta}\ell_\beta\,\prod_{i=1}^n[x^{\beta_i}]\,y_i ,
\end{equation}
where $[x^j]\,y$ is the coefficient of $x^j$ in $y$. These forms make up a space of dimension $(wN)^n$.
We say that $\ell$ has \emph{size} at most $e^{\Lambda N}$ if all conjugates of all $\ell_\beta$ are at most $e^{\Lambda N}$ in absolute value.

\paragraph{Deformations.}
The series $y_i$ are taken from a deformation of the system. Let $B_1,\dots,B_\tau$ be polynomial matrices, let $X_1,\dots,X_\tau$ be parameters, and consider
\begin{equation}\label{eq:deform}
q\,Y'=\bigl(A+X_1B_1+\dots+X_\tau B_\tau\bigr)\,Y .
\end{equation}
The family is \emph{effective} if no nonzero combination $\sum c_tB_t$ is of the form $qh'+hA-Ah$ with a matrix $h$ of rational functions. Such a combination could be removed by a change of basis, to first order.
We apply $\ell$ to series $y_i=x^{j_i}\,Y_{a_ib_i}$, where $Y_{ab}$ are the entries of the fundamental matrix of \eqref{eq:deform} and $j_i\le N$. The value is a power series in the parameters $X_t$.

\paragraph{The condition of smallness.}
Let $\Phi$ be a set of forms $\ell$. We say that $\Phi$ is \emph{small to order $k$, with exponent $T$}, if there is a subspace $I$ of the space of polynomials of degree less than $k$ in the $X_t$, such that all products of the values just described with monomials in the $X_t$, truncated at degree $k$, are within $e^{-TN}$ of $I$, and
\begin{equation}\label{eq:codim}
\operatorname{codim} I\ \ge\ \binom{k+2n-2}{2n-1}.
\end{equation}
The number on the right is the number of monomials of degree less than $k$ in $2n-1$ variables. So the values are small in at least $2n-1$ independent directions.

The two counts are as follows.

\begin{proposition}[Many small forms]\label{prop:many-forms}
Suppose the monodromy of $S$ is not algebraic in the above sense. Then there are an effective family \eqref{eq:deform} and an integer $n\ge1$ with the following property.
For every $\varepsilon>0$ and every large $w$ there is a $\Lambda$ such that, for all $k_0$ and $T$, there are infinitely many $N$ and sets $\Phi$ of forms of size at most $e^{\Lambda N}$, small to all orders $k\le k_0$ with exponent $T$, with
\begin{equation}\label{eq:trans-rank}
\dim\operatorname{span}\Phi\ \ge\ (1-5\varepsilon)\,(wN)^{n}.
\end{equation}
\end{proposition}

\begin{proposition}[Not too many small forms]\label{prop:few-forms}
Let \eqref{eq:deform} be an effective family and $n\ge1$. There is a $c>0$ such that for every large $w$ there is a $k_0$, and for every $\Lambda$ there is a $T$, with the following property.
For all large $N$, every set $\Phi$ of forms of size at most $e^{\Lambda N}$ that is small to all orders $k\le k_0$ with exponent $T$ satisfies
\begin{equation}\label{eq:zero-est}
\dim\operatorname{span}\Phi\ \le\ (1-c)\,(wN)^{n}.
\end{equation}
\end{proposition}

\paragraph{The contradiction.}
Take the family and $n$ from Proposition~\ref{prop:many-forms}, and then $c$ from Proposition~\ref{prop:few-forms}. Put $\varepsilon=c/6$.
Choose $w$ large enough for both. Then choose $k_0$ from the second proposition, $\Lambda$ from the first, and $T$ from the second.
For infinitely many $N$ we get
\begin{equation}\label{eq:count-contra}
\bigl(1-\tfrac56c\bigr)(wN)^n\ \le\ \dim\operatorname{span}\Phi\ \le\ (1-c)(wN)^n,
\end{equation}
which is impossible. Hence the monodromy is algebraic.

\paragraph{Where the two propositions come from.}
We did not read their proofs, and can only say what goes into them.

For the first, let $\mathbf z$ be the vector of entries of the monodromy matrices, one of which is transcendental.
The set of common zeros of the polynomials over $K$ that vanish at $\mathbf z$ then has positive dimension. The source finds an effective family whose monodromy moves over this set, to every order, near $\mathbf z$. So a relation that nearly holds at $\mathbf z$, with coefficients in $K$, nearly holds along the family too.

The forms come from a general statement on the geometry of numbers, which the source calls Theorem~K and which is the largest single input to this section.
Let $S_0\subset\C^\kappa$ be a bounded set of coefficient vectors of polynomials, given by bounds on finitely many polydiscs with data in $K$, and let $\iota$ be the embedding of $K$ in $\C$. Theorem~K is about the span
\begin{equation}\label{eq:hull-def}
\operatorname{span}_K\bigl\{v\in\mathcal O_K^\kappa:\ v\text{ has size}\le e^{aN},\ \ \|\iota(v)-e^{aN}b\|\le e^{(a-T)N}\text{ for some }b\in S_0\bigr\}
\end{equation}
of the integral vectors that lie close to a large multiple of $S_0$.
It has three parts, which say roughly the following. Suppose that sums of terms that are independent over small coefficients lie close to the complex span of \eqref{eq:hull-def}, up to a small dimension. Then, after a slight increase of $a$ and with a slightly weaker exponential accuracy, so do the separate terms. The rank of \eqref{eq:hull-def} changes little under conjugation by $\Gal(K/\Q)$. And its reductions modulo a power of a prime $\mathfrak p$, with an exponent proportional to the level, are related by Frobenius at levels $N$ and $pN$, again up to a small dimension.
The source proves Theorem~K in the model of Section~\ref{sec:model}. One input is the Riemann hypothesis for $\zeta(s)$ (Section~\ref{sec:rh}), so the proof of the $p$-curvature conjecture rests on both.

The second proposition is a \emph{zero estimate}, a statement of a kind that is familiar in transcendence theory. It limits the vanishing of forms on solutions of a differential equation.

\source{\lean{Monodromy.algebraic}, \at{PCurvature/Monodromy/Main.lean}{21--85}; \mkread. Proposition~\ref{prop:many-forms}: \lean{Monodromy.criterion}, \at{PCurvature/Monodromy/TranscendenceCriterion.lean}{59--72}, with \lean{exists\_versal}, \at{PCurvature/Monodromy/VersalFamily/Main.lean}{16--22}; Proposition~\ref{prop:few-forms}: \lean{Zero.estimate}, \at{PCurvature/ZeroEstimate/Main.lean}{11--17}, \at{PCurvature/ZeroEstimate/Defs.lean}{10--27}; Theorem~K: \at{PCurvature/Hull/Statement.lean}{30--100}; \mkstmt. The source multiplies $q$ and $A$ by a power of $q$ before deforming; the solutions do not change. In \lean{Monodromy.criterion} the codimension is $\binom{k+d-1}{d}$ with an integer $d\ge2n-1$, which gives \eqref{eq:codim}. The proof of Theorem~K uses the Riemann hypothesis for $\zeta(s)$, which the source takes from \lean{Join.weilBound}: \at{PCurvature/Hull/Unit/Main.lean}{30}, \mkread}

\subsection{Step 3: conjugate systems and Frobenius}\label{ss:pcurv-frob}

Now $S$ has algebraic monodromy.
From this, and from Theorem~K again, the source constructs the \emph{conjugates} of $S$: a Galois extension $F$ of $\Q$ with group $\Gamma$, and for each $\sigma\in\Gamma$ an irreducible tame system $S_\sigma$ over $F$. They have the same polynomial $q$, and $S_1$ has the same solutions as $S$.
One should think of the $S_\sigma$ as the equations whose monodromy matrices are the conjugates under $\sigma$ of those of $S$. This is not the same as conjugating the coefficients of the equation.

At infinitely many primes $p$ that split completely in $F$, all of the $S_\sigma$ have a \emph{Frobenius matrix}. This is a matrix $g_\sigma(x)$ of $p$-adic power series, such that $g_\sigma$ and its inverse have integral coefficients and
\begin{equation}\label{eq:frob-mat}
g_\sigma(x)\,Y_\sigma(x^p)=Y_\sigma(x)\,g_\sigma(0).
\end{equation}
Such a matrix always exists as a formal series. The point is that $g_\sigma$ is \emph{overconvergent}: it can be evaluated at the points $\alpha$ of $\C_p$ with $|\alpha|_p\le1$ and $|q(\alpha)|_p=1$, and a little beyond, although $Y_\sigma$ itself does not converge there.

Let $\alpha\in\C_p$ satisfy $\alpha^{p^n}=\alpha$ and $|q(\alpha)|_p=1$. Iterate \eqref{eq:frob-mat} $n$ times. The matrix
\begin{equation}\label{eq:frob-prod}
F_\sigma(n,\alpha)=g_\sigma(\alpha)\,g_\sigma(\alpha^p)\cdots g_\sigma(\alpha^{p^{n-1}})\ \in\ \GL_r(\mathcal O_{\C_p})
\end{equation}
plays the part of the Frobenius at $\alpha$, a point over the field with $p^n$ elements. At $\alpha=0$ it is $g_\sigma(0)^n$.

\begin{example}[continued]\label{ex:pcurv-frob}
For $Y=(1+x)^{1/m}$ and $p\equiv1$ modulo $m$, take $g(0)=1$. Then
\begin{equation}\label{eq:g-example}
g(x)=\frac{(1+x)^{1/m}}{(1+x^p)^{1/m}}=\Bigl(\frac{(1+x)^p}{1+x^p}\Bigr)^{1/m}(1+x)^{(1-p)/m}.
\end{equation}
The first factor on the right is a power series in $\bigl((1+x)^p-(1+x^p)\bigr)/(1+x^p)$, which is divisible by $p$, and the exponent in the second is an integer. So $g$ can be evaluated wherever $|1+x|_p=1$.

Let $\alpha^{p^n}=\alpha$ and suppose that the reduction $\bar\alpha$ satisfies $1+\bar\alpha\ne0$. Then the product telescopes:
\begin{equation}\label{eq:telescope-frob}
F(n,\alpha)^m=\prod_{i=0}^{n-1}\frac{1+\alpha^{p^i}}{1+\alpha^{p^{i+1}}}=\frac{1+\alpha}{1+\alpha^{p^n}}=1 .
\end{equation}
So $F(n,\alpha)$ is an $m$-th root of unity. By \eqref{eq:g-example} it is the one congruent to $(1+\bar\alpha)^{(1-p^n)/m}$ modulo the maximal ideal.
For $m=2$ this is the quadratic character of $1+\bar\alpha$ in the field with $p^n$ elements.
\end{example}

\source{\lean{Sys.AlgebraicMonodromy.algebraic}, \at{PCurvature/Frobenius/Main.lean}{14--34}, and the way vanishing of the $p$-curvature passes to the conjugates, \at{PCurvature/Frobenius/UnitRoots.lean}{47--79}; \mkread. The conjugates: \at{PCurvature/ConjugateConnections/Main.lean}{6--8}, \at{PCurvature/ConjugateConnections/Defs.lean}{26--41}; \mkstmt. Definitions: \at{PCurvature/Frobenius/Defs.lean}{20--44}; \mkread. The reading of $S_\sigma$ in terms of monodromy is ours, \mkinf}

\subsection{Step 4: Kronecker's theorem}\label{ss:pcurv-kronecker}

In the example the Frobenius numbers are roots of unity. We now show that this is so in general. The numbers to consider are the ratios $a/b$, where $a$ is an eigenvalue of $F_\sigma(n,\alpha)$ and $b$ an eigenvalue of $F_\sigma(n,0)$.
They are the eigenvalues of the matrix of size $r^2$
\begin{equation}\label{eq:rel-frob}
R_\sigma(n,\alpha)=F_\sigma(n,\alpha)^{\mathsf T}\otimes F_\sigma(n,0)^{-1}.
\end{equation}

The source proves four facts about these matrices, for infinitely many $p$ which split in $F$.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item \emph{Away from $p$.} If $a,a'$ are eigenvalues of the same matrix $F_\sigma(n,\alpha)$, then $a/a'$ is integral over $\Z[1/p]$.
\item \emph{Determinants.} There is an $m\ge1$ with $\det F_\sigma(n,\alpha)^m=\det F_\sigma(n,0)^m$.
\item \emph{Conjugation.} For each field automorphism $\tau$ of $\C_p$ and each $\sigma$ there is a $\sigma'\in\Gamma$ such that, for all $n$ and $\alpha$, the map $\tau$ takes the algebraic eigenvalues of $R_\sigma(n,\alpha)$ to those of $R_{\sigma'}(n,\alpha)$, with the same multiplicities.
\item \emph{Absolute values.} Let $j\colon\C_p\to\C$ be an isomorphism of fields. If $\sigma,\sigma'$ are such that $j(\tr R_{\sigma'}(n,\alpha))$ is the complex conjugate of $j(\tr R_\sigma(n,\alpha))$ for all $n$ and $\alpha$, then $|j(a)|\le|j(b)|$ for all eigenvalues $a$ of $F_\sigma(n,\alpha)$ and $b$ of $F_\sigma(n,0)$.
\end{enumerate}
Fact (ii) is easy. By \eqref{eq:tame} the exponents are rational, so a power $(\det Y_\sigma)^m$ is a rational function, and the product telescopes as in \eqref{eq:telescope-frob}.
Fact (iv) corresponds to Deligne's bound for Frobenius eigenvalues. The source proves it by a trace formula of Dwork's kind for the matrices $g_\sigma$, combined with Rankin's device of applying a rough bound to high tensor powers.
Facts (i) and (iv) are theorems about irreducible tame systems whose solutions have small denominators. They do not assume that the $p$-curvatures vanish, and the proof of (i) uses only that the system is tame.

\begin{proposition}\label{prop:kronecker}
Assume \textup{(i)--(iv)}. Then $a^M=b^M$ for all eigenvalues $a$ of $F_\sigma(n,\alpha)$ and $b$ of $F_\sigma(n,0)$, where
\begin{equation}\label{eq:kronecker-N}
M=\bigl(2\,|\Gamma|\,r^2\bigr)! .
\end{equation}
\end{proposition}

The important point is that $M$ depends neither on $p$, nor on $n$ and $\alpha$.

\begin{proof}
Let $z=a/b$. We show that $z$ is an algebraic integer, all of whose conjugates have absolute value at most $1$.

\emph{Primes other than $p$.} Let $a_1,\dots,a_r$ and $b_1,\dots,b_r$ be the eigenvalues of $F_\sigma(n,\alpha)$ and $F_\sigma(n,0)$. By (ii),
\begin{equation}\label{eq:det-trick}
z^{rm}=\Bigl(\frac{a^r}{\det F_\sigma(n,\alpha)}\cdot\frac{\det F_\sigma(n,0)}{b^r}\Bigr)^m=\Bigl(\prod_{i=1}^r\frac{a}{a_i}\cdot\prod_{i=1}^r\frac{b_i}{b}\Bigr)^m .
\end{equation}
By (i) each factor is integral over $\Z[1/p]$. Hence so is $z$.

\emph{The prime $p$.} Every conjugate of $z$ over $\Q$ has the form $\tau(z)$ with an automorphism $\tau$ of $\C_p$. By (iii) it is an eigenvalue of some $R_{\sigma'}(n,\alpha)$.
Since $F_{\sigma'}(n,\alpha)$ and $F_{\sigma'}(n,0)$ belong to $\GL_r(\mathcal O_{\C_p})$, their eigenvalues have $p$-adic absolute value $1$. So $|\tau(z)|_p=1$ for all $\tau$. With the first part, $z$ is an algebraic integer.

\emph{Archimedean places.} Let $j\colon\C_p\to\C$ be an isomorphism, and let $\tau$ be the automorphism of $\C_p$ that corresponds to complex conjugation under $j$. The $\sigma'$ which (iii) provides for this $\tau$ satisfies the hypothesis of (iv). So $|j(z)|\le1$.

By Kronecker's theorem \cite{Kronecker1857}, $z$ is a root of unity. Let $t$ be its order.
All its conjugates are eigenvalues of the matrices $R_{\sigma'}(n,\alpha)$, $\sigma'\in\Gamma$. There are at most $|\Gamma|r^2$ of these, so $\phi(t)\le|\Gamma|r^2$, where $\phi$ is Euler's function.
If $\ell^e$ is the exact power of a prime $\ell$ dividing $t$, then $\ell^e\le2\phi(\ell^e)\le2\phi(t)\le2|\Gamma|r^2$, so $\ell^e$ divides $M$. Hence $t$ divides $M$.
\end{proof}

\source{Proposition~\ref{prop:kronecker}: \lean{Frob.exists\_order}, \at{PCurvature/Frobenius/Kronecker/Main.lean}{20--67}, \at{PCurvature/Frobenius/Kronecker/Automorphisms.lean}{73--100}; (ii): \at{PCurvature/Frobenius/CrystalLimit/Main.lean}{109--130}, \at{PCurvature/Frobenius/CrystalLimit/Wronskian.lean}{55--59}; \mkread. (i) and (iv): \lean{Units}, \lean{Purity}, \at{PCurvature/Frobenius/Defs.lean}{46--58}, proved in \at{PCurvature/Units/Main.lean}{8--15} and \at{PCurvature/TraceFormula/Main.lean}{7--38}; (iii): \lean{exists\_conj}, \at{PCurvature/Frobenius/Lengths/Main.lean}{84--96}; \mkstmt}

\subsection{Step 5: the auxiliary function}\label{ss:pcurv-stepanov}

It remains to go from roots of unity modulo $p$ to algebraic functions in characteristic zero.
The method is that of Stepanov, which Bombieri used to prove the Riemann hypothesis for curves \cite{Bombieri}: construct a function that vanishes to high order at many points, and compare with its degree.

\paragraph{What we know modulo $p$.}
Let $p$ be one of the primes above. We write $Y$ also for the reduction of the fundamental matrix of $S$ modulo $p$. Reduce \eqref{eq:frob-mat}, and let $\gamma$ be the reduction of $g_1(0)$. There are a polynomial $d\ne0$ and a matrix $G$ of polynomials over $\F_p$, of degree at most $Cp$ with $C$ independent of $p$, such that
\begin{equation}\label{eq:reduction}
d(x)\,Y(x)\,\gamma=G(x)\,Y(x^p).
\end{equation}
Let $Q=p^n$, where $n$ is a multiple of the order of $\gamma$. Iterating \eqref{eq:reduction}, we find that
\begin{equation}\label{eq:FQ}
Z_Q(x)=Y(x)\,Y(x^Q)^{-1}
\end{equation}
is a matrix of rational functions, with numerators and a common denominator of degree at most $2CQ$. We may take
\begin{equation}
 d_Q(x)=\prod_{j=0}^{n-1}d(x^{p^j})=d(x)^{1+p+\cdots+p^{n-1}}.
\end{equation}
Thus its degree grows with $Q$, but its set of zeros is fixed for each $p$.
At a point $\alpha\in\overline\F_p$ with $\alpha^Q=\alpha$, outside a finite set that does not depend on $n$, its value is the reduction of $F_1(n,\alpha)$ at a point above $\alpha$.
Here $F_1(n,0)$ reduces to $\gamma^n=I$. So by Proposition~\ref{prop:kronecker} all eigenvalues of $Z_Q(\alpha)$ are $M$-th roots of unity.

There is a polynomial $u\in\Z[\lambda]$, without multiple roots over $\C$, which vanishes at every sum of $r$ roots of unity of order dividing $M$, in every field: take the product of $\lambda-(\zeta_1+\dots+\zeta_r)$ over all choices in $\C$, and remove repeated factors. So
\begin{equation}\label{eq:u-kills}
u\bigl(\tr Z_Q(\alpha)\bigr)=0\qquad(\alpha^Q=\alpha,\ \text{with finitely many exceptions}).
\end{equation}
The condition is on the trace, so it does not matter whether $Z_Q(\alpha)$ can be diagonalised.

\paragraph{The relation in characteristic zero.}
Let $x,w$ be two variables, and consider the matrix $Z=Y(x)\,Y(w)^{-1}$ over $K[[x,w]]$. For $w=x^Q$ modulo $p$ it becomes $Z_Q$. The points with $\alpha^Q=\alpha$ are those where $w=x$.
But at $w=x$ the matrix $Z$ is not simply the identity, if one allows $Y(x)$ and $Y(w)$ to be different branches of the solution.

To make this precise, let $P=\mathcal O_K[x,w,(z_{ij})]$ be the polynomial ring, and $I\subset P$ the ideal of polynomials that vanish when $z$ is replaced by $Z$. Working at $w=x$ means working modulo the ideal $J_1=I+(w-x)$.

\begin{proposition}\label{prop:stepanov}
Suppose \eqref{eq:u-kills} holds for infinitely many primes $p$, and for each of them for infinitely many $Q=p^n$, with the same $C$ and $u$. Then there is a nonzero $a\in\mathcal O_K[x]$ with
\begin{equation}\label{eq:aux-relation}
a(x)\,u(\tr z)\in J_1 .
\end{equation}
\end{proposition}

\begin{proof}
Suppose there is no such $a$. Let $\delta=\deg u$, and let $U\subset P$ be the $\mathcal O_K[x]$-module of polynomials of degree at most $\delta$ in the $z_{ij}$, not containing $w$. For $b\ge1$ let
\begin{equation}\label{eq:Vb}
V_b=\sum_{i=0}^{b}(w-x)^i\,U .
\end{equation}

\emph{Dimensions.} All ranks are over $\mathcal O_K[x]$. Let $J_2=J_1+(u(\tr z))$, and let $\rho_1,\rho_2$ be the ranks of the images of $U$ in $P/J_1$ and $P/J_2$. The polynomial $u(\tr z)$ belongs to $U$, and by assumption no multiple of it by a nonzero $a(x)$ is in $J_1$. Therefore $\rho_2<\rho_1$.

The ideal $I$ is prime and does not contain $w-x$. Filtering by powers of $w-x$, we see that the image of $V_b$ in $P/I$ has rank at least $b\,\rho_1$.

\emph{Construction of $f$.} Let $D$ be the derivation of $P$ that corresponds to $q\,d/dx$ with $w$ held constant:
\begin{equation}\label{eq:D-aux}
D(x)=q(x),\qquad D(w)=0,\qquad D(z)=A(x)\,z .
\end{equation}
It maps $V_b$ to itself. For an integer $s$, to be chosen, we look for $f\in V_b$ with
\begin{equation}\label{eq:aux-vanish}
D^i f\in J_2\qquad(0\le i<b+s),\qquad f\notin I .
\end{equation}
Modulo $J_2$ the image of $V_b$ is that of $U$, because $w-x\in J_2$. Impose the conditions in the order $i=0,1,2,\dots$. On the submodule where those of lower order hold, $f\mapsto D^if$ modulo $J_2$ is linear, because $D^i(cf)-c\,D^if$ is a combination of the $D^jf$ with $j<i$. So each of the $b+s$ conditions lowers the rank by at most $\rho_2$.
As $\rho_1\ge\rho_2+1$, we have $b\rho_1>(b+s)\rho_2$ as soon as $b>s\rho_2$. Hence $f$ exists. It is fixed from now on, and does not depend on $p$.

\emph{Reduction modulo $p$.} Take $s=2C\delta+1$, and let $p$ be a prime as in the proposition, with $p>b+2C\delta$. Substitute $w=x^Q$ and $z=Z_Q(x)$ in $f$. The result is a rational function $f_Q(x)$ over a field of characteristic $p$. By \eqref{eq:Vb} and the degrees of $Z_Q$, its numerator has degree at most
\begin{equation}\label{eq:aux-degree}
(b+2C\delta)\,Q+e,
\end{equation}
where $e$ does not depend on $Q$.
The derivative of $x^Q$ is zero. So under the substitution $D$ becomes $q\,d/dx$.

Include among the exceptions the zeros of $q$ modulo $p$ and of the denominator $d_Q$. At a remaining point $\alpha$ the operator $(q\,d/dx)^i$ has leading coefficient $q(\alpha)^i\ne0$, and clearing the denominator preserves the order of vanishing. Take such an $\alpha$ with $\alpha^Q=\alpha$. There $w=x$, and $u(\tr z)=0$ by \eqref{eq:u-kills}, so every element of $J_2$ takes the value $0$. By \eqref{eq:aux-vanish}, $f_Q$ and its first $b+2C\delta$ derivatives vanish at $\alpha$.
As $p>b+2C\delta$, this means that $f_Q$ vanishes at $\alpha$ to order at least $b+2C\delta+1$.
If $f_Q\ne0$, comparison with the degree gives
\begin{equation}\label{eq:aux-compare}
(b+2C\delta+1)\,(Q-t)\ \le\ (b+2C\delta)\,Q+e,
\end{equation}
where $t$ is the number of exceptions. This is false for large $Q$. Therefore $f_Q=0$ for infinitely many $Q$, so $f(x,w,Y(x)Y(w)^{-1})$ is zero modulo $p$. Indeed, in a nonzero series choose the least exponent $j$ of $w$ occurring and the least exponent $i$ of $x$ at that $j$. For $Q>i$ the corresponding term of degree $i+Qj$ survives the substitution $w=x^Q$.

This holds for infinitely many $p$. But $f\notin I$, so $f(x,w,Y(x)Y(w)^{-1})$ is a nonzero power series, and it is nonzero modulo $p$ for all large $p$. This is a contradiction.
\end{proof}

The gain is in the inequality $\rho_2<\rho_1$. Imposing vanishing at the special points costs less than there is room for, exactly when the equation $u(\tr z)=0$ is a new condition at $w=x$. So it cannot be a new condition.

\paragraph{The solutions are algebraic.}
Let $L=K((x))$, and form the ring $L\otimes_{K(x)}L$. It contains two copies $Y\otimes1$ and $1\otimes Y$ of the fundamental matrix, over the same $x$. These are the two branches.
A polynomial in $I$ gives zero when $Z$ is formed from two independent copies of $Y$, and so also when it is formed from these two. By \eqref{eq:aux-relation}, and since $a(x)$ is invertible in $L$, the element
\begin{equation}\label{eq:t-element}
t=\tr\bigl((1\otimes Y)\,(Y^{-1}\otimes1)\bigr)=\sum_{i,j}(Y^{-1})_{ji}\otimes Y_{ij}
\end{equation}
satisfies $u(t)=0$.
Let $D$ be any derivation of $L$ over $K(x)$, and $\widetilde D=D\otimes1$. Then $u'(t)\,\widetilde D(t)=0$. As $u$ has no multiple roots, $u'(t)$ is invertible, and so
\begin{equation}\label{eq:Dt}
0=\widetilde D(t)=\sum_{i,j}D\bigl((Y^{-1})_{ji}\bigr)\otimes Y_{ij}.
\end{equation}
The system is irreducible, so the $Y_{ij}$ are linearly independent over $K(x)$. Hence $D(Y^{-1})=0$, and $D(Y)=0$.

So every derivation of $L$ over $K(x)$ kills the entries of $Y$. In characteristic zero this means that the entries of $Y$ are algebraic over $K(x)$. This completes the proof of Theorem~\ref{thm:pcurv}(a), granted Steps 1 to 4.

\source{\eqref{eq:reduction}: \lean{exists\_reduction}, \at{PCurvature/Frobenius/Kronecker/Main.lean}{70--112}, \at{PCurvature/StepanovMethod/Defs.lean}{13--34}; \eqref{eq:FQ}, \eqref{eq:u-kills}: \at{PCurvature/StepanovMethod/FrobeniusProduct.lean}{28--100}, \lean{exists\_killer}, \at{PCurvature/StepanovMethod/AlgebraicTrace.lean}{78--101}; Proposition~\ref{prop:stepanov}: \lean{exists\_relation}, \at{PCurvature/StepanovMethod/TraceRelation.lean}{58--100}, \lean{exists\_auxiliary}, \at{PCurvature/StepanovMethod/AuxiliaryFunctionCount.lean}{89--145}, \lean{Kills.eq\_zero}, \at{PCurvature/StepanovMethod/DegreeBound.lean}{87--135}; the end: \lean{isAlgebraic\_of\_trace}, \at{PCurvature/StepanovMethod/AlgebraicTrace.lean}{33--61}, \at{PCurvature/StepanovMethod/Main.lean}{23--39}; \mkread}

\subsection{What to check first}\label{ss:pcurv-remarks}

Steps 4 and 5 are short, and we have given their proofs. The weight of the argument is in what they assume.
In our opinion the points to examine first are Propositions~\ref{prop:many-forms} and~\ref{prop:few-forms} with Theorem~K behind the first, the existence of the conjugate systems in Step~3, and facts (i), (iii) and (iv) of Step~4.
We know of no version of these in the literature for a general system.

\begin{simpler}
We know of no shorter proof of the full conjecture.
Transcendence methods have given special cases before. Chudnovsky and Chudnovsky \cite{Chudnovsky85}, Andr\'e \cite{Andre89,Andre04} and Bost \cite{Bost01} treat equations of rank one, solvable monodromy, and cases in which the solutions have good uniformisation properties. In those cases one can avoid Steps~2 to~5.
Katz's theorem on local monodromy \cite{Katz70} and his deduction of (b) from (a) \cite{Katz82} are in the literature, and may be used in Step~1 as they stand.
\end{simpler}

\begin{notread}
We read only the statements of the following: in Step~1, the reduction to one variable, the theorem on singularities, the theorem on integrals and Chevalley's theorem; in Step~2, Propositions~\ref{prop:many-forms} and~\ref{prop:few-forms} and Theorem~K; in Step~3, the construction of the conjugate systems and of the overconvergent Frobenius matrices; in Step~4, facts (i), (iii) and (iv).
\end{notread}

\setcounter{section}{25}
\section{Shorter routes}\label{sec:shorter}

How much does the choice of a single prime buy us? Suppose we grant the transfer theorem below and the comparison of its two formulations. We can then obtain the Ramanujan bound everywhere without invoking Hecke RH, the rank-two proof of Section~\ref{sec:ranktwo} or the archimedean argument of Section~\ref{sec:everyplace}. We have followed the assembly of these inputs but only parts of their proofs.

The seven deductions below are ours. We specify the mathematical inputs in each case.

\subsection{Temperedness from one prime}

Let $F$ be a number field and $\pi$ a unitary cuspidal representation of $\GL_n(\A_F)$. Write $\phi$ for a choice of local Langlands parameters for $\pi$, one at every place. At a spherical finite place $v$ write $\alpha_{v,1},\ldots,\alpha_{v,n}$ for its Satake parameters in unitary normalization.

\begin{keyidea}
A single spherical place with $|\alpha_{v,j}|=1$ for every $j$ suffices, by the transfer theorem. We can choose the place after quadratic base change. Its norm can then be made a square, precisely the case in which the local intersection argument works directly.
\end{keyidea}

\paragraph{The three inputs.}
Theorem~\ref{thm:overfields} comes from the induction and base change results in Section~\ref{sec:transfers}. We need the precise alternatives, including the extra cases omitted from that summary. The distinction between a representation and a single function matters in applying them.

\begin{proposition}[Three clauses of the every-field theorem]\label{prop:shortinputs}
\begin{enumerate}[leftmargin=*]
\item If $n\le6$, or $n=7$ and $\pi$ is essentially self-dual, then $\pi$ and $\phi$ are tempered everywhere and $|\alpha_{v,j}|=1$ at every spherical finite place. Essentially self-dual means that $\pi^\vee$ is a character twist of $\pi$.

\item In any rank the same conclusion follows if the image of the Weil group in the parameter at one finite place is bounded. The source also allows a tempered parameter or a discrete parameter up to twist at one finite place. At infinity write the restriction to $\C^\times$ as a sum of characters $z\mapsto(z/|z|)^{l_j}|z|^{2s_j}$. It suffices at one embedding that all $\Re s_j$ vanish or that the real parts of the numbers $s_j+l_j/2$ differ by integers.

\item For a second unitary cuspidal representation $\pi'$ of rank $n'$ with family $\phi'$, suppose either rank is at most six or either factor is tempered at almost all finite places. There is an isobaric sum of unitary cuspidal representations of total rank $nn'$ whose family at \emph{every} place is the tensor product of the two given families. In particular at a finite place its monodromy is
\begin{equation}
 N_v\otimes1+1\otimes N'_v .
\end{equation}
At infinity the assertion concerns the Weil representations, including the action of the nonidentity component at a real place.
\end{enumerate}
\end{proposition}
\source{\lean{Over.ramanujan}, \lean{Over.tensor}, \at{Functoriality/ClassesOfFields/Statement.lean}{9--17}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{55--56, 66, 78--87, 105--107}, \mkstmt.}

Without the hypotheses in (3), the isobaric assertion allows real twists and gives the finite Weil traces and the full finite parameters wherever both monodromy operators vanish. The source states clause (3) for some choice of the local parameters; since these are unique up to equivalence, it holds for the families chosen here. The separate \lean{TensorAll} asserts existence of a representation realizing the tensor family. For iteration we need the decomposition with \emph{unitary} constituents in (3).
\source{\at{Functoriality/TensorProducts/Statements/TensorProducts.lean}{11--14}, \mkstmt.}

\paragraph{The formulation for functions.}
The clause \lean{Over.tempered} applies to a nonzero bounded continuous cusp form $f$ with a central character. It includes the two ranges in (1) and also $n\le12$ if $f$ has a nontrivial character self-twist at almost all primes. Boundedness makes the central character unitary. \par In this formulation, at each place one may use a cusp form $g$ with the same Satake parameters wherever $f$ has them, outside a finite set. The diagonal matrix coefficient of $g$ on the local $\SL_n$ must be in $L^p$ for every $p>2$. The witness may vary with the place. The assertion also bounds the original form's spherical parameters, its eigenvalues $c_{v,i}$ for the operators $U_i$ described below and its infinitesimal characters. In the source's normalization these bounds are
\begin{equation}
 |\alpha_{v,j}|=1,\qquad |c_{v,i}|\le q_v^{i(n-i)/2},\qquad
 2\Re z\in\Z .
\end{equation}
Here $c_{v,i}$ is the eigenvalue of the sum over the upper-right $i$ by $n-i$ residue matrices followed by the diagonal translation by a uniformizer in the first $i$ entries, under the invariance conditions in the source. The last bound applies to each entry $z$ of the infinitesimal character of Section~\ref{sec:everyplace}. In the representation version the coefficient witness belongs to the given representation.
\source{\at{AutomorphicForms/GeneralLinear/EveryPlace/Statement.lean}{38--47, 62--67, 105--110, 129--134}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Defs.lean}{39--59}, \mkstmt.}

\paragraph{The dictionary needed in the deductions.}
For the ordinary cuspidal realization take a nonzero spherical vector at $v$, smooth and finite under a maximal compact group at infinity. Rapid decrease modulo the centre and the unitary central character imply boundedness. Its constant term along each proper maximal parabolic vanishes. The source integrates either over a fundamental domain or over the additive quotient. These integrals agree up to a nonzero factor depending on the Haar measures. The normalization is immaterial for vanishing.

In the representation definition the Hecke eigenvector equations hold modulo a subspace $W$. Cuspidality requires $W=0$. Thus we have actual eigenvector equations. The double coset for $i$ gives $q_v^{i(n-i)/2}e_i(\alpha_v)$ in both conventions. Section~\ref{sec:ramanujan} does not even require a central character. These are the comparisons we use on paper. We have not located one declaration establishing all of them together.
\source{\at{Functoriality/Statements/Statements/AutomorphicRepresentations/Defs.lean}{27--33, 47--56}, \at{GaussianModel/Ramanujan/Statement.lean}{21--33, 55--73}, \mkstmt.}

There are two relevant dictionaries in Appendix~\ref{app:dict}. Over a field model $k\simeq F$, \lean{Model.Forms} identifies cuspidal \lean{Rep} with \lean{Cusp} and compares Satake data and local parameters. The second dictionary relates \lean{CuspidalRep} and \lean{Cusp}. Neither directly turns a bounded eigenfunction into a \lean{Rep}. A separate theorem, \lean{FormLink}, does this over every number field, with the Satake parameters wherever the function has them (Section~\ref{sec:weight}). Moreover, the second dictionary invokes GRH in its proof. We start with the representation and pass to a function at a spherical place. The restricted-rank assertion \lean{Over.tempered} already applies directly to \lean{Form}.
\source{\at{Challenge.lean}{22162--22177, 23580--23600}, \mkstmt. \at{Results/Clauses/AutomorphicForms/CuspFormCorrespondence/Main.lean}{8--19}, \mkread.}

\paragraph{Deduction 1. From the finite bound to every place.}
Choose any spherical $v$. Section~\ref{sec:ramanujan} gives $|\alpha_{v,j}|=1$ for every $j$. Unramified local Langlands says that inertia acts trivially and Frobenius is semisimple. With one change of basis $B$ and $d(w)$ the negative of the degree in Section~\ref{sec:local}, so geometric Frobenius has $d=1$, the Weil representation is
\begin{equation}
 \rho_v(w)=B\operatorname{diag}\bigl(\alpha_{v,1}^{d(w)},\ldots,
 \alpha_{v,n}^{d(w)}\bigr)B^{-1}.
\end{equation}
Thus $\|\rho_v(w)\|\le\|B\|\,\|B^{-1}\|$ in the operator norm, independently of $w$. This is the bounded-matrix alternative of Proposition~\ref{prop:shortinputs}(2). It gives temperedness everywhere. The proof in Section~\ref{sec:everyplace} works with the weaker products and has to recover archimedean information separately.

\paragraph{Deduction 2. Bypassing the rank-two proof and Hecke RH.}
For $n\le6$ use (1). Let $n\ge7$. If we already have a spherical place of nonprime norm, Section~\ref{sec:ramanujan} gives the bound there and Deduction~1 finishes. There need be no such place over $F$, as the example $F=\Q$ shows.

Choose a spherical finite place $v$ and a quadratic extension $K/F$ in which $v$ is inert and unramified. For example, lift the coefficients of a monic separable irreducible quadratic over the residue field to $\mathcal O_F$ and adjoin a root. At the unique $w$ above $v$ we have $q_w=q_v^2$. By the exact base change in Section~\ref{sec:transfers},
\begin{equation}
 \mathrm{BC}_{K/F}\pi=\boxplus_b\sigma_b,\qquad
 \coprod_b\{\alpha_{\sigma_b,w,j}\}_j
   =\{\alpha_{v,1}^2,\ldots,\alpha_{v,n}^2\}.
\end{equation}
Indeed restriction squares the Frobenius matrix. Inertia is trivial and monodromy zero on the direct sum, hence also on each summand. All the $\sigma_b$ are unitary and spherical at $w$.

Apply the local theorem at $w$ separately to each summand of rank at least three and Proposition~\ref{prop:shortinputs}(1) in ranks one and two. Every parameter on the right has modulus one. Thus $|\alpha_{v,j}|=1$ for every $j$, and Deduction~1 finishes the argument. The geometric vanishing theorem is still essential.

There is a related conditional proof in the source. It asks for a single cuspidal companion at $w$. Its quadratic extension ramifies at a second spherical place, ruling out a self-twist by the quadratic character in the classical argument~\cite{AC89}. The decomposition above removes that extra requirement. Unlike the source's function-level theorem, this deduction starts with a cuspidal representation.
\source{\lean{ramanujan\_of\_beyond}, \at{GaussianModel/Ramanujan/Automorphic/Main.lean}{21--31}, \mkread. \at{GaussianModel/Ramanujan/Statement.lean}{75--80}, \at{Functoriality/AdmissibleClasses/Statements/FieldClass.lean}{11--13, 24--30} and \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{74--75}, \mkstmt.}

\paragraph{Deduction 3. The tensor argument at infinity.}
In the classical tensor-power argument for Ramanujan~\cite{Sarnak}, one may use the stronger product in place of the one-place implication. Assume the spherical bound at almost every finite place of $\pi$. Form the successive tensor powers by tensoring each constituent with the original $\pi$. At each step it is the \emph{same} factor $\pi$ that satisfies the hypothesis of (3). Thus no new temperedness assertion for the intermediate constituents is needed to continue the construction.

Restrict an archimedean parameter to $\C^\times$. If one character has $a=\Re s_j$, the $k$-th tensor power contains its $k$-th power with exponent $ka$. This occurs in a unitary cuspidal summand. The bound $|\Re z|<\tfrac12$ in \eqref{eq:Paxioms}, which holds for every character $(l,z)$ in the archimedean parameter of a unitary cuspidal representation, gives $|ka|<1/2$ for every $k$, whence $a=0$. The integers $l_j$ need not vanish. The weaker infinitesimal-character comparison does not supply the starting point of this induction.

\paragraph{Which proofs enter?}
The table counts each local file in an import closure once, including the starting file. The second row combines \code{GramIntersectionMatrix/Main.lean} and \code{Automorphic/Main.lean} under \code{GaussianModel/Ramanujan/}. The complete file \code{GaussianModel/Ramanujan/Main.lean} has 6,563 files in its closure and includes the rank-two proof. We avoid importing that file in the shorter argument by using its two earlier ingredients.
\begin{center}
\footnotesize
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{Entry files used in the shorter argument and their import closures.}\label{tab:short-files}
\begin{tabularx}{\linewidth}{@{}Yrr@{}}
\toprule
Entry file, with directory abbreviated & Files & In the model\\
\midrule
\code{Transfers/StrongArtin.lean} & 35,024 & 0\\
Local theorem and application & 2,187 & 2,187\\
Union of the preceding two closures & 37,211 & 2,187\\
\code{Ramanujan/Main.lean} & 6,563 & 6,563\\

\bottomrule
\end{tabularx}
\end{minipage}\par
\end{center}
Here the model column counts files under \code{GaussianModel/}. The second row includes the Weil inequality of Section~\ref{sec:weil}, statements about RH and some rank-two preliminaries. It includes neither the Hecke RH proof nor the rank-two main theorem. Imports bound possible dependencies. The calls in the conditional argument and the one-place deduction specify the results we use.
\source{\at{Reciprocity/AllWeights/AutomorphicForms/Transfers/StrongArtin.lean}{4}, \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/StrongArtinConditional.lean}{4--5}, \at{Functoriality/ClassesOfFields/Main.lean}{29--41, 80--84}, \mkread\ for the assembly.}

\subsection{Completing the standard function over the given field}

\paragraph{Deduction 4. Where can the omitted factors matter?}
Let $\pi$ be unitary cuspidal of rank at least two. Suppose the partial standard function $L^S(s,\pi)$ has no zero in $\Re s>1/2$, and likewise for its contragredient. Take $S$ to consist of the omitted finite places. By Godement--Jacquet~\cite{GJ} the completed function over $F$ is entire and satisfies its functional equation. Write $\Lambda_C(s,\pi)=C^{s/2}\Lambda(s,\pi)$, where $C$ is the conductor and $\Lambda$ has the normalization of Section~\ref{sec:classical}. Then
\begin{equation}
 L^S(s,\pi)=\Lambda_C(s,\pi)\, C^{-s/2}
 L_\infty(s,\pi)^{-1}\prod_{v\in S}L_v(s,\pi)^{-1}.
\end{equation}
Every multiplier on the right is entire. At a finite place the reciprocal is a polynomial in $q_v^{-s}$ and at infinity it is a product of reciprocal gamma factors and nonvanishing exponentials. A zero of $\Lambda_C$ on the right of the line would therefore be a zero of $L^S$. A zero on the left would give one on the right for the contragredient. This proves the assertion for the completion.

In Section~\ref{sec:grh} the proof also compares completions after induction to $\Q$ and deals with bad places. For this deduction we can omit that comparison and all bounds on the omitted parameters. We still need the partial zero theorem. The argument gives neither the extra growth assertions nor the identification of ramified factors for a pair. Rank one requires the separate treatment of poles.

\subsection{Three spectral bounds}

\paragraph{Deduction 5. The spherical case.}
At a spherical archimedean place the infinitesimal parameters $z_j$ have no angular correction, since $l_j=0$ and hence $z_j=s_j$. Section~\ref{sec:everyplace} yields $2\Re z_j\in\Z$. The unitary generic bound then gives
\begin{equation}
 \Re z_j\in\tfrac12\Z\cap(-\tfrac12,\tfrac12)=\{0\}.
\end{equation}
For a real spherical component of rank two with trivial central character, write the parameters as $\nu,-\nu$. Its Laplace eigenvalue is $1/4-\nu^2\ge1/4$. This deduction retains the proof of half-integrality. The source also treats nonspherical components and the passage from representations to Laplace eigenfunctions without a Hecke hypothesis.

\paragraph{Deduction 6. A shorter recurrence for the nonexceptional case.}
In Section~\ref{sec:tensor} suppose $0<\nu<1/2$ and $1/(2\nu)$ is not an integer. For the isobaric sum $B_j$ in that section let $d_j(x)$ be the order of vanishing at $s=x$ of the archimedean gamma ratio
\begin{equation}
 \gamma_\infty(s,B_j)=\varepsilon_\infty(s,B_j)
 \frac{L_\infty(1-s,\widetilde B_j)}{L_\infty(s,B_j)} .
\end{equation}
Apply the binomial expansion of the recurrence in \eqref{eq:gamma-pole}, with $J$ chosen as follows.
Take $J=\lceil1/(2\nu)\rceil$. For $1\le m\le J$ we have $0<2m\nu<1+2\nu<2$. The only possible integer is one, which is excluded. Since $d_0$ vanishes off the integers, the right side is $d_0(0)>0$. Since the numerator has no zeros, $d_J(J\nu)>0$ forces a pole of $L_\infty(s,B_J)$ at $J\nu\ge1/2$, where the archimedean bound excludes a pole of any constituent. This is a contradiction.

The source continues until $(J+1)\nu\ge1$ and derives a Rankin--Selberg zero. We can stop earlier in this case. If $1/(2\nu)=k$ is integral, the source stops at $J=k-1$. Extending the recurrence one step formally would bring in $d_0(1)$, cancelling $d_0(0)$. Thus the separate argument at the central point in Section~\ref{sec:tensor} is still needed.
\source{\at{Functoriality/SmallRank/LFunctions/RankinSelberg/Statements.lean}{91--92}, \mkstmt\ for the archimedean input.}

\paragraph{Deduction 7. Selberg's bound from the Riemann hypothesis in rank two.}\label{ded:selberg}
For $\GL_2$ the archimedean bound can be had at once, without Section~\ref{sec:everyplace} and without any transfer.

\begin{proposition}\label{prop:selberg-short}
Let $\pi$ be a cuspidal automorphic representation of $\GL_2(\A_F)$ with unitary central character, over any number field $F$.
Theorem~\ref{thm:ranktwo}(ii) implies that $\pi_v$ is tempered at every archimedean place $v$.
In particular every nonzero cuspidal eigenfunction of the Laplacian on $\Gamma(N)\backslash\mathbb H$ has eigenvalue $\lambda\ge\tfrac14$.
\end{proposition}

\begin{keyidea}
A pole of a Gamma factor inside the critical strip forces a zero of the $L$-function at the same point.
\end{keyidea}

This observation is classical. Luo, Rudnick and Sarnak \cite{LRS95,LRS} start from it, and bound the exponent by showing that suitable twisted $L$-functions do not all vanish at a point near $\Re s=1$.
Here Theorem~\ref{thm:ranktwo}(ii) excludes the zero directly.
It applies because it concerns the uncompleted partial $L$-function; in the completed function the pole hides the zero.

\begin{proof}
Suppose that $\pi_v$ is not tempered.
It is generic, so by the classification of the unitary representations of $\GL_2(F_v)$ it belongs to a complementary series: it is induced from the characters $\eta|\cdot|^{u}$ and $\eta|\cdot|^{-u}$, with $\eta$ a unitary character of $F_v^\times$ and $0<u<\tfrac12$.
The group $F_v^\times$ is a closed subgroup of the idele class group $C_F$, because the norm is proper on it.
By Pontryagin duality $\eta^{-1}$ extends to a unitary character $\psi$ of $C_F$, that is, to a Hecke character.

The twist $\pi'=\pi\otimes\psi$ is cuspidal, and its component at $v$ is induced from $|\cdot|^{u}$ and $|\cdot|^{-u}$.
Its Gamma factor $\Gamma_{F_v}(s+u)\,\Gamma_{F_v}(s-u)$ has a pole at $s=u$.
The completed function $\Lambda(s,\pi')$ is entire \cite{GJ}, and none of its other archimedean factors vanishes anywhere.
Hence $L(u,\pi')=0$.

Let $\mathfrak n$ be the level of a cusp form in $\pi'$ to which Theorem~\ref{thm:ranktwo} applies.
The partial function $L^{\mathfrak n}(s,\pi')$ is $L(s,\pi')$ times finitely many polynomials in $q_w^{-s}$, so it also vanishes at $s=u$.
But $0<u<\tfrac12$, and Theorem~\ref{thm:ranktwo}(ii) puts every zero with $\Re s>0$ on the line $\Re s=\tfrac12$.
This is a contradiction.

For the last assertion, lift the cusp forms on $\Gamma(N)\backslash\mathbb H$ with eigenvalue $\lambda$ to $\GL_2(\A_\Q)$, with the positive real scalars acting trivially. They lie in a finite sum of representations $\pi$ as above.
Each component $\pi_\infty$ has a nonzero vector fixed by $\mathrm{SO}(2)$. So it is not a discrete series, and it is induced from two characters of the same parity with exponents $\pm\nu$, where $\lambda=\tfrac14-\nu^2$.
Temperedness means that $\nu$ is purely imaginary.
\end{proof}

In classical terms, let $f$ be an even newform of weight zero and level $N$, with $\lambda=\tfrac14-\nu^2$ and $0<\nu<\tfrac12$.
Then
\begin{equation}
\Lambda(s,f)=N^{s/2}\pi^{-s}\,\Gamma\Bigl(\frac{s+\nu}2\Bigr)\Gamma\Bigl(\frac{s-\nu}2\Bigr)L(s,f)
\end{equation}
is entire, so $L(\nu,f)=0$.
For odd $f$ one first twists by an odd Dirichlet character of prime conductor not dividing $N$.

Two remarks delimit the argument.
A statement about the zeros of the completed function $\Lambda$ alone would not suffice, since it says nothing about $\nu$.
And the argument is not circular. The definition of a cusp form in Section~\ref{sec:ranktwo} imposes no spectral restriction at infinity, and the import closure of the rank-two theorem contains neither the theorem of Section~\ref{sec:everyplace} nor the pole count used there.
The argument is the archimedean counterpart of the deletion of an Euler factor in Section~\ref{ss:r2-deletion}: there a large Satake parameter creates a forbidden zero, here a large exponent does.

Does the same work for $\GL_n$?
It would, for a cuspidal representation that is known to correspond to a representation of one of the groups of Section~\ref{sec:group}. At a real place one must then also test against forms of rank two, because twists by characters do not detect an exponent attached to a discrete series.
But the source's proof of that correspondence uses the archimedean theorem over $\Q(i)$.
So this route does not replace Section~\ref{sec:everyplace} for $n\ge3$.
\source{the input: \at{GaussianModel/RankTwo/Statement.lean}{19--37, 39--49, 59}, and \at{GaussianModel/RankTwo/Main.lean}{8}, \mkread. The use of the archimedean theorem over $\Q(i)$: \lean{endT\_of\_core}, \at{AutomorphicForms/GeneralLinear/NumberFields/Parts/Glue.lean}{129--137}; \lean{tI}, \at{AutomorphicForms/GeneralLinear/NumberFields/LFunctions/RiemannHypothesis/GrandRiemannHypothesis.lean}{27--30}; \mkread}

\subsection{Further reductions}

Which part of a proof can one omit if one wants only a particular consequence? The middle column recalls what the source does in the section indicated. In the last column \textbf{S} means in the source, \textbf{C} means ours, checked on paper from the stated inputs, and \textbf{P} means ours, proposed but not checked. The seven preceding deductions have status \textbf{C} under the comparisons stated there.

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{4pt}
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{Scope of the proposed simplifications.}\label{tab:short-scope}
\begin{tabularx}{\linewidth}{@{}rL{.32\linewidth}Y@{}}
\toprule
\S & Argument in the source & Shorter route and its scope\\
\midrule
5 & The zero argument analyzes a smoothed count. &
\textbf{C} Once positivity and agreement in a right half-plane are proved, apply the one-sided Landau lemma of \S2. This saves the analytic argument alone. Equidistribution is still needed.\\
13 & The proof constructs transfers for soluble extensions and their subfields. &
\textbf{C} In a tower of cyclic steps apply~\cite{AC89} to the constituents, together with its local compatibility at every place, and use transitivity of induction and restriction. An arbitrary intermediate field need not be reached by such a tower.\\
16 & The proof estimates prime sums with a remainder. &
\textbf{C} For qualitative equidistribution use Serre's criterion~\cite{Serre} and holomorphy and nonvanishing on $\Re s\ge1$ for the nontrivial irreducible characters. This presupposes the group and untwisted lifts, including the earlier use of GRH.\\
17 & The source constructs the local correspondence. &
\textbf{C} Subsequent classical arguments may take local Langlands from~\cite{HarrisTaylor,Henniart00,Scholze13} in the required normalization. This supplies neither the period rings nor a comparison of the different definitions.\\
20 & The source passes from Frobenius traces to the whole group and then studies the image. &
\textbf{C} For a closed countable set $T$, the inverse image under trace is closed and conjugacy invariant. The union of the Frobenius conjugacy classes outside any finite set is dense in the compact image closure. This gives the trace assertion alone. Finite trace range forces finite image for semisimple representations. The general case needs the additional argument of \S20.\\
24 & The proof uses local sections and produces a homomorphism of fundamental groups. &
\textbf{C} For uniqueness, the difference of the two points in the Jacobian is divisible by every positive integer by Kummer theory. Mordell--Weil makes it zero by finite generation and the Abel--Jacobi map into the Jacobian is injective (Section~\ref{sec:section}). \textbf{P} For existence, the Hom theorem~\cite{Mochizuki99} would still require constructing the homomorphism and checking its hypotheses.\\
25 & The source reduces to regular singularities, controls monodromy and passes to the second conjecture. &
\textbf{C} Use Katz~\cite{Katz70,Katz82} for the regular-singular reduction and the last implication in the classical range. Absence of logarithms, the monodromy argument and the lifting of torsion still need proof.\\
\bottomrule
\end{tabularx}
\end{minipage}\par
\end{center}

\begin{notread}
We read the statements and the assembly of the transfer results used here. We did not follow the proofs of all their inputs or formalize the comparison of the two realizations of cusp forms in Lean. The import counts are a check on the order of dependence alone.
\end{notread}

\setcounter{section}{26}
\section{Where the weight lies}\label{sec:weight}

Which inputs should one examine first? A formal theorem has two aspects. Its proof depends on earlier declarations, and its interpretation depends on the definitions of the objects in the statement. We separate these questions below.

The source notes distinguish a proof we followed (\mkread), a statement we used without following its proof (\mkstmt) and a connection we inferred (\mkinf). A single note can refer to a short calculation or to an entire theory. The marks therefore give no estimate of the proportion of the library we read.

\subsection{The statements that carry the proofs}

\paragraph{The model.}
The Weil inequality, the first proof of RH, the geometric bounds in ranks two and higher, the proof with numerical shtukas and the proof of the $p$-curvature conjecture use the model of Section~\ref{sec:model}. The second Dedekind argument and the tensor-power argument have separate starting points.
Four kinds of statement carry them.

\begin{enumerate}[leftmargin=*]
\item \emph{The model exists.}
The properties of Section~\ref{sec:model} are consistent only if some object has them.
The source produces one by an extremal argument that starts from the crossing theorem (Theorem~\ref{thm:crossing}, \lean{Seed.claim}), for which we know no shorter proof and no classical statement that implies it.
One axiom is strong: slopes add under tensor products (\lean{World.slopes\_tens}).
The second proof of Section~\ref{sec:dedekind} starts instead from a functional on tensors whose distance is not that of a tree (\lean{hasNonTreeFunctional}).
The ambient model of Section~\ref{sec:shtukas} (\lean{exists\_arith}) and the equipped models of Section~\ref{sec:group} (\lean{equipped\_exists}) are separate statements.
So is the model behind the height bound \eqref{eq:theta-height} of Section~\ref{sec:abvar} (\lean{modelExists}), which starts from another crossing theorem (\lean{NoRingIdentity}).
A theorem about every model is empty if there is none, so these come first.

\item \emph{Two exact constants.}
The Weil inequality (Theorem~\ref{thm:weil}) follows by a short count from Riemann--Roch for the model and from the bound \eqref{eq:htK} for a height (\lean{GraphHeights}).
The leading coefficient of \eqref{eq:htK} is exactly the main term of the inequality.
In Section~\ref{sec:dedekind} the same part is played by the upper bound \eqref{eq:ded-upper} and the gain \eqref{eq:ded-gain} at a prime.
In particular, increasing the leading constant leaves a pole at one in the difference to which one applies Landau's lemma. The argument then stops at one.
This is where the arithmetic enters, and it is the first place to look.

\item \emph{Inequalities of Hodge index type.}
In the Ramanujan bound and in the Riemann hypothesis for all ranks the last step is an argument of Weil's kind: the sign of an intersection form constrains the classes that can exist.
In Section~\ref{sec:grh}, for instance, a zero off the line would give a class of self-intersection zero that pairs nontrivially with the reflected dual class; the contradiction comes from applying the sign inequality to a small perturbation of the first class.

The sign is a theorem about the model each time: the vanishing theorem of Section~\ref{sec:ramanujan}, and the inequality (S1) for numerical shtukas of Section~\ref{sec:shtukas} (\lean{hasSeed}).
The top theorem of Section~\ref{sec:grh} has two hypotheses only, the numerical shtukas and the generating series (\lean{hasSeries}), and within the first the weight is on (S1).
(The Ramanujan bound of Section~\ref{sec:ramanujan} has by then been used.)
The inequality (S1) is the deepest step of these sections, the one we know least well, and the one most in need of an independent reading.

\item \emph{Geometric existence theorems.}
Rank two rests on Theorem~\ref{thm:geometry} (\lean{RankTwoForms.geometry}), which attaches to a cusp form an object $\sigma$ that exists but is not constructed.
The Langlands group rests on a theorem of the same kind (\lean{St\_geo}, Section~\ref{sec:group}).
We read both at their top level only.
\end{enumerate}

\paragraph{The transfers.}
Section~\ref{sec:transfers} states a package of theorems on base change, automorphic induction and tensor products over every number field.

It includes the Artin conjecture over every number field. Its proof uses the formal development of automorphic forms outside the model. Appendix~\ref{app:imports} gives the file counts.
It is the largest part of the source that we did not read.
Within it, reciprocity for regular weights over totally real and CM fields and the ordinary lifting theorem are major theorems in their own right (Section~\ref{sec:transfers}).

Much rests on it.
The theorems of Sections~\ref{sec:grh} and~\ref{sec:everyplace} for all number fields take the package as a hypothesis.
The final reciprocity assembly uses transfers as well. The local argument of Section~\ref{sec:local}, the de Rham criterion of Section~\ref{sec:galaut} and the geometric weight estimates of Section~\ref{sec:motives} have distinct inputs.
Section~\ref{sec:shorter} shows that one clause of it, that a cuspidal representation which is tempered at one place is tempered at every place (Theorem~\ref{thm:overfields}), gives the temperedness assertion of Section~\ref{sec:everyplace} for representations, by a short argument.
We do not know a classical reference for this propagation assertion in the stated generality.
A reader should find where its proof uses the hypothesis at the one place.

\paragraph{Converse theorems with few twists.}
In the classical converse theorem one imposes analytic continuation, bounds in vertical strips and functional equations for the twists by all cusp forms of smaller ranks.
Thin families of twists occur in Input~B of Section~\ref{sec:tensor}, in the criterion for $\GL_{n+1}$ in Section~\ref{sec:transfers}, in the two converse theorems of Section~\ref{sec:group}, in the converse step of Section~\ref{sec:everyplace}, and in Proposition~\ref{prop:l2-converse}.
We did not follow the proofs of these criteria.

\paragraph{Galois representations.}
The local correspondence of Section~\ref{sec:local} uses Galois representations attached to automorphic forms on unitary groups, in two places.
The source constructs them from the ordinary points of a Shimura variety (Section~\ref{ss:loc-shimura}), with a tensor product over CM fields and an automorphy lifting theorem behind the tower of Step~4 there.
The classical construction needs the comparison of two trace formulas.
What replaces it here should be understood.

\paragraph{The Galois side and the applications.}
Each of the later sections names its inputs.
They are the following.
\begin{itemize}[leftmargin=2em]
\item Section~\ref{sec:galaut}: the statements in small rank (\lean{theoremC}, \lean{SolubleTowers.towers}, \lean{modFld}), which go well beyond the literature, the use of twists in descent and the separate de Rham criterion.
\item Section~\ref{sec:artin}: the statement \lean{UPlus} on weight zero and finite image.
\item Section~\ref{sec:motives}: the bound \lean{EigenvalueBound} and the $p$-adic cohomology of exponential sums.
\item Section~\ref{sec:abvar}: the height bound \eqref{eq:theta-height}, which for elliptic curves resembles a weak form of Szpiro's conjecture; then the arguments with flags, gluing and effective isogeny estimates.
\item Section~\ref{sec:arthur}: Inputs~L and~M.
\item Section~\ref{sec:section}: Propositions~\ref{prop:padic-sec} and~\ref{prop:curve-criterion}, and the local recognition theorem of Step~2 behind both.
\item Section~\ref{sec:pcurv}: Propositions~\ref{prop:many-forms} and~\ref{prop:few-forms}, the conjugate systems of Step~3, and facts (i), (iii) and (iv) of Step~4.
\end{itemize}

\subsection{The order of dependence}

The transfer argument does not import the proofs in the model. The model arguments for the Weil inequality and the partial zero theorem do not import the transfers. They meet when the hypotheses for all number fields are supplied (Appendix~\ref{app:imports}).

To determine the use of an imported theorem one must follow the proof. For example the transfers import tensor-product constructions of Section~\ref{sec:tensor}. We have not traced all uses of the temperedness statements inside this part of the source.

Three features of the source should be known to a reader who checks this.

\emph{Hypotheses that are proved later.}
Many theorems are stated with a named hypothesis which another file proves.
For a name ending in \lean{\_holds} one must inspect the declaration and its hypotheses to see what has been proved.

\emph{Statements declared under a false hypothesis.}
In one directory, $36$ statements are declared by a proof from the hypothesis \lean{False}.
A proof under this hypothesis gives no unconditional result. A later declaration may refer to the type alone and supply a new proof.
We checked this by a search of the text: outside its own declaration, each of the $36$ names occurs only inside the operator \lean{type\_of\%} that extracts a type, $71$ times in all.
\source{\at{ArtinConjecture/SolubleLayers/Complements/Main/WeakTransferHypothesis.lean}{4--6}, and \at{ArtinConjecture/SolubleLayers/Complements/LinearMethod/Assembly/WeakTransfer.lean}{8, 151}, for one of them, \mkread.}

\emph{Theorems restated as definitions.}
The headline \lean{words} is described in the source as fixing the words of the other headlines.
Most of its clauses do that.
Some assert theorems: the clause \lean{AutomorphicFormDictionary} contains the Ramanujan conjecture and the Riemann hypothesis in a second language for cusp forms, and its proof has $68{,}162$ files in its closure, with the proof of the Riemann hypothesis among them (Appendix~\ref{app:dict}).
So this clause cannot be quoted as a dictionary in an argument that claims to avoid those theorems.
\source{\at{Challenge.lean}{22162--22177}, \mkstmt; \at{Results/Clauses/AutomorphicForms/CuspFormCorrespondence/Main.lean}{1--19}, \mkread.}

We also searched the text of all 129{,}497 files for three signs that something is asserted without proof.
The word \lean{sorry} occurs only in \code{Challenge.lean}, which is the file of statements to be proved.
No declaration begins with \lean{axiom}, and \lean{native\_decide} does not occur.
These are observations about the text. After compilation, each of the 29 statements depends on no axioms outside the three standard ones of Lean (Section~\ref{sec:intro}).

\subsection{The definitions to compare first}

A compiled theorem is about the objects the source defines.
We compared statements with the classical ones clause by clause, and Appendix~\ref{app:dict} is the result.
We did not trace the definitions to their foundations.
The comparisons below matter most, because a difference in any of them would change the meaning of several headlines at once.

\begin{enumerate}[leftmargin=*]
\item \emph{Cusp forms.}
The source has at least four encodings of a cuspidal automorphic representation of $\GL_n$: a single function on the adelic group (\lean{Form}), a space of such functions (\lean{Cusp}), a set of functions generated by each of its members (\lean{CuspidalRep}), and, in the transfers, an object with local parameters at every place.
Different headlines use different ones.
The clause \lean{AutomorphicFormDictionary} relates the second and third, and the structure \lean{Model.Forms} the second and fourth.
The theorem \lean{FormLink} takes the first to the fourth over every number field, with the Satake parameters wherever the form has them. Section~\ref{sec:shorter} says where the distinction matters.
One should also check that each definition excludes Eisenstein series and their residues, for which the theorems are false: the constant function on $\GL_2$, a residue of an Eisenstein series, has the parameters $q_v^{\pm1/2}$.
\source{\at{Challenge.lean}{678--683, 4038--4042, 19719--19726, 23578--23594}; \lean{FormLink}, \at{Functoriality/Statements/Statements/AutomorphicRepresentations/Functoriality.lean}{118--121}, proved in \at{Functoriality/Statements/ArchimedeanParameters/CuspFormParameter.lean}{500}; \mkstmt.}

\item \emph{The local correspondence as a parameter.}
The headlines on $L$-functions are stated for every system of local data that satisfies the characterisation of Section~\ref{sec:local}, and Theorem~\ref{thm:llc} says that such a system exists.
So the local factors at ramified places mean what they should if the characterisation in the source is Henniart's.
We compared the clauses; the definitions of the local $\gamma$-factors of pairs beneath them we did not.

\item \emph{Galois representations and their properties.}
``Geometric'', ``de Rham'' and ``pure'' are defined in the source from its own period rings and its own cohomology of varieties.
Clauses of \lean{words} assert that two definitions of each agree.
An independent comparison with Fontaine's definitions, and of the cohomology with \'etale cohomology, has not been made by us.

\item \emph{The objects that have no classical counterpart.}
The model, numerical shtukas, covers and the Langlands group of Section~\ref{sec:group} are new.
For these there is nothing to compare.
The check is that they exist, and that the classical statement which a headline draws from them does not mention them.
\end{enumerate}

\subsection{Tests}

Three tests of the statements need no compiler.

The first is to specialise.
Known cases can test parts of a statement. Rank one tests the identification with Hecke characters, and holomorphic eigenforms test the normalization of the finite-place Ramanujan bound \cite{Deligne355,DeligneWeilI}. The rank-one identification leaves RH open.
A quadratic field tests factorisations and normalisations: its Dedekind zeta function is $\zeta(s)L(s,\chi)$.

The second is to weaken.
Keep the functional equation and drop the Euler product. Which step of each argument now fails?
In Section~\ref{sec:rh} it is where the zeros are read off from sums over primes, and in Section~\ref{sec:grh} it is where the zeta integral of a cusp form is matched with its $L$-function.

The third is the one that the form of the source invites.
Each proof is a chain of named statements, and a statement can be believed, doubted or tested on its own.
The lists in this section and at the end of each section above say where to begin.

\begin{notread}
This section adds no reading of the source to that of the earlier sections, apart from the three searches of the text described above.

The closure of the proof of \lean{AutomorphicFormDictionary} was computed from the imports, as in Appendix~\ref{app:imports}.
\end{notread}

\clearpage
\appendix
\setcounter{section}{0}
\section{A dictionary for the statements}\label{app:dict}

Two questions recur when reading \code{Challenge.lean}. Does a declaration change how an object is presented, or does it assert a new property of that object? Which hypotheses are needed when passing between presentations? This appendix gives a guide to the statements. Unqualified line numbers in the tables refer to \src{Challenge.lean}{\code{Challenge.lean}} at \version. They locate definitions, not proofs.

\subsection{Local and global conventions}

\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{Local and global conventions.}\label{tab:dict-local}
\begin{tabularx}{\linewidth}{@{}L{.23\linewidth}Y@{}}
\toprule
Notation & Convention in this paper\\
\midrule
$F,v,q_v$ & A number field, a place and, for $v$ finite, the cardinality of its residue field. A place of degree one has $q_v$ prime. An auxiliary \lean{Fld} puts the number field inside a fixed algebraic closure of $\Q$.\\
$\alpha_\pi(v,j)$ & At a spherical finite place the inverse standard factor is $\prod_j(1-\alpha_\pi(v,j)q_v^{-s})$. The normalized $j$-th Hecke eigenvalue is $e_j(\alpha_\pi(v))$.\\
$\mu_\pi(v,j)$ & At a spherical infinite place the argument of the gamma factor is $s-\mu_\pi(v,j)$. The source writes $s+u$, so $u=-\mu_\pi(v,j)$ (9267--68, 9944). Section~\ref{sec:everyplace} writes $z$ for the additive shift. Equality of infinitesimal characters alone need not identify real sign characters.\\
$\pi\boxplus\pi'$ & Isobaric sum. Parameters concatenate with multiplicity. A \lean{RealIsobaricSum} permits real twists. Unitarity of all summands is a further assertion.\\
$\pi\boxtimes\pi'$ & Tensor product transfer. At a common spherical place take all pairwise products, with multiplicities. The product of the two standard $L$-functions instead corresponds to $\boxplus$.\\
$\mathrm{BC},\mathrm{AI}$ & Base change restricts local parameters. Automorphic induction sums their local inductions over places above $v$. At an unramified place of residue degree $f$, the respective operations are taking $f$-th powers and taking all $f$-th roots.\\
$\Frob_v$ & Arithmetic Frobenius acts on the residue field by $x\mapsto x^{q_v}$. Geometric Frobenius is its inverse, of degree $-1$ in the local parameter convention. In Section~\ref{sec:abvar} arithmetic Frobenius acts on the covariant Tate module. Its eigenvalues agree with those of geometric Frobenius on the dual. In $L_F$ (Sections~\ref{sec:group} and~\ref{sec:lifts}) $\Frob_v$ is an element for which $\varphi(\Frob_v)$ has the Satake parameters as eigenvalues; its image in $G_F$ is a geometric Frobenius. In Section~\ref{sec:motives} the symbol stands for the geometric Frobenius.\\
$w,\chi_{\rm cyc}$ & Pure weight $w$ gives absolute value $q_v^{w/2}$. Use $u=s-w/2$ to move the critical line to $\Re u=1/2$. The cyclotomic character has Hodge--Tate weight $-1$. In \lean{Chow.Motive} the twist index $m$ multiplies by $\chi_{\rm cyc}^{-m}$.\\
\bottomrule
\end{tabularx}
\end{minipage}\par

\subsection{What the declaration \lean{Results.words} contains}

The order is that of \at{Results/Main.lean}{111--115}. In this table \textbf{D} marks an identification of definitions and \textbf{T} marks an assertion of existence, uniqueness or a further theorem, even when it comes with a comparison. The clause \lean{CompletedLDataExist} belongs to \lean{CompletedLFunctionResults}. The remaining unqualified names belong to \lean{MainClauses.ArithmeticGeometry}. The two clauses called \lean{AutomorphicFormDictionary} have different contents.

{\tablefont
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{The analytic and automorphic clauses of the dictionary.}\label{tab:dict-analytic}
\begin{tabularx}{\linewidth}{@{}lL{.25\linewidth}YL{.17\linewidth}@{}}
\toprule
 & Clause & Content & Lines\\
\midrule
T & \lean{Words} & Local fields, reciprocity maps, components, multiplicities and twists. Includes generalized Ramanujan for unitary sums at finite and infinite places. & 22741--43, 22785--86\\
T & \lean{LocalCorrespondence.}\allowbreak\lean{LLC} & The local fields include each $\Q_p$ and its finite extensions up to isomorphism. The Artin map and epsilon factors exist uniquely and the correspondence is unique up to isomorphism. Includes Henniart's characterization and compatibility with norms and field isomorphisms. & 8259--61, 8275--92\\
T & \lean{CompletedLDataExist} & Completion data, dual and tensor parameter families. & 9328--29\\
T & \lean{Model.Extensions} & Models of number fields inside $\Qbar$ and transport for extensions. & 9200--02, 23620--22\\
T & \lean{Model.}\allowbreak\lean{AutomorphicForm}\allowbreak\lean{Dictionary} & Bijection between \lean{Cusp} and cuspidal \lean{Rep}, preserving Satake data and parameters. Transport of complex Artin representations and comparison of local and global factors. & 23580--23616, 23653--54\\
T & \lean{Model.}\allowbreak\lean{MultiplicityOne}, \lean{Field.Choices} & Strong multiplicity one for isobaric families. Field models, charts and coefficient isomorphisms exist. & 23634, 24303--04\\
T & \lean{FlathDecomposition.}\allowbreak\lean{Result} & Flath's restricted tensor product decomposition and uniqueness of local components. & 30793--30884\\
T & \lean{LocalConstants}\allowbreak\lean{AreDeligne} & Properties of local Artin maps, additive characters, self-dual measures and epsilon factors. & 19589--93\\
T & \lean{AutomorphicForm}\allowbreak\lean{Dictionary} & Bijection of unitary isobaric sums, lifts, extension of scalars, induction, Ramanujan, RH for completions and prime sums with remainder $O(\sqrt{x}\log^2 x)$. & 19931--34, 22118, 22159--77\\
\bottomrule
\end{tabularx}\end{minipage}}\par

{\tablefont
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{The arithmetic clauses of the dictionary.}\label{tab:dict-arith}
\begin{tabularx}{\linewidth}{@{}lL{.25\linewidth}YL{.17\linewidth}@{}}
\toprule
 & Clause & Content & Lines\\
\midrule
T & \lean{Ring.}\allowbreak\lean{PeriodRingsComparison} & Existence of identifications of period rings with prescribed images and invariants. & 27339--40\\
D & \lean{Ring.}\allowbreak\lean{FontaineDefinitions}\allowbreak\lean{Agree} & Comparison of Fontaine's conditions, weights and Weil--Deligne data. & 27344--56\\
T & \lean{Ring.EveryField} & Existence of local realizations and comparison of de Rham conditions and weights over arbitrary number fields. & 27383--90\\
T & \lean{Ring.Applications} & Reciprocity in both directions away from $\ell$, with uniqueness, for $L$-algebraic cuspidal and irreducible geometric representations. Includes purity with weight--monodromy for smooth projective varieties over $p$-adic fields. & 4389--4402, 27430--35, 27467--68\\
T & \lean{Ring.Weights} & Transport along embeddings, semisimplicity of Frobenius and purity with weight--monodromy for arithmetic semisimple representations. & 27499--27507\\
T & \lean{Place.Words} & Frobenius lifts, complex conjugations, embeddings and local constructions. & 31977--90, 32011--15\\
T & \lean{LocalGlobal}\allowbreak\lean{Compatibility} & Existence of local realizations and three comparisons in \lean{ReciprocityAllWeights} concerning Weil--Deligne data, de Rham representations and period rings. & 9572--76, 9593--9604\\
T & \lean{Existence} & Local pair factors, central characters, Artin data, shifts and quadratic extensions. The weight clause includes temperedness. The last clause asserts purity with weight--monodromy for smooth proper varieties over $p$-adic fields. & 19504--12, 27568--82\\
T & \lean{ArtinSatoTate.}\allowbreak\lean{FrobeniusExists}\allowbreak\lean{AtEveryPlace} & Frobenius lifts exist at every finite place. & 4316--17\\
\bottomrule
\end{tabularx}\end{minipage}}\par

The clause \lean{AutomorphicFormDictionary} itself includes RH. To use a comparison in a proof of RH one must isolate an earlier comparison that does not use this clause.
\source{\at{Results/Clauses/AutomorphicForms/CuspFormCorrespondence/Main.lean}{8--19}, \mkread.}

\subsection{The uses of shtuka and of motive}\label{app:shtuka}

Table~\ref{tab:shtuka} compares the first six entries with the shtukas of Drinfeld.

\begin{description}[style=nextline,leftmargin=1em]
\item[Numerical shtukas, Section~\ref{sec:shtukas}.]
The data include intersection numbers for $2r$ divisors, a sign inequality, a determinant scaling law and conditions detecting chains (\at{GaussianModel/AllRanks/Defs/Shtukas.lean}{26--34}). The field $\mathrm{Sht}$ used to construct them is in \at{GaussianModel/AllRanks/ShtukaField/Defs.lean}{95--108}, and its two legs are in \at{GaussianModel/AllRanks/ShtukaField/Legs.lean}{13--49}. Section~\ref{sec:group} uses this field again, and there a second structure called \lean{Shtukas} collects the data on the square of a cover (\at{GaussianModel/FormsAsCovers/Cover/Main.lean}{21--48}).
\item[Shtuka of a representation, Section~\ref{sec:abvar}.]
The input is a semisimple $\Q_\ell$-representation whose Frobenius traces at almost all $v$ are integers of absolute value at most $C\,q_v^\theta$, with $\theta\ge0$ (27550, 28684--89). The output is a family of filtrations on quotients of its integral image algebra with a scaling law for Frobenius conjugation (28646--89).
\item[Local shtukas, Section~\ref{sec:arthur}.]
These are local moduli of chains of modifications over ramified Witt vectors, with a Frobenius condition on the frame. See \at{GaussianModel/ArthurParameters/ShtukaModuli/ShtukaFamilies.lean}{73--79, 116--126}. The closing equation is exact for a \lean{Path} and holds modulo an ideal for a \lean{Family}; the underlying structure \lean{Shtuka} does not impose it. An auxiliary version for matrices of Witt vectors is in \at{GaussianModel/ArthurParameters/AmbientVariety/Defs.lean}{21--30}.
\item[Matrices of characters, not treated in this paper.]
A matrix of continuous characters $\Ql\to K^\times$ all of whose $2\times2$ minors of logarithms vanish (\at{GaussianModel/SteinbergForms/Leaf/Defs.lean}{13--15}). The logarithm $f$ of such a character in a period ring of Fargues and Fontaine satisfies $\varphi(f)=\ell f$, and the map $\theta$ from this ring to $\C_\ell$ sends $f$ to the usual logarithm (\at{GaussianModel/SteinbergForms/Leaf/FarguesFontaineCurve/Logarithm.lean}{134--145}).
\item[\lean{ShtukaCondition}, Section~\ref{sec:abvar}.]
A family of filtrations on a vector space, indexed by a positive real scale. Under small dilations it changes only near finitely many scales, the legs, and there with a prescribed relative position (\at{Results/Clauses/Shtukas/Defs.lean}{221--230}). We found no theorem that uses it.
\item[\lean{Shtuka}, a list of axioms.]
It assigns elements of abstract lattices to linear forms and to functions of compact support. A lattice here is an ordered set with joins and intersections, and the rank of an element is a nonnegative real number or infinity (\at{Results/Clauses/Defs/Shtuka.lean}{13--46}). A formula for ranks is defined as a proposition, \lean{St\_shtuka\_rank}, in lines 48--51. We found no proof of it and no other use of the structure.

The name \lean{Shtuka}$_2$ also labels a namespace for systems of ranked lattices and flags (\at{GaussianModel/FiniteCovers/Algebraicity/Shtukas/Readings/ReadingSpaces.lean}{22--81}); it is not a further structure of that name.
\item[Homological motive, Section~\ref{sec:motives}.]
A variety, a family of projectors given by common correspondences, and a twist (25989--26008). The realization at one prime forgets part of this presentation.
\item[\lean{Positive.Motive}, Section~\ref{sec:abvar}.]
An auxiliary $2$-adic algebra with Galois data, trace, involution and additional hypotheses (28596--28611). The source asserts positivity for every such object as a conclusion (37222--23).
\end{description}

\subsection{The further clauses of the section conjecture headline}

The first three rows below distinguish the three versions concerning sections. The rest index the companion assertions in \at{Results/Main.lean}{234--258}. We give the lines of the definitions so the reader can check their quantifiers separately. In particular a prime restriction in a tower theorem need not occur in the final pro-$p$ recognition criterion.
{\tablefont
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{The three statements concerning sections.}\label{tab:dict-curves}
\begin{tabularx}{\linewidth}{@{}L{.24\linewidth}Yl@{}}
\toprule
Subject & Scope & Lines\\
\midrule
Proper curves & Smooth, proper, geometrically connected curves of genus $g\ge2$ over number fields. The headline also asserts existence of examples over every number field. & 29499--29501\\
Open curves & $2g+\deg(\text{cusps})>2$. Separate sections arising from rational points from those in cusp decomposition groups. & 35066--83\\
Birational sections & The function-field statement for a smooth proper geometrically connected integral curve has no genus bound in its outer quantifiers. & 35093--35104\\
\bottomrule
\end{tabularx}\end{minipage}}\par

\paragraph{Recognition, forms and towers.}
The column at left below is the line in \src{Results/Main.lean}{\code{Results/Main.lean}}. The right column lists the starting lines or ranges in \code{Challenge.lean}. These are statement references only. Section~\ref{sec:section} discusses the argument for sections. The table does not certify the proofs of the companion assertions.

{\tablefont
\par\noindent\begin{minipage}{\linewidth}\captionsetup{type=table,position=top}
\caption{Companion assertions in the section theorem.}\label{tab:dict-towers}
\begin{tabularx}{\linewidth}{@{}lYL{.30\linewidth}@{}}
\toprule
Line & Companion assertions & Definitions\\
\midrule
237 & Reciprocity for hyperbolic extensions, complements and the local law. The local law has $p\ne2$ and $g\ge2$. & 29796, 31565, 35431\\
238 & Criterion without an explicit ramification condition, the one-place criterion with a surface presentation, smooth versus nodal under weight and Hodge--Tate hypotheses, and further Hodge--Tate conclusions. & 35587, 35593, 35598, 35603\\
239--40 & Both geometric and nongeometric examples, entireness criterion, the $L$-object, its Artin values and its own entireness criterion. & 29799, 29930, 30131, 30184, 31624\\
241--43 & The curve $L$-group, curves as parameters, spectral decomposition, multiplicity one and the source's assertion that Ihara's map from $G_\Q$ to its Grothendieck--Teichm\"uller group is an isomorphism. & 30455, 35706, 30738, 35655, 30478\\
244--47 & Closed pro-$p$ surface groups for $g\ge2$, both directions of recognition and examples. Everywhere unramified alone does not imply geometricity in these examples. & 37110, 36108, also the quantifiers at 245--47 of \code{Main.lean}\\
248--49 & Punctured pro-$p$ version, geometricity, uniqueness and both kinds of examples. & 37205, 36446, 36450, 36454\\
250 & Metabelian level and lifting at higher levels (both require $p\ge4g-1$ and $g\ge2$), inverse limits and outer actions ($g\ge2$ for the latter). & 36304, 36313, 36332, 36529\\
251 & Examples for $g\ge2$. Eigenforms, automorphy and determination up to twist for $g\ge2$, $p\ge4g-1$. & 36534, 36776, 36786, 36795\\
252 & Towers and curves for $g\ge2$, $p\ge4g-1$. The de Rham criterion and the full curve assertion, the latter for $p\ge5$ and $g\ge2$. & 36805, 36815, 36563, 36839\\
253 & Multipliers for $g\ge2$. For $p\ge4g-1$, tower existence for $g\ge2$ and normalization with an example for $g\ge3$. & 36844, 36849, 36885, 36954\\
254--55 & Exact matching, exact towers and curves, asymmetric curves and towers, all for $g\ge3$ and $p\ge4g-1$. The asymmetric examples allow extension of the number field. & 36915, 36925, 36935, 36981, 36987\\
256--58 & Closed reciprocity at every prime for $g\ge2$, curve uniqueness for $g\ge2$, $p\ne2$. For $p\ge4g-1$, normalized and asymmetric eigenforms require respectively $g\ge2$ and $g\ge3$. General pro-$p$ reciprocity and uniqueness with identifications. & 37132, 37026, 37059, 37089, 37127, 37186\\
\bottomrule
\end{tabularx}\end{minipage}}\par

\subsection[The Lefschetz vanishing used in Section~\ref*{sec:arthur}]{The Lefschetz vanishing used in Section~\ref{sec:arthur}}\label{app:inputL}

Input L concerns the degree of a class after restriction to a cut. We group the hypotheses by their role.

\begin{proposition}[Input L, \lean{Cut.Lefschetz}]
\label{prop:inputL}
Work over $k=\overline{\F}_p$. Let $C$ be a $\Gamma$-covering of $M$ which is a lamination over a symmetric measure space $\Omega$. Suppose the unitary representation $\rho$ of $\Gamma$ is weakly contained in $L^2(\Omega)$. The source supplies the averaging theorem used below.

\begin{enumerate}[leftmargin=*]
\item Let $\mathcal W$ be an integral orbifold of finite type with a smooth small $\Gamma$-covering $D$ and a dominant rational map to $M$ compatible with the coverings. In the source the map is given by an injective graded homomorphism from the ring of $M$ to that of $\mathcal W$.
\item Let $\omega$ belong to the cone at every point of $D$. Require two sections of degree $\omega$ algebraically independent over the ring of $M$.
\item Let $z$ be a point of $D$ whose cut is projective and smooth, and whose ideal contains a section of degree $\omega$ whose image in $I_{z,y}/\mathfrak m_y I_{z,y}$ is nonzero at every closed point $y$ of the cut. Here $I_{z,y}$ is the local ideal and $\mathfrak m_y$ the maximal ideal.
\end{enumerate}
Let $\varphi_0$ be a $K$-group class with $\rho$-coefficients fixed by twisting with $\omega$. If its restriction to the cut is supported in dimension zero, then its degree there is zero.
\end{proposition}
\source{\at{GaussianModel/ArthurParameters/Degeneration/Orbifold/Defs.lean}{16--21, 32--40}, \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/Main.lean}{6--9}, \mkstmt.}
The proof invokes \lean{GoodAveraging}, proved in \at{GaussianModel/ArthurParameters/Degeneration/Orbifold/SquareAveraging.lean}{7--12} using \lean{exists\_isHard}. The passage from the model to the needed hardness assertion is recorded in \at{GaussianModel/Ramanujan/HardFields/Main.lean}{14}. The conclusion is a vanishing theorem with coefficients in a unitary local system.

\clearpage
\section{The headline declarations and where each is discussed}\label{app:table}

The source collects its main theorems in three short files.
The file \code{Results/Main.lean} has nineteen theorems and one alias and four conjunctions of earlier statements; \code{Results/Definitions.lean} has three; \code{Results/Beyond.lean} has two.
That makes twenty-nine declarations.
Section~\ref{ss:intro-statements} describes them one by one, in the same order, with an outline of each proof.
Most of them collect several assertions, and the column headed ``Principal content'' names only the principal ones, in a phrase.
A phrase cannot carry hypotheses.
The sections give the statements we treat, with their hypotheses, and where a phrase below and a section differ, the section is the one to trust.
Table~\ref{tab:headlines} gives the nineteen main declarations. Table~\ref{tab:others} gives the five restatements and the other five declarations.

\begin{table}[ht]
\footnotesize\renewcommand{\arraystretch}{1.04}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{0.36\textwidth}rYL{0.1\textwidth}@{}}
\toprule
Declaration & Line & Principal content & \S \\
\midrule
\code{words} & 111 & the local Langlands correspondence for $\GL_n$; completed $L$-functions; the dictionary between the source's objects and the classical ones; some clauses restate main theorems in a second language (Appendix~\ref{app:dict}) & \ref{sec:local}, \ref{app:dict} \\
\code{cusp\_\allowbreak forms\_\allowbreak are\_\allowbreak covers} & 122 & the Satake parameters of a cuspidal eigenform on $\GL_n$ over a number field are, at almost all places, those of an irreducible unitary representation of one group & \ref{sec:group} \\
\code{ramanujan\_\allowbreak selberg} & 127 & unitary cusp forms are tempered at every place; Selberg's conjecture; the Laplace eigenvalue & \ref{sec:ranktwo}, \ref{sec:ramanujan}, \ref{sec:everyplace} \\
\code{riemann\_\allowbreak hypothesis\_\allowbreak standard\_\allowbreak and\_\allowbreak pairs} & 132 & the Riemann hypothesis for cusp forms, isobaric sums and Rankin--Selberg pairs & \ref{sec:rh}, \ref{sec:grh} \\
\code{base\_\allowbreak change\_\allowbreak induction\_\allowbreak strong\_\allowbreak artin} & 139 & base change, automorphic induction, the strong Artin conjecture, for every extension of number fields & \ref{sec:transfers}, \ref{sec:lifts} \\
\code{purity\_\allowbreak and\_\allowbreak riemann\_\allowbreak hypothesis} & 146 & purity and the Riemann hypothesis for $\ell$-adic representations of $G_F$, under hypotheses of integral Frobenius polynomials or traces, or of purity & \ref{sec:motives} \\
\code{eigenvalue\_\allowbreak one\_\allowbreak quarter\_\allowbreak implies\_\allowbreak artin} & 152 & a Maass cusp form for a congruence subgroup, a Hecke eigenform of Laplace eigenvalue $\tfrac14$, comes from an even Artin representation & \ref{sec:artin} \\
\code{cusp\_\allowbreak forms\_\allowbreak equiv\_\allowbreak irreducible\_\allowbreak representations} & 157 & a system of Satake parameters is represented by the group if and only if it is weakly automorphic; uniqueness of the group, in the two senses of Section~\ref{sec:group} & \ref{sec:group} \\
\code{functoriality\_\allowbreak all\_\allowbreak representations} & 170 & lifts along representations of $L$-groups & \ref{sec:lifts} \\
\code{galois\_\allowbreak to\_\allowbreak automorphic} & 174 & geometric Galois representations are automorphic & \ref{sec:galaut} \\
\code{riemann\_\allowbreak hypothesis\_\allowbreak automorphic\_\allowbreak and\_\allowbreak sato\_\allowbreak tate} & 178 & the Riemann hypothesis for $L(s,\pi,r)$; the Sato--Tate law & \ref{sec:lifts} \\
\code{automorphic\_\allowbreak to\_\allowbreak galois} & 190 & Galois representations of algebraic automorphic representations; compatibility at every place & \ref{sec:autgal} \\
\code{arithmetic\_\allowbreak representations\_\allowbreak de\_\allowbreak rham} & 198 & a semisimple representation with integral pure Frobenius polynomials over one number field is de Rham; the Fontaine--Mazur equivalences & \ref{sec:galaut} \\
\code{weight\_\allowbreak monodromy\_\allowbreak theorem} & 203 & the weight--monodromy conjecture over $p$-adic fields & \ref{sec:motives} \\
\code{artin\_\allowbreak type\_\allowbreak implies\_\allowbreak artin} & 208 & an $\ell$-adic representation ramified at finitely many places, with finite image of inertia above $\ell$, has finite image & \ref{sec:artin} \\
\code{weights\_\allowbreak zero\_\allowbreak one\_\allowbreak iff\_\allowbreak abelian\_\allowbreak varieties} & 211 & semisimple representations with integral Frobenius polynomials and roots of modulus $\sqrt{q_v}$ are the sums of constituents of abelian varieties; irreducible geometric representations with Hodge--Tate weights in $\{0,1\}$ & \ref{sec:abvar} \\
\code{hasse\_\allowbreak weil\_\allowbreak smooth\_\allowbreak proper} & 223 & the Hasse--Weil conjecture for smooth proper varieties & \ref{sec:motives} \\
\code{section\_\allowbreak conjecture\_\allowbreak theorem} & 234 & Grothendieck's section conjecture over number fields & \ref{sec:section} \\
\code{p\_\allowbreak curvature\_\allowbreak theorem} & 280 & the $p$-curvature conjecture of Grothendieck and Katz & \ref{sec:pcurv} \\
\bottomrule
\end{tabularx}
\caption{The nineteen theorems of \code{Results/Main.lean}, with the line at which each begins.}\label{tab:headlines}
\end{table}

\begin{table}[ht]
\footnotesize\renewcommand{\arraystretch}{1.04}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{0.3\textwidth}L{0.2\textwidth}YL{0.1\textwidth}@{}}
\toprule
Declaration & File and line & Content & \S \\
\midrule
\code{ramanujan} & \code{Main}, 288 & the same as \code{ramanujan\_\allowbreak selberg} & \ref{sec:ranktwo}, \ref{sec:ramanujan}, \ref{sec:everyplace} \\
\code{riemannForMotives} & \code{Main}, 289 & lines 146, 174 and 223 together & \ref{sec:galaut}, \ref{sec:motives} \\
\code{automorphyOfMotives} & \code{Main}, 290 & lines 174 and 223 together & \ref{sec:galaut}, \ref{sec:motives} \\
\code{grandRiemann} & \code{Main}, 291 & lines 132 and 178 together & \ref{sec:grh}, \ref{sec:lifts} \\
\code{eigenvalueOneQuarter} & \code{Main}, 292 & lines 152 and 208 together & \ref{sec:artin} \\
\midrule
\code{points\_\allowbreak are\_\allowbreak zeros\_\allowbreak definition} & \code{Definitions}, 59 & points of $y^2=x^3-x$ over the model and zeros of $\zeta$ & \ref{sec:points} \\
\code{shtukas\_\allowbreak definition} & \code{Definitions}, 62 & the shtuka of a semisimple $\ell$-adic Galois representation with a bound on the traces of Frobenius & \ref{sec:abvar} \\
\code{periodRings} & \code{Definitions}, 65 & the period rings and their comparison & \ref{sec:local} \\
\midrule
\code{arthurForm} & \code{Beyond}, 9 & Arthur's form of the Ramanujan conjecture for split groups, at unramified places & \ref{sec:arthur} \\
\code{genericTempered} & \code{Beyond}, 15 & generic Iwahori-spherical components are tempered & \ref{sec:arthur} \\
\bottomrule
\end{tabularx}
\caption{The five restatements, and the declarations of \code{Results/Definitions.lean} and \code{Results/Beyond.lean}.}\label{tab:others}
\end{table}

Two further results are useful for reading Section~\ref{sec:grh}.
They are intermediate: the headline at line 132 is about the completed $L$-function, and these two, which are proved with the model but do not mention it, are about the partial Euler product and about the common zeros of zeta integrals.
They are \lean{riemannHypothesis} and \lean{criticalLine} of \at{GaussianModel/AllRanks/Main.lean}{7--9}, which are Theorems~\ref{thm:grh-partial} and~\ref{thm:grh-line}.

\source{\at{Results/Main.lean}{111--292}; \at{Results/Definitions.lean}{59--65}; \at{Results/Beyond.lean}{9--15}; the list of declarations \mkread}

\subsection{What each declaration contains, and what we treat}\label{app:clauses}
Most declarations are conjunctions of many clauses. Tables~\ref{tab:clauses} and~\ref{tab:clauses2} group them by subject. They say, for each declaration, what has a proof in outline in this paper, what is only stated here, and what we do not treat. A proof in outline may rest on inputs that we did not read, and the sections name them. The five restatements are omitted, and so are most clauses that repeat a theorem in another language.

\begin{table}[ht]
\footnotesize\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}rL{.27\textwidth}L{.27\textwidth}Y@{}}
\toprule
 & Proof in outline & Stated only & Not treated\\
\midrule
\num{1} & local Langlands correspondence for $\GL_n$ & the other clauses, listed in Tables~\ref{tab:dict-analytic} and~\ref{tab:dict-arith} & \\
\num{2} & every cuspidal eigenform is an irreducible representation of the group, at almost all places & the forms at every place and for isobaric sums & existence of cusp forms with any given central exponent\\
\num{3} & temperedness at all places; the bound for the Laplace eigenvalue & the classical form over number fields & cusp forms exist in every rank; existence of Haar measures on $\SL_n$ over the local fields\\
\num{4} & zeros, poles and functional equation for unitary cusp forms, unitary isobaric sums and their pairs & infinitely many zeros & the conductor; non-unitary twists, with zeros on shifted lines; the order of vanishing as a function on isobaric sums; growth; local factors of pairs by zeta integrals\\
\num{5} & base change, induction, strong Artin, tensor products & Mackey's criterion, Galois and cyclic descent, inductivity of factors & extension of a representation from the group of $K$ to that of a smaller field, as a criterion for being a base change; Clifford theory of base change; descent of invariant forms after a twist\\
\num{6} & Riemann hypothesis for a pure arithmetic representation & integral Frobenius traces of polynomial growth in $q_v$ imply pure composition factors; the true Euler factors away from $\ell$ & the criterion for unramified places; systems of representations; further bounds for prime sums; comparison of definitions of $\ell$-adic representations\\
\num{7} & finite image, algebraic eigenvalues, level, converse & the form over number fields; the conductor is the least level & existence of such forms over every field; the full dictionary of oldforms\\
\num{8} & both directions of the correspondence & uniqueness of the group & the forms of the group over the Weil group; comparison of the several definitions; lifts, tensor induction and Artin twists in the second language\\
\num{9} & lifts at every place; cuspidality & symmetric powers, tensor products, Asai lifts & maps between two $L$-groups; the Weil form; lifts of Galois representations, also above $\ell$; lifts for other extensions of the dual group; $\ell$-adic realizations of representations of the $L$-group of type $A_0$\\
\num{10} & automorphy; purity; compatibility at every place & & subquotients of Tate twists of cohomology\\
\num{11} & Riemann hypothesis for $L(s,\pi,r)$; Sato--Tate for forms, with remainder; Sato--Tate for geometric Galois representations & the comparison of the two forms of Sato--Tate & classification of the groups $H$ in low rank and for products; the full comparison for cohomology, uniform in $\ell$; comparison of two choices of $L_F$; orders of zeros and poles for lifts; non-unitary lifts; the form over the Weil group\\
\num{12} & existence; compatibility away from $\ell$ and above $\ell$ & independence of $\ell$; action of $\Aut(\C)$ & semistable, crystalline and unramified criteria; fields of rationality and models over them; the converse from traces\\
\num{13} & arithmetic implies de Rham & the Fontaine--Mazur equivalences & the further equivalent conditions, through compatible systems\\
\bottomrule
\end{tabularx}
\caption{The clauses of the declarations, entries \textbf{1} to \textbf{13}.}\label{tab:clauses}
\end{table}

\begin{table}[ht]
\footnotesize\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}rL{.27\textwidth}L{.27\textwidth}Y@{}}
\toprule
 & Proof in outline & Stated only & Not treated\\
\midrule
\num{14} & weight--monodromy for $\ell\ne p$, smooth proper varieties & the case $\ell=p$; global representations & \\
\num{15} & finite image; the correspondence with forms of Artin type & equivalence with Hodge--Tate weights zero; Satake parameters that are roots of unity & the comparison of complex and $\ell$-adic versions\\
\num{16} & the representations come from abelian varieties & weights in $\{0,1\}$; the correspondence with cusp forms; local factors at every place & existence of an example over every field; reduction and cohomology for an abelian variety with an embedding of the centre of its endomorphism algebra; the classical facts collected in one clause\\
\num{17} & Hasse--Weil for smooth proper varieties & projectors and motives, as far as Section~\ref{sec:motives} goes & schemes of finite type, compactifications, isotypic parts; endomorphisms, duality, twists and trace formulas for projective and smooth proper motives\\
\num{18} & the section conjecture for proper and open curves, and the birational form &  & existence of curves of genus at least $2$ over every field; reciprocity for fundamental groups: laws at one place, $L$-objects, $L$-groups of hyperbolic curves and their spectral decomposition, the isomorphism of Ihara, pro-$p$ and metabelian towers, indexed in Tables~\ref{tab:dict-curves} and~\ref{tab:dict-towers}\\
\num{19} & the conjecture of Grothendieck and its form by Katz & the forms over function fields; independence of the model & the form in several coordinates; equations of higher order in one unknown; the Lie algebra of an algebraic group is a subspace\\
\num{25} & points and zeros & existence of the model with the extra hypothesis and of presentations & \\
\num{26} &  & existence of the shtuka, whose construction Section~\ref{sec:abvar} describes; scaling; the spanning theorem of Lang's type; positivity & the further conditions on the base\\
\num{27} & & the rings and the functors & \\
\num{28} & Arthur's form at unramified places; every unitary parameter occurs &  & existence of a representation for every root datum, of the dual Lie algebra and of invariant measures; $\GL_n$ as an example\\
\num{29} & temperedness of generic Iwahori-spherical components & & \\
\bottomrule
\end{tabularx}
\caption{The clauses of the declarations, continued.}\label{tab:clauses2}
\end{table}

\clearpage
\section{The import table}\label{app:imports}

A Lean file begins with a list of the files it imports, and it can use only what those files, and the files they import in turn, contain.
The set of all files reached in this way is the \emph{import closure} of the file.
It is an upper bound for what a proof uses: a file in the closure may be used, and a file outside it is not.
Absence excludes a direct dependence on that file. It does not rule out a theorem supplied as a hypothesis or a different proof of the same result.

The checkout has 129{,}497 Lean files.
For each part of the source that this paper treats we chose one file, the one in which the main theorem of that part is assembled, and computed its closure by reading the \code{import} lines.
Table~\ref{tab:imports} gives the number of files in each closure, and says which of the other chosen files lie in it.

\begin{table}[!ht]
\footnotesize\renewcommand{\arraystretch}{1.04}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}rlL{0.21\textwidth}Yr>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
 & \S & Part & File & Files & Rows in its closure \\
\midrule
1 & \ref{sec:weil} & the Weil inequality & \src{GaussianModel/Foundations/Assembly/RiemannHypothesis.lean}{\code{\ldots/\allowbreak Assembly/\allowbreak RiemannHypothesis.lean}} & 586 & -- \\
2 & \ref{sec:rh} & RH for $\zeta$ and Hecke $L$-functions & \src{GaussianModel/Foundations/RiemannHypothesisAndCodes.lean}{\code{\ldots/\allowbreak Foundations/\allowbreak RiemannHypothesisAndCodes.lean}} & 649 & 1 \\
3 & \ref{sec:dedekind} & the second proof & \src{GaussianModel/AbcAndZeta/Zeta/RiemannHypothesis/Main.lean}{\code{\ldots/\allowbreak RiemannHypothesis/\allowbreak Main.lean}} & 551 & -- \\
4 & \ref{sec:points} & points and zeros & \src{GaussianModel/RationalPoints/Main.lean}{\code{GaussianModel/\allowbreak RationalPoints/\allowbreak Main.lean}} & 1{,}954 & 1 \\
5 & \ref{sec:ranktwo} & rank two & \src{GaussianModel/RankTwo/Main.lean}{\code{GaussianModel/\allowbreak RankTwo/\allowbreak Main.lean}} & 5{,}413 & 1, 2 \\
6 & \ref{sec:ramanujan} & rank at least three & \src{GaussianModel/Ramanujan/Main.lean}{\code{GaussianModel/\allowbreak Ramanujan/\allowbreak Main.lean}} & 6{,}563 & 1, 2, 5 \\
7 & \ref{sec:tensor} & tensor powers & \src{Functoriality/SmallRank/Assembly/MainTheorems/SelbergRamanujan.lean}{\code{\ldots/\allowbreak MainTheorems/\allowbreak SelbergRamanujan.lean}} & 4{,}281 & -- \\
8 & \ref{sec:shtukas} & numerical shtukas & \src{GaussianModel/AllRanks/ModeratePlaces/Main.lean}{\code{\ldots/\allowbreak ModeratePlaces/\allowbreak Main.lean}} & 3{,}213 & 1, 2 \\
9 & \ref{sec:grh} & no zero off the line, in the model & \src{GaussianModel/AllRanks/Main.lean}{\code{GaussianModel/\allowbreak AllRanks/\allowbreak Main.lean}} & 8{,}118 & 1, 2, 5, 6, 8 \\
10 & \ref{sec:transfers} & the every-field Artin theorem & \src{ArtinConjecture/AllFields/EveryField/Main.lean}{\code{\ldots/\allowbreak EveryField/\allowbreak Main.lean}} & 34{,}824 & 7, 16 \\
11 & \ref{sec:transfers} & the transfers & \src{Reciprocity/AllWeights/AutomorphicForms/Transfers/Main.lean}{\code{\ldots/\allowbreak Transfers/\allowbreak Main.lean}} & 35{,}097 & 7, 10, 16 \\
12 & \ref{sec:group} & forms as representations, the engine & \src{GaussianModel/FormsAsCovers/MainTheorem/MainTheorem/Main.lean}{\code{\ldots/\allowbreak MainTheorem/\allowbreak Main.lean}} & 19{,}068 & 1, 2, 5, 6, 8 \\
13 & \ref{sec:group} & the same for all number fields & \src{AutomorphicForms/GeneralLinear/NumberFields/Statements/AllNumberFields/FromTransfers.lean}{\code{\ldots/\allowbreak AllNumberFields/\allowbreak FromTransfers.lean}} & 26{,}532 & 1, 2, 5, 6, 8, 9, 12, 14 \\
14 & \ref{sec:everyplace} & every place & \src{AutomorphicForms/GeneralLinear/EveryPlace/Theorem.lean}{\code{\ldots/\allowbreak EveryPlace/\allowbreak Theorem.lean}} & 12{,}000 & 1, 2, 5, 6 \\
15 & \ref{sec:lifts} & lifts and their $L$-functions & \src{Results/Clauses/LFunctions/LanglandsLifts/Main.lean}{\code{\ldots/\allowbreak LanglandsLifts/\allowbreak Main.lean}} & 67{,}617 & T \\
16 & \ref{sec:local} & the local correspondence & \src{Functoriality/Statements/Assembly/LocalLanglands/Main.lean}{\code{\ldots/\allowbreak Assembly/\allowbreak LocalLanglands/\allowbreak Main.lean}} & 6{,}293 & 7 \\
17 & \ref{sec:autgal} & automorphic to Galois, given existence & \src{Reciprocity/AllWeights/Assembly/MainTheorems/AllTheorems.lean}{\code{\ldots/\allowbreak MainTheorems/\allowbreak AllTheorems.lean}} & 39{,}340 & 3, 7, 10, 11, 16, 19 \\
17e & \ref{sec:autgal} & existence of the Galois representations & \src{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Existence.lean}{\code{\ldots/\allowbreak AutomorphicToGalois/\allowbreak Existence.lean}} & 26{,}599 & 1, 2, 5, 6, 8, 9, 12, 14 \\
18 & \ref{sec:galaut} & Galois to automorphic, given the transfers & \src{Reciprocity/FontaineMazur/Conclusions/EveryField.lean}{\code{\ldots/\allowbreak Conclusions/\allowbreak EveryField.lean}} & 9{,}303 & 3 \\
19 & \ref{sec:galaut} & the de Rham criterion & \src{PadicHodgeTheory/DeRham/Global/Main.lean}{\code{PadicHodgeTheory/\allowbreak DeRham/\allowbreak Global/\allowbreak Main.lean}} & 1{,}789 & 3 \\
20 & \ref{sec:artin} & weight zero & \src{Results/Clauses/GaloisRepresentations/Artin/Main.lean}{\code{\ldots/\allowbreak Artin/\allowbreak Main.lean}} & 67{,}622 & T \\
21 & \ref{sec:motives} & smooth proper varieties & \src{Results/Clauses/EtaleCohomology/SmoothProper/Main.lean}{\code{\ldots/\allowbreak SmoothProper/\allowbreak Main.lean}} & 72{,}094 & T, 22 \\
22 & \ref{sec:motives} & weight--monodromy & \src{Results/Clauses/GaloisRepresentations/WeightMonodromy/Main.lean}{\code{\ldots/\allowbreak WeightMonodromy/\allowbreak Main.lean}} & 67{,}901 & T \\
23 & \ref{sec:abvar} & abelian varieties & \src{Motives/AbelianVarieties/ClassicalResults/Assembly/MainTheorems/Main.lean}{\code{\ldots/\allowbreak MainTheorems/\allowbreak Main.lean}} & 36{,}133 & 1, 2, 5, 6, 8, 9, 12, 13, 14 \\
24 & \ref{sec:arthur} & Arthur's form & \src{GaussianModel/ArthurParameters/Main.lean}{\code{GaussianModel/\allowbreak ArthurParameters/\allowbreak Main.lean}} & 2{,}679 & 1 \\
25 & \ref{sec:section} & the section conjecture & \src{AnabelianGeometry/SectionConjecture/Statement/Main.lean}{\code{\ldots/\allowbreak Statement/\allowbreak Main.lean}} & 114{,}523 & T, 15, 20, 23 \\
26 & \ref{sec:pcurv} & the $p$-curvature conjecture & \src{PCurvature/Main.lean}{\code{PCurvature/\allowbreak Main.lean}} & 4{,}072 & 1, 2 \\
\midrule
T &  & the assembly \code{Collection.Top} & \src{GaussianModel/RankTwo/CombinedTheorems.lean}{\code{GaussianModel/\allowbreak RankTwo/\allowbreak CombinedTheorems.lean}} & 67{,}600 & 1, 2, 3, 5, 6, 7, 8, 9, 10, 11, 12, 13, 14, 16, 17, 17e, 18, 19 \\
\midrule
M &  & the headline file & \src{Results/Main.lean}{\code{Results/\allowbreak Main.lean}} & 128{,}001 & T, 15, 20, 21, 22, 23, 25, 26 \\
\bottomrule
\end{tabularx}
\caption{Import closures. ``Files'' counts the chosen file and everything it imports, directly or through other files, within the source. The last column lists the rows whose file lies in that closure; T stands for row T together with every row in the closure of T.}\label{tab:imports}
\end{table}

\subsection*{\phantomsection What the table shows}\addcontentsline{toc}{subsection}{What the table shows}

\emph{The starting points.}
Rows 1, 3 and 7 import no other row, and row 16 imports only row 7.
They are the Weil inequality of Section~\ref{sec:weil}, the second proof of the Riemann hypothesis for Dedekind zeta functions (Section~\ref{sec:dedekind}), the proof by tensor powers (Section~\ref{sec:tensor}), and the local correspondence (Section~\ref{sec:local}), which lies in the same part of the source as the tensor powers.
In particular the second proof, the proof by tensor powers and the local correspondence do not use the model of Section~\ref{sec:model}.

\emph{The chain from the inequality to the Riemann hypothesis in every rank.}
Row 2 imports row 1; rank two (row 5) imports rows 1 and 2; rank at least three (row 6) imports rank two; the numerical shtukas (row 8) import rows 1 and 2 only; and row 9, the theorem that no zero lies off the line, imports all of these.
This is the order of Sections~\ref{sec:weil}--\ref{sec:grh}, with two points worth noting.

The first concerns rank at least three.
The source proves the bound at places whose norm is not a prime, for every rank $n\ne2$, in two files whose joint closure has 2{,}187 files; it contains row 1 and neither row 2 nor row 5.
The full theorem of row 6 is then obtained by an induction on the rank in which the constant terms on $\GL_a\times\GL_b$, $a+b=n$, are bounded by the theorem in ranks $a$ and $b$; for $n\ge3$ a block of size two occurs, so the proof contains the rank-two theorem, and through it the Riemann hypothesis of Section~\ref{sec:rh} (\at{GaussianModel/Ramanujan/Main.lean}{9--11}, \at{GaussianModel/Ramanujan/BaseChange/Main.lean}{11--23}).

The second point: the closure of row 8 does not contain row 5 or row 6, so the construction of the numerical shtukas does not rest on the Ramanujan bound, while the proof of Section~\ref{sec:grh} has that bound in its closure.

\emph{The transfers do not rest on the Riemann hypothesis.}
Among the selected files, row 10 reaches rows 7 and 16. Row 11 reaches those two and row 10.
None of rows 1--6, 8, 9 is there.
More is true, by a count over whole directories: the closure of row 10 contains no file of the directory \code{GaussianModel}, in which the model and Sections~\ref{sec:model}--\ref{sec:grh} live; the closure of row 11 contains exactly one, \code{GaussianModel/Ramanujan/Statement.lean}, which holds definitions and no proof.
So base change, automorphic induction and the strong Artin conjecture are proved in the source without the Weil inequality, without the Riemann hypothesis and without the Ramanujan bound of Sections~\ref{sec:ranktwo} and~\ref{sec:ramanujan}.

The presence of rows 7 and 16 reflects a real use, which the proof terms show: the product of two forms over $\Q$ is taken from the small-rank theory and then carried to other fields (\at{Functoriality/ClassesOfFields/ExactTransferClass.lean}{40--46}).
What is used is the machinery of Section~\ref{sec:tensor}.
Its conclusion, the Ramanujan bound for Maass forms, is carried along as one clause of the package of the transfers (\lean{parentOf}, \at{Functoriality/TensorProducts/Assembly/JointReduction.lean}{11}).
We found no use of that clause in a proof, but we did not follow every projection.
The transfers also have temperedness statements of their own (Section~\ref{sec:transfers}, Theorem~\ref{thm:overfields}).

\emph{No circle between the transfers and the theorems that use them.}
Sections~\ref{sec:grh}, \ref{sec:group} and~\ref{sec:everyplace} use the transfers, and one may ask whether the transfers use those sections in return.
They do not: rows 9, 12, 13 and 14 are absent from the closures of rows 10 and 11, and rows 10 and 11 are absent from theirs.
Rows 9 and 12 are theorems about the model and do not mention the transfers.
Rows 13 and 14 are stated with the transfers as a hypothesis:
\lean{all\_number\_fields\_of\_transfers}, \at{AutomorphicForms/GeneralLinear/NumberFields/Statements/AllNumberFields/FromTransfers.lean}{4}, and the clauses \lean{OnProducts}, \lean{OnSoluble}, \lean{OnTransfers} of \lean{GeneralLinearForms.main}, \at{AutomorphicForms/GeneralLinear/EveryPlace/Theorem.lean}{6--12}.
The hypothesis is discharged in one place, the file of row T:
\lean{Collection.Top.transfers} and \lean{Collection.Top.combined\_result}, \at{GaussianModel/RankTwo/CombinedTheorems.lean}{17--19}.
Thus the transfer argument and the argument in the model can proceed in parallel. The results for all number fields combine them.

\emph{The Galois side, where two rows are conditional.}
The theorem that geometric Galois representations are automorphic (row 18) and the de Rham criterion (row 19) have in their closures the second proof (row 3) and no other row.
The files of \code{GaussianModel} in the closures of rows 18 and 19 (341 and 255 files) all lie in \code{GaussianModel/AbcAndZeta}, the directory of the second proof.
But row 18 is a conditional statement.
Its theorem, \lean{everyPlaceIfTransfers}, assumes the transfers over every number field and the modularity of elliptic curves over the field in question, and its proof uses both.
So the absence of row 11 from the closure of row 18 does not mean that Section~\ref{sec:galaut} does without the transfers: it takes them as a hypothesis, exactly as rows 13 and 14 do.

The passage from automorphic to Galois (row 17) has rows 3, 7, 10, 11, 16 and 19, and not the Weil inequality.
Its file consists of imports only.
The headline theorem of Section~\ref{sec:autgal} is obtained in row T, where a conditional theorem of row 17 is applied to an existence statement that comes from the theorems for all number fields, hence from the model.
So the absence of row 1 from row 17 shows that the conditional theorem is independent of the Weil inequality; it does not show this for the headline.

The proof terms say exactly where the model enters.
The conditional theorem takes three things: six statements proved in \code{Functoriality/SmallRank}, the transfers, and the hypothesis \lean{InfinitesimalCharacterComparison.Claim}, from which the existence of the Galois representations is obtained here.
Its file has 9{,}210 files in its closure. The file \code{MainTheorems/Reciprocity.lean}, in which the first two are supplied, has 39{,}006. In neither closure is there a file of \code{GaussianModel/Foundations}.
The existence statement (row 17e) has 26{,}599 files in its closure, 2{,}094 of them in that directory.
In the theorem of Section~\ref{sec:galaut}, that a geometric representation comes from an automorphic one, the existence of the automorphic representation, its algebraicity and the matching of local factors do not use the third input.
Two further clauses do, through the field \code{compatible}: that an irreducible geometric representation is pure, and that the automorphic representation is cuspidal exactly when the Galois representation is irreducible.
\source{\lean{FontaineMazurTheory.everyPlaceIfTransfers}, \at{Reciprocity/FontaineMazur/Conclusions/EveryField.lean}{5--6}; \lean{TransfersOverEveryField}, \lean{EveryPlaceFromTransfers}, \at{Reciprocity/FontaineMazur/Automorphy/NumberFields/Statement.lean}{33--41}; \lean{Collection.Top.reciprocity}, \at{GaussianModel/RankTwo/CombinedTheorems.lean}{24--29}; \lean{reciprocity\_existence\_of\_transfers}, \at{Results/Clauses/SecondPart.lean}{12}, whose closure contains rows 1, 2, 5, 6, 8, 9, 12, 13, 14 and 17e; \lean{ClosingBase.classes}, \lean{ClosingBase.reciprocity}, \at{Reciprocity/AllWeights/Assembly/MainTheorems/ConditionalReciprocity.lean}{9--17}; the use of the existence claim, \at{Results/Clauses/AutomorphicForms/IsobaricReciprocity/Assembly.lean}{104--110} and \at{Results/Clauses/NumberFields/ReciprocityModels/AdicReciprocity.lean}{90--92}; \mkread\ for the statements and the proof terms cited}

\emph{Three parts that stand apart.}
Of the files of the table, the statement about points and zeros (row 4) and Arthur's form of the Ramanujan conjecture (row 24) import only the Weil inequality, and the $p$-curvature conjecture (row 26) imports only rows 1 and 2.
This is a statement about the files chosen, not about the directories: all three import other files of the model, and the proof of Section~\ref{sec:pcurv} uses a lemma from the directory of Section~\ref{sec:ranktwo}, though not the theorem of that section.

\emph{The top.}
The entry files for Sections~\ref{sec:lifts}, \ref{sec:artin} and~\ref{sec:motives} all import T. The separate file for abelian varieties in row 23 does not.
The section conjecture (row 25) has the largest closure of any single part, 114{,}523 files.
The headline file reaches 128{,}001 of the 129{,}497 files. The entry files of rows 4 and 24 are absent. Their statements appear in \code{Results/Definitions.lean} and \code{Results/Beyond.lean}, respectively.

\subsection*{\phantomsection The inputs of the theorem of Section~\ref{sec:galaut}, by proof terms}\addcontentsline{toc}{subsection}{The inputs of the theorem of Section~\ref*{sec:galaut}, by proof terms}

The proof of the headline theorem uses the following inputs. The routes through the source are recorded below because some parallel statements require stronger hypotheses.
\begin{enumerate}[nosep]
\item The transfers of Section~\ref{sec:transfers} over all number fields.
\item Prime-degree monomial Artin over CM fields, Galois representations for regular conjugate self-dual forms there, and the induction, base change, tensor products and symmetric powers in the small-rank theorem.
\item The local correspondence for supercuspidals.
\item The modularity and local theory of elliptic curves over $\Q$. The source supplies modularity over totally real fields, but the application here is over $\Q$.
\item For purity and for the equivalence of cuspidality and irreducibility, existence in Section~\ref{sec:autgal}.
\end{enumerate}
\paragraph{Locations in the source.}
In the following list \code{FM/} means \code{Reciprocity/FontaineMazur/}.
\begin{sloppypar}\small
In the headline \lean{Results.galois\_to\_automorphic} (\at{Results/Main.lean}{174--176}), clause~(a) (\lean{Field.geometric}, \at{Results/Clauses/NumberFields/HasseWeilTransport/Assembly.lean}{143--152}) routes existence and $L$-algebraicity through \lean{pureMotives} (\at{Results/Clauses/GaloisRepresentations/PureRepresentations/Main.lean}{7--8}) and \lean{isobaricReciprocity} (\at{Results/Clauses/AutomorphicForms/IsobaricReciprocity/Main.lean}{14--17}), uniqueness through \lean{H.adic} (Section~\ref{sec:autgal}), and ``irreducible $\Rightarrow$ pure'' through \lean{exists\_weight} (\at{Results/Clauses/LFunctions/DualFunctionalEquation/Semisimple.lean}{99--110}) and \lean{isobaricReciprocity}.
The clause \lean{isobaricReciprocity} is obtained through the following chain, each line being applied in the line before it:
\begin{itemize}[nosep,leftmargin=1.5em]
\item \lean{Collection.Top.reciprocity} (\at{GaussianModel/RankTwo/CombinedTheorems.lean}{24--26});
\item \lean{MainTheorems\textsubscript{5}.reciprocity} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/Reciprocity.lean}{5--7});
\item \lean{ClosingBase.reciprocity} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/ConditionalReciprocity.lean}{12--17});
\item \lean{ClosingPre.reciprocity} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/ReciprocityFromHypothesisClasses.lean}{15--16});
\item \lean{reciprocity\_of\_claim} (\at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/ReciprocityOfExistence.lean}{8--9});
\item \lean{fromInputs\_of};
\item \lean{exists\_form} (\at{Reciprocity/AllWeights/GaloisRepresentations/AutomorphicToGalois/Main.lean}{18--43, 71--78}).
\end{itemize}
Neither \lean{everyPlaceIfTransfers} (\at{Reciprocity/FontaineMazur/Conclusions/EveryField.lean}{1--6}, which assumes \lean{EllipticCurvesAreModular F} for arbitrary $F$) nor the parallel front \lean{ClosingBase.everyField} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/ConditionalReciprocity.lean}{19--21}, \at{Reciprocity/AllWeights/AutomorphicForms/Descent/Main.lean}{13--41}, same proof body) enters the proof of this headline.

From \code{Reciprocity/FontaineMazur/}, \lean{exists\_form} takes Step~3 (through \lean{exists\_isArithmetic\_twist}, \at{Reciprocity/FontaineMazur/Automorphy/CMFields/Geometric.lean}{15--36}), Step~2 (inside \lean{CuspFormDescent.exists\_isAttached}), and the lemmas of \code{FM/Automorphy/NumberFields/} on an attached form (\lean{exponents}, \lean{tempered}, \lean{matchesAway}, \lean{matchesAbove}, \lean{isAlgebraicAtInfinity}, \lean{EveryField.matchesWeights}, \at{Reciprocity/FontaineMazur/Automorphy/NumberFields/Weights.lean}{123}; \lean{hodgeTateWeightsDescend}, \at{Reciprocity/FontaineMazur/Automorphy/Weights/Main.lean}{8}, is used for another conjunct at \at{Reciprocity/AllWeights/Assembly/MainTheorems/ConditionalReciprocity.lean}{16}, not in \lean{exists\_form}).
It takes \lean{TransfersOverEveryField} from the hypothesis \lean{seam} (the transfers of Section~\ref{sec:transfers}, via \lean{transfers\_and\_induction\_overEveryField}, \at{Reciprocity/AllWeights/AutomorphicForms/Transfers/DescentHypotheses.lean}{4--6}), and four type classes, three filled locally by \lean{ClosingBase.classes} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/ConditionalReciprocity.lean}{9--10}) from \lean{base} (\at{Reciprocity/AllWeights/Assembly/MainTheorems/BaseHypothesesProof.lean}{7}) and \lean{seam}, and one global instance:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \lean{Borrowed} (\at{Reciprocity/FontaineMazur/Automorphy/Hypotheses.lean}{7--10}): prime-degree monomial Artin over CM fields from \lean{SolubleTowers.towers} (\at{Functoriality/SmallRank/Statements/SolubleTransfers/Statement.lean}{51--52}); Galois representations for regular conjugate self-dual forms over CM fields from \lean{UnitaryTraceFormula.galWeak} (\at{Functoriality/SmallRank/GaloisRepresentations/Polarisable/Main.lean}{787}); abelian CM induction/base change over $\Q$ from \lean{seam} (Section~\ref{sec:transfers}).
\item \lean{Inputs.EllipticCurves} (\at{Reciprocity/FontaineMazur/ClassicalTheorems/EllipticCurves.lean}{29--38}; global instance \at{Reciprocity/FontaineMazur/Conclusions/EllipticCurves.lean}{54--65}): classical torsion, good-reduction, and Tate-curve facts over $\Z$.
\item \lean{Correspondence} (\at{Reciprocity/FontaineMazur/Automorphy/Parameters/Hypotheses.lean}{6--8}): local Langlands for supercuspidals (\lean{localLanglands\_supercuspidal}, \at{Functoriality/SmallRank/PadicGroups/LocalLanglands/MainTheorems.lean}{39}), plus the \code{SmallRank} theorem \lean{theoremC} (\at{Functoriality/SmallRank/PadicGroups/LocalLanglands/MainTheorems.lean}{42}) of \lean{FunctorialityTheorems} (\at{Functoriality/SmallRank/Statements/Functoriality/MainTheorems.lean}{82--92}: induction and base change along arbitrary totally real and CM extensions, tensor products over totally real fields (at every place if one factor is tempered almost everywhere), temperedness in rank $\le5$ over totally real fields and over the subfields of soluble extensions of a totally real field, temperedness at every place, over a totally real field and in any rank, for a form whose supercuspidal support is unitary at one finite place or whose parameter at one real place is a sum of unitary characters of $\R^\times$, all symmetric powers of $\GL_2$, and strong Artin over totally real fields for representations in which every complex conjugation is a scalar).
\item \lean{Modularity} (\at{Reciprocity/FontaineMazur/Automorphy/Parameters/Modularity.lean}{5--7}): modularity of all elliptic curves over all totally real fields (\lean{TotallyRealModularity.modFld}, \at{Functoriality/SmallRank/EllipticCurves/TotallyRealModularity/Main.lean}{11}) and bad-$j$ local factors (\lean{localFactorNonIntegralJ\_holds}, \at{Functoriality/SmallRank/EllipticCurves/HasseWeil/Main.lean}{20--21}); consumed only over $\Q$, where it is Wiles, Taylor--Wiles, and Breuil--Conrad--Diamond--Taylor \cite{Wiles95,TaylorWiles,BCDT01}.
\end{enumerate}
We did not read the proofs of \lean{theoremC}, \lean{SolubleTowers.towers} or \lean{modFld}.
\end{sloppypar}

\subsection*{\phantomsection How to read it, and what it does not show}\addcontentsline{toc}{subsection}{How to read it, and what it does not show}

Three cautions apply.
First, a closure is an upper bound: that rows 10 and 11 have row 7 in their closures shows that the transfers may use the Ramanujan bound for Maass forms, not that they do.
Only the absences are conclusive.
Second, the choice of one file for each part is ours.
A directory may contain thousands of files. For instance, other files in the library of row 7 occur in the closure of row 18 although row 7 itself does not.
Third, an absence from a closure says nothing about hypotheses.
A theorem can be stated with another theorem as a hypothesis, as rows 13 and 14 are with the transfers; the import then appears only where the hypothesis is discharged.

The table was computed by reading the lines of each file that begin with \code{import}; no Lean code was run.
The linked files in Table~\ref{tab:imports} specify all starting points, including the separate existence statement in row 17e.

\subsection*{\phantomsection Which files are used}\addcontentsline{toc}{subsection}{Which files are used}

An import closure overestimates what a proof uses. We therefore also compiled the library and read, from the compiled files, every declaration that each declaration uses: in its statement and in its proof, including what enters through type class instances, simplification lemmas and tactics.
Starting from the 29 statements of Section~\ref{sec:intro} we followed these references.
A file is \emph{used} by a statement if one of its declarations is reached.

\begin{table}[!ht]
\footnotesize\renewcommand{\arraystretch}{1.06}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}lYrrrr@{}}
\toprule
Directory & Where discussed & Files & Used & Only by \num{18} & Not used \\
\midrule
\code{AnabelianGeometry} & Section~\ref{sec:section} & 42{,}847 & 4 & 28{,}391 & 14{,}452 \\
\code{GaussianModel} & Sections~\ref{sec:model}--\ref{sec:ramanujan}, \ref{sec:shtukas}, \ref{sec:grh}, \ref{sec:group}, \ref{sec:motives}, \ref{sec:arthur}, \ref{sec:pcurv} & 26{,}908 & 18{,}838 & 1 & 8{,}069 \\
\code{ArtinConjecture} & Section~\ref{sec:transfers} & 24{,}666 & 23{,}390 & 0 & 1{,}276 \\
\code{AutomorphicForms} & Sections~\ref{sec:group}--\ref{sec:lifts} & 7{,}839 & 7{,}620 & 0 & 219 \\
\code{Functoriality} & Sections~\ref{sec:tensor}, \ref{sec:transfers}, \ref{sec:local} & 6{,}318 & 5{,}305 & 0 & 1{,}013 \\
\code{AbcConjecture} & Section~\ref{sec:abvar}, height bound & 5{,}183 & 3{,}680 & 237 & 1{,}266 \\
\code{Reciprocity} & Sections~\ref{sec:transfers}, \ref{sec:autgal}--\ref{sec:motives} & 5{,}016 & 4{,}904 & 0 & 112 \\
\code{AlgebraicGeometry} & Section~\ref{sec:motives}; otherwise not & 2{,}747 & 2{,}584 & 0 & 163 \\
\code{AbelianVarieties} & Section~\ref{sec:abvar}; otherwise not & 2{,}470 & 112 & 1{,}628 & 730 \\
\code{Results} & the statements and their assembly & 1{,}742 & 1{,}727 & 0 & 15 \\
\code{Motives} & Section~\ref{sec:abvar} & 1{,}235 & 1{,}216 & 0 & 19 \\
\code{ZilberPink} & Section~\ref{sec:abvar}, period theorem & 939 & 84 & 529 & 326 \\
\code{ForMathlib} & standard lemmas, not discussed & 767 & 465 & 5 & 297 \\
\code{PCurvature} & Section~\ref{sec:pcurv} & 659 & 651 & 0 & 8 \\
\code{PadicHodgeTheory} & Section~\ref{sec:galaut} & 160 & 157 & 0 & 3 \\
\code{Challenge.lean} & the list of statements & 1 & 0 & 0 & 1 \\
\midrule
Total & & 129{,}497 & 70{,}737 & 30{,}791 & 27{,}969 \\
\bottomrule
\end{tabularx}
\caption{The files used by the 29 statements, read from the compiled files. ``Used'' means used by a statement other than \num{18}. ``Only by \num{18}'' means used by the section conjecture, or by the further clauses of its declaration, and by no other statement. The file \code{Challenge.lean} lists the statements and was not compiled.}\label{tab:usedfiles}
\end{table}

Each of entries \num{1}--\num{17} and \num{20}--\num{24} uses between 60{,}816 and 66{,}322 files, and entry \num{18} uses 97{,}213. Entry \num{19} uses 2{,}685, and entries \num{25}--\num{29} use between 179 and 3{,}450. Much of this breadth comes from one source: nearly all the proofs concerned pass through the transfers over every number field and the theorems of Section~\ref{sec:group}, which are proved as single long conjunctions. If a proof uses one component of a conjunction, it uses the whole conjunction, and so everything that its other components use.

An earlier version of this appendix estimated these numbers by reading the text of the files. The compiled lists are larger: 70{,}737 files are used by statements other than \num{18}, against an estimate of 64{,}973. A map read from the text cannot see what enters through instances and tactics, and it cannot resolve every name.

The table does not say what we read. The paper refers directly to 841 files. For the other files that are used, we read at most the statements that they feed into, as the marks and the boxes at the end of the sections say.

\source{The import lines of all 129{,}497 files, read by program; the lists of declarations used, read by program from the compiled files; the choice of files is ours. \at{GaussianModel/RankTwo/CombinedTheorems.lean}{15--41}, \at{AutomorphicForms/GeneralLinear/EveryPlace/Theorem.lean}{1--20} \mkread}

\clearpage\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{199}
\bibitem{AAC} L. Alp\"oge, Anonymous, Claude, Lean proofs of the extended Riemann hypothesis, the $abc$ inequality and related theorems, December 2026, archived in: A. V. Sutherland, Verification files for Lean proofs of the Alp\"oge--Anonymous--Claude results, MIT, 12 December 2026, \url{https://math.mit.edu/~drew/alpoge-anon-claude/}.
\bibitem{Andre89} Y. Andr\'e, $G$-functions and geometry, Aspects of Math. E13, Vieweg, 1989.
\bibitem{Andre04} Y. Andr\'e, Sur la conjecture des $p$-courbures de Grothendieck--Katz et un probl\`eme de Dwork, in: Geometric aspects of Dwork theory, Vol. I, de Gruyter, 2004, 55--112.
\bibitem{Arthur02} J. Arthur, A note on the automorphic Langlands group, Canad. Math. Bull. 45 (2002), 466--482.
\bibitem{AC89} J. Arthur, L. Clozel, Simple algebras, base change, and the advanced theory of the trace formula, Ann. of Math. Stud. 120, Princeton Univ. Press, 1989.
\bibitem{Arthur13} J. Arthur, The endoscopic classification of representations: orthogonal and symplectic groups, AMS Colloq. Publ. 61, Amer. Math. Soc., 2013.
\bibitem{Arthur89} J. Arthur, Unipotent automorphic representations: conjectures, Ast\'erisque 171--172 (1989), 13--71.
\bibitem{AL70} A. O. L. Atkin, J. Lehner, Hecke operators on $\Gamma_0(m)$, Math. Ann. 185 (1970), 134--160.
\bibitem{BM94} D. Barbasch, A. Moy, Whittaker models with an Iwahori fixed vector, Contemp. Math. 177 (1994), 101--105.
\bibitem{BLGHT11} T. Barnet-Lamb, D. Geraghty, M. Harris, R. Taylor, A family of Calabi--Yau varieties and potential automorphy II, Publ. Res. Inst. Math. Sci. 47 (2011), 29--98.
\bibitem{BLGGT} T. Barnet-Lamb, T. Gee, D. Geraghty, R. Taylor, Potential automorphy and change of weight, \href{https://arxiv.org/abs/1010.2561}{Ann. of Math.} 179 (2014), 501--609.
\bibitem{Berger02} L. Berger, Repr\'esentations $p$-adiques et \'equations diff\'erentielles, Invent. Math. 148 (2002), 219--284.
\bibitem{Bernstein} D. Bernstein, The number of roots of a system of equations, Funct. Anal. Appl. 9 (1975), 183--185.
\bibitem{BZ} I. Bernstein, A. Zelevinsky, Induced representations of reductive $p$-adic groups I, Ann. Sci. \'Ec. Norm. Sup. 10 (1977), 441--472.
\bibitem{Bombieri} E. Bombieri, Counting points on curves over finite fields (d'apr\`es S. A. Stepanov), \href{https://numdam.org/item/SB_1972-1973__15__234_0/}{S\'em. Bourbaki} 1972--73, exp.~430 (1974), 234--241.
\bibitem{Bost01} J.-B. Bost, Algebraic leaves of algebraic foliations over number fields, Publ. Math. IHES 93 (2001), 161--221.
\bibitem{BostChen} J.-B. Bost, H. Chen, Concerning the semistability of tensor products in Arakelov geometry, J. Math. Pures Appl. 99 (2013), 436--488.
\bibitem{Brauer73} R. Brauer, A note on zeta-functions of algebraic number fields, \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa24/aa2438.pdf}{Acta Arith.} 24 (1973), 325--327.
\bibitem{Brauer} R. Brauer, On Artin's $L$-series with general group characters, Ann. of Math. 48 (1947), 502--514.
\bibitem{BCDT01} C. Breuil, B. Conrad, F. Diamond, R. Taylor, On the modularity of elliptic curves over $\Q$: wild 3-adic exercises, J. Amer. Math. Soc. 14 (2001), 843--939.
\bibitem{BridsonHaefliger} M. Bridson, A. Haefliger, Metric spaces of non-positive curvature, Springer, 1999.
\bibitem{Brumley03} F. Brumley, Maass cusp forms with quadratic integer coefficients, Int. Math. Res. Not. 2003, no. 18, 983--997.
\bibitem{BLS97} M. Burger, J.-S. Li, P. Sarnak, Ramanujan duals and automorphic spectrum, Bull. Amer. Math. Soc. (N.S.) 26 (1992), 253--257.
\bibitem{BushnellHenniart} C. Bushnell, G. Henniart, The local Langlands conjecture for $\GL(2)$, Springer, 2006.
\bibitem{BG14} K. Buzzard, T. Gee, The conjectural connections between automorphic representations and Galois representations, in: Automorphic Forms and Galois Representations, Vol. 1, LMS Lecture Note Ser. 414, Cambridge Univ. Press, 2014, 135--187.
\bibitem{Chudnovsky85} D. V. Chudnovsky, G. V. Chudnovsky, Applications of Pad\'e approximations to the Grothendieck conjecture on linear differential equations, Lecture Notes in Math. 1135, Springer, 1985, 52--100.
\bibitem{CHT08} L. Clozel, M. Harris, R. Taylor, Automorphy for some $\ell$-adic lifts of automorphic mod $\ell$ Galois representations, Publ. Math. IHES 108 (2008), 1--181.
\bibitem{Clozel91} L. Clozel, Repr\'esentations galoisiennes associ\'ees aux repr\'esentations automorphes autoduales de $\mathrm{GL}(n)$, Publ. Math. Inst. Hautes \'Etudes Sci. 73 (1991), 97--145.
\bibitem{Clozel07} L. Clozel, Spectral theory of automorphic forms, in: Automorphic Forms and Applications, IAS/Park City Math. Ser. 12, Amer. Math. Soc., 2007, 43--93.
\bibitem{CPS} J. Cogdell, I. Piatetski-Shapiro, Converse theorems for $\GL_n$, Publ. Math. IHES 79 (1994), 157--214.
\bibitem{CHH} M. Cowling, U. Haagerup, R. Howe, Almost $L^2$ matrix coefficients, J. Reine Angew. Math. 387 (1988), 97--110.
\bibitem{CR62} C. W. Curtis, I. Reiner, Representation theory of finite groups and associative algebras, Interscience, 1962.
\bibitem{Deligne355} P. Deligne, Formes modulaires et repr\'esentations $\ell$-adiques, S\'eminaire Bourbaki, Exp. 355 (1968--69), \href{https://www.numdam.org/item/SB_1968-1969__11__139_0/}{139--172}.
\bibitem{DS} P. Deligne, J.-P. Serre, Formes modulaires de poids 1, Ann. Sci. \'Ec. Norm. Sup. 7 (1974), 507--530.
\bibitem{DeligneWeilI} P. Deligne, La conjecture de Weil I, \href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{Publ. Math. IHES} 43 (1974), 273--307.
\bibitem{WeilII} P. Deligne, La conjecture de Weil II, Publ. Math. IHES 52 (1980), 137--252.
\bibitem{Deligne73} P. Deligne, Les constantes des \'equations fonctionnelles des fonctions $L$, Lecture Notes in Math. 349, Springer, 1973, 501--597.
\bibitem{Deligne84} P. Deligne, Les corps locaux de caract\'eristique $p$, limites de corps locaux de caract\'eristique $0$, in: Repr\'esentations des groupes r\'eductifs sur un corps local, Hermann, 1984, 119--157.
\bibitem{DelOrd} P. Deligne, Vari\'et\'es ab\'eliennes ordinaires sur un corps fini, Invent. Math. 8 (1969), 238--243.
\bibitem{Deninger} C. Deninger, Some analogies between number theory and dynamical systems on foliated spaces, Doc. Math. Extra Vol. ICM 1998, I, 163--186.
\bibitem{Drinfeld} V. Drinfeld, Varieties of modules of $F$-sheaves, Funct. Anal. Appl. 21 (1987), 107--122.
\bibitem{EW14} B. Elias, G. Williamson, The Hodge theory of Soergel bimodules, Ann. of Math. 180 (2014), 1089--1136.
\bibitem{Faltings83} G. Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern, Invent. Math. 73 (1983), 349--366.
\bibitem{Flath} D. Flath, Decomposition of representations into tensor products, Proc. Sympos. Pure Math. 33, Part 1 (1979), 179--183.
\bibitem{FM95} J.-M. Fontaine, B. Mazur, Geometric Galois representations, in: Elliptic Curves, Modular Forms, \& Fermat's Last Theorem (Hong Kong, 1993), Internat. Press, 1995, 41--78.
\bibitem{Fontaine94} J.-M. Fontaine, Le corps des p\'eriodes $p$-adiques, Ast\'erisque 223 (1994), 59--111.
\bibitem{Fontaine82} J.-M. Fontaine, Sur certains types de repr\'esentations $p$-adiques du groupe de Galois d'un corps local; construction d'un anneau de Barsotti--Tate, Ann. of Math. 115 (1982), 529--577.
\bibitem{GelbartJacquet} S. Gelbart, H. Jacquet, A relation between automorphic representations of $\GL(2)$ and $\GL(3)$, Ann. Sci. \'Ec. Norm. Sup. 11 (1978), 471--542.
\bibitem{GJ} R. Godement, H. Jacquet, Zeta functions of simple algebras, Lecture Notes in Math. 260, Springer, 1972.
\bibitem{GH} P. Griffiths, J. Harris, Principles of algebraic geometry, Wiley, 1978.
\bibitem{SGA1} A. Grothendieck et al., Rev\^etements \'etales et groupe fondamental (SGA 1), Lecture Notes in Math. 224, Springer, 1971.
\bibitem{Grothendieck83} A. Grothendieck, Brief an G. Faltings (27 June 1983), in: Geometric Galois Actions 1, LMS Lecture Note Ser. 242, Cambridge Univ. Press, 1997, 49--58.
\bibitem{Grothendieck} A. Grothendieck, Standard conjectures on algebraic cycles, in: Algebraic Geometry (Bombay, 1968), Oxford Univ. Press, 1969, 193--199.
\bibitem{HN} G. Harder, M. S. Narasimhan, On the cohomology groups of moduli spaces of vector bundles on curves, Math. Ann. 212 (1975), 215--248.
\bibitem{HLTTrigid} M. Harris, K.-W. Lan, R. Taylor, J. Thorne, On the rigid cohomology of certain Shimura varieties, \href{https://doi.org/10.1186/s40687-016-0078-5}{Res. Math. Sci.} 3 (2016), art.~37.
\bibitem{HSBT10} M. Harris, N. Shepherd-Barron, R. Taylor, A family of Calabi--Yau varieties and potential automorphy, Ann. of Math. 171 (2010), 779--813.
\bibitem{HarrisTaylor} M. Harris, R. Taylor, The geometry and cohomology of some simple Shimura varieties, Ann. of Math. Stud. 151, Princeton Univ. Press, 2001.
\bibitem{Harris98} M. Harris, The local Langlands conjecture for $\GL(n)$ over a $p$-adic field, $n<p$, Invent. Math. 134 (1998), 177--210.
\bibitem{Hartshorne} R. Hartshorne, Algebraic geometry, Graduate Texts in Mathematics 52, Springer, 1977.
\bibitem{Hasse36} H. Hasse, Zur Theorie der abstrakten elliptischen Funktionenk\"orper I--III, J. Reine Angew. Math. 175 (1936), 55--62, 69--88, 193--208.
\bibitem{Hecke17} E. Hecke, \"Uber die Zetafunktion beliebiger algebraischer Zahlk\"orper, Nachr. Ges. Wiss. G\"ottingen (1917), 77--89.
\bibitem{Henniart93} G. Henniart, Caract\'erisation de la correspondance de Langlands locale par les facteurs $\varepsilon$ de paires, Invent. Math. 113 (1993), 339--350.
\bibitem{Henniart00} G. Henniart, Une preuve simple des conjectures de Langlands pour $\GL(n)$ sur un corps $p$-adique, Invent. Math. 139 (2000), 439--455.
\bibitem{Hironaka64} H. Hironaka, Resolution of singularities of an algebraic variety over a field of characteristic zero, I, II, Ann. of Math. 79 (1964), 109--203, 205--326.
\bibitem{Howe95} E. W. Howe, Principally polarized ordinary abelian varieties over finite fields, \href{https://ewhowe.com/papers/paper03.html}{Trans. Amer. Math. Soc.} 347 (1995), 2361--2401.
\bibitem{HPS79} R. Howe, I. I. Piatetski-Shapiro, A counterexample to the ``generalized Ramanujan conjecture'' for (quasi-)split groups, Proc. Sympos. Pure Math. 33, Part 1 (1979), 315--322.
\bibitem{SernauCheck} An independent check of the Lean proofs of the extended Riemann hypothesis, Artin's and Dedekind's conjectures, and abc in lsernau/abc-lean, \url{https://mrubinst.github.io/sernau-erh-lean-check/}, December 2026.
\bibitem{JPSSCubic} H. Jacquet, I. I. Piatetski-Shapiro, J. Shalika, Rel\`evement cubique non normal, C. R. Acad. Sci. Paris S\'er. I 292 (1981), 567--571.
\bibitem{JPSS} H. Jacquet, I. Piatetski-Shapiro, J. Shalika, Rankin--Selberg convolutions, Amer. J. Math. 105 (1983), 367--464.
\bibitem{JS85} H. Jacquet, J. Shalika, A lemma on highly ramified $\epsilon$-factors, Math. Ann. 271 (1985), 319--332.
\bibitem{JS} H. Jacquet, J. Shalika, On Euler products and the classification of automorphic representations I, Amer. J. Math. 103 (1981), 499--558.
\bibitem{JS2} H. Jacquet, J. Shalika, On Euler products and the classification of automorphic forms II, Amer. J. Math. 103 (1981), 777--815.
\bibitem{JS76} H. Jacquet, J. Shalika, \href{https://eudml.org/doc/142439}{A non-vanishing theorem for zeta functions of $\GL_n$}, Invent. Math. 38 (1976), 1--16.
\bibitem{JacquetFL} H. Jacquet, Kloosterman identities over a quadratic extension, \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v160-n2-p11.pdf}{Ann. of Math.} 160 (2004), 755--779.
\bibitem{Katz82} N. M. Katz, A conjecture in the arithmetic theory of differential equations, Bull. Soc. Math. France 110 (1982), 203--239.
\bibitem{Katz72} N. M. Katz, Algebraic solutions of differential equations ($p$-curvature and the Hodge filtration), Invent. Math. 18 (1972), 1--118.
\bibitem{Katz70} N. M. Katz, Nilpotent connections and the monodromy theorem: applications of a result of Turrittin, Publ. Math. IHES 39 (1970), 175--232.
\bibitem{KM74} N. M. Katz, W. Messing, Some consequences of the Riemann hypothesis for varieties over finite fields, Invent. Math. 23 (1974), 73--77.
\bibitem{KatzST} N. M. Katz, \href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf}{Serre--Tate local moduli}, Lecture Notes in Math. 868, Springer, 1981, 138--202.
\bibitem{KK} K. Kaveh, A. Khovanskii, Newton--Okounkov bodies, semigroups of integral points, graded algebras and intersection theory, Ann. of Math. 176 (2012), 925--978.
\bibitem{KL79} D. Kazhdan, G. Lusztig, Representations of Coxeter groups and Hecke algebras, Invent. Math. 53 (1979), 165--184.
\bibitem{Kazhdan86} D. Kazhdan, Representations of groups over close local fields, J. Analyse Math. 47 (1986), 175--179.
\bibitem{KW} C. Khare, J.-P. Wintenberger, Serre's modularity conjecture (I), Invent. Math. 178 (2009), 485--504.
\bibitem{KimShahidi02} H. H. Kim, F. Shahidi, Functorial products for $\mathrm{GL}_2\times\mathrm{GL}_3$ and the symmetric cube for $\mathrm{GL}_2$, Ann. of Math. 155 (2002), 837--893.
\bibitem{Kim03} H. H. Kim, Functoriality for the exterior square of $\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$, J. Amer. Math. Soc. 16 (2003), 139--183.
\bibitem{KS} H. Kim, P. Sarnak, Refined estimates towards the Ramanujan and Selberg conjectures, Appendix 2 to: H. Kim, J. Amer. Math. Soc. 16 (2003), 139--183.
\bibitem{Kisin09FF} M. Kisin, Moduli of finite flat group schemes, and modularity, \href{https://annals.math.princeton.edu/2009/170-3/p03}{Ann. of Math.} 170 (2009), 1085--1180.
\bibitem{Koenigsmann05} J. Koenigsmann, On the ``section conjecture'' in anabelian geometry, J. Reine Angew. Math. 588 (2005), 221--235.
\bibitem{Kottwitz92inv} R. Kottwitz, On the $\lambda$-adic representations associated to some simple Shimura varieties, Invent. Math. 108 (1992), 653--665.
\bibitem{Kottwitz} R. Kottwitz, Stable trace formula: cuspidal tempered terms, Duke Math. J. 51 (1984), 611--650.
\bibitem{Kronecker1857} L. Kronecker, Zwei S\"atze \"uber Gleichungen mit ganzzahligen Coefficienten, J. Reine Angew. Math. 53 (1857), 173--175.
\bibitem{Kurokawa78} N. Kurokawa, Examples of eigenvalues of Hecke operators on Siegel cusp forms of degree two, Invent. Math. 49 (1978), 149--165.
\bibitem{Kutzko} P. Kutzko, The Langlands conjecture for $\GL_2$ of a local field, Ann. of Math. 112 (1980), 381--412.
\bibitem{Lafforgue} L. Lafforgue, Chtoucas de Drinfeld et correspondance de Langlands, Invent. Math. 147 (2002), 1--241.
\bibitem{LO} J. Lagarias, A. Odlyzko, Effective versions of the Chebotarev density theorem, in: Algebraic number fields (Durham, 1975), Academic Press, 1977, 409--464.
\bibitem{Landau} E. Landau, \"Uber einen Satz von Tschebyschef, Math. Ann. 61 (1905), 527--550.
\bibitem{Langlands79} R. Langlands, Automorphic representations, Shimura varieties, and motives. Ein M\"archen, Proc. Sympos. Pure Math. 33, Part 2 (1979), 205--246.
\bibitem{Langlands70} R. Langlands, Problems in the theory of automorphic forms, Lecture Notes in Math. 170, Springer, 1970, 18--61.
\bibitem{LanglandsBC} R. P. Langlands, Base change for $\mathrm{GL}(2)$, Ann. of Math. Stud. 96, Princeton Univ. Press, 1980.
\bibitem{Lichtenbaum69} S. Lichtenbaum, Duality theorems for curves over $p$-adic fields, Invent. Math. 7 (1969), 120--136.
\bibitem{LRS95} W. Luo, Z. Rudnick, P. Sarnak, On Selberg's eigenvalue conjecture, Geom. Funct. Anal. 5 (1995), 387--401.
\bibitem{LRS} W. Luo, Z. Rudnick, P. Sarnak, On the generalized Ramanujan conjecture for $\GL(n)$, Proc. Sympos. Pure Math. 66, Part 2 (1999), 301--310.
\bibitem{Lusztig89} G. Lusztig, Affine Hecke algebras and their graded version, J. Amer. Math. Soc. 2 (1989), 599--635.
\bibitem{Maass49} H. Maass, \"Uber eine neue Art von nichtanalytischen automorphen Funktionen und die Bestimmung Dirichletscher Reihen durch Funktionalgleichungen, Math. Ann. 121 (1949), 141--183.
\bibitem{MW93} D. Masser, G. W\"ustholz, Isogeny estimates for abelian varieties, and finiteness theorems, \href{https://annals.math.princeton.edu/1993/137-3/p01}{Ann. of Math.} 137 (1993), 459--472.
\bibitem{MirkovicVilonen07} I. Mirkovi\'c, K. Vilonen, Geometric Langlands duality and representations of algebraic groups over commutative rings, Ann. of Math. 166 (2007), 95--143.
\bibitem{Miyake89} T. Miyake, Modular forms, Springer, 1989.
\bibitem{Mochizuki99} S. Mochizuki, The local pro-$p$ anabelian geometry of curves, Invent. Math. 138 (1999), 319--423.
\bibitem{MW} C. M\oe glin, J.-L. Waldspurger, Le spectre r\'esiduel de $\mathrm{GL}(n)$, Ann. Sci. \'Ecole Norm. Sup. 22 (1989), 605--674.
\bibitem{MV} H. Montgomery, R. Vaughan, Multiplicative number theory I, Cambridge Univ. Press, 2007.
\bibitem{Mumford70} D. Mumford, Abelian varieties, Tata Inst. Fund. Res. Stud. Math. 5, Oxford Univ. Press, 1970.
\bibitem{Murty85} V. K. Murty, Explicit formulae and the Lang--Trotter conjecture, Rocky Mountain J. Math. 15 (1985), 535--551.
\bibitem{NS} M. S. Narasimhan, C. S. Seshadri, Stable and unitary vector bundles on a compact Riemann surface, Ann. of Math. 82 (1965), 540--567.
\bibitem{vN} J. von Neumann, Continuous geometry, Princeton Univ. Press, 1960.
\bibitem{NT21b} J. Newton, J. A. Thorne, Symmetric power functoriality for holomorphic modular forms, II, Publ. Math. IHES 134 (2021), 117--152.
\bibitem{NT21} J. Newton, J. A. Thorne, Symmetric power functoriality for holomorphic modular forms, Publ. Math. IHES 134 (2021), 1--116.
\bibitem{PopStix} F. Pop, J. Stix, Arithmetic in the fundamental group of a $p$-adic curve. On the $p$-adic section conjecture for curves, J. Reine Angew. Math. 725 (2017), 1--40.
\bibitem{RamProd} D. Ramakrishnan, Modularity of the Rankin--Selberg $L$-series, and multiplicity one for $\mathrm{SL}(2)$, \href{https://annals.math.princeton.edu/articles/11613}{Ann. of Math.} 152 (2000), 45--111.
\bibitem{Rapoport05} M. Rapoport, A guide to the reduction modulo $p$ of Shimura varieties, Ast\'erisque 298 (2005), 271--318.
\bibitem{Roquette66} P. Roquette, Splitting of algebras by function fields of one variable, Nagoya Math. J. 27 (1966), 625--642.
\bibitem{RT17} J. Rouse, J. Thorner, The explicit Sato--Tate conjecture and densities pertaining to Lehmer-type questions, Trans. Amer. Math. Soc. 369 (2017), 3575--3604.
\bibitem{RS} Z. Rudnick, P. Sarnak, Zeros of principal $L$-functions and random matrix theory, Duke Math. J. 81 (1996), 269--322.
\bibitem{Sarnak02} P. Sarnak, Maass cusp forms with integer coefficients, in: A Panorama of Number Theory or The View from Baker's Garden, Cambridge Univ. Press, 2002, 121--127.
\bibitem{Sarnak} P. Sarnak, Notes on the generalized Ramanujan conjectures, Clay Math. Proc. 4 (2005), 659--685.
\bibitem{Satake63} I. Satake, Theory of spherical functions on reductive algebraic groups over $\mathfrak p$-adic fields, Publ. Math. IHES 18 (1963), 5--69.
\bibitem{SWBerkeley} P. Scholze, J. Weinstein, Berkeley lectures on $p$-adic geometry, Annals of Math. Studies 207, Princeton Univ. Press, 2020.
\bibitem{ScholzeTorsion} P. Scholze, On torsion in the cohomology of locally symmetric varieties, \href{https://annals.math.princeton.edu/2015/182-3/p03}{Ann. of Math.} 182 (2015), 945--1066.
\bibitem{Scholze13} P. Scholze, The local Langlands correspondence for $\GL_n$ over $p$-adic fields, Invent. Math. 192 (2013), 663--715.
\bibitem{ScholzeICM} P. Scholze, \href{https://www.math.uni-bonn.de/people/scholze/ICM.pdf}{Perfectoid spaces and their applications}, Proc. ICM, Seoul, vol.~II (2014), 461--486.
\bibitem{SchwartzTD} L. Schwartz, \emph{Th\'eorie des distributions}, Hermann, Paris, 1966.
\bibitem{Selberg65} A. Selberg, On the estimation of Fourier coefficients of modular forms, Proc. Sympos. Pure Math. 8 (1965), 1--15.
\bibitem{Sen80} S. Sen, Continuous cohomology and $p$-adic Galois representations, Invent. Math. 62 (1980/81), 89--116.
\bibitem{Sernau} L. Sernau, with Claude, abc, Riemann, Vojta and related theorems, in Lean 4, a shorter rewriting of the archive of Alp\"oge, Anonymous and Claude, \url{https://github.com/lsernau/abc-lean}, commit \texttt{6b1a33c}, 2026.
\bibitem{Serre} J.-P. Serre, Abelian $\ell$-adic representations and elliptic curves, Benjamin, 1968.
\bibitem{Serre94} J.-P. Serre, Propri\'et\'es conjecturales des groupes de Galois motiviques et des repr\'esentations $\ell$-adiques, in: Motives, Proc. Sympos. Pure Math. 55, Part 1, Amer. Math. Soc., 1994, 377--400.
\bibitem{SerreLocal} J.-P. Serre, \href{https://www.college-de-france.fr/media/jean-pierre-serre/UPL7750118224972622059_Serre_facteurs_locaux.pdf}{Facteurs locaux des fonctions z\^eta des vari\'et\'es alg\'ebriques (d\'efinitions et conjectures)}, S\'eminaire Delange--Pisot--Poitou 11 (1969--70), exp. 19.
\bibitem{Shahidi} F. Shahidi, On certain $L$-functions, Amer. J. Math. 103 (1981), 297--355.
\bibitem{Silverman94} J. H. Silverman, Advanced topics in the arithmetic of elliptic curves, Grad. Texts in Math. 151, Springer, 1994.
\bibitem{Silverman} J. H. Silverman, The arithmetic of elliptic curves, 2nd ed., Grad. Texts in Math. 106, Springer, 2009.
\bibitem{Soergel07} W. Soergel, Kazhdan--Lusztig-Polynome und unzerlegbare Bimoduln \"uber Polynomringen, J. Inst. Math. Jussieu 6 (2007), 501--525.
\bibitem{Stix10} J. Stix, On the period-index problem in light of the section conjecture, Amer. J. Math. 132 (2010), 157--180.
\bibitem{Strassen} V. Strassen, The asymptotic spectrum of tensors, J. reine angew. Math. 384 (1988), 102--152.
\bibitem{SutherlandGLN} A. V. Sutherland, Verification files for Lean proofs of Langlands reciprocity for GL$_n$ and related results, MIT, 29 December 2026, updated 31 December 2026, \url{https://math.mit.edu/~drew/gln/}.
\bibitem{Tate66} J. Tate, Endomorphisms of abelian varieties over finite fields, Invent. Math. 2 (1966), 134--144.
\bibitem{TateNT} J. Tate, Number theoretic background, in Automorphic Forms, Representations and $L$-functions (Corvallis 1977), Proc. Sympos. Pure Math. 33, Part 2, Amer. Math. Soc., 1979, 3--26.
\bibitem{HondaTate} J. Tate, \href{https://numdam.org/item/SB_1968-1969__11__95_0/}{Classes d'isog\'enie des vari\'et\'es ab\'eliennes sur un corps fini} (d'apr\`es T. Honda), S\'eminaire Bourbaki, Exp. 352 (1968--69), 95--110.
\bibitem{TaylorWiles} R. Taylor, A. Wiles, Ring-theoretic properties of certain Hecke algebras, Ann. of Math. 141 (1995), 553--572.
\bibitem{Taylor08} R. Taylor, Automorphy for some $l$-adic lifts of automorphic mod $l$ Galois representations II, Publ. Math. IHES 108 (2008), 183--239.
\bibitem{TYcompat} R. Taylor, T. Yoshida, Compatibility of local and global Langlands correspondences, \href{https://doi.org/10.1090/S0894-0347-06-00542-X}{J. Amer. Math. Soc.} 20 (2007), 467--493.
\bibitem{Titchmarsh39} E. C. Titchmarsh, The theory of functions, 2nd ed., Oxford Univ. Press, 1939.
\bibitem{Tunnell81} J. Tunnell, Artin's conjecture for representations of octahedral type, Bull. Amer. Math. Soc. (N.S.) 5 (1981), 173--175.
\bibitem{VarshavskyTrace} Y. Varshavsky, Lefschetz--Verdier trace formula and a generalization of a theorem of Fujiwara, \href{https://doi.org/10.1007/s00039-007-0596-9}{Geom. Funct. Anal.} 17 (2007), 271--319.
\bibitem{Vogan86} D. A. Vogan, The unitary dual of $\mathrm{GL}(n)$ over an archimedean field, Invent. Math. 83 (1986), 449--505.
\bibitem{Weil74} A. Weil, Exercices dyadiques, Invent. Math. 27 (1974), 1--22.
\bibitem{Weil52} A. Weil, Sur les ``formules explicites'' de la th\'eorie des nombres premiers, Comm. S\'em. Math. Univ. Lund, tome suppl\'ementaire (1952), 252--265.
\bibitem{Weil48} A. Weil, Sur les courbes alg\'ebriques et les vari\'et\'es qui s'en d\'eduisent, Hermann, 1948.
\bibitem{Wiles95} A. Wiles, Modular elliptic curves and Fermat's last theorem, Ann. of Math. 141 (1995), 443--551.
\bibitem{Zarhin75} Yu. G. Zarhin, Endomorphisms of abelian varieties over fields of finite characteristic, Math. USSR Izv. 9 (1975), 255--260.
\bibitem{Zelevinsky} A. Zelevinsky, Induced representations of reductive $p$-adic groups II: On irreducible representations of $\GL(n)$, Ann. Sci. \'Ec. Norm. Sup. 13 (1980), 165--210.
\end{thebibliography}
\end{document}